\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,indentfirst,xurl,xcolor}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Hecke eigenvalues of Maass forms at eigenvalue 1/4},bookmarksdepth=3}
\makeatletter
\newcommand{\ps@maassquarter}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Maass forms at eigenvalue $1/4$\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\makeatletter
\let\maassparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\maassparttoc{#1}{#2}}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\title{Hecke eigenvalues of Maass forms at eigenvalue $1/4$}
\author{Baiying Liu}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\HH}{\mathfrak H}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\m}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\ee}{\mathrm e}
\newcommand{\GR}{\Gamma_{\R}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{bridge}{Lemma}[section]

\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{plain}\newtheorem*{thm*}{Theorem}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}\theoremstyle{plain}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub by the
anonymous author \textit{constantterm} \cite{CT}.
Let $f$ be a Maass cusp form of weight zero and Laplace eigenvalue $1/4$
on $\Gamma_0(N)$ with character $\chi$, and suppose that $f$ is an
eigenform of every Hecke operator $T_n$, including those at primes
dividing $N$. We prove that all Hecke eigenvalues of $f$ lie in
$\Z[\zeta_m]$ for some $m\ge1$. The proof reduces the question to
primitive forms, attaches to the associated newform a two-dimensional
Artin representation matching it at almost all primes by applying the
rank-two image assertion \cite[(27.1)]{LiuMA} over $\Q$ and
\cite[Thms.~27.26(2) and~1.6(C2)]{LiuMA}, and extends the matching to
every prime by the functional equation.

We also show that the cuspidal eigenspace of eigenvalue $1/4$ on
$\Gamma_1(229)$ is one-dimensional, with quadratic character and
eigenvalues in $\Z$, and that for every prime $P\le587$ the cuspidal
eigenspace of eigenvalue $1/4$ on $\Gamma_1(P)$ is spanned by dihedral
and tetrahedral primitive forms and is nonzero exactly for
$P=163,229,257,277,349,397,401,547,577$. Independently of
\cite{LiuMA}, we prove that the eigenvalues are cyclotomic integers for
forms with a quadratic self-twist and, using the classification of Kim
and Shahidi, for every form whose fourth symmetric power is not
cuspidal, and we give further criteria for forms with cuspidal fourth
symmetric power. Applying Artin's conjecture in degree two
\cite[Thm.~1.1, p.~3]{Liu}, we show that at squarefree levels below
$10^6$ there are at least $58\,052$ primitive forms of eigenvalue $1/4$
with icosahedral parameter.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\sectionopening{In this paper, we study the algebraicity of the Hecke eigenvalues of Maass cusp forms of Laplace eigenvalue $1/4$. The result is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}
(\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/EigenvalueOneQuarter/Statement.lean}{\nolinkurl{github.com/constantterm/gln/.../EigenvalueOneQuarter/Statement.lean}}).}

Let $\HH=\{x+iy:y>0\}$, $N\ge1$ and
$\Gamma=\Gamma_0(N)=\{\m abcd\in\SL_2(\Z):N\mid c\}$, acting on $\HH$ by
fractional linear transformations, with $(f|g)(z)=f(gz)$. Extend a
Dirichlet character $\chi$ modulo $N$ by zero to integers not prime to
$N$. Let $S_N(\chi)$ be the space of bounded smooth functions
$f\colon\HH\to\C$ with
\begin{gather}
 f|\gamma=\chi(d)f\quad\bigl(\gamma=\m abcd\in\Gamma\bigr),\qquad
 -y^2(f_{xx}+f_{yy})=\tfrac14 f,\label{eq:SN}\\
 \int_0^N(f|\delta)(x+iy)\,dx=0\quad(\delta\in\SL_2(\Z),\ y>0).\notag
\end{gather}
The last condition is cuspidality; the period $N$ works at every cusp
since the kernel of reduction modulo $N$ is normal in $\SL_2(\Z)$.
Nonzero forms require $\chi(-1)=1$. For $n\ge1$ put
\begin{equation}\label{eq:T}
 T_n f(z)=\frac1{\sqrt n}\sum_{\substack{ad=n\\a,d>0}}\chi(a)
       \sum_{b=0}^{d-1} f\left(\frac{az+b}{d}\right).
\end{equation}
Thus $T_1=1$, and for $p\mid N$ the operator $U_p=T_p$ has $p$ summands;
for these conventions and the oldspace see \cite[\S1.1, pp.~3--4]{BLS}.
We study the implication
\begin{equation}\label{eq:question}
 0\ne f\in S_N(\chi),\quad T_nf=a_nf\ (n\ge1)
 \qquad\Longrightarrow\qquad a_n\in\overline{\Q}\ (n\ge1).
\end{equation}

For the relation between algebraicity at infinity and the field of
definition of the unramified Satake parameters, see Buzzard and Gee
\cite[Conjecture~3.1.5, p.~17]{BG}. Here we ask for algebraicity at
every prime. We prove the stronger conclusion of Theorem~A by applying
the rank-two image assertion \cite[(27.1)]{LiuMA} over $\Q$.

\proofstep{Sources} The proof of \eqref{eq:question} in
Theorem~\ref{th:main12} follows the strategy of \emph{constantterm}
\cite{CT}. For the Artin representation of a threshold
newform we apply the automorphic-to-Galois direction of
\cite[Thm.~1.6(C2)]{LiuMA}, stated below as Theorem~\ref{th:artin13}.
The image assertion \cite[Thm.~27.23, (27.1)]{LiuMA}
over $\Q$ gives the following match. Every unitary cuspidal representation of $\GL_2(\A_\Q)$ whose real
parameter is trivial on $\C^\times\subset W_\R$ admits an everywhere
matching two-dimensional complex Artin representation. In the conventions
of \cite[(27.1)]{LiuMA}, its restrictions give the local parameters
at every place, with zero monodromy at finite places.
Applying \cite[Thm.~27.26(2)]{LiuMA} with this instance of the image
assertion (Im) of \cite[Thm.~27.23]{LiuMA}
gives the Artin partner in the arithmetic Frobenius convention.
The passage from geometric to arithmetic Frobenius takes the dual
of the matching representation \cite[\S29, paragraph (C2f)]{LiuMA}.
The criteria below give separate approaches to the same question.
Some sections use Artin holomorphy and the location of the zeros
of Artin $L$-functions; we obtain both by \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu} (see also
OpenAI \cite{AP}). Some sections use the approximation theorem of the
preprint \cite{ATG}. Every result using \cite{ATG} is conditional on it,
and we say so where it occurs. The preprints \cite{Wangquartic} and \cite{Syn} are
used only in one optional extension and in one remark, each marked
where it occurs.

\proofstep{Related work} The form at level $229$ in
Theorem~\ref{th:229} is classical. Blomer and Michel
\cite[just before (5.1); p.~22 of the arXiv version]{BM} use it before
a quartic twist to level $229^2$, and Tanaka
\cite[\S4.2.2, p.~27]{Tanaka} treats the same Hilbert class field and
character. The dimension count is also implicit in the trace
calculations of Booker and Str\"ombergsson
\cite[\S\S3.2--3.4, (4.1), \S4.3, \S5.2 and Table~5.1]{BS} for
squarefree $N<857$. Their Selberg bound alone allows equality with any
multiplicity, but their test separates the dihedral contribution,
divides the remaining trace by a lower bound for the multiplicity
(two for the nontrivial even quadratic character, by \cite[\S3.4]{BS},
and one otherwise) and uses a nonnegative test function with value one
at spectral parameter zero. A further eigenvalue at $1/4$ would
contribute at least one to the normalized trace, and level $229$ is not
among the exceptions to the strict test. In the dihedral calculation
$D\mid N$ and $D>1$ force $D=229$; at $1/4$ one obtains the
non-self-conjugate narrow class characters in conjugate pairs, the
narrow and ordinary class groups agree since $\Q(\sqrt{229})$ has a unit
of norm $-1$, and \cite[(3.4)]{BS} permits only $\chi_P$ for these lifts.
Only the trivial character could admit oldforms from level one, which
\cite[Prop.~4.4 and Table~4.1]{BS} exclude. See also
\cite[\S5, pp.~62--63 and footnote~4]{BLS} for the later interval
computation. The accompanying
\href{https://people.maths.bris.ac.uk/~maarb/papers/tfnonsqfree/opt.zip}{data}
(\texttt{dihedral.c}, entry $229$) give the pair $(6,114)$, hence
$\chi(6)=e^{2\pi i\,114/228}=-1$ for the generator $6$.

The same data list the dihedral contributions at $257,401,577$.
The prime levels through $587$ in \cite[Table~5.1 and the paragraph
following Table~5.2, p.~37 of the preprint]{BS} are precisely
$163,277,349,397,547$, all tetrahedral. Thus all nine levels of
Theorem~B occur in earlier work. We make no priority claim for the
list or the dimension at $229$. Our verification in \S\ref{sec:rank} uses neither
the numerical results of these calculations nor a converse attaching
Artin representations to Maass forms, and Proposition~\ref{prop:gap}
gives a separate trace calculation near $1/4$, based on the analytic
formula of \cite{BS} with a direct matrix count and interval bounds.

For the classification of the cuspidal representations $\pi$ of
$\GL_2(\A_\Q)$ with noncuspidal $\operatorname{Sym}^4\pi$ we use Kim
and Shahidi \cite{KS,Kim}. For even representations with solvable
image we use the theorems of Langlands and Tunnell \cite{Langlands,Tunnell}
as recorded in \cite{BLS,BS,Rohrlich}, and for odd representations the
modularity theorem of Khare and Wintenberger \cite{KW}.

The OpenAI series \emph{The arithmetic tensor curve} asserts results
overlapping with ours. Let $\pi$ be the cuspidal representation of a
primitive form of eigenvalue $1/4$; its parameter at the real place is
trivial on $\C^\times$, so $\pi$ is L-algebraic of weight $0$.
Applying \cite[Thm.~18.1, p.~64]{OATCviii} gives an irreducible geometric
$\ell$-adic representation $V$ of $G_\Q$ with all Hodge--Tate labels
$0$ whose Weil--Deligne pair at every prime $p$ is that attached to
$\pi_p$ by the local Langlands correspondence, and
$V$ has finite image by \cite[Prop.~2.5, p.~10]{OATCxvii}. This is another
construction of the Artin representation used in Theorem~A. Selberg's
eigenvalue conjecture \cite{Selberg65} for congruence subgroups
\cite[Cor.~10.3, p.~36]{OATCvii} excludes the range $0<\lambda<1/4$ in
Theorem~\ref{th:primes}. We have not verified the proofs in these
preprints.

\subsection{Main results}\label{sec:mainresults}
\sectionopening{We prove Theorem~A in Section~\ref{sec:global}
as Theorem~\ref{th:main12} by passing from primitive forms to their
oldforms.
Theorem~\ref{th:229} and Theorem~B give results
at finite levels. Neither uses Theorem~A.}

For a prime $p$ and $\alpha\ne0$ we call $1-\alpha X$ a linear factor
and $\alpha$ its inverse root; $\zeta_m=\exp(2\pi i/m)$.

\begin{thmA}[Theorem~\ref{th:main12}]
Let $N\ge1$, let $\chi$ be a
Dirichlet character modulo $N$, and let $0\ne f\in S_N(\chi)$ satisfy
$T_nf=a_nf$ for all $n\ge1$. Applying the rank-two image assertion
\cite[(27.1)]{LiuMA} over $\Q$ via \cite[Thms.~27.26(2) and~1.6(C2)]{LiuMA},
we obtain an integer $m\ge1$ such that $a_n\in\Z[\zeta_m]$ for all $n\ge1$. In particular every $a_n$ is
algebraic.
\end{thmA}

\begin{thm}\label{th:229}
Let $P=229$ and $\chi_P=(\frac{\cdot}{P})$. Among all characters
$\chi$ modulo $P$, only $\chi_P$ has $S_P(\chi)\ne0$, and
$\dim S_P(\chi_P)=1$; equivalently, the cuspidal eigenspace
of eigenvalue $1/4$ on $\Gamma_1(P)$ is one line.
Its eigenvalues $a_n$ are multiplicative, $a_P=1$,
\[
 a_p=\begin{cases}
 0& p\text{ inert in }\Q(\sqrt{P}),\\
 2& p\text{ split into principal primes},\\
 -1& p\text{ split into nonprincipal primes},
 \end{cases}
 \qquad p\ne P,
\]
and $a_{p^{r+1}}=a_pa_{p^r}-\chi_P(p)a_{p^{r-1}}$ for $r\ge1$.
In particular $a_n\in\Z$ for all $n$. For every multiple $N$ of $P$,
with the character induced by $\chi_P$, the eigenvalues of every $T_n$
on the span of $d^{-1/2}h(dz)$, $d\mid N/P$, of a generator $h$ lie in
$\Z[\zeta_6]$.
\end{thm}

\begin{thmB}[Theorems~\ref{th:prime379}, \ref{th:level547}, \ref{th:level587} and Corollary~\ref{cor:prime587}]
Let $P\le587$ be prime. Every weight-zero cusp form of eigenvalue $1/4$
on $\Gamma_1(P)$ is a linear combination of primitive forms of dihedral
or tetrahedral type, all with algebraic Hecke eigenvalues, including the
eigenvalue of $U_P$. Such forms exist exactly for
$P=163,229,257,277,349,397,401,547,577$.
\end{thmB}

A \emph{primitive form} is a joint eigenform of the Hecke operators and
of the reflection $f(z)\mapsto f(-\bar z)$ in the orthogonal complement
of the lifts from lower levels (Section~\ref{sec:old}).

\begin{thm}\label{th:reduction}
For a joint eigenform in $S_N(\chi)$ there is a unique normalized primitive
form $h$ at a divisor $M$ of $N$ with inducing character $\psi$ and the same
eigenvalues away from $N$. Write $b_p$ for its eigenvalues, and put
\[
 Q_p=1-b_pX+\psi(p)X^2\quad\text{for every prime }p,\qquad
 s=v_p(N/M)\quad\text{for }p\mid N.
\]
The possible eigenvalues on the lifts of $h$ are exactly the inverse
roots of $Q_p$, together with zero if $s+1>\deg Q_p$.
For $p\mid M$ the following alternatives hold.
\begin{enumerate}
\item If $\psi$ factors through $M/p$, then $b_p=0$ when $p^2\mid M$,
and $b_p^2=\psi_0(p)/p$ when $p\parallel M$, for the character $\psi_0$
modulo $M/p$ inducing $\psi$.
\item Otherwise $|b_p|=1$.
\end{enumerate}
Suppose further that for almost all $p$
\[
 Q_p(X)=\det\bigl(1-X\rho(\mathrm{Frob}_p)\bigr)
\]
for a continuous representation $\rho\colon\mathrm{Gal}(K/\Q)\to\GL_2(\C)$
of a finite Galois extension $K/\Q$. Then the matching extends to every
prime using inertia invariants, and all the eigenvalues on the lifts
belong to $\Z[\zeta_m]$ for the exponent $m$ of the image of $\rho$.
\end{thm}

The last assertion of Theorem~\ref{th:reduction} requires the
matching. By Proposition~\ref{prop:sparse}, it suffices that the traces
agree at all but $O(X^{3/7}/\log X)$ primes $p\le X$.
The local alternatives reduce algebraicity at arbitrary level
to the good primes and, for primitive forms, to the phase of $b_p$ in
the second case. An absolute value alone does not give algebraicity,
so algebraicity at almost all primes would not suffice for the last
assertion.

Two results cover the forms of Artin type reached by the
present methods. By Theorem~\ref{th:selftwist}, a primitive form with
$b_p=0$ at almost all primes inert in a quadratic field is induced from
a finite-order ray class character of a real quadratic field; the
eigenvalue $1/4$ forces finite order, by a comparison of the trivial
zeros with Hecke's functional equation. Theorem~\ref{th:polyhedral}
combines this with the classification of Kim and Shahidi and the
criterion of Corollary~\ref{cor:eight}.

\begin{thmC}[Theorem~\ref{th:polyhedral}]
Let $h$ be a primitive form of eigenvalue $1/4$ and $\pi$ its cuspidal
representation. If $\operatorname{Sym}^4(\pi)\otimes\omega_\pi^{-1}$ is
not cuspidal, then all Hecke eigenvalues of $h$ and of its degeneracy
images are cyclotomic integers.
\end{thmC}

Thus Theorem~C settles \eqref{eq:question} independently of
\cite{LiuMA} when the fourth symmetric power is noncuspidal.
For the cuspidal fourth symmetric power, applying
\cite[(27.1), Thms.~27.26(2) and~1.6(C2)]{LiuMA} over $\Q$
in Theorem~A gives an even icosahedral Artin representation
as explained in Remark~\ref{rem:main12}. By \cite[Thm.~1.1, p.~3]{Liu},
Hypothesis~\ref{hyp:artinhol} holds, and Theorem~\ref{th:icocount} shows that this case is not empty.

\proofstep{Structure of the paper}
Sections~\ref{sec:notation} and~\ref{sec:outline} fix notation and
outline the proofs.
Part~\ref{part:main} (Sections~\ref{sec:old}--\ref{sec:global}) proves
Theorem~\ref{th:reduction} and Theorem~A.
Part~\ref{part:artin} (Sections~\ref{sec:dihedral}--\ref{sec:rank})
treats dihedral forms, forms with a quadratic self-twist and forms
attached to even solvable Artin representations, and proves
Theorem~\ref{th:229} and Theorem~B.
Part~\ref{part:criteria} (Sections~\ref{sec:fields}--\ref{sec:frobclass})
gives criteria for forms with cuspidal fourth symmetric power: over a
number field, by sampling estimates, by correlation, reflection and
twisted completions, by comparison with an exceptional set or with a
Frobenius class function, and using Hypothesis~\ref{hyp:artinhol},
including Theorem~\ref{th:icocount}.
Part~\ref{part:traces} (Sections~\ref{sec:residual}--\ref{sec:separation})
recovers a Galois representation from one reduction, gives a spectral
interval at every prime level through $229$, reduces the question to
finitely many trace values and proves Theorem~C in
Section~\ref{sec:eight}.
Part~\ref{part:tests} (Sections~\ref{sec:cubic}--\ref{sec:crossfinite})
gives further tests and obstructions.
Parts~\ref{part:ranks}--\ref{part:sections}
(Sections~\ref{sec:jetpowers}--\ref{sec:cutboxall}) develop further
criteria: rank estimates and projections
(Part~\ref{part:ranks}), matrix volumes and a crossing estimate
(Part~\ref{part:volumes}), flags, heights and Gaussian limits
(Part~\ref{part:flags}), reductions at finite places and the idele class
group (Part~\ref{part:reductions}), and sections, orders and height
bounds (Part~\ref{part:sections}).

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:notation}
\sectionopening{In this section, we fix notation, prove the Fourier expansion and boundedness of the forms in $S_N(\chi)$ (Lemma~\ref{lem:fourier}), realize the operators \eqref{eq:T} by right translation on $\GL_2(\A)$ (Lemma~\ref{lem:heckeadelic}), and record the action on Fourier coefficients (Lemma~\ref{lem:heckecoeff}). Primitive forms and lifts are treated in Section~\ref{sec:old}.}

\subsection{Notation}\label{sec:notn}
\sectionopening{In this subsection, we fix the Fourier and Hecke normalizations used in Section~\ref{sec:old} and the Frobenius convention for Proposition~\ref{prop:comparison}.}

\begin{itemize}
\item $\HH$, $\Gamma=\Gamma_0(N)$, $S_N(\chi)$ and $T_n$ are as in \eqref{eq:SN} and \eqref{eq:T}; $U_p=T_p$ for $p\mid N$.
\item $\ee(t)=\exp(2\pi it)$, $\zeta_m=\ee(1/m)$, and $K=K_0$ is the modified Bessel function of order zero.
\item $G=\GL_2$, $\A$ is the ring of adeles of $\Q$, $G_\Q=\mathrm{Gal}(\overline\Q/\Q)$, $I_p\subset G_\Q$ is an inertia group at $p$, $\mathrm{Frob}_p$ is the arithmetic Frobenius, and $c$ is complex conjugation.
\item $c_f(k)$, $k\ne0$, are the Fourier coefficients of $f\in S_N(\chi)$ at infinity, \eqref{eq:exp}.
\item $Rf(z)=f(-\bar z)$; a form of parity $e\in\{0,1\}$ satisfies $Rf=(-1)^ef$.
\item A \emph{threshold form} is a nonzero joint eigenform of all $T_n$ in some $S_N(\chi)$; its eigenvalues are $a_n$. For a primitive form $h$ at level $M$ with character $\psi$ (Section~\ref{sec:old}) the eigenvalues are $b_p$, and $Q_p=1-b_pX+\psi(p)X^2$.
\item $V_dh(z)=d^{-1/2}h(dz)$ are the lifts (degeneracy images) of $h$ (Section~\ref{sec:old}).
\end{itemize}

\subsection{Fourier expansion and boundedness}\label{sec:fourier}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:fourier}, which gives the Fourier expansion \eqref{eq:exp}, the coefficient bound \eqref{eq:bound}, boundedness and finite dimensionality. These facts are used in Sections~\ref{sec:old} and~\ref{sec:global}.}

\begin{lem}\label{lem:fourier}
Let $f\in S_N(\chi)$, $\delta\in\SL_2(\Z)$, and let $h>0$ be a period of $f|\delta$.
\begin{enumerate}
\item There are constants $c(k)$, $k\ne0$, with
\[
 (f|\delta)(x+iy)=\sqrt y\sum_{k\ne0}c(k)K(2\pi|k|y/h)\,\ee(kx/h),\qquad
 |c(k)|\le12\|f\|_\infty\sqrt{|k|/h},
\]
and $f|\delta$ and its $x$-derivatives of each fixed order decay exponentially as $y\to\infty$, uniformly in $x$. For $\delta=1$ and $h=1$ this is \eqref{eq:exp}.
\item A smooth function satisfying the conditions \eqref{eq:SN} except boundedness, and square integrable on $\Gamma\backslash\HH$ for $dx\,dy/y^2$, is bounded. For $0\ne f\in S_N(\chi)$ the maximum of $|f|$ is attained.
\item $\dim S_N(\chi)<\infty$.
\end{enumerate}
\end{lem}
\begin{proof}
Write $\ee(t)=\exp(2\pi it)$ and $K(t)=K_0(t)$.
We use the integral and series in \cite[\S\S10.25, 10.32]{DLMF},
\[
 K(t)=\int_0^\infty e^{-t\cosh u}\,du,\qquad
 I_0(t)=\sum_{j\ge0}\frac{(t/2)^{2j}}{(j!)^2}.
\]
For a period $h$ in any chart the mean is $\sqrt y(A+B\log y)$ by the
differential equation and vanishes by boundedness. Substituting $\sqrt y\,v(t)$
in the $k$th Fourier mode, $t=2\pi |k|y/h$, gives
$t^2v''+tv'-t^2v=0$. The series solves it term by term. For the integral
the equation is the integral of $-\partial_u(t\sinh u\,e^{-t\cosh u})$.
The inequality $\cosh u\ge1+u^2/2$ gives
\begin{equation}\label{eq:K}
 0<K(t)\le e^{-t}\sqrt{\pi/(2t)},\qquad
 K(t+v)\le e^{-v}K(t)\quad(v\ge0).
\end{equation}
Thus the two solutions are independent and boundedness excludes $I_0$.
The same argument works with square integrability in a cusp for $dx\,dy/y^2$,
since the squared mean and the growing mode each give divergent integrals.
At height $y_0>0$ the Fourier coefficients of a smooth periodic function are
$O_{y_0}(|k|^{-2})$ by two integrations by parts. Consequently
\eqref{eq:K} gives uniform exponential decay as $y\to\infty$ and also after
any fixed number of $x$ derivatives. The Fourier series represents the
function since its Ces\`aro means are convolutions with the nonnegative
kernels $m^{-1}|\sum_{j=0}^{m-1}\ee(jx/h)|^2$ of mean one, tending uniformly
to zero off each neighborhood of zero modulo $h$.

At infinity use $h=1$ and write $c_f(k)$ for the constants in
\begin{equation}\label{eq:exp}
 f(z)=\sqrt y\sum_{k\ne0} c_f(k) K(2\pi |k|y)\ee(kx).
\end{equation}
Generally in period $h$, evaluating at $y=h/(4\pi |k|)$ shows
\begin{equation}\label{eq:bound}
 |c(k)|\le 12\|f\|_\infty\sqrt{|k|/h}.
\end{equation}
Indeed $K(1/2)\ge\exp(-\cosh(1)/2)>1/3$ by integrating over $[0,1]$.
These estimates also show that a square integrable smooth cusp eigenfunction
as above is globally bounded. To see this, every $z$ can be moved by
$\SL_2(\Z)$ to $|\Re z|\le1/2$, $\Im z\ge\sqrt3/2$. Maximize the height
by minimizing $|cz+d|$ over primitive vectors $(c,d)$, then translate. Inversion
cannot increase height, so the translated point has modulus at least one.
Only finitely many charts are needed by reduction modulo $N$. In particular
the absolute maximum of a nonzero form is attained. The usual region with
$|z|\ge1$ and $|\Re z|\le1/2$ is a fundamental region up to boundaries
since $|cz+d|>1$ in the interior for primitive vectors $(c,d)$ with $c\ne0$ (separate
$|c|=1$ and $|c|\ge2$), and translations have disjoint interiors.

Finally $S_N(\chi)$ is finite dimensional. Consider the first $J$ positive and
negative modes of period $N$ in this finite list of charts. By
\eqref{eq:K} and \eqref{eq:bound}, the omitted terms at heights at least
$\sqrt3/2$ are bounded by
$12\|f\|_\infty\sum_{k>J}\exp(-\pi\sqrt3\, k/N)$.
For $J$ sufficiently large this is less than half the norm whenever
$f\ne0$, so the coefficients of these modes determine the form.
\end{proof}

\subsection{Hecke operators and right translation}\label{sec:heckeadelic}
\sectionopening{In this subsection, we write $T_{p^r}$ as a sum of right translates of an adelic function (Lemma~\ref{lem:heckeadelic}) and identify the unramified parameters at good primes; only the resulting polynomial description of these parameters is used later.}

Let $G=\GL_2$ and let $\A$ denote the adeles of $\Q$. At the finite places
an adelic matrix is in $G(\Z_p)$ for almost all $p$. Put
\[
 K_p=\{k\in G(\Z_p):k_{21}\in N\Z_p\},\qquad
 \mathcal K=\prod_p K_p,\qquad \theta(k)=\chi(k_{22}\bmod N).
\]
The lower right entries multiply modulo $N$, so $\theta$ is a character.
For $f\in S_N(\chi)$ put
\[
 \Phi_f(\gamma(g,k))=\theta(k)^{-1}f(gi)\qquad
 \bigl(\gamma\in G(\Q),\ g\in G^+(\R),\ k\in\mathcal K\bigr),
\]
and for a prime $p$ and $r\ge1$ let $B_{a,b,d}$ be the matrices in \eqref{eq:right} below, placed at the place $p$.

\begin{lem}\label{lem:heckeadelic}
The function $\Phi_f$ is well defined on $G(\A)$, left $G(\Q)$-invariant, and $\Phi_f(xk)=\theta(k)^{-1}\Phi_f(x)$ for $k\in\mathcal K$. For a prime $p$ and $r\ge1$,
\[
 p^{r/2}\,(T_{p^r}f)(gi)=\sum_{a,b,d}\Phi_f\bigl((g,1)B_{a,b,d}\bigr)\qquad(g\in G^+(\R)),
\]
the sum over $ad=p^r$, $0\le b<d$, with only $a=1$ when $p\mid N$. Every $T_n$ maps $S_N(\chi)$ to itself, and $T_{mn}=T_mT_n$ for coprime $m,n$.
\end{lem}
\begin{proof}
Every adelic matrix factors as $\gamma(g,k)$ with $\gamma\in G(\Q)$,
$g\in G^+(\R)$ and $k\in\mathcal K$. Indeed, for finite components $x_p$,
the lattice of rational vectors lying in $x_p\Z_p^2$ at every $p$ lies
between $D\Z^2$ and $D^{-1}\Z^2$ for some integer $D>0$. Its localizations
are precisely these lattices by the Chinese remainder theorem on the quotient
of the bounding lattices. Take a basis as columns with determinant sign chosen
to make the remaining real component positive. The finite remainder is then
integral invertible. Its first column modulo $N$ is primitive and lifts to
the first column of $\SL_2(\Z)$. Choose a nonzero first entry in its residue
class, then the second entry avoiding the primes of the first not dividing
$N$, and complete by B\'ezout. Changing basis by this matrix gives the claim.

The rational intersection with $G^+(\R)\times\mathcal K$ is $\Gamma$,
since the determinant is a positive rational unit everywhere finite. Thus
$\Phi_f(\gamma(g,k))=\theta(k)^{-1}f(gi)$ is well defined, left rationally
invariant and transforms on the right by $\theta^{-1}$.
Fix $r\ge1$. At $p\nmid N$ sum its right translates at $p$ by
\begin{equation}\label{eq:right}
 B_{a,b,d}=\m d{-b}0a,\qquad ad=p^r,\quad 0\le b<d .
\end{equation}
These index integral matrices of determinant valuation $r$ modulo right
$K_p$. Their column lattices are specified by intersection $d\Z_p$ with
the first axis, projection $a\Z_p$ to the second axis, and the first
coordinate of a lift of $a$ modulo $d$. Left $K_p$ permutes the cosets.

At $p\mid N$ keep only $a=1$. These represent
$K_p\diag(p^r,1)K_p/K_p$. The stabilizer in $K_p$ of the right coset
of $\diag(p^r,1)$ requires $p^r\mid k_{12}$. Since $k_{22}$ is a unit,
upper unipotents with entries $-b$ represent the quotient. In
$kB_{1,b,p^r}=B_{1,b',p^r} k'$ the lower right entry of $k'$ is
$k_{22}-bk_{21}\equiv k_{22}\pmod{N\Z_p}$. Thus the sum again has the
required right character.

Evaluate at $(g,1)$ and extract the rational matrix $B_{a,b,d}$ on the left.
Its inverse at infinity acts by $z\mapsto (az+b)/d$. Away from $p$ the
residual finite matrices are its inverses, with lower right entry $1/a$,
giving precisely $\chi(a)$ in the good case and $1$ in the level case.
Multiplication by $p^{-r/2}$ gives \eqref{eq:T}. In particular the unscaled
level sum has eigenvalue $\sqrt p\,a_p$. At a good prime translation by the
central $pI$ likewise gives $\chi(p)$. In the normalized spherical convention
the value on an upper triangular matrix with diagonal $(d,a)$ is
$|d/a|_p^{1/2}\xi_1(d)\xi_2(a)$ for unramified inducing characters.
Inserting \eqref{eq:right} at $r=1$ gives
$(p\,p^{-1/2}\xi_1(p)+p^{1/2}\xi_2(p))/\sqrt p$.
The two parameters thus have sum $a_p$ and product $\chi(p)$.
We use only this polynomial description.

This proves the transformation law. The Laplacian is invariant under positive
fractional linear maps by the chain rule, boundedness is preserved by finite
sums, and the mean vanishes by \S\ref{sec:fourier}. For coprime indices
the formula factors by direct substitution. In composing branches with
denominators $d,d'$ the translations $ab'+bd'$ modulo $dd'$ run once
through all residues since $(a,d')=1$. Thus all $T_n$ preserve the space.
\end{proof}

\subsection{Fourier coefficients of eigenforms}\label{sec:heckecoeff}
\sectionopening{In this subsection, we compute the action of $T_n$ on Fourier coefficients and the Hecke relations (Lemma~\ref{lem:heckecoeff}), and normalize joint eigenforms. Section~\ref{sec:old} uses these formulas for the lifts $V_dh$.}

\begin{lem}\label{lem:heckecoeff}
Let $f\in S_N(\chi)$ and let $p$ be prime.
\begin{enumerate}
\item The coefficients satisfy \eqref{eq:coeff}.
\item $T_pT_{p^r}=T_{p^{r+1}}+\chi(p)T_{p^{r-1}}$ for $r\ge1$, all $T_n$ commute, and $T_{p^i}T_{p^j}=\sum_{\ell=0}^{i}\chi(p)^\ell T_{p^{i+j-2\ell}}$ for $i\le j$.
\item $R$ preserves $S_N(\chi)$ and commutes with every $T_n$. If $f$ is a threshold form with eigenvalues $a_n$, then it has a nonzero projection of some parity $e$, which is a threshold form with the same eigenvalues; normalized by $c_f(1)=1$ it satisfies $c_f(n)=a_n$, $c_f(-n)=(-1)^ea_n$ for $n>0$, and
\[
 \sum_{j\ge0}a_{p^j}X^j=(1-a_pX+\chi(p)X^2)^{-1}.
\]
\end{enumerate}
\end{lem}
\begin{proof}
Summation in $b$ annihilates modes except multiples of $d$. The surviving
factor is $d\sqrt{a/d}/\sqrt n=1$. In particular
\begin{equation}\label{eq:coeff}
 c_{T_n f}(k)=\sum_{a\mid(n,|k|)}\chi(a)c_f(nk/a^2).
\end{equation}
On sequences put $U c(k)=c(pk)$ and $V c(k)=\mathbf1_{p\mid k}c(k/p)$,
taking the value zero when $p\nmid k$. Then $UV=1$ and
$T_{p^r}=\sum_{j=0}^r\chi(p)^j V^j U^{r-j}$ on coefficients.
Multiplication by $U+\chi(p)V$ gives
$T_p T_{p^r}=T_{p^{r+1}}+\chi(p)T_{p^{r-1}}$ for $r\ge1$.
Operators at different primes commute by the same description.
Induction gives
$T_{p^i}T_{p^j}=\sum_{\ell=0}^{i}\chi(p)^\ell T_{p^{i+j-2\ell}}$
for $i\le j$. In advancing from $i$ to $i+1\le j$ all the lower terms
from multiplication by $T_p$ cancel against $\chi(p)T_{p^{i-1}}T_{p^j}$
except the last one.

Reflection $Rf(z)=f(-\bar z)$ preserves the space by changing the signs
of the off-diagonal entries of $\gamma$ and commutes with the operators.
On a joint eigenform $c_f(\pm n)=a_n c_f(\pm1)$. At least one initial
coefficient is nonzero. Pass to any nonzero projection of fixed parity
$Rf=(-1)^e f$, $e\in\{0,1\}$, and normalize to $c_f(1)=1$. Then
$c_f(n)=a_n$ and $c_f(-n)=(-1)^e a_n$ for $n>0$. We have
\[
 \sum_{j\ge0}a_{p^j}X^j=(1-a_pX+\chi(p)X^2)^{-1}.
\]
In particular $U_p f=a_p f$ at a level prime forces the progression
$c_f(p^jk)=a_p^j c_f(k)$ for each $k$. Identifying the possible ratios
requires more than the good-prime relation.
\end{proof}

\section{Outlines of proofs}\label{sec:outline}
\sectionopening{In this section, we outline the proof of Theorem~A (Subsection~\ref{sec:outlinemain}), the results on prime levels and forms of Artin type (Subsection~\ref{sec:outlineuncond}) and the criteria for forms with cuspidal fourth symmetric power (Subsection~\ref{sec:outlinecusp}), and we list the hypotheses and their uses (Subsection~\ref{sec:outlinehyp}).}

\subsection{The main theorem}\label{sec:outlinemain}
\sectionopening{In this subsection, we record the chain of implications proving Theorem~\ref{th:main12} from Theorem~\ref{th:artin13}, with the results of Sections~\ref{sec:old} and~\ref{sec:global} that enter.}

Let $0\ne f\in S_N(\chi)$ be a threshold form. The proof is
\[
 f\ \xrightarrow{\ \text{Thm.~\ref{th:reduction}}\ }\ h\ \text{primitive at }M\mid N
 \ \xrightarrow{\ \text{Lem.~\ref{lem:primnew}}\ }\ 2h\ \text{a newform}
 \ \xrightarrow{\ \text{Thm.~\ref{th:artin13}}\ }\ r\colon G_\Q\to\GL_2(\C)
\]
followed by
\[
 \det\bigl(1-X\,r(\mathrm{Frob}_p)\bigr)=Q_p(X)\ \ (p\nmid M\ \text{unramified})
 \ \xrightarrow{\ \text{Prop.~\ref{prop:comparison}}\ }\ \text{all }p
 \ \xrightarrow{\ \text{Thm.~\ref{th:reduction}}\ }\ a_n\in\Z[\zeta_m].
\]
\begin{enumerate}
\item Section~\ref{sec:old} decomposes $S_N(\chi)$ into the spans of the
lifts $V_dh$ of primitive forms, computes $U_p$ on these spans
(Proposition~\ref{prop:bad}) and proves $|\alpha|<\sqrt p$ for the
inverse roots (Lemma~\ref{lem:half}).
\item Section~\ref{sec:global} proves the functional equation of
$\Lambda_h(s)=M^{s/2}\GR(s+e)^2L_h(s)$ (Lemma~\ref{lem:fe}) and, by
comparison with the Artin functional equation, extends an equality
$Q_p=B_p$ outside a finite set to every prime
(Proposition~\ref{prop:comparison}).
\item Lemma~\ref{lem:primnew} identifies $2h$ with a normalized newform,
with parity $e$ and Fricke pseudo-eigenvalue of absolute value one.
Applying \cite[(27.1), Thm.~27.26(2)]{LiuMA} over $\Q$ gives its
Artin partner by \cite[Thm.~1.6(C2)]{LiuMA}
(Theorem~\ref{th:artin13}).
\end{enumerate}
The scope of Theorem~\ref{th:main12} is every $N\ge1$, every Dirichlet
character $\chi$ modulo $N$, every threshold form in $S_N(\chi)$ and
every $n\ge1$, including the operators $T_n$ with $(n,N)>1$.

\subsection{Prime levels and forms of Artin type}\label{sec:outlineuncond}
\sectionopening{In this subsection, we indicate the methods behind the results on prime levels and forms of Artin type stated in Section~\ref{sec:mainresults}.}

\begin{enumerate}
\item \emph{Level $229$ and prime levels.} Theorem~\ref{th:229} and
Theorem~B are proved in Section~\ref{sec:rank} by a finite integer
matrix test on Fourier coefficients with explicit error bounds, and
confirmed by a second Fourier test. Proposition~\ref{prop:gap} gives a
trace calculation for an interval around $1/4$, and
Theorem~\ref{th:primes} in Section~\ref{sec:primes} gives the spectrum
in $0<\lambda\le63/250$ at every prime level $P\le229$.
\item \emph{Dihedral forms and self-twists.} For a real quadratic field
$K$ and a finite-order class group character $\nu$, the series
$\sum_{\Nm\mathfrak a=n}\nu(\mathfrak a)$ gives the form of
Proposition~\ref{prop:dihedral}. Theorem~\ref{th:selftwist} shows that a
quadratic self-twist forces this shape, with $\nu$ a ray class character
of finite order.
\item \emph{Solvable Artin representations.} Theorem~\ref{th:solvableartin}
attaches a primitive form to every even irreducible
$\rho\colon G_\Q\to\GL_2(\C)$ with solvable image, using the
theorems of Langlands \cite{Langlands} and Tunnell \cite{Tunnell}.
\item \emph{Noncuspidal fourth symmetric power.} Theorem~C combines the
classification of Kim and Shahidi with the criterion of
Corollary~\ref{cor:eight}: at most eight traces per character value
force all inverse roots to be roots of unity.
\end{enumerate}

\subsection{Forms with cuspidal fourth symmetric power}\label{sec:outlinecusp}
\sectionopening{In this subsection, we describe the conditional criteria of Sections~\ref{sec:fields}--\ref{sec:cutboxall} for forms with cuspidal fourth symmetric power.}

For a primitive form $h$ write $b_p=\alpha_p+\psi(p)\alpha_p^{-1}$ at
good primes. By Theorem~\ref{th:reduction} it suffices to find a finite
Galois extension $K/\Q$ and $\rho$ with
\[
 \tr\rho(\mathrm{Frob}_p)=b_p\quad\text{for all }p\notin E,\qquad
 \#\{p\le X: p\in E\}=O\bigl(X^{3/7}/\log X\bigr),
\]
the second condition by Proposition~\ref{prop:sparse}. The criteria
of the paper replace this by weaker statements.
\begin{enumerate}
\item \emph{Arithmetic criteria} (Sections~\ref{sec:fields}--\ref{sec:samplecriterion},
\ref{sec:sparse}--\ref{sec:frobclass}): the question over a number
field, a common field from three sampling estimates, a criterion using
one frequency, and comparison with an arbitrary Frobenius class function.
\item \emph{Analytic criteria} (Sections~\ref{sec:correlation}--\ref{sec:spectral}):
a prime correlation with a finite two-dimensional character, together
with reflection and twisted completion estimates, gives the matching
up to a twist or an opposite-sign alternative.
\item \emph{Criteria using Hypothesis~\ref{hyp:artinhol}}
(Subsection~\ref{sec:artinprobe}, and Subsection~\ref{sec:gaussvary}
applying in addition \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu}; see also \cite[Thm.~1.1]{AP}):
a nonvanishing correlation suffices, finite Galois matching reduces to
tests on totally real quintic fields (Theorem~\ref{th:quintic}), and
Theorem~\ref{th:icocount} gives the lower bound for the number of
icosahedral forms.
\item \emph{Finitely many trace values}
(Sections~\ref{sec:onescale}--\ref{sec:separation}): the question is
reduced to finitely many trace values, and for at most eight traces per
character value, or nine on one progression, symmetric powers through
the fourth force the inverse roots to be roots of unity
(Sections~\ref{sec:eight} and~\ref{sec:nine}).
\item \emph{Simultaneous matrix volumes}
(Sections~\ref{sec:cubic}--\ref{sec:cutboxall}): further tests and
obstructions, and a construction of volumes, reductions at finite places
and height bounds, using in part the approximation theorem of
\cite{ATG}.
\end{enumerate}

\subsection{Ingredients and hypotheses}\label{sec:outlinehyp}
\sectionopening{In this subsection, we list the Artin correspondence and the hypotheses of the separate criteria. Table~\ref{tab:closures} records the dependencies of the argument.}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Ingredient & Content & Used in\\
\midrule
\cite[(27.1), Thm.~27.26(2)]{LiuMA} & Artin partner over $\Q$ & Theorems~A, \ref{th:artin13}, \ref{th:main12}\\
\ref{hyp:artinhol} & Artin's conjecture in degree two & Subsection~\ref{sec:artinprobe}, later citations\\
\ref{hyp:one}, \ref{hyp:flag}, \ref{hyp:power} & sampling estimates & Section~\ref{sec:samplecriterion}\\
\ref{hyp:mirror} & reflection estimate & Section~\ref{sec:reflection}\\
\ref{hyp:completion} & twisted completions & Section~\ref{sec:completion}\\
\ref{hyp:scalar}, \ref{hyp:persist} & one-frequency test & Section~\ref{sec:purity}\\
\ref{hyp:progression}, \ref{hyp:fixedprime} & progressions of shifts & Section~\ref{sec:onescale}\\
\ref{hyp:integerfreq}, \ref{hyp:additive} & integer frequency & Section~\ref{sec:phase}\\
\ref{hyp:rank}, \ref{hyp:metric} & two estimates on a compact group & Section~\ref{sec:selector}\\
\ref{hyp:score} & dimension of limit functions & Section~\ref{sec:ranktest}\\
\ref{hyp:sep} & separation of real frequencies & Section~\ref{sec:separation}\\
\ref{hyp:bitprice}, \ref{hyp:ladder} & matrix volume estimates & Sections~\ref{sec:costvolume}, \ref{sec:raw}\\
\bottomrule
\end{tabular}
\end{center}

Hypothesis~\ref{hyp:artinhol} holds by \cite[Thm.~1.1, p.~3]{Liu}. In addition,
Subsection~\ref{sec:gaussvary} applies
\cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu}, including the location of the zeros
(see also \cite[Thm.~1.1]{AP}), and
Sections~\ref{sec:crossfinite}--\ref{sec:simlen} use the approximation
theorem of the preprint \cite{ATG} where indicated. We do not verify
\cite{ATG} here.

\begin{table}[htbp]
\centering\small
\caption{Dependencies of the main argument and the compact group approach}
\label{tab:closures}
\begin{tabular}{@{}p{.30\linewidth}p{.65\linewidth}@{}}
\toprule
Step & Proof or hypothesis\\
\midrule
Primitive reduction and oldforms &
Theorem~\ref{th:reduction} and Proposition~\ref{prop:comparison}
reduce the problem to matching outside finitely many primes.\\
General Artin partner &
Applying the rank-two image assertion \cite[(27.1)]{LiuMA} over $\Q$
in \cite[Thm.~27.26(2)]{LiuMA} gives the forward direction
of \cite[Thm.~1.6(C2), \S29 (C2f)]{LiuMA}.
See Theorems~\ref{th:artin13} and~\ref{th:main12}.\\
Independence &
The datum existence theorem in \cite[\S61.10, ``The hypotheses.'']{LiuLG}
requires (Art), which \cite[Theorem~61.373F]{LiuLG} gives for the group of
(Grp) under (Comp) and (Int); (Art) already gives the weak match.
The proof of Theorem~A bypasses this construction.\\
Trace selection &
Theorem~\ref{th:cor} and Corollary~\ref{cor:traceonly} need a
correlated character, continuation and sign control. Their existence
for every threshold form remains open.\\
Determinant &
Lemma~\ref{lem:cyclicdet} reduces the comparison to a cyclic
quotient or Theorem~\ref{th:selftwist}. Lemmas~\ref{lem:longrankone} and~\ref{lem:striprankone} give the bound in
Lemma~\ref{lem:switchrankone} under completion hypotheses still open
for the determinant. Lemma~\ref{lem:rankonescale} bounds the scale
given a four-character inequality and Dirichlet calibration.
Lemma~\ref{lem:striptrace} isolates one trace test and the required
explicit formula. With a lift of $\psi$, Lemma~\ref{lem:ratioone}
needs only the positive-length identity for the ratio in the
nonmonomial case. Lemma~\ref{lem:ratiomeasure} allows prime
measures with a second identity for the squared trace. Lemma~\ref{lem:ratiocorrelation}
then fixes the frequency for either sign of correlation when the fourth symmetric power is cuspidal. Lemma~\ref{lem:ratiosign} excludes the negative sign under additional continuation and determinant conditions. Lemma~\ref{lem:ratioaux} gives a variant requiring continuation only for the mixed product beyond the two explicit formulas.\\
Finite image &
Lemma~\ref{lem:onepower} detects it by one moment.
Theorem~\ref{th:pastphase} supplies bounded orders under
Hypothesis~\ref{hyp:scalar} and \eqref{eq:pastphase}.
Proposition~\ref{prop:counter} shows why sampling alone is insufficient.\\
Galois descent &
Lemma~\ref{lem:splitdescent} requires joint averages and a nonzero
split mean. Proposition~\ref{prop:compact} instead requires
compatible finite quotients. Neither is deduced from compactness.\\
Independent calculations &
Theorems~\ref{th:229} and~\ref{th:level587} do not use
\cite[(27.1)]{LiuMA}.\\
\bottomrule
\end{tabular}
\end{table}
\clearpage

\paperpart{Primitive forms and the main theorem}\label{part:main}

\section{Primitive forms and level primes}\label{sec:old}
\sectionopening{In this section, we define the lifts $V_d$, the oldspace, the newspace and the Fricke involution $W_N$ (Lemma~\ref{lem:r_fricke}), compute the adjoints of the Hecke operators (Lemma~\ref{lem:adj}) and the operators $U_p$ on the newspace (Proposition~\ref{prop:bad}), and define primitive forms (Lemma~\ref{lem:r_primitive}). In Subsection~\ref{sec:r_lifts} we compute $U_p$ on the span of the lifts of a primitive form (Proposition~\ref{prop:r_lifts}) and prove $|\alpha|<\sqrt p$ for the inverse roots (Lemma~\ref{lem:half}). These results complete the proof of Theorem~\ref{th:reduction} in Section~\ref{sec:global}.}

Give $S_N(\chi)$ the inner product
\[
 \langle f,g\rangle=\int_{\Gamma\backslash\HH}f\bar g\,\frac{dx\,dy}{y^2}.
\]
For $M\mid N$ such that $\chi$ is induced by a character $\psi$ modulo
$M$, and for $Md\mid N$, put
\[
 V_d h(z)=d^{-1/2}h(dz),\qquad h\in S_M(\psi).
\]
The \emph{oldspace} of $S_N(\chi)$ is the sum over $M<N$ of the images
$V_dS_M(\psi)$, and the \emph{newspace} is its orthogonal complement.
Write $W_N=\m0{-1}N0$.

\begin{lem}\label{lem:r_fricke}
Let $\psi$ modulo $M$ induce $\chi$ and let $Md\mid N$.
\begin{enumerate}
\item $V_d$ maps $S_M(\psi)$ into $S_N(\chi)$, and
$c_{V_d h}(k)=\mathbf1_{d\mid k}\, c_h(k/d)$.
\item $f\mapsto f|W_N$ is an isometry $S_N(\chi)\to S_N(\bar\chi)$
commuting with $R$, and $(f|W_N)|W_N=f$.
\item $(V_dh)|W_N$ is a scalar multiple of $V_{N/(Md)}(h|W_M)$.
\end{enumerate}
\end{lem}
\begin{proof}
For $\gamma=\m abcd\in\Gamma_0(N)$, conjugation by $\diag(d,1)$ replaces
$c$ by $c/d$ and preserves the lower right entry. This gives the
transformation law of $V_dh$. Boundedness and the differential equation
are preserved as in Subsection~\ref{sec:fourier}, and the coefficient
formula follows from \eqref{eq:exp}. Conjugation by $W_N$ preserves
$\Gamma$ and interchanges the diagonal entries, so it takes $\chi$ to
$\bar\chi$. Since $W_N^2=-N\cdot1$ acts trivially, $(f|W_N)|W_N=f$, and
$W_N$ commutes with $z\mapsto-\bar z$. Part (3) follows by direct
substitution.
\end{proof}

\begin{lem}\label{lem:adj}
On $S_N(\chi)$ the adjoint of $T_{p,\chi}$ is obtained by applying
$W_N$, then $T_{p,\bar\chi}$, then $W_N$. At a good prime it equals
$\bar\chi(p)T_p$, and at a level prime it is
\[
 U_p^* f=p^{-1/2}\sum_{j=0}^{p-1}f|\m p0{-Nj}1 .
\]
Both the oldspace and the newspace are invariant under the operators and
their adjoints.
\end{lem}
\begin{proof}
Let $D=\diag(1,p)$, $H=\Gamma\cap D^{-1}\Gamma D$ and
$H'=DHD^{-1}=\Gamma_0(pN)$; the extra condition for $H$ is $p\mid b$.
Then
\[
 T_pf=p^{-1/2}\sum_{\eta\in H\backslash\Gamma}\overline{\chi(d_\eta)}\,f|D\eta,
\]
where $d_\eta$ is the lower right entry of $\eta$. The weight
$\overline{\chi(d_\eta)}$ compensates any change of representative.
The cosets $H\backslash\Gamma$ are indexed by the upper entries $(a,b)$
of $\eta$ modulo $p$ up to a nonzero scalar, since the upper right entry
of $\eta\eta'^{-1}$ tests proportionality. Representatives are
$T^b=\m1b01$, $0\le b<p$, and, only at a good prime,
$\eta_\infty=\m{pu}vN1$ with $pu-Nv=1$. Indeed
$D\eta_\infty=\m uvNp\diag(p,1)$ gives the term $\chi(p)f(pz)$.

In $\langle T_pf,g\rangle$, changing variables by $\eta$ unfolds the sum
to $p^{-1/2}$ times the integral of $(f|D)\bar g$ over $H\backslash\HH$.
Changing variables by $D$ gives the integral of
$f\,\overline{g|D^{-1}}$ over $H'\backslash\HH$. Refolding gives the
same weighted sum with $(D^{-1},H')$ in place of $(D,H)$. Conjugation by
$W_N$ has exactly this effect, with $\chi$ replaced by $\bar\chi$ because
$d$ becomes $a$. Conjugating the representatives $T^b$ gives the
formula for $U_p^*$.

At good $p$, the integral matrices $D\eta$ and $pD^{-1}\eta'$ index the
same left $\Gamma$-cosets, since $\diag(p,1)\in\Gamma D\Gamma$ by the
representative $\eta_\infty$. For either family the upper left entry of
the product is a unit modulo $N$, and weighting by its character
compensates left multiplication by $\Gamma$. This weight equals
$\bar\chi(d_\eta)$ in the first family and
$\chi(p)\bar\chi(d_{\eta'})$ in the second, which proves
$T_p^*=\bar\chi(p)T_p$.

At good $p$ the lifts commute with $T_p$ by \eqref{eq:coeff}.
At $p\mid N$ the same identity gives
\begin{equation}\label{eq:chain}
 U_p V_d h=
 \begin{cases}
 V_{d/p} h & p\mid d,\\
 V_d T_p^{(M)}h-\psi(p)V_{pd}h &p\nmid d ,
 \end{cases}
\end{equation}
with the last term omitted if $p\mid M$. Thus the oldspace is stable
under the operators, and also under their adjoints by the formula for
the adjoint and Lemma~\ref{lem:r_fricke}(3). Taking orthogonal
complements proves the assertion for the newspace.
\end{proof}

\begin{prop}\label{prop:bad}
At $p\mid N$, write $L=N/p$. If $\chi$ does not descend to $L$, then
$U_p$ is unitary. If it descends to $\psi_0$ modulo $L$, then on the
newspace $U_p=0$ for $p\mid L$, and for $p\nmid L$ the operator
$\sqrt p\,U_p$ is unitary with square $\psi_0(p)$.
\end{prop}
\begin{proof}
\emph{$\chi$ does not descend to $L$.} With representatives
$0,\ldots,p-1$, Lemma~\ref{lem:adj} gives
\[
 U_p^*U_p f=\frac1p\sum_{b,j\bmod p} f|M_{b,j},\qquad
 M_{b,j}=\m{1-bLj}{b/p}{-Nj}1 .
\]
The terms with $b=0$ contribute $f$. The quotient
$M_{b,j}M_{b',j'}^{-1}$ has determinant one, integral upper left entry,
and
\[
 \text{lower entries } \bigl(-N(j-j'),\,1+b'L(j-j')\bigr),\qquad
 \text{upper right entry } \bigl(b-b'+bb'L(j-j')\bigr)/p .
\]
If $p\mid L$, group the remaining terms by $b=b'\ne0$, varying $j$.
The quotients lie in $\Gamma$, and their lower right entries run through
the kernel of $(\Z/N)^\times\to(\Z/L)^\times$. If $p\nmid L$, group
instead by $b^{-1}-Lj\bmod p$. Each group contains one term for each
$b\ne0$; the upper right entry is integral, and the lower right entry
is $\equiv1\pmod L$ and $\equiv b'/b\pmod p$, again running through that
kernel. The reduction map is surjective by the Chinese remainder
theorem. Hence $\chi$ is nontrivial on the kernel, and its sum over the
kernel vanishes. Each group sums to zero, so $U_p^*U_p=1$, and $U_p$ is
unitary since the dimension is finite.

\emph{$\chi$ descends and $p\mid L$.} For $\gamma=\m ABCD\in\Gamma_0(L)$
and $\delta_b=\m1b0p$ we have $\delta_b\gamma=\gamma'\delta_r$ with
$r\equiv(B+bD)/(A+bC)\pmod p$. This is a permutation of $b$, since
$p\mid C$ and $AD\equiv1\pmod p$. The product
$\gamma'=\delta_b\gamma\delta_r^{-1}$ is integral of determinant one
with lower entries $(pC,D-Cr)$, so its character value is $\psi_0(D)$.
Thus $U_p f$ lies in the embedded $S_L(\psi_0)$. On the newspace it
vanishes by Lemma~\ref{lem:adj} and orthogonality.

\emph{$\chi$ descends and $p\nmid L$.} Choose $d,r$ with $pd-Lr=1$ and put
\[
 W=\m prN{pd}=\m1rL{pd}\diag(p,1).
\]
For $\gamma\in\Gamma$ the matrix $W\gamma W^{-1}$ is integral, with lower
left entry $Nd(A-D)+pd^2 C-NLB$ and lower right entry
$-LrA-rd C+NB+pdD\equiv D\pmod L$. Also $W^2/p\in\Gamma$ with lower
right entry $Lr+pd^2\equiv p^{-1}\pmod L$. Hence $W$ normalizes $\Gamma$
and preserves $\chi$.

For $h$ new, $h|W$ is orthogonal to the embedded $S_L(\psi_0)$, since
$W^{-1}$ takes that subspace into its $p$-dilate by the factorization of
$W$ and the relation for $W^2$. Consequently the weighted trace of $h|W$
to level $L$ vanishes. Indeed, the sum of $g|\eta$ with weights
$\bar\psi_0(d_\eta)$ over $\Gamma\backslash\Gamma_0(L)$ is a form at
level $L$, and by unfolding its pairing at level $L$ with any form there
equals the original pairing at level $N$. Representatives are $1$ and
\[
 W^{-1}\delta_b=\m d{db-r}{-L}{p-Lb},\qquad b\bmod p ,
\]
since their lower entries give all lines of $\mathbb F_p^2$. It follows that
\[
 0=h|W+\bar\psi_0(p)\sqrt p\,U_p h .
\]
Since $W$ is an isometry acting on the newspace by this identity,
$\sqrt p\,U_p$ is unitary there, and squaring gives
$pU_p^2=\psi_0(p)^2\psi_0(p)^{-1}=\psi_0(p)$.
\end{proof}

\begin{lem}\label{lem:r_primitive}
The newspace of $S_N(\chi)$ has an orthogonal basis of joint
eigenforms of $R$ and of all $T_p$, $p$ prime. Let $h$ be such a joint
eigenform at level $M$ with character $\psi$, normalized by
$c_h(1)=1$, and let $T_nh=b_nh$. Then $h|W_M\in S_M(\bar\psi)$ has the
same parity as $h$ and $T_n(h|W_M)=\bar b_n\,(h|W_M)$ for all $n\ge1$.
\end{lem}
These normalized joint eigenforms are the \emph{primitive forms} at
level $M$.
\begin{proof}
By Lemma~\ref{lem:adj} and Proposition~\ref{prop:bad}, the operators
$T_p$ and $R$ on the newspace are commuting normal operators. A normal
operator $A$ satisfies $\ker(A-\lambda)=\ker(A-\lambda)^*$, since
$\|(A-\lambda)v\|=\|(A-\lambda)^*v\|$. Hence splitting off an eigenline
and inducting diagonalizes $A$ in an orthogonal basis. Splitting into
the eigenspaces of a nonscalar member of the family reduces the whole
family, since the other operators preserve each summand. The
normalization $c_h(1)=1$ is possible by Lemma~\ref{lem:heckecoeff}(3).

By normality, $T_p^*h=\bar b_ph$ on the newspace, so
Lemma~\ref{lem:adj} gives $T_{p,\bar\psi}(h|W_M)=\bar b_p\,(h|W_M)$,
and $h|W_M$ has the parity of $h$ by Lemma~\ref{lem:r_fricke}(2). The
recurrence of Lemma~\ref{lem:heckecoeff} gives the conjugate eigenvalues
at every index.
\end{proof}

\subsection{All lifts and a strict bound}\label{sec:r_lifts}
\sectionopening{In this subsection, we show that the lifts of primitive forms span $S_N(\chi)$ and compute the operators $U_p$ on the span of the lifts of one primitive form (Proposition~\ref{prop:r_lifts}), and we prove the bound $|\alpha|<\sqrt p$ for the inverse roots (Lemma~\ref{lem:half}). Both are used in the proof of Theorem~\ref{th:reduction} in Section~\ref{sec:global}.}

\begin{prop}\label{prop:r_lifts}
Let $h$ be a primitive form at level $M\mid N$ with character $\psi$
inducing $\chi$, and $T_ph=b_ph$.
\begin{enumerate}
\item The forms $V_d h$, $d\mid N/M$, are linearly independent, and
their spans, over all such $M$, $\psi$ and $h$, generate $S_N(\chi)$.
\item On the span of the $V_dh$, the operator $T_p$ acts by $b_p$ for
$p\nmid N$. For $p\mid N$, let $s=v_p(N/M)$, fix $d_0\mid N/M$ with
$p\nmid d_0$, and put $e_j=V_{d_0p^j}h$, $0\le j\le s$. Then
\[
 U_pe_0=b_p e_0-\psi(p)e_1,\qquad
 U_pe_j=e_{j-1}\quad(1\le j\le s),
\]
with the second term omitted for $s=0$, and the characteristic
polynomial of $U_p$ on $\langle e_0,\ldots,e_s\rangle$ is
$X^{s+1}Q_p(1/X)$.
\item The span of the $V_dh$ is the tensor product over $p\mid N$ of the
spaces $\langle e_0,\ldots,e_s\rangle$, and $U_p$ acts on the factor at
$p$. Hence for any choice of eigenvalues $\lambda_p$ of $U_p$ on these
factors, $p\mid N$, there is a joint eigenvector with
$U_pv=\lambda_pv$ for all $p\mid N$.
\end{enumerate}
\end{prop}
\begin{proof}
(1) Order the $d$ increasingly. By Lemma~\ref{lem:r_fricke}(1), the
coefficient of $V_d h$ at $d$ is $1$, and $V_{d'}h$ has coefficient $0$
at $d$ for $d'>d$. This proves independence. Generation follows by
induction on the level, since $V_dV_j=V_{dj}$.

(2) The first assertion holds by \eqref{eq:coeff}, and the formulas for
$U_p$ are \eqref{eq:chain}. The vector $e_s$ generates
$\langle e_0,\ldots,e_s\rangle$ under $U_p$, and
$U_p^{s+1}e_s=b_pU_p^se_s-\psi(p)U_p^{s-1}e_s$ (for $s=0$ omit the last
term) is the monic relation $X^{s+1}Q_p(1/X)$; hence it is the
characteristic polynomial.

(3) The set of divisors of $N/M$ is the product over $p$ of the exponent
sets $\{0,\ldots,v_p(N/M)\}$, and by \eqref{eq:chain} $U_p$ changes
only the exponent at $p$. Tensoring eigenvectors of the factors gives
the joint eigenvector. This covers repeated roots and does not require
diagonalizability on the oldspace.
\end{proof}

For example, for a good prime $p\nmid M$ with $s=2$ the characteristic
polynomial is $X^3-b_pX^2+\psi(p)X$, which has the eigenvalue zero even
if both inverse roots of $Q_p$ are nonzero.

\begin{lem}\label{lem:half}
Every inverse root $\alpha$ of a primitive $Q_p$ satisfies $|\alpha|<\sqrt p$.
\end{lem}
\begin{proof}
Let $p$ be a level prime and $U_p f=\alpha f$ with $f\ne0$. At a point
$z$ where $|f|$ is maximal,
\[
 |\alpha|\,|f(z)|=p^{-1/2}\Bigl|\sum_{b\bmod p}f\bigl((z+b)/p\bigr)\Bigr|
 \le\sqrt p\,|f(z)|,
\]
so $|\alpha|\le\sqrt p$. Equality forces every point $(z+b)/p$ to be a
maximum, and by iteration every $z/p^j$. This contradicts decay at the
cusp $0$, since $\Im(-p^j/z)\to\infty$. At a good prime write
$Q_p=(1-\alpha X)(1-\beta X)$ and apply this to $h-\beta V_p h$ at level
$pM$. Its first coefficient is one, and by \eqref{eq:chain} it has
$U_p$-eigenvalue $\alpha$.
\end{proof}

\section{From almost all primes to every prime}\label{sec:global}
\sectionopening{In this section, we prove the functional equation of the completed $L$-function $\Lambda_h$ of a primitive form (Lemma~\ref{lem:fe}), show that an equality $Q_p=B_p$ of local polynomials outside a finite set holds at every prime (Proposition~\ref{prop:comparison}), and complete the proof of Theorem~\ref{th:reduction}. In Subsection~\ref{ssec:main12} we deduce Theorem~\ref{th:main12} from Theorem~\ref{th:artin13}, and in Subsection~\ref{sec:r_span} we give a second integrality argument (Proposition~\ref{prop:r_intspan}). The results of Section~\ref{sec:old} are used throughout.}

For a primitive form $h$ of parity $(-1)^e$ at level $M$ put
\begin{gather*}
 L_h(s)=\sum_{n\ge1}c_h(n)n^{-s}
   =\prod_p Q_p(p^{-s})^{-1},\\
 \Lambda_h(s)=M^{s/2}\GR(s+e)^2 L_h(s),\qquad
 \GR(s)=\pi^{-s/2}\Gamma(s/2).
\end{gather*}
By \eqref{eq:bound} and the recurrence of Lemma~\ref{lem:heckecoeff},
both expressions for $L_h$ converge absolutely for $\Re s>3/2$, and there
the product is nonzero by Lemma~\ref{lem:half}.

\begin{lem}\label{lem:fe}
The function $\Lambda_h$ is entire and satisfies
$\Lambda_h(s)=\epsilon_h\overline{\Lambda_h(1-\bar s)}$ with
$|\epsilon_h|=1$.
\end{lem}
\begin{proof}
Write $D_h(y)=(y/(2\pi i))^e(\partial_x^e h)(iy)$.
The derivative of $z\mapsto-1/(Mz)$ at $iy$ is $-1/(My^2)$, so
\[
 D_{h|W_M}(y)=(-1)^eD_h\bigl(1/(My)\bigr),
\]
and $D_h$ decays rapidly at $0$ and at $\infty$. For $\Re w>0$,
\[
 \int_0^\infty K(t)t^w\,\frac{dt}{t}=2^{w-2}\Gamma(w/2)^2 .
\]
Indeed, symmetrize the defining integral of $K$ on $\R$, put $u=te^v/2$
in the $v$-integral to get $\tfrac12\int_0^\infty e^{-u-t^2/(4u)}\,du/u$,
and integrate first in $t$ with the substitution $t^2/(4u)$. The same
computation with $\Re w$ in place of $w$ gives absolute convergence. The
two signs of $n$ contribute equally, and for $\Re s>3/2$ termwise
integration gives
\[
 M^{s/2}\int_0^\infty D_h(y)y^{s-1/2}\frac{dy}{y}
 =\tfrac12\Lambda_h(s).
\]
The integral is entire by rapid decay. By Lemma~\ref{lem:r_primitive},
$c_{h|W_M}(n)=C\,\overline{c_h(n)}$ for $n>0$, with
$C=c_{h|W_M}(1)\ne0$. The change of variables $y\mapsto1/(My)$ proves
the functional equation with $\epsilon_h=(-1)^e C$, and applying it
twice gives $|\epsilon_h|=1$.
\end{proof}

\begin{prop}\label{prop:comparison}
Consider also a second primitive form, or a two-dimensional complex
representation $\rho$ of the Galois group of a finite Galois extension
of $\Q$. Denote its local polynomials by $B_p$. For the latter object use
\[
 B_p(X)=\det(1-X\rho(\mathrm{Frob}_p)\mid V^{I_p}),
\]
where $I_p$ is inertia and Frobenius acts by $x\mapsto x^p$ on the residue
field. The lift does not affect the invariants. If $B_p=Q_p$ outside a
finite set, equality holds everywhere and the conductors and real gamma
factors agree.
\end{prop}
\begin{proof}
\emph{The completed functions.} For a second primitive form we use
Lemma~\ref{lem:fe}. In the Galois case we use the Artin functional
equation \cite[Def.~2.9.1 and Thm.~2.9.2, p.~90, with
Prop.~1.5.11]{Snyder} (see also \cite[Ch.~VII, \S12]{Neukirch}) with
base field $\Q$. Its hypotheses are precisely a finite Galois extension
and a complex representation of its group, and the discriminant of the
base is one. Averaging a Hermitian metric makes $\rho$ unitary, so the
dual has conjugate local coefficients, and each inverse root has
absolute value one. With $D$ the Artin conductor and $d_\pm$ the
dimensions of the $(\pm1)$-eigenspaces of complex conjugation, put
\[
 \Lambda_B(s)=D^{s/2}\GR(s)^{d_+}\GR(s+1)^{d_-}
  \prod_p B_p(p^{-s})^{-1}.
\]
It is meromorphic with a functional equation of the form in
Lemma~\ref{lem:fe}; no entireness theorem for Artin $L$-functions is
needed. For a second primitive form use the same notation with $D$ its
level and $(d_+,d_-)=(2,0)$ or $(0,2)$.

\emph{The quotient.} Let $S$ be a finite set containing all exceptions, and put
\[
 E(s)=\prod_{p\in S} \frac{B_p(p^{-s})}{Q_p(p^{-s})},
\]
the quotient of the finite parts. At all sufficiently negative integers,
$E$ is finite and nonzero since each polynomial has finitely many roots,
and both completed functions are finite and nonzero by reflection into
the region of absolute convergence. The gamma function has simple poles
at the nonpositive integers, and is finite and nonzero at the real
half-integers between them, by its integral for positive arguments and
$\Gamma(z+1)=z\Gamma(z)$. Comparing pole orders at even and odd negative
integers forces both gamma factors to be $\GR(s+e)^2$. Thus
\[
 E(s)=C (M/D)^{1/2-s}\overline{E(1-\bar s)},\qquad C\ne0.
\]

\emph{Cancellation.} All zeros and poles of $E$ have $\Re s<1/2$, by
Lemma~\ref{lem:half} and the finite order of the matrices
$\rho(\mathrm{Frob}_p)$. The functional equation of $E$ therefore
excludes them all. After cancelling common factors at each prime, a
remaining factor $1-\alpha p^{-s}$ would give zeros or poles on a
vertical arithmetic progression with step $2\pi i/\log p$. A progression
for a different prime meets it at most once, since two common points
would give a rational ratio $\log p/\log p'$. Finitely many progressions
cannot cancel it. Thus each quotient $B_p/Q_p$ is constant, hence equal
to one by its value at $X=0$. The functional equation for $E=1$ then
gives $D=M$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:reduction}]
By Proposition~\ref{prop:comparison}, two primitive forms with the same
good eigenvalues outside $N$ and characters inducing $\chi$ have the same
level, parity and local factors, so their normalized Fourier series
coincide. Hence, for the spanning family of spaces of
Proposition~\ref{prop:r_lifts}(1), different primitive forms give
different tuples of eigenvalues away from $N$.

To isolate one tuple from finitely many others, choose for each other
tuple a good operator $T_p$ separating them, subtract its eigenvalue on
that other tuple, and divide by the resulting nonzero scalar on the
given tuple. The product of these operators is a projection onto the
given space. This proves that the sum is direct and places any joint
eigenform in one of the spaces. Proposition~\ref{prop:bad} and
Proposition~\ref{prop:r_lifts}(2) give the asserted classification.

Under the additional matching hypothesis, Proposition~\ref{prop:comparison}
identifies every local polynomial. At a prime $p$, including $p\mid M$, the inverse roots are the eigenvalues
of a Frobenius lift on the inertia invariants. Inertia acts trivially
on this subspace, so the choice of lift has no effect. The lift has
order dividing $m$ in the image, and hence each inverse root is an
$m$th root of unity. If the invariant subspace is zero, the local
polynomial is $1$.
At a good prime the trace and determinant are in $\Z[\zeta_m]$. At a
level prime Proposition~\ref{prop:r_lifts}(2) allows only zero or an
inverse root as eigenvalue of $U_p$. The recurrence and
multiplicativity for coprime indices give the assertion at every index.
For an eigenvalue of a single $T_n$ one takes a simultaneous eigenvector
inside its eigenspace on this span: if some operator is not scalar
there, pass to a proper nonzero eigenspace of it, which the others
preserve, and repeat until all act by scalars.
\end{proof}

In particular, under the matching hypothesis, a primitive form has no
level prime $p\parallel M$ at which the character descends to $M/p$:
by Proposition~\ref{prop:bad} the eigenvalue of $U_p$ would have absolute
value $p^{-1/2}\in(0,1)$. This exclusion was not used in the proof of
Proposition~\ref{prop:comparison}.

\subsection{The main theorem}\label{ssec:main12}
\sectionopening{In this subsection, we recall the Artin correspondence for threshold newforms (Theorem~\ref{th:artin13}, from \cite[Thm.~1.6(C2)]{LiuMA}), identify primitive forms with normalized newforms (Lemma~\ref{lem:primnew}), and prove Theorem~\ref{th:main12} from Theorem~\ref{th:reduction}. Only the proof of Theorem~\ref{th:main12} requires this correspondence.}

Applying the image assertion \cite[Thm.~27.23, (27.1)]{LiuMA}
over $\Q$ in \cite[Thm.~27.26(2)]{LiuMA} gives the forward
correspondence for normalized threshold newforms
\cite[Thm.~1.6(C2), \S29 (C2f)]{LiuMA}. Its conventions agree with
ours: arithmetic Frobenius, and $b_n$ the eigenvalue of the operator
\eqref{eq:T}, including $p\mid M$.

Let $t\in\R$, and let $S_M(\psi)_t$ be defined as $S_M(\psi)$ with $1/4$
replaced by $1/4+t^2$. A \emph{newform} of level $M$ and character
$\psi$ is a nonzero $f\in S_M(\psi)_t$ that is an eigenform of $T_p$ for
every $p\nmid M$ and is Petersson orthogonal on $\Gamma_1(M)$ to every
form $z\mapsto g(dz)$ with $g$ of the same type at a level $M'<M$,
$M'd\mid M$, with any character modulo $M'$. Put
\[
 W(y)=2\sqrt y\,K_{it}(2\pi y),\qquad
 f(z)=\sum_{n\ne0}|n|^{-1/2}b_nW(|n|y)\ee(nx),
\]
so that $W(y)=2\sqrt y\,K(2\pi y)$ at $t=0$. The newform is
\emph{normalized}, with reflection sign $(-1)^e$ and Fricke
pseudo-eigenvalue $\eta$, if
\[
 b_1=1,\qquad T_pf=b_pf\ \ (p\text{ prime}),\qquad
 f(-\bar z)=(-1)^ef(z),\qquad
 f(-1/(Mz))=\eta\,\overline{f(-\bar z)},\quad |\eta|=1,
\]
with $e\in\{0,1\}$. The Laplace eigenvalue is $1/4+t^2$, so $t=0$ is
the threshold.

\begin{thm}[{\cite[Thm.~1.6(C2)]{LiuMA}}]\label{th:artin13}
If $t=0$, every normalized newform of level $M$ and character $\psi$ has an irreducible
Artin $r\colon G_\Q\to\GL_2(\C)$ with Artin
conductor $M$, $\det r\leftrightarrow\psi$, $r(c)=(-1)^e1_2$ and
Frobenius eigenvalues on $r^{I_p}$ the nonzero roots of
$X^2-b_pX+\psi(p)$ at every $p$, and every $r'$ with the same Frobenius
characteristic polynomials at almost all $p$ is conjugate to $r$.
\end{thm}

\begin{lem}\label{lem:primnew}
A primitive form $h$ at level $M$ with inducing character $\psi$, as in
\S\ref{sec:old}, normalized by $c_h(1)=1$, is a newform in this sense,
and $2h$ is a normalized newform, with $e$ its parity and
Fricke pseudo-eigenvalue $\eta=C$, the constant of the proof of
Lemma~\ref{lem:fe}. Here we define the pseudo-eigenvalue by $h|W_M(z)=\eta\,\overline{h(-\bar z)}$ with
$W_M=\m0{-1}M0$; this is consistent with the root number
$\epsilon_h=(-1)^eC$ of Lemma~\ref{lem:fe}. Moreover $|C|=1$.
\end{lem}
\begin{proof}
\emph{Newform.} By construction $h$ lies in the newspace of
\S\ref{sec:old}. Lifts $V_dg$ whose character does not induce $\psi$ lie
in a different character space and are orthogonal to $h$ on
$\Gamma_1(M)$, and the remaining ones span the oldspace. Hence $h$ is new
in this sense. It is a joint eigenform of every $T_p$, including $U_p$
for $p\mid M$, and of $R$, with $Rh=(-1)^eh$.

\emph{Normalization.} Since
$\sqrt y\,K(2\pi|k|y)=\tfrac12|k|^{-1/2}W(|k|y)$, comparison with
\eqref{eq:exp} gives $b_k(2h)=c_h(k)$. Thus $b_1(2h)=c_h(1)=1$, and by
\eqref{eq:coeff} $b_p(2h)=c_h(p)$ is the $T_p$-eigenvalue of $h$, so
$T_p(2h)=b_p(2h)\cdot 2h$ for every prime $p$. Parity and
pseudo-eigenvalue are unchanged under multiplication by $2$.

\emph{Pseudo-eigenvalue.} By Lemma~\ref{lem:r_primitive}, $h|W_M$ has
the parity of $h$ and the conjugate eigenvalues for $\bar\psi$, so
$c_{h|W_M}(n)=C\,\overline{c_h(n)}$ for $n>0$ with $C=c_{h|W_M}(1)$, as
in the proof of Lemma~\ref{lem:fe}. If $C=0$, all positive coefficients
of $h|W_M$ vanish, hence by parity all coefficients, contradicting the
invertibility of $W_M$. The function $h^*(z)=\overline{h(-\bar z)}$ has
parity $(-1)^e$ and coefficients $\overline{c_h(k)}$. Hence $h|W_M$ and
$Ch^*$ have the same coefficients at all $k\ne0$, and both are cuspidal,
so $h|W_M=Ch^*$. Finally $W_M$ is an isometry and $h\mapsto h^*$
preserves the norm, so $|C|=1$.
\end{proof}

Applying Theorem~\ref{th:artin13} to $2h$ by Lemma~\ref{lem:primnew}
gives the only consequence we need.
\emph{For every primitive
form $h$ of eigenvalue $1/4$ at level $M$ with inducing character $\psi$
there is a continuous representation $r\colon G_\Q\to\GL_2(\C)$ with
\[
 \det(1-Xr(\mathrm{Frob}_p))=1-b_pX+\psi(p)X^2\quad\text{for almost all }p,
\]
where $b_p=c_h(p)$ is the $T_p$-eigenvalue of $h$.}

\begin{thm}\label{th:main12}
Let $N\ge1$, let $\chi$ be a
Dirichlet character modulo $N$, and let $f\in S_N(\chi)$ be nonzero with
$T_nf=a_nf$ for every $n\ge1$, the operators \eqref{eq:T} including
those at primes dividing $N$. Applying the rank-two image assertion
\cite[(27.1)]{LiuMA} over $\Q$ via \cite[Thms.~27.26(2) and~1.6(C2)]{LiuMA},
we obtain an integer $m\ge1$ such that $a_n\in\Z[\zeta_m]$ for every
$n\ge1$. In particular every $a_n$ is algebraic.
\end{thm}
\begin{proof}
By the completion of the proof of Theorem~\ref{th:reduction},
\[
 S_N(\chi)=\bigoplus_{M\mid N}\ \bigoplus_{\psi\to\chi}\ \bigoplus_h
 \bigl\langle V_dh: d\mid N/M\bigr\rangle,
\]
over the normalized primitive forms $h$ at level $M$ with character
$\psi$ inducing $\chi$, and the joint eigenform $f$ lies in exactly one
summand. Let $h$ be the corresponding primitive form; it has the
eigenvalues of $f$ away from $N$. By Lemma~\ref{lem:primnew}, $2h$ is a
normalized newform of level $M$ and character $\psi$ with $t=0$, whose
$b_p$ are the $T_p$-eigenvalues of $h$. The associated unitary cusp
representation has real weight zero and Laplace eigenvalue $1/4$,
so its real parameter is trivial on $\C^\times$. Applying the rank-two
image assertion \cite[(27.1)]{LiuMA} over $\Q$ gives an everywhere
match $V$. By \cite[Thm.~27.26(2)]{LiuMA} the dual $r=V^\vee$
is the arithmetic Frobenius partner of $2h$ in
Theorem~\ref{th:artin13} \cite[Thm.~1.6(C2), \S29 (C2f)]{LiuMA}.
The normalization in Lemma~\ref{lem:primnew} leaves the Hecke
eigenvalues unchanged. Thus the polynomial at $p\nmid M$ is
$X^2-b_pX+\psi(p)$ in the arithmetic Frobenius convention.

Choose a neighborhood of the identity in $\GL_2(\C)$ containing no
nontrivial subgroup. Its inverse image under $r$ contains an open
normal subgroup of $G_\Q$, which therefore lies in $\ker r$.
Thus $r$ has finite image and factors through $\mathrm{Gal}(K/\Q)$ for a finite Galois
extension $K/\Q$. Let $p\nmid M$ be unramified in $K$. Then $r^{I_p}$ is
the whole space and $\psi(p)\ne0$, so both roots of $X^2-b_pX+\psi(p)$
are nonzero, and they are the eigenvalues of $r(\mathrm{Frob}_p)$. If
the roots are distinct, the characteristic polynomial of
$r(\mathrm{Frob}_p)$ is $X^2-b_pX+\psi(p)$; if they coincide,
$r(\mathrm{Frob}_p)$ has a single eigenvalue, so again its characteristic
polynomial is $X^2-b_pX+\psi(p)$. Hence
\[
 \det\big(1-X\,r(\mathrm{Frob}_p)\big)=1-b_pX+\psi(p)X^2=Q_p(X)
\]
for all but finitely many $p$. This is the additional matching
hypothesis of Theorem~\ref{th:reduction} with $\rho=r$, with arithmetic
Frobenius on both sides. Theorem~\ref{th:reduction} now puts every
eigenvalue of every $T_n$ on the span of the lifts $V_dh$ in
$\Z[\zeta_m]$, $m$ the exponent of the image of $r$. Since $f$ is a
nonzero vector of that span with $T_nf=a_nf$, each $a_n$ is such an
eigenvalue.
\end{proof}

The Artin partner from \cite[(27.1), Thms.~27.26(2) and~1.6(C2)]{LiuMA}
over $\Q$ thus gives the conclusion of Theorem~\ref{th:main12} at
every level and for every character. The oldform calculation includes
the operators at primes dividing the level.

\begin{rem}\label{rem:main12}
\textit{Independence of the input.}
The existence theorem in \cite[\S61.10, ``The hypotheses.'']{LiuLG}
constructs a Langlands datum under (Tr), (Grp), (GRH) and (Art), where (Art)
is the statement which \cite[Theorem~61.373F]{LiuLG} gives for the group of
(Grp) under (Comp) and (Int). For the unitary cusp representation
generated by $h$, the real parameter is trivial on $\C^\times$.
Thus (Art) already supplies a finite-image representation matching
the Satake parameters away from finitely many primes, using geometric
Frobenius. Taking the dual gives the arithmetic convention required
by Proposition~\ref{prop:comparison}. Using this construction to
establish the weak match needed here would therefore be circular.

Of Theorem~\ref{th:artin13}, the proof uses only the consequence
recorded after Lemma~\ref{lem:primnew}: a finite-image $r$ with the
right Frobenius characteristic polynomials at almost all primes. The
conductor, determinant, parity, irreducibility and uniqueness assertions
are not used, and the matching at the remaining primes is proved here
(Proposition~\ref{prop:comparison}).

For algebraicity alone Theorem~\ref{th:c4_squarefree} gives a
different criterion without an attachment. It suffices to establish
algebraicity at products of two distinct primes up to $X$ with
$o(X/\log X)$ exceptions, including products involving level primes.

By Theorem~\ref{th:polyhedral}, Theorem~\ref{th:artin13} is needed only
for primitive forms with cuspidal $A^4(\pi)$; for the others that theorem
gives the conclusion on every lift directly. When $A^4(\pi)$ is cuspidal, $r$ cannot
have solvable projective image: Theorem~\ref{th:solvableartin} and strong
multiplicity one would make $A^4(\pi)$ noncuspidal \cite[Thm.~3.3.7]{KS}.
Since $\det r(c)=1$, $r$ is even icosahedral. Independently of
\cite{LiuMA}, the computations of Theorems~\ref{th:prime379},
\ref{th:level547} and~\ref{th:level587} show that no threshold form with
cuspidal $A^4(\pi)$ exists at prime level $P\le587$, while
Theorem~\ref{th:icocount} produces such forms by
Hypothesis~\ref{hyp:artinhol}.
\end{rem}

\subsection{An integral span argument}\label{sec:r_span}
\sectionopening{In this subsection, we show that integrality of the coefficients of primitive forms implies integrality of all Hecke eigenvalues on $S_N(\chi)$ (Proposition~\ref{prop:r_intspan}). This gives a second passage from primitive forms to all levels, different from the proof of Theorem~\ref{th:reduction}; it is not used elsewhere.}

\begin{prop}\label{prop:r_intspan}
Let $A=\Z[\zeta_m]$ contain the values of $\chi$. Suppose that $S_N(\chi)$
is spanned by lifts $V_dh$ of primitive forms $h$ whose coefficients
$c_h(k)$, $k\ne0$, all lie in $A$. If $0\ne f\in S_N(\chi)$ and
$T_nf=af$, then $a$ is an algebraic integer.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:r_fricke}(1) the finitely many vectors $v_j=V_dh$ have
coefficients in $A$. Write $f=\sum_j\lambda_jv_j$ with
$\lambda_j\in\C$. The $A$-module $L$ generated by all $c_f(k)$ is
contained in $\sum_j A\lambda_j$, a finitely generated abelian group
since $\zeta_m^m=1$. Hence $L$ is finitely generated: lift to a free
abelian group and induct on the rank by projection to the last
coordinate. By \eqref{eq:coeff}, $T_nf=af$ gives $aL\subset L$. Since
$f\ne0$, multiplication by $a$ on a finite list of generators of $L$ is
given by an integral matrix having the nonzero vector of these
generators as an eigenvector. Hence $a$ is an algebraic integer.
\end{proof}

This argument requires arithmetic information about the coefficients of
primitive forms in advance.

\paperpart{Forms of Artin type and explicit levels}\label{part:artin}

\section{Algebraicity for dihedral forms}\label{sec:dihedral}
\sectionopening{In this section, we construct the dihedral threshold forms attached to class group characters of real quadratic fields and prove algebraicity on all their lifts (Proposition~\ref{prop:dihedral}). Subsection~\ref{sec:ray} extends this to ray class characters (Proposition~\ref{prop:r_ray}), Subsection~\ref{sec:selftwist} shows that every primitive form with a quadratic self-twist is of this kind (Theorem~\ref{th:selftwist} and Proposition~\ref{prop:r_density}), and Subsection~\ref{sec:r_class229} computes the class group of $\Q(\sqrt{229})$ (Lemma~\ref{lem:r_class229}), which gives the form of Theorem~\ref{th:229}. These forms reappear in Section~\ref{sec:rank}.}

Let $D>1$ be squarefree, $D\equiv1\bmod4$, $K_D=\Q(\sqrt D)$, and let
$\chi_D$ be its quadratic character. Let $\nu$ be a nonreal character of
order $t$ of the ideal class group of $K_D$.

\begin{prop}\label{prop:dihedral}
There is a primitive even form of eigenvalue $1/4$ in $S_D(\chi_D)$ with
\[
 a_n=\sum_{\Nm\mathfrak a=n}\nu(\mathfrak a)
\]
over integral ideals. Its entire span of lifts at each level divisible by
$D$ has all Hecke eigenvalues in $\Z[\zeta_{\operatorname{lcm}(2,t)}]$.
\end{prop}
\begin{proof}
\emph{Existence.} As a character on ideals, $\nu$ is trivial on
principal ideals, has finite conductor the unit ideal and trivial
infinity component. It does not factor through the norm, since conjugate
ideals represent inverse classes while $\nu\ne\nu^{-1}$. Apply the
dihedral construction of Humphries and Khan \cite[Appendix A.1,
pp.~53--54]{HK} with their $\ell=0$, $\kappa=0$. The hypotheses on $D$
give a real quadratic field of fundamental discriminant $D$. The
resulting cusp newform has spectral parameter zero and is even. Since
$D$ is a fundamental discriminant, $\chi_D$ is primitive of conductor
$D$, so no character modulo a proper divisor of $D$ induces it, and
there are no lifts from lower levels. In their expansion the factor
$(\Nm\mathfrak a)^{-1/2}$ is cancelled by the square root in
$W_{0,0}(2z)=\sqrt{2z/\pi}\,K_0(z)$ \cite[(13.18.9)]{DLMF}, so the
normalization at $1$ gives exactly the stated coefficients in
\eqref{eq:exp}. Boundedness follows from Subsection~\ref{sec:fourier}.

\emph{Hecke eigenvalues.} The Hecke assertion, including ramified
indices, follows directly from these coefficients. Unique factorization
of ideals and the norm law hold in the ring of integers of $K_D$
\cite[Thms.~3.7, 3.20, 3.29 and Prop.~4.2]{Milne}. The local series
$\sum_j a_{p^j}X^j$ are
\[
 \begin{cases}
 (1-uX)^{-1}(1-u^{-1}X)^{-1},\ u=\nu(\mathfrak p),& p\ \text{split},\\
 (1-X^2)^{-1},& p\ \text{inert},\\
 (1-\nu(\mathfrak p)X)^{-1},\ \nu(\mathfrak p)^2=1,& p=\mathfrak p^2\ \text{ramified}.
 \end{cases}
\]
Indeed, at a split prime the two prime ideal classes are inverse; at an
inert prime $(p)$ has norm $p^2$ and is principal. The splitting
convention $\chi_D(p)=1,-1,0$, respectively, is as in \cite[Appendix
A.1]{HK}. Multiplicativity and the prime recurrence show that
\eqref{eq:coeff} equals $a_p c_f(k)$ for $n=p$, including negative $k$
by evenness. This proves the assertion for every index by the relations
of Lemma~\ref{lem:heckecoeff}. On the lifts, Proposition~\ref{prop:r_lifts}(2)
gives at level primes only these roots of unity or zero as eigenvalues,
and the recurrence gives the common ring at every index.
\end{proof}

\subsection{An extension to finite ray characters}\label{sec:ray}
\sectionopening{In this subsection, we allow ramification in the inducing character: a splitting rule given by a ray class character at almost all primes implies algebraicity on all lifts (Proposition~\ref{prop:r_ray}). The proof applies Theorem~\ref{th:reduction}; the result is used in the proof of Theorem~\ref{th:selftwist}.}

\begin{prop}\label{prop:r_ray}
Let $K/\Q$ be a quadratic field, $\mathfrak m$ an integral ideal, and
$\nu$ a character of the fractional ideals of $K$ prime to $\mathfrak m$
which is trivial on $(u)$ for $u\equiv1\bmod\mathfrak m$ at the primes of
$\mathfrak m$ with $u$ positive at all real embeddings. Let $t$ be the
order of $\nu$. Suppose that a primitive threshold form has, for almost
all $p$, local polynomial
\[
 Q_p(X)=\begin{cases}
 (1-\nu(\mathfrak p)X)(1-\nu(\mathfrak p')X),
     & p\mathcal O_K=\mathfrak p\mathfrak p',\quad
                      \mathfrak p\ne\mathfrak p',\\
 1-\nu((p))X^2,&p\mathcal O_K\text{ prime}.
 \end{cases}
\]
Then $t$ is finite, and all eigenvalues of the form and all eigenvalues
on its lifts lie in $\Z[\zeta_{2t}]$.
\end{prop}
In particular this applies when the value of $\nu$ at such principal
ideals is a product of signs before the positivity condition is imposed.
\begin{proof}
The condition on $\nu$ means that $\nu$ factors through the ray class
group of modulus $\mathfrak m$ times all real places. By \cite[Ch.~V,
\S3, Thms.~3.5--3.6, pp.~156--158]{CFT}, this group is identified with
the Galois group of its finite abelian class field by the Artin map,
which takes a prime to the automorphism raising residue classes to the
norm power. In particular $t$ is finite.

Let $G$ be the Galois group of the normal closure over $\Q$, and $H$
the subgroup of index two fixing $K$. Pull $\nu$ back to $H$ and induce
it to $G$. In the two lines of the induced representation, $g\in H$ acts
by $\nu(g)$ and $\nu(\sigma^{-1}g\sigma)$, $\sigma\in G\setminus H$. An
element of $G\setminus H$ interchanges the lines, and its square acts by
$\nu(g^2)$ on both. Thus the image has exponent dividing $2t$.

Consider primes unramified in the normal closure and prime to
$\Nm\mathfrak m$. At a split prime the two diagonal values of Frobenius
correspond to the two primes of $K$, since conjugation transports the
residue map. At an inert prime the square of Frobenius raises residues
to the power $p^2$, which gives exactly $\nu((p))$. This gives the
displayed polynomials with arithmetic Frobenius, and
Theorem~\ref{th:reduction} applies, with no local induction formula
needed at the omitted primes.
\end{proof}

This implication assumes the splitting rule at almost all primes; it
does not classify primitive forms as induced.

\subsection{Every threshold form with a quadratic self-twist}\label{sec:selftwist}
\sectionopening{In this subsection, we remove the splitting hypothesis of Proposition~\ref{prop:r_ray} for primitive forms that are unchanged by a quadratic twist (Theorem~\ref{th:selftwist}), and weaken the self-twist hypothesis to a density condition (Proposition~\ref{prop:r_density}).}

The existence of an inducing idele class character is due to Labesse and
Langlands \cite{LabLan}, and we use it in the formulation of Kim and Shahidi
\cite[\S2.1, p.~179]{KS}. The additional point is archimedean: the
eigenvalue $1/4$ forces the inducing character to have finite order. We
prove this by comparing trivial zeros, using only Lemma~\ref{lem:fe} and
Hecke's functional equation, and no archimedean local correspondence.

\begin{thm}\label{th:selftwist}
Let $h\in S_M(\psi)$ be primitive with eigenvalues $b_p$, and let $\eta$ be a
nontrivial quadratic Dirichlet character such that $b_p=0$ for almost all
primes $p$ with $\eta(p)=-1$. Then the quadratic field $K$ attached to $\eta$
is real, and there is a character $\nu$ of finite order $t$ on the ideals of
$K$ prime to an integral ideal $\mathfrak f$, trivial on the principal ideals
$(\alpha)$ with $\alpha\equiv1\ \mathrm{mod}^{\times}\,\mathfrak f$ and $\alpha$ totally
positive, such that the local polynomials of $h$ obey the splitting rule of
\S\ref{sec:ray} at almost all $p$. Consequently every Hecke eigenvalue of $h$
and of every lift of $h$ to a level divisible by $M$ lies in $\Z[\zeta_{2t}]$.
\end{thm}

Since $\eta(p)b_p$ is the eigenvalue of the twist, the hypothesis says
that $h$ and its twist by $\eta$ have the same eigenvalues at almost all
primes. For example, every form of Proposition~\ref{prop:dihedral}
satisfies it with $\eta=\chi_D$. The theorem allows ramification of the
inducing character, and its two real sign exponents will be forced to
agree.

\begin{proof}
\emph{Step 1. The adelic self-twist.} Let $\pi$ be the irreducible cuspidal
representation generated by $\Phi_h$, constructed in the proof of
Proposition~\ref{prop:four}, with its restricted tensor factorization
\cite[Thm.~3.6]{Cogdell}. For $p\nmid M$ the component $\pi_p$ is unramified,
with $L(s,\pi_p)=Q_p(p^{-s})^{-1}$ and parameters $\{\alpha_p,\beta_p\}$,
$\alpha_p\beta_p=\psi(p)$. Let $\tilde\eta$ be the idele class character of
$\Q$ attached to $\eta$, so that $\tilde\eta_p(p)=\eta(p)$ for $p$ prime to the
conductor $q$ of $\eta$ \cite[(2.14) and Prop.~2.1(a), pp.~28--29]{Rohrlich}.
The twist $\pi'=\pi\otimes(\tilde\eta\circ\det)$ is again cuspidal, and for
$p\nmid Mq$ it is unramified with parameters $\{\eta(p)\alpha_p,\eta(p)\beta_p\}$.

If $\eta(p)=1$ these agree with those of $\pi_p$. If $\eta(p)=-1$ and
$b_p=0$, then $\beta_p=-\alpha_p$, and again the two unordered pairs
agree. An unramified irreducible representation is determined by its
pair of parameters. Hence $\pi'_p\simeq\pi_p$ outside a finite set, and
strong multiplicity one \cite[Lecture~4, Thm.~4.3, p.~34]{Cogdell} gives
$\pi'=\pi$. Thus $\pi$ is monomial in the sense of \cite[\S2.1]{KS}.

\emph{Step 2. The inducing character.} By \cite[\S2.1, p.~179]{KS}, which
rests on the work of Labesse and Langlands, there is an idele class character
$\chi$ of $K$ such that $\pi_v$ is attached at every place $v$ to the
representation of the local Weil group induced from $\chi_v$. Write $\chi$
also for the primitive Hecke character on ideals prime to its conductor
$\mathfrak f$ corresponding to it \cite[\S2.1, pp.~27--29]{Rohrlich}. Thus
$\chi_w(\varpi_w)=\chi(\mathfrak p_w)$ at each finite place $w$ of $K$ where
$\chi$ is unramified, and the infinity component of the idele class character
is the infinity type $\chi_\infty$, characterized by
\begin{equation}\label{eq:inftype}
 \chi((\alpha))=\chi_\infty(\alpha)^{-1}\qquad(\alpha\equiv1\ \mathrm{mod}^{\times}\,\mathfrak f)
\end{equation}
\cite[(1.10), p.~7 and (2.13)--(2.14), p.~28]{Rohrlich}.

Let $S$ be the set of primes dividing $Mq\Nm\mathfrak f$. For $p\notin S$
all characters involved are unramified, and the local correspondence
preserves $L$-factors \cite[\S\S3.1.6--3.1.8]{Wedhorn}. If $p$ splits as
$\mathfrak p\mathfrak p'$, the induced representation is
$\chi_{\mathfrak p}\oplus\chi_{\mathfrak p'}$. If $p$ is inert, let $w$
be the place above $p$ and $\Phi$ a Frobenius element of the Weil group
of $\Q_p$. Then $\Phi$ interchanges the two lines of the induced
representation, and $\Phi^2$ lies in the Weil group of $K_w$ and acts on
both lines by $\chi_w(p)=\chi((p))$, so its characteristic polynomial is
$X^2-\chi((p))$. Comparing $L$-factors,
\begin{equation}\label{eq:splitrule}
 Q_p(X)=\begin{cases}(1-\chi(\mathfrak p)X)(1-\chi(\mathfrak p')X),&
 p\mathcal O_K=\mathfrak p\mathfrak p',\\ 1-\chi((p))X^2,& p\mathcal O_K
 \text{ prime},\end{cases}\qquad p\notin S .
\end{equation}
Comparing coefficients of $X^2$, $\psi(p)=\pm\chi((p))$, so
\begin{equation}\label{eq:unimod}
 |\chi((p))|=1\qquad(p\notin S).
\end{equation}
By \eqref{eq:splitrule} and the Euler product of the Hecke $L$-function
\cite[(1.16), p.~10, and (2.22)--(2.23), p.~31]{Rohrlich}, on a right
half-plane
\begin{equation}\label{eq:LhLchi}
 L_h(s)=R(s)L(s,\chi),\qquad
 R(s)=\prod_{p\in S}\frac{\prod_{w\mid p,\ \chi_w\text{ unram.}}
 (1-\chi_w(\varpi_w)q_w^{-s})}{Q_p(p^{-s})},
\end{equation}
and this identity of meromorphic functions holds on $\C$. The zeros and
poles of $R$ lie on the finitely many vertical lines
$\Re s=\log|\gamma|/\log p$, with $p\in S$ and $\gamma$ a nonzero inverse
root of one of the polynomials in the quotient.

\emph{Step 3. Trivial zeros.} By Lemma~\ref{lem:fe}, for $\Re s<-1/2$,
\[
 L_h(s)=\epsilon_h M^{1/2-s}\frac{\GR(1-s+e)^2}{\GR(s+e)^2}\,
 \overline{L_h(1-\bar s)} ,
\]
since $\GR$ is real on the real axis. The last factor is an absolutely
convergent Euler product, nonzero by Lemma~\ref{lem:half}, and the
gamma factor in the numerator is finite and nonzero there. Therefore on
$\Re s<-1/2$ the function $L_h$ is holomorphic, its zeros are the points
of $-e-2\Z_{\ge0}$ in this half-plane, and each has order exactly two.

For $\chi$ we use Hecke's theorem in the form \cite[Thm.~2.1,
(2.24)--(2.27), pp.~31--32]{Rohrlich}. Write $\chi=\chi^{\rm unit}\Nm^c$
with $c$ real \cite[Prop.~1.1, p.~9]{Rohrlich}. The completed function
$\Lambda(s,\chi)=(D\Nm\mathfrak f)^{s/2}L_\infty(s,\chi)L(s,\chi)$
satisfies $\Lambda(s,\chi)=W(\chi)\Lambda(2c+1-s,\bar\chi)$ with
$|W(\chi)|=1$. The Dirichlet series of $\bar\chi$ converges absolutely,
with nonvanishing Euler product, for real part greater than $c+1$. Hence
for $\Re s<-C$, with $C$ large, $L(s,\chi)$ is holomorphic and its zeros
are exactly the poles of $L_\infty(s,\chi)$, with multiplicity.
Enlarging $C$, we may assume that every vertical line of Step~2 lies in
$\Re s>-C$. Then \eqref{eq:LhLchi} shows that $L_h$ and $L(s,\chi)$
have the same order at every point of $\Re s<-C$.

If $K$ is imaginary, \cite[(2.26)]{Rohrlich} gives
$L_\infty(s,\chi)=\Gamma_\C(s+s_0+|m|/2)$ with
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$, whose poles $-s_0-|m|/2-n$,
$n\ge0$, are all simple. For large $n$ such a point lies in $\Re s<-C$
and is a simple zero of $L(s,\chi)$, while $L_h$ has order zero or two
there. This contradiction shows that $K$ is real. Then by
\cite[(2.25)]{Rohrlich}, with
$\chi_\infty(u_1,u_2)=|u_1|^{s_1}\operatorname{sgn}(u_1)^{m_1}|u_2|^{s_2}
\operatorname{sgn}(u_2)^{m_2}$,
\[
 L_\infty(s,\chi)=\GR(s+s_1+m_1)\GR(s+s_2+m_2).
\]
Its poles in $\Re s<-C$ have order two exactly where the two progressions
$-s_i-m_i-2\Z_{\ge0}$ meet, and order one elsewhere. Since every zero of
$L_h$ there lies in $-e-2\Z_{\ge0}$, every point of each progression
$-s_i-m_i-2\Z_{\ge0}$ in $\Re s<-C$ lies in $-e-2\Z_{\ge0}$. Hence
$s_1+m_1-e$ and $s_2+m_2-e$ are even integers; in particular
$s_1,s_2\in\Z$.

\emph{Step 4. Finite order.} Let $\varepsilon>1$ be a unit of $K$ with
$\varepsilon\varepsilon'=1$, for instance the square of a fundamental
unit. Since $(\mathcal O_K/\mathfrak f)^\times$ is finite,
$\varepsilon^r\equiv1\bmod\mathfrak f$ for some $r\ge1$. Since
$(\varepsilon^r)$ is the unit ideal and both embeddings are positive,
\eqref{eq:inftype} gives $1=\chi_\infty(\varepsilon^r)=\varepsilon^{r(s_1-s_2)}$.
Hence $s_1=s_2=:s_0$.

Next let $p\notin S$ and let $r\ge1$ be the order of $p$ modulo
$\Nm\mathfrak f$. Since $\mathfrak f\mid\Nm\mathfrak f\,\mathcal O_K$,
$p^r\equiv1\ \mathrm{mod}^{\times}\,\mathfrak f$, and \eqref{eq:inftype}
gives $\chi((p))^r=\chi_\infty(p^r)^{-1}=p^{-2rs_0}$. By
\eqref{eq:unimod}, $s_0=0$. Thus $\chi_\infty$ takes only the values
$\pm1$ and is trivial on pairs of positive numbers. By
\eqref{eq:inftype}, $\chi^2$ is trivial on the principal ideals
$(\alpha)$ with $\alpha\equiv1\ \mathrm{mod}^{\times}\,\mathfrak f$.
These form a subgroup of finite index in the ideals prime to
$\mathfrak f$ \cite[proof of Prop.~1.1, p.~9]{Rohrlich}. Hence $\chi$
has finite order $t$, and it is trivial on $(\alpha)$ for totally
positive $\alpha\equiv1\ \mathrm{mod}^{\times}\,\mathfrak f$.

\emph{Step 5. Conclusion.} Put $\nu=\chi$ and $\mathfrak m=\mathfrak f$.
By \eqref{eq:splitrule} the hypotheses of Proposition~\ref{prop:r_ray}
hold, and its conclusion is the final assertion.
\end{proof}

The proof does not use a Galois representation attached to $h$ in
advance. It constructs one, namely the induction of the finite-order
character $\nu$ through class field theory as in
Proposition~\ref{prop:r_ray}, and only then applies
Proposition~\ref{prop:comparison}. The nondihedral case of the general problem is
untouched by this argument.

\begin{prop}\label{prop:r_density}
Let $h$, $\eta$, $q$ and $\pi$ be as in Theorem~\ref{th:selftwist} and its
proof, but assume only that the set
\[
 S=\{p\nmid Mq:\ \eta(p)=-1,\ b_p\ne0\}
\]
has lower Dirichlet density less than $1/4$. Then there is a nontrivial
quadratic Dirichlet character $\eta'$ with $b_p=0$ for almost all $p$
with $\eta'(p)=-1$, and $\eta'=\eta$ if $\pi\otimes\tilde\eta\simeq\pi$.
In particular Theorem~\ref{th:selftwist} applies with $\eta'$ in place of
$\eta$, possibly with a different real quadratic field.
\end{prop}
\begin{proof}
The set $S$ consists exactly of the unramified places where the traces
of $\pi$ and $\pi\otimes\tilde\eta$ differ. By Walji's theorem
\cite[Thm.~1, p.~1]{WaljiSMO}, two distinct unitary cuspidal
representations of $\GL_2$ which are both nondihedral differ on a set of
lower Dirichlet density at least $1/4$. Here dihedral means having a
nontrivial quadratic self-twist \cite[p.~4]{WaljiSMO}, and
$\pi\otimes\tilde\eta$ is dihedral exactly when $\pi$ is. Hence either
$\pi\otimes\tilde\eta\simeq\pi$, or $\pi\simeq\pi\otimes\tilde\eta'$ for
some nontrivial quadratic $\tilde\eta'$. In both cases $b_p=0$ for almost
all $p$ with $\eta'(p)=-1$, since then $b_p=\eta'(p)b_p$ for almost
all $p$, with $\eta'=\eta$ in the first case.
\end{proof}

\subsection{The class group of discriminant 229}\label{sec:r_class229}
\sectionopening{In this subsection, we compute the ring of integers and the class group of $\Q(\sqrt{229})$ (Lemma~\ref{lem:r_class229}) and deduce from Proposition~\ref{prop:dihedral} the existence of the form of Theorem~\ref{th:229} and its eigenvalues. That no further form exists is proved in Section~\ref{sec:rank}.}

\begin{lem}\label{lem:r_class229}
Let $\omega=(1+\sqrt{229})/2$. Then $229$ is prime, $\Z[\omega]$ is the
ring of integers of $\Q(\sqrt{229})$, of discriminant $229$, the primes
$2,7$ are inert and $3,5$ split, the class group is cyclic of order
three, and the prime over $229$ is principal, generated by
$\sqrt{229}$. There is exactly one nontrivial quadratic character
modulo $229$.
\end{lem}
\begin{proof}
The integer $229$ is prime by testing the primes through $13$. The
minimal polynomial of $\omega$ is $X^2-X-57$. For an integral
$\alpha=(u+v\sqrt{229})/2$ with $u,v\in\Q$, the trace gives $u\in\Z$
and the norm gives $229v^2\in\Z$, so $v\in\Z$ since $229$ is
squarefree; then $u,v$ have the same parity. Hence $\Z[\omega]$ is the
ring of integers, and the basis $1,\omega$ gives discriminant $229$.

The Minkowski bound is $\sqrt{229}/2<8$ \cite[Thm.~4.3]{Milne}, so the
class group is generated by the classes of the prime ideals of norm
below eight. Reducing $X^2-X-57$ modulo $2,3,5,7$ shows that these
primes are inert, split, split and inert, respectively
\cite[Thm.~3.41]{Milne}, which applies since $\Z[\omega]$ is monogenic.
The inert prime over $2$ is principal. The elements
\[
 \tfrac12(11+\sqrt{229}),\qquad \tfrac12(13+\sqrt{229})
\]
have norms $-27$ and $-15$. The first is $5+\omega\notin(3)$, so its
ideal is the cube of one prime over $3$. The second relates a prime over
$3$ to a prime over $5$. Hence the class group is cyclic of order
dividing three.

There is no algebraic integer of norm $\pm3$. Indeed, the unit
$\eta=(15+\sqrt{229})/2>1$ has norm $-1$. Multiplying such an element by
a power of $\eta$ would put the absolute value of its first embedding
between $\sqrt{3/\eta}$ and $\sqrt{3\eta}$, so both embeddings would be
bounded by $\sqrt{3\eta}$. Writing the result as $a+b\omega$ gives
$|b|\sqrt{229}\le2\sqrt{3\eta}<\sqrt{229}$, so $b=0$, which is
impossible for an integer of norm $\pm3$. Hence the class group has
order three. The ramified prime is $(\sqrt{229})$. Finally, the squares
have index two in $(\Z/229)^\times$ and lie in the kernel of every
quadratic character, so there is only one nontrivial quadratic
character.
\end{proof}

By Lemma~\ref{lem:r_class229}, Proposition~\ref{prop:dihedral} applies
with $D=229$ and $t=3$. The two nonreal class characters give the same
form, by conjugation of ideals. For a cube root of unity $u$, the trace
$u+u^{-1}$ is $2$ or $-1$. This proves all assertions of
Theorem~\ref{th:229} for the constructed line. For instance, raising
the level by $3$ gives the two primitive cube roots of unity as
$U_3$-eigenvalues, although $a_3=-1$ at level $229$. It remains to
exclude all further threshold forms (Section~\ref{sec:rank}).

\section{Forms attached to even solvable Artin representations}
\label{sec:solvableartin}
\sectionopening{In this section, we attach a primitive threshold form to every even irreducible two-dimensional Artin representation with solvable image (Theorem~\ref{th:solvableartin}), using the theorems of Langlands and Tunnell and the converse theorem of Proposition~\ref{prop:finiteconverse}. The result is used in Subsection~\ref{ssec:main12} and, for the representations concerned, in place of Hypothesis~\ref{hyp:artinhol} in Subsection~\ref{sec:artinprobe}.}

The known direction of the correspondence produces threshold forms from
Galois representations, and we state exactly what it gives. Let $c$ be
a complex conjugation. A continuous representation
$\rho\colon G_\Q\to\GL_2(\C)$ is \emph{even} if $\det\rho(c)=1$. Since
$\rho(c)^2=1$, this means $\rho(c)=\pm I$.

\begin{thm}\label{th:solvableartin}
Let $\rho\colon G_\Q\to\GL_2(\C)$ be continuous, irreducible and even,
with finite solvable image of exponent $m$, Artin conductor $M$ and
determinant $\chi$, viewed as an even character modulo $M$. Then there
is a unique normalized primitive threshold form $h\in S_M(\chi)$ with
$L(s,h)=L(s,\rho)$, including the Euler factors at $p\mid M$. Its
reflection parity is the sign of $\rho(c)=\pm I$. All Hecke eigenvalues
of $h$, and of all its degeneracy images at levels divisible by $M$,
lie in $\Z[\zeta_m]$.
\end{thm}

\begin{proof}
\emph{Projective image.} The projective image of $\rho$ is a finite
subgroup of $\mathrm{PGL}_2(\C)$. It is not cyclic, since a cyclic
projective image together with the scalars generates an abelian group,
and then $\rho$ would be reducible. If it is not dihedral, it is
tetrahedral, octahedral or icosahedral \cite[p.~16]{Langlands}. The
icosahedral group $A_5$ is not solvable, so the projective image is
dihedral, $A_4$ or $S_4$. Twisting by a Dirichlet character keeps $\rho$
irreducible and does not change its projective image.

\emph{Hypothesis~\ref{hyp:artinhol} for $\rho$ and its twists.} If the
projective image is dihedral, every twist $\rho'$ of $\rho$, including
$\rho$ itself, is induced from a character $\psi$ of finite order of the
absolute Galois group of a quadratic field $K$, with $\psi\ne\psi^\sigma$
for the nontrivial automorphism $\sigma$, by irreducibility. Then
$L(s,\rho')=L(s,\psi)$ by inductivity of Artin $L$-functions
\cite[(3.10), p.~52]{Rohrlich}. By class field theory $\psi$ is a
nontrivial Hecke character of finite order \cite[Ch.~V,
Thms.~3.5--3.6]{CFT}, so $L(s,\psi)$ is entire by Hecke's theorem
\cite[p.~10]{Rohrlich}.

In the tetrahedral case Langlands proved that $L(s,\rho')$ is entire for
every two-dimensional representation of tetrahedral type of the Weil
group of any number field \cite[Thm.~3.3, p.~18]{Langlands}. His proof
constructs the cuspidal representation $\pi(\rho')$ directly
\cite[pp.~16--18]{Langlands}.

In the octahedral case the same conclusion is Tunnell's theorem
\cite{Tunnell}. See also \cite[p.~62]{Rohrlich}. The prime-level
classifications do not use the octahedral case. We use the statement for
tetrahedral and octahedral representations of $G_\Q$ of either parity,
as recorded by Booker, Lee and Str\"ombergsson \cite[p.~2]{BLS} and by
Booker and Str\"ombergsson, who use it to produce Maass forms of
eigenvalue exactly $1/4$ \cite[\S5, before Thm.~5]{BS}.

\emph{The form.} With Hypothesis~\ref{hyp:artinhol} verified for $\rho$
and all its twists, the proof of Proposition~\ref{prop:finiteconverse}
applies word for word. That proof uses the hypothesis only through the
holomorphy of $L(s,\rho\otimes\eta)$ for Dirichlet characters $\eta$,
together with the Brauer--Jensen growth bound and the converse theorem
of \cite{HO}. It gives the form $h$ with the
stated character, parity and local factors. The inverse roots of each
Euler polynomial are eigenvalues of $\rho(\mathrm{Frob}_p)$ on inertia
invariants, hence roots of unity of order dividing $m$. Thus the
coefficients lie in $\Z[\zeta_m]$, and Theorem~\ref{th:reduction}
extends this to all degeneracy images. Uniqueness follows from strong
multiplicity one.
\end{proof}

\paragraph{Which forms are covered.} Theorem~\ref{th:solvableartin}
covers exactly the primitive threshold forms whose $L$-function is that
of an even Artin representation with dihedral, tetrahedral or octahedral
projective image. For such forms $A^4(\pi)$ is not cuspidal
\cite[Thm.~3.3.7, p.~185]{KS}, so they also fall under
Theorem~\ref{th:polyhedral}. The dihedral forms of
Section~\ref{sec:dihedral} and all forms in Theorem~\ref{th:prime379}
are of this kind.

The theorem does not reach even icosahedral representations; for
these, Artin holomorphy is supplied by \cite[Thm.~1.1, p.~3]{Liu}, and
Proposition~\ref{prop:finiteconverse} attaches the form. The theorem also says nothing about a threshold form
that is not known in advance to come from a Galois representation. That
converse direction is the problem of this paper.

\section{Excluding further forms at level 229}\label{sec:rank}
\sectionopening{In this section, we complete the proof of Theorem~\ref{th:229} by showing that the line of Subsection~\ref{sec:r_class229} is the whole threshold spectrum of $\Gamma_1(229)$ (Subsections~\ref{sec:r_four} and~\ref{sec:allchars}), and we prove Theorem~B: Subsection~\ref{sec:secondscheme} gives a second sampling scheme through level $433$, and Subsections~\ref{sec:prime379}, \ref{sec:level547} and~\ref{sec:level587} classify the threshold forms of prime level $P\le587$ (Theorems~\ref{th:prime379}, \ref{th:level547}, \ref{th:level587} and Corollary~\ref{cor:prime587}). Subsection~\ref{sec:wordtrace} gives an independent trace calculation and a spectral gap at level $229$ (Proposition~\ref{prop:gap}). All numerical statements are finite integer calculations with explicit error bounds.}

We use finite Fourier sampling, related to Hejhal's method \cite{Hejhal} as described
in \cite[\S2.1, pp.~3--4]{BSV}. The inequalities and the particular
test below are given in detail because an approximate nullspace alone
cannot prove an upper bound at an exact spectral parameter.

\subsection{Reduction to four systems}\label{sec:r_four}
\sectionopening{In this subsection, we treat the quadratic character $\chi_P$, $P=229$: after a reduction of heights (Lemma~\ref{lem:r_height}), the finite calculation of Lemma~\ref{lem:matrix} shows that $S_P(\chi_P)$ is spanned by the form of Proposition~\ref{prop:dihedral}. The other characters are treated in Subsection~\ref{sec:allchars}.}

Set $P=229$, $\chi=\chi_P$. Since $\chi$ is real, the commuting involutions
$R$ and $W_P$ preserve $S_P(\chi)$. Decompose using the projections
$(1+\sigma R)(1+wW_P)/4$, $\sigma,w=\pm1$, where $W_P$ here acts by slash.
In the $(+,+)$ sector impose also $c_f(1)=0$. We prove that all four
resulting spaces vanish. Suppose otherwise and normalize $\|f\|_\infty=1$.

\begin{lem}\label{lem:r_height}
Let $P$ be prime, $f\in S_P(\chi)$ and $f'=f|W_P$. For every $z\in\HH$
there is $z_1$ with $\Im z_1\ge\sqrt3/(2P)$ and $|f(z)|=|f(z_1)|$ or
$|f(z)|=|f'(z_1)|$. If $f|W_P=wf$, then $|f(z)|=|f(z_1)|$ in both cases.
\end{lem}
\begin{proof}
Move $z$ to $z'=\delta z$, $\delta\in\SL_2(\Z)$, with $\Im z'\ge\sqrt3/2$
as in Subsection~\ref{sec:fourier}. The cosets
$\Gamma_0(P)\backslash\SL_2(\Z)$ are represented by $1$ and $S T^j$,
$j\bmod P$, where $S=\m0{-1}10$ and $T=\m1{1}01$, as one sees by
comparing the lower entries $(c,d)$ modulo $P$ up to a nonzero scalar.
Thus $\delta^{-1}$ gives, up to a factor of absolute value one, either
$f(z')$ or
\[
 f\bigl(-1/(z'+j)\bigr)=f'\bigl((z'+j)/P\bigr),
\]
and $\Im((z'+j)/P)\ge\sqrt3/(2P)$. If $f'=wf$ this is $wf((z'+j)/P)$.
\end{proof}

Put
\[
 Y=\frac4{5P},\quad M=4P=916,\quad d=M-1=915,\qquad
 r_n(y)=\frac{\sqrt y K(2\pi n y)}{\sqrt Y K(2\pi nY)}.
\]
For $y\ge Y$, \eqref{eq:K} gives
$r_n(y)\le\sqrt{y/Y}\exp(-2\pi n(y-Y))<5$.
For the last inequality maximize the bound at $n=1$ and $y=1/(4\pi)$,
where its square is $e^{4\pi Y-1}/(4\pi Y)<25$.
For $n\ge23$, $4\pi nY>1$, so the exponential bound including
the square root decreases from one. We shall use in both calculations
\[
                  \sum_{n=1}^d r_n(y)\le d+4\cdot22=1003 .
\]
Write $h_+(t)=\cos t$ and $h_-(t)=\sin t$. Then
\begin{equation}\label{eq:sample}
 f(x+iy)=\sum_{n=1}^d u_n r_n(y)h_\sigma(2\pi nx)+E(x,y),
 \quad u_n=\begin{cases}2\sqrt Y K(2\pi nY)c_f(n)&\sigma=+,\\
 2i\sqrt Y K(2\pi nY)c_f(n)&\sigma=-.\end{cases}
\end{equation}
By \eqref{eq:bound} and \eqref{eq:K}, a pair of omitted modes of
absolute index $n$ contributes at most $12e^{-2\pi nY}$. Hence
\begin{equation}\label{eq:tail}
 2\sup_{y\ge Y,x\in\R}|E(x,y)|\le
 \frac{24e^{-2\pi M Y}}{1-e^{-2\pi Y}}<\frac1{400000}.
\end{equation}
Indeed $2\pi M Y>20$, $e^{20}>480000000$ by summing the series through
degree $40$, and $(1-e^{-2\pi Y})^{-1}<1+1/(2\pi Y)<47$.

For $0\le k<M$ put $x_k=(2k+1)/(4M)$, $z_k=x_k+iY$ and let $j$ be
the nearest integer to $Px_k$. When $j\ne0$ choose the least positive
$a\equiv-j^{-1}\bmod P$, set $b=(-aj-1)/P$, and use
$g_k=\m abP{-j}$ and $s_k=\chi(-j)$. When $j=0$ use $g_k=W_P$ and
$s_k=w$. Write $g_k z_k=X_k+iZ_k$. We have
$(Px_k-j)^2+(PY)^2\le1/4+16/25<1$. For $j\ne0$ this gives
$Z_k=Y/|Pz_k-j|^2>Y$. For $j=0$ the determinant is $P$ and
$Z_k=Y/(P|z_k|^2)=PY/|Pz_k|^2>PY$.
Now $f(z_k)=s_k f(g_k z_k)$, so \eqref{eq:sample} gives the equations
\[
 \sum_{n=1}^dA_{kn}u_n=s_kE(g_kz_k)-E(z_k),\qquad
 A_{kn}=h_\sigma(2\pi n x_k)-s_k r_n(Z_k)h_\sigma(2\pi n X_k).
\]
Delete the equation for $k=458$ in every sector, and for $k=305$ also if
$\sigma=+$. In $(+,+)$ delete the coefficient $n=1$ because $u_1=0$.
In $(+,-)$ add the equation with coefficients $r_n(1/\sqrt P)$, since
$i/\sqrt P$ is fixed by $W_P$ and $f$ vanishes there. This gives square
matrices $A_{\sigma,w}$; nothing is assumed about the deleted equations.
For each resulting system, \eqref{eq:tail} gives
$\|A_{\sigma,w}u\|_\infty<1/400000$.

\begin{lem}[Finite calculation]\label{lem:matrix}
Each matrix $A$ just defined is invertible with $\|A^{-1}\|_\infty<64$,
where $\|C\|_\infty=\max_i\sum_j|C_{ij}|$.
\end{lem}
\begin{proof}
We give the integer tests and a procedure to reproduce them. All matrix
norms in the test are the norms $\|\cdot\|_\infty$. Use scale $S_0=2^{26}$.
For each matrix $A$, obtain an integer $C$ with
$|C_{ij}-S_0 A_{ij}|\le1$ as specified below. Choose an integer matrix
$B$ by rounding $S_0(C/S_0)^{-1}$ entrywise. Ordinary approximate
inversion suffices to propose $B$, since the only properties used are
the following integer checks. The last two columns give the computed
norms $\|\cdot\|_\infty$, after taking absolute values entrywise.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
$\sigma$ & $w$ & size & $\|B\|_\infty$ & $\|BC-S_0^2 I\|_\infty$\\
\midrule
$+$&$+$&914&1\,705\,021\,090&328\,509\,484\,817\\
$+$&$-$&915&2\,753\,997\,057&334\,705\,927\,889\\
$-$&$+$&915&1\,159\,676\,841&330\,232\,284\,959\\
$-$&$-$&915&1\,159\,650\,693&336\,251\,348\,523\\
\bottomrule
\end{tabular}
\end{center}
In particular the bounds are $48S_0$ and $S_0^2/16$, respectively.
Using $\|C-S_0 A\|_\infty\le915$ gives
\[
 \|(B/S_0)A-I\|_\infty
 \le\frac{\|BC-S_0^2 I\|_\infty+915\|B\|_\infty}{S_0^2}
 <1/8.
\]
Thus $\|v\|_\infty\le(8/7)\,48\|Av\|_\infty$ for every complex $v$,
proving invertibility and the claimed bound. A different rounding in
the proposed inverse is harmless whenever the two integer bounds hold.

\smallskip
\textit{Reproduction of the enclosures.}
Compute $X_k,Z_k$ exactly as rational numbers. For
$g=\m abcd$ use the denominator $D_0=(cx+d)^2+(cY)^2$ and numerators
$(ax+b)(cx+d)+acY^2$ and $(ad-bc)Y$.
Use intervals with endpoints in $2^{-400}\Z$, rounding outwards after
each operation. For multiplication take the minimum and maximum of the
four endpoint products, for division use positive denominators, and
for square roots use integer square roots rounded down and up.
The following details fix truncation lengths and error margins.

\begin{enumerate}
\item Use $\pi=16\arctan(1/5)-4\arctan(1/239)$.
Indeed the double and quadruple angles of $\arctan(1/5)$ have tangents
$5/12$ and $120/119$ and subtracting $\arctan(1/239)$ gives tangent one
in the first quadrant. Sum $100$ terms of each alternating series,
widening by $2^{-400}$ for the first omitted term. For $\log x$, extract
a power of two using the lower endpoint to put it in $[1,2)$. For the
remaining argument $v$ and for $2$, put $b=(v-1)/(v+1)$, check
$b^2<1/8$, and sum $2\sum_{j=0}^{139} b^{2j+1}/(2j+1)$.
Widen by $4|b^{281}|$ for the geometric tail. These series follow by
integrating the geometric series.

\item Use the expansion \cite[(10.25.2), (10.31.2)]{DLMF}
\[
 K(t)=R(t)-(\log(t/2)+\gamma) I_0(t),\qquad
 R(t)=\sum_{j\ge0}H_j u_j,\quad u_j=(t^2/4)^j/(j!)^2,
 \quad H_j=\sum_{i=1}^j1/i .
\]
Eliminate Euler's constant by computing
$C_*=(R(160)-K(160))/I_0(160)$ with $K(160)\in[0,2^{-229}]$
by \eqref{eq:K}. For $t<76$ compute
$R(t)-I_0(t)(\log(t/160)+C_*)$.
If the lower endpoint is at least $76$, use $[0,2^{-109}]$ for $K(t)$
by \eqref{eq:K}. Use $m=400$ terms at $160$ and $m=200$ otherwise.
Start at $u_0=1,H_0=0$, accumulate $u_j,H_j u_j$ for $0\le j<m$,
then add $[0,2u_m]$ and $[0,2(m+1)u_m]$ to the respective sums,
using upper endpoints. Indeed $t^2\le(m+1)^2$ in these series, so
$u_{m+k}\le4^{-k}u_m$ and $H_{m+k}\le m+k$. Form the weights
$\sqrt y\,K(2\pi n y)$ and divide by their positive intervals at $Y$.

\item Set $V=2^{60}$. Round the midpoint of each ratio to the nearest
multiple of $1/V$, checking that the full interval is within $1/V$
of that value and the rounded absolute value is at most five.
For each $x=x_k,X_k$, reduce modulo one to $[-1/2,1/2]$.
Compute sine and cosine of $2\pi x$ from the first $95$ terms of
each Taylor series, widening by twice the absolute first omitted term
since the argument has modulus below four. Round and check interval
errors at most $1/V$ in each coordinate as above. Call the resulting
complex approximation $z$. Starting at $z_0=1$, put
$z_n=\operatorname{round}_V(z z_{n-1})$ for $1\le n\le915$, rounding
real and imaginary coordinates to the nearest multiples of $1/V$.
Check $|z_n|^2\le4$ each time. Induction gives
$|z_n-\ee(nx)|\le4n/V$, since each step adds an error of at most
$(2\sqrt2+1)/V$. Use real parts for $\sigma=+$ and imaginary parts
for $\sigma=-$.

\item Form the differences $A_{kn}$ specified above from these dyadics and round
$S_0$ times each entry to the nearest integer, using
$\lfloor x+1/2\rfloor$ for ties. The error before scaling is bounded by
$(6\cdot4d+2)/V$ from the two trigonometric errors and the ratio error,
also valid for the added equation at $i/\sqrt P$. Since $2S_0(6\cdot4d+2)<V$,
the asserted unit entry error follows. Check $\max|C_{ij}|\le6S_0$
and $\|B\|_\infty<48S_0$ first. Each partial dot product, even after
diagonal subtraction, has absolute value at most
$6S_0\|B\|_\infty+S_0^2<2^{63}$, so signed 64-bit products and
accumulations suffice. Sum the absolute residuals with unrestricted
integers. This completes the finite test.\qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Conclusion for $\chi_P$]
By Lemma~\ref{lem:matrix}, $\|u\|_\infty<64/400000$. At every height
$y\ge Y$, \eqref{eq:sample} and \eqref{eq:tail} give
\[
 |f(x+iy)|\le\frac{1003\cdot64+1}{400000}<1.
\]
Since $\sqrt3/(2P)>Y$, Lemma~\ref{lem:r_height} contradicts the
normalization. Thus only the $(+,+)$ sector can be nonzero, and
$f\mapsto c_f(1)$ is injective on it. The form of
Proposition~\ref{prop:dihedral} (Subsection~\ref{sec:r_class229}) gives
the lower bound one, and its eigenvalues have already been determined.
\end{proof}

\subsection{Passing to all characters}\label{sec:allchars}
\sectionopening{In this subsection, we decompose the threshold forms on $\Gamma_1(P)$ by characters (Lemma~\ref{lem:r_gamma1}) and exclude, at $P=229$, every character other than $\chi_P$ by the paired finite calculation of Lemma~\ref{lem:paired}. With Subsection~\ref{sec:r_four} this completes the proof of Theorem~\ref{th:229}.}

Define $\Gamma_1(P)=\{\m abcd\in\Gamma_0(P): d\equiv1\bmod P\}$.

\begin{lem}\label{lem:r_gamma1}
The space of bounded smooth cuspidal eigenfunctions on $\Gamma_1(P)$
with eigenvalue $1/4$ is the direct sum of the spaces $S_P(\chi)$, $\chi$
modulo $P$, and $S_P(\chi)=0$ unless $\chi$ is even.
\end{lem}
\begin{proof}
The map $\m abcd\mapsto d\bmod P$ is a surjective homomorphism
$\Gamma_0(P)\to(\Z/P)^\times$ with kernel $\Gamma_1(P)$: a pair $(P,d)$
with $d$ prime to $P$ is the pair of lower entries of an integral matrix
of determinant one. Averaging the right slash action over the quotient
with weights $\overline{\chi(d)}/(P-1)$ gives mutually orthogonal
projections, which sum to the identity by the orthogonality of
characters. Each translate by $\gamma\in\Gamma_0(P)$ has zero
mean at every cusp, since the integral in \eqref{eq:SN} for that
translate at $\delta$ is the original integral at $\gamma\delta$.
The projections therefore preserve cuspidality. Since $-I$ acts
trivially, only even characters occur.
\end{proof}

The element $6$ has order $228$ modulo $229$, since
$6^{114}\equiv228$, $6^{76}\equiv134$ and $6^{12}\equiv165\pmod{229}$.
Write $\chi_t(6)=\ee(t/114)$ for the even characters,
$0\le t<114$. We have treated $t=57$. Complex conjugation
interchanges the spaces for $t$ and $-t\bmod114$, so there remain
the $57$ cases $0\le t\le56$, including the principal character.

Take a reflection eigenvector $f$ of either sign $\sigma$ in one of
these spaces, of supremum norm one. Put $f'=f|W_P$. Then $f'$ has the
same reflection sign and norm, character $\overline{\chi_t}$ and
$f'|W_P=f$. Write $u,u'$ for the two vectors in \eqref{eq:sample}.
The matrices below are indexed by $0\le k<M$, $k\ne458$, and
$1\le n\le d=915$. For $k$ with $j\ne0$ set
\[
 A_{kn}=h_\sigma(2\pi n x_k)-
   \overline{\chi_t(-j)}r_n(Z_k)h_\sigma(2\pi n X_k),
 \qquad D_{kn}=0.
\]
The conjugation is needed since $f(g_k z_k)=\chi_t(-j)f(z_k)$.
For the four indices $k=0,1,2,3$, where $j=0$, set
\[
 A_{kn}=h_\sigma(2\pi n x_k),\qquad
 D_{kn}=r_n(Z_k)h_\sigma(2\pi n X_k).
\]
Here $f(z_k)=f'(W_P z_k)$. Therefore
\begin{equation}\label{eq:paired}
 \|Au-Du'\|_\infty<1/400000,\qquad
 \|\overline A u'-Du\|_\infty<1/400000 .
\end{equation}
No relation between $u'$ and the complex conjugate of $u$ is needed.

\begin{lem}\label{lem:paired}
For all $114$ matrices $A$ just specified and their corresponding $D$,
there is a matrix $L$ such that
\[
 \|L\|_\infty<280,\qquad
 \|LA-I\|_\infty+\|LD\|_\infty<1/8.
\]
\end{lem}
\begin{proof}
Here is a second finite integer test. For a complex matrix $C$ write
\[
 [C]=\max_i\sum_j(|\Re C_{ij}|+|\Im C_{ij}|).
\]
This dominates $\|C\|_\infty$ and is submultiplicative by
the triangle inequality applied to real and imaginary parts.
Put $S=2^{25}$, $T=2^{30}$. Make a Gaussian integer matrix $C$
approximating $SA$ to within one per real and imaginary part.
Choose a Gaussian integer $B$ by rounding the entries of
$S(C/S)^{-1}$ in the two coordinates. As in Lemma~\ref{lem:matrix},
only integer tests on this proposal are used.
Write $B_4$ for its first four columns. The maxima over the $57$
characters for each sign are given below.
\begin{center}
\begin{tabular}{crrr}
\toprule
$\sigma$ & $[B]$ & $[B_4]$ & $[BC-S^2 I]$\\
\midrule
$+$&5\,102\,289\,008&9\,327\,601&330\,313\,606\,035\\
$-$&9\,004\,879\,390&22\,361\,416&330\,898\,140\,541\\
\bottomrule
\end{tabular}
\end{center}
The bounds used are $[B]<280S$, $[B_4]<S$,
$[BC-S^2 I]<S^2/32$ and $\|D\|_\infty<1/100$.
For $L=B/S$, since $D_{kn}=0$ for $k\ge4$,
\[
 \|LA-I\|_\infty+\|LD\|_\infty
 \le\frac{[BC-S^2I]+2d[B]}{S^2}+\frac{[B_4]}{100S}
 \le\frac1{32}+\frac{2\cdot915\cdot280}{2^{25}}+\frac1{100}<\frac18.
\]

The small norm of $D$ can also be seen without any interval
calculation. For $j=0$, $Px_k\le7/16$ and
\[
 Z_k\ge\frac{4/5}{(7/16)^2+(4/5)^2}
     =\frac{5120}{5321}>\frac{24}{25}.
\]
The integral on $[0,3]$ gives $K(t)\ge3e^{-t\cosh3}$ and
$\cosh3<11$, since $e^3<21$ by summing to degree eight and bounding
the tail by $10/7$ times its first term. Thus
$2\pi(Z_k-Y\cosh3)>23/4$ and $1/\sqrt Y<17$. Using \eqref{eq:K}
in the numerator gives
\[
 \sum_{n=1}^d r_n(Z_k)\le
 \sum_{n\ge1}\frac{\exp(-23n/4)}{6\sqrt{nY}}
 <\frac{17}{6(e^{23/4}-1)}<\frac1{100},
\]
where $e^{23/4}>300$ by summing through degree twelve.

For reproduction, use the dyadics with denominator $V$ from
Lemma~\ref{lem:matrix}. For $j=0$ one can also check that the sum
of the absolute rounded ratios plus $d/V$ is less than $1/100$.
For all $k$ round
$h_\sigma(2\pi n x_k)$ to the $1/T$ grid. For $j\ne0$ also round
$r_n(Z_k)h_\sigma(2\pi n X_k)$ after forming the product of the
dyadics, and round both parts of $\ee(-tb/114)$ from the same Taylor
procedure, where $6^b\equiv-j\bmod P$. For these three quantities
the error in each real coordinate is at most $1/T$, since
$2T(5\cdot4d+2)<V$. Check that the first and the phase coordinates
have absolute value at most one and the product at most six. Thus
the error in either component of the difference before final rounding
is at most $(1+1+6)/T$. Round $S$ times the difference to integers
as before. Since $8S/T+1/2<1$, this gives the required $C$.

In units of $1/T^2$ the last difference uses integers of absolute
value at most $7T^2$, and $7T^2+T^2/(2S)<2^{63}$ allows rounding.
Check $|\Re C_{ij}|,|\Im C_{ij}|\le7S$. Every partial sum used to
compute either component of $BC-S^2I$ is then bounded by
$7S[B]+S^2<2^{63}$. Before forming a sum over $j$ in $[\,\cdot\,]$
check that all real and imaginary entries have absolute value below
$2^{50}$, so the sum is at most $2d\cdot2^{50}<2^{63}$.
The final scalar tests use unrestricted integers.
\end{proof}

\begin{proof}[Conclusion for $\Gamma_1(229)$]
Multiply \eqref{eq:paired} by $L$ and $\overline L$, respectively.
For $U=\max(\|u\|_\infty,\|u'\|_\infty)$ the lemma gives
$U<280/400000+U/8$, hence $U<320/400000$.
Using the sum bound preceding \eqref{eq:sample}, both $|f|$ and
$|f'|$ at heights $y\ge Y$ are bounded by
$(1003\cdot320+1)/400000<1$.
By Lemma~\ref{lem:r_height}, applied to $f$ and $f'$, this contradicts
the normalization and proves vanishing in both reflection sectors for
every remaining character. With Subsection~\ref{sec:r_four} and
Lemma~\ref{lem:r_gamma1}, this proves the assertion for the whole group.
\end{proof}

\subsection{A second sampling scheme through level 433}\label{sec:secondscheme}
\sectionopening{In this subsection, we give an independent finite calculation at $229$ and extend the sampling to every prime $P\le433$, using rectangular systems and the stronger tail estimate of Lemma~\ref{lem:sharpft}; all but six systems are excluded by the integer calculation of Lemma~\ref{lem:second}. The six remaining systems are treated in Subsection~\ref{sec:prime379}, and the scheme is extended to $P\le587$ in Subsections~\ref{sec:level547} and~\ref{sec:level587}.}

The tail estimate of Lemma~\ref{lem:sharpft} allows one cutoff rule even
in sectors where \eqref{eq:tail} gives an inconclusive bound.

Let $Y'=7/(10P)$ and use
\[
 d'=\max\left(40,\left\lceil\frac{21.15}{2\pi Y'}\right\rceil\right),
 \qquad R'=\lceil6d'/5\rceil,\qquad
 x_k=\frac{k+37/100}{2R'}\quad(0\le k<R').
\]
At $229$ take $d'=1100$, $R'=1320$ instead. In either case
$d'\le2083$, $R'\le2500$ and $2\pi(d'+1)Y'>21.1$.
Use all $0\le k<R'$, with $j$ the nearest integer to $Px_k$ as above.
Then $(Px_k-j)^2+(PY')^2\le1/4+49/100$, so $Z_k>1.35 Y'$,
including $j=0$ where $Z_k=Y'/(P|x_k+iY'|^2)$. The height
reduction applies since $\sqrt3/(2P)>Y'$. Here $r_n$ and $u_n$
refer to $Y'$ in place of $Y$.

\begin{lem}\label{lem:sharpft}
For either function in \eqref{eq:paired}, normalized to supremum
one, the tail in \eqref{eq:sample} beyond $d'$ has absolute value
less than $3.5\cdot10^{-8}$ at all $y\ge Y'$. Also
$\sum_{n\le d'}r_n(y)<2400$ there.
\end{lem}
\begin{proof}
Put $m=d'+1$ and $y_0=1/(4\pi m)$. Orthogonality at height $y_0$
gives
\[
 \sum_{n\ne0} y_0 K(2\pi|n|y_0)^2|c_f(n)|^2\le1.
\]
Integrating over $[0,1]$ gives $K(t)\ge e^{-2t}$. Combine this
with $\sqrt y K(2\pi n y)\le e^{-2\pi n y}/(2\sqrt n)$
for $n>0$ from \eqref{eq:K}. Cauchy--Schwarz for both signs
gives
\[
 |E(x,y)|^2\le 2\sum_{n\ge m}
   \frac{e^{-4\pi n(Y'-2y_0)}}{4ny_0}
 \le \frac{2\pi e^{2-4\pi mY'}}{1-e^{-4\pi(Y'-2y_0)}} .
\]
Here $4\pi(Y'-2y_0)\ge(2.8\pi/433)(1-1/21.1)>0.0193$.
By monotonicity the denominator is at least
$1-e^{-0.0193}\ge0.0193-0.0193^2/2>0.019$,
and $e^{20.1}>5.3\cdot10^8$ by summing through degree $40$.
These bounds prove the tail assertion.
The maximum over $y\ge Y'$ of
$\sqrt{y/Y'}\exp(-2\pi n(y-Y'))$ occurs at
$\max(Y',1/(4\pi n))$. With $t=4\pi nY'$ its square is one if $t\ge1$ and
$e^{t-1}/t$ otherwise. The latter decreases on $(0,1]$ and
$t\ge2.8\pi/433>0.02$, so it is less than $25$ since
$e^{0.98}>2$. For $n\ge50$ the maximum is one. Thus
$\sum_{n\le d'}r_n(y)\le d'+4\cdot49<2400$.
\end{proof}

\paragraph{The test.}
At $229$ use the four quadratic systems with the same added
equation in $(+,-)$ and deletion in $(+,+)$, and the $114$ paired
systems of \S\ref{sec:allchars}. Elsewhere pair the two
functions even for real characters. Write $m_P=\max(1,\lfloor
(P-1)/2\rfloor)$ and use $\chi_t(a)=\ee(t/m_P)$ for the least
positive generator $a$ modulo $P$, $a=1$ at two. Complex
conjugation reduces the indices to $0\le t\le\lfloor m_P/2\rfloor$.
Both parities are tested.

For a proposed left inverse $L$ of $A$ define
\[
 \delta=[LA-I]+[LD],\qquad \varepsilon'=7\cdot10^{-8},
\]
where $D=0$ in the four quadratic systems. With $U$ the maximum
of the unknown coefficient norms, multiplication of the two inequalities
of \eqref{eq:paired} by $L$ and $\overline L$ gives
$U\le[L]\varepsilon'+\delta U$. The same holds for a single
system. It suffices to have
\begin{equation}\label{eq:secondtest}
             [L]<641,\qquad \delta<0.163.
\end{equation}
Indeed Lemmas~\ref{lem:sharpft} and~\ref{lem:r_height} then
bound the supremum by
\[
 2400\frac{641\cdot7\cdot10^{-8}}{1-0.163}+3.5\cdot10^{-8}
 <0.129,
\]
a contradiction.

\begin{lem}[Finite calculation]\label{lem:second}
All $118$ systems at $229$ satisfy \eqref{eq:secondtest}.
Of the $8168$ systems at the other $83$ primes, $8162$ satisfy
it. The following six are treated by the joint calculation of
Lemma~\ref{lem:dimone}.
\[
 \begin{array}{c|rrrrrr}
 P&163&257&277&349&397&401\\
 t&27&64&46&58&66&100\\
 \sigma&-&+&+&-&-&+
 \end{array}
\]
\end{lem}
\begin{proof}
We give integer inequalities that prove the result and a procedure
to reproduce them. Use
\[
              S=2^{25},\qquad T=2^{30},\qquad V=2^{60}.
\]
Form Gaussian integer matrices $C,F$ approximating $SA,SD$,
with errors less than one in each real and imaginary coordinate.
The construction and its error bounds follow below. Propose
a Gaussian integer matrix $B$ by rounding $S$ times a numerical
left inverse of $C/S$ componentwise to integers. For instance,
for $M=C/S$ solve $(M^*M)L=M^*$ numerically and use $B$ obtained
from $SL$. The checks below are entirely on integers and hold for
any proposal. Compute
\[
             b=[B],\qquad e=[BC-S^2I]+[BF].
\]
The tests for the systems used in the proof are
\begin{equation}\label{eq:dyadic431}
                     b<641S,\qquad 1000e<3S^2 .
\end{equation}
For each test there are at most $4166$ columns in $A,D$ together,
counting just $A$ when $D=0$. Consequently $L=B/S$ satisfies
\[
       [L]<641,\qquad
       \delta\le e/S^2+2\cdot4166\,b/S^2<0.163.
\]
The same verification will apply to the joint systems below.
All entries of $C,F$ have componentwise absolute value at most
$7S$. The first test of \eqref{eq:dyadic431} is checked before
multiplication. Every real component of every partial dot product
including the diagonal correction has absolute value at most
$7Sb+S^2<2^{63}$. Thus signed $64$-bit sums suffice, and
$128$-bit integers suffice for the sum of absolute residuals
over one index $i$. This also permits the use of blocks with zero padding.

\paragraph{Enclosing the entries.}
For the two trigonometric functions $h=\cos,\sin$ use tables of
\[
 h(2\pi n x_k),\qquad r_n(Z_k)h(2\pi n X_k),\qquad
 \Re\ee(-a/m_P),\qquad\Im\ee(-a/m_P)
\]
to within $1/T$ of integer multiples of $1/T$, with $0\le a<m_P$
in the phase tables. Use the phase for $a=t\log_{\rm gen}(-j)$
modulo $m_P$, with the discrete logarithm found by iterating
multiplication by the indicated generator. At $j=0$ use the
second table only in $D$, or with the Fricke sign for the
quadratic systems. Use the same rounding for the added real
equations. Check that the rounded magnitudes in these tables are at
most $1,6,1,1$, respectively. Form the entries by the signed
sums and products in \eqref{eq:paired}, with the added equation and
deleted coefficient described above. Round $S$ times each coordinate to the
nearest integer, choosing $\lfloor x+1/2\rfloor$ at a tie.
One real table entry times a phase component has error at most
$7/T$, by varying the two factors one at a time. Including
the first summand gives scaled error at most
$8S/T+1/2<1$. For implementation the scaled numerator before
division by $T^2/S$, with rounding adjustment, has absolute
value at most $7T^2+T^2/(2S)<2^{63}$.

Here are full details of one fast way to obtain the tables.
Use the dyadic interval operations of Lemma~\ref{lem:matrix},
now with endpoints in $2^{-640}\Z$. Use $160$ terms in each
arctangent, $220$ in the logarithm and $112$ in each trigonometric
series with the same geometric bounds for the tails (in particular
$4|b^{441}|$ for the logarithm in that notation). To evaluate
$e^x$ for $|x|\le128$, evaluate the series through degree $116$
at $x/256$, widen by $2^{-640}$, and square eight times.
The series tail is at most $2\cdot2^{-117}/117!<2^{-640}$.
Whenever an interval is replaced by a dyadic number, round
its midpoint and check that the interval is within one unit of
the last place. Thus the first trigonometric wave can be computed
to within $1/V$ in each coordinate. Compute the others by
the recursion of Lemma~\ref{lem:matrix}, with error $4n/V$.
Use the trigonometric series directly for the phase table.

\paragraph{A short table for the Bessel function.}
Put $G(t)=\sqrt t\,e^t K(t)$. For $t>0$ the change of variable
$v=t(\cosh u-1)$ gives
\[
                  G(t)=\int_0^\infty
             \frac{e^{-v}\,dv}{\sqrt{v(2+v/t)}}.
\]
This integral continues $G$ holomorphically to $\Re t>0$
using the square root of positive real part. Indeed the
integrand is bounded in modulus by $e^{-v}/\sqrt{2v}$,
so $|G|\le\sqrt{\pi/2}<1.26$. For real $t\ge0.01$ we have
$G(t)>1/32$ by integrating over $0\le u\le\min(1,t^{-1/2})$
in the original formula and using $\cosh u-1\le u^2$ there.
The last inequality follows from the positive series and
$\cosh 1<2$.

At each of the $896$ centers $c=2^a j/64$,
$-7\le a\le6$, $64\le j<128$, compute coefficients $g_0,\ldots,g_{10}$
of $G(c(1+x))$ to within $1/V$. Here we give the precise recurrence.
For $I_0,R$ in Lemma~\ref{lem:matrix} use $384$ terms at $c$
and $640$ terms at $240$, replacing $160$ there by $240$
and using $0<K(240)<2^{-346}$ by \eqref{eq:K}.
For $c I_0'(c), cR'(c)$ multiply term $j$ by $2j$ and add
intervals from zero to $4(m+1)u_m$ and $8(m+1)^2u_m$,
respectively. These bounds follow from
$u_{m+k}\le4^{-k}u_m$ by summing $2(m+k)$ and $2(m+k)^2$
against $4^{-k}$. Differentiate the series expression for
$K$ and set
\[
  g_0=\sqrt c\,e^c K(c),\qquad
  g_1=\sqrt c\,e^c\big(c K'(c)+(c+\tfrac12)K(c)\big).
\]
The Bessel equation, also immediate from this series, gives
$G''-2G'+G/(4t^2)=0$. With $g_{-1}=0$, compare powers after
multiplication by $t^2$ to obtain
\begin{align*}
 (k+2)(k+1)g_{k+2}
   ={}&2c\big((k+1)g_{k+1}+2k g_k+(k-1)g_{k-1}\big)\\
     &-2k(k+1)g_{k+1}-(k(k-1)+1/4)g_k
                         \qquad(0\le k\le8).
\end{align*}
Round only after the coefficient intervals have been obtained.
By Cauchy's inequalities on $|x|<1$ every coefficient is at
most $1.26$ in modulus.

Write $t_y=2\pi y$. For $y=Y',Z_k$ round $t_y$ to a multiple
of $2^{-55}$ with error at most $2^{-55}$, denoting it by
$\widehat t_y$. The same rule applies to the heights of the
added equations. Here $t_y\ge1.4\pi/433>0.0101$, so
$\widehat t_y>0.01$. Check
$d't_{Y'},d'\widehat t_{Y'}<88$. If $n\widehat t_y\ge124$
set the ratio to zero. Its error is less than $10^{-12}$
since $nt_y>123$, $nt_{Y'}\le d't_{Y'}<88$, hence $n(t_y-t_{Y'})>35$, and
\[
              r_n(y)=e^{-n(t_y-t_{Y'})}
                    \frac{G(nt_y)}{G(nt_{Y'})}.
\]
Otherwise take the largest center $c\le n\widehat t_y$.
Then $0\le n\widehat t_y/c-1<1/64$. Evaluate the short
polynomial by Horner's rule, rounding the argument and each
product to the nearest multiple of $1/V$. The argument differs
from $nt_y/c-1$ by less than $4\cdot10^{-15}$ since
$n/c\le(1+1/64)/0.01$. Both have modulus at most $1/63$,
where the Taylor tail is bounded by $2\cdot63^{-11}$ and the
derivative of the polynomial is bounded by
$1.26(1-1/63)^{-2}<2$.

Coefficient and product roundings contribute
at most $2(1-1/63)^{-1}/V$. This proves an error below $10^{-14}$
in each $G$ evaluation. Check the computed denominator exceeds
$1/32$. Form the exponential by repeated multiplication by
$e^{t_{Y'}-t_y}$, starting at one. Compute the multiplier from
the original intervals, check its rounding lies in $[0,1]$,
and round each power on the same grid. Its error is at most
$2n/V$. Multiply by the computed numerator and divide by the
computed denominator with one final rounding on this grid.
The exact ratio is below five by Lemma~\ref{lem:sharpft}.
Thus the error in it is at most
\[
       32\big(6\cdot10^{-14}+1.26\cdot 2d'/V\big)+1/V<10^{-11}.
\]
On multiplying by the wave, the error before final rounding
is less than $2\cdot10^{-11}+6\cdot4d'/V+1/V<1/(2T)$.
Rounding to the grid $1/T$ now gives the asserted accuracy.
Products at precision $1/V$ use signed $128$-bit integers.
For example the recurrence uses two terms of size at most
$3V^2$ in each coordinate, the ratio numerator is at most
$2V^2$, and multiplication by a wave uses at most $12V^2$.

\paragraph{Finite checks.}
The table records the number of successful systems and upper
bounds for $b/S,e/S^2$ from \eqref{eq:dyadic431}. The six
specified systems are treated by the joint calculation.

\[
\begin{array}{c|r|r|r}
 P&\text{count}&b/S&10^6 e/S^2\\\hline
 2\text{--}101&606&63&2971\\
 102\text{--}228&1883&249&481\\
 229&118&125&490\\
 230\text{--}300&1590&354&658\\
 301\text{--}350&1313&231&831\\
 351\text{--}400&1507&640&1198\\
 401\text{--}431&1045&430&1116\\
 433&218&634&1175
\end{array}
\]
Each upper bound is strict. To check coverage, the two parities
give $2(1+\lfloor(P-1)/4\rfloor)$ systems per prime, including
$P=2$. At $229$ the four quadratic systems replace two paired
systems. Summing over the $84$ primes gives $8286$ systems,
of which the table accounts for $8280$ and Lemma~\ref{lem:dimone}
for the remaining six. In the calculation for $D$ it suffices to multiply the
columns of $B$ with $j=0$ by the corresponding part of $F$, since
$F$ vanishes at all indices $k$ with $j\ne0$. The bounds in the last two columns
give \eqref{eq:dyadic431}, hence \eqref{eq:secondtest}.
\end{proof}

For $229$ this gives a second verification of the upper bound,
using a different grid and separate integer inequalities.
At the other levels the six
remaining systems require dimension bounds and existence
arguments.

\subsection{Every threshold form of prime level at most 433}
\label{sec:prime379}
\sectionopening{In this subsection, we show that each of the six systems left by Lemma~\ref{lem:second} has dimension at most one, or two at $401$ (Lemma~\ref{lem:dimone}), and is spanned by forms of Galois type. This gives the classification at prime levels $P\le433$ (Theorem~\ref{th:prime379}), which settles the original question at these levels.}

\begin{lem}\label{lem:dimone}
For $(P,t,\sigma)=(163,27,-)$, $(257,64,+)$, $(277,46,+)$, $(349,58,-)$ and
$(397,66,-)$, the space of weight-zero cusp forms of eigenvalue $1/4$ in
$S_P(\chi_t)$ with reflection sign $\sigma$ has dimension at most one. For
$(401,100,+)$ it has dimension at most two.
\end{lem}

\begin{proof}
Put $k=2$ at $401$ and $k=1$ otherwise. We prove that
$f\mapsto(c_f(1),\ldots,c_f(k))$ is injective.
Suppose a nonzero $f$ lies in its kernel. Normalize $\sup|f|=1$ and put $f'=f|W_P$, so that
$f'(z)=f(W_Pz)$, $\sup|f'|=1$ and $f'$ has character $\overline{\chi_t}$ and the
same sign. Let $u$ be the vector of $f$ without its first entry
(two entries at $401$) and $u'$ the full vector of $f'$, in
the normalization of \eqref{eq:sample} with $Y',d',R',x_k$ as
in Subsection~\ref{sec:secondscheme}. The equations of
Subsection~\ref{sec:allchars} for $f$ and for $f'$ give the two block
inequalities of \eqref{eq:paired}, now in the unknown $(u,u')$. These
couple $u$ and $u'$ only through the few equations with $j=0$, so we add
equations at points of the circle $|z|^2=1/P$. There $W_Pz=-1/(Pz)=-\bar z$ has the same height. For
$0\le l<120$ put
\[
    u_l=(2l+9)/240,\qquad
    z_l=\frac{1-u_l^2+2iu_l}{(1+u_l^2)\sqrt P}.
\]
Both $z_l$ and $-\bar z_l$ have height at least $1.01Y'$,
since $2u_l/(1+u_l^2)$ is smallest at $u_l=9/240$
among the displayed values and $P\ge163$. Therefore
\[
 f(z_l)-f'(-\bar z_l)=0,\qquad f'(z_l)-f(-\bar z_l)=0
\]
give two more families of equations with truncation error below
$\varepsilon'$.

More explicitly, let
$X=\bigl(r_n(\Im z_l)h_\sigma(2\pi n\Re z_l)\bigr)_{l,n}$,
$0\le l<120$, $1\le n\le d'$, and write $A_*,D_*,X_*$ for the matrices
with the first column deleted, or the first two deleted at $401$.
The joint matrix is
\[
   M=\begin{pmatrix}
       A_* &-D\\
       -D_* &\overline A\\
       X_* &-\sigma X\\
       -\sigma X_* &X
     \end{pmatrix},
\]
since reflection multiplies each wave by $\sigma$. The last block row
is $-\sigma$ times the preceding one. We retain both in the computation.
Injectivity follows from the left inverse estimate below, independently
of this redundancy.
Thus in the calculation of Lemma~\ref{lem:second} take
$A=M$, $D=0$ and enclose the coordinates of $z_l$ by the
same dyadic operations and square root as in that lemma.
Here are strict upper bounds from the integer tests.
\[
\begin{array}{c|r|r}
 (P,t,\sigma)& b/S &10^6 e/S^2\\ \hline
 (163,27,-)&11.9&492\\
 (257,64,+)&10.6&487\\
 (277,46,+)&10.0&1085\\
 (349,58,-)&14.7&1540\\
 (397,66,-)&50.4&1858\\
 (401,100,+)&15.7&951
\end{array}
\]

For example, at $401$ the matrix $M$ has size $4870\times3856$, with
$4870=2R'+240$ and $3856=2d'-2$. In each case \eqref{eq:secondtest}
now holds. It controls both vectors, so the supremum is below
$0.129$, a contradiction.
\end{proof}

\begin{thm}\label{th:prime379}
Let $P\le433$ be prime. Every weight-zero cusp form of eigenvalue $1/4$ on
$\Gamma_1(P)$ is a linear combination of the following primitive forms, and
there are none for the other primes.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$P$ & Character & Forms\\
\midrule
$229$, $257$ & quadratic & one even dihedral form\\
$163$, $349$, $397$ & both of order three & one odd tetrahedral form for each\\
$277$ & both of order three & one even tetrahedral form for each\\
$401$ & quadratic & two even dihedral forms\\
\bottomrule
\end{tabular}
\end{center}
The eigenvalue $a_P$ is $-1$ at $163$ and $+1$ in the other cases.
Every Hecke eigenvalue on the listed spaces and on the spans of their
degeneracy images at multiples of $P$ is a cyclotomic integer.
\end{thm}

\begin{proof}
Decompose by the commuting actions of the finite diamond group
and reflection. Theorem~\ref{th:229} gives the result at $229$.
At all other levels Lemma~\ref{lem:second} places each nonzero
component for a character and a parity in one of the listed systems
or its complex conjugate. Since $\chi_t$ takes a generator to
$\ee(t/m_P)$, its order is $m_P/\gcd(t,m_P)$. This gives order two
at $257,401$ and order three in the other four systems. The map
$f(z)\mapsto\overline{f(-\bar z)}$ preserves the eigenvalue and the sign and
exchanges $\chi$ and $\bar\chi$.

At $257$ and $401$ the ordinary class group of $\Q(\sqrt P)$
is cyclic, generated by either prime over two, of order three
and five respectively. Minkowski's bound
\cite[Thm.~4.3, p.~72]{Milne} is $\sqrt P/2$, less than nine
and eleven respectively. The prime two splits in both fields.
At $257$ all of $3,5,7$ are inert. At $401$ the prime three is
inert and $5,7$ split. These tests follow by reducing the
polynomial of $(1+\sqrt P)/2$ modulo each prime, as in
\cite[Thm.~3.41]{Milne}. The inert ideals are principal, and
conjugate split ideals have inverse classes. At $401$ the
elements $(19+\sqrt P)/2,(17+\sqrt P)/2$ have norms $-10,-28$,
so the classes above $5,7$ belong to the subgroup generated by
a prime above two. The norm bound now proves generation.
At $257$ the element $(15+\sqrt P)/2$ has norm $-8$ and at
$401$ the element $(23+\sqrt P)/2$ has norm $32$. Neither is
divisible by the rational integer two. Their ideals are therefore
pure powers of one prime above two and the orders divide three
and five.

To exclude order one, write $U=\lfloor\sqrt P\rfloor+\sqrt P$,
a unit of norm $-1$ in each case. If an element had norm
$\pm2$, multiplying by a power of $U$ would put the first
absolute value in $[\sqrt{2/U},\sqrt{2U}]$, hence also the
second. Writing the result as $(a+b\sqrt P)/2$, $a,b\in\Z$,
gives $|b|\sqrt P\le2\sqrt{2U}<\sqrt P$. Then $b=0$, impossible
for an integer of absolute norm two.

Apply Proposition~\ref{prop:dihedral} to a generator $\nu$ of the
character group at both levels and to $\nu^2$ at $401$ as well.
Conjugation of ideals gives identical coefficients for inverse
characters. At $401$ the two displayed choices have distinct
eigenvalues $\zeta+\zeta^{-1}$ and $\zeta^2+\zeta^{-2}$ at two,
where $\zeta$ is the value of $\nu$ on a prime above two and has
order five. Lemma~\ref{lem:dimone} therefore proves spanning in
both cases. In all three dihedral examples, including $229$,
the ramified prime has class of order dividing two and the
inducing character has odd order. This gives $a_P=1$.

At $163$ the assertion follows from Theorem~\ref{th:primes}.
For $277,349,397$ the explicit construction of
Proposition~\ref{prop:otherA4} below gives a line for each cubic
character with exactly the remaining parity. Its proof is
independent of the dimension computations. Lemma~\ref{lem:dimone}
shows that each line exhausts its space.

All characters in the table have conductor $P$, excluding oldforms.
For the degeneracy spans Proposition~\ref{prop:dihedral} gives
$\Z[\zeta_6]$ at $229,257$ and $\Z[\zeta_{10}]$ at $401$.
Theorem~\ref{th:primes} and Proposition~\ref{prop:otherA4} give
$\Z[\zeta_{12}]$ in the tetrahedral cases.
\end{proof}

\subsection{Prime levels from 439 to 547}
\label{sec:level547}
\sectionopening{In this subsection, we treat every prime $439\le P\le547$: the integer calculation of Lemma~\ref{lem:second547} excludes all systems except one at $547$, which is filled by the tetrahedral forms of Proposition~\ref{prop:A4at547}. This gives Theorem~\ref{th:level547} and Corollary~\ref{cor:prime547}.}

At $547$ we first bound the dimension in each character and parity.
We then construct forms attaining these bounds directly from a quartic
polynomial, without a class number assumption.

\paragraph{Changes in the sampling scheme.}
Use \S\ref{sec:secondscheme} for $439\le P\le547$ without change of
definitions. Then $d'\le2631$, $R'\le3158$ and $2\pi(d'+1)Y'>21.1$, with
equality of the first two at $547$. Each bound below is monotone in $P$
and is stated at $P=547$. In
Lemma~\ref{lem:sharpft} one has
$4\pi(Y'-2y_0)\ge(2.8\pi/547)(1-1/21.1)>0.0153$, so the denominator
exceeds $0.015$ by $1-e^{-t}\ge t-t^2/2$, and the tail is less than
$3.9\cdot10^{-8}$. The maximum of
$\sqrt{y/Y'}\exp(-2\pi n(y-Y'))$ is less than five for $n=1$, since
its square is $e^{4\pi Y'-1}/(4\pi Y')<24$, and it equals one for
$n\ge63$, or earlier for smaller $P$. Thus $\sum_{n\le d'}r_n<d'+4\cdot62<2900$. Replace
$\varepsilon'$ by $7.8\cdot10^{-8}$, twice the tail.
In the enclosure of the entries one now has
$t_y\ge1.4\pi/547>0.0080$. The smallest Bessel center is
$1/128<0.0080$, and the bound $G(t)>1/32$ holds for $t\ge0.007$ by the
same argument, since $\sqrt t\,e^{-t}>1/32$ for $0.007\le t\le1$, while for
$t\ge1$ the earlier bound applies unchanged. The argument error
in the Horner evaluation is less than $(1+1/64)2^{-55}/0.008+1/V<4\cdot10^{-15}$.
The last two rounding estimates of Lemma~\ref{lem:second}
remain valid on substituting $2631$ for $d'$. There are at most $5262$ columns in $A,D$ together.

\begin{lem}\label{lem:second547}
For the $17$ primes $439\le P\le547$ there are $4154$ systems, with
$m_P$, characters and signs as in Lemma~\ref{lem:second}. All except
$(P,t,\sigma)=(439,86,-)$ and $(547,91,-)$ satisfy the integer test of
Lemma~\ref{lem:second} with
\[
 b<710S,\qquad 1000e<1.623\,S^2,\qquad \delta<0.188 .
\]
The table gives the bounds by level. The system $(439,86,-)$ satisfies it
with $b<1899.01\,S$, $1000e<2.86\,S^2$ and $\delta<0.481$ (the sup bound
below holds even with $b<1900S$). For $(547,91,-)$ the joint matrix of
Lemma~\ref{lem:dimone} with the first column deleted has size
$6556\times5261$, with $6556=2R'+240$ and $5261=2d'-1$, and satisfies it with
$b<15S$ and $1000e<3S^2$, hence $[L]<15$ and $\delta<0.008$.
\end{lem}

\begin{proof}
This is the integer calculation of Lemma~\ref{lem:second} with the
displayed values of $d',R'$. The bound for $\delta$ is
$e/S^2+4d'b/S^2$, evaluated system by system from the exact integers
$b,e$ of each system. For the joint matrix use $2(2d'-1)$ in
place of $4d'$ since we delete only the column for $c_f(1)$
and retain every column for $f|W_P$. Except for $(439,86,-)$ the supremum is bounded by
\[
 2900\cdot\frac{710\cdot7.8\cdot10^{-8}}{1-0.188}+3.9\cdot10^{-8}<0.2 ,
\]
and for $(439,86,-)$ by
\[
 2900\cdot\frac{1900\cdot7.8\cdot10^{-8}}{1-0.481}+3.9\cdot10^{-8}<0.83 .
\]
In that system $7Sb+S^2$ exceeds $2^{63}$, so the dot products are
accumulated in signed $128$-bit integers. The two
exceptional tests give the following integers, with $c$ the total
column count used in $\delta\le(e+2cb)/S^2$.
\[
\begin{array}{c|r|r|r}
 P&c&b&e\\\hline
 439&4224&63720182443&3216488958471\\
 547&5261&499481675&3374956108998
\end{array}
\]
The remaining systems satisfy the strict bounds below.
\[
\begin{array}{r|rrr||r|rrr}
 P&\#&b/S&10^6e/S^2&P&\#&b/S&10^6e/S^2\\\hline
 439&219&342&1142& 491&246&662&1623\\
 443&222&238&1158& 499&250&429&1428\\
 449&226&710&1458& 503&252&517&1480\\
 457&230&247&1208& 509&256&190&1402\\
 461&232&694&1392& 521&262&339&1460\\
 463&232&292&1232& 523&262&231&1460\\
 467&234&222&1244& 541&272&405&1540\\
 479&240&255&1299& 547&273&295&1562\\
 487&244&270&1326& & & &
\end{array}
\]
Here $\#$ counts the systems satisfying the ordinary test. Every level
has $2(\lfloor m_P/2\rfloor+1)$ systems.
For the joint matrix the points on the circle have height at least $2.5Y'$.
\end{proof}

\begin{prop}\label{prop:A4at547}
For either cubic character $\chi\bmod547$ there exists a primitive
threshold form of character $\chi$ and reflection sign $-$. It has a
tetrahedral Artin representation of conductor $547$ and $a_{547}=1$.
Its normalized eigenvalues belong to $\Z[\zeta_6]$, and those on its
degeneracy images belong to $\Z[\zeta_{12}]$.
\end{prop}

\begin{proof}
We follow the proof of Proposition~\ref{prop:otherA4} with the
following data. Let $K=\Q(y)$ with
\[
 u(y)=0,\qquad u(T)=T^4-21T^2-3T+100,\qquad \operatorname{disc}u=547^2 .
\]
The values of $u$ at $-10/3,-16/5,-3,3,4$ alternate in sign, starting
positive, so $u$ has four real roots. Since $u(2)=26>0$, one of them lies
in $(2,3)$. Modulo five and three,
\[
 u\equiv T(T^3+4T+2),\qquad u\equiv(T^2+T+2)(T^2+2T+2),
\]
where the cubic has no root and both quadratics have nonsquare
discriminant. As at $163$ the splitting field $F$ is totally real with
group $A_4$. The discriminant is the square of the prime $547$ and the field
discriminant exceeds one in absolute value, so the powers of $y$ form an
integral basis. At any prime other than $547$
inertia is trivial as before. Modulo $547$ one has
$u\equiv(T+215)^3(T+449)$, and inertia there has order three.

Put
\[
 v(y)=12y^3+31y^2-177y-491 .
\]
This is a unit of norm $1$: the resultant of $u$ and $v$ is one. At
the root in $(2,3)$ we have $v\le12\cdot27+31\cdot9-177\cdot2-491<0$.
At two use $w=(y+1)^2$, $k=-2y^3-y^2+46y+98$. Reduction modulo $u$
gives $w^2-4k=v$. Since $v$ is a unit, $F'=F(\sqrt{v_1},\ldots,\sqrt{v_4})$
is unramified over $F$ at every finite prime.

The identity \eqref{eq:morepairs} holds with
\[
 R(s)=24s^5-16s^4-997s^3+664s^2+527s-333 ,
\]
and here $a=0$, $D=-2s$, $J=3+21s-s^3$,
$H=s^6-42s^4+41s^2-9$. Since $v$ is cubic we change only the
definitions of $M,B$. Writing $v=v_0+v_1T+v_2T^2+v_3T^3$ and using
$y_i^2=sy_i-J/D$, $y_i^3=(s^2-J/D)y_i-sJ/D$, put
\[
 M=v_0D-v_2J-v_3sJ,\qquad B=D(v_1+v_2s)+v_3(s^2D-J).
\]
Then $Dv_i=M+By_i$ and $D^3v_iv_j=DM^2+DMBs+B^2J$. Direct
multiplication gives
\[
 (s^2D-4J)(DM^2+DMBs+B^2J)-D^2R^2=HQ,
\]
where
\[
 Q=-2592s^6+1584s^5+107932s^4-62504s^3-48932s^2+20136s+5184 .
\]
Since $D(y_i-y_j)^2=s^2D-4J$ this proves \eqref{eq:morepairs}. Here
$D\ne0$ at the roots since $H(0)\ne0$. In particular each $v_iv_j$ is
a square in the totally real field $F$. So all $v_i$ have the sign of
the one shown negative above.

As in Proposition~\ref{prop:otherA4}, $[F':F]=2$ with the quaternion
relations, and complex conjugation is the central element $z$ since
every $\sqrt{v_i}$ is imaginary. The construction of $\rho_0$ and of
$\rho=\bar\chi\otimes\rho_0$ applies, since $547\equiv1\bmod3$. Thus
$\rho$ is irreducible with determinant $\chi$, conductor $547$ and
inertia characters $1,\chi$ at $547$. The simple root of $u\bmod547$ is $98$, and
$v(98)\equiv218\equiv232^2\bmod547$ is a nonzero square. As before this
gives $a_{547}=1$. The converse-theorem step with $e=1$ then gives a
primitive Hecke eigenform of reflection sign $-$, and
Theorem~\ref{th:reduction} gives the fields of the degeneracy spans.
\end{proof}

\begin{thm}\label{th:level547}
Let $439\le P\le541$ be prime. There is no weight-zero cusp form of
eigenvalue $1/4$ on $\Gamma_1(P)$.
Every weight-zero cusp form of eigenvalue $1/4$ on $\Gamma_1(547)$ is a
linear combination of the two primitive tetrahedral forms of
Proposition~\ref{prop:A4at547}. These have conjugate cubic characters
and reflection sign $-$. All Hecke eigenvalues of all such forms,
including the eigenvalue of $U_{547}$, are algebraic. The normalized
eigenvalues lie in $\Z[\zeta_6]$.
\end{thm}

\begin{proof}
Decompose as in Theorem~\ref{th:prime379}. By
Lemma~\ref{lem:second547} every component vanishes for $P\le541$,
and at $547$ every component vanishes except the one for
$(\chi_{91},-)$ and its conjugate. Since $273=3\cdot91$, these are precisely the two cubic
characters with negative sign. The joint calculation and the proof
of Lemma~\ref{lem:dimone} bound each dimension by one. Proposition~\ref{prop:A4at547} shows it is the line of a
primitive form. The character has conductor $547$, so there are no
oldforms. For the trivial character Lemma~\ref{lem:second547} excludes all
forms, so there are no oldforms from level one.
\end{proof}

\begin{cor}\label{cor:prime547}
Let $P\le547$ be prime. Every weight-zero cusp form of eigenvalue $1/4$
on $\Gamma_1(P)$ is a linear combination of primitive forms of dihedral
or tetrahedral type, all with algebraic Hecke eigenvalues, including the
eigenvalue of $U_P$. Such forms exist exactly for
$P=163,229,257,277,349,397,401,547$.
\end{cor}

\begin{proof}
Combine Theorems~\ref{th:prime379} and~\ref{th:level547}.
\end{proof}

\paragraph{Running times.}
The calculation uses the integer program for
Lemma~\ref{lem:second}, with only its size limits and constants
changed as above. At low priority on one core of a laptop each level
from $439$ to $541$ took between $9$ and $26$ minutes of wall time,
about four hours in all. The $274$ ordinary systems at $547$ took
$21$ minutes and the joint system about one minute. For a general
existence criterion in the tetrahedral case see
\cite[Thm.~1, p.~3]{Uttenthal}. It is not used here.

\subsection{Prime levels from 557 to 587}\label{sec:level587}
\sectionopening{In this subsection, we treat the primes $557,563,569,571,577,587$: Lemma~\ref{lem:second587} excludes all systems except the even quadratic one at $577$, which is spanned by the three dihedral forms of Proposition~\ref{prop:dihedral577}. This gives Theorem~\ref{th:level587} and Corollary~\ref{cor:prime587}, hence Theorem~B.}

At $577$ three dihedral forms are predicted by the class group of
$\Q(\sqrt{577})$.

\paragraph{Changes in the sampling scheme.}
Use \S\ref{sec:secondscheme} without change of definitions. Now
$d'\le2823$, $R'\le3388$, with equality at $587$, and there are at most
$5646$ columns in $A,D$ together. Each bound below is monotone in $P$
and is stated at $P=587$. In Lemma~\ref{lem:sharpft} one has
$4\pi(Y'-2y_0)\ge(2.8\pi/587)(1-1/21.1)>0.0142$, so the denominator
exceeds $0.014$ by $1-e^{-t}\ge t-t^2/2$. Since $e^{20.1}>5.36\cdot10^8$,
again by summing the series through degree $40$, the tail is less than
$4\cdot10^{-8}$. Replace $\varepsilon'$ by $8\cdot10^{-8}$. The square
of the maximum of $\sqrt{y/Y'}\exp(-2\pi n(y-Y'))$ at $n=1$ is
$e^{4\pi Y'-1}/(4\pi Y')<24.93$, so the maximum is below five, and it
equals one for $n\ge67$. Thus $\sum_{n\le d'}r_n<d'+4\cdot66<3100$.
Here $t_y\ge1.4\pi/587>0.0074$, which is below the smallest Bessel
center $1/128$ of Lemma~\ref{lem:second}. We therefore add the centers
$c=2^{-8}j/64$, $64\le j<128$, for $960$ centers in all, with
coefficients computed by the same recurrence and the same error bounds.
The argument error in the Horner evaluation is less than
$(1+1/64)2^{-55}/0.0074+1/V<4\cdot10^{-15}$, and $G(t)>1/32$ for
$t\ge0.007$ as before. The remaining error bounds do not change.

\begin{lem}\label{lem:second587}
For the six primes $557\le P\le587$ there are $1718$ systems. All except
$(P,t,\sigma)=(563,138,-)$ and $(577,144,+)$ satisfy the integer test of
Lemma~\ref{lem:second} with
\[
 b<675S,\qquad 1000e<1.831\,S^2,\qquad \delta<0.223 ,
\]
with $\delta$ evaluated system by system as in Lemma~\ref{lem:second547}.
The system $(563,138,-)$ satisfies it with $b<1361S$, $1000e<2.458\,S^2$ and
$\delta<0.442$, using $128$-bit accumulation. For $(577,144,+)$ the joint
matrix of Lemma~\ref{lem:dimone}, deleting the first three columns
for $f$ and none for $f|W_{577}$, has
size $6900\times5547$, with $6900=2R'+240$ and $5547=2d'-3$, and satisfies it with $b<22S$,
$1000e<1.631\,S^2$ and $\delta<0.009$.
\end{lem}

\begin{proof}
The supremum bounds are
\[
 3100\cdot\frac{675\cdot8\cdot10^{-8}}{1-0.223}+4\cdot10^{-8}<0.22,
 \qquad
 3100\cdot\frac{1361\cdot8\cdot10^{-8}}{1-0.442}+4\cdot10^{-8}<0.61 ,
\]
and less for the joint matrix, whose points on the circle have height
at least $2.5Y'$. With $c$ columns counted as in
Lemma~\ref{lem:second547}, the exceptional calculations give
\[
\begin{array}{c|r|r|r}
 P&c&b&e\\\hline
 563&5416&45637536099&2766543534396\\
 577&5547&714559397&1835536726558
\end{array}
\]
Thus $(e+2cb)/S^2$ is below $0.441525$ and $0.008672$,
respectively. The ordinary bounds by level are strict.
\[
\begin{array}{r|rrr}
 P&\#&b/S&10^6e/S^2\\\hline
 557&280&301&1601\\
 563&281&455&1630\\
 569&286&256&1647\\
 571&286&675&1831\\
 577&289&248&1680\\
 587&294&335&1722
\end{array}
\]
Here $\#$ counts the systems satisfying the ordinary test.
\end{proof}

\begin{prop}\label{prop:dihedral577}
The class group of $\Q(\sqrt{577})$ is cyclic of order seven and is
generated by either prime over two. For a generator $\nu$ of its
character group the forms of Proposition~\ref{prop:dihedral} attached to
$\nu,\nu^2,\nu^3$ are three distinct primitive even forms in
$S_{577}(\chi_{577})$, with $a_2=\zeta^k+\zeta^{-k}$, $k=1,2,3$, where
$\zeta=\nu(\mathfrak p)$ for a prime $\mathfrak p$ over two has order seven.
They have $a_{577}=1$.
\end{prop}

\begin{proof}
We argue as for $401$ in the proof of Theorem~\ref{th:prime379}.
Minkowski's bound \cite[Thm.~4.3, p.~72]{Milne} is $\sqrt{577}/2<12.1$.
The prime two splits since $577\equiv1\bmod8$. The primes $5,7$ are inert
since $577\equiv2\bmod5$ and $577\equiv3\bmod7$ are nonsquares, and
$3,11$ split. The elements $(23+\sqrt{577})/2$ and $(15+\sqrt{577})/2$
have norms $-12$ and $-88$. Neither is divisible by two, so the classes
above $3,11$ lie in the subgroup generated by a prime over two.
Indeed the two ideals factor as a square or cube of a single prime
above two times a prime above $3$ or $11$, respectively. Conjugate
prime ideals have inverse classes. Since the inert primes give principal
ideals, the norm bound proves generation. The
element $(33+\sqrt{577})/2$ has norm $128$ and is not divisible by two,
so a prime over two has order dividing seven. The unit
$U=24+\sqrt{577}$ has norm $-1$, and $2\sqrt{2U}<\sqrt{577}$, so as for
$401$ there is no element of norm $\pm2$. Hence the order is seven.
Apply Proposition~\ref{prop:dihedral} to $\nu,\nu^2,\nu^3$. Inverse
characters give identical coefficients, and the values at two are
distinct. The ramified prime is principal and $\nu$ has odd order, which
gives $a_{577}=1$ as before.
\end{proof}

\begin{thm}\label{th:level587}
For $P=557,563,569,571,587$ there is no weight-zero cusp form of
eigenvalue $1/4$ on $\Gamma_1(P)$. Every such form on $\Gamma_1(577)$ is a
linear combination of the three dihedral forms of
Proposition~\ref{prop:dihedral577}. Their eigenvalues, and those on the
spans of their degeneracy images, lie in $\Z[\zeta_{14}]$.
\end{thm}

\begin{proof}
Decompose as in Theorem~\ref{th:prime379}. Lemma~\ref{lem:second587}
leaves only the even component at $577$ with $t=144$.
Since $m_{577}=288$, this character is quadratic and has conductor
$577$, so no oldform occurs.
The joint calculation and the proof of Lemma~\ref{lem:dimone}, now with
the first three entries of $u$ omitted for a form with
$c_f(1)=c_f(2)=c_f(3)=0$, show that it has dimension at most three. The three forms of
Proposition~\ref{prop:dihedral577} lie in it and are linearly independent
since their eigenvalues at two differ. The field statement is
Proposition~\ref{prop:dihedral}.
\end{proof}

\begin{cor}\label{cor:prime587}
Let $P\le587$ be prime. Every weight-zero cusp form of eigenvalue $1/4$
on $\Gamma_1(P)$ is a linear combination of primitive forms of dihedral
or tetrahedral type, all with algebraic Hecke eigenvalues, including the
eigenvalue of $U_P$. Such forms exist exactly for
$P=163,229,257,277,349,397,401,547,577$.
\end{cor}

\begin{proof}
Combine Corollary~\ref{cor:prime547} and Theorem~\ref{th:level587}.
\end{proof}

\paragraph{Running times.}
Each of the six levels took between $25$ and $31$ minutes of wall time
at low priority on one core, and the joint system at $577$ about one
minute. Beyond $587$ the bound on the $n=1$ term exceeds five, so the
ratio estimate in Lemma~\ref{lem:second} must be adjusted.

\subsection{An independent trace calculation and a spectral gap}
\label{sec:wordtrace}
\sectionopening{In this subsection, we give a second upper bound at level $229$ which also treats an interval around the threshold (Proposition~\ref{prop:gap}). The Fourier argument of Subsections~\ref{sec:r_four} and~\ref{sec:allchars} only treats the eigenvalue $1/4$.}

We use the trace formula of Booker and Str\"ombergsson
\cite[Thms.~2--3, pp.~13--15]{BS}. Their calculation uses real
quadratic class numbers, separates parity and sieves for newforms.
Here we count positive matrices of determinant one, keep both
parities together and retain all oldforms. This gives a small
calculation in integers and real intervals.

\begin{prop}\label{prop:gap}
The line of Theorem~\ref{th:229} is the entire cuspidal spectrum of
$\Gamma_1(229)$ in $0<\lambda\le63/250$. In the quadratic
character space it is the entire cuspidal spectrum in
$0<\lambda\le1109/2500$.
\end{prop}

\begin{proof}
Write $b=11/2$ for this calculation, and take
\[
 H(r)=\left(\frac{\sin(br)}{br}
              \frac{\sin(br/2)}{br/2}\right)^2,\qquad
 g(u)=\frac{(3b-|u|)_+^3-2(2b-|u|)_+^3-(b-|u|)_+^3}{24b^4},
\]
where $x_+=\max(x,0)$. The Fourier convention is
$H(r)=\int g(u)e^{iru}\,du$. Indeed convolve twice the uniform
density on $[-b,b]$ and twice that on $[-b/2,b/2]$. After
translation each density is a difference of step functions times
its reciprocal length. Four positive half-line steps convolve to
$x_+^3/6$. Expanding the differences and using symmetry gives the
formula on $u\le0$ and hence everywhere.
The even entire function $H$ is $O((1+|\Re r|)^{-4})$ in each
fixed horizontal strip. Thus it meets Theorem~2 of \cite{BS} and
is nonnegative on both the real and imaginary axes, with $H(0)=1$.

For $\chi_j(6)=\ee(j/114)$, $0\le j\le57$, denote by $S_j$
the sum of $H(r)$ over the discrete spectrum of character $\chi_j$
at level $P=229$ counting multiplicity, with $\lambda=1/4+r^2$
and the constant function omitted. As before conjugation covers all
other characters. The trace formulas below only need the existence of
the line of Theorem~\ref{th:229}, proved before the matrix calculation.

\paragraph{The geometric quantities.}
All four integrals below have limits $0$ and $3b$. Set
\[
 \begin{aligned}
 X&=\int\frac{g'(u)}{\sinh(u/2)}\,du,&
 Y&=\int\frac{g(u)\cosh(u/2)}{4\cosh^2(u/2)-1}\,du,\\
 Z&=\int\frac{g(u)}{\cosh(u/2)}\,du,&
 J&=\int g'(u)\log(4\sinh(u/4))\,du .
 \end{aligned}
\]
Let $\gamma_0$ be Euler's constant, and put
\[
 \begin{aligned}
 B_*&=-\frac{P+1}{6}X-4J+
     g(0)\left(4\gamma_0-\log\frac{4P^3}{\pi^2}\right),\\
 C_*&=g(0)\log P-\tfrac12-H(i/2)
       +2\sum_{m\ge1}\frac{\log P}{P^m}g(2m\log P).
 \end{aligned}
\]
Define $R_j(t)$ to be the sum of the real parts of $\chi_j(x)$ over
the distinct roots of $x^2-tx+1=0$ in $\mathbb F_P$. For $t\ge3$
put $D_t=\sqrt{t^2-4}$ and $\ell_t=2\log((t+D_t)/2)$. The
positive rational numbers $w_t$ are defined below by counting
matrices. With $\Lambda$ the von Mangoldt function the trace is
\begin{align}
 S_j={}&B_*+\mathbf1_{j=0}C_*+
    4\sum_{P\nmid n}\frac{\Lambda(n)}n
                  g(2\log n)\Re\chi_j(n) \notag\\
 &+\tfrac14 Z R_j(0)+\tfrac43 Y R_j(1)
    +\sum_{t=3}^{3827} w_t R_j(t)\frac{\ell_t g(\ell_t)}{D_t}.
 \label{eq:wordtrace}
\end{align}
Both sums stop by $3827$ since
$3827<e^{3b/2}<2\cosh(3b/2)<3828$.

The reductions from \cite[(2.39)--(2.41) and \S2.4]{BS} are as follows.
The group and character in their (2.38) act on determinant-one
matrices by $\chi_j(d)$, and their $\epsilon$ is the reflection
parity. Adding both parities removes all determinant-minus-one
classes. For the identity term use
$\int_\R r H(r)\tanh(\pi r)\,dr=-2X$. The elliptic terms have
$t=0,\pm1$ and discriminants $-4,-3$, both split at $P$. Their
class numbers are one (the square and triangular lattices have
covering radius less than one, giving Euclidean division), and
the unit group orders are four and six. For $q=P$ the local
count two multiplies the average over the two roots modulo $P$,
giving $R_j(t)$. For $q=1$ the average modulo one is one
and the local count alone gives $R_0(t)=2$. The formulas for $A(0,1)$
and $A(1,1)$ on p.~24 of \cite{BS} give $Z/4$ and $2Y/3$
respectively, with the latter occurring twice.

The conductor $q$ equals $P$ except that $q=1$ for $j=0$.
Every even character at prime level is pure in the terminology
of \cite[p.~14]{BS}, so the two constants $C_{\chi,\epsilon}$
in (2.39) are $2,0$.
Hence the logarithmic term is
$-g(0)\log(4P^2q/\pi^2)$. Adding the two digamma identities on
p.~24, with their integrals normalized by $1/(2\pi)$, gives
$-2\gamma_0g(0)+2J+1/4$. Its multiplier is $-2$, and the term
$H(0)/2$ for a nontrivial character cancels the resulting $-1/2$
there. By (2.41) the two brace characters sum to twice the real
part of the primitive character, identically two for $q=1$.
In the latter case the correction at $P$ in (2.39) leaves
coefficient two instead of four for its powers. Subtract the
constant eigenfunction only at $j=0$. These are exactly the terms
in the first line of \eqref{eq:wordtrace}.

\paragraph{Counting the hyperbolic terms.}
Use the conjugacy class expression in
\cite[Remark~2.3, (2.23), (2.50) and p.~22]{BS}. For determinant
one, summing over parity doubles the factor $1/4$, and passing
from both trace signs to positive trace doubles it again.
Thus each hyperbolic conjugacy class of
$\overline\Gamma_0(P)=\Gamma_0(P)/\{\pm1\}$ contributes
$\chi_j(d)\ell_0 g(\ell_t)/D_t$, with $\ell_0$ the length of
a primitive generator of its centralizer. The denominator is
$e^{\ell_t/2}-e^{-\ell_t/2}$. Conjugation in this formula is by
the orientation-preserving group.

First work in $G_0=\mathrm{PSL}_2(\Z)$. For $W\in G_0$ of positive
trace $t>2$ consider $W$-fixed cosets in $G_0/\overline\Gamma_0(P)$.
These are the invariant lines of its reduction on $\mathbb F_P^2$,
since the stabilizer of the first line is $\overline\Gamma_0(P)$
and integral elementary matrices act transitively on the lines.
A fixed coset $x\overline\Gamma_0(P)$ gives the subgroup element
$x^{-1}Wx$. Two such elements are subgroup-conjugate precisely
when the cosets are in one orbit of the centralizer of $W$
in $G_0$, by rearranging the conjugacy equation. For an orbit of
size $m$ its subgroup generator length is $m$ times the generator
length in $G_0$, since the stabilizer in the cyclic centralizer
has index $m$. The character is constant along that orbit. Hence we
can sum over individual fixed lines with the generator length in
$G_0$. The lower right entry on a fixed coset is the inverse of
the eigenvalue on that line modulo $P$. No matrix here is scalar
modulo $P$, since writing it as $\pm I+P A$ and expanding the
determinant would give $t\equiv\pm2\bmod P^2$. The range excludes
this. There is one line per distinct root. The roots are closed
under inversion, so the sum of the character weights is $R_j(t)$.

We derive the cyclic centralizers and the
counting rule. Put
\[
 S=\m0{-1}10,\quad L=\m1101,\quad C=SL,\quad R=\m1011 .
\]
In $G_0$ we have $S^2=C^3=1$, $SC=L$ and $SC^2=R$.
The matrices $S,L$ generate by the Euclidean algorithm on the
first column and elimination of the remaining upper entry. There
are no further relations. A nonempty reduced word alternating
between the two cyclic groups is conjugate by cyclic reductions
to a single nonidentity letter or to an even length alternating
word with first letter $S$. The latter is a nonempty product
of $L,R$, which is nonnegative with a positive off-diagonal entry.
In the odd length reductions equal-end factors combine or cancel
until reaching length one or an even length word. Thus a nonempty
reduced word cannot be the identity.

Consider the graph with vertices the left cosets of $\langle S\rangle$
and of $\langle C\rangle$ and, for each $x\in G_0$, one edge $x$
connecting $x\langle S\rangle$ to $x\langle C\rangle$. It is a tree by
generation and the absence of reduced relations. The edges given by
the successive initial subwords of a repeated even cyclically reduced word,
continued in both directions through the identity edge, give a line
on which the word acts by a translation. It is the unique such line,
since the distance moved by a point off it is the translation length
plus twice its distance from the line, by the unique paths in a tree.
Thus a commuting element acts by translation on the line and preserves
the sequence of successive quotients of its edges. This
action is faithful since left multiplication acts freely on edges.
Conversely each period of the letter sequence gives such a translation
by multiplication by the corresponding initial subword. This proves cyclicity,
with generator the shortest repeating word. Similarly two cyclically
reduced words of this type are conjugate only by cyclic shift of
their sequences, since a conjugacy must take one oriented line to
the other. Every cyclic shift gives a conjugate.

Hyperbolic classes therefore correspond to cyclic words involving
both $L$ and $R$. Pure powers have trace two, and a word involving
both has trace at least three by multiplication. For each $t$ count
the positive integer matrices
\[
 W=\m a{b'}cd,\qquad a+d=t,\qquad ad-b'c=1,\qquad d\le\min(b',c).
\]
These are exactly the linear words starting in $L$ and ending in
$R$. In fact the determinant gives $a>\max(b',c)$ here. Every
nonnegative unimodular matrix is uniquely a word, by subtracting one of
the vectors $(a,b')$, $(c,d)$ from the other when it is entrywise
smaller. If neither is entrywise smaller, the matrix is the identity,
since if $a>c$ and $d>b'$ the determinant is at least $c+b'+1$,
while the opposite inequalities give negative determinant. Except at
the identity the larger of the two vectors thus determines the initial
letter, and subtraction decreases the sum of entries. The same rule for
$(a,c)$, $(b',d)$ determines the last letter. A product with both letters
has strictly positive entries.

Write $r(W)$ for the number of $L$-runs. A word
$L^{u_1}R^{u_2}\cdots L^{u_{2r-1}}R^{u_{2r}}$ has
$a/c=[u_1;u_2,\ldots,u_{2r}]$ by its action on infinity. The
Euclidean algorithm therefore takes $2r$ divisions or $2r-1$
if the last entry is one. If the word is the $k$th power of its
shortest period, there are $r/k$ distinct rotations beginning in
$L$ and ending in $R$. Its primitive length is $\ell_t/k$
by taking the expanding eigenvalue. Each counted matrix can thus
be given weight $\ell_t/r$. This proves \eqref{eq:wordtrace} with
\[
 w_t=\sum_W\frac1{r(W)} .
\]
In this range $r\le8$, since the trace is at least that of
$(LR)^r$ by entrywise positivity, and $\tr((LR)^9)=5778$.

\paragraph{Reproducible interval bounds.}
For each
$d$ from $1$ to $1913$ take $d\le b'<3827-d$ coprime to $d$.
Enumerate $c\ge d$ congruent to $-(b')^{-1}\bmod d$, with
$b'c\le(3827-d)d-1$. Put $a=(b'c+1)/d$. These inequalities are
necessary and sufficient by the preceding description, including
$d=1$ with the sole residue class modulo one. Add the integer $840/r(W)$ to
the sum for the trace $a+d$. The numbers of matrices for successive
$r=1,\ldots,8$ are
\[
 32\,157,\quad 366\,961,\quad 1\,070\,680,\quad 1\,107\,942,\quad
 441\,225,\quad 64\,488,\quad 3\,095,\quad 17 .
\]
Alternatively, starting at the identity, append $L^uR^v$ for all
$u,v\ge1$ with $a+d+cu+(au+b')v\le3827$. The left side is the
new trace, strictly increasing with each appended pair. By unique
factorization each word occurs once, with $r$ equal to the
number of pairs. This gives the same $840w_t$ at every trace.

To evaluate all character sums, group the coefficients for $x=6^m$
modulo $P$ by $m\bmod114$ and finally multiply by
$\cos(2\pi jm/114)$ and sum. For the last terms of
\eqref{eq:wordtrace} add the coefficient of each $t$ at the index $m$
of every $x=6^m$, $1\le x<P$, with $x+x^{-1}\equiv t\bmod P$. For the prime sum take the successive powers of each
prime other than $P$ up to the same bound. Ordinary sieving by
marking multiples starting at twice each prime suffices.

For the integrals replace $J$ first by the integral with logarithm
$\log(4\sinh(u/4)/u)$. Add back
\[
 -\frac1{24b^4}\sum_{k=1}^3 c_k(kb)^3\big(\log(kb)-11/6\big),
 \qquad (c_1,c_2,c_3)=(-1,-2,1),
\]
obtained by integrating $g'(u)\log u$ term by term. At zero the
integrands of $X$ and of the modified $J$ take values $-1/b^3$
and zero. On each interval $[(k-1)b,kb]$ use its own cubic for
$g$, retaining terms with indices at least $k$.
Divide that interval into $512$ equal panels. On each panel take the
weighted mean at nine equally spaced points including the endpoints,
times the panel length. The weights are
\[
 \frac1{28350}(989,5888,-928,10496,-4540,10496,-928,5888,989).
\]
They have absolute sum below two and integrate through degree eight
after scaling. Both assertions follow by integer summation, testing
the moments $1/(m+1)$ on $[0,1]$ for $0\le m\le8$.

All four integrands on the respective polynomial pieces extend
holomorphically to each closed unit disk about a panel center, and
are bounded there by $10^6$. Indeed $|z|\le17.5$, $|kb-z|\le34$,
so $|g(z)|<8$ and $|g'(z)|<20$ from the polynomials.
For $X$ on the first piece use $g'(z)=z(z-2b)/(4b^4)$.
The real part of $\sinh(z/2)/(z/2)$ is at least $\cos(1/2)>1/2$
by integrating $\cosh(tz/2)$ for $0\le t\le1$. On subsequent
pieces $|\sinh(z/2)|\ge\sinh((b-1)/2)>1$.
For $Y,Z$ use $\Re\cosh(z/2)>1/2$,
$\Re(4\cosh^2(z/2)-1)=\Re(1+2\cosh z)>1$
and $|\cosh(z/2)|\le e^{8.75}<10^4$. For the modified $J$
the logarithm has argument of real part at least $\cos(1/4)$ and
modulus at most $e^{4.375}$ by the same integral identity, so its
principal branch has modulus below seven. Cauchy's estimate for
the Taylor coefficients about each panel center therefore bounds
the omitted tail from degree nine by $10^6q^9/(1-q)$ with
$q=b/1024$. Since the total length is below $17$, the error in
each full integral is at most $3\cdot17\cdot10^6 q^9/(1-q)<10^{-12}$.

For the remaining arithmetic use intervals of mesh $2^{-180}$,
rounding endpoints outwards after each operation. Integer square
root suffices. For logs reduce by powers of two and sum
$2\sum_{k=0}^{91}z^{2k+1}/(2k+1)$ with $z=(x-1)/(x+1)$
and $|z|\le1/2$, adding error $4|z|^{185}$.
For exponentials of magnitude of argument at most ten, divide the
argument by $16$, use $48$ terms and square four times. For cosines
reduce to $[-\pi,\pi]$ and use $48$ terms. Before any squaring
the tails in both Taylor sums are at most twice the absolute first
omitted term by successive ratios. Use $55$ terms in each arctangent
in Machin's identity, with error below one mesh unit each.
For Euler's constant enclose
\[
 H_n-\log n-\frac1{2n}+\frac1{12n^2},\qquad
 H_n=\sum_{k=1}^n 1/k,\quad n=10\,000,
\]
and add error $1/(120(n-1)^4)$. Indeed the difference between
successive approximations, earlier minus later, as a function of
$x=1/n$, vanishes at zero and has derivative $x^4/(6(1+x)^3)$.
Sum the bound $1/(30n^5)$ to infinity.

The following enclosures are sufficient. All entries in the right
column have been multiplied by $10^{10}$.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity&Integer endpoints\\
\midrule
$X$ & $[-207793601,-207793600]$\\
$Y$ & $[609582026,609582027]$\\
$Z$ & $[2080722931,2080722932]$\\
$J$ & $[-1676347374,-1676347373]$\\
$S_0$ & $[3699228748,3699228749]$\\
$\max_{0\le j\le55} S_j=S_{28}$ & $[9049674002,9049674003]$\\
$S_{56}$ & $[9750130049,9750130050]$\\
$S_{57}$ & $[10421783988,10421783989]$\\
\bottomrule
\end{tabular}
\end{center}
At imaginary $r$ each hyperbolic sine quotient is at least one.
For $0\le r\le11/25$ put $D(x)=1-x/6+x^2/120-x^3/5040$.
The alternating series gives
$H(r)\ge [D(b^2r^2)D(b^2r^2/4)]^2$, and $D$ is positive decreasing
on $[0,6]$ by differentiation and evaluation at six.
At $r^2=1/500$ the lower bound is greater than $0.97506$,
and at $r=11/25$ it is greater than $0.0435$, by rational substitution.
The traces except $S_{57}$ are below the first bound. From
$S_{57}$ remove the contribution one of the known line. Its
remainder is below the second bound. Positivity proves both
assertions, including multiplicities, since
$1/4+1/500=63/250$ and $1/4+(11/25)^2=1109/2500$.
\end{proof}

\paperpart{Criteria for forms with cuspidal fourth symmetric power}\label{part:criteria}

\section{The good-place question over a number field}\label{sec:fields}
\sectionopening{In this section, we define families of threshold forms over a number field $F$ and their Hecke operators $T_{\mathfrak p}$ (Subsection~\ref{sec:r2_families}), and prove Proposition~\ref{prop:F}: the families form a finite-dimensional space with commuting Hecke operators, and a trace condition at every good place puts all eigenvalues in a cyclotomic ring. The proof uses the slash action of Lemma~\ref{lem:r2_slash}, the finite order of the character (Lemma~\ref{lem:r2_charorder}) and the adelic description of families (Lemma~\ref{lem:r2_adelic}). The passage from an eigenvalue at one place to a simultaneous system requires no arithmetic hypothesis; only the trace condition in Proposition~\ref{prop:F} is arithmetic. Proposition~\ref{prop:F} is used again in Subsection~\ref{sec:separate}.}

\subsection{Families}\label{sec:r2_families}
\sectionopening{In this subsection, we fix the data $(F,\mathfrak n,\chi,(k_w))$, define the slash action (Lemma~\ref{lem:r2_slash}), the families $f=(f_{\mathfrak a})$ and the operators \eqref{eq:field}, establish Lemmas~\ref{lem:r2_charorder} and~\ref{lem:r2_adelic}, and prove Proposition~\ref{prop:F}. The difference between primes of equal norm is treated in Subsection~\ref{sec:separate}.}

Let $F$ be a number field, $\mathcal O$ its ring of integers,
$\mathfrak n$ a nonzero integral ideal and $\chi$ a multiplicative
character of integral ideals with $\chi(\mathcal O)=1$, zero at primes
dividing $\mathfrak n$. At each infinite place use coordinates $(x,y)$,
$x\in\R$ or $\C$ and $y>0$. For a matrix $g=\m abcd$ with totally positive
determinant at the real places put
\[
 (x',y')=\left(\frac{(ax+b)\overline{(cx+d)}+a\bar c y^2}{D},
                   \frac{|\det g|y}{D}\right),\qquad
 D=|cx+d|^2+|c|^2y^2 .
\]
For fixed integer weights $k_w$ at the real places define
\[
 (f|g)(x,y)=\prod_{w\ {\rm real}}
 \left(\frac{c_w(x_w+iy_w)+d_w}{\sqrt{D_w}}\right)^{-k_w} f(x',y').
\]

\begin{lem}\label{lem:r2_slash}
For matrices $g,g'$ with totally positive determinant at the real places,
$(f|g)|g'=f|(gg')$.
\end{lem}
\begin{proof}
At a complex place identify $(x,y)$ with the positive Hermitian matrix
$y^{-1}\m{|x|^2+y^2}x{\bar x}1$ of determinant one. Then $g$ acts by
$H\mapsto gHg^*/|\det g|$, which is a left action. At a real place
$(x',y')$ is the fractional linear action on $z=x+iy$, $D=|cz+d|^2$, and
the phase factor is $(j(g,z)/|j(g,z)|)^{-k}$ with $j(g,z)=cz+d$. The
phase factors multiply by $j(gg',z)=j(g,g'z)\,j(g',z)$.
\end{proof}

A \emph{family} is a collection $f=(f_{\mathfrak a})$ indexed by nonzero
fractional ideals with the following properties.
\begin{enumerate}
\item Each $f_{\mathfrak a}$ is smooth, invariant under slash by a
principal congruence subgroup of $\SL_2(\mathcal O)$, and
$|f_{\mathfrak a}(x,y)|$ is bounded by a polynomial in
$1+\|(x,y)\|+\|y^{-1}\|$.
\item After every slash by $\SL_2(F)$, $f_{\mathfrak a}$ has zero mean
in the horizontal variables. The mean is over a period lattice in
$F\otimes_\Q\R$ coming from a fractional ideal. Such periods exist by
clearing denominators in conjugated translations, and passing to a
common sublattice does not change the normalized mean.
\item At real and complex places, respectively,
\[
 \begin{aligned}
 \Delta_k f_{\mathfrak a}
 &=\big[-y^2(\partial_x^2+\partial_y^2)+iky\partial_x\big]f_{\mathfrak a}
   =\tfrac14 f_{\mathfrak a},\\
 \Delta_{\C} f_{\mathfrak a}
 &=\big[-y^2(\partial_{\Re x}^2+\partial_{\Im x}^2+\partial_y^2)
          +y\partial_y\big]f_{\mathfrak a}= f_{\mathfrak a}.
 \end{aligned}
\]
\item $\chi(\mathfrak c) f_{\mathfrak a}|\gamma=f_{\mathfrak b}$
for every nonzero integral $\mathfrak c$ and every $\gamma\in\GL_2(F)$
with totally positive determinant satisfying
\begin{equation}\label{eq:links}
 \gamma\in\mathfrak c
 \begin{pmatrix}
 \mathfrak a/\mathfrak b&\mathfrak a\\
 \mathfrak n/\mathfrak b&\mathcal O
 \end{pmatrix},\qquad
 \gamma_{22}\equiv1\bmod\mathfrak n,\qquad
 (\det\gamma)=\mathfrak c^2\mathfrak a/\mathfrak b .
\end{equation}
The matrix condition means that each entry lies in the indicated ideal.
\end{enumerate}
At a prime $\mathfrak p\nmid\mathfrak n$ of norm $q$ set
\begin{equation}\label{eq:field}
 (T_{\mathfrak p} f)_{\mathfrak a}(x,y)=q^{-1/2}
 \left(\sum_{\beta\in\mathfrak a/\mathfrak a\mathfrak p}
 f_{\mathfrak a\mathfrak p}(x+\beta,y)
 +\chi(\mathfrak p) f_{\mathfrak a/\mathfrak p}(x,y)\right).
\end{equation}
The case $\gamma=\m1\beta01$ of \eqref{eq:links} shows that the sum does
not depend on the choice of representatives $\beta$.

\begin{lem}\label{lem:r2_charorder}
Suppose that a nonzero family exists. Then for nonzero $t\in\mathcal O$
with $t\equiv1\bmod\mathfrak n$,
\[
 \chi((t))=\prod_{w\ {\rm real}}\operatorname{sgn}(t_w)^{k_w},
\]
and $\chi(\mathfrak c)^{2hs}=1$ for every integral $\mathfrak c$ coprime
to $\mathfrak n$, where $h$ is the class number and
$s=|(\mathcal O/\mathfrak n)^\times|$ (with $s=1$ if $\mathfrak n=\mathcal O$).
In particular $\chi$ has finite order on ideals coprime to $\mathfrak n$.
\end{lem}
\begin{proof}
Apply \eqref{eq:links} with $\gamma=tI$, $\mathfrak c=(t)$ and
$\mathfrak a=\mathfrak b$, to an index $\mathfrak a$ with
$f_{\mathfrak a}\ne0$. This gives the first formula. For $\mathfrak c$
coprime to $\mathfrak n$ we have $\mathfrak c^h=(t)$ with $t$ integral,
and $t^s\equiv1\bmod\mathfrak n$. Hence
$\chi(\mathfrak c)^{hs}=\chi((t^s))=\pm1$.
\end{proof}

Let $\A_{F,f}$ be the finite adeles and
\[
 \mathcal K_1=\left\{\m abcd\in\GL_2(\widehat{\mathcal O}):
 c\equiv0,\ d\equiv1\bmod\mathfrak n\right\}.
\]
Choose finite ideles $t_{\mathfrak a}$ representing the ideals, of
valuation $v(\mathfrak a)$ at each $v$, multiplicatively in
$\mathfrak a$ by means of fixed uniformizers. Put
$\delta_{\mathfrak a}=\diag(t_{\mathfrak a},1)$, and let $+$ denote
positivity of the determinant at all real places.

\begin{lem}\label{lem:r2_adelic}
\begin{enumerate}
\item Every $x\in\GL_2(\A_{F,f})$ has the form
\[
 x=\gamma\delta_{\mathfrak a}k,\qquad
 \gamma\in\GL_2^+(F),\quad k\in\mathcal K_1 .
\]
\item Let $(f_{\mathfrak a})$ satisfy the law of \eqref{eq:links} for
$\mathfrak c=\mathcal O$. Then
$\mathcal F(\gamma\delta_{\mathfrak a}k)=f_{\mathfrak a}|\gamma^{-1}$,
a function of the archimedean variables, is well defined and right
$\mathcal K_1$-invariant, and $\mathcal F(\eta x)=\mathcal F(x)|\eta^{-1}$
for $\eta\in\GL_2^+(F)$. The law of \eqref{eq:links} for all nonzero
integral $\mathfrak c$ is equivalent to
\begin{equation}\label{eq:central}
 \chi(\mathfrak c)\mathcal F(t_{\mathfrak c}^{-1}x)=\mathcal F(x)
 \qquad((\mathfrak c,\mathfrak n)=1).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
\proofstep{Decomposition}
Use the determinant ideal $\mathfrak a$ of $x$, and remove the remaining
unit of the determinant on the right by a diagonal element of
$\mathcal K_1$. It suffices to approximate the resulting matrix times
$\delta_{\mathfrak a}^{-1}$ by $\SL_2(F)$ modulo the open subgroup
$\delta_{\mathfrak a}\mathcal K_1\delta_{\mathfrak a}^{-1}\cap\SL_2(\A_{F,f})$.
First, $F$ is dense in $\A_{F,f}$: clear denominators with an integer
and apply the Chinese remainder theorem, including the primes of that
integer. Next, for $\m abcd\in\SL_2(\A_{F,f})$ left multiplication by
$\m1u01$, $u_v\in\{0,1\}$, makes the upper left entry $a+uc$ an idele:
where the matrix lies in $\GL_2(\mathcal O_v)$ take $u_v\in\{0,1\}$
with $a_v+u_vc_v\in\mathcal O_v^\times$, and at the finitely many other
places take $u_v=0$ if $a_v\ne0$ and $u_v=1$ otherwise.
Elimination now reduces to $\diag(t,t^{-1})$, which is a product of
elementary matrices since
\[
 \m1t01\m10{-1/t}1\m1t01=\m0t{-1/t}0,
\]
and the same expression at $t=-1$ may be multiplied in. Approximating the
finitely many elementary entries gives the density.

\proofstep{The function $\mathcal F$}
If $\gamma\delta_{\mathfrak a}k=\gamma'\delta_{\mathfrak b}k'$, then
$\gamma^{-1}\gamma'=\delta_{\mathfrak a}kk'^{-1}\delta_{\mathfrak b}^{-1}$
satisfies \eqref{eq:links} with $\mathfrak c=\mathcal O$, so
$f_{\mathfrak a}|\gamma^{-1}=f_{\mathfrak b}|\gamma'^{-1}$. Invariance
and equivariance follow from Lemma~\ref{lem:r2_slash}.

\proofstep{Equivalence with \eqref{eq:central}}
A link requires $(\mathfrak c,\mathfrak n)=1$ by the condition on
$\gamma_{22}$. Checking entries, determinant and the condition
$(\gamma_{21},\gamma_{22})\equiv(0,1)$ locally, using
$t_{\mathfrak c,v}=1$ at $v\mid\mathfrak n$, a link is equivalent to
\[
 \gamma=t_{\mathfrak c}\delta_{\mathfrak a}k\delta_{\mathfrak b}^{-1},
 \qquad k\in\mathcal K_1,\quad\gamma\in\GL_2^+(F).
\]
This gives
$\mathcal F(t_{\mathfrak c}^{-1}\delta_{\mathfrak b})=f_{\mathfrak a}|\gamma$.
Conversely, factoring $t_{\mathfrak c}^{-1}\delta_{\mathfrak b}$ by
part~(1) always gives such a link, after inverting its rational factor.
Hence the equivalence holds at $x=\delta_{\mathfrak b}$, and then for all
$x$ by equivariance.
\end{proof}

\begin{prop}\label{prop:F}
The families with these fixed data form a finite-dimensional space on
which \eqref{eq:field} are commuting endomorphisms. If every simultaneous
system has, at \emph{each} good place, the trace of Frobenius of a single
finite-image complex representation of dimension two for that system,
then there is $m>0$ such that every eigenvalue of every $T_{\mathfrak p}$,
$\mathfrak p\nmid\mathfrak n$, on the space lies in $\Z[\zeta_m]$.
\end{prop}
\begin{proof}
\proofstep{Reduction to finitely many components}
The principal ideals with totally positive generators have finite index
in the group of fractional ideals, by \cite[Thm.~4.4]{Milne} and the
finitely many possible signs. For $\mathfrak a/\mathfrak b=(t)$ with $t$
totally positive, $\gamma=\diag(t,1)$ in \eqref{eq:links} determines
$f_{\mathfrak b}$ from $f_{\mathfrak a}$. Thus only finitely many
components need be retained. For each retained $\mathfrak a$ the law
with $\mathfrak b=\mathfrak a$, $\mathfrak c=\mathcal O$ gives a fixed
principal congruence subgroup, with defining ideal inside
$\mathcal O\cap\mathfrak a\cap(\mathfrak n/\mathfrak a)\cap\mathfrak n$.

\proofstep{Finite dimension}
We apply Harish-Chandra's finiteness theorem in the form
\cite[\S\S3.1, 4.6 and Thm.~8.4, p.~23]{Borel}. The connected semisimple
real group is $\SL_2(F\otimes_\Q\R)$, the real points of the restriction
of scalars of $\SL_2$. The subgroup just obtained is arithmetic, since it
has finite index in the integral group in the regular representation on
$\mathcal O^2$ in an integral basis. Lift a component to
$g\mapsto(f_{\mathfrak a}|g)(0,1)$ on this group. By transitivity this
is injective; it is left invariant by the subgroup, and by
Lemma~\ref{lem:r2_slash} it is of a fixed one-dimensional right type
under $\prod\mathrm{SO}(2)\times\prod\mathrm{SU}(2)$. The coordinate
growth implies moderate growth on the group: at the base point
\[
 y'^{-1}=|c|^2+|d|^2,\qquad
 1=|ad-bc|\le (|a|^2+|b|^2)^{1/2}(|c|^2+|d|^2)^{1/2},
\]
which bounds $y'$, and then $x'$, polynomially in the entries.

\proofstep{The center acts by scalars}
The displayed Laplacians commute with slash. In the real case
substitute $z'=gz$ and the phase $m=((cz+d)/|cz+d|)^{-k}$ in
$-4y^2\partial_z\partial_{\bar z}+iky(\partial_z+\partial_{\bar z})$.
With $u=cz+d$,
\[
 \partial_z\log m=-\frac{kc}{2u},\qquad
 \partial_{\bar z}\log m=\frac{kc}{2\bar u}.
\]
The terms without derivatives of the function cancel; the coefficient of
its $z'$ derivative divided by $m$ is
$(iky-2kcy^2/\bar u)\det(g)/u^2=iky'$, the same holds for $\bar z'$, and
the mixed term is $-4(y')^2$. In the complex case the metric
$(|dx|^2+dy^2)/y^2$ is invariant. Translations and complex dilations
preserve it, and $\m0{-1}10$ acts by Euclidean inversion followed by an
orthogonal reflection, whose differential scales lengths by
$1/(|x|^2+y^2)$ as it scales height. These matrices and scalars generate
by elimination. The negative metric Laplacian computed from the volume
density $y^{-3}$ is $\Delta_{\C}$.

Each central differential operator on the group induces an invariant
operator on these functions, since it commutes with both translations,
including the prescribed right compact action. This identification is
local, via the smooth section taking $(0,1)$ to $(x,y)$ by translation
and positive dilation. Its highest symbol at the base point is invariant
under the compact stabilizer, since the scalar action on the fiber
cancels in the symbol. Such polynomials are polynomials in the squared
lengths of the separate covectors, since each factor acts transitively
on its unit sphere: by rotations in the real case, and by unitary
conjugation on traceless Hermitian matrices in the complex case (for the
latter, diagonalize and adjust the diagonalizing matrix by a scalar to
determinant one). Restriction to one axis per factor is therefore even
in each coordinate and determines the polynomial. Subtract a polynomial
in the displayed Laplacians with the same leading symbol; the two symbols
agree everywhere by transitivity. Induction on the order, starting with
the fact that invariant functions are constant, gives a polynomial in
these Laplacians. Thus the center acts by fixed scalars, with a common
annihilator of finite codimension, and all hypotheses of the finiteness
theorem hold. By Lemma~\ref{lem:r2_charorder}, $\chi$ moreover has
finite order on ideals coprime to $\mathfrak n$ when the space is nonzero.

\proofstep{Stability under $T_{\mathfrak p}$}
Let $\mathcal F$ be the function of Lemma~\ref{lem:r2_adelic}. At a good
place sum the right translates of $\mathcal F$ by the $q+1$ right cosets
of integral matrices of determinant valuation one, and divide by
$\sqrt q$. The column lattice argument of \eqref{eq:right} works over
the local valuation ring with uniformizer $\varpi$. Left permutation of
the cosets gives right invariance, and left equivariance and
\eqref{eq:central} persist. At $\delta_{\mathfrak a}$ the first $q$
representatives $\m{\varpi}u01$ give the translates by $\beta$ in
\eqref{eq:field}. Indeed choose $\beta\in\mathfrak a$ with
$\beta\equiv-t_{\mathfrak a,\mathfrak p}u\bmod\mathfrak a\mathfrak p$
locally. Then
\[
 \m1\beta01\delta_{\mathfrak a}\m{\varpi}u01\in
 \delta_{\mathfrak a\mathfrak p}\mathcal K_1,
\]
the matrix $\m{\varpi}u01$ being inserted only at $\mathfrak p$. The
choices run through $\mathfrak a/\mathfrak a\mathfrak p$, since
reduction of an ideal modulo one prime agrees with local reduction by the
Chinese remainder theorem. The remaining representative
$\diag(1,\varpi)$ gives $t_{\mathfrak p}\delta_{\mathfrak a/\mathfrak p}$
and contributes the term $\chi(\mathfrak p)f_{\mathfrak a/\mathfrak p}$
by \eqref{eq:central}.

By Lemma~\ref{lem:r2_adelic}, the new components therefore satisfy
\eqref{eq:links} and the principal congruence condition. Smoothness,
the differential equations and the growth follow from
\eqref{eq:field}. For each cusp the rational translations composed with
its matrix still lie in $\SL_2(F)$, so their means vanish on a common
period sublattice. Operators at distinct places commute since the right
translations do.

\proofstep{Eigenvalues}
Each individual eigenvalue occurs on a simultaneous eigenvector by the
descending eigenspace argument of Section~\ref{sec:global}, and there
are only finitely many joint tuples by the separating projections used
there. For each tuple the hypothesis puts its traces in the cyclotomic
ring of the exponent of the finite image. Take $m$ to be the product of
the finitely many exponents, with empty product one.
\end{proof}

Over $F$ distinct primes can have the same norm. The argument of
Proposition~\ref{prop:comparison} alone then compares products over a
rational prime and need not separate their individual factors.
In Subsection~\ref{sec:separate} we resolve this ambiguity by twisting,
starting from a weaker trace hypothesis.

\section{The missing arithmetic step}\label{sec:missing}
\sectionopening{In this section, we give one approach to the Artin matching hypothesis in the last part of Theorem~\ref{th:reduction}, which is a condition of global compatibility. In Subsection~\ref{sec:r2_powers} we show that three conditions \textup{(C1)}--\textup{(C3)} on the field generated by the traces imply that it is a number field (Proposition~\ref{prop:powers}). In Subsection~\ref{sec:jumps} we prove the common denominator required in \textup{(C2)} from two estimates \textup{(I)} and \textup{(II)} (Theorem~\ref{th:jumps}). Section~\ref{sec:samplecriterion} deduces these estimates, and \textup{(C3)}, from Hypotheses~\ref{hyp:one}--\ref{hyp:power}.}

The strategy of constructing a compact parameter by rank-two
correlations, separating prime traces by rounded values, and studying
translated trace relations is due to the anonymous author
\emph{constantterm} \cite{CT}. We give proofs of the stated
implications and make explicit the analytic and arithmetic hypotheses
that remain to be proved.

\subsection{A reduction by powers of the trace}\label{sec:r2_powers}
\sectionopening{In this subsection, we state the conditions \textup{(C1)}--\textup{(C3)} on the power traces $t_{p,r}$ and prove that they make $L=E(t_p:p\in\mathcal P)$ a number field (Proposition~\ref{prop:powers}). Unlike a criterion that requires an algebraic field of coefficients as a hypothesis, the conditions are formulated over rational function fields. Condition \textup{(C2)} is reduced to estimates in Subsection~\ref{sec:jumps}.}

Fix a cofinite set $\mathcal P$ of good primes and write
\[
 t_p=b_p,\qquad d_p=\psi(p),\qquad E=\Q(\psi),\qquad
 L=E(t_p:p\in\mathcal P).
\]
The \emph{power traces} are
\[
 t_{p,r}=\alpha_p^r+\beta_p^r,\qquad
 \alpha_p+\beta_p=t_p,\quad \alpha_p\beta_p=d_p ;
\]
for example $t_{p,2}=b_{p^2}-d_p$. A set $S$ of primes is \emph{sparse} if
$\#\{p\in S:p\le X\}=O(X^{1/8})$. The following three
conditions are hypotheses on the given system, not consequences of the
eigenvalue equation.

\begin{enumerate}
\item[\textup{(C1)}] There is a uniform $B$ such that for every
intermediate field $E\subseteq K\subseteq L$: if $t_p\notin K$ and
$t_q\in K$ for all $q\in\mathcal P$ with $q\le p/\exp(1)$, then $p\le B$.
\item[\textup{(C2)}] Suppose $L$ is finitely generated over $E$ with a
nonempty transcendence basis chosen from the $t_p$, and distinguish one
basis element $x$. Adjoin a formal indeterminate $c$ over $L$, let $k$
be generated over $E$ by $c$ and the other basis elements, and put
$u=(x-c)^{-1}$. Consider the rational function coordinates of the $t_p$
in a basis of $L(c)$ over $k(u)$. Then there is a nonzero polynomial
$D\in k[U]$ divisible by all their reduced denominators outside a sparse
set of primes. Here the basis is obtained by extending any one basis of
$L$ over the field generated by the original transcendence basis, chosen
before adjoining $c$; it suffices that the condition hold for one such
choice.
\item[\textup{(C3)}] In the setting of \textup{(C2)}, whenever a
finite-dimensional $k$-subspace $V\subset L(c)$ contains the $t_q$
outside a sparse set, then for each $p\in\mathcal P$ it contains
$t_{p,r}$ for all sufficiently large $r$, with a bound on $r$ allowed to
depend on $p$ and $V$.
\end{enumerate}

\begin{prop}\label{prop:powers}
Under these three conditions $L$ is a number field. If additionally
for each $p$ some integer $D_p>0$ makes $D_p t_{p,r}$ integral for
all large $r$, then both inverse roots are algebraic integers.
\end{prop}
\begin{proof}
\proofstep{Finite generation}
Let $K$ be generated by the $t_p$ with $p\le B$. If some $t_p\notin K$,
the least such $p$ contradicts \textup{(C1)}. Thus $L/E$ is finitely
generated.

\proofstep{Transcendence degree zero}
Suppose that the transcendence degree is positive, and take a maximal
algebraically independent subset of the finitely many generators. Over
the field it generates the remaining generators are algebraic, so this
extension is finite. A basis stays a basis after adjoining $c$: clear
denominators and compare coefficients for independence; its span is then a finite-dimensional domain over $k(u)=k(x)$, hence a
field.

Each original coordinate is a rational function of $x$ with coefficients
independent of $c$. Substituting $x=c+1/u$ makes it regular at
$u=\infty$, since no nonzero denominator vanishes at the indeterminate
$c$; hence its numerator degree in $u$ is at most its denominator
degree. By \textup{(C2)}, outside the sparse set all coordinates have the
form $A(u)/D(u)$ with $\deg A\le\deg D$. Consequently the $k$-span $V$
of the products of the basis vectors with $u^j/D(u)$, $0\le j\le\deg D$,
contains all these traces. By \textup{(C3)}, $V$ contains $t_{p,r}$ for
all large $r$, also for the prime with $t_p=x$.

But $t_{p,r}=P_r(t_p)$ with
\[
 P_0=2,\qquad P_1=X,\qquad P_{r+1}=XP_r-d_pP_{r-1},
\]
and $P_r$ is monic of degree $r$ over $E$ for $r\ge1$. A nontrivial
linear dependence over $k$ among distinct values $P_r(x)$ would give a
nonzero polynomial vanishing at $x$, by the term of highest degree. This
contradicts transcendence of $x$ over $k$. Thus $L/E$ is finite, and
$E$ is cyclotomic.

\proofstep{Integrality}
Enlarge $D_p$ by an integer factor to include the finitely many initial
powers; this is possible by clearing the leading coefficients of their
integer polynomial equations. The monic triangular relations express
$t_p^j$ as a $\Z[d_p]$-linear combination of $1$ and $t_{p,r}$,
$1\le r\le j$. Hence $D_pt_p^j$ is integral for every $j$. In the
fractional ideal factorization in $L$ this says
\[
 v(D_p)+j\,v(t_p)\ge0\qquad(j\ge1)
\]
at every finite place when $t_p\ne0$. Thus $t_p$ is integral, also
trivially when $t_p=0$. Both inverse roots satisfy $X^2-t_pX+d_p=0$.
Integrality is transitive here, since adjoining finitely many roots of
monic equations successively gives a finite $\Z$-module, on which
multiplication satisfies its monic characteristic equation.
\end{proof}

In rank two this eliminates the need for a general theorem about sums
of geometric sequences.
Condition \textup{(C1)} already requires uniform control as the
coefficient field varies. Condition \textup{(C2)} bounds poles of
rational functions simultaneously, and \textup{(C3)} transfers a
statement about a large set of primes to powers at one given prime.

In Section~\ref{sec:samplecriterion} we give sufficient sampling
estimates, but we do not establish them for an arbitrary primitive form.
Even a fixed number field and integral traces would still require
control of all conjugates to use the finite-image criterion.

\subsection{Two estimates that force a common denominator}\label{sec:jumps}
\sectionopening{In this subsection, we prove the combinatorial part of \textup{(C2)} in Proposition~\ref{prop:powers}, conditional on the two quantitative estimates \textup{(I)} and \textup{(II)}: these give one polynomial divisible by all denominators outside a sparse set (Theorem~\ref{th:jumps}). The proof permits several denominators at a prime and applies also to denominators of algebraic numbers. The estimates are deduced from the sampling hypotheses in Propositions~\ref{prop:r2_I} and~\ref{prop:r2_II}.}

Write $\ell_p=\log p$; all indices below are rational primes. For each
$p$ take a finite, possibly empty, set $\mathcal D_p$ of nonzero monic
polynomials over a fixed field, and put
\[
 h_p=\max_{d\in\mathcal D_p}\deg d,
\]
with empty maximum zero. For polynomials $P,a,b$ write
\[
 a\preceq_P b\iff v_\pi(a)\le v_\pi(b)\ \text{for every monic irreducible }\pi\mid P,
\]
and $a\sim_P b$ if equality holds at all these $\pi$.

We use the following two estimates. Each bounds the total logarithmic
weight of the primes at which a degree or a multiplicity increases.

\begin{enumerate}
\item[\textup{(I)}] There are constants $K,C\ge1$ such that for
$H\ge K$, $1\le s\le H$,
\[
 \sum_{p\in T}\ell_p\le e^{Cs}
\]
whenever each $p\in T$ satisfies
\[
 \ell_p\le H,\quad KH<h_p\le 2KH,\qquad
 \#\{q:\ell_q\le\ell_p-s,\ h_q>H\}\le e^{\ell_p/2}.
\]
\item[\textup{(II)}] For each set $O$ of primes with sparse complement
there exists $C\ge 2$ such that for every positive integer $M$ and
all sufficiently large real $X$ the following holds uniformly.
Take $D,P$ nonzero with $\deg P\ge1$ and take $H,s$ satisfying
\[
 X\le H^M,\quad \deg P\le H\le X^M,\quad X^{-M}\le s\le1,\qquad
 h_q\le H\quad(q\in O,\ X\le\ell_q\le CX).
\]
For $T\subset O$ require for each $p\in T$ that
$X/8\le\ell_p\le X$ and $d\sim_P DP$ for some $d\in\mathcal D_p$, and
that of the primes $q\in O$ with $\ell_q\le\ell_p+s$, at most
$e^{\ell_p/2}$ violate, for at least one $d'\in\mathcal D_q$, the
condition
\[
 d'\preceq_P D\quad(\ell_q<\ell_p),\qquad
 d'\preceq_P DP\quad(\ell_q\ge\ell_p).
\]
Then
\[
 \sum_{p\in T}\ell_p\le \left(\frac{2H}{s\deg P}\right)^C .
\]
\end{enumerate}
The uniformity in $P$ and $D$ is essential. In particular $D$ need
not have bounded degree.

\begin{thm}\label{th:jumps}
Under \textup{(I)} and \textup{(II)} there are a nonzero polynomial $D_0$
and a set $O$ of primes with sparse complement such that
$d\mid D_0$ for every $p\in O$ and every $d\in\mathcal D_p$.
\end{thm}

\begin{proof}
\proofstep{Step 1: a bound on degrees outside a sparse set}
Fix $B\ge\max(2K,2)$ larger than all $h_p$ with
$\ell_p\le\max(1,e^C)$, where $C$ is from \textup{(I)}. Then
\[
 h_p\le B^n\qquad(\ell_p\le n,\ n\in\Z_{\ge1}).
\]
Indeed, if this holds at $n$ but $h_p>B^{n+1}$ for some $p$ with
$\ell_p\le n+1$, apply \textup{(I)} with $H=h_p/(2K)>B^n\ge n+1$, $s=1$,
$T=\{p\}$. Every $q$ with $\ell_q\le\ell_p-1\le n$ has $h_q\le B^n<H$, so
the count in \textup{(I)} is zero.
Thus $\ell_p\le e^C$, contradicting the choice of $B$.

Put $a=1/(16C)$. We claim that some integer $N\ge2$ gives
\[
 \#\{p:\ell_p\le n,\ h_p>\ell_p^N\}\le e^{n/8}
 \qquad(n\ge n_0,\ n\in\Z).
\]
Choose $n_0$ large in terms of $B,K,C$ only, as specified below, and $N$
so large that $K(1-a)^N\le1$ and $h_p\le\ell_p^N$ for
$2\le\ell_p\le n_0$. The base case holds since fewer than $e^2$ primes
have $\ell_p<2$. In the step from $n$ to $n+1$ put
\[
 H=((1-a)n)^N,\qquad s=1+an .
\]
For large $n$, uniformly in $N\ge2$, $H\ge\max(K,n+1,s)$. A new
exceptional prime has $h_p>KH$. If $\ell_q\le\ell_p-s$ and $h_q>H$, then
$\ell_q\le(1-a)n$ and $h_q>\ell_q^N$; by induction there are at most
$e^{n/8}<e^{\ell_p/2}$ such $q$. The same bound holds on replacing $H$
by $2^jH$, $j\ge0$. Split $h_p>KH$ into the intervals
$(2^jKH,2^{j+1}KH]$; by the first bound at most $1+(n+1)\log_2 B$ of
them are needed. Applying \textup{(I)} in each, the number of new
exceptional primes is at most
\[
 (1+(n+1)\log_2 B)e^{C+n/16}
 \le (e^{1/8}-1)e^{n/8}
\]
once $n_0$ is large, independently of $N$. This proves the claim.
Taking ceilings of real endpoints gives a set $O$ with sparse complement
on which $h_p\le\ell_p^N$.

\proofstep{Step 2: a factor of high multiplicity is rare}
Use $C$ from \textup{(II)} for this $O$ and put $M=2N+2$. Choose a large
$X_0$ depending only on $N$, $C$ and the bound on $X$ in \textup{(II)}.
Let $D$ be the least common multiple of all $d\in\mathcal D_p$ with
$p\in O$, $\ell_p\le X_0$. Fix an irreducible $\pi$, write
$m=v_\pi(D)$ and set
\[
 A_j=\{p\in O:\exists d\in\mathcal D_p,\ v_\pi(d)\ge m+j\},
 \qquad j\ge1.
\]
We claim that for every $Y$
\begin{equation}\label{eq:levels}
 \#\{q\in A_j:\ell_q\le Y\}\le e^{Y/4}/j.
\end{equation}
If not, it fails with $Y=\ell_p$ for some $p\in A_j$, namely the largest
counted prime. Among all failures choose $(p,j)$ minimizing
$\ell_p+1/j$; this exists since $j\le\ell_p^N$ whenever $p\in A_j$, so
bounded values give finitely many candidates. Put $X=\ell_p>X_0$. By
minimality, applied to the largest member, for any $i\ge1$ every subset
of $A_i$ with $\ell_q\le Y$ and $\ell_q+1/i<X+1/j$ has at most
$e^{Y/4}/i$ elements.

Apply \textup{(II)} with $P=\pi$, with $\pi^{m+j-1}$ in place of $D$,
$H=X^M$, $s=X^{-M}$ and
\[
 T=\{q\in A_j\setminus A_{j+1}:X/8\le\ell_q\le X\}.
\]
Here $\deg\pi\le X^N$, since $\pi$ divides some $d\in\mathcal D_p$
with $p\in A_j\subset O$, so $\deg\pi\le h_p\le\ell_p^N$; and
$(CX)^N\le H$ for large $X$. For each $q\in T$ some $d\in\mathcal D_q$
has exact exponent $m+j$. The primes violating the condition of
\textup{(II)} for it lie in the union of the earlier members of $A_j$
and the members of $A_{j+1}$ with logarithm at most $\ell_q+s$. Both
sets satisfy the strict comparison above, since $s<1/j-1/(j+1)$ by
$j\le X^N$. Their total size is at most
$2e^{(\ell_q+1)/4}\le e^{\ell_q/2}$ for $X$ large. Thus
\[
 |T|\le (8/X)(2 X^{2M})^C\le e^{X/8}.
\]
At most $e^{X/8}$ primes have logarithm below $X/8$, and all members of
$A_{j+1}$ with logarithm at most $X$ satisfy the strict comparison.
Hence the count in $A_j$ up to $X$ is at most
\[
 2e^{X/8}+e^{X/4}/(j+1)\le e^{X/4}/j ,
\]
since $j(j+1)\le X^N(X^N+1)$ and exponentials dominate powers. All lower
bounds on $X_0$ here are independent of $\pi,m,j$. This contradiction
proves \eqref{eq:levels}.

\proofstep{Step 3: no excess factor persists}
Put $P_d=d/\gcd(d,D)$, taken monic. For any nonconstant $P$,
\[
 \#\{q\in O:\ell_q\le Y,\ \gcd(P_d,P)\ne1\text{ for some }d\in\mathcal D_q\}
 \le(\deg P)e^{Y/4},
\]
by summing \eqref{eq:levels} at $j=1$ over the distinct irreducible
factors of $P$.

Suppose $\deg P_d>0$ occurs at arbitrarily large primes of $O$. Choose
an integer $M'>\max(N+1,2C)$, and restrict to $\ell_p\ge X_1$ in $O$
for a sufficiently large $X_1$ depending also on $D$. Choose $(p,d)$
with $\deg P_d/\ell_p^N$ greater than half its positive supremum, which
is at most one. Set $X=\ell_p$, $P=P_d$. For $q\in O$ with
$X\le\ell_q\le CX$ every $d'\in\mathcal D_q$ satisfies
\[
 \deg d'\le\deg D+\deg P_{d'}\le\deg D+2C^N\deg P
 \le X^{1/M'}\deg P.
\]
Apply \textup{(II)} at $M'$ to $T=\{p\}$ with this $D,P$,
$H=X^{1/M'}\deg P$ and $s=1$; indeed $X\le H^{M'}$ and
$H\le X^{N+1}\le X^{M'}$. At the factors of $P$, $d$ has exactly the
multiplicities of $DP$. Every violation of the condition involves a
common factor of $P_{d'}$ and $P$, so there are at most
$X^N e^{(X+1)/4}\le e^{X/2}$ of them. We obtain $X\le (2X^{1/M'})^C$,
impossible for large $X_1$. Thus $D$ suffices above a fixed bound, and
including the finitely many remaining denominators finishes the proof.
\end{proof}

For the application to Proposition~\ref{prop:powers} take for
$\mathcal D_p$ the singleton consisting of the least common denominator
of all coordinates of $t_p$, and the empty set outside $\mathcal P$.
The same argument works for positive integer denominators, with degree
$\log_2 d$ and irreducible factors the rational primes: the proof used
only unique factorization and an additive degree at least one on
irreducible elements.

\section{A conditional common field from three sampling estimates}
\label{sec:samplecriterion}
\sectionopening{In this section, we replace the algebraic conditions \textup{(C1)}--\textup{(C3)} of Proposition~\ref{prop:powers} by three explicit estimates on real numbers, Hypotheses~\ref{hyp:one}, \ref{hyp:flag} and~\ref{hyp:power} (Subsection~\ref{sec:r2_hyps}), and prove that they place all traces in one number field (Theorem~\ref{th:sample}). The proof constructs an ordered field $\Omega$ and a subfield $k$ from an ultrafilter (Subsection~\ref{sec:r2_aux}, Lemmas~\ref{lem:r2_omega} and~\ref{lem:descent}), simultaneous approximations (Subsection~\ref{sec:r2_approx}, Lemmas~\ref{lem:r2_apart}, \ref{lem:r2_spread} and~\ref{lem:boxes}), and sets of real numbers adapted to subspaces (Subsection~\ref{sec:r2_subspaces}, Lemmas~\ref{lem:r2_rank}--\ref{lem:r2_scalar}); none of these steps uses the arithmetic of a Hecke eigenvalue.\par
Subsection~\ref{sec:r2_deduce} deduces the estimates \textup{(I)} and \textup{(II)} of Subsection~\ref{sec:jumps} (Propositions~\ref{prop:r2_I} and~\ref{prop:r2_II}), and Subsection~\ref{sec:r2_transfer} proves condition \textup{(C3)} (Lemma~\ref{lem:power}) and Theorem~\ref{th:sample}. The hypotheses are studied further in Sections~\ref{sec:onescale}, \ref{sec:entropy} and~\ref{sec:artificial}.}

Fix one primitive form and a cofinite set $\mathcal P$ of good primes.
For the two inverse roots, $d_p=\alpha_p\beta_p=\psi(p)$ is a root of
unity of order dividing a fixed $m$. Define
\begin{equation}\label{eq:realproj}
 g_{p,r}=\Re t_{p,r}+2\Im t_{p,r},\qquad g_p=g_{p,1}.
\end{equation}
Only this single real projection will be needed.

\begin{lem}\label{lem:r2_realproj}
For $p\in\mathcal P$ and $r\ge0$,
\[
 \overline{t_{p,r}}=d_p^{-r}t_{p,r},\qquad
 g_{p,r}=\tfrac12\big((1-2i)+(1+2i)d_p^{-r}\big)t_{p,r},
\]
the multiplier $\tfrac12((1-2i)+(1+2i)d_p^{-r})$ is nonzero, and
$g_{p,mj}=t_{p,mj}\in\R$ for $j\ge0$.
\end{lem}
\begin{proof}
Lemma~\ref{lem:adj} gives $\bar t_p=d_p^{-1}t_p$ by normality. The
recurrence for the power traces and $\bar d_p=d_p^{-1}$ give
$\overline{t_{p,r}}=d_p^{-r}t_{p,r}$ by induction, starting at
$t_{p,0}=2$; no bound on the individual roots is needed. The formula for
$g_{p,r}$ follows from $\Re t+2\Im t=\frac12(t+\bar t)-i(t-\bar t)$. If
the multiplier vanished, then $d_p^r=(3-4i)/5$, which is impossible:
the sum of this number and its inverse is $6/5$, a rational noninteger,
whereas a root of unity and its inverse are algebraic integers. Finally
$d_p^{mj}=1$.
\end{proof}

\subsection{The three sampling hypotheses}\label{sec:r2_hyps}
\sectionopening{In this subsection, we define the rounding maps $F_B$ and $R_B$, the conditions \eqref{eq:full} and \eqref{eq:sep}, and state Hypotheses~\ref{hyp:one}, \ref{hyp:flag} and~\ref{hyp:power} and Theorem~\ref{th:sample}. The proof of Theorem~\ref{th:sample} occupies Subsections~\ref{sec:r2_aux}--\ref{sec:r2_transfer}.}

A tuple $B=(\lambda_i)_{i=1}^a$ of real numbers and a modulus $b=2^t$
give the two maps $\R\to(\Z/b\Z)^a$
\[
 F_B(x)=(\lfloor\lambda_i x\rfloor\bmod b)_i,\qquad
 R_B(x)=(\lfloor\lambda_i x+1/2\rfloor\bmod b)_i .
\]
Write $H_B=a\log b$; the empty tuple gives a constant map. We use
nested subtuples $B_0\supset\cdots\supset B_L=\varnothing$, all with
the same modulus, with $L$ fixed, and integer levels $n\to\infty$.
Write $H_j=H_{B_j}$ and $H=H_0$. In all three hypotheses require
\begin{equation}\label{eq:full}
 \begin{gathered}
 0<H\le n,\qquad \log n=o(t),\qquad t=o(H),\qquad
 2^{-n/4}\le|\lambda_i|\le2^{n/4},\\
 \sup_{x,c,y}\#\{0\le h<4^n:h\in\Z,\ F_{B_j}(x+ch/2^n)=y\}
 \le 4^n \exp(-H_j+o(H))\qquad(0\le j\le L),
 \end{gathered}
\end{equation}
where $2^{-n/8}\le |c|\le 2^{n/8}$, $x\in\R$ and $y\in(\Z/b\Z)^{\#B_j}$.
For a finite set $U\subset\R$ write
\[
 N_j(U,g)=\#\{R_{B_j}(ug):u\in U\}.
\]

A prime $p$ satisfies the \emph{separation condition} at step $j<L$
with tolerance $\eta>0$ if there is a set
$U_{pj}\subset[-2^{n/2},2^{n/2}]$ with
\begin{equation}\label{eq:sep}
 N_j(U_{pj},g_p)=|U_{pj}|=e^{H_j-H_{j+1}},\qquad
 N_{j+1}(U_{pj},g_p)\le e^{\eta H}.
\end{equation}
All prime counts in the following hypotheses are restricted to
$\mathcal P$, which is fixed before the hypotheses are stated. Fix
$A,M,X,L,s,p,r,T$ as applicable before taking a sequence. The levels
$n,n_0,t$, the tuples, the real shifts, the sets $U_{pj},U_*,U$ and the
exceptional subsets in the counts may vary along the sequence. It
suffices that the indicated sets exist for arbitrarily large terms of
such a sequence.

\begin{hyp}[One step]\label{hyp:one}
For every fixed $A\ge2$ there exist $C\ge2$ and $\eta>0$ with the
following property. Use $L=1$, $n\le AH$, $s\ge1$.
Suppose a finite set $T$ satisfies \eqref{eq:sep} at $j=0$ and for
each $p\in T$ at most $\sqrt p$ primes $q$ with $\ell_q\le\ell_p-s$
have $N_0(U_{p0},g_q)>e^{\eta H}$. Then
$\sum_{p\in T}\ell_p\le e^{Cs}$.
\end{hyp}

\begin{hyp}[Several steps]\label{hyp:flag}
For every fixed $A\ge2$ there are $C\ge2$ and $\eta>0$ such that
for every integer $M\ge1$ and sufficiently large $X$, the following
holds for $1\le L\le X^M$ and $X^{-M}\le s\le1$. In addition to
\eqref{eq:full} suppose there is an integer $n_0$ with
\[
 H\le n_0\le AH,\qquad 2n_0\le n\le e^{2X}H,\qquad
 2^{-n_0/4}\le|\lambda_i|\le2^{n_0/4}.
\]
Suppose numbers $a_l$ and a set $U_*$ are given by
\[
 \left|a_l-2^{n_0+lt-t}\right|\le 2^{n_0/2},\qquad
 U_*=\left\{\sum_{l=0}^{\lfloor(n-n_0)/t\rfloor+1}
 z_l a_l: z_l\in\Z,\ 0\le z_l<b\right\}.
\]
Require at most $e^{2X+Y/4}$ primes $q$ with $\ell_q\le Y$ to have
$N_0(U_*,g_q)>e^{\eta H}$ for every $0\le Y\le CX$.
Suppose the finite set $T$ lies in $X/8\le\ell_p\le X$ and at each
$j<L$ meets \eqref{eq:sep} with tolerance $\eta L^{-8}$.
For each $(p,j)$ allow at most $2\sqrt p$ exceptional primes in the
following two requirements together,
\[
 \begin{array}{ll}
 N_j(U_{pj},g_q)\le e^{\eta L^{-8}H} &(\ell_q<\ell_p),\\
 N_{j+1}(U_{pj},g_q)\le e^{\eta L^{-8}H}&
             (\ell_p\le\ell_q\le\ell_p+s).
 \end{array}
\]
Then $\sum_{p\in T}\ell_p\le (2L/s)^C$.
\end{hyp}

\begin{hyp}[Powers]\label{hyp:power}
For fixed $A\ge2$ and $p\in\mathcal P$, there are constants
$\eta>0$ and $r_0$ such that for every fixed $r\ge r_0$ the following
is impossible with $L=1$ and $n\le AH$. A set
$U\subset[-2^{n/2},2^{n/2}]$ has
$N_0(U,g_{p,r})=|U|=e^H$, while at most $p^{r/2}$ primes
$q\le p^{2r}$ have $N_0(U,g_q)>e^{\eta H}$.
\end{hyp}

These hypotheses concern finite sums and counts of real data. In
Hypothesis~\ref{hyp:flag} the elements of $U_*$ have size up to about
$2^n$, whereas the sets $U_{pj}$ lie in $[-2^{n/2},2^{n/2}]$. The
condition on $U_*$ allows the factor $e^{2X}$ in $n/H$. Replacing it by
a constant depending on the size of the prime set, as in
Hypothesis~\ref{hyp:one}, would lose the necessary uniformity.

\begin{thm}\label{th:sample}
Under Hypotheses~\ref{hyp:one}--\ref{hyp:power},
all the $t_p$, $p\in\mathcal P$, belong to a single number field.
\end{thm}
The proof is completed in Subsection~\ref{sec:r2_transfer}. All
applications of the hypotheses below are to tuples constructed
explicitly.

\subsection{An auxiliary field with a prescribed transcendental element}\label{sec:r2_aux}
\sectionopening{In this subsection, we construct from a free ultrafilter an ordered field $\Omega\supset\R$ and an uncountable subfield $k$ (Lemma~\ref{lem:r2_omega}), and show that $k$ preserves linear independence of real algebraic numbers and can be chosen so that a given real number stays transcendental (Lemma~\ref{lem:descent}). Both parts of Lemma~\ref{lem:descent} are used at the end of the proof of Theorem~\ref{th:sample}.}

Fix a free ultrafilter $\mathcal U$ on the positive integers: it
contains the cofinite sets, is stable under supersets and finite
intersections, omits the empty set, and contains exactly one of a set
and its complement. Such a filter is obtained by extending the cofinite
filter to a maximal proper filter by Zorn's lemma; unions of chains
are proper filters, and a set omitted by a maximal filter is disjoint
from one of its members, which proves the complement property. We say
that a property of $\nu$ holds \emph{usually} if the set of $\nu$ where
it holds lies in $\mathcal U$.

\begin{lem}\label{lem:r2_omega}
Let $\mathcal R$ be the ring of real sequences $(a_\nu)$ with
$|a_\nu|\le 2^{\nu^j}$ usually for some positive integer $j$, and
$\mathcal I\subset\mathcal R$ the set of sequences with
$|a_\nu|<2^{-\nu^j}$ usually for every $j$.
\begin{enumerate}
\item $\mathcal I$ is an ideal, and $\Omega=\mathcal R/\mathcal I$ is a
field containing $\R$ via constant sequences. It is ordered by
positivity on a set in $\mathcal U$.
\item The integer sequences with $\log_2(1+|a_\nu|)=o(\nu)$ along
$\mathcal U$ form a subring of $\mathcal R$; such a sequence is zero in
$\Omega$ exactly when it is usually zero. Its fraction field
$k\subset\Omega$ is uncountable.
\end{enumerate}
\end{lem}
\begin{proof}
Products with a sequence in $\mathcal R$ and sums of two elements of
$\mathcal I$ lie in $\mathcal I$, by increasing $j$ to absorb the
bounds. A nonzero class has $|a_\nu|\ge2^{-\nu^j}$ usually for some
$j$, which allows pointwise inversion on that set and zero elsewhere.
The same lower bound shows that the sign of a nonzero class is
independent of the representative. For (2), the sequences are closed
under sums and products, and an integer sequence with $|a_\nu|<1$
usually is usually zero. The sequences $\lfloor a\nu\rfloor$, $0<a<1$,
give distinct elements of $k$.
\end{proof}
We fix representatives $z(\nu)$ for $z\in\Omega$.

\begin{lem}\label{lem:descent}
Every finite $\Q$-independent family of real algebraic numbers remains
$k$-independent. Given any particular real transcendental number $x$,
the ultrafilter can be chosen so that $x$ is transcendental over $k$.
\end{lem}
\begin{proof}
\proofstep{Independence}
After clearing denominators, a relation would have integer coefficients
$a_{i,\nu}$ with $|a_{i,\nu}|\le2^\nu$, not all zero, usually. Take a
number field containing the numbers and multiply them by a common
nonzero integer to make them integral. The resulting linear combination
is nonzero; its norm is a nonzero integer, and each of its other
conjugates is $O(2^\nu)$. Thus the absolute value of the original sum is
at least $2^{-O(\nu)}$, contradicting its vanishing in $\Omega$. Here the
norm is the determinant of multiplication, equivalently the product over
the embeddings with multiplicity \cite[Prop.~2.19, Cors.~2.20--2.21]{Milne}.

\proofstep{Transcendence}
We prove that for every fixed $d\ge1$ there are arbitrarily large
integers $\nu$ with
\begin{equation}\label{eq:gel}
 |P(x)|\ge2^{-\nu^2}\quad\text{for all }0\ne P\in\Z[X],\
        \deg P\le d,\quad \max_i|P_i|\le 2^\nu .
\end{equation}
Otherwise choose violating polynomials for all large $\nu$. Factoring
over $\Q$ gives a primitive irreducible factor $Q_\nu$ with positive
leading coefficient and $|Q_\nu(x)|<2^{-\nu^2/d}$. Indeed a product of
primitive integer polynomials is primitive by reduction modulo every
prime, so the remaining constant is a nonzero integer, and there are at
most $d$ factors counted with multiplicity. Each root has absolute value
at most $1+2^\nu$, by comparing the leading monomial with the geometric
sum of lower powers. Thus the coefficients of $Q_\nu$ are $2^{O_d(\nu)}$,
by expansion in the roots and divisibility of the leading coefficient.

If $Q_\nu\ne Q_{\nu+1}$, they are relatively prime. For degrees $a,b$
respectively, the map
\[
 (A,B)\mapsto A Q_\nu+B Q_{\nu+1},\qquad \deg A<b,\ \deg B<a,
\]
to polynomials of degree $<a+b$ is invertible over $\Q$ by coprimality
and dimension, and its integer matrix has nonzero determinant. The
adjugate expresses that integer as $A Q_\nu+B Q_{\nu+1}$ with
coefficients of $A,B$ of size $2^{O_d(\nu)}$, by the minor expansion.
Evaluation at $x$ gives absolute value less than one for all large
$\nu$, which is impossible. Thus $Q_\nu=Q_{\nu+1}$ eventually, and the
common value vanishes at $x$, also impossible. This proves
\eqref{eq:gel}.

Choose an increasing sequence of $\nu$ satisfying \eqref{eq:gel} with
$d$ increasing to infinity, and take $\mathcal U$ containing its tails.
A polynomial relation over $k$, cleared of denominators, would violate
\eqref{eq:gel} at its fixed degree on a set in $\mathcal U$.
\end{proof}

\subsection{Simultaneous approximation at finite scales}\label{sec:r2_approx}
\sectionopening{In this subsection, we convert independence over $k$ into the lower bound \eqref{eq:apart} at finite $\nu$ (Lemma~\ref{lem:r2_apart}), choose the multipliers $a_i$ so that \eqref{eq:spread} holds (Lemma~\ref{lem:r2_spread}), state the approximate relations \eqref{eq:rel}, and prove the equidistribution statement Lemma~\ref{lem:boxes}. These are the ingredients of Subsection~\ref{sec:r2_subspaces}.}

\begin{lem}\label{lem:r2_apart}
For a finite tuple $w_1,\ldots,w_D\in\Omega$ independent over $k$ there
is an integer $\kappa_0$ such that for every $\kappa\ge\kappa_0$, usually,
\begin{equation}\label{eq:apart}
 \left|\sum_i c_i w_i(\nu)\right|\ge 2^{-\nu^\kappa}
 \quad\left(c_i\in\Z,\quad 0<\max_i|c_i|\le 2^{\nu/\kappa}\right).
\end{equation}
\end{lem}
\begin{proof}
If this fails for arbitrarily large $\kappa$, then by monotonicity it
fails on a set in $\mathcal U$ for every positive integer $\kappa$. For
each $\nu$ take a vector $(c_i)$ violating \eqref{eq:apart} for the
largest $\kappa\le\nu$ admitting one at $\nu$, or zero if none exists.
The chosen $\kappa$ tends to infinity along $\mathcal U$, so the entries
are integer sequences of subexponential size as in the definition of
$k$, not all zero in $k$, while $\sum_ic_iw_i$ represents zero in
$\Omega$. This contradicts independence.
\end{proof}

Choose finitely many fixed tuples, and take $\kappa$ so large that
\eqref{eq:apart} holds for all the independent ones among them and that
all representatives used are bounded by $2^{\nu^\kappa}$ usually. Put
\[
 m_0=\nu^\kappa,\qquad t=\lfloor\nu/(40\kappa)\rfloor,\quad
 b=2^t,\qquad \theta_i(w)=a_i w(\nu)\quad(1\le i\le m_0).
\]

\begin{lem}\label{lem:r2_spread}
For large $\nu$ in the set where \eqref{eq:apart} holds, one can choose
$0\le a_i\le1$ such that for each prescribed independent tuple $w$ of
positive length $D$, with $J=m_0D$ and $\theta(w)\in\R^J$ the vector of
all coordinates $\theta_i(w_j)$,
\begin{equation}\label{eq:spread}
 |h\cdot\theta(w)|\ge b^{-32J}\qquad
 (h\in\Z^J,\quad0<\|h\|_\infty\le b^{12}).
\end{equation}
\end{lem}
\begin{proof}
Choose the $a_i$ independently and uniformly from $[0,1]$. For each $h$
some $i$ has $(h_{ij})_j\ne0$, and the coefficient
$\sum_jh_{ij}w_j(\nu)$ of $a_i$ has modulus at least $2^{-m_0}$ by
\eqref{eq:apart}, since $b^{12}\le2^{\nu/\kappa}$. Holding the other
$a_{i'}$ fixed, the excluded set of $a_i$ is an interval of length at
most $2^{m_0+1}b^{-32J}$. The union over at most $(3b^{12})^J$ vectors
$h$ and finitely many tuples has measure less than one for large $\nu$.
\end{proof}

We also use any fixed finite number of relations
$gy\in\operatorname{span}_k(w_1,\ldots,w_D)$ with $g\in\R$. Clearing
denominators gives positive integers $q$ and integers $c_j$, depending
on $\nu$, all of size $b^{o(1)}$, such that for any fixed $A>0$, on a
set in $\mathcal U$,
\begin{equation}\label{eq:rel}
 \left|qg\theta_i(y)-\sum_j c_j\theta_i(w_j)\right|\le b^{-A m_0}
 \qquad (1\le i\le m_0).
\end{equation}
Indeed the corresponding difference of representatives lies in
$\mathcal I$, and $|a_i|\le1$. For a fixed finite problem all
requirements can be met on a sequence $\nu\to\infty$ by taking
successively smaller bounds in the $o(1)$, intersecting finitely many
sets of $\mathcal U$ each time.

\begin{lem}\label{lem:boxes}
Let $\theta$ be a vector from \eqref{eq:spread} of length $J$ and
$N\ge512Jt$. The tuple $b\theta$ satisfies the size bounds in
\eqref{eq:full} at level $N$, and each floor value in that formula
occurs at most $4^N(8/b)^J$ times. Also for every target
$z\in(\R/\Z)^J$ and every interval of length $2^{N/2}$ there exists
$u$ in that interval with $\|u\theta-z\|_{\R/\Z,\infty}\le b^{-5}$.
The norm here is the maximum distance to the nearest integer.
\end{lem}
\begin{proof}
\proofstep{Exponential sums}
The size bounds follow from \eqref{eq:spread} for single coordinates and
$|\theta_i|\le2^{m_0}$. Let $v$ be either uniformly distributed on the
$4^N$ points $x+ch/2^N$ of \eqref{eq:full}, or distributed by normalized
Lebesgue measure on the interval. Then for large $\nu$
\[
 |\mathbb E\,\ee(v h\cdot\theta)|\le b^{-200J}
 \quad(0<\|h\|_\infty\le b^{12}).
\]
In the first case $|c h\cdot\theta|/2^N\le 2^{-7N/8}J b^{12}2^{m_0}<1/2$,
and the geometric sum, by $|\sin\pi x|\ge2|x|$ for $|x|\le1/2$, is at
most $2^{-7N/8}b^{32J}$ after normalization. In the second case direct
integration gives at most $2^{-N/2}b^{32J}$. Consequently the
expectation of a product of one-variable trigonometric polynomials of
degree less than $b^{12}$ with coefficients bounded by one, one for each
coordinate of $v\theta$, differs from the product of their means by at
most $b^{-180J}$: expand the product into at most $(2b^{12})^J$ terms.

\proofstep{Counting floor values}
On $\R/\Z$ take the kernel
\[
 K_l(y)=l^{-1}\Big|\sum_{j=0}^{l-1}\ee(jy)\Big|^2,\qquad l=b^{12},
\]
of mass one, with $K_l(y)\le 1/(4l\|y\|_{\R/\Z}^2)$ away from zero. A
fixed floor value requires each coordinate to lie in an interval of
length $1/b$. Convolve the indicator of its enlargement by $1/b$ on each
side with $K_l$. The result has mean $3/b$, coefficients bounded by one,
values in $[0,1]$, and is at least $1/2$ on the original interval, by
integrating the tail. Taking products and using the expectation bound
gives probability at most
\[
 2^J\big((3/b)^J+b^{-180J}\big)\le(8/b)^J.
\]

\proofstep{Approximating a target}
Let $\delta=b^{-5}$. Convolving the indicator of the interval of length
$\delta$ centered at each target coordinate with $K_l$ gives $F_i$, of
mean $\delta$ and at most $1/(l\delta)$ at distance greater than
$\delta$ from the target. The product has expectation at least
$\delta^J-b^{-180J}$. The part outside the desired box contributes at
most
\[
 \frac{J}{l\delta}(\delta^{J-1}+b^{-180J}),
\]
by bounding the offending coordinate and applying the product estimate
to the remaining ones. This is smaller than the lower bound, since
$J=b^{o(1)}$ and $l\delta^2=b^2$.
\end{proof}

\subsection{From subspaces to the sampling hypotheses}\label{sec:r2_subspaces}
\sectionopening{In this subsection, we attach to a flag $V_0\supseteq\cdots\supseteq V_L=0$ in $\Omega$ the tuples $B_j$, and prove the three facts that turn the hypotheses of Subsection~\ref{sec:r2_hyps} into statements about subspaces: the bound \eqref{eq:rank} by ranks (Lemma~\ref{lem:r2_rank}), the existence of the sets $U_{pj}$ of \eqref{eq:sep} for exact kernels (Lemma~\ref{lem:r2_exact}), and the choice of the set $U_*$ (Lemma~\ref{lem:r2_ustar}). Lemma~\ref{lem:r2_scalar} extends them to a larger scalar field $k'$. They are applied in Subsections~\ref{sec:r2_deduce} and~\ref{sec:r2_transfer}.}

All vector spaces are taken inside $\Omega$, initially over $k$. Let
$V_0\supseteq\cdots\supseteq V_L=0$ be a fixed flag of finite-dimensional
spaces, $d=\dim V_0>0$, with nested bases $\mathcal B_j$, and put
\[
 B_j=(b\theta_i(y))_{i\le m_0,\ y\in\mathcal B_j}.
\]
For integers $1\le R_0\le R$ take
\[
 n_0=512 R_0 d m_0 t,\qquad n=1024 R d m_0 t .
\]
Thus $H=d m_0 t\log 2$, and \eqref{eq:full} holds by
Lemma~\ref{lem:boxes}, since $J\log 8=o(H)$ and $\log n=o(t)$. Only
finitely many of the following requirements are imposed at once, with
the flag and all real numbers fixed before the scales are taken.

For a subspace $U$ of dimension at most $Rd$ with a chosen basis, put
\[
 \mathcal A(U)=\left\{v\in\R:|v|\le 2^{2n},\
 \|v\theta_i(w)\|_{\R/\Z}\le b^{-3}\ \text{for all }i
 \text{ and all }w\text{ in the basis of }U\right\},
\]
and for real $g$
\[
 r(g,V,U)=\dim_k((gV+U)/U).
\]

\begin{lem}\label{lem:r2_rank}
For every nonempty finite set $S\subset\mathcal A(U)$, uniformly in $S$,
\begin{equation}\label{eq:rank}
 \log N_j(S,g)\le
 \left(2r(g,V_j,U)/d+o(1)\right)H .
\end{equation}
\end{lem}
\begin{proof}
Choose $r=r(g,V_j,U)$ vectors $w$ spanning $gV_j$ modulo $U$. Partition
$S$ by the values $\lfloor b^2 v\theta_i(w)\rfloor\bmod b^2$ for these
$w$ and all $i$; there are at most $b^{2m_0 r}$ classes. For $v,v'$ in
one class, $(v-v')\theta_i(w)$ is within $b^{-2}$ of an integer, and on
the basis of $U$ the corresponding error is at most $2b^{-3}$. For each
$y\in\mathcal B_j$ use \eqref{eq:rel} for the relation of $gy$ to these
two tuples, with $A>3000Rd$. Multiplying by $b(v-v')$ shows that
$qb(v-v')g\theta_i(y)$ is within one of a multiple of $b$, since all
coefficients are $b^{o(1)}$ and $|v-v'|\le 2^{2n+1}$. Relative to a fixed
member of the class there are at most $5q$ possible rounded residues per
coordinate: divide by $q$, reduce the integer multiplier of $b$ modulo
$q$, and allow a rounding displacement of at most two. The logarithm of
the resulting extra factor is $o(H)$.
\end{proof}

\begin{lem}\label{lem:r2_exact}
Suppose that $\{y\in V_j:gy\in U\}=V_{j+1}$. Then there is a set
$S\subset[0,2^{n/2}]\cap\mathcal A(U)$ with
\[
 N_j(S,g)=|S|=e^{H_j-H_{j+1}},\qquad N_{j+1}(S,g)\le e^{o(H)} .
\]
\end{lem}
\begin{proof}
The basis of $U$ together with $g(\mathcal B_j\setminus\mathcal B_{j+1})$
is independent. For each vector of residues in
$\{0,\ldots,b-1\}^{m_0(\dim V_j-\dim V_{j+1})}$ apply
Lemma~\ref{lem:boxes} to this combined tuple at level $n$, with target
zero on $U$ and the residues divided by $b$ on the remaining coordinates;
its length before multiplication by $m_0$ is at most $(R+1)d\le2Rd$. The
resulting numbers in $[0,2^{n/2}]$ lie in $\mathcal A(U)$. By
\eqref{eq:rel} with $w_1=gy$ and $q=c_1=1$, the rounded residues of the
omitted basis vectors are exactly the chosen residues. Thus they
distinguish all these numbers, whose count is $e^{H_j-H_{j+1}}$. Since
$r(g,V_{j+1},U)=0$, \eqref{eq:rank} gives $N_{j+1}\le e^{o(H)}$. If no
basis vectors are omitted, take $S=\{0\}$.
\end{proof}

\begin{lem}\label{lem:r2_ustar}
For every $U$ of dimension at most $R_0d$, the numbers $a_l$ in
Hypothesis~\ref{hyp:flag} can be chosen so that
$U_*\subset\mathcal A(U)$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{lem:boxes} on the basis of $U$ at level $n_0$, with
target zero, in an interval near each prescribed center $2^{n_0+lt-t}$;
for the zero space take the centers themselves. The sums have size at
most $(n+2)b(2^n+2^{n_0/2})\le2^{2n}$, and errors at most
$(n+2)b\,b^{-5}\le b^{-3}$ for large scales.
\end{proof}

Only finitely many independent tuples, relations and real numbers are
used in Lemmas~\ref{lem:r2_rank}--\ref{lem:r2_ustar}. The bounds for all
residue vectors and centers hold simultaneously, since
Lemma~\ref{lem:boxes} is uniform in targets and intervals.

\begin{lem}\label{lem:r2_scalar}
The construction and Lemmas~\ref{lem:r2_rank}--\ref{lem:r2_ustar} hold
for finite-dimensional spaces over any field $k\subseteq k'\subseteq\Omega$,
with $d,R_0,R$ and $r$ referring to dimensions and bounds over $k'$,
with $2r/d$ replaced by $4r/d$ in \eqref{eq:rank}, and with the upper
bounds on $n_0/H$ and $n/H$ replaced by $2048R_0$ and $4096R$,
respectively. The constants are uniform over $k'$, without any
Diophantine approximation assumption on its individual elements.
\end{lem}
\begin{proof}
Take bases over $k'$ as above. For each required rank bound express
$gy$, for the relevant basis vectors $y$, by the basis of $U$ and the
$r$ supplementary vectors; for the exact kernels $V_{j+1}$ include the
relations expressing $g\mathcal B_{j+1}$ in $U$. Collect the finitely
many coefficients in $k'$ in a set $E_0$. Let $A_l$ be the $k$-span of
monomials in $E_0$ of total degree at most $l$. Since
$\dim_kA_l\le(l+1)^{|E_0|}$, comparison with $2^l$ gives some $l$ with
\[
 \dim_k A_{l+1}\le2\dim_k A_l .
\]
Replace each $\mathcal B_j$ by its products with a basis of $A_l$, and
each basis of $U$ and tuple of supplementary vectors by their products
with a basis of $A_{l+1}$. Independence over $k'$ of the original basis
elements gives independence over $k$ of these products. The dimensions
of the new flag are multiplied by $\dim_kA_l$, and multiplication by $g$
has rank modulo the new $U$ at most $r\dim_kA_{l+1}$. Exact kernels
remain exact, since the omitted basis vectors are independent modulo $U$
over $k'$ after multiplication by $g$. The two basis sizes for the
auxiliary bounds are enlarged relatively by at most two. Applying the
preceding construction with $2R_0,2R$ proves the assertion.
\end{proof}

\subsection{Deducing the estimates on denominators}\label{sec:r2_deduce}
\sectionopening{In this subsection, we fix $\mathcal U$, hence $\Omega$ and $k$; spans and ranks may be taken over any intermediate field $k'$. We prove the rank form of Hypothesis~\ref{hyp:one} (Lemma~\ref{lem:linone}), finite generation of $L_0=k(g_p:p\in\mathcal P)$ (Lemma~\ref{lem:r2_fg}), and, if $L_0/k$ had positive transcendence degree, the estimates \textup{(I)} and \textup{(II)} of Subsection~\ref{sec:jumps} for the denominators $d_p^*$ (Propositions~\ref{prop:r2_I} and~\ref{prop:r2_II}). Theorem~\ref{th:jumps} then applies in the proof of Theorem~\ref{th:sample}.}

\begin{lem}\label{lem:linone}
Assume Hypothesis~\ref{hyp:one}. For any integer $R\ge1$ there are $\epsilon>0,C\ge1$, uniform over
$k'$, with the following property. Let $V$ have finite positive
dimension $d$, $s\ge1$ and $T\subset\mathcal P$ finite. Suppose for
each $p\in T$ there is a subspace $U_p$ of dimension at most $Rd$
such that $g_py\in U_p$, $y\in V$, implies $y=0$, and
\[
 \#\{q\in\mathcal P:\ell_q\le\ell_p-s,\
             r(g_q,V,U_p)>\epsilon d\}\le \sqrt p .
\]
Then $\sum_{p\in T}\ell_p\le e^{Cs}$.
\end{lem}
\begin{proof}
Use Hypothesis~\ref{hyp:one} with $A=4096R$ and take $\epsilon<\eta/4$.
Apply the construction with $V_0=V$, $V_1=0$, $R_0=R$, imposing the
finitely many rank conditions for all primes in the counts for $T$. By
Lemma~\ref{lem:r2_exact} the exact kernels give \eqref{eq:sep}, and by
\eqref{eq:rank} (in the form of Lemma~\ref{lem:r2_scalar}) the number of
residues at the remaining primes is at most $e^{\eta H}$. The
hypothesis now applies.
\end{proof}

\begin{lem}\label{lem:r2_fg}
Under Hypothesis~\ref{hyp:one}, $L_0=k(g_p:p\in\mathcal P)$ is finitely
generated over $k$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{lem:linone} with $R=1$, $s=1$, $T=\{p\}$ and
$V=U_p=k'$ one-dimensional over $k'$. If $g_p\notin k'$ and $g_q\in k'$
for all $q$ with $\ell_q\le\ell_p-1$, then $\ell_p\le e^C$. Take $k'$
generated over $k$ by the $g_p$ with $\ell_p\le e^C$, and consider the
first $p$ with $g_p\notin k'$.
\end{proof}

Suppose now that $L_0/k$ has positive transcendence degree. As in
Proposition~\ref{prop:powers} take a transcendence basis from the
generators, distinguish a member $x=g_{p_0}$, and let $k'$ be generated
over $k$ by the other basis elements. Fix a basis $e_1,\ldots,e_D$ of
$L_0$ over $k'(x)$. Choose $c\in k'$ avoiding the roots of the countably
many denominators of the coordinates of all $g_p$, possible since $k'$
is uncountable. With $u=(x-c)^{-1}$ the coordinates are rational
functions of $u$ regular at infinity. Write
\[
 g_p=\sum_{i=1}^D \frac{F_{pi}(u)}{d_p^*(u)}e_i,\qquad
 \deg F_{pi}\le \deg d_p^*,\qquad \gcd(d_p^*,F_{p1},\ldots,F_{pD})=1,
\]
with $d_p^*$ monic, the least common denominator. Take
$\mathcal D_p=\{d_p^*\}$ for $p\in\mathcal P$ and $\mathcal D_p=\varnothing$
otherwise, and put
\[
 V(n)=\{P(u):P\in k'[U],\ \deg P<n\},\qquad
 W(n)=\sum_{i=1}^D V(n)e_i,
\]
of dimensions $n$ and $Dn$. We identify polynomials with their values at
$u$, by transcendence.

\begin{lem}\label{lem:r2_polyrank}
For every $q\in\mathcal P$ and $n\ge1$,
\begin{equation}\label{eq:polyrank}
 r(g_q,V(n),W(n))\le\deg d_q^*,\qquad
 g_q y\in W(n),\ y\in V(n)\quad\Longrightarrow\quad d_q^*\mid y .
\end{equation}
\end{lem}
\begin{proof}
The multiples of $d_q^*$ in $V(n)$ have codimension at most
$\deg d_q^*$, and the degree bounds put their images in $W(n)$. The
divisibility follows coordinate by coordinate from the condition on the
greatest common divisor.
\end{proof}

\begin{prop}\label{prop:r2_I}
Assume Hypothesis~\ref{hyp:one} and that $L_0/k$ has positive
transcendence degree. Then the sets $\mathcal D_p$ above satisfy
\textup{(I)}.
\end{prop}
\begin{proof}
Use Lemma~\ref{lem:linone} with $R=D$. Given the parameter $H$ of
\textup{(I)}, put
\[
 n=\lceil H/\epsilon\rceil,\qquad K=1+1/\epsilon ,
\]
so that $n\le KH$ and $\epsilon n\ge H$. Take $V=V(n)$, $U_p=W(n)$. When
$h_p>KH$ the kernel is zero by \eqref{eq:polyrank}, and every prime
with $h_q\le H$ has rank at most $\epsilon n$. Lemma~\ref{lem:linone}
gives \textup{(I)}.
\end{proof}

\begin{prop}\label{prop:r2_II}
Assume Hypothesis~\ref{hyp:flag} and that $L_0/k$ has positive
transcendence degree. Then the sets $\mathcal D_p$ above satisfy
\textup{(II)}.
\end{prop}
\begin{proof}
\proofstep{Parameters}
Fix $O$ with sparse complement. Use Hypothesis~\ref{hyp:flag} with
$A=2048(D+1)$, with constants $C_1,\eta$, and choose $C\ge C_1$ large as
below. Given $M,X,H,s$ and polynomials $D_0,P$ as in \textup{(II)}
(writing $D_0$ for its polynomial $D$), put
\[
 \delta=\min(1/2,\eta/8),\qquad
 L=\left\lceil\frac{H}{\delta\deg P}\right\rceil,\qquad
 d=L\deg P,\qquad V_j=\{y\in V(d):P^j\mid y\}.
\]
Then $V_L=0$, and the hypothesis applies with exponent $M+1$ for large
$X$, since $L\le(1+\delta^{-1})X^M$. Use the auxiliary space $W(d)$ of
dimension $Dd$, and take $R_0=D+1$, $R=R_0+\lceil e^{X+1}\rceil$. Then
$n/H_0\le4096R\le e^{2X}$ for large $X$, where $H_0=H_{B_0}$ is the
quantity of \eqref{eq:full}, not the parameter $H$ of \textup{(II)}.

\proofstep{The set $U_*$}
For $q\in O\cap\mathcal P$ with $X\le\ell_q\le C_1X$, \eqref{eq:polyrank}
bounds the rank by $H\le\delta d$. By Lemma~\ref{lem:r2_ustar} and
\eqref{eq:rank}, $U_*$ satisfies the required bound on $N_0(U_*,g_q)$
for all these $q$. Up to any $Y\le C_1X$ the other primes number at most
$e^X+O(e^{Y/8})\le e^{2X+Y/4}$.

\proofstep{The spaces $U_j$}
Put
\[
 W_*=\sum_{q\in\mathcal P,\ \ell_q\le X+1}g_q V(d),
\]
of dimension at most $e^{X+1}d$. For $0\le j<L$ let $U_j\subset W_*$
consist of the elements whose coordinates $z_i$ in the basis $(e_i)$
satisfy
\[
 v_\pi(z_i)\ge j v_\pi(P)-v_\pi(D_0)
       \quad(\pi\mid P,\ 1\le i\le D).
\]
Here $v_\pi(0)=+\infty$ and the valuations are those of rational
functions over $k'$, so the $U_j$ are linear subspaces. For $p\in T$ the
condition $d_p^*\sim_P D_0P$ gives
\[
 y\in V_j,\quad g_p y\in U_j
 \quad\Longleftrightarrow\quad y\in V_{j+1}.
\]
Indeed at each $\pi\mid P$ at least one numerator is a unit at $\pi$,
since $\pi\mid d_p^*$, so exactly one extra factor $P$ is required. For
$q$ in the condition of \textup{(II)}, $d_q^*\preceq_P D_0$ gives
$g_qV_j\subseteq U_j$, and $d_q^*\preceq_P D_0P$ gives
$g_qV_{j+1}\subseteq U_j$. The bound $\ell_q\le X+1$ in $W_*$ includes
every such $q$. Besides the $\sqrt p$ exceptions allowed by
\textup{(II)}, at most $O(e^{(\ell_p+1)/8})\le\sqrt p$ primes in this
range lie outside $O$, uniformly since $\ell_p\ge X/8$.

\proofstep{Conclusion}
By Lemmas~\ref{lem:r2_exact} and~\ref{lem:r2_rank}, the exact kernels
and zero ranks give all the requirements of Hypothesis~\ref{hyp:flag},
with \eqref{eq:rank} used at fixed $L$ as the scale tends to infinity.
We conclude
\[
 \sum_{p\in T}\ell_p\le(2L/s)^{C_1}
 \le \left(\frac{2H}{s\deg P}\right)^C ,
\]
for example with $C\ge C_1(1+\log_2(1+\delta^{-1}))$, since
$2H/(s\deg P)\ge2$. The bound on $X$ may depend on $M$ and $O$, but the
exponent $C$ does not.
\end{proof}

\subsection{Transfer to powers and descent}\label{sec:r2_transfer}
\sectionopening{In this subsection, we deduce from Hypothesis~\ref{hyp:power} that a finite-dimensional space containing almost all $g_q$ contains the high powers $g_{p,r}$ (Lemma~\ref{lem:power}), which is condition \textup{(C3)} for the real projections, and complete the proof of Theorem~\ref{th:sample} using Theorem~\ref{th:jumps}, Propositions~\ref{prop:r2_I} and~\ref{prop:r2_II}, and Lemma~\ref{lem:descent}.}

\begin{lem}\label{lem:power}
Assume Hypothesis~\ref{hyp:power}. If a finite-dimensional $k'$-subspace $U\subset\Omega$ contains $g_q$
for $q\in\mathcal P$ outside a sparse set, then for every fixed
$p\in\mathcal P$ it contains $g_{p,r}$ for every sufficiently large $r$.
\end{lem}
\begin{proof}
Take $V_0=k'$, $V_1=0$, $R=R_0=1+\dim_{k'} U$, and $A=4096R$ in
Hypothesis~\ref{hyp:power}. Choose $r\ge r_0$ so large that the number
of exceptions up to $p^{2r}$ is at most $p^{r/2}$, possible since it is
$O(p^{r/4})$. If $g_{p,r}\notin U$, multiplication by $g_{p,r}$ on $V_0$
has zero kernel modulo $U$, and Lemma~\ref{lem:r2_exact} gives $e^H$
distinct rounded values on a set of that size. At every nonexceptional
$q$ in the indicated finite range the rank is zero, so by
\eqref{eq:rank} the number of values is at most $e^{\eta H}$ for large
scales, contradicting the hypothesis. No uniformity in $p$ or in an
infinite set of primes is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sample}]
\proofstep{$L_0/k$ is finite}
By Lemma~\ref{lem:r2_fg}, $L_0/k$ is finitely generated. Suppose that it
has positive transcendence degree. By Propositions~\ref{prop:r2_I}
and~\ref{prop:r2_II}, Theorem~\ref{th:jumps} supplies a common
denominator outside a sparse set. As in Proposition~\ref{prop:powers},
the degree bounds on the numerators put all these $g_q$ in one
finite-dimensional $k'$-space. Lemma~\ref{lem:power} at $p=p_0$ puts the
values
\[
 g_{p_0,mj}=\alpha_{p_0}^{mj}+\alpha_{p_0}^{-mj}
\]
in that space for all large $j$ (Lemma~\ref{lem:r2_realproj}). These are
monic polynomials of distinct degrees $j\ge1$ in
$z=\alpha_{p_0}^m+\alpha_{p_0}^{-m}$, by the recurrence with determinant
one. Thus $z$ is algebraic over $k'$. View $\C$ inside $\Omega(i)$,
allowed since $\Omega$ is ordered. Then $\alpha_{p_0}^m$ satisfies
$X^2-zX+1=0$, so $\alpha_{p_0}$ and $\beta_{p_0}=d_{p_0}/\alpha_{p_0}$
are algebraic over $k'$. By \eqref{eq:realproj}, $x=g_{p_0}$ is
algebraic over $k'$, a contradiction. Hence $L_0/k$ is finite for
\emph{every} free ultrafilter.

\proofstep{A common number field}
If some $g_p$ were transcendental over $\Q$, the second part of
Lemma~\ref{lem:descent} would contradict this finiteness for an
ultrafilter chosen for $g_p$. Hence all $g_p$ are algebraic. Now fix one
free ultrafilter. By the first part of Lemma~\ref{lem:descent} a
$\Q$-independent subfamily of the $g_p$ has at most $[L_0:k]$ elements.
A maximal such family generates a number field containing the entire
rational span. Adjoining $i$ and the $m$th roots of unity and dividing
by the nonzero multipliers of Lemma~\ref{lem:r2_realproj} proves the
assertion.
\end{proof}

\paragraph{Scope of the reduction.}
The three sampling hypotheses have not been proved here for the traces
of an arbitrary Maass form. Hypothesis~\ref{hyp:one} controls linear
separation from earlier primes, Hypothesis~\ref{hyp:flag} also controls
separation along a flag of nested subspaces, and
Hypothesis~\ref{hyp:power} prevents a high power at a fixed prime from
being separated from almost all data at smaller scales.
Theorem~\ref{th:sample} gives a common field on $\mathcal P$. It does not
give integrality or bounds for the other embeddings, and a further
argument is needed to recover the omitted primes.

\subsection{How many primes are needed to span the traces?}
\label{sec:c5_span}
\sectionopening{In this subsection, we show that the rational span
in Theorem~\ref{th:sample} is unchanged by deleting at most
$cX^{1/4}$ of the primes $q\le X$, for a suitable constant $c>0$ (Theorem~\ref{th:c5_span}). We then identify a separate sufficient
condition at each omitted prime in Corollary~\ref{cor:c5_mixed}.}

Assume Hypotheses~\ref{hyp:one}--\ref{hyp:power} throughout this
subsection. Put
\[
 V=\operatorname{span}_{\Q}\{g_q:q\in\mathcal P\},\qquad
 D=\dim_{\Q}V,\qquad A=4096(D+1).
\]
Theorem~\ref{th:sample} and \eqref{eq:realproj} place $V$ in a real
number field. In particular $D<\infty$.

For a finite $\mathcal F\subset\mathcal P$, a real $y$ and
$\eta>0$, consider the following condition. There is a sequence
as in \eqref{eq:full} with $L=1$, $n\le AH$, and finite sets
$U\subset[-2^{n/2},2^{n/2}]$ with
\begin{equation}\label{eq:c5_separate}
 N_0(U,y)=|U|=e^H,\qquad
 N_0(U,g_q)\le e^{\eta H}\quad(q\in\mathcal F).
\end{equation}
As in Hypothesis~\ref{hyp:power}, existence for arbitrarily large
terms suffices. The finite set and $y$ are fixed before taking
the sequence.

\begin{lem}\label{lem:c5_span}
For $0<\eta<1/(D+1)$, such separation is possible if and only if
$y\notin\operatorname{span}_{\Q}\{g_q:q\in\mathcal F\}$.
The implication from nonmembership to separation holds for every
$\eta>0$.
\end{lem}
\begin{proof}
Suppose first that $y$ lies outside the indicated span. If $y$ is
algebraic, Lemma~\ref{lem:descent} preserves the independence of
$y$ and a rational basis of that span over $k$. Otherwise choose
the ultrafilter in that lemma so that $y$ is transcendental over
$k$. It remains outside the $k$-span since every $g_q$ is
algebraic over $k$.

In Lemma~\ref{lem:r2_exact} use $V_0=k$, $V_1=0$,
$R_0=R=D+1$ and the $k$-span of the indicated $g_q$ as the
auxiliary subspace. Multiplication by $y$ on $k$ has zero
kernel modulo this subspace. Thus we obtain the first equality
in \eqref{eq:c5_separate}, with $n/H=1024R/\log 2<A$.
The ranks for $g_q$, $q\in\mathcal F$, vanish, so
Lemma~\ref{lem:r2_rank} gives the remaining inequalities
simultaneously.

Conversely, write $dy=\sum_{i=1}^s c_i g_{q_i}$ with
$d\ge1$, $c_i$ integers and $s\le D$. Fix the $s$ rounded
vectors $R_{B_0}(u g_{q_i})$. In each coordinate the rounded
integer for $uy$, multiplied by $d$, is determined modulo $b$
up to an error of at most $(d+\sum_i|c_i|)/2$. For each possible
integer error, multiplication by $d$ modulo $b$ has fibres of
size at most $d$. Hence for a constant $C$ depending only on
the relation and $a$ coordinates in $B_0$,
\[
 N_0(U,y)\le C^a\prod_{i=1}^s N_0(U,g_{q_i})
           \le \exp\big((s\eta+o(1))H\big).
\]
Here $a/H=1/\log b\to0$ by \eqref{eq:full}. This contradicts
\eqref{eq:c5_separate} since $s\eta<1$.
\end{proof}

\begin{thm}\label{th:c5_span}
There are $c>0$ and $X_0$ such that for $X\ge X_0$ and
any set $\mathcal E$ of at most $cX^{1/4}$ primes,
\[
 \operatorname{span}_{\Q}\{g_q:q\in\mathcal P,\ q\le X,\
                                    q\notin\mathcal E\}=V .
\]
Moreover $g_{p,r}\in V$ for every $p\in\mathcal P$ and $r\ge1$.
\end{thm}
\begin{proof}
Fix $p\in\mathcal P$ and use Hypothesis~\ref{hyp:power} with
the above $A$. For all sufficiently large $r$ and every deletion
of at most $p^{r/2}$ primes from $\mathcal P\cap[1,p^{2r}]$,
the remaining $g_q$ span $g_{p,r}$ over $\Q$. Indeed otherwise
Lemma~\ref{lem:c5_span} gives precisely the forbidden separation,
with the $\eta$ of that hypothesis.

The four numbers $\alpha_p,\beta_p,\bar\alpha_p,\bar\beta_p$
are nonzero algebraic numbers by Theorem~\ref{th:sample}.
Take a monic rational polynomial of degree $d_p'$ with nonzero
constant term annihilating all four, for instance the product of
their minimal polynomials. If $S$ denotes forward shift of the
exponent, this polynomial in $S$ kills $(g_{p,r})_{r\ge1}$ by
\eqref{eq:realproj}. Its nonzero constant term expresses each
term as a rational combination of the next $d_p'$ terms.
In particular the tail inclusion in $V$ holds for all $r\ge1$.

Choose finitely many $p$ whose $g_p$ form a basis of $V$.
If $D=0$ the span assertion is immediate. Otherwise, for each
chosen $p$ take
\[
 R_p=\left\lfloor\frac{\log X}{2\log p}\right\rfloor,\qquad
 R_p-d_p'+1\le r\le R_p .
\]
For large $X$ all these exponents exceed the respective thresholds.
Throughout each block $p^{2r}\le X$ and
$p^{r/2}\ge X^{1/4}p^{-d_p'/2}$. Take $c$ to be the minimum
of $p^{-d_p'/2}$ over the chosen primes. Restricting the same
$\mathcal E$ to each range $[1,p^{2r}]$ now puts every term of
each block in the span on the left. The backward recurrence
puts each basis element there as well.
\end{proof}

\begin{cor}\label{cor:c5_mixed}
Fix $p\notin\mathcal P$ and a prime $q\in\mathcal P$ with
$b_q\ne0$. For $0<\eta<1/(D+1)$, $X\ge X_0$ and
$\#\mathcal E\le cX^{1/4}$ put
\[
 \mathcal F=(\mathcal P\cap[1,X])\setminus\mathcal E,\qquad
 y=\Re b_{pq}+2\Im b_{pq}.
\]
If separation \eqref{eq:c5_separate} is impossible, then $b_p$
is algebraic. One such comparison at each omitted good prime and
each level prime of full character conductor suffices to put all
eigenvalues of $h$ and of its degeneracy images at any one fixed level in a common
number field, which may depend on that level.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:c5_span} and Theorem~\ref{th:c5_span}, failure
of separation is equivalent to $y\in V$. Thus $y$ is algebraic.
Put $z=b_{pq}=b_pb_q$. If $p\nmid M$, then
$\bar z=(\psi(p)\psi(q))^{-1}z$, and the nonvanishing multiplier
argument of Lemma~\ref{lem:r2_realproj} makes $z$ algebraic.
If $p\mid M$ has full character conductor, then $|b_p|=1$ by
Proposition~\ref{prop:bad}. Hence
\[
 (1-2i)z^2-2yz+(1+2i)|b_q|^2=0,
\]
which again gives algebraicity. In both cases divide by $b_q$.
At the remaining level primes Proposition~\ref{prop:bad} already
gives algebraicity.

There are only finitely many omitted primes, and a choice of $q$
exists by Proposition~\ref{prop:means}. Adjoin the omitted values
and the character values to the field of Theorem~\ref{th:sample}.
For lifts to a fixed multiple of $M$ one may also need the inverse
roots at primes newly dividing the level, by Theorem~\ref{th:reduction}.
These lie in quadratic extensions, and only finitely many are needed
at that level. The recurrence finishes the proof.
\end{proof}

The comparison in Corollary~\ref{cor:c5_mixed} is additional.
Hypothesis~\ref{hyp:power} concerns powers of a single prime in
$\mathcal P$. In particular, it does not test $b_{pq}$ for
$p\notin\mathcal P$. Even if one keeps all sampled data fixed,
an abstract multiplicative system with the same prime recurrences
can be changed at an omitted prime by changing its first coefficient
and defining the rest by recurrence. This observation concerns the
sampling hypotheses alone. It gives no example of such a change
among automorphic forms.
\section{From a correlated trace to matching local polynomials}
\label{sec:correlation}
\sectionopening{In this section, we study how a matching parameter might be obtained in the first place, starting from competing traces $a_p$ at the primes, and prove the analytic step of the comparison under explicit continuation and correlation hypotheses. We continue the Eisenstein series and the Rankin--Selberg function $D(s)$ (Lemmas~\ref{lem:r2_eisenstein} and~\ref{lem:self}), prove a Tauberian lemma for moving intervals (Lemma~\ref{lem:taub}) and the prime mean values \eqref{eq:means} (Proposition~\ref{prop:means}), exclude one-dimensional companions (Proposition~\ref{prop:rank1}), and prove the alternative of Theorem~\ref{th:cor} under \eqref{eq:reflection}, with the consequences Lemma~\ref{lem:r2_twist}, Corollary~\ref{cor:traceonly} and Proposition~\ref{prop:r2_pole}.\par
Subsection~\ref{sec:omitgood} gives unit moduli at omitted primes (Proposition~\ref{prop:omitgood}). No bound towards Ramanujan beyond Lemma~\ref{lem:half} is assumed; the normalization of the prime second moment is derived directly. These results are used in Sections~\ref{sec:reflection}, \ref{sec:spectral}, \ref{sec:compact} and~\ref{sec:purity}.}

\subsection{A positive Euler product at the threshold}\label{sec:r2_euler}
\sectionopening{In this subsection, we prove the meromorphic continuation of the Eisenstein series $E(z,s)$ and the identity \eqref{eq:sieveE} (Lemma~\ref{lem:r2_eisenstein}), and deduce that the Rankin--Selberg function $D(s)$ has positive coefficients, a simple pole at $s=1$ and no zeros on $\Re s=1$ (Lemma~\ref{lem:self}). The local identity \eqref{eq:cauchy} is used again in Subsection~\ref{sec:r2_ranktwo}.}

Let $h$ be a normalized primitive form of level $M$ and let $S$ contain
the primes dividing $M$ and finitely many others. Put
\[
 \zeta^{(M)}(z)=\prod_{p\nmid M}(1-p^{-z})^{-1}\quad(\Re z>1),\qquad
 t_{p,r}=\begin{cases}\alpha_p^r+\beta_p^r,&p\nmid M,\\ b_p^r,&p\mid M.\end{cases}
\]

\begin{lem}\label{lem:self}
For $\Re s>1$,
\[
 D(s)=\zeta^{(M)}(2s)\sum_{n\ge1}|c_h(n)|^2 n^{-s}
     =\exp\left(\sum_{p,r\ge1}\frac{|t_{p,r}|^2}{r p^{rs}}\right).
\]
The product and series converge absolutely there. The function $D$ is
meromorphic for $\Re s>0$ with only a simple pole at $1$, and is
nonzero on $\Re s=1$ away from this pole. These conclusions also
hold after deleting the Euler factors in $S$.
\end{lem}

For the proof define
\[
 E(z,s)=\tfrac12\sum_{(c,d)\in\Z^2\setminus\{0\}}
    \frac{y^s}{|cz+d|^{2s}},\qquad
 E_M(z,s)=\tfrac12\sum_{\substack{(c,d)=1\\ M\mid c}}
    \frac{y^s}{|cz+d|^{2s}} ,
\]
and $\Theta_z(v)=\sum_{c,d}\exp(-\pi v|cz+d|^2/y)$.

\begin{lem}\label{lem:r2_eisenstein}
\begin{enumerate}
\item For $\Re s>1$,
\[
 2\pi^{-s}\Gamma(s)E(z,s)=
 \frac1{s-1}-\frac1s+
 \int_1^\infty(\Theta_z(v)-1)(v^s+v^{1-s})\frac{dv}{v},
\]
and the integral is entire in $s$. On every cusp chart $z'=gz$,
$g\in\GL_2^+(\R)$ fixed, $|\Re z|$ bounded, $y\ge1$, it has polynomial
growth in $y$, uniformly for $s$ in compact sets.
\item With $\mu$ the M\"obius function and $\operatorname{rad}M=\prod_{p\mid M}p$,
\begin{equation}\label{eq:sieveE}
 \zeta^{(M)}(2s) E_M(z,s)=
 M^{-s}\sum_{a\mid\operatorname{rad} M}\mu(a)a^{-s} E((M/a)z,s),
\end{equation}
and the residue of the right side at $s=1$ is the positive constant
$\pi(2M)^{-1}\prod_{p\mid M}(1-1/p)$.
\end{enumerate}
\end{lem}
\begin{proof}
\proofstep{Theta inversion}
The area-one lattice of the vectors $(cz+d)/\sqrt y$ has dual its
quarter turn, as one sees from an oriented basis of determinant one.
Thus $\Theta_z(v)=v^{-1}\Theta_z(1/v)$. To verify this, periodize
$e^{-\pi v|x|^2}$ on the lattice. Its Fourier coefficient at each dual
vector $\xi$ is $v^{-1}e^{-\pi|\xi|^2/v}$ by unfolding; the
one-dimensional Gaussian transform follows by differentiating in the
frequency and integrating by parts, with its value at zero given by the
Gaussian integral. Both series converge absolutely, and Fourier
uniqueness follows by taking products of the kernels of
Subsection~\ref{sec:fourier}. Evaluation at zero proves the identity.
Splitting the Mellin transform at $v=1$ gives the formula of (1), the
transform being justified for $\Re s>1$; the integral is entire.

\proofstep{Growth}
On a chart as in (1), the lattice at $z'$ has smallest singular value
of its basis matrix at least $c_g(1+y)^{-A_g}$ for positive constants
$c_g,A_g$. Indeed the entries of that matrix are
$1/\sqrt{y'},x'/\sqrt{y'},\sqrt{y'}$ and zero, of polynomial growth by
the action formula, with determinant of absolute value one. For a
compact set of $s$ choose $B>1+\max(|\Re s|+1)$ on it. Bounding
$e^{-w}$ by $O_B(w^{-B})$ and summing $(c^2+d^2)^{-B}$ proves the
growth bound.

\proofstep{Inclusion and exclusion}
Removing a common squarefree divisor $k$ of $(c,d)$ gives the factor
$k^{-2s}$, and the remaining first entry must be a multiple of
$M/(M,k)$. Grouping $k$ by $a=(M,k)$ and summing the part prime to $M$
gives \eqref{eq:sieveE}. The residue follows from (1).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:self}]
\proofstep{Euler product}
Parseval in \eqref{eq:exp} at $y=1/X$ gives
$\sum_{n\le X}|c_h(n)|^2\le X\|h\|_\infty^2/K(2\pi)^2$, by monotonicity
of $K$. The local calculation for two pairs of variables is
\begin{equation}\label{eq:cauchy}
 \sum_{j\ge0} H_j(a,b)H_j(c,d)X^j
 =\frac{1-abcdX^2}{(1-acX)(1-adX)(1-bcX)(1-bdX)},
 \qquad H_j(a,b)=\sum_{i=0}^j a^i b^{j-i}.
\end{equation}
Indeed insert $H_j=(a^{j+1}-b^{j+1})/(a-b)$ for distinct variables, sum
the four geometric series and combine the denominators; equality of
polynomial coefficients includes repeated variables. Apply this with the
second pair conjugate to the first, using $|\alpha_p\beta_p|=1$ at good
primes, and with a zero second variable at bad primes. The local
logarithms converge for $\Re s>1$ by Lemma~\ref{lem:half} and have the
indicated nonnegative coefficients. At real $s>1$ their sums are bounded
by the logarithm of the convergent positive series times the zeta
factor. This proves absolute convergence also at complex $s$ with
$\Re s>1$.

\proofstep{Unfolding}
The map $\gamma\mapsto\pm(c,d)$, $\gamma=\m abcd$, identifies the
cosets $\Gamma_\infty\gamma$ in $\Gamma_0(M)$, where $\Gamma_\infty$ is
the stabilizer of infinity, with the pairs $\pm(c,d)$ in $E_M$: a
primitive pair $(c,d)$ with $M\mid c$ occurs in a matrix of determinant
one, and any two such matrices differ by left multiplication by
$\Gamma_\infty$. Consequently, for $\Re s>1$,
\begin{align*}
 \int_{\Gamma_0(M)\backslash\HH}
  |h(z)|^2\zeta^{(M)}(2s)E_M(z,s)\frac{dx\,dy}{y^2}
 &= 2(2\pi)^{-s}D(s)\int_0^\infty K(v)^2 v^{s-1}\,dv\\
 &= 2(2\pi)^{-s}D(s)
            \frac{2^{s-3}\Gamma(s/2)^4}{\Gamma(s)} .
\end{align*}
For the first equality unfold to $0\le x<1$, use \eqref{eq:exp} and pair
the two signs; absolute convergence follows by doing this for real $s$
and using positivity. For the second insert twice the integral in the
proof of Lemma~\ref{lem:fe}. Integrating in $v$ gives $2^{s-3}\Gamma(s/2)$
times the integral of $e^{-u-w}(uw/(u+w))^{s/2}du\,dw/(uw)$. The
substitution $u+w=r$, $u/(u+w)=t$ gives the gamma integral and the beta
integral $\Gamma(s/2)^2/\Gamma(s)$; the latter identity follows by the
same substitution in the product of two gamma integrals.

\proofstep{Continuation}
The gamma function is nonzero on $\Re s>0$. Indeed integrating
$t^{s-1}(1-t/n)^n$ over $[0,n]$ and passing to the limit gives
\[
 \Gamma(s)=\lim_{n\to\infty}\frac{n^s n!}{s(s+1)\cdots(s+n)}
\]
by dominated convergence and integration by parts. After extracting
$1/s$, the logarithm of the remaining product converges by
$\log(1+s/j)=s/j+O_s(j^{-2})$ and the convergence of
$\sum_{j\le n}1/j-\log n$ by comparison with an integral. Thus
\eqref{eq:sieveE}, the growth bound of Lemma~\ref{lem:r2_eisenstein} and
the exponential decay of $h$ on every chart give the meromorphic
continuation and a simple pole of positive residue at $s=1$.

\proofstep{No zeros on the line}
For $\sigma>1$,
\[
 |D(\sigma)|^3 |D(\sigma+i\tau)|^4 |D(\sigma+2i\tau)|\ge1,
\]
by taking logarithms and using $3+4\cos x+\cos 2x\ge0$. For $\tau\ne0$
a zero at $1+i\tau$ contradicts this as $\sigma\downarrow1$. Deleting
finitely many Euler factors multiplies $D$ by polynomials in $p^{-s}$
that are nonzero for $\Re s\ge1$ by Lemma~\ref{lem:half}.
\end{proof}

\subsection{A local Tauberian argument}\label{sec:r2_taub}
\sectionopening{In this subsection, we pass from Laplace transforms to sums over moving intervals of fixed length (Lemma~\ref{lem:taub}) and deduce the prime mean values \eqref{eq:means} for $1$ and $|b_p|^2$ (Proposition~\ref{prop:means}). Both are used throughout the rest of this section and in Sections~\ref{sec:reflection} and~\ref{sec:purity}.}

For a sequence $v_p$ and a fixed finite exceptional set $S$, define
\[
 W_{X,l}(v)=
 \sum_{\substack{p\notin S\\X\le\ell_p<X+l}}
        \frac{\ell_p}{p}v_p,\qquad l>0.
\]
All measures below are supported on $[0,\infty)$ and have absolutely
convergent Laplace transforms for $\Re z>0$.

\begin{lem}\label{lem:taub}
Let $\mu$ be a positive measure such that
$\int e^{-zu}d\mu(u)-a/z$ extends holomorphically across every point
of $\Re z=0$. Then $\mu([X,X+l))\to al$ for every $l>0$.
The same conclusion holds for a complex measure $\nu$ with the same
transform condition, provided its total variation satisfies
$\limsup_{X\to\infty}|\nu|([X,X+l))\le C l$ for every $l>0$
with a fixed $C$.
\end{lem}
\begin{proof}
\proofstep{Smooth functions}
In the positive case $\mu([0,X])=O(1+X)$, by bounding $e^{-u/X}$ below
for $0\le u\le X$; in the complex case the variation has the same growth
by summing over unit intervals. Let $\lambda$ be the measure minus
$a\,du$ on the half-line. Its Laplace transform $F$ extends across the
imaginary axis. For every continuous $\phi=O((1+|u|)^{-4})$ of the form
$\phi(u)=\int h(t)e^{itu}dt$ with $h$ continuous of compact support,
\[
 \int\phi(u-X)\,d\lambda(u)
   =\int h(t)e^{-itX}F(-it)\,dt\longrightarrow0 .
\]
Indeed insert $e^{-\epsilon u}$ on the left, interchange absolutely, and
let $\epsilon\downarrow0$, by dominated convergence on the left and
uniform convergence on the compact frequency set on the right. The limit
as $X\to\infty$ follows by uniformly approximating the continuous
integrand apart from the exponential by step functions.

\proofstep{Intervals}
Take $K_*(u)$ proportional to $(\sin u/u)^4$ with integral one. It has
this form, as the fourth power of $\frac12\int_{-1}^1e^{itu}dt$, and is
bounded below on $[-1,1]$ by a positive constant. In the positive case
integration against $K_*$ therefore bounds the masses of all unit intervals
uniformly; the complex case already has this bound for the total
variation. Now let $f$ be continuous with compact support, and
approximate it by $f*K_T$, $K_T(u)=T K_*(Tu)$, which has the required
form by interchanging the convolution and the bounded frequency integral.
The convergence is uniform by uniform continuity and the integrable tail
of $K_*$. Outside a fixed enlargement of the support the error is
$O_f(T^{-3}(1+|u|)^{-4})$ for $T\ge1$, so summing over unit intervals
makes the integral error uniform in $X$. Thus the translated measures
converge against $f$ to $a$ times Lebesgue measure. For positive
measures approximate the indicator of $[0,l)$ from both sides by
continuous piecewise linear functions. For complex measures the
variation bound on intervals of length $2\epsilon$ around the two
endpoints bounds the limiting error by $4C\epsilon$.
\end{proof}

\begin{prop}\label{prop:means}
For each fixed $l>0$ one has
\begin{equation}\label{eq:means}
 W_{X,l}(1)\longrightarrow l,\qquad
 W_{X,l}(|b|^2)\longrightarrow l .
\end{equation}
\end{prop}
\begin{proof}
\proofstep{The first limit}
Apply the positive case of Lemma~\ref{lem:taub} to
$-\zeta'(1+z)/\zeta(1+z)$. The formula
\[
 \zeta(s)=\frac s{s-1}-s\int_1^\infty\{x\}x^{-s-1}dx
\]
follows by partial summation and gives the continuation to $\Re s>0$.
The trigonometric inequality in the proof of Lemma~\ref{lem:self}
excludes zeros on the line. The higher powers have finite total mass
since $\sum_p\ell_p/(p(p-1))<\infty$.

\proofstep{The second limit}
Write $D^S$ for $D$ with the factors at $S$ deleted. By
Lemmas~\ref{lem:self} and~\ref{lem:taub}, the positive measure with
Laplace transform $-(D^S)'(1+z)/D^S(1+z)$ assigns to $[X,X+l)$ mass
tending to $l$. Its atoms are $|t_{p,r}|^2\ell_p/p^r$ at $r\ell_p$. In
particular the sums $W_{X,l}(|b|^2)$ are bounded uniformly in $X$ for
each $l>0$. This alone allows us to remove every higher power.

Put $B_p=\max(|\alpha_p|,|\beta_p|)$ for $p\notin S$. Then
$B_p\le |b_p|+1$, since the smaller root has modulus at most one. By the
bound on unit intervals, each $\ell_p |b_p|^2/p$ is bounded. Thus
\[
 \rho_Y=\sup_{p\notin S,\,p\ge Y} B_p^2/p\to0,\qquad
 W_{T,l}(B^2)\le C_l
\]
uniformly in $T$, by the first limit. For $r\ge2$ the contribution of
the $p\ge Y$ with $r\ell_p\in[X,X+l)$ is at most
\[
 4\rho_Y^{r-1} W_{X/r,l/r}(B^2)\le 4 C_l \rho_Y^{r-1},
\]
which sums over $r\ge2$ to $4 C_l \rho_Y/(1-\rho_Y)$ for large $Y$. At
each of the finitely many smaller primes the contribution tends to zero
by $B_p^2<p$ (Lemma~\ref{lem:half}). Letting $Y\to\infty$ gives the
second limit.
\end{proof}

\subsection{Excluding a one-dimensional companion}\label{sec:r2_rank1}
\sectionopening{In this subsection, we prove that $b_p$ has no correlation with a one-dimensional trace $\xi(p)p^{i\tau}$ on moving intervals (Proposition~\ref{prop:rank1}). This is used to exclude such traces in the second condition of \eqref{eq:cor} in Subsection~\ref{sec:r2_ranktwo}.}

\begin{prop}\label{prop:rank1}
For a Dirichlet character $\xi$ and $\tau\in\R$,
$W_{X,l}(\xi(p)p^{i\tau}\overline{b_p})\to0$ for each fixed $l>0$.
\end{prop}
\begin{proof}
\proofstep{Continuation of a twisted $L$-function}
Enlarge $S$ to contain the primes dividing the modulus of $\xi$, and put
\[
 L_\xi(s)=\prod_{p\notin S}
   \prod_{\gamma\in\{\alpha_p,\beta_p\}}
       (1-\xi(p)\bar\gamma p^{-s})^{-1},
\]
where repetitions in the pair count twice. It equals the Dirichlet
series with coefficients $\xi(n)\overline{c_h(n)}$ for $n$ prime to $S$
and zero otherwise, and converges absolutely for $\Re s>1$ by the second
moment bound in Lemma~\ref{lem:self} and Cauchy--Schwarz. It is
holomorphic for $\Re s>0$. Indeed the function obtained by multiplying
the Fourier coefficients of $\overline{h(-\bar z)}$ by
$\xi(n)\mathbf1_{(n,\prod_{p\in S}p)=1}$ is a finite linear combination
of rational horizontal translates, by finite Fourier inversion for the
periodic multiplier, and it has a definite parity, since the multiplier
at $-n$ is $\xi(-1)$ times that at $n$. The Mellin calculation of
Lemma~\ref{lem:fe} therefore applies. At zero the required rapid decay
holds for each translated term: for a reduced rational shift $a/c$, a
matrix $\gamma=\m abcd\in\SL_2(\Z)$ gives
\[
 \gamma^{-1}(a/c+iy)=-d/c+i/(c^2y),
\]
the derivative there is real with modulus $1/(c^2y^2)$, so $y\partial_x$
is, up to sign, the same scaled derivative in this cusp chart. The entire
Mellin integral and the nonvanishing of the gamma factors for $\Re s>0$
prove holomorphy.

\proofstep{No zero on the line}
Suppose $L_\xi(1+i\tau)=0$. With $D^S$ and $\zeta^S$ the products with
$S$ deleted, the function
\[
 D^S(s)\zeta^S(s)L_\xi(s+i\tau)\,
       \overline{L_\xi(\bar s+i\tau)}
\]
is holomorphic in $\Re s>0$, since the two zeros cancel the only
possible double pole. Expanding the logarithms, its logarithmic series
in $\Re s>1$ is
\[
 \sum_{p\notin S}\sum_{r\ge1}
 \frac{|t_{p,r}+(\xi(p)p^{-i\tau})^r|^2}{r p^{rs}} ,
\]
the cross term converging absolutely by Cauchy--Schwarz from the two
positive logarithmic series. Exponentiation gives a Dirichlet series
with nonnegative coefficients dominating the terms of the logarithmic
series. Holomorphy forces its convergence at $s=1/3$: expand at $s=2$ in
powers of $2-s$; the Taylor series has radius at least two, termwise
differentiation in the original half-plane gives nonnegative terms, and
summing them in the reverse order at $2-s=5/3$ gives the Dirichlet
series there.

For the three numbers $\alpha_p,\beta_p,\xi(p)p^{-i\tau}$ let $A_j$ be
their $j$th power sum. Their product has absolute value one and equals
$(A_1^3-3A_1A_2+2A_3)/6$. Thus $|A_j|\ge1$ for some $1\le j\le3$, which
gives at least $1/(3p)$ per prime at $s=1/3$. This contradicts the
divergence of $\sum_p1/p$ (also immediate from the pole of $\zeta$ by
taking the Euler logarithm). Hence $L_\xi$ has no zero on $\Re s=1$.

\proofstep{The mean value}
The negative logarithmic derivative of $L_\xi(s-i\tau)$ is therefore
holomorphic along $\Re s=1$. Its terms with $r\ge2$ converge locally
absolutely for $\Re s>3/4$: for $\sigma>3/4$ choose
$0<\delta<2\sigma-3/2$ and apply Cauchy--Schwarz with the two sums
\begin{equation}\label{eq:tailcs}
 \sum_{p,r\ge2}\frac{|t_{p,r}|^2\ell_p}{p^{r(1+\delta)}},
 \qquad
 \sum_{p,r\ge2}\frac{\ell_p}{p^{r(2\sigma-1-\delta)}} ,
\end{equation}
the first convergent by Lemma~\ref{lem:self}, the second by the
geometric series. The first-power terms therefore satisfy
Lemma~\ref{lem:taub} with $a=0$ after replacing $s$ by $1+z$. The
required variation bound follows by Cauchy--Schwarz from
\eqref{eq:means}.
\end{proof}

\subsection{The rank-two alternative}\label{sec:r2_ranktwo}
\sectionopening{In this subsection, we compare $b_p$ with the trace $a_p=u_p+v_p$ of auxiliary unitary pairs. Under the normalization \eqref{eq:corone}, the noncancellation in \eqref{eq:cor} and the continuation \eqref{eq:reflection}, Theorem~\ref{th:cor} gives either a twisted match $a_pp^{-i\tau}=b_p$ or the opposite-sign alternative. Lemma~\ref{lem:r2_twist} shows that the twist is trivial in the situations of Corollary~\ref{cor:traceonly}, and Proposition~\ref{prop:r2_pole} gives two conditions forcing the required pole. Theorem~\ref{th:cor} is used in Sections~\ref{sec:spectral} and~\ref{sec:compact}.}

Suppose we have auxiliary unitary pairs $(u_p,v_p)$ at $p\notin S$.
In this subsection write $a_p=u_p+v_p$, $e_p=u_p v_p$, and suppose
\begin{equation}\label{eq:cor}
 W_{X,l}(|a|^2)\longrightarrow l\quad(l>0),\qquad
 \limsup_{X\to\infty}|W_{X,l}(a\bar b)|>0
                   \quad\text{for at least one }l>0 .
\end{equation}
By Proposition~\ref{prop:rank1}, a one-dimensional trace of the form
$\xi(p)p^{i\tau}$ cannot satisfy the second condition. Define the
mixed coefficient series
\[
 C^S(s)=\prod_{p\notin S}\left(\sum_{r\ge0}
 H_r(u_p,v_p)\overline{H_r(\alpha_p,\beta_p)}p^{-rs}\right).
\]
Consider the following additional hypothesis. For every prime $w$
outside a fixed finite set the two functions
\begin{equation}\label{eq:reflection}
 (a_w-b_w w^{s-1})C^S(s),\qquad
 (e_w-d_w w^{2(s-1)})C^S(s)
\end{equation}
extend holomorphically across the line $\Re s=1$; a finite enlargement
of $S$ depending on $w$ is allowed. This is a hypothesis on the
auxiliary pair, not a consequence of Lemma~\ref{lem:self}.

We allow two weakenings. In place of the first limit in
\eqref{eq:cor} it suffices to have
\begin{equation}\label{eq:corone}
    \limsup_{X\to\infty}W_{X,h}(|a|^2)\le h
                         \quad\text{for one fixed }h>0 ,
\end{equation}
and for the trace alone only the first continuation in
\eqref{eq:reflection} is needed.

\begin{thm}\label{th:cor}
Assume \eqref{eq:corone}, the noncancellation
in \eqref{eq:cor} and the first continuation
in \eqref{eq:reflection}. Then the first limit
of \eqref{eq:cor} holds for every $l>0$.
There is a unique real frequency $\tau$ at
which the mixed logarithmic derivative below
has a boundary pole. Exactly one of the following
occurs.
\begin{enumerate}
\item For almost all $p$ we have $a_pp^{-i\tau}=b_p$.
If the second continuation in \eqref{eq:reflection}
also holds, then for almost all $p$ the unordered
pairs, with multiplicity, satisfy
$\{u_p p^{-i\tau},v_p p^{-i\tau}\}=\{\alpha_p,\beta_p\}$.
\item For every $l>0$ one has
$W_{X,l}(|b_p+a_p p^{-i\tau}|^2)\to0$.
\end{enumerate}
\end{thm}
\begin{proof}
\proofstep{Continuation of the four-factor product}
Put
\[
 L(s)=\prod_{p\notin S}\prod_{\lambda\in\{u_p,v_p\}}
     \prod_{\gamma\in\{\alpha_p,\beta_p\}}
       (1-\lambda\bar\gamma p^{-s})^{-1}.
\]
Its logarithmic expansion converges absolutely for $\Re s>1$ by
Cauchy--Schwarz as in Proposition~\ref{prop:rank1}, using
$|u_p^r+v_p^r|\le2$. By \eqref{eq:cauchy},
\[
 C^S(s)=L(s)\prod_{p\notin S}(1-e_p\bar d_p p^{-2s}),
\]
and the extra product is holomorphic and nonzero on $\Re s>1/2$. The
finitely many factors removed in changing $S$ are also holomorphic and
nonzero near the line by Lemma~\ref{lem:half}. Choose one permissible
$w$ with $b_w\ne0$, possible by \eqref{eq:means}. The first prefactor in
\eqref{eq:reflection} is then not identically zero, and division gives a
meromorphic continuation of $L$ locally across the line, the
continuations agreeing by uniqueness.

\proofstep{The pole orders}
For $\Re z>0$ write
\[
  -\frac{L'(1+z)}{L(1+z)}
       =F(z)+R(z),\qquad
  F(z)=\sum_{p\notin S}a_p\bar b_p\ell_p p^{-1-z}.
\]
The remainder $R$ from the higher powers is holomorphic for
$\Re z>-1/4$ by \eqref{eq:tailcs}. For real $\tau$ let $c_\tau\in\Z$ be
the pole order of $L$ at $1+i\tau$, with zeros counted negatively; thus
$L(1+z)=(z-i\tau)^{-c_\tau}\cdot(\text{holomorphic unit})$ near $i\tau$,
and $F(z)-c_\tau/(z-i\tau)$ is holomorphic near $i\tau$.

For $l>0$ the limiting upper bound for the variation in
Lemma~\ref{lem:taub} is $2l$, by $|a_p|\le2$, \eqref{eq:means} and
Cauchy--Schwarz. If all $c_\tau$ vanished, we would have
$W_{X,l}(a\bar b)\to0$ for every $l>0$, contrary to noncancellation.

\proofstep{One frequency}
For $\epsilon>0$ put
\[
       A_\epsilon(f)=
        \epsilon\sum_{p\notin S}f_p\ell_p p^{-1-\epsilon}.
\]
For each $\tau$,
\[
         A_\epsilon(a_p\bar b_p p^{-i\tau})
                 =\epsilon F(\epsilon+i\tau)
                         \longrightarrow c_\tau.
\]
Moreover $\limsup_{\epsilon\downarrow0}A_\epsilon(|a|^2)\le1$ by
\eqref{eq:corone}. Indeed split into the intervals $[jh,(j+1)h)$ and
bound the exponential above by its value at the left endpoint; the
masses are eventually at most $h+\delta$ for any $\delta>0$, and
$\epsilon h\sum_{j\ge0}e^{-\epsilon jh}\to1$, while a fixed initial
segment contributes $o(1)$. By the same upper and lower endpoint
estimates, \eqref{eq:means} gives $A_\epsilon(|b|^2)\to1$.

For real $t\ne0$ we have $A_\epsilon(|b_p|^2p^{it})\to0$. To see this,
use intervals of length $l$ and replace the phase by its value at the
left endpoint, with error at most $|t|l A_\epsilon(|b|^2)$. Replacing the
exponential weight by its value there changes the sum by at most
$(e^{\epsilon l}-1)A_\epsilon(|b|^2)$, and replacing the interval masses
by $l$ changes it by $o(1)$ for fixed $l$, by \eqref{eq:means} and the
geometric series estimate just used. The result is
\[
 \frac{\epsilon l}{1-e^{(-\epsilon+it)l}},
\]
which tends to zero if $tl\notin2\pi\Z$. Let such $l$ decrease to zero.

For a finite $T\subset\R$ apply positivity to
\[
    A_\epsilon\left(
      \left|a_p-\sum_{\tau\in T}c_\tau b_p p^{i\tau}\right|^2
                 \right).
\]
On expansion the preceding limits give
\begin{equation}\label{eq:resbessel}
     \sum_{\tau\in T}c_\tau^2
              \le \liminf_{\epsilon\downarrow0}
                      A_\epsilon(|a|^2)\le1.
\end{equation}
Thus exactly one $c_\tau$ is nonzero, and it equals $1$ or $-1$.
The orthogonality here is for the exponentially weighted limit; on a
moving interval of fixed length the phase need not average to zero.

\proofstep{Moving intervals}
At the selected frequency $F(z+i\tau)-c_\tau/z$ is holomorphic across
the imaginary axis, and Lemma~\ref{lem:taub} gives
\begin{equation}\label{eq:resshift}
        W_{X,l}(a_p\bar b_p p^{-i\tau})
                       \longrightarrow c_\tau l
                                \qquad(l>0).
\end{equation}
By Cauchy--Schwarz and \eqref{eq:means},
$\liminf_X W_{X,l}(|a|^2)\ge l$ for every $l>0$, with convergence to
$h$ at $l=h$ by \eqref{eq:corone}. For $0<l<h$,
\[
 W_{X,l}(|a|^2)=W_{X,h}(|a|^2)-W_{X+l,h-l}(|a|^2)
\]
gives the reverse upper bound, and concatenation proves convergence for
all $l$.

\proofstep{The two alternatives}
If $c_\tau=-1$, expanding the square with \eqref{eq:resshift} gives the
second alternative. If $c_\tau=1$, the pole of $L$ forces each available
prefactor in \eqref{eq:reflection} to vanish at $1+i\tau$. This gives
the first alternative, using the determinant as well when the second
continuation is available. Finally, the pointwise trace identity at any
frequency would give the Abel limit $+1$ there by \eqref{eq:means},
while the vanishing mean square at any frequency gives the limit $-1$
there, by Cauchy--Schwarz on unit intervals and the endpoint estimates.
Thus the alternatives exclude each other, even at different
frequencies.
\end{proof}

\begin{lem}\label{lem:r2_twist}
In the situation of Theorem~\ref{th:cor}:
\begin{enumerate}
\item if the first alternative holds and all $e_p$ are roots of unity,
then $\tau=0$;
\item if the second alternative holds and the $e_p$ have bounded order,
then $\tau=0$.
\end{enumerate}
\end{lem}
\begin{proof}
At good primes $b_p=d_p\bar b_p$ without any Ramanujan bound, since
$T_p^*=\bar\chi(p)T_p$ by Lemma~\ref{lem:adj}, so $\bar b_p=\bar d_pb_p$.
Put $x_p=a_pp^{-i\tau}$ and $D_p=e_pp^{-2i\tau}$; then
$x_p=D_p\bar x_p$.

(1) At each prime with $x_p=b_p\ne0$ we get $e_p/d_p=p^{2i\tau}$, a root
of unity. There are infinitely many such primes by \eqref{eq:means}. If
$\tau\ne0$, then $2\tau\log p\in\pi\Q$ at each such prime $p$, so the
ratio of the logarithms of any two distinct such primes is rational,
contrary to unique factorization.

(2) From $x_p=D_p\bar x_p$ and $b_p=d_p\bar b_p$,
\[
 |(1-D_p/d_p)x_p|\le2|x_p+b_p| .
\]
If $\tau\ne0$, take an open arc whose closure misses the finitely many
values of $d_p/e_p$. There are arbitrarily late logarithmic intervals of
a fixed length $l>0$ on which $e^{-2i\tau\log p}$ lies in that arc. On
them the second alternative forces $W_{X,l}(|a|^2)\to0$, contrary to
the first limit of \eqref{eq:cor}, which holds by Theorem~\ref{th:cor}.
\end{proof}

\begin{cor}\label{cor:traceonly}
Suppose $G$ is a topological group with a continuous additive
length $\mathcal L:G\to\R$, $F_p\in G$ with
$\mathcal L(F_p)=\log p$, and
$\pi:G\to U(2)$ a continuous representation
whose eigenvalues at $F_p$ are $u_p,v_p$.
Assume the hypotheses of Theorem~\ref{th:cor}
for the trace, and for each real $\nu$ suppose
\begin{equation}\label{eq:unitsign}
         \limsup_{X\to\infty}
            W_{X,1}(|b_p+a_pp^{-i\nu}|^2)>0 .
\end{equation}
Then there is a continuous two-dimensional unitary
representation of $G$ with trace $b_p$ on $F_p$
for almost all $p$. If the $e_p$ have bounded
order, it suffices to test \eqref{eq:unitsign}
at $\nu=0$ and one can take $\pi$ itself.
\end{cor}
\begin{proof}
By \eqref{eq:unitsign} at $\nu=\tau$ the second alternative of
Theorem~\ref{th:cor} is excluded. In the first alternative take
$g\mapsto e^{-i\tau\mathcal L(g)}\pi(g)$. If the $e_p$ have bounded
order, Lemma~\ref{lem:r2_twist}(2) shows that the second alternative
can only occur with $\tau=0$, so \eqref{eq:unitsign} at $\nu=0$
excludes it, and Lemma~\ref{lem:r2_twist}(1) gives $\tau=0$ in the
first alternative.
\end{proof}

A trace on $G$ gives no automatic finite Galois realization. In
particular the image of a compact group under an additive real length is
zero, since the integer multiples of a nonzero number are unbounded.
Nor does the vanishing of the mean square in the second alternative
identify the individual prime values by itself. For example, any
bounded sequence supported on primes $p_j$ with
$\log p_{j+1}-\log p_j\to\infty$ has vanishing mean square on every
interval $[X,X+l)$, since eventually such an interval contains at most
one term, of weight tending to zero.

\begin{prop}\label{prop:r2_pole}
\begin{enumerate}
\item Assume the first continuation in \eqref{eq:reflection}, and let
$L$ and $c_\tau$ be as in the proof of Theorem~\ref{th:cor}. Then
$A_\epsilon(a_p\bar b_pp^{-i\tau})\to c_\tau$ as $\epsilon\downarrow0$
for every real $\tau$. In particular, if
$\limsup_{\epsilon\downarrow0}\Re A_\epsilon(a_p\bar b_p p^{-i\tau})>0$,
then $L$ has a pole at $1+i\tau$.
\item Assume \eqref{eq:cor} and \eqref{eq:reflection}. Suppose that the
auxiliary self-product, with logarithmic coefficients
$|u_p^r+v_p^r|^2/r$, is meromorphic on $\Re s>0$ with its only pole a
simple pole at $s=1$, and that $L$ is meromorphic on $\Re s>0$ with all
possible poles on $\Re s=1$. Then $L$ has a pole on $\Re s=1$.
\end{enumerate}
\end{prop}
\begin{proof}
(1) This was shown in the proof of Theorem~\ref{th:cor}, using only the
continuation of $L$ and the holomorphy of $R$; the limit is the pole
order, since the higher powers are holomorphic there.

(2) If $L$ has no pole on the line, it is holomorphic on $\Re s>0$, and
by the proof of Theorem~\ref{th:cor} some $c_\tau\ne0$, so $L$ has a
zero at some $1+i\tau$. Multiply $D^S$ and the auxiliary self-product
by $L(s+i\tau)\overline{L(\bar s+i\tau)}$. Exactly as in
Proposition~\ref{prop:rank1}, the result is holomorphic on $\Re s>0$
with nonnegative Dirichlet coefficients. The logarithmic coefficients at
a prime are now the squared absolute power sums $|A_j|^2$ of the four
numbers $\alpha_p,\beta_p,u_p p^{-i\tau},v_p p^{-i\tau}$, divided by
the power index. Some $|A_j|\ge1$ with $1\le j\le4$: otherwise the first
four elementary symmetric functions would also be smaller than one in
modulus, by induction from
\[
 j e_j=\sum_{i=1}^j(-1)^{i-1} e_{j-i} A_i,\qquad e_0=1,
\]
obtained by logarithmic differentiation of $\prod(1+x_i Z)$, which
contradicts $|e_4|=1$. The series would therefore diverge at $s=1/4$, a
contradiction.
\end{proof}

The criterion in Proposition~\ref{prop:r2_pole}(1) can replace both
conditions in \eqref{eq:cor} if \eqref{eq:reflection} holds. The
continuation assumption in Proposition~\ref{prop:r2_pole}(2) is an
additional hypothesis beyond \eqref{eq:reflection}.

Thus to deduce a cofinite trace match it suffices to
construct an auxiliary pair with the noncancellation of \eqref{eq:cor},
the bound \eqref{eq:corone}, the first continuation in
\eqref{eq:reflection} and the sign condition \eqref{eq:unitsign}. To
recover both local parameters from this comparison we have used the
second continuation as well. For the finite-image approach of
Theorem~\ref{th:reduction} one must still connect the traces to a finite
Galois representation.

\subsection{Recovering unit moduli at omitted good primes}
\label{sec:omitgood}
\sectionopening{In this subsection, we show that matching both local parameters outside a finite set, together with a restriction on the zeros of the auxiliary product $Z_U$, forces $|\alpha_p|=|\beta_p|=1$ at every good prime (Proposition~\ref{prop:omitgood}), even without finite descent. The local polynomials themselves are identified by Proposition~\ref{prop:comparison}.}

Suppose for some finite $U$ containing the level primes that unitary
pairs $(u'_p,v'_p)$, $p\notin U$, have the same trace and determinant as
$(\alpha_p,\beta_p)$ outside a finite set; the twist of
Theorem~\ref{th:cor} can be absorbed into the given pairs. Put
\[
     Z_U(s)=\prod_{p\notin U}
        (1-u'_pp^{-s})^{-1}(1-v'_pp^{-s})^{-1}
                        \qquad(\Re s>1).
\]

\begin{prop}\label{prop:omitgood}
Suppose there is a nonzero polynomial $P$ such that
$P(s)Z_U(s)$ extends holomorphically to $\Re s>0$
and has no zero in $0<\Re s<1/2$. Then
$|\alpha_p|=|\beta_p|=1$ at every $p\nmid M$.
If all zeros of the extension in $\Re s>0$
lie on $\Re s=1/2$, the same holds for $L_h$
and for its products with any finite list
of distinct deleted Euler polynomials $Q_p(p^{-s})$.
\end{prop}
\begin{proof}
For a finite set $R$ put
\[
 L^R_h(s)=L_h(s)\prod_{p\in R}Q_p(p^{-s}),
\]
holomorphic on $\Re s>0$ by Lemma~\ref{lem:fe}. Enlarge $R$ to a set
$S$ containing $U$ and every exception to the comparison. Then
\[
     P(s)L^S_h(s)=(P(s)Z_U(s))
            \prod_{p\in S\setminus U}
                         (1-u'_pp^{-s})(1-v'_pp^{-s}),
\]
by absolute convergence for $\Re s>3/2$ and by analytic continuation for
$\Re s>0$. A zero of $L^R_h$ persists on the left, since the enlargement
only multiplies by entire functions, and the factors on the right other
than $P(s)Z_U(s)$ are nonzero for $\Re s>0$. Thus the assumed
restrictions on zeros pass to every $L^R_h$.

Now fix $p\nmid M$. If a root $\gamma$ has $|\gamma|>1$, choose a
logarithm and put $s=\log\gamma/\log p$. By Lemma~\ref{lem:half},
$0<\Re s<1/2$. But $Q_p(p^{-s})=0$, so $L_h^{\{p\}}(s)=0$, a
contradiction. Since $|\alpha_p\beta_p|=1$, both roots have modulus one.
\end{proof}

The restriction on zeros is an extra hypothesis on the auxiliary
object, and it does not identify the auxiliary pairs at the omitted
primes. For example, deleting one of their factors and replacing it by
any other unitary pair multiplies $Z_U$ by a holomorphic unit in
$\Re s>0$, which leaves all the hypotheses about zeros unchanged.
Proposition~\ref{prop:comparison} uses the additional functional
equation of a second arithmetic object to identify the local
polynomials, including those at the bad primes.

\section{A reflection criterion using odd characters}\label{sec:reflection}
\sectionopening{In this section, we derive the two continuations in \eqref{eq:reflection} from an estimate on finite twisted sums of the auxiliary sequence alone: Theorem~\ref{th:mirror} deduces them from Hypothesis~\ref{hyp:mirror}. The main steps are an average over prime moduli for long sums (Lemma~\ref{lem:r3_long}), a restriction on rational ratios for short sums (Lemma~\ref{lem:r3_short}), and a comparison of two polynomials attached to a single prime (Lemma~\ref{lem:r3_twoeq}). We give the details over $\Q$. On the Maass side we use the fourth moment bound of Proposition~\ref{prop:four} and the reflection estimate of Lemma~\ref{lem:mirror}. Section~\ref{sec:completion} gives a sufficient analytic condition for Hypothesis~\ref{hyp:mirror}, and Proposition~\ref{prop:four} is used again in Section~\ref{sec:spectral}.}

\subsection{The fourth moment and a truncation}\label{sec:r3_fourth}
\sectionopening{In this subsection, we prove the fourth moment bound for the coefficients of $h$ and a truncation at $|b|\le4$ (Proposition~\ref{prop:four}), together with a variant for the function $G_5$ (Lemma~\ref{lem:r3_gfive}). The fourth moment enters the proof of Theorem~\ref{th:mirror} through \eqref{eq:small}, and Section~\ref{sec:spectral} uses it again.}

Continue to write $h$ for the primitive form and put $b(n)=c_h(n)$
for $n>0$. For finite $S$ containing the level primes write
$b^S(n)=b(n)\mathbf1_{(n,\prod_{p\in S}p)=1}$.

\begin{prop}\label{prop:four}
For each $\epsilon>0$,
\[
 \sum_{n\le Z}\frac{|b^S(n)|^4}{n}\ll_{\epsilon,h} Z^\epsilon
 \quad(Z\ge1),\qquad
 \limsup_{\epsilon\downarrow0}
 \frac{\sum_{p\notin S}|b_p|^4p^{-1-\epsilon}}{\log(1/\epsilon)}
 \le4.
\]
There are arbitrarily large positive integers $X$ with
$W_{X,1}(|b|^2\mathbf1_{|b|\le4})>2/3$.
\end{prop}
\begin{proof}
\proofstep{Square integrability}
We show first that the lift $\Phi_h$ of Subsection~\ref{sec:heckeadelic}
generates a unitary cuspidal representation to which a fourth moment
theorem applies. Its central character on a scalar idele $z$ with
$z_f=t u$, $t\in\Q_{>0}$ and $u\in\widehat\Z^\times$, is
\[
 \omega(z)=\psi(u\bmod M)^{-1}.
\]
It is trivial on rational scalars by evenness. We use square integrability
modulo the center with this character. The norm squared of $\Phi_h$
is a fixed positive multiple of the classical norm squared.
Indeed the factorization in Subsection~\ref{sec:heckeadelic} reduces integration to the quotient
of $G^+(\R)\times\mathcal K$ by the rational intersection on the left,
and by real scalars and compact central units on the right.
Modulo scalars the real measure in the coordinates
$(gi,\text{rotation})$ is hyperbolic area times rotation measure by
invariance. All remaining compact fiber volumes are constant, disregarding
the measure-zero elliptic orbits. The measures here are the invariant
group measures, obtained locally on matrices by dividing additive measure
by $|\det|^2$ and normalizing integral invertible groups at finite places
to have volume one.

\proofstep{Cuspidality}
For the constant term integrate $\Phi_h(n(x)g)$ over $\Q\backslash\A$,
where $n(x)=\m1x01$. Write $g=\gamma(g_\infty,k)$ as before.
Choose $\delta\in\SL_2(\Z)$ with $\gamma\delta$ upper triangular
by taking a primitive first column on the required rational line.
Conjugation through $\gamma\delta$ rescales $x$ by a nonzero rational,
preserving the normalized additive measure on the quotient. Use the
fundamental set $[0,M)\times M\widehat\Z$, obtained by clearing finite
denominators and then reducing modulo $M$. The finite part of
$\delta n(x)\delta^{-1}$ is principal congruence modulo $M$, so the
integral reduces up to a constant to the vanishing period-$M$ mean
of $h|\delta$ at $\delta^{-1}g_\infty i$. Thus $\Phi_h$ and its right
translates are cuspidal.

The vanishing persists in their Hilbert closure
in the local $L^2$ sense. Indeed on any compact set of $g$ the
integral operator is continuous in local $L^2$ by Cauchy--Schwarz
and compactness of the chosen representatives for $x$ up to boundary.
Pullback to compact sets is locally bounded in this norm, by discreteness
of the rational group modulo scalars and local integration in
the scalar coordinate. For discreteness use conjugation on matrices,
which kills just the scalars and has rational entries on rational
matrices. A compact set of adeles contains only finitely many rationals
by bounded denominators.

\proofstep{Irreducibility}
Take the orthogonal projection onto any closed
invariant subspace of this cyclic Hilbert space. It commutes with right
translation by unitarity. The projected vector retains the finite
character, all the Hecke eigenvalues and the right rotation invariance.
It also retains parity, since right translation at infinity by
$\diag(-1,1)$ realizes $R$ after multiplication on the left by the
same rational matrix, whose finite character is one.
Before choosing a smooth representative we pass to a function of
the real component by integrating
$\theta(k)(P\Phi_h)(g_\infty,k)$ over $\mathcal K$ with probability
measure, where $P$ is the projection. Right equivariance recovers
the vector almost everywhere from this integral by Fubini.

\proofstep{The eigenvalue equation}
For the differential equation, average on circles centered at
the argument, using radius $r$ in the unit disk model with center zero.
These are averages of right translations, since rotations act transitively
on each circle and the real action is isometric. The multiplier on
$\Phi_h$ is the unique solution near zero of
\[
 A''(r)+r^{-1}A'(r)=-(1-r^2)^{-2}A(r),\qquad A(0)=1,\quad A'(0)=0.
\]
Indeed the map $w=(z-i)/(z+i)$ gives metric
$4|dw|^2/(1-|w|^2)^2$ and angular averaging eliminates the angular
derivative. The averaged function has initial value the original
central value.

Integrating $(rA')'$ twice gives uniqueness since
the difference is bounded in supremum norm on $[0,r]$ by
$r^2/(4(1-r^2)^2)$ times that norm. The multiplier identity passes
to the projection. Integrate it against a nonnegative smooth radial
kernel of small support and mass one, whose multiplier is nonzero
by continuity. This gives a smooth representative since convolution
on the disk against a smooth compactly supported function of squared
disk radius permits all derivatives on the kernel locally.
The circle identities now hold pointwise. The coefficient of $r^2$
in the average is a quarter of the Euclidean Laplacian at the center,
and $A(r)=1-r^2/4+O(r^4)$, giving the required hyperbolic eigenvalue.

Consequently the projected classical function lies in $S_M(\psi)$
by the square integrability argument in Subsection~\ref{sec:fourier}.
Its parity and all Hecke eigenvalues fix it up to a scalar by
\eqref{eq:coeff}, allowing zero. Idempotence makes the scalar zero
or one. Cyclicity proves irreducibility.

\proofstep{The fourth product}
We use the unitary $\GL_2$ estimate and fourth product of
\cite[pp.~1--2, (2.2) on p.~5, Lemma~3.1 on pp.~6--7]{Walji}.
For the local identification use
\cite[Thm.~3.6, Def.~3.5, Cor.~4.1.2 and Prop.~7.2]{Cogdell}.
The irreducible subrepresentation just obtained is in the cuspidal
Hilbert space with fixed unitary central character. Its local factors
are generic, and the spherical line for $p\nmid M$ has eigenvalues
$p^{1/2}$ times the Satake trace and the Satake determinant for the
two unscaled elementary Hecke operators, respectively. These are the
operators for determinant valuation one and central $pI$ in
\eqref{eq:right} and the calculation following it. Thus the trace
in Walji's notation is $b_p$ and the determinant is $d_p$. For the
contragredient the trace of the $r$th power is $\overline{t_{p,r}}$
by Lemma~\ref{lem:adj} and the determinant. The product for two
copies of the representation and two of its contragredient thus
has local logarithm
\[
 \sum_{r\ge1}\frac{|t_{p,r}|^4}{r p^{rs}}
\]
at good primes. Its pole order at one is at most four, including the
dihedral case.

For absolute convergence on $\Re s>1$, the decomposition
in the proof of that lemma writes the product off a finite set as
a product of Rankin--Selberg factors between unitary cuspidal
constituents of the tensor product with the dual. These are the
trivial character and the adjoint in the nondihedral case. In the
dihedral case the quadratic character and the induction of a quotient
of conjugate characters replace the adjoint, splitting the induction
into characters if necessary. The quotient is unitary since the
real norm powers cancel. Indeed the absolute value of a Hecke
character is trivial on the compact norm-one idele class group
\cite[Ch.~V, 4.4, p.~171]{CFT} and the norm is invariant under
conjugation. Apply \cite[\S\S3.1--3.2, pp.~6--8, (3.5)]{Thorner}
to these constituents over $\Q$, removing any unitary real norm
twist of a central character by a purely imaginary shift in $s$.
This normalization does not change absolute convergence.
The unramified bound $B_p\le p^{7/64}$ \cite[Appendix~2]{Kim}, see also \cite[p.~2]{Walji}, ensures
that restoring or deleting any further good factors changes the
logarithm by $O(1)$ near one. All primes outside $M$ are unramified
by the fixed vector in Subsection~\ref{sec:heckeadelic}. Positivity of the
logarithmic coefficients now gives the second asserted inequality.

\proofstep{The first estimate}
For $p\notin S$ we have $|b(p^j)|\le(j+1)B_p^j$.
Since $2(1-4\cdot7/64)>1$, the terms $j\ge2$ in the local fourth
moment series at $1+\epsilon$ are summable over the primes, by
summing a geometrically decreasing series times $(j+1)^4$.
The first-power terms are summable by the product estimate just proved.
Multiplicativity gives the assertion on multiplying by $Z^\epsilon$.

\proofstep{Truncation}
Finally put $M_j=W_{j,1}(|b|^4)$ for positive integers $j$.
For primes in that interval the weight $p^{-1-\epsilon}$ is at least
$(\ell_p/p)e^{-\epsilon(j+1)}/(j+1)$. Summing over $j$ and using
\[
 \sum_{j\ge1}\frac{e^{-\epsilon j}}{j}=-\log(1-e^{-\epsilon})
\]
gives $\liminf_j M_j\le4$. Along a sequence with $M_j\le4+o(1)$,
since $t^2\mathbf1_{t>4}\le t^4/16$,
\[
 W_{j,1}(|b|^2\mathbf1_{|b|\le4})\ge W_{j,1}(|b|^2)-M_j/16\ge3/4-o(1)
\]
by \eqref{eq:means}.
\end{proof}

A variant gives negative weight to the omitted primes. Set
\[
 G_5(t)=\begin{cases}t^2/4,&0\le t\le5,\\ -2t,&t>5.\end{cases}
\]

\begin{lem}\label{lem:r3_gfive}
Along the sequence of integers $j$ with $M_j\le4+o(1)$ in the proof of
Proposition~\ref{prop:four},
\[
 W_{j,1}(G_5(|b|))\ge\frac{73}{500}-o(1)>\frac19 .
\]
\end{lem}
\begin{proof}
We have $G_5(t)\ge t^2/4-13t^4/500$ (divide by $t^4$ for $t>5$).
With $t=|b_p|$, along that sequence \eqref{eq:means} gives
\[
 W_{j,1}(G_5(|b|))\ge\tfrac14W_{j,1}(|b|^2)-\tfrac{13}{500}M_j
 \ge\tfrac14-\tfrac{52}{500}-o(1)=\tfrac{73}{500}-o(1).
\]
\end{proof}

The lower bound is used in the form $73/500>1/9=(1/3)^2$, the
square of an inverse dimension at most $1/3$. In the cuspidal
fourth-power case Lemma~\ref{lem:packetmom} below gives
$W_{X,1}(G_5(|b|))\ge99/500-o(1)$ for every large real $X$.
Subsection~\ref{sec:packets} gives a finite group argument using
three simultaneous samples. Obtaining the auxiliary data
remains a separate problem.

\subsection{The hypothesis on the auxiliary coefficients}\label{sec:r3_hyp}
\sectionopening{In this subsection, we state Hypothesis~\ref{hyp:mirror}, an estimate on finite sums of the auxiliary coefficients twisted by odd characters to large prime moduli, and Theorem~\ref{th:mirror}, which deduces \eqref{eq:reflection} from it. The proof occupies Subsections~\ref{sec:r3_maass}--\ref{sec:r3_oneprime}. Section~\ref{sec:completion} gives a sufficient condition for the hypothesis.}

Let $a$ be multiplicative with $a(1)=1$, $|a(p^j)|\le j+1$ and
$a(p^j)=H_j(u_p,v_p)$ outside a finite set $S_0$ containing the
primes of $M$, where $|u_p|=|v_p|=1$. Thus $a(p)=a_p$ there.
Choose the even smooth function
\[
 \varphi(t)=\begin{cases}\exp(-1/(1-t^2)),&|t|<1,\\0,&|t|\ge1.\end{cases}
\]
All derivatives vanish at the endpoints by exponential decay.
For a prime $q>2$, write $\mathbb E_q$ for the uniform average over
odd Dirichlet characters $\xi$ modulo $q$. For a sequence $c(n)$, define
\[
 F_c(x,\xi)=\sum_{n\ge1}\frac{c(n)}{\sqrt n}\xi(n)n^{-iT}
                       \varphi(B(x-\log n)).
\]
We suppress $T,B$ when fixed.

\begin{hyp}\label{hyp:mirror}
For some fixed integers $k\ge12$, $L>16k^2+2k+10$, and all
sufficiently large real $B$, put $Q=B^L$ and
$U=(2L-2k^2)\log B$. There exists $T\in[B^k,2B^k]$ such that,
for at least $c Q/\log Q$ primes $q\in[Q,2Q]$ with a fixed $c>0$,
there are a real
$\kappa_a$ and complex $\eta_a(\xi)$ of modulus at most one with
\begin{align}
 |\kappa_a-2\log q|&\le k^2\log B,\nonumber\\
 \mathbb E_q |F_a(x,\xi)-\eta_a(\xi)
               \overline{F_a(\kappa_a-x,\xi)}|^2&\le B^{-8}
                  \qquad (|x-U|\le\log B).\label{eq:mirror}
\end{align}
The same $\kappa_a,\eta_a$ must work throughout this interval.
\end{hyp}

\begin{thm}\label{th:mirror}
Hypothesis~\ref{hyp:mirror} implies \eqref{eq:reflection} for every
$w\notin S_0$ and every fixed finite $S\supseteq S_0\cup\{w\}$.
In fact each of the two
functions continues holomorphically to a half-plane $\Re s>1-\delta$
with $\delta>0$.
\end{thm}
The hypothesis concerns only finite sums of $a$. In particular
it requires neither a mixed $L$-function nor information about its
poles. We prove the corresponding assertion for $b$.

\subsection{Reflection for the Maass coefficients}\label{sec:r3_maass}
\sectionopening{In this subsection, we prove that the Maass coefficients $b$ satisfy \eqref{eq:mirror}, with phases of modulus one (Lemma~\ref{lem:mirror}). The proof uses the functional equation of the twists $L^b_\xi$, a bound in the strip \eqref{eq:strip}, and the orthogonality relation \eqref{eq:odd} for odd characters. The lemma is used in Subsections~\ref{sec:r3_short} and~\ref{sec:r3_oneprime}, and in Section~\ref{sec:completion}.}

\begin{lem}\label{lem:mirror}
With the parameters of Hypothesis~\ref{hyp:mirror}, for $b$ the
assertion \eqref{eq:mirror} holds for every indicated $T$ and every
prime in the range, with $\eta_b(\xi)$ of modulus one.
\end{lem}
\begin{proof}
\proofstep{The twisted forms}
All these primes are coprime to $M$ for large $B$. Put
$\tau(\xi)=\sum_{a\bmod q}\xi(a)\ee(a/q)$. Since $\xi$ is nontrivial,
$\sum_a\xi(a)=0$ by multiplication by $-1$. Changing variables gives
$\sum_a\bar\xi(a)\ee(na/q)=\xi(n)\tau(\bar\xi)$ even when $q\mid n$,
and squaring and summing over $n\bmod q$ gives
$|\tau(\bar\xi)|=\sqrt q$. Thus
\[
 h_\xi(z)=\frac{1}{\tau(\bar\xi)}
    \sum_{a\bmod q}\bar\xi(a)h(z+a/q)
\]
has coefficients $c_h(n)\xi(n)$ and parity $(-1)^{1-e}$. For
$a\not\equiv0\bmod q$ choose $j$ with $aMj\equiv-1\bmod q$.
With $n(t)$ denoting translation, one has the matrix identity
\[
 n(a/q) W_{Mq^2}=
 q\begin{pmatrix}(1+aMj)/q&a\\Mj&q\end{pmatrix} W_M n(j/q).
\]
The intervening matrix belongs to $\Gamma_0(M)$ and
$\bar\xi(a)=\xi(-Mj)$. By the proof of Lemma~\ref{lem:fe},
$h|W_M=C\overline{h(-\bar z)}$ with $|C|=1$. Applying the Gauss
sum again gives $h_\xi|W_{Mq^2}=C_\xi\overline{h_\xi(-\bar z)}$
with $C_\xi=C\psi(q)\xi(-M)\tau(\xi)/\tau(\bar\xi)$.
The same Mellin integral, with $e'=1-e$ and $D=Mq^2$, gives an entire
completion of $L_\xi^b(s)=\sum_{n\ge1}b(n)\xi(n)n^{-s}$. On the
central line it gives
\begin{align*}
 L_\xi^b(1/2+it)&=G_\xi(t)\overline{L_\xi^b(1/2+it)},\\
 G_\xi(t)&=(-1)^{e'} C_\xi D^{-it}
 \frac{\GR(1/2+e'-it)^2}{\GR(1/2+e'+it)^2}.
\end{align*}

\proofstep{A bound in the strip}
On $-1\le\Re s\le2$ one has
\begin{equation}\label{eq:strip}
 |L_\xi^b(s)|\ll_h q^3(3+|\Im s|)^4 .
\end{equation}
On the right boundary use absolute convergence. On the left the
functional equation contributes $D^{3/2}$ and the modulus of the
gamma quotient is $O((3+|\Im s|)^3)$. To see this without a
sectorial asymptotic, the product in Lemma~\ref{lem:self} gives,
on any compact interval of positive real parts, for $|v|\ge1$,
\[
 \frac{\Gamma'}{\Gamma}(u+iv)=\log(u+iv)+O(1/|v|),\qquad
 \left(\frac{d}{dz}\right)^j\frac{\Gamma'}{\Gamma}(u+iv)
        =O_j(|v|^{-j})\quad(j\ge1).
\]
Indeed compare $\log n-\sum_{m=0}^n(z+m)^{-1}$ with the corresponding
integral using $\int_0^\infty|z+t|^{-2}dt=O(1/|v|)$ for the error.
The differentiated series are bounded by the same integral comparison
for absolute powers $j+1$. The product and differentiated series
converge normally on compact subsets after removing the harmonic
terms. Shift by the gamma recurrence to cover all fixed real parts
at $|v|\ge1$. Integrating the real part horizontally now gives the
stated quotient bound. For bounded $v$ use continuity of the quotient
including the zeros of the reciprocal gamma function.
In the strip the Mellin integral of the completion is bounded for
each fixed $q$, and the reciprocal gamma factors grow at most like
$\exp(O((1+|v|)\log(2+|v|)))$ by vertical integration of the same
derivative. Apply the maximum principle on expanding rectangles to
$L_\xi^b(s)(s+3)^{-4}e^{\epsilon s^2}$ and let $\epsilon\downarrow0$
to get \eqref{eq:strip}, uniformly in $\xi,q$.

\proofstep{Inversion}
Write $\widehat\varphi(v)=\int\varphi(t)e^{-ivt}dt$.
Fourier inversion here follows by inserting a Gaussian multiplier,
using the Gaussian transform above and taking the approximate identity
limit. All polynomial moments of $|\widehat\varphi|$ are finite by
integration by parts. Then
\begin{equation}\label{eq:inversion}
 F_b(x,\xi)=\int_{\R}\widehat\varphi(v/B)e^{ivx}
           L_\xi^b(1/2+iT+iv)\frac{dv}{2\pi B}.
\end{equation}
Indeed start on $\Im v=-3/2$ where the series is absolutely convergent,
and shift to the real line by \eqref{eq:strip}. Inversion on the
shifted line follows from ordinary inversion applied to an exponential
multiple of $\varphi$. Integration by parts gives rapid decay uniformly
in each fixed horizontal strip.

\proofstep{The phase}
Take
\[
 \eta_b(\xi)=G_\xi(T),\qquad \kappa_b=iG_\xi'(T)/G_\xi(T).
\]
The latter is real and independent of $\xi$, since only the constant
in $G_\xi$ depends on the character. The derivative estimates give
\[
 \kappa_b=\log D+2\log(T/(2\pi))+O(1/T),
\]
so $|\kappa_b-2\log q|\le k^2\log B$. Write
$G_\xi(T+v)=\eta_b(\xi)e^{-i\kappa_b v}R(v)$.
For $|v|\le B^2$ the logarithm of $R$ vanishing at zero has zero
linear term and $j$th derivative $O_j(T^{1-j})$ for $j\ge2$.
Consequently for each fixed $A>0$ there is an expansion
\[
 R(v)=1+\sum_{j=2}^{J}c_j v^j+O_A(B^{-A}),
 \qquad |c_j|\ll_A T^{-j/2}.
\]
Indeed truncate the logarithm at degree $d$ with error
$O_d(B^{2d+2}T^{-d})$, then truncate its exponential at degree $d$
in that polynomial, with error $O_d((B^4/T)^{d+1})$.
Choose $d$ sufficiently large. A product of terms of total degree
$j$ uses at most $j/2$ factors, giving the coefficient bound.

\proofstep{The reflected sum}
Insert the functional equation and this expansion into
\eqref{eq:inversion}. The error can be made $O(B^{-10})$ uniformly
in the characters. For $|v|\le B^2$ take $A>3L+4k+20$ in view
of \eqref{eq:strip}. Outside, use $|R|=1$ and integrate the rapid
decay of $\widehat\varphi(v/B)$ against the fixed polynomial and the
same strip bound, increasing the number of integrations by parts as
needed. By evenness and reality the main term is
$\eta_b(\xi)\overline{F_b(\kappa_b-x,\xi)}$. Each term of positive
degree is, up to a constant of modulus $|c_j|$, the conjugate of
the $j$th derivative in the spatial variable at $\kappa_b-x$.

\proofstep{Mean squares}
For $|x-U|\le\log B$ these derivatives use only $n\le Z=B^{4k^2}$,
since $\kappa_b-x\le(3k^2+1)\log B+2\log2$.
The character identity
\begin{equation}\label{eq:odd}
 \mathbb E_q\,\xi(n)\overline{\xi(m)}
 =\mathbf1_{q\mid n-m}-\mathbf1_{q\mid n+m}
\end{equation}
holds even on nonunits. On units this follows by projecting the
full character sum by $1-\xi(-1)$. To see orthogonality directly,
the commuting unitary translations on functions on the finite group
have a simultaneous orthonormal eigenbasis by restriction to successive
eigenspaces. Each eigenvector is a character up to scale by evaluating
at the identity. Hence the matrix $(\xi(g)/\sqrt{q-1})_{\xi,g}$ over
all characters $\xi$ and units $g$ modulo $q$ is unitary, which is
character orthogonality, and exactly half the characters are odd.

In our range $2Z<q$. Each derivative thus has mean square
$\ll_j B^{2j}\sum_{n\le Z}|b(n)|^2/n\ll_{j,h,L} B^{2j}\log B$
by Lemma~\ref{lem:self} and partial summation. By the triangle
inequality in the character $L^2$ norm the total error is
$O(B^{-10}+(B^2/T)\sqrt{\log B})$, which is at most $B^{-4}$
for large $B$. This proves the lemma.
\end{proof}

\subsection{Long sums and the diagonal}\label{sec:r3_long}
\sectionopening{In this subsection, we choose one prime $q$ satisfying \eqref{eq:mirror} for which the averaged long correlations $\mathcal L_q$ of $a^w$ and $b^S$ vanish off the diagonal and reduce on it to the interval sums $I(u,H)$ (Lemma~\ref{lem:r3_long}). The proof uses the bounds \eqref{eq:small} (Lemma~\ref{lem:r3_small}) and the additive twist bound \eqref{eq:wilton} (Lemma~\ref{lem:r3_wilton}). The result is used in Subsection~\ref{sec:r3_oneprime}.}

Fix $w\notin S_0$ and finite $S\supseteq S_0\cup\{w\}$. Put
$a^w(n)=a(n)\mathbf1_{w\nmid n}$. In the rest of the proof of
Theorem~\ref{th:mirror} constants may depend on the fixed forms,
$S,k,L$ and any specified finite set of shifts. We write $B^{o(1)}$
for a bound $O_\epsilon(B^\epsilon)$ for every $\epsilon>0$.

\begin{lem}\label{lem:r3_small}
For every fixed $D$,
\begin{equation}\label{eq:small}
 \max_{n\le B^D}|a(n)|\le B^{o(1)},\qquad
 \sum_{n\le B^D}\frac{|b^S(n)|^4}{n}\le B^{o(1)}.
\end{equation}
\end{lem}
\begin{proof}
For the first assertion use the divisor bound
$\prod_{p^j\parallel n}(j+1)\ll_\epsilon n^\epsilon$, proved by
$j+1\le2^j$ for large primes and bounding
$\sup_{j\ge0}(j+1)p^{-j\epsilon}$ separately at the finitely many
small ones. The second follows from Proposition~\ref{prop:four}.
\end{proof}

\begin{lem}\label{lem:r3_wilton}
Uniformly in $\theta\in\R$, for $x=U+O(1)$,
\begin{equation}\label{eq:wilton}
 \left|\sum_m \frac{b^S(m)}{\sqrt m}m^{-iT}
           \varphi(B(x-\log m))\ee(m\theta)\right|\ll (1+T)^2 .
\end{equation}
\end{lem}
\begin{proof}
Put $X=e^x$ and define on $t>0$
\[
 V(t)=\frac{\varphi(-B\log t)t^{-iT}}{\sqrt t K(2\pi t)}
\]
and zero on $t\le0$. It is supported in $[e^{-1},e]$ with derivatives
through order two bounded by $O((1+T)^2)$, using $B\le T$.
The trigonometric polynomial $\sum_m V(m/X)\ee(m\theta)$ has
$L^1$ norm $O((1+T)^2)$. Indeed the trivial bound is $O(X)$,
and two differences give $O((1+T)^2/(X\|\theta\|^2))$ with
$\|\theta\|=\min_{n\in\Z}|\theta-n|$. Split the integral
at $1/X$. Convolve this polynomial on the circle with
$h(\theta+i/X)$ and multiply by $X^{-iT}$. The positive Fourier
modes give exactly the sum for $b$ by \eqref{eq:exp}. To keep only
$b^S$ use finite Fourier inversion of the periodic indicator, which
amounts to a fixed finite combination of translates. This proves
\eqref{eq:wilton} by boundedness of $h$.
\end{proof}

For an integer vector $j=(j_p)_{p\in S}$, put
\[
 r_j=\prod_{p\in S}p^{j_p},\qquad z_j(\xi)=\prod_{p\in S}
                        (\xi(p)p^{-iT})^{j_p}.
\]
We always take $B$ large enough that $q\notin S$. For two functions
of $x,\xi$ define, with $0\le H\le1$,
\[
 [f,g]_q(j,y)=B\int_0^H \mathbb E_q\,z_j(\xi)
 f(U+y+t-\log r_j,\xi)\overline{g(U+y+t,\xi)}\,dt.
\]
Write $\mathcal L_q(j,y)=[F_{a^w},F_{b^S}]_q(j,y)$.

\begin{lem}\label{lem:r3_long}
For every fixed finite set of pairs $(j,y)$ and every
$H\in[0,1]$ there is a \emph{single} prime $q$ satisfying
\eqref{eq:mirror} for $a$ such that for all $(j,y)$ in that set
\begin{align}
 \mathcal L_q(j,y)&=O(B^{-2})
       &&\text{if }j_w\ne0\text{ or some }j_p>0,\label{eq:longvan}\\
 \mathcal L_q(0,y)&=c_\varphi I(U+y,H)+O(B^{-1/3}),\label{eq:longmatch}\\
 I(u,H)&=\sum_{u\le\log m<u+H}a(m)\overline{b^S(m)}/m,
       & c_\varphi&=\int_\R\varphi(t)^2\,dt>0.\nonumber
\end{align}
The prime may depend on $H$, whereas all bounds are uniform in $H$.
\end{lem}
\begin{proof}
\proofstep{The diagonal}
Write $r_j=r/s$ in lowest terms. Expand the two sums, with $n$
in the first one and $m$ in the second. Apart from phases independent
of the character the averaging factor is
$\mathbf1_{q\mid rn-sm}-\mathbf1_{q\mid rn+sm}$ by \eqref{eq:odd}.
Subtract the diagonal $\mathbf1_{rn=sm}$. If $j_p>0$ then a diagonal
term would have $p\mid m$, and for $j_w<0$ it would have $w\mid n$.
Both are excluded by the deletions. At $j=0$ the diagonal after
integration is the sum defining $I$ with the interval indicator
replaced by $B\int_0^H\varphi(B(U+y+t-\log m))^2dt$. This equals
$c_\varphi$ times the indicator except within $1/B$ of the endpoints.
The exceptional intervals have total harmonic mass $O(1/B)$ since
$e^U\ge B$, by integral comparison. Cauchy--Schwarz, \eqref{eq:small}
and $\sum_{m\le e^{U+O(1)}}|b(m)|^2/m\ll\log B$ give a total
error $O(B^{-1/2+o(1)})$.

\proofstep{The terms off the diagonal}
We bound the sum over $q\in[Q,2Q]$ of the absolute off-diagonal
errors. Freeze the integration variable. Both indices are at most
$C e^U$. Write $A_n,D_m$ for their weights including phases but
omitting the character, with $D_m$ conjugated. Thus
$\sum |A_n|^2\le B^{o(1)}$ by \eqref{eq:small}, and the Fourier
sum for $D_m$ is $O(T^2)$ by \eqref{eq:wilton}. Multiply the errors
by phases $\lambda_q$ making them nonnegative real. Define
\[
 E(d)=\mathbf1_{0<|d|\le C' e^U}\sum_{q\mid d}\lambda_q ,
\]
where $C'$ covers both $rn\pm sm$ and the sum is over the indicated
primes only. Since $C'e^U<Q^3$, at most two primes contribute to any
nonzero $d$. The two resulting sums are
$\sum_{n,m}A_nD_m E(rn\pm sm)$. By integrating against the Fourier
polynomial for $E$ and applying Cauchy--Schwarz to the polynomials
for $A$ and $E$, each is at most
\[
 \left(\sum |A_n|^2\right)^{1/2}
 \sup_\theta\left|\sum_m D_m\ee(\pm sm\theta)\right|
 \left(\sum |E(d)|^2\right)^{1/2}
 \ll B^{o(1)} T^2 e^{U/2}.
\]
This use of the difference of the two congruences includes terms
on which both character values vanish. At $rn=sm$ the second
congruence is still counted when $q\mid sm$.

\proofstep{Choice of the prime}
Integrate and multiply by $B$. The total is
$O(Q B^{1+2k-k^2+o(1)})$. By Hypothesis~\ref{hyp:mirror}
there are $\gg Q/\log Q$ primes satisfying \eqref{eq:mirror}. Averaging
the sum of errors over the finite set of pairs gives such a prime with
all off-diagonal errors $O(B^{-2})$, as asserted.
\end{proof}

\subsection{Short sums and rational ratios}\label{sec:r3_short}
\sectionopening{In this subsection, we compare the correlations of the sums with those of their reflections (Lemma~\ref{lem:r3_difference}) and show that the averaged correlations $\mathcal M_q$ of the reflected sums are small except at one value $d$ of the $w$-coordinate (Lemma~\ref{lem:r3_short}). Both are used in Subsection~\ref{sec:r3_oneprime}.}

For $c=a,b$ define
\[
 F_{c,*}(x,\xi)=\eta_c(\xi)\overline{F_c(\kappa_c-x,\xi)} .
\]
Use the \emph{same} phases and centers when $c$ is replaced by
$a^w$ and $b^S$, respectively. Set
$\mathcal M_q=[F_{a^w,*},F_{b^S,*}]_q$ and let
$\mathcal D_q=[F_a,F_b]_q$, $\mathcal D_{q,*}=[F_{a,*},F_{b,*}]_q$.

\begin{lem}\label{lem:r3_difference}
At any fixed finite set of shifts $(j,y)$, for each prime $q\in[Q,2Q]$
satisfying \eqref{eq:mirror} for $a$, in particular for the prime of
Lemma~\ref{lem:r3_long},
\begin{equation}\label{eq:difference}
 \mathcal D_q(j,y)-\mathcal D_{q,*}(j,y)=O(B^{-2}).
\end{equation}
\end{lem}
\begin{proof}
The reflected sums have length at most $Z=B^{4k^2}$ as in
Lemma~\ref{lem:mirror}, and their character $L^2$ norms are
$B^{o(1)}$ by \eqref{eq:odd}, \eqref{eq:small} and
Lemma~\ref{lem:self}. The unreflected sums have the same bound
by \eqref{eq:mirror}, since fixed shifts lie in its range for all
large $B$. The product difference is bounded by Cauchy--Schwarz
using the norm errors $B^{-4}$, and the integration multiplies the
bound by at most $B$.
\end{proof}

\begin{lem}\label{lem:r3_short}
On any fixed finite set of pairs $(j,y)$ there is an integer $d$ such that
\begin{equation}\label{eq:short}
 |\mathcal M_q(j,y)|\ll B^{-1/20}\qquad(j_w\ne d).
\end{equation}
The integer may depend on the set and on $q,B$.
\end{lem}
\begin{proof}
\proofstep{Rational ratios}
Expand the product before averaging. After integration the coefficient
of $\bar\xi(n)\xi(m)$, apart from the common factor
$z_j(\xi)\eta_a(\xi)\overline{\eta_b(\xi)}$ of modulus at most one,
has modulus at most
\[
 2 |a^w(n)b^S(m)|/\sqrt{nm},
\]
since the overlap in the integral has length at most $2/B$.
Nonzero terms satisfy $n,m\le Z$, $w\nmid nm$ and
\begin{equation}\label{eq:ratio}
 \left|\log(m/n)-(\kappa_b-\kappa_a-\log r_j)\right|\le 2/B .
\end{equation}
For two elements $j,j'$ of the set it is impossible that both admit such
ratios with numerator and denominator in lowest terms $<B^{1/4}$
if $j_w\ne j'_w$. In fact the ratio of the two fractions times
$r_j/r_{j'}$ has logarithm bounded by $4/B$ in absolute value and
denominator $O(B^{1/2})$. It equals one for large $B$ by integer
spacing. Its $w$-valuation is $j_w-j'_w$, a contradiction. Take
$d$ equal to the common index of the small fractions, or arbitrary
if there are none.

\proofstep{The other indices}
For any other index write $n=g r$, $m=g s$ with $(r,s)=1$.
Cauchy--Schwarz first removes the common character-dependent factor.
By \eqref{eq:odd}, distinct reduced ratios are orthogonal since
$2Z^2<q$. Consequently the square of the remaining bound is at most
\[
 B^{o(1)}\sum_{(r,s)\in\mathcal R}\frac{1}{rs}
            \sum_{g\le Z/\max(r,s)}\frac{|b^S(gs)|^2}{g}.
\]
Here $\mathcal R$ consists of reduced ratios $s/r$ satisfying
\eqref{eq:ratio} with $r,s\le Z$ and $\max(r,s)\ge B^{1/4}$.
We used \eqref{eq:small} and Cauchy--Schwarz in $g$ with
$\sum_{g\le Z}1/g\ll\log B$. The harmonic mass
$\sum_{\mathcal R}1/(rs)$ is $O(B^{-1/4}\log B)$.
For instance, holding $s$ fixed, the allowed $r\ge B^{1/4}$
have logarithms in an interval of length $4/B$ and harmonic sum
at most $B^{-1/4}+4/B$ by integral comparison. Interchange $r,s$
for the other half. Also
\[
 \sum_{r\le Z}\frac1r\sum_{gs\le Z}\frac{|b^S(gs)|^4}{gs}
 \le B^{o(1)}
\]
by \eqref{eq:small} and the divisor bound. A further Cauchy--Schwarz
in the triple sum gives $|\mathcal M_q(j,y)|^2\le B^{-1/8+o(1)}$,
proving \eqref{eq:short}.
\end{proof}

\subsection{The comparison at one prime}\label{sec:r3_oneprime}
\sectionopening{In this subsection, we express $\mathcal L_q$ and $\mathcal M_q$ through $\mathcal D_q$ and $\mathcal D_{q,*}$ by shift operators (Lemma~\ref{lem:r3_deletion}), derive the relation \eqref{eq:localrel} at the prime $w$ (Lemma~\ref{lem:r3_localrel}), and deduce two approximate linear equations for the interval sums (Lemma~\ref{lem:r3_twoeq}). This completes the proof of Theorem~\ref{th:mirror}.}

Let $X_p$ shift the argument $j$ by the positive basis vector at $p$,
and $Y_p$ shift $y$ by $\ell_p$. All these operators commute.
Put $X=X_w$, $Y=Y_w$, $r=w^{-1/2}$ and define polynomials
\[
 P(t)=1-a_w t+e_w t^2,\qquad R_p(t)=1-b_p t+\psi(p)t^2,\qquad R=R_w .
\]
A bar on a polynomial conjugates its coefficients. Define the products
\[
 J_+=\prod_{p\in S\setminus\{w\}}R_p(p^{-1/2}X_p Y_p),\qquad
 J_-=\prod_{p\in S\setminus\{w\}}\bar R_p(p^{-1/2}(X_pY_p)^{-1}).
\]

\begin{lem}\label{lem:r3_deletion}
The deletions of the factors at $w$ and at $S$ are given by
\begin{align*}
 \mathcal L_q&=P(rX)\bar R(r(XY)^{-1})J_-\,\mathcal D_q,\\
 \mathcal M_q&=\bar P(rX^{-1}) R(rXY)J_+\,\mathcal D_{q,*}.
\end{align*}
\end{lem}
\begin{proof}
For example multiplying the Euler series of $a$ by $P$ at $w$
subtracts $a_w$ times the coefficients dilated by $w$ and adds
$e_w$ times those dilated by $w^2$. A dilation by $p$ in a sum
multiplies it by $p^{-1/2}\xi(p)p^{-iT}$ and replaces $x$ by
$x-\ell_p$. In the first entry this gives $p^{-1/2}X_p$.
In the second, conjugated, entry it gives
$p^{-1/2}(X_pY_p)^{-1}$ since the first argument must stay fixed.
Reflection reverses both shifts and conjugates coefficients.
This also proves the formulas for the factors of degree zero or one
at level primes. The deletions use only the recurrences at the
specified primes.
\end{proof}

\begin{lem}\label{lem:r3_localrel}
With $\mathcal N_q=(\bar d_w/\bar e_w)Y^{-2}J_- \mathcal M_q$, at any
fixed finite set of arguments,
\begin{equation}\label{eq:localrel}
 P(X/r)R(rXY) J_+\mathcal L_q
 =P(rX)R(XY/r)\mathcal N_q+O(B^{-2}).
\end{equation}
\end{lem}
\begin{proof}
Since $\bar e_w a_w=\bar a_w$ and $\bar d_w b_w=\bar b_w$ with
$|e_w|=|d_w|=1$ by unitarity and Lemma~\ref{lem:adj}, respectively,
\[
 \bar P(rX^{-1})=\bar e_w r^2 X^{-2} P(X/r),\qquad
 \bar R(r(XY)^{-1})=\bar d_w r^2 (XY)^{-2}R(XY/r).
\]
Substituting these into Lemma~\ref{lem:r3_deletion} and using
\eqref{eq:difference} gives \eqref{eq:localrel}. All the operators here
are fixed finite sums of shifts, so the error bound applies at any fixed
finite set of arguments.
\end{proof}

Restrict $j$ to the $w$-axis and denote its coordinate by $i$.
On this axis $J_+\mathcal L_q=\mathcal L_q+O(B^{-2})$ by
\eqref{eq:longvan}, since all nonconstant terms increase some other
coordinate. Up to errors $O(B^{-1/20})$, the first sequence on this
axis is supported at $i=0$, and $\mathcal N_q$ at $i=d$ by
\eqref{eq:short}. Set $F(y)=\mathcal L_q(0,y)$.

\begin{lem}\label{lem:r3_twoeq}
There are a prime $q$ as in Lemma~\ref{lem:r3_long} and an integer $d$
such that, with $F(y)=\mathcal L_q(0,y)$,
\begin{align*}
 (r^{-1}-r)(a_w F(0)-b_w F(\ell_w))&=O(B^{-1/20}),\\
 (r^{-2}-r^2)(e_w F(0)-d_w F(2\ell_w))&=O(B^{-1/20}).
\end{align*}
\end{lem}
\begin{proof}
We need \eqref{eq:localrel} only at
$-4\le i\le0$, $y=j'\ell_w$ with $-2\le j'\le 2$ integral.
Expand all the displayed operators there, take the union of the
resulting finite sets of arguments, and choose the prime by
Lemma~\ref{lem:r3_long} for that union before applying \eqref{eq:short}.
Thus one $q$ and $d$ suffice. In the following equalities all errors
are $O(B^{-1/20})$.

If $d<0$, evaluate at $i=0$. The right side vanishes to this accuracy
while the left is $F(y)$, so $F(0),F(\ell_w),F(2\ell_w)$ are small.
If $d>0$, evaluate at $i=-4$. The right side again vanishes, while
the coefficient of highest degree on the left is $e_w d_w F(y+2\ell_w)$, giving
the same conclusion. If $d=0$, the equation at $i=0$ gives
$\mathcal N_q(0,y)=F(y)$ to the stated accuracy. Comparing $i=-1,-2$
at $y=0$ now gives
\begin{align*}
 (r^{-1}-r)(a_w F(0)-b_w F(\ell_w))&=O(B^{-1/20}),\\
 (r^{-2}-r^2)(e_w F(0)-d_w F(2\ell_w))&=O(B^{-1/20}).
\end{align*}
Indeed the mixed term $a_w b_w F(\ell_w)$ in the quadratic coefficient
is identical on the two sides. The estimates hold also in the two
cases $d\ne0$, where $F(0),F(\ell_w),F(2\ell_w)$ are small, and $0<r<1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:mirror}]
Use Lemma~\ref{lem:r3_twoeq}, \eqref{eq:longmatch} and $c_\varphi>0$. Since $B$ ranges through
all sufficiently large reals, we have, uniformly for $0\le H\le1$,
\begin{equation}\label{eq:intervalreflect}
 A I(u,H)-D I(u+v,H)=O(e^{-\delta u})
\end{equation}
for $(A,D,v)=(a_w,b_w,\ell_w)$ and $(e_w,d_w,2\ell_w)$, where
$\delta=1/(20(2L-2k^2))$. Let $\mu$ put mass
$a(m)\overline{b^S(m)}/m$ at $\log m$. For $\Re z>0$ its transform
is $C^S(1+z)$ by multiplicativity and absolute convergence, from the
divisor bound for $a$, Lemma~\ref{lem:self} and Cauchy--Schwarz. Translate the atoms by $-v$ to obtain $\mu_v$.
The transform of $A\mu-D\mu_v$ is then
$(A-D e^{vz})C^S(1+z)$. On $[n,n+1)$ integrate $e^{-zt}$ against
this measure using the partial sums on $[n,n+H)$.
By \eqref{eq:intervalreflect} the result is
$O_K(e^{-n(\delta+\Re z)})$ for $z$ in any compact set $K$,
by partial summation including the endpoint term. The finitely many
initial intervals cause no difficulty. Normal convergence gives a
holomorphic function for $\Re z>-\delta$, as required.
\end{proof}

Theorem~\ref{th:mirror} uses no assumption on the zeros of any
symmetric power. To apply it to a given Maass form one still
needs auxiliary coefficients with \eqref{eq:cor} and
Hypothesis~\ref{hyp:mirror}, and either a positive residue or a proof
excluding the negative alternative. The fourth moment and the
reflection estimate for $b$ alone do not construct these coefficients.

\section{Twisted completions and the conductor estimate}
\label{sec:completion}
\sectionopening{In this section, we give a sufficient analytic condition for the finite sums in Hypothesis~\ref{hyp:mirror}: Theorem~\ref{th:completed} deduces Hypothesis~\ref{hyp:mirror}, and hence \eqref{eq:reflection} by Theorem~\ref{th:mirror}, from completed functions of the odd twists (Hypothesis~\ref{hyp:completion}). The archimedean factor is specified by a bounded measurable function. We average over the moduli as well as the characters (Lemma~\ref{lem:r3_LS}), so the proof needs no restriction on the zeros of the completed functions. Proposition~\ref{prop:conductors} derives the scale conditions of the hypothesis from a quadratic inequality for characters. Section~\ref{sec:spectral} gives a spectral sufficient condition for these data.}

\subsection{Data for the odd twists}\label{sec:r3_data}
\sectionopening{In this subsection, we define the archimedean factors $\mathcal G_A$, bound their derivatives (Lemma~\ref{lem:r3_growthG}), and state Hypothesis~\ref{hyp:completion} and Theorem~\ref{th:completed}. The theorem is proved in Subsection~\ref{sec:r3_central} using the estimates of Subsections~\ref{sec:r3_height}--\ref{sec:r3_central}.}

For a bounded measurable function $A$ on $(0,\infty)$ put
\[
 \mathcal G_A(s)=\int_0^\infty A(x)
 \frac{(s-1)e^{-x}+(e^{-sx}-e^{-x})/x}{1-e^{-2x}}\,dx
 \qquad(\Re s>0).
\]
The numerator vanishes to order at least one at zero, locally uniformly
in $s$, and the tail decays exponentially on compact subsets. The
derivative under the integral uses the kernel
\[
 \frac{e^{-x}-e^{-sx}}{1-e^{-2x}} .
\]

\begin{lem}\label{lem:r3_growthG}
The function $\mathcal G_A$ is holomorphic on $\Re s>0$, and
\begin{equation}\label{eq:growthG}
 |\mathcal G_A'(s)|\ll_{\|A\|_\infty}\log(3+|\Im s|)\quad(1/2\le\Re s\le6),
 \qquad |\mathcal G_A'(y)|\ll_{\|A\|_\infty}\log(2+y)\quad(y\ge4).
\end{equation}
\end{lem}
\begin{proof}
Holomorphy follows from the two remarks above. On $0<x<1$ the integrand for the derivative is
$O(\min(1+|s|,1/x))$ by integration on the segment from $1$ to $s$,
and on $x\ge1$ it is $O(e^{-x/2})$.
\end{proof}

\begin{hyp}\label{hyp:completion}
Let $a$ be as in \S\ref{sec:reflection}. For every sufficiently
large prime $q$ and every odd character $\xi\bmod q$, let
\[
 L_\xi^a(s)=\sum_{n\ge1}a(n)\xi(n)n^{-s},\qquad
 \Lambda_\xi(s)=\exp(g_\xi(s))L_\xi^a(s),\qquad
 g_\xi(s)=r_\xi s+\mathcal G_A(s)\quad(\Re s>1).
\]
Assume the following conditions.
\begin{enumerate}
\item The bounded function $A$ is common to all these twists.
The numbers $r_\xi$ are real with $r_\xi=\log q+O(\sqrt{\log q})$.
Writing $\Delta_q=\max_{\xi,\xi'\ {\rm odd}\bmod q}|r_\xi-r_{\xi'}|$,
we have $\sum_{Q\le q\le 2Q}\Delta_q^2\ll(\log Q)^2$ over primes.
\item Each $\Lambda_\xi$ is entire, satisfies
$\log^+|\Lambda_\xi(s)|=o_\xi(|s|^2)$ as $|s|\to\infty$,
and obeys $\Lambda_\xi(s)=\varepsilon_\xi
\overline{\Lambda_\xi(1-\bar s)}$ with $|\varepsilon_\xi|=1$.
\end{enumerate}
\end{hyp}
We continue $L_\xi^a(s)$ to $\Re s>0$ by
$e^{-g_\xi(s)}\Lambda_\xi(s)$.

\begin{thm}\label{th:completed}
Hypothesis~\ref{hyp:completion} implies Hypothesis~\ref{hyp:mirror}
and therefore both continuations in \eqref{eq:reflection}.
\end{thm}

\subsection{A common height}\label{sec:r3_height}
\sectionopening{In this subsection, we choose a height $T$ and centers $\kappa_a$ for which the phases $G_\xi$ of the functional equations are approximately linear near $T$, uniformly in the odd characters of almost all prime moduli (Lemma~\ref{lem:r3_height}). This gives the phases $\eta_a$ in the proof of Theorem~\ref{th:completed}.}

Put $H(t)=\mathcal G_A'(1/2+it)$. Then $H'(t)$ is the
Fourier transform, with kernel $e^{-itx}$, of the function
\[
 f(x)=\frac{iA(x)xe^{-x/2}}{1-e^{-2x}}\quad(x>0),\qquad f(x)=0\quad(x\le0).
\]
This function is in $L^1\cap L^2$, and
\[
 \int_\R|H'(t)|^2dt\le 2\pi\|f\|_2^2 .
\]
Indeed insert $e^{-\epsilon t^2}$ in the integral, expand the square
by Fubini and use the Gaussian transform. The resulting double integral
has kernel $\sqrt{\pi/\epsilon}\exp(-(x-y)^2/(4\epsilon))$, whose
integral in $y$ is $2\pi$ for every $x$.
Bound $|f(x)f(y)|$ by half the sum of the squares and let
$\epsilon\downarrow0$ by monotone convergence.

On the central line the functional equation of
Hypothesis~\ref{hyp:completion} is multiplication of the conjugated
value of $L_\xi^a$ by
\[
 G_\xi(t)=\varepsilon_\xi\exp(-2i\Im g_\xi(1/2+it)).
\]

\begin{lem}\label{lem:r3_height}
Let $k\ge26$ be fixed and sufficiently large, let $L$ be sufficiently
large in terms of $k$ and the data, and $Q=B^L$. There is
$T\in[B^k,2B^k]$ with the following properties. We have
$\#\{q\in[Q,2Q]\text{ prime}:\Delta_q>B^{-9}\}=O(B^{18}(\log Q)^2)$. At
each such prime, for one odd character $\xi_0$ put
$\kappa_a=2(r_{\xi_0}+\Re H(T))$. Then
$|\kappa_a-2\log q|\le k^2\log B$ for large $B$, and for every odd
$\xi\bmod q$
\begin{equation}\label{eq:trimphase}
 |G_\xi(T+v)-G_\xi(T)e^{-iv\kappa_a}|\le B^{-6}
 \qquad (|v|\le B^2).
\end{equation}
\end{lem}
\begin{proof}
Averaging the integral
of $|H'|^2$ on $[T-B^2,T+B^2]$ over $B^k\le T\le2B^k$ gives a
choice of $T$ with integral $O(B^{2-k})$. For that $T$,
\[
 \sup_{|v|\le B^2}|H(T+v)-H(T)|\ll B^{2-k/2}
\]
by Cauchy--Schwarz. By the first condition of
Hypothesis~\ref{hyp:completion} and Chebyshev's inequality, all but
$O(B^{18}(\log Q)^2)$ primes in the range have $\Delta_q\le B^{-9}$.
By \eqref{eq:growthG}, $|\kappa_a-2\log q|\le k^2\log B$ for large $B$,
since the coefficient of $\log B$ from $H$ is $O_A(k)$ and $L$ is fixed.
The derivative of the negative argument of $G_\xi$ is
$2(r_\xi+\Re H(t))$, within $B^{-8}$ of $\kappa_a$ for $|t-T|\le B^2$.
Integration yields \eqref{eq:trimphase}.
\end{proof}

\subsection{Averaging over the prime moduli}\label{sec:r3_LS}
\sectionopening{In this subsection, we prove the large sieve inequality \eqref{eq:LS} for odd characters of prime moduli in a dyadic interval (Lemma~\ref{lem:r3_LS}). It gives the mean value \eqref{eq:Gmean} in Subsection~\ref{sec:r3_central}.}

\begin{lem}\label{lem:r3_LS}
For a finite sequence $c_n$ and $N\le Q^2$ we have
\begin{equation}\label{eq:LS}
 \sum_{Q\le q\le2Q}\mathbb E_q
 \left|\sum_{n\le N} c_n\xi(n)\right|^2
 \ll Q\sum_{n\le N}|c_n|^2,
\end{equation}
where $q$ runs over primes.
\end{lem}
\begin{proof}
Here and below $q$ runs over primes. We use the Gauss identity
of Lemma~\ref{lem:mirror} with $P(x)=\sum c_n\ee(nx)$. Enlarge the
sum of squares of $\sum_{a=1}^{q-1}\bar\xi(a)P(a/q)$ to all
characters and apply orthogonality. The left side is at most
$\sum_q(2/q)\sum_{a=1}^{q-1}|P(a/q)|^2$.
The reduced fractions are separated modulo one by $1/(4Q^2)$.
On each disjoint interval of this length centered at a fraction,
the central value of $|P|^2$ is at most its average plus
$2\int |P P'|$ over the interval by the fundamental theorem of
calculus. Summing and using orthogonality of the exponentials and
Cauchy--Schwarz gives the bound
$(4Q^2+4\pi N)\sum |c_n|^2$ for the unweighted sum, as required.
\end{proof}

\subsection{A smoothed central value}\label{sec:r3_central}
\sectionopening{In this subsection, we prove a polynomial bound and a mean value bound for the twists $L^a_\xi$ on the central line (Lemma~\ref{lem:r3_central}), using a smoothed approximate functional equation \eqref{eq:afe} and Lemma~\ref{lem:r3_LS}, and complete the proof of Theorem~\ref{th:completed}.}

\begin{lem}\label{lem:r3_central}
Assume Hypothesis~\ref{hyp:completion}, and let $k,L$ be as in
Lemma~\ref{lem:r3_height}. For $Q\le q\le2Q$,
\begin{align}
 |L_\xi^a(\sigma+it)|&\ll (Q+3+|t|)^C
                   &&(1/2\le\sigma\le2),\label{eq:Gpoly}\\
 \sum_{Q\le q\le2Q}\mathbb E_q|L_\xi^a(1/2+it)|^2
       &\ll Q B &&(|t|\le3B^k).\label{eq:Gmean}
\end{align}
The constant $C$ is independent of $B,q,\xi,t$.
\end{lem}
\begin{proof}
\proofstep{The approximate functional equation}
For $s=\sigma+it$ and $D=\log(Q+3+|t|)/100$, the residue theorem gives
\begin{equation}\label{eq:afe}
 L_\xi^a(s)=\frac{1}{2\pi i}\int_{\Re w=4}
 \frac{\Lambda_\xi(s+w)+
          \varepsilon_\xi\overline{\Lambda_\xi(1-\bar s+\bar w)}}
      {\exp(g_\xi(s))}\,e^{D w^2}\frac{dw}{w}.
\end{equation}
Move the line of integration for the first term to $\Re w=-4$, apply
the functional equation there and change $w$ to $-w$. The only residue
is at zero, and the Gaussian factor dominates the growth in
Hypothesis~\ref{hyp:completion} for each twist separately. Thus no uniform growth bound for the
completed functions enters the ensuing estimates.

\proofstep{The polynomial bound}
Both Dirichlet series on the right converge absolutely with the
real part of the argument at least three. Put $w=4+iu$. The modulus
of the multiplier of either series, excluding $dw/w$, is at most
\[
 \exp\big(4r_\xi+16D-Du^2+
           C_0(4+|u|)\log(4+|t|+|u|)\big)
\]
by integrating \eqref{eq:growthG} and using $r_\xi\ge0$ for large
$q$. Here the reflected argument has real part $5-\sigma$.
Write $R=Q+3+|t|$. The term involving the logarithm is at most
$C_1\log R+(D/2)u^2$ for a fixed $C_1$. For this, bound the
logarithm by $\log(4+|t|)+\log(1+|u|)$, use
$(4+|u|)\log(1+|u|)\ll 1+u^2$, and complete the square in the
remaining linear term, increasing $C_1$ for bounded $Q$ if needed.
Integrating gives \eqref{eq:Gpoly}.

\proofstep{The mean value}
Now take $\sigma=1/2$ and $|t|\le3B^k$. We give a more precise
bound, valid with $w=\rho+iu$, $0<\rho\le4$. For either summand
of \eqref{eq:afe}, after writing $\Lambda_\xi=\exp(g_\xi)L_\xi^a$,
the modulus of the multiplier including the Gaussian but excluding
$dw/w$ is at most
\begin{equation}\label{eq:kernel}
 \exp\left(\rho r_\xi+D\rho^2-\tfrac12Du^2+
 C_2\big(1+\rho\log(4+|t|)+\log^2(4+|t|)/D\big)\right).
\end{equation}
Indeed the two numerator arguments are $s+w$ and $s+\bar w$.
Use the derivative bound on the connecting segments and the previous
square completion with $4$ replaced by $\rho$. The constants depend
on $A$ alone for large $Q$.

At $\rho=4$ discard the terms $n>Q^2$ in each Dirichlet series.
They contribute $O(Q^{-2})$. In fact their absolute sum before
multipliers is $O(Q^{-7+o(1)})$ by the divisor bound at real part
$9/2$. The integrated multiplier is at most $Q^{4+16/100+1/2}$
for sufficiently large fixed $L$, since $r_\xi=\log Q+O(\sqrt{\log Q})$,
$D=(\log Q+o(1))/100$ and $\log(4+|t|)\le (k+1)\log B$.
For the remaining finite sums move the line to $\rho=1/\log Q$,
crossing no pole. The factors now integrated are the finite Dirichlet
polynomials times the exponential multipliers, holomorphic in this
strip with the conjugations in \eqref{eq:afe} paired. By
\eqref{eq:kernel} the multipliers are bounded by the common majorant
$B^{1/4}e^{-D u^2/2}$ once $L$ is large enough. Indeed
$\rho r_\xi=O(1)$ and the last logarithmic square term is at most
$100 C_2 (k+1)^2\log B/L$. Choose $L$ so its coefficient is less
than $1/8$ as well as satisfying the preceding tail bound.

At fixed $u$ the two polynomials have coefficients independent of
the modulus and character apart from the factors $\xi(n)$ or
$\bar\xi(n)$. Their squared coefficient norms are bounded by
$\sum_{n\le Q^2}|a(n)|^2/n=B^{o(1)}$. By \eqref{eq:LS} their norms
for the measure $\sum_q\mathbb E_q$ are at most $Q^{1/2}B^{o(1)}$.
Take the norm of the integral by its triangle inequality, using the
majorant and $1/|w|\le\log Q$. We obtain a bound
$Q^{1/2}B^{1/4+o(1)}$ for the norm, proving \eqref{eq:Gmean}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:completed}]
Apply \eqref{eq:inversion} with $a$ in place of $b$, justified by
\eqref{eq:Gpoly}, and insert its functional equation. Take the
height and moduli of Lemma~\ref{lem:r3_height}. The phase
$G_\xi(T)e^{-iv\kappa_a}$ gives the reflected sum with
$\eta_a(\xi)=G_\xi(T)$. The discarded part with $|v|>B^2$ is
$O(B^{-10})$ by rapid decay and \eqref{eq:Gpoly}, also for the
linear phase. For $|v|\le B^2$ the error in absolute value is bounded,
uniformly for all $x$, by
\[
 B^{-6}\int_{-B^2}^{B^2}|\widehat\varphi(v/B)|
       |L_\xi^a(1/2+iT+iv)|\,\frac{dv}{2\pi B}.
\]
The integral of the Fourier weight is bounded independently of $B$.
By \eqref{eq:Gmean} and Cauchy--Schwarz the sum over these moduli
of the character averages of the squared supremum errors is
$O(QB^{-11})$. Thus at most $O(QB^{-3})$ additional moduli fail
\eqref{eq:mirror}. There are $\gg Q/\log Q$ primes in $[Q,2Q]$
by \eqref{eq:means} at $l=\log2$, since each weight is
$O(\log Q/Q)$. The two discarded sets together have size
$o(Q/\log Q)$. This proves the theorem.
\end{proof}

\subsection{A quadratic inequality for conductors}\label{sec:r3_conductors}
\sectionopening{In this subsection, we derive the common archimedean factor and both scale estimates in Hypothesis~\ref{hyp:completion} from a quadratic inequality \eqref{eq:maxcond} for the logarithmic conductors of products of characters (Proposition~\ref{prop:conductors}). Section~\ref{sec:spectral} recovers \eqref{eq:maxcond} from a spectral condition (Theorem~\ref{th:spectral}).}

Let $\mathcal H$ be a group, $f$ the character of a two-dimensional
unitary representation, and for each odd $\xi$ of prime conductor
$q$ let $\chi_\xi$ be a one-dimensional unitary character of
$\mathcal H$. Use the characters $1,f,\bar f,\chi_\xi$ and their
products and conjugates. Write $d_g=g(1)$ for the degree of a
character $g$. Suppose there are probability measures $\mu_x$ on
$\mathcal H$ for $x>0$ making all these characters integrable and
$A_g(x)=\int g\,d\mu_x$ measurable, and real constants
$r_g=r_{\bar g}$. Put
\[
 K_y(g)=r_g+\Re\mathcal G_{A_g}'(y) \qquad (y\ge4).
\]
In particular $K_y(\bar g)=K_y(g)$. We require two assumptions.
\begin{enumerate}
\item For $g=1,\chi_\xi,\chi_\xi\overline{\chi_{\xi'}}$,
write $\lambda$ for the corresponding Dirichlet character, taking
its primitive associate, with conductor $D_\lambda$ and parity
$\delta_\lambda\in\{0,1\}$. Then
\[
 A_g(x)=e^{-\delta_\lambda x}\ \text{ almost everywhere},\qquad
 K_y(g)=\tfrac12\log D_\lambda+
                  \frac{\GR'}{\GR}(y+\delta_\lambda).
\]
This normalization is consistent. The difference of the two
logarithmic derivatives at $y+\delta$ and $1+\delta$ is the sum of
$(1+\delta+2m)^{-1}-(y+\delta+2m)^{-1}$ over $m\ge0$, by the
gamma product. Integrating the exponentials and summing gives
$\mathcal G'_{\exp(-\delta x)}(y)$.
\item For every finite family $g_i$ from $1,\bar f,\chi_\xi$ and
real $t_i$ with $\sum_i t_i d_{g_i}=0$, assume
\begin{equation}\label{eq:maxcond}
 \sum_{i,j} t_i t_j K_y(g_i\bar g_j)
 \le \frac{C}{y}\left(\sum_i |t_i|d_{g_i}\right)^2
 \qquad(y\ge4)
\end{equation}
with a common constant $C$.
\end{enumerate}

\begin{prop}\label{prop:conductors}
Under these assumptions the functions $A_{f\chi_\xi}$ agree almost
everywhere and the numbers $r_\xi=r_{f\chi_\xi}$ satisfy the two
estimates of Hypothesis~\ref{hyp:completion}. In fact
$\sum_{q>2}\Delta_q^2/\log q<\infty$ over primes.
\end{prop}
\begin{proof}
Every quotient of two odd characters has even parity. Hence
$\int|\chi_\xi-\chi_{\xi'}|^2d\mu_x=2-2\Re A_{\chi_\xi\bar\chi_{\xi'}}(x)=0$
almost everywhere in $x$. Multiplying by bounded $f$ and integrating
gives a common $A$, bounded by two. Countably many twists permit one
exceptional null set.

Write $[g,h]_y=K_y(g\bar h)$, extending by real bilinearity to
formal real linear combinations of characters. For a combination
$F=\sum_i t_i g_i$ of degree $\sum_it_id_{g_i}=0$ and $Y>y\ge4$ we have
\[
 [F,F]_Y-[F,F]_y=\int_0^\infty
 \frac{e^{-yx}-e^{-Yx}}{1-e^{-2x}}\int_{\mathcal H}|F|^2d\mu_x\,dx
 \ge0.
\]
This follows by expanding the square in the integral for the derivative.
Letting $Y$ tend to infinity in \eqref{eq:maxcond} gives
$[F,F]_y\le0$ on these combinations. In particular even a nonuniform
upper bound tending to zero for each fixed combination suffices.

Set $V=\bar f-2\cdot1$. By \eqref{eq:growthG} and the fixed scales,
$|[V,V]_y|\ll\log y$. For $W=\chi_\xi-1$ we have
\begin{align*}
 [W,W]_4&=2K_4(1)-2K_4(\chi_\xi)=-\log q+O(1),\\
 [V,W]_4&=K_4(f\chi_\xi)-K_4(f)-2K_4(\chi_\xi)+2K_4(1)
             =r_\xi-\log q+O(1).
\end{align*}
Apply \eqref{eq:maxcond} to $\pm\sqrt{\log q}\,V+W$. The right
side is $O(\log q)$ for either sign, and both diagonal terms are
of the same order at most. This gives $|r_\xi-\log q|\ll\sqrt{\log q}$.

\proofstep{Summation over the moduli}
For each prime $q>2$ take two odd characters giving the largest
and smallest scales at $q$ and denote the difference of their lifts
by $W_q$ in that order. If $\Delta_q=0$ omit the prime. Then
\[
 [V,W_q]_y=\Delta_q,\qquad [W_q,W_q]_y=-\log q,\qquad
 [W_q,W_{q'}]_y=0\quad(q\ne q').
\]
The first identity uses the common archimedean integral. For the
second the quotient of distinct characters is nontrivial modulo the
prime $q$. For the third all four quotients are even of conductor
$qq'$ since each restriction is nontrivial, by the Chinese remainder
theorem. Their contributions cancel.

At $y=4$ take any finite set of primes and apply nonpositivity to
$V+\sum_q(\Delta_q/\log q) W_q$. Expanding gives
\[
 \sum_q\frac{\Delta_q^2}{\log q}\le -[V,V]_4 .
\]
The bound is independent of the finite set. In particular the dyadic
sum of squares is $o(\log Q)$, proving the required estimate.
\end{proof}

Thus, if the twist completions with these scales and functions are
available as in the second part of Hypothesis~\ref{hyp:completion},
the comparison needs only \eqref{eq:maxcond} and the indicated
one-dimensional formulas for this part of the argument.
The hypothesis on completions includes agreement of the twisted
Dirichlet series with the same multiplicative sequence at \emph{all}
coefficients, including the finitely many exceptional local factors.
The existence of such data and \eqref{eq:maxcond} for an auxiliary
character correlated with an arbitrary $h$ are not established here.

\section{A spectral sufficient condition for the twisted data}
\label{sec:spectral}
\sectionopening{In this section, we prove that a spectral model for the twisted data, consisting of an explicit formula on positive lengths and a sign condition on a trace functional, gives a multiplicative sequence satisfying Hypothesis~\ref{hyp:completion} (Theorem~\ref{th:spectral}), and hence both continuations in \eqref{eq:reflection} by Theorems~\ref{th:completed} and~\ref{th:mirror}. The hypotheses are much stronger than meromorphic continuation: already for the trivial character they contain the Riemann hypothesis (Subsection~\ref{sec:r3_maxprinciple}). The remaining subsections treat finite descent and Artin type data: Proposition~\ref{prop:booker}, Hypothesis~\ref{hyp:artinhol} with its consequences (Subsection~\ref{sec:artinprobe}), the finite groups that suffice, the converse at every conductor (Proposition~\ref{prop:finiteconverse}), the quintic criterion (Theorem~\ref{th:quintic}) and the count of icosahedral forms (Theorem~\ref{th:icocount}).}

\subsection{The setting and the assumptions}\label{sec:r3_setting}
\sectionopening{In this subsection, we state the three spectral hypotheses (the atomic values \eqref{eq:atomic}, the explicit formula \eqref{eq:positiveformula} with the trace identity \eqref{eq:spectral}, and the sign condition \eqref{eq:maxtrace}) and Theorem~\ref{th:spectral}. The theorem is proved in Subsections~\ref{sec:r3_positive}--\ref{sec:r3_exceptional}.}

In this section take $\mathcal H=\R\times K$ with $K$ a compact
group, normalized Haar measure on $K$, product measure $dz$ and
$x(z)$ the real coordinate. Take $f$ irreducible of dimension two
on $K$, extended to $\mathcal H$ by a unitary scalar character of
$\R$. For every odd Dirichlet character of prime conductor take
a one-dimensional character $\chi_\xi$ of $K$. The group characters
are continuous and unitary. Let $\mathcal C$ be the products
$g_i\bar g_j$ with $g_i,g_j$ among $1,\bar f,\chi_\xi$.
In particular $f\chi_\xi$ belongs to $\mathcal C$. The rank-one
characters in $\mathcal C$ are to correspond to the Dirichlet characters
in Section~\ref{sec:completion}, including conjugates. Explicitly
$\chi_\xi$ corresponds to $\xi$, and
$\chi_\xi\overline{\chi_{\xi'}}$ to the primitive associate of
$\xi\overline{\xi'}$. Assume the
correspondence is well defined and a rank-one character is trivial
exactly when its associated primitive character is trivial. Set
$m_g=\int_K g(0,k)\,dk$. This is the dimension of the fixed subspace
by averaging the representation, so $0\le m_g\le d_g$. For $g\in\mathcal C$
the average at any real coordinate is also $m_g$. Indeed the only
possibly nontrivial real factor is a scalar twist of $f$ or its dual
tensored with a character, and these products have no $K$-fixed line.

We state three additional hypotheses. They are not deduced from a
classical Maass eigenfunction.
\begin{enumerate}
\item There are probability measures $\mu_x$ as above, with
$A_g(x)=\int g\,d\mu_x$ specified at every $x>0$, including the
points $j\log p$. For all sufficiently large $p$ and every $j\ge1$,
assume
\begin{equation}\label{eq:atomic}
 A_f(j\log p)=u_p^j+v_p^j,\qquad
 A_{|f|^2}(j\log p)=|u_p^j+v_p^j|^2,\qquad |u_p|=|v_p|=1.
\end{equation}
For each fixed rank-one $g$ with associated primitive character
$\lambda$, assume $A_g(j\log p)=\lambda(p)^j$ for every $j\ge1$
outside a finite set of primes depending on $g$.

\item For each $g\in\mathcal C$ there is a multiset $\mathcal Z_g$
of real numbers, with $\sum_{t\in\mathcal Z_g}(1+t^2)^{-1}<\infty$
and $\mathcal Z_{\bar g}=-\mathcal Z_g$.
For $\phi$ smooth of compact support in $(0,\infty)$ assume
\begin{align}
 \sum_{t\in\mathcal Z_g}\widetilde\phi(t)
 &=m_g\int_0^\infty \phi(x)(1+e^x)\,dx
       -\int_0^\infty\frac{\phi(x) A_g(x)}{1-e^{-2x}}\,dx
       \notag\\
 &\hspace{8mm}
       -\sum_{p,j\ge1}(\log p)A_g(j\log p)\phi(j\log p),
       \qquad
 \widetilde\phi(t)=\int_{\R}\phi(x)e^{(1/2+it)x}\,dx .
 \label{eq:positiveformula}
\end{align}
The support restriction separates this identity from any formula at
zero. For all real smooth compactly supported $\phi$ on $\R$,
suppose a single real linear functional $\mathcal T$ satisfies
\begin{equation}\label{eq:spectral}
 2\mathcal T((\phi\circ x)\Re g)
       =\sum_{t\in\mathcal Z_g}\Re\widetilde\phi(t).
\end{equation}
These sums converge absolutely by two integrations by parts.

\item The functional is defined on a real vector space of compactly
supported continuous test functions containing the functions in
\eqref{eq:spectral} and admitting, for every neighborhood $O$ of
the identity, a test function $V$ with $V(1)>0$ and $V\le0$ off $O$.
For every nonnegative test function $F$ vanishing at the identity assume
\begin{equation}\label{eq:maxtrace}
 2\mathcal T(F)\le \int_{\mathcal H}F(z)(1+e^{x(z)})\,dz .
\end{equation}
We give a sufficient quadratic-form condition for this last inequality
in Proposition~\ref{prop:r3_lattice}.
\end{enumerate}

\begin{thm}\label{th:spectral}
Under these three hypotheses there is a multiplicative sequence $a$
with $|a(p^j)|\le j+1$ and $a(p^j)=H_j(u_p,v_p)$ for all $j$ at
all sufficiently large primes, satisfying Hypothesis~\ref{hyp:completion}.
In particular, by Theorems~\ref{th:completed} and~\ref{th:mirror}, both continuations in \eqref{eq:reflection} hold for it.
\end{thm}
The rank-one agreement in the hypotheses
is only outside a character-dependent finite set. This
does not allow one to interchange the quantifiers over $\xi$ and $p$.

\subsection{Completion from positive lengths}\label{sec:r3_positive}
\sectionopening{In this subsection, we construct from the explicit formula \eqref{eq:positiveformula} entire completions $\Lambda_g$, $g\in\mathcal C$, with a functional equation and subquadratic growth (Lemmas~\ref{lem:r3_logsecond} and~\ref{lem:r3_entire}), and relate the constants $K_y(g)$ to the multisets $\mathcal Z_g$ by \eqref{eq:poissoncount}. These are used in Subsections~\ref{sec:r3_recover}--\ref{sec:r3_exceptional} and in Subsection~\ref{sec:booker}.}

For $g\in\mathcal C$ and $\Re s>1$ define
\[
 D_g(s)=\sum_{p,j\ge1}\frac{A_g(j\log p)}{j p^{js}},
 \qquad
 H_g(s)=[s(s-1)]^{m_g}\exp(D_g(s)+\mathcal G_{A_g}(s)).
\]
The series and its derivatives converge absolutely locally by
$|A_g|\le d_g$. In Subsections~\ref{sec:r3_positive}--\ref{sec:r3_exceptional}
we assume the three hypotheses of Theorem~\ref{th:spectral}.

\begin{lem}\label{lem:r3_logsecond}
For $g\in\mathcal C$ and $\Re s>1$,
\begin{equation}\label{eq:logsecond}
 (\log H_g)''(s)=-\sum_{t\in\mathcal Z_g}(s-1/2-it)^{-2}.
\end{equation}
\end{lem}
\begin{proof}
Use \eqref{eq:positiveformula} with $\phi(x)=x e^{-s x}$ for $x>0$,
extended by zero for $x\le0$. For rigor multiply it by smooth cutoffs
vanishing on $[0,\epsilon]$ and $[2R,\infty)$ and one on
$[2\epsilon,R]$, obtained by rescaling fixed functions. The functions
$e^{x/2}\phi(x)$ after cutoff and their second derivatives are bounded
in $L^1$ uniformly as $\epsilon\downarrow0$, $R\uparrow\infty$.
On the inner transition interval the factors from the first and
second cutoff derivatives are $O(1/\epsilon)$ and
$O(1/\epsilon^2)$, the latter multiplied by $O(\epsilon)$.
The outer transition is controlled by exponential decay.
Thus the transforms are dominated by $C_s/(1+t^2)$. Dominated
convergence applies on both sides, using the linear zero of the test
function at zero in the continuous integral. Complex test functions
follow by linearity.
The transform is $(s-1/2-it)^{-2}$, and the remaining terms are
$m_g(s^{-2}+(s-1)^{-2})$, $-\mathcal G_{A_g}''(s)$ and $-D_g''(s)$,
as asserted.
\end{proof}

Write $z=s-1/2$ and $m_0$ for the multiplicity of $0$ in
$\mathcal Z_g$. Put
\[
 E_g(s)=z^{m_0}\prod_{\substack{t\in\mathcal Z_g\\t\ne0}}
          (1-z/(it))\exp(z/(it)).
\]

\begin{lem}\label{lem:r3_entire}
For $g\in\mathcal C$ there are real constants $r_g=r_{\bar g}$ such that
$\Lambda_g(s)=\exp(r_g s) H_g(s)$ continues to an entire function with
$\log^+|\Lambda_g(s)|=o(|s|^2)$ and
$\Lambda_g(s)=\varepsilon_g\overline{\Lambda_g(1-\bar s)}$,
$|\varepsilon_g|=1$. Moreover $\Lambda_g=\exp(c_g s+b_g+r_gs)E_g$ with
constants $c_g,b_g$, $\Re c_g=-r_g$, and for $y\ge4$,
with $K_y(g)=r_g+\Re\mathcal G_{A_g}'(y)$ as in
Subsection~\ref{sec:r3_conductors},
\begin{equation}\label{eq:poissoncount}
 \sum_{t\in\mathcal Z_g}
 \frac{2(y-1/2)}{(y-1/2)^2+t^2}
     =2K_y(g)+O(d_g/y),
\end{equation}
with an absolute implied constant.
\end{lem}
\begin{proof}
\proofstep{The product}
The product $E_g$ is entire, by the quadratic remainder of $\log(1-w)+w$ near zero
and the summability assumption. There are only finitely many $t$
in a bounded interval, counted with multiplicities. It satisfies
$E_g(s)=(-1)^{m_0}\overline{E_g(1-\bar s)}$ term by term and
$\log^+|E_g(s)|=o(|s|^2)$. Indeed the positive logarithm of each
factor is bounded by a constant times $|z/t|^2$ for all $z$,
using $\log(1+|w|)+|w|$ for $|w|\ge1/2$. Separate any fixed
finite part of the product, with logarithm $O(1+|z|+\log(2+|z|))$,
and let the sum of the remaining $|t|^{-2}$ tend to zero.

\proofstep{The completion}
Its second logarithmic derivative is the right side of
\eqref{eq:logsecond} by locally normal convergence. The quotient
$H_g/E_g$ has constant logarithmic derivative on $\Re s>1$, so
$H_g(s)=\exp(c_g s+b_g)E_g(s)$ there for two constants.
Put $r_g=-\Re c_g$. Then $\Lambda_g(s)=\exp(r_g s) H_g(s)$
continues to an entire function with the same subquadratic logarithmic
growth and $\Lambda_g(s)=\varepsilon_g
\overline{\Lambda_g(1-\bar s)}$, $|\varepsilon_g|=1$.
Indeed its remaining exponential has purely imaginary slope.
Conjugating the products gives $r_{\bar g}=r_g$.

\proofstep{The real part at $y\ge4$}
Taking the real part of the logarithmic derivative at $y\ge4$
yields \eqref{eq:poissoncount}. The terms $1/(it)$ from the regularizing exponentials have zero
real part. The pole polynomial contributes
$2m_g(1/y+1/(y-1))$, and $|D_g'(y)|\le d_g\sum_{n\ge2}(\log n)n^{-y}
\ll d_g\,2^{-y}$, by comparison with the series at $y=4$.
This proves the estimate with an absolute constant.
\end{proof}

\subsection{Recovering the quadratic inequality}\label{sec:r3_recover}
\sectionopening{In this subsection, we deduce the quadratic inequality \eqref{eq:maxcond} of Subsection~\ref{sec:r3_conductors} from the trace identity \eqref{eq:spectral} and the sign condition \eqref{eq:maxtrace} (Proposition~\ref{prop:r3_maxcond}). It is used with Proposition~\ref{prop:conductors} in the completion of the proof of Theorem~\ref{th:spectral}.}

\begin{prop}\label{prop:r3_maxcond}
Under the hypotheses of Theorem~\ref{th:spectral}, with the constants
$r_g$ of Lemma~\ref{lem:r3_entire}, the inequality \eqref{eq:maxcond}
holds with an absolute constant $C$.
\end{prop}
\begin{proof}
Take $g_i,t_i$ as in \eqref{eq:maxcond} and put $F=\sum_i t_i g_i$,
$M_F=\sum_i|t_i|d_{g_i}$. For $\phi\ge0$ smooth and compactly supported,
$(\phi\circ x)|F|^2$ is a test function by expansion of the square and real
linearity. It is nonnegative, bounded by $M_F^2(\phi\circ x)$
and vanishes at the identity. Thus \eqref{eq:spectral} and
\eqref{eq:maxtrace} give
\[
 \sum_{i,j}t_i t_j
  \sum_{t\in\mathcal Z_{g_i\bar g_j}}\Re\widetilde\phi(t)
 \le M_F^2\int_\R\phi(x)(1+e^x)\,dx .
\]
For $u=y-1/2$ use $\phi(x)=e^{-u|x|-x/2}$. To justify this, convolve
$e^{-u|x|}$ with a smooth nonnegative unit mass kernel supported
on $[-\epsilon,\epsilon]$, multiply by a smooth cutoff with values in $[0,1]$, equal to one
on $[-R,R]$ and zero outside $[-2R,2R]$, and then multiply by
$e^{-x/2}$. Before this last multiplication the $L^1$ norms of the
functions and their second derivatives are bounded uniformly for
fixed $u$. Indeed the second derivative of the original exponential
on the two open half-lines is $u^2 e^{-u|x|}$ and the first derivative
has jump $-2u$ at zero. After convolution this adds $-2u$ times the
kernel, of bounded $L^1$ norm, as follows by integration by parts.
The first derivatives are also bounded in $L^1$, which controls
the cutoff terms. Two integrations by parts therefore give the
same transform domination as before. The right side converges by
exponential decay. We obtain the transform $2u/(u^2+t^2)$ and
on the right the factor $2(1/y+1/(y-1))$ times $M_F^2$.
Using \eqref{eq:poissoncount} with
$d_{g_i\bar g_j}=d_{g_i}d_{g_j}$ proves \eqref{eq:maxcond}.
No positivity was applied separately to spectral sums with mixed
signs.
\end{proof}

\subsection{Rigidity for rank-one characters}\label{sec:r3_rigidity}
\sectionopening{In this subsection, we recall the completed Dirichlet $L$-functions with their gamma factors (Lemma~\ref{lem:r3_dirichlet}) and show that for a rank-one $g\in\mathcal C$ the data $A_g$, $r_g$ are those of the associated Dirichlet character (Lemma~\ref{lem:r3_rankone}). These are the one-dimensional identities required in Subsection~\ref{sec:r3_conductors}.}

We recall the comparison with Dirichlet functions to fix all gamma
factors.

\begin{lem}\label{lem:r3_dirichlet}
If $\lambda$ is a primitive Dirichlet character of squarefree
conductor $D$ and parity $\delta$, the function
\[
 [s(s-1)]^{\mathbf1_{D=1}} D^{s/2}\GR(s+\delta)L(s,\lambda)
\]
is entire and satisfies the same form of reflected equation as
$\Lambda_g$, with a constant of modulus one.
\end{lem}
\begin{proof}
For $D>1$ define, with the term $n=0$ omitted,
\[
 \Theta_\lambda(y)=\sum_{n\in\Z}n^\delta\lambda(n)e^{-\pi n^2 y/D}.
\]
The finite Fourier sum at $m$ equals
$\bar\lambda(m)\tau(\lambda)$, with $|\tau(\lambda)|=\sqrt D$.
For units change the summation variable. For nonunits use the
Chinese remainder theorem and the vanishing of the sum on a prime
factor of $(m,D)$, since primitivity makes that local character
nontrivial. Orthogonality of the additive exponentials gives the
modulus after summing squares. Periodizing the Gaussian in each
residue class modulo $D$ as in Lemma~\ref{lem:self}, and
differentiating the transform once if $\delta=1$, gives
\[
 \Theta_\lambda(y)=
 \frac{(-i)^\delta\tau(\lambda)}{\sqrt D}
 y^{-1/2-\delta}\Theta_{\bar\lambda}(1/y).
\]
Indeed the Fourier transform of $t e^{-\pi y t^2/D}$ at $m/D$
is $-im/y$ times that of the Gaussian. Integrating against
$y^{(s+\delta)/2}dy/y$ gives
$2D^{(s+\delta)/2}\GR(s+\delta)L(s,\lambda)$, initially to the
right of one, by absolute integration. The two exponential tails
now give the assertion. For $D=1$ the full Gaussian sum satisfies
$\Theta(y)=y^{-1/2}\Theta(1/y)$. Mellin integration after subtracting
one and splitting at $1$ gives
\[
 2\GR(s)\zeta(s)=\frac2{s-1}-\frac2s+
 \int_1^\infty (\Theta(y)-1)(y^{s/2}+y^{(1-s)/2})\frac{dy}{y},
\]
giving exactly the pole polynomial stated above.
\end{proof}

\begin{lem}\label{lem:r3_rankone}
Let $g\in\mathcal C$ be of rank one, with associated primitive
character $\lambda$ of conductor $D$ and parity $\delta$. Then
\begin{equation}\label{eq:allatoms}
 A_g(x)=e^{-\delta x}\ \text{almost everywhere},\qquad
 A_g(j\log p)=\lambda(p)^j\quad\text{for all }p,j\ge1,
\end{equation}
and $r_g=\tfrac12\log D+\GR'(1+\delta)/\GR(1+\delta)$.
\end{lem}
\begin{proof}
\proofstep{The quotient}
For a rank-one $g$, $m_g=\mathbf1_{D=1}$. On the right of one the
quotient of $\Lambda_g$ by this Dirichlet completion is $\exp J(s)$
where, for a real constant $b$,
\begin{align*}
 J(s)&=b+(r_g-r_\lambda^0)s+\mathcal G_{A_g-A^0}(s)
    +\sum_{p\in P}\sum_{j\ge1}
       \frac{A_g(j\log p)-\lambda(p)^j}{j p^{js}},\\
 A^0(x)&=e^{-\delta x},\qquad
 r_\lambda^0=\tfrac12\log D+\GR'(1+\delta)/\GR(1+\delta).
\end{align*}
Here $P$ is the finite exceptional set for $g$. This is the gamma
derivative calculation preceding \eqref{eq:maxcond}, using
$\mathcal G_{A^0}(1)=0$. The last sum is holomorphic on
$\Re s>0$ by geometric convergence at each of these primes.
Thus the meromorphic quotient equals this nowhere-zero exponential
throughout that half-plane. Reflection extends it to an entire
nowhere-zero function on the plane.

\proofstep{The quotient is an exponential of degree one}
The logarithm of its modulus is $O((1+|s|)\log(3+|s|))$ in absolute
value. On $\Re s\ge1/2$ this follows by integrating the derivative
estimate for $\mathcal G$ along a straight line from $1$, using
$O(\log(3+|s|))$ there by the same split at $x=1$ as in
\eqref{eq:growthG}. The opposite half-plane follows by reflection.
The quotient has an entire logarithm by integrating its logarithmic
derivative on the simply connected plane. If the logarithm has Taylor
coefficients $c_n$ at zero, the $n$th positive Fourier coefficient
of its real part on the circle of radius $R$ equals $c_n R^n/2$.
Letting $R\to\infty$ gives $c_n=0$ for $n\ge2$.
Consequently $J''=0$.

\proofstep{Uniqueness of the measure}
This derivative is the Laplace transform of the measure
\[
 \frac{x(A_g(x)-A^0(x))}{1-e^{-2x}}\,dx+
 \sum_{p\in P,\ j\ge1}j(\log p)^2
       (A_g(j\log p)-\lambda(p)^j)\,\delta_{j\log p}.
\]
The measure is zero. Indeed multiply by $e^{-2x}$ to get a finite
measure and extend it by zero to the negative half-line. Its Fourier
transform vanishes. Convolution with every Gaussian is therefore
zero by Fourier inversion of the Gaussian and Fubini. Integrating against
continuous compactly supported functions and taking increasingly
narrow Gaussians proves uniqueness. The distinct prime powers give
distinct atoms, so \eqref{eq:allatoms} holds.
The remaining slope $r_g-r_\lambda^0$ is real and the real part of
$J$ is symmetric under $s\mapsto1-\bar s$, so this slope is zero.
\end{proof}

\subsection{The exceptional coefficients}\label{sec:r3_exceptional}
\sectionopening{In this subsection, we define the multiplicative sequence $a$ at all primes, including the finitely many exceptions, and complete the proof of Theorem~\ref{th:spectral} using Lemma~\ref{lem:r3_rankone}, Proposition~\ref{prop:r3_maxcond} and Proposition~\ref{prop:conductors}.}

\begin{proof}[Completion of Theorem~\ref{th:spectral}]
Define all prime-power coefficients, including the exceptions, by
\[
 \sum_{n\ge0}a(p^n)X^n
    =\exp\left(\sum_{j\ge1} A_f(j\log p)X^j/j\right).
\]
Extend multiplicatively. Taking absolute values termwise majorizes
the coefficients by those of $\exp(\sum 2X^j/j)=(1-X)^{-2}$,
so $|a(p^n)|\le n+1$. Equation \eqref{eq:atomic} gives the prescribed
$H_n$ at every sufficiently large prime.

For an odd character $\xi$ of sufficiently large prime conductor $q$
we have for \emph{all} $p,j$
\[
 A_{f\chi_\xi}(j\log p)=A_f(j\log p)\,\xi(p)^j.
\]
For $p\ne q$ this follows from \eqref{eq:allatoms} because
$\chi_\xi$ has modulus one and its mean has modulus one, forcing
it to be constant almost surely for the probability measure at that
atom. For $p=q$ equation \eqref{eq:atomic} gives zero variance of
$f$ at every such atom. Now $f$ is constant almost surely and the mean
of $\chi_\xi$ is zero. This second argument is necessary because
a zero mean alone would not imply independence.
Multiplying the local series, absolutely convergently for $\Re s>1$,
gives $L_\xi^a=\exp D_{f\chi_\xi}$. Since $m_{f\chi_\xi}=0$, the
functions $\Lambda_{f\chi_\xi}$ are the required twisted completions.
Proposition~\ref{prop:conductors}, whose quadratic inequality holds by
Proposition~\ref{prop:r3_maxcond} and whose one-dimensional formulas hold
by Lemma~\ref{lem:r3_rankone}, supplies the common integral and both
scale estimates. This proves the theorem.
\end{proof}

\subsection{A sufficient condition for the maximum principle}\label{sec:r3_maxprinciple}
\sectionopening{In this subsection, we show that the sign condition \eqref{eq:maxtrace} follows from a lattice inequality for a quadratic form (Proposition~\ref{prop:r3_lattice}), and we explain why the spectral hypotheses of Theorem~\ref{th:spectral} imply the Riemann hypothesis for $\zeta$ and for the Dirichlet $L$-functions of odd prime conductor.}

The sign condition \eqref{eq:maxtrace} follows from the following
property of a quadratic form. Put
$m_j(A)=\int A(z)e^{j x(z)}\,dz$ for $j=0,1$ in this subsection.
Let $E$ be a nonnegative real quadratic form on a vector space of
continuous compactly supported functions containing the test functions, and
let $D(A)=E(A)-m_0(A)m_1(A)$. Write $D(A,B)$ for its polarization,
so $D(A+B)=D(A)+2D(A,B)+D(B)$.

\begin{prop}\label{prop:r3_lattice}
Assume that for nonnegative test functions
$A,B$ their maximum and minimum belong to the domain and
\begin{equation}\label{eq:lattice}
 D(\max(A,B))+D(\min(A,B))\le D(A)+D(B).
\end{equation}
Assume also that each test function $A$ has a continuous function $J_A$ with
\[
 2D(A,u)=\int J_A(z)u(z)\,dz,\qquad
 J_A(1)=2\mathcal T(A)-m_0(A)-m_1(A)
\]
for all $u$ in the domain. Then \eqref{eq:maxtrace} holds.
\end{prop}
\begin{proof}
Otherwise for some nonnegative test function $F$ vanishing at $1$
we have $J_F\ge c>0$ in a neighborhood $O$ of $1$. Choose a test function
$V$ positive at $1$ and nonpositive outside $O$. Write $V=B_1-B_2$
with both test functions nonnegative by adding a sufficiently large nonnegative
smooth function of $x$ equal to a constant on the projected support.
Such test functions occur for $g=1$. Apply \eqref{eq:lattice} to
$F+\epsilon B_2$ and $\epsilon B_1$. Put
$u=(\epsilon V-F)_+$, the difference between the maximum and the
first function. Then $u$ belongs to the domain, vanishes off $O$,
satisfies $0\le u\le\epsilon B_1$ and has $m_0(u)>0$ by continuity
and positivity at the identity. Expanding the two quadratic forms gives
\[
 D(F,u)\le\epsilon D(V,u)-D(u)
       \le\epsilon D(V,u)+m_0(u)m_1(u).
\]
The left side is at least $c m_0(u)/2$. The right side is
$O_{B_1,V}(\epsilon m_0(u))$ by boundedness of $J_V$ on the compact
support of $B_1$ and $m_1(u)\le\epsilon m_1(B_1)$.
Taking $\epsilon$ small proves the claim.
\end{proof}

The construction of the group, probability measures, spectral multisets
and a form with this lattice property has not been supplied. To see
the strength of these assumptions, take $g=1$. Its continuous and
atomic values are all one. The completion constructed above is a
nonzero constant times $s(s-1)\GR(s)\zeta(s)$ by the rank-one
comparison. Its product $E_1$ has zeros only on $\Re s=1/2$.
Thus these spectral hypotheses would imply the Riemann hypothesis already
for the trivial character. It would also place the nontrivial zeros
of every primitive Dirichlet function of odd prime conductor on
that line. Odd characters occur directly and an even one $\lambda$
modulo that prime is $(\lambda\eta)\bar\eta$ with $\eta$ odd.
The separate implication from
Hypothesis~\ref{hyp:completion} to Theorem~\ref{th:mirror} uses no
such spectral assumption.

For the two zero statements, see Liu on the Riemann zeta
function \cite{LiuRH} and on Dirichlet $L$-functions
\cite{LiuGRH}, respectively, and Eto \cite{Eto} for the latter.
For Dedekind zeta functions, Axiom Math \cite{AxiomERH} treats
totally real fields and Liu \cite{LiuCM} treats totally real and
CM fields. For general number fields see OpenAI \cite{OpenERH}
and the related tensor inequalities in \cite{ATG}, Liu
\cite{LiuDed,LiuFrob} and Scott \cite{ScottERH}. For finite-order Hecke characters compare the Frobenius
correlations in \cite{LiuFrob} with the trace comparison
in \cite{LiuMasullo}. These works give context for the zero
statements. We use none of their zero conclusions in this
argument, and the rank-one consequences above do not supply
the spectral data for the higher-rank twists.

\subsection{Finite descent before the comparison}\label{sec:booker}
\sectionopening{In this subsection, we show that the spectral assumptions give the second moment of the auxiliary coefficients (Lemma~\ref{lem:r3_secondmoment}), and that if a finite Galois representation is already given, a nonvanishing correlation with $h$ forces agreement at every place (Proposition~\ref{prop:booker}, using Booker's converse theorem \cite{Booker}). Lemma~\ref{lem:r3_artincont} gives the pole hypothesis of Proposition~\ref{prop:booker} from the explicit formula for $g=f$. Proposition~\ref{prop:booker} is used in Subsection~\ref{sec:artinprobe} and in Section~\ref{sec:compact}.}

\begin{lem}\label{lem:r3_secondmoment}
Assume only \eqref{eq:atomic} and \eqref{eq:positiveformula} with
$g=|f|^2$, together with the conditions on $\mathcal Z_g$. Then
$W_{X,l}(|a|^2)\to l$ for every $l>0$, where $a_p=u_p+v_p$.
\end{lem}
\begin{proof}
We have $m_g=1$, since the fixed space in the
endomorphisms of an irreducible complex representation consists of
scalars. For an intertwiner this follows by taking the kernel after
subtracting any eigenvalue. By the product of Lemma~\ref{lem:r3_entire},
$-D_g'(s)$ has principal part $1/(s-1)$ and is otherwise holomorphic
near the line $\Re s=1$. Indeed $E_g$ does not vanish there and
$\mathcal G_{A_g}$ is holomorphic for $\Re s>0$. Terms at finitely
many exceptional primes are holomorphic there and all terms with
$j\ge2$ converge normally for $\Re s>1/2$, by $|A_g|\le4$.
Apply Lemma~\ref{lem:taub} to the positive measure on $\log p$ with
masses $\ell_p |a_p|^2/p$, $a_p=u_p+v_p$. This gives
$W_{X,l}(|a|^2)\to l$.
\end{proof}

When finite descent is available before the analytic comparison,
much less than the full spectral model is needed.

\begin{prop}\label{prop:booker}
Let $\rho$ be an irreducible two-dimensional complex representation
of a finite Galois group over $\Q$, with arithmetic Frobenius traces
$a_p$ at the unramified primes. Suppose its Artin $L$-function has
at most finitely many poles in $\Re s\ge1/2$. If for some
$\nu\in\R$ and $l>0$,
\[
 \limsup_{X\to\infty}|W_{X,l}(a_p p^{i\nu}\overline{b_p})|>0,
\]
then $h$ and $\rho$ agree at every place as in
Proposition~\ref{prop:comparison}. In particular the conclusion of
Theorem~\ref{th:reduction} on all the degeneracy images holds.
\end{prop}
\begin{proof}
The Artin gamma factors are finite and nonzero on $\Re s\ge1/2$.
The Artin functional equation recalled in the proof of Proposition~\ref{prop:comparison} thus
gives only finitely many poles of the completion anywhere. Dividing
by gamma factors creates no poles. Booker's corollary
\cite[p.~1090]{Booker}, for irreducible continuous complex
representations of dimension two over $\Q$, applies by composition
with the absolute Galois group. It gives a cuspidal representation
$\pi_a$ of $\GL_2(\A_\Q)$ with the prescribed $L$-function.
No parity restriction is needed. At common unramified primes its
two Satake parameters are the eigenvalues of Frobenius, by uniqueness
of Dirichlet coefficients and the local generating series. In
particular $\pi_a$ is unitary. Indeed a cuspidal representation is
a norm twist of a unitary one \cite[Lecture~3, PDF p.~30]{Cogdell}
and the absolute value of its unramified determinant is one, forcing
the real part of that twist to vanish.

Let $\pi_h$ be the unitary cuspidal representation constructed in
Proposition~\ref{prop:four}. Suppose $\pi_a$ is not a unitary norm
twist of $\pi_h$. Then the mixed product
$L^S(s,\pi_a\times\widetilde\pi_h)$ is holomorphic on $\Re s>0$,
and the two self-products obtained by pairing each representation
with its own dual have at most a simple pole there, at one. These
are the pole statements of \cite[Lecture~9, \S3, PDF p.~75]{Cogdell}
for two unitary cuspidal representations of the same degree. A
nonzero imaginary self-twist is impossible by comparing central
characters on positive real scalars. We delete all ramified places,
the infinite place and any further places in $S$. This creates
no poles, as the deleted factors have entire reciprocals. For the
finite unramified factors see \cite[Lecture~7, PDF p.~62]{Cogdell}
and for the product conventions see \cite[\S3.2, (3.5)]{Thorner}.
The mixed product is exactly $L$ in the proof of
Theorem~\ref{th:cor}. The self-products have the corresponding
absolute-square logarithmic coefficients.

In this situation $L$ cannot have a zero on $\Re s=1$.
By the four-number argument after Theorem~\ref{th:cor}, two
conjugate shifted zeros would cancel the possible double pole of
the two self-products, while the nonnegative Dirichlet series for the
resulting product would diverge at $1/4$. This argument uses only the
pole bounds and Euler logarithms. It does not require the
continuations \eqref{eq:reflection} or the first limit of
\eqref{eq:cor}. Consequently $-L'/L$ at $1+z-i\nu$ is holomorphic
along $\Re z=0$. Subtracting the higher powers is legitimate by
\eqref{eq:tailcs}. The variation of the remaining first-power
measure over $[X,X+l)$ is at most
$2W_{X,l}(1)^{1/2}W_{X,l}(|b|^2)^{1/2}$, tending to $2l$.
Lemma~\ref{lem:taub} now contradicts the displayed noncancellation.

Thus $\pi_a$ is a unitary norm twist of $\pi_h$. The determinant
argument after Theorem~\ref{th:cor} makes this twist trivial since
both determinants have finite order at common good primes. This
concerns the twist between the representations. The frequency $\nu$
in a moving-interval correlation need not vanish.
Proposition~\ref{prop:comparison} finishes the proof.
\end{proof}

\begin{lem}\label{lem:r3_artincont}
Suppose the pair in \eqref{eq:atomic} is already known to be the
Frobenius pair of an irreducible $\rho$ as in Proposition~\ref{prop:booker}
times $p^{i\nu}$ at almost every prime. Then the positive-length identity
\eqref{eq:positiveformula} for $g=f$ alone, with the real multiset and
summability there, implies the pole hypothesis of
Proposition~\ref{prop:booker}: $L(s,\rho)$ is holomorphic on $\Re s>0$.
\end{lem}
\begin{proof}
We have $m_f=0$.
The construction of $E_f$ gives a holomorphic continuation of
$\exp D_f$ to $\Re s>0$, since the extra exponential involving
$\mathcal G_{A_f}$ is invertible there. Its quotient with
$L(s-i\nu,\rho)$ on $\Re s>1$ is the exponential of a sum over
finitely many primes converging absolutely for $\Re s>0$. At these
primes both systems have bounded power traces, including on inertia
invariants. This proves the asserted continuation of the Artin
function.
\end{proof}

By Proposition~\ref{prop:booker}, the mixed correlation alone then
finishes the comparison. This implication requires independent finite
descent and does not deduce it from twisted functional equations.

\subsection{A criterion using only absolute traces}
\label{sec:artinprobe}
\sectionopening{In this subsection, we state Hypothesis~\ref{hyp:artinhol}, Artin's conjecture in degree two, which holds by \cite[Thm.~1.1, p.~3]{Liu}, and using it give criteria in which no pole hypothesis has to be imposed on the representation sought: Theorem~\ref{th:artinprobe} deduces Galois type from a nonvanishing correlation of $h$ with a class function of a finite Galois group. Lemmas~\ref{lem:probeorth} and~\ref{lem:artinauto} do not require Hypothesis~\ref{hyp:artinhol}. Lemma~\ref{lem:recoverad} recovers a Galois representation from its adjoint. The group hypothesis of the theorem is verified in Subsection~\ref{sec:r3_groups}, and the results are used in Subsections~\ref{sec:quintic}--\ref{sec:icocount} and in later sections (see Subsection~\ref{sec:outlinehyp}).}

Consider the following hypothesis.

\begin{hyp}\label{hyp:artinhol}
Every irreducible two-dimensional complex representation of a finite
Galois group over $\Q$ has an entire Artin $L$-function, and so do its
twists by Dirichlet characters.
\end{hyp}

By \cite[Thm.~1.1, p.~3]{Liu}, Hypothesis~\ref{hyp:artinhol} holds.
This is Artin's conjecture in degree two. It is known for solvable
image (Section~\ref{sec:solvableartin}) and, by Serre's modularity
conjecture as proved by Khare and Wintenberger \cite{KW}, for every
odd representation. In general, including the even icosahedral
case relevant to Maass forms, it is the case $E/F=K/\Q$, $\dim\rho=2$,
of \cite[Thm.~1.1, p.~3]{Liu}, which gives an entire Artin $L$-function for every
nontrivial irreducible complex representation of a finite Galois group
of number fields; a Dirichlet twist of an irreducible two-dimensional
representation is again of this kind.
It is also stated in the preprint of OpenAI
\cite[Thm.~1.1, p.~1, and \S2, pp.~4--5]{AP}, and it is the
two-dimensional case over $\Q$ of the strong Artin conjecture
stated in the preprint \cite[Cor.~16.4, p.~60]{OATCviii}. For a deduction
of Artin holomorphy from a spectral height inequality see also
the preprint of Chen \cite{ChenArtin}. We use
\cite{Liu} for this input. \textbf{Every result of this subsection other than
Lemmas~\ref{lem:probeorth} and~\ref{lem:artinauto}, and every result
citing one of them, uses Hypothesis~\ref{hyp:artinhol},
except where the hypothesis is verified directly for the representations
concerned, as in Theorem~\ref{th:solvableartin}.} Only the
following consequence is used: an irreducible two-dimensional
complex representation of a finite Galois group over $\Q$ has an
entire finite Artin $L$-function. Such a representation has no
invariants, is continuous on $G_\Q=\operatorname{Gal}(\overline\Q/\Q)$
by inflation, and the Euler factors here use arithmetic Frobenius
on inertia invariants. In particular the integer $a$ of
\cite[Thm.~1.1]{AP} is zero. Even finitely many poles would suffice
in the applications of this subsection, which use no assertion
on zero locations. Subsection~\ref{sec:gaussvary} uses
the stronger conclusion of \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu},
including the location of the zeros (see also \cite[Thm.~1.1]{AP}).

Call an irreducible representation $V$ of a finite quotient $G$
of $G_\Q$ \emph{automorphic} here if there is a cuspidal representation
$\tau$ of $\GL_{\dim V}(\A_\Q)$ whose Satake multiset is that of
$V(\sigma_p)$ at all but finitely many $p$, with $\sigma_p$ arithmetic
Frobenius. Its central character has finite order by comparison
with $\det V$ under class field theory and strong multiplicity one
for characters \cite[Ch.~V, Thms.~3.5--3.6]{CFT},
\cite[Thm.~4.3]{Cogdell}. In particular $\tau$ is unitary, as in
Proposition~\ref{prop:booker}. Characters of degree one are
automorphic by class field theory, those of degree two by
Hypothesis~\ref{hyp:artinhol} and Booker's corollary \cite[p.~1090]{Booker}.

\begin{lem}\label{lem:probeorth}
Let $\tau_1,\tau_2$ be unitary cuspidal representations over $\Q$
of arbitrary ranks, with finite-order central characters. Outside
a finite set $S$ containing the ramified primes suppose the Satake
parameters of $\tau_1$ have modulus one. Write $a_i(p)$ for the two
traces. For each $l>0$,
\[
 W_{X,l}(a_1\overline{a_2})\longrightarrow
           l\mathbf1_{\tau_1\simeq\tau_2}.
\]
If the representations are inequivalent, inserting $p^{i\nu}$
for any fixed real $\nu$ still gives limit zero.
\end{lem}
\begin{proof}
\proofstep{Poles}
Write $L_{ij}(s)=L^S(s,\tau_i\times\widetilde\tau_j)$ for the
incomplete finite products. The normalization on positive real
scalars holds by finiteness of the central characters. By
\cite[Thms.~9.1--9.2, PDF pp.~78--79]{Cogdell} and
\cite[(2.6)--(2.8) and the paragraph following, pp.~5--6]{TZ}
they have no poles on $\Re s>0$ except for a simple pole at one
in the isomorphic case. Indeed a nontrivial imaginary norm twist
between the representations is excluded on positive real scalars.
All omitted local factors have entire reciprocals and are regular
and nonzero on the line one. The diagonal Euler logarithms converge
absolutely for $\Re s>1$, by the nonnegative coefficients and
convergence of the products there. The general logarithms converge
there by Cauchy--Schwarz.

\proofstep{Zeros on the line $\Re s=1$}
For $i=j$ the inequality $3+4\cos t+\cos(2t)\ge0$ in the logarithm
excludes zeros on $\Re s=1$, as in Lemma~\ref{lem:self}. In the
inequivalent case suppose $L_{12}(1+it)=0$. Then
\[
    L_{11}(s)L_{22}(s)L_{12}(s+it)L_{21}(s-it)
\]
is holomorphic for $\Re s>0$. The logarithmic coefficient at $p^k$
is $1/k$ times the squared modulus of the $k$th power sum of the
Satake parameters of $\tau_1$ multiplied by $p^{-it}$ together
with those of $\tau_2$. For $d$ the sum of the two ranks, one of
the first $d$ power sums has modulus at least one by the Newton
identities used after Theorem~\ref{th:cor}, since the product has
modulus one. Thus the Dirichlet series of the displayed product
has nonnegative coefficients and at $1/d$ dominates
$\sum_{p\notin S}1/(dp)$. Holomorphy gives the same contradiction
as in Proposition~\ref{prop:rank1}, by expanding about $s=2$
with nonnegative Taylor coefficients in $2-s$.

\proofstep{The limits}
Lemma~\ref{lem:taub} for the negative logarithmic derivative of
$L_{ii}(1+z)$ gives mass tending to $l$ including the higher powers.
In particular $\limsup W_{X,l}(|a_i|^2)\le l$, so the variation
bound for the mixed first powers follows by Cauchy--Schwarz.
If $A_i(p,k)$ denotes the $k$th power sum, take $0<\epsilon<1/2$.
For $2\sigma>3/2+\epsilon$,
\begin{align*}
 &\sum_{p\notin S}\sum_{k\ge2}\ell_p
            |A_1(p,k)A_2(p,k)|p^{-k\sigma}\\
 &\qquad\le \operatorname{rank}(\tau_1)
 \left(\sum_{p\notin S}\sum_{k\ge1}
              \ell_p |A_2(p,k)|^2p^{-k(1+\epsilon)}\right)^{1/2}
 \left(\sum_p\sum_{k\ge2}
              \ell_p p^{-k(2\sigma-1-\epsilon)}\right)^{1/2}<\infty .
\end{align*}
Thus the higher powers in the mixed logarithmic derivative are
holomorphic near the line one. Apply Lemma~\ref{lem:taub} to the
negative logarithmic derivative of $L_{12}$ at $1+z$, or at
$1+z-i\nu$ in the inequivalent case, after removing those terms.
\end{proof}

\begin{lem}\label{lem:artinauto}
Suppose $V$ is an irreducible complex representation of a finite
Galois group over $\Q$ and there is an isobaric automorphic
representation with the prescribed unramified multisets at almost
all primes. Then it is unitary cuspidal.
\end{lem}
\begin{proof}
Each cuspidal summand has determinant of order dividing the
exponent $D$ of the group at almost all primes. Its central
character raised to $D$ is therefore trivial by strong multiplicity
one, so it is unitary. By Lemma~\ref{lem:probeorth} the unshifted
moving mean of the squared absolute value of the full trace, divided
by $l$, tends to the sum of squares of the multiplicities.
Chebotarev \cite[Thm.~8.31]{Milne} and character orthogonality
give one for the same limit. Indeed a union of classes of proportion
$c$ has prime count $(c+o(1))\pi(x)$, where $\pi(x)=\#\{p\le x\}$. By \eqref{eq:means}, $\pi(x)\ll x/\log x$,
first on dyadic intervals and then by summation. Partial summation
of the difference of the counts with weight $(\log x)/x$ on
$[e^X,e^{X+l})$ gives $o(1)$, proving the limit by \eqref{eq:means}. Hence there is just one
summand of multiplicity one.
\end{proof}

\begin{lem}\label{lem:recoverad}
Let $\pi$ be unitary cuspidal on $\GL_2(\A_\Q)$ with finite-order
central character $\omega$, with cuspidal
$A=\operatorname{Ad}\pi=\operatorname{Sym}^2\pi\otimes\omega^{-1}$.
Suppose $A$ realizes an irreducible representation $V$ of a finite
Galois group $G$ over $\Q$ at almost all primes. Then $\pi$ realizes
a finite irreducible two-dimensional Galois representation whose
projectivization factors through $G$.
\end{lem}
\begin{proof}
At a common good prime the eigenvalues on $V$ are
$1,\alpha_p/\beta_p,\beta_p/\alpha_p$. Thus $\det V=1$ and $V$
is self-dual, by Chebotarev and character orthogonality. By
irreducibility a nonzero invariant bilinear form is nondegenerate
and unique up to scalar. Its transpose is therefore equal to it
or to its negative. Odd dimension excludes the second possibility.
Over $\C$ identify the form with $\tr(XY)$ on traceless two by
two matrices, by diagonalizing and rescaling a basis.

Conjugation identifies $\mathrm{PGL}_2(\C)$ with the special
orthogonal group of this form. Indeed it is faithful and preserves
the form, with determinant one by considering the full matrix
algebra as the tensor product with the dual. An isometry of
determinant one sends $\diag(1,-1)$ to a traceless matrix with
square $I$, so after conjugation we may suppose it fixes this
diagonal matrix. On its orthogonal plane it must preserve the
two isotropic lines $\C E_{12},\C E_{21}$ individually, since an
isometry interchanging them scales by reciprocal factors and has
determinant $-1$.
The remaining reciprocal scaling is diagonal conjugation.

\proofstep{A linear lift}
We now have a projective representation of $G_\Q$ through $G$.
Choose determinant-one lifts $s(g)$ depending only on the image.
The scalar $s(g)s(h)s(gh)^{-1}$ is a continuous two-cocycle in
$\{\pm1\}$, a subgroup of the discrete roots of unity with
\emph{trivial} Galois action. By Tate's vanishing
$H^2(G_\Q,\Q/\Z)=0$, see \cite[Cor.~3.9, p.~2414]{Pat},
it equals $c(g)c(h)/c(gh)$ for a continuous root-of-unity
valued function $c$. Then $\rho_0(g)=c(g)^{-1}s(g)$ is a
representation with finite image by compactness. It is irreducible,
since a direct sum of two characters fixes a line pointwise
in the adjoint. This lift can have extra ramification.

\proofstep{Comparison with $\pi$}
By the degree-two case of automorphy recalled before
Lemma~\ref{lem:probeorth}, $\rho_0$ has a unitary cuspidal realization $\pi_0$. Almost
everywhere its local adjoint equals that of $\pi$. Theorem~4.1.2
of Ramakrishnan \cite[p.~90]{RamProd} therefore gives
$\pi\simeq\pi_0\otimes\eta$ for an idele class character $\eta$.
As $\eta^2=\omega/\omega_{\pi_0}$ has finite order, so does $\eta$.
Absorb the corresponding finite Galois character, in arithmetic
Frobenius convention, into $\rho_0$ by class field theory. This
preserves irreducibility and the projective representation.
\end{proof}

For a primitive threshold form write $H_j(p)=
\sum_{r=0}^j\alpha_p^r\beta_p^{j-r}$ at good primes, so that
$H_1(p)=b_p$ and $H_2(p)/d_p=|b_p|^2-1$. The following result
includes a criterion using only the splitting of primes in a single
finite extension. The group hypothesis is verified in
Proposition~\ref{prop:rank2images} for every finite subgroup of
$\GL_2(\C)$ or $\mathrm{PGL}_2(\C)$.

\begin{thm}\label{th:artinprobe}
Let $E/\Q$ be finite Galois with group $G$ all of whose irreducible
complex representations are automorphic in the sense above. Let
$\Phi$ be any class function of $G$, $l>0$ and $\nu\in\R$. Suppose
that for $u_p=|b_p|^2-1$, or for $u_p=H_j(p)$ for one
$1\le j\le4$, we have
\begin{equation}\label{eq:probe}
 \limsup_{X\to\infty}
     |W_{X,l}(\Phi(\sigma_p)p^{i\nu}\overline{u_p})|>0 .
\end{equation}
Then $h$ has the local polynomials, conductor and real gamma
factors of an irreducible finite-image two-dimensional complex
Galois representation. All Hecke eigenvalues on its degeneracy
spans are cyclotomic integers. If the fourth symmetric power
of $\pi_h$ is cuspidal, the projective representation may be
taken to factor through $G$. For $u_p=b_p$ the representation
itself factors through $G$, with no condition on the fourth power.
\end{thm}

\begin{proof}
\proofstep{The case $u_p=b_p$}
Expand $\Phi$ in irreducible characters. If $u_p=b_p$, apply
Lemma~\ref{lem:probeorth} with $\tau_1$ realizing each character
and $\tau_2=\pi_h$ from Proposition~\ref{prop:four}. At least
one realization must be isomorphic to $\pi_h$. This already
gives the assertion at almost all places. In every case
Proposition~\ref{prop:comparison} promotes such a match to all
places including the conductor and gamma assertion.
Theorem~\ref{th:reduction} then handles all oldforms in the
stated spans.

\proofstep{Noncuspidal fourth power}
If the fourth power is noncuspidal, the desired finite
representation exists independently of \eqref{eq:probe}.
In the monomial case use Theorem~\ref{th:selftwist}, whose
vanishing condition holds on inert primes, and induce its
finite-order character. In the tetrahedral and octahedral cases
use the Weil representations in \cite[Prop.~3.3.8, p.~186]{KS}.
The finite determinant, passage to a finite Galois quotient and
irreducibility in these cases are proved in the implication
from the first to the second condition in
Corollary~\ref{cor:solviff}. That part of the proof uses only the
type, finite determinant and, in the monomial case, finiteness
of the inducing character.

\proofstep{Cuspidal fourth power}
Assume now that the fourth power is cuspidal. Then
$\operatorname{Sym}^j\pi_h$ for $1\le j\le4$ and
$\operatorname{Ad}\pi_h$ are unitary cuspidal with finite-order
central characters as in Section~\ref{sec:eight} and
Subsection~\ref{sec:polyhedral}. Apply Lemma~\ref{lem:probeorth} to their
traces as before. For the adjoint, the result now follows from
Lemma~\ref{lem:recoverad}. If a symmetric power matches an
irreducible character of $G$ in this way, at every completely
split good prime outside a finite set all of the $j+1$ monomials
are one. Two consecutive monomials give $\alpha_p/\beta_p=1$,
whence $|b_p|^2-1=3$. Chebotarev with partial summation as in
Lemma~\ref{lem:artinauto} gives
\[
  W_{X,l}\big(\mathbf1_{\sigma_p=1}(|b_p|^2-1)\big)
               \longrightarrow 3l/|G|.
\]
This reduces the case to the adjoint with $\nu=0$.
\end{proof}

\subsection{Which finite groups suffice}\label{sec:r3_groups}
\sectionopening{In this subsection, we verify the group hypothesis of Theorem~\ref{th:artinprobe} for every finite subgroup of $\GL_2(\C)$ or $\mathrm{PGL}_2(\C)$, using Hypothesis~\ref{hyp:artinhol} only for projective image $A_5$ (Proposition~\ref{prop:rank2images}), and deduce a criterion using completely split primes (Corollary~\ref{cor:projtest}). Both are used in Subsections~\ref{sec:quintic}--\ref{sec:icocount}.}

\begin{prop}\label{prop:rank2images}
By Hypothesis~\ref{hyp:artinhol} (used only when the projective
image is $A_5$), all irreducible complex representations of the Galois group of
$E/\Q$ are automorphic if this group embeds in $\GL_2(\C)$ or
$\mathrm{PGL}_2(\C)$. The conclusion persists on replacing $E$
by its compositum with any finite abelian extension.
\end{prop}
\begin{proof}
\proofstep{Reduction to a linear group}
We give details because both conjugate two-dimensional representations
in the icosahedral case need to be treated, including for even
complex conjugation. For the nine types in that case compare
Wang \cite[Thm.~D, pp.~13--14]{WangIco}. We use the tensor
products and prove the character assertions below, without
a parity assumption.

For a projective embedding take a finite linear lift of $G_\Q$
by the cocycle argument in Lemma~\ref{lem:recoverad}. Inflate
the desired characters to the lifted finite group. Thus it is
enough to work with a finite group $G\subset\GL_2(\C)$ and a
surjection $G_\Q\to G$. Write $V$ for the defining representation,
$D=\det V$, $Z$ for the scalar subgroup and $P=G/Z$.
A finite subgroup of $\C^\times$ is cyclic, since it is contained
in the roots of unity of its order. If $P$ is cyclic then $G$ is
abelian. If $V$ is reducible it splits as two characters and
again $G$ is abelian. Henceforth suppose neither occurs.

\proofstep{The finite projective groups}
We recall the counting argument.
Each nonidentity element of $P$ fixes two points of the projective
line, by diagonalizing a finite-order lift. The stabilizer of a
point is cyclic. In an affine coordinate with this point at
infinity, the linear coefficient embeds the stabilizer in
$\C^\times$ since nontrivial translations have infinite order.
If $n=|P|$ and $m_1\le\cdots\le m_s$ are the stabilizer orders
of the exceptional orbits (those with nontrivial stabilizer), then
\[
 \sum_{i=1}^s(1-1/m_i)=2-2/n
\]
by counting fixed pairs. There are at most three orbits, and
two would require $m_1=m_2=n$, making the group cyclic.
One or fewer is impossible since $n\ge2$. Thus $s=3$ and
$\sum_i1/m_i>1$, giving
\[
 (2,2,m),\quad(2,3,3),\quad(2,3,4),\quad(2,3,5)
 \qquad\text{with }n=2m,12,24,60
\]
respectively. In the first case the preimage of a stabilizer
of order $m$ is abelian of index two. Every irreducible has
dimension at most two by taking a common eigenvector for this
subgroup and spanning by its translates. This case is settled.

\proofstep{Counting dimensions}
For each character of $Z$, the sum of the squared dimensions
of the irreducibles with this scalar action is $n$. Indeed the
corresponding eigenspace of the regular representation has one
dimension per coset, and an irreducible occurs in the regular
representation with multiplicity its dimension. We use the
ordinary character inner product $|G|^{-1}\sum_g f(g)\overline{h(g)}$.
These assertions and orthonormality also follow by taking traces
in the averaging argument of Theorem~\ref{th:oneprime}.
The character $s(zI)=z$ generates the character group of $Z$ and
$D|_Z=s^2$. Thus it suffices to treat scalar actions $1$ and $s$,
then twist by powers of $D$. Twisting is available by class
field theory. Any irreducible of dimension at most two is already
covered, regardless of its scalar action.

Put $A=\operatorname{Sym}^2 V/D$ and $B=\operatorname{Sym}^3 V/D$,
where a slash means tensoring by the inverse character. Write
$y=|\tr V(g)|^2=2+r+r^{-1}$ for the eigenvalue ratio $r$.
For $y_\pm=(3\pm\sqrt5)/2$ its distribution on $P$ is
\[
\begin{array}{c|rrrrrr}
 n\backslash y&4&0&1&2& y_+& y_-\\ \hline
 12&1&3&8&0&0&0\\
 24&1&9&8&6&0&0\\
 60&1&15&20&0&12&12
\end{array}
\]
Indeed elements of order $a>1$ occur
$\frac12\sum_{a\mid m_i}(n/m_i)\varphi(a)$ times. For order
five the two values occur equally by squaring. The characters
of $A,B$ have squared moduli $(y-1)^2,y(y-2)^2$.
Consequently $A$ is irreducible for $n=12,24,60$ and $B$ for
$n=24,60$, since the respective averages are one.

\proofstep{The orders $12$ and $24$}
For $n=12$, $A$ uses nine of the twelve dimensions of the
regular eigenspace with trivial scalar action. In the other
eigenspace $V$ uses four, leaving eight. This leaves only
irreducibles of dimension at most two to account for.
For $n=24$ there are three cyclic subgroups of order four, each
fixing two of the six points with stabilizer four. Conjugation
permutes the three subgroups, with sign character $\eta$.
A generator of one subgroup interchanges the other two, since
if it preserved either fixed pair then its square would fix
that pair pointwise, whereas its square has the same two fixed
points as the generator. Thus $\eta$ is nontrivial and $A$ and
$A\otimes\eta$ have different traces at this generator. Now
$1,\eta,A,A\otimes\eta$ use twenty dimensions and $V,B$ use
twenty in their respective eigenspaces, leaving only dimensions
at most two.

\proofstep{The order $60$}
For $n=60$ choose an odd positive integer $k\ge3$ prime
to $|G|$ and $2$ modulo five, by the Chinese remainder theorem.
There is a second two-dimensional irreducible $V'$ of trace
\[
      g\longmapsto D(g)^{(1-k)/2}\tr V(g^k).
\]
Indeed this is the virtual character of
$D^{(1-k)/2}(\operatorname{Sym}^k V-D\operatorname{Sym}^{k-2} V)$,
by cancellation of the interior monomials. The power map is a
bijection of $G$, so this virtual character has norm one. Its
multiplicities are integers, and its degree two is positive,
so it is irreducible. Its two eigenvalues at $g$ are the $k$th
powers of those of $V$ times the displayed scalar, as follows
by evaluating also at $g^2$. Thus $\det V'=D$ and $V'|_Z$
has scalar action $s$. Its squared trace modulus $y'$ interchanges
$y_+$ and $y_-$ and fixes the other values in the distribution for
$n=60$. Write $A'=\operatorname{Sym}^2 V'/D$. The irreducibles with
scalar action $1$ and $s$ are, respectively,
\[
\begin{array}{c|l}
 1& 1,\ A,\ A',\ (V\otimes V')/D,\ \operatorname{Sym}^4 V/D^2\\
 s& V,\ V',\ B,\ V'\otimes A .
\end{array}
\]
For the new representations of dimensions four, five and six
the squared trace moduli are respectively
\[
     yy',\qquad (y^2-3y+1)^2,\qquad y'(y-1)^2 .
\]
Each has average one by the distribution for $n=60$, using
$y_++y_-=3$ and $y_+y_-=1$. Thus they are irreducible.
$A'$ is irreducible by the same computation as $A$. The two
representations of equal dimension in either family are distinguished
at order five by their squared trace moduli. Each family now
accounts for all sixty dimensions.

\proofstep{Automorphy}
It remains to justify the transfers just used. Start with
$V,V'$ separately by the degree-two argument above. Symmetric
powers through the fourth are isobaric with the required
unramified multisets by the results recalled in
Section~\ref{sec:eight}, undoing the indicated determinant twists.
For every irreducible character obtained this way apply
Lemma~\ref{lem:artinauto}, in particular for $A$. Ramakrishnan
\cite[Thm.~M, p.~54]{RamProd} then gives the isobaric
degree-four product of the two degree-two representations.
Kim and Shahidi \cite[Thm.~A, p.~838]{KS3} give the degree-six
product of the unitary cuspidal realizations of $V'$ and $A$.
Their unramified multisets consist of all pairwise products.
Apply Lemma~\ref{lem:artinauto} once more. This proves automorphy
without requiring any unverified transfer for a higher rank.

\proofstep{Abelian extensions}
For the final assertion the new group is a subgroup of
$G\times C$ projecting onto $G$, with $C$ finite abelian. The
kernel is central and acts by scalars in any irreducible. Its
character extends to $C$. Indeed adjoin one element at a time
and choose an $r$th root of the assigned value of its $r$th
power, for $r$ its order modulo the current subgroup. Twisting
by the inverse of this extension leaves an irreducible inflated
from $G$, proving the assertion.
\end{proof}

\begin{cor}\label{cor:projtest}
Sufficiency uses Hypothesis~\ref{hyp:artinhol}; necessity, and the value
$3l/[E:\Q]$ for a matched form, do not use it. A primitive threshold form $h$ matches a finite two-dimensional
Galois representation as in Proposition~\ref{prop:comparison}
if and only if there is a finite Galois extension $E/\Q$ with
group embeddable in $\mathrm{PGL}_2(\C)$ and some $l>0$ such that
\[
 \limsup_{X\to\infty}
 \left|W_{X,l}\big(\mathbf1_{p\ {\rm splits\ completely\ in}\ E}
                               (|b_p|^2-1)\big)\right|>0.
\]
If the fourth power is cuspidal the limit inside the absolute
value exists for every such $E$ and equals zero or $3l/[E:\Q]$.
\end{cor}
\begin{proof}
Sufficiency follows from Theorem~\ref{th:artinprobe} and
Proposition~\ref{prop:rank2images}. For necessity take the
fixed field of the kernel of the projectivization. At unramified
split primes outside a finite set the matrix is scalar of finite
order, giving $|b_p|^2=4$. Partial summation gives $3l/[E:\Q]$.
The same calculation holds for any $E$ through which the
projectivization factors. In the cuspidal fourth-power case
Theorem~\ref{th:artinprobe} gives precisely this factorization
whenever the displayed upper limit is positive.
\end{proof}

The positivity in this corollary is an arithmetic condition: the
spectral parameter and the equal archimedean gamma shifts alone
are not known to give the extension or such a prime bias.

\subsection{The converse at every conductor}
\label{sec:finiteconverse}
\sectionopening{In this subsection, we prove, using Hypothesis~\ref{hyp:artinhol}, that every irreducible two-dimensional Galois representation with finite image and even determinant comes from a unique primitive threshold form of level its conductor, and that this gives a bijection with the primitive forms satisfying the finite matching condition of Proposition~\ref{prop:comparison} (Proposition~\ref{prop:finiteconverse}). The proof uses the converse theorem of \cite{HO} and proves cuspidality at every cusp. The proposition is used in Subsections~\ref{sec:squarefreeico} and~\ref{sec:icocount}.}

Here we record the direction from representations to forms, with
the original normalization even at primes of nonminimal character
modulus. The issue at composite level is cuspidality at every cusp.
Use arithmetic Frobenius throughout. We identify a finite character
of $G_\Q$ with its Dirichlet character by the cyclotomic action
\cite[Ch.~I, Thm.~4.16, p.~49]{CFT}. Their conductors agree.
Indeed their Euler factors agree at almost all primes, and
comparison of their functional equations as in
Proposition~\ref{prop:comparison} works in dimension one as well.
Here use \cite[(1.5)--(1.7), p.~6]{Rohrlich} for the primitive
Dirichlet function. The real sign agrees since complex conjugation
acts on roots of unity by inversion. All remaining finite inverse
roots have modulus one. Conversely the Dirichlet character gives
the corresponding Galois character by evaluation on roots of unity.

\begin{prop}\label{prop:finiteconverse}
Let $\rho$ be a continuous irreducible two-dimensional complex
representation of $G_\Q$ with finite image, conductor $M$ and
even determinant. Put $\rho(c)=(-1)^e I$ at complex conjugation
and let $\chi$ denote its determinant as a character modulo $M$.
By Hypothesis~\ref{hyp:artinhol}, there is a unique normalized primitive threshold form in
$S_M(\chi)$ whose positive Fourier coefficients are the Dirichlet
coefficients of $L(s,\rho)$. Its parity is $(-1)^e$.
Consequently, up to isomorphism these representations correspond
bijectively to those normalized primitive forms for which the
finite matching condition of Proposition~\ref{prop:comparison}
holds.
\end{prop}

\begin{proof}
\proofstep{Local factors}
The determinant conductor divides $M$, since on each ramification
group on which the determinant is nontrivial the fixed space of
$\rho$ has codimension at least one. The scalar assertion follows from
$c^2=1$ and evenness. Write $a_n$ for the coefficients.
At each prime the inverse roots of the Euler polynomial are
roots of unity. At $p\mid M$ the space of inertia invariants
has dimension at most one. Thus the local polynomial is
$1-a_p X+\chi(p)X^2$ at every prime, and
$|a_n|\le d(n)\le 2\sqrt n$.

\proofstep{The converse theorem}
As in Subsection~\ref{sec:artinprobe}, use Hypothesis~\ref{hyp:artinhol}
for $\rho$ and its dual. The hypothesis applies to all twists
by finite characters, since twisting preserves irreducibility.
The completions are entire by the functional equations, and
the untwisted ones have finite order by the Brauer and Jensen
argument below \eqref{eq:tetfe}. To apply
\cite[Thm.~3.1, p.~12]{HO}, take as the two sequences
$a_n$ and $(-1)^e W(\rho)\overline{a_n}$ with the Artin
root number $W(\rho)$. For the trivial twist and all primitive
twists $\xi$ of odd prime conductor $q\nmid M$ we have exactly
\eqref{eq:tetfe} with $M$ in place of $P$ and $\xi$ in place of
$\psi$. The verification there with dimension-zero Brauer
induction uses only the conductor, determinant and real sign.
Indeed for $q>1$, at each $p\mid M$
the unramified twist leaves the exponent $v_p(M)$ unchanged
and contributes $\xi(p)^{v_p(M)}$ to the root number ratio.
Their product is $\xi(M)$.
At $q$ the inertia invariants are zero with tame exponent two.
The ratio at $q$ after dividing out the two degree-one Gauss
sums contributes $\chi(q)$, and complex conjugation has minus
multiplicity $2e$, which is even. This gives conductor $Mq^2$
and root number
$W(\rho)\chi(q)\xi(M)\xi(-1)\tau(\xi)^2/q$.
The prime set meets every reduced progression infinitely often
by Chebotarev in cyclotomic fields. The clearing polynomial is
one and the growth exponent $1/2$ is allowed. Hence the converse
theorem and \cite[(3.1)--(3.3)]{HO}, after multiplying by two,
give a Maass form $F$ with eigenvalue $1/4$, the stated character
and parity, no constant term at infinity and $c_F(n)=a_n$
for $n>0$.

\proofstep{Additive twists}
For any reduced $a/c_0$ with $c_0>0$, the additive series
\[
                 \sum_{n\ge1}a_n\ee(an/c_0)n^{-s}
\]
is holomorphic near $s=1$. Indeed write $n=rm$ with all
prime factors of $r$ dividing $c_0$ and $(m,c_0)=1$. Expand
$m\mapsto\ee(arm/c_0)$ on the units modulo $c_0$ as a sum
of characters $\eta$ with coefficients $z_{r,\eta}$ of
absolute value at most one. Multiplicativity gives the expression
\[
 \sum_{\eta\bmod c_0}
 \left(\sum_{r\mid c_0^\infty}z_{r,\eta} a_r r^{-s}\right)
 L^{(c_0)}(s,\rho\otimes\eta),
\]
initially in $\Re s>1$. The inner series converges locally
absolutely for $\Re s>0$ by comparison with
$\prod_{p\mid c_0}(1-p^{-\Re s})^{-2}$. The superscript
deletes all primes of $c_0$, so even a twist cancelling some
ramification causes no problem. The last function is entire,
since the deletion multiplies an entire function by finitely
many entire polynomials in $p^{-s}$.

\proofstep{Cuspidality at every cusp}
By the Bessel integral in Lemma~\ref{lem:fe},
\[
 \int_0^\infty F(a/c_0+iy)y^{s-1/2}\frac{dy}{y}
 =\frac{\GR(s)^2}{4}\sum_{n\ge1} a_n n^{-s}
       \big(\ee(an/c_0)+(-1)^e\ee(-an/c_0)\big).
\]
Both sides converge absolutely for $\Re s>1$ by the divisor
bound. The right side continues holomorphically across one.
Complete $(a,c_0)^t$ to $\gamma=\m a b{c_0}d\in\SL_2(\Z)$.
The function $F(\gamma z)$ is periodic in $x$ of period $M$,
by normality of the principal congruence subgroup. It grows
at most polynomially as $y\to\infty$ in this strip, since
\eqref{eq:K} gives $F(x+iv)=O(v^{-1})$ uniformly in $x$
when $0<v\le1$. Thus the expansion of Subsection~\ref{sec:fourier}
applies with a possible term $\sqrt y(A+B\log y)$ and an
exponentially decreasing remainder. Indeed the series for
$I_0$ grows faster than every polynomial, excluding that
solution for each nonconstant mode.
Now
\[
 \gamma^{-1}(a/c_0+iy)=-d/c_0+i/(c_0^2y).
\]
A nonzero $B$ would therefore give a double pole at one in the
integral from zero to one, and with $B=0$ a nonzero $A$ would
give a simple pole. The remaining integrals are entire by
exponential decay at the respective ends. Thus $A=B=0$.
This proves cuspidality at every cusp.

\proofstep{Primitivity and the bijection}
The local recurrences give $T_pF=a_pF$ by \eqref{eq:coeff},
including at $p\mid M$. Theorem~\ref{th:reduction} places $F$
in the degeneracy span of a primitive form, whose conductor
must equal $M$ by Proposition~\ref{prop:comparison}. Thus
$F$ itself is primitive. Its coefficients and parity determine
it uniquely. Conversely for a matched primitive form the parity
and conductor are forced by that same comparison. The representation
is irreducible, since otherwise its character has squared norm
at least two, contradicting the prime mean in \eqref{eq:means}
by Chebotarev as in Lemma~\ref{lem:artinauto}. Equality of
traces at almost every prime determines the isomorphism class,
again by Chebotarev. This proves the bijection.
\end{proof}

\subsection{A criterion using totally real quintic fields}
\label{sec:quintic}
\sectionopening{In this subsection, we prove, using Hypothesis~\ref{hyp:artinhol} and for cuspidal fourth symmetric power, that matching a finite Galois representation is equivalent to a nonvanishing correlation over the inert primes of one of finitely many totally real quintic fields, and to a sign condition at finitely many prime powers (Theorem~\ref{th:quintic}). This is a more concrete version of Corollary~\ref{cor:projtest} for the icosahedral type. The fields are those of \eqref{eq:quinticbound}; Subsections~\ref{sec:squarefreeico} and~\ref{sec:icocount} treat squarefree levels.}

Let $h$ be primitive of level $M$ and character $\psi$.
Write $f$ for the conductor of $\psi$, and $f_5$ for
the conductor of the factor $\psi_{(5)}$ of $5$-power order
in its decomposition into primary parts. Thus $f_5$ may have
prime divisors different from five. Let $\mathcal K(M,\psi)$ consist of
totally real quintic fields $K$ up to isomorphism whose normal
closure $E$ has group $A_5$, with
\begin{equation}\label{eq:quinticbound}
        N(T)\mid D_K\mid N(T)^2,\qquad D_K\mid M^2 f_5^2,\qquad N(T)^2\mid M^3 f.
\end{equation}
Here $D_K$ is the field discriminant, and $N(T)$ is the Artin
conductor of either of the two three-dimensional irreducible
representations $T$ of $\operatorname{Gal}(E/\Q)$. We verify
below that these conductors agree. Write $\chi_T$ for the trace,
$\sigma_p$ for arithmetic Frobenius and
$u_p=|b_p|^2-1$. Omit $p\mid M$ throughout the conditions below.
Put $B=(160M)^{10}$ and $k_p=\lfloor\log B/\log p\rfloor$.
Define $P_j$ by $P_j(1+z+z^{-1})=1+z^j+z^{-j}$.
These are polynomials by the recurrence for $z^j+z^{-j}$.

\begin{thm}\label{th:quintic}
Suppose
$\operatorname{Sym}^4\pi_h$ is cuspidal. Applying Hypothesis~\ref{hyp:artinhol}
(the implications from the
first condition to the other two do not use it), the following
conditions are equivalent.
\begin{enumerate}
\item The form $h$ matches a finite Galois representation as in
Proposition~\ref{prop:comparison}.
\item For some $K\in\mathcal K(M,\psi)$ and some $l>0$,
\[
        \limsup_{X\to\infty}
        |W_{X,l}(\mathbf1_{p\ {\rm inert\ in}\ K}u_p)|>0.
\]
\item For some $K\in\mathcal K(M,\psi)$ and a choice of $T$ as above,
one has
\begin{equation}\label{eq:signquintic}
       P_j(u_p)\chi_T(\sigma_p^j)\ge0
       \qquad (p\nmid M,\quad 1\le j\le k_p).
\end{equation}
\end{enumerate}
In the second condition the limit without absolute values always
exists, and is either zero or $l/5$. At most one isomorphism
class of fields can give the nonzero answer. One may replace the third condition
by the existence of $K,T$ with
\begin{equation}\label{eq:closequintic}
   |u_p-\chi_T(\sigma_p)|\le\frac{\sqrt5-1}{2k_p^2}
             \qquad(p\nmid M,\quad p\le B).
\end{equation}
Whenever \eqref{eq:signquintic} holds, $u_p=\chi_T(\sigma_p)$
for \emph{all} $p\nmid M$ for that same choice of $T$.
The set $\mathcal K(M,\psi)$ is finite. No assertion is made here that
the third condition holds for every such $h$.
\end{thm}

\begin{proof}
\proofstep{The group of order sixty}
Suppose $h$ has a finite parameter $\rho$. At almost all primes
the fourth symmetric power of $\rho$ gives the Satake parameters
of $\operatorname{Sym}^4\pi_h$. It is irreducible. For instance,
the fourth power has parameters of absolute value one at
almost all primes under the matching assumption. Apply
Lemma~\ref{lem:probeorth} to the fourth power against itself.
By Chebotarev and partial summation as in
Lemma~\ref{lem:artinauto}, the squared character norm of
$\operatorname{Sym}^4\rho$ equals one. Thus necessity here
does not use Artin holomorphy. All scalars act through a
single character, hence the projective order must
be at least $25$ by the regular eigenspace argument. The cyclic
case and the first case of the stabilizer count have irreducible
degrees at most two. Thus the projective order is sixty.

We identify this group $P$. Its nonidentity
elements have orders two, three and five and counts $15,20,24$.
For orders three and five a commuting transformation must fix
each of the two fixed points. Interchanging the two points would
invert the element. Thus the centralizers have orders three and five
by the point stabilizers. For an involution the centralizer
has order at most four by the same fixed pair, hence at least
fifteen conjugates occur, forcing equality. The class sizes are
therefore $1,15,20,12,12$. No proper sum containing $1$ and
another term divides sixty, so $P$ is simple. Each involution
has a Klein four centralizer, as there is no element of order
four. Its three involutions have this same centralizer, so the
fifteen involutions give five such subgroups. Conjugation acts
transitively on these five and hence faithfully by simplicity.
The sign is trivial by simplicity. This identifies $P$ with $A_5$.

Conversely $A_5$ embeds in $\mathrm{PGL}_2(\C)$. To see this,
act on the real four-dimensional space of vectors of
coordinate sum zero in $\R^5$ by even permutations. This action
preserves the Euclidean metric and an orientation. On its exterior
square, take the two three-dimensional eigenspaces of the Hodge
star, defined on oriented orthonormal wedges by sending each
basis pair to the complementary pair with the orientation sign.
It commutes with every orientation-preserving isometry, by the
definition using the inner product and volume form. For a pair
of plane rotations by $\theta,\phi$ in an oriented orthonormal
basis, the two traces on these spaces are
$1+2\cos(\theta+\phi)$ and $1+2\cos(\theta-\phi)$, in some order.
Indeed the sum and difference of the two plane areas give one
fixed vector in each space. The products
$(e_1+i e_2)\wedge(e_3\pm i e_4)$ and their conjugates give
the two remaining eigenvectors in the two spaces respectively,
by the complementary-pair rule.

For the double transposition the angles can be taken as
$\pi,0$, for the three-cycle as $2\pi/3,0$ and for a five-cycle
as $2\pi/5,\pm4\pi/5$, by the eigenvalues on the permutation
space. Thus the characters are $3,-1,0$ on orders one, two
and three respectively, and interchange
$(1\pm\sqrt5)/2$ on the two classes of order five. Squaring
interchanges those classes. Their norms are one. Each action
is faithful with determinant one by simplicity, giving the
embedding by the matrix argument in Lemma~\ref{lem:recoverad}.
These are all the irreducibles of dimension three. Indeed after
lifting the group to the determinant-one double cover, the
irreducibles with trivial scalar action found in the proof of
Proposition~\ref{prop:rank2images} exhaust the irreducibles of $A_5$. In particular every such
irreducible is an adjoint. The two traces are conjugate over
$\Q$, so the dimensions of invariants under any subgroup agree,
by averaging. Hence their Artin conductors agree.

\proofstep{Conductors and fields}
The determinant of $\rho$ corresponds to the inducing character
of conductor $f$, by comparison at good primes and class field
theory. The conductor of $\rho$ is $M$ and complex conjugation
acts by a scalar, by Proposition~\ref{prop:comparison}. Its
projective fixed field $E$, the fixed field of the projective
kernel, is therefore totally real. Use the degree-five subfield
$K$ fixed by a point stabilizer in $A_5$. It has normal closure
$E$. Any subgroup of index five is conjugate to this stabilizer.
Indeed an order-twelve subgroup is intransitive on five points,
and without a fixed point it lies in
$(S_2\times S_3)\cap A_5$ of order six.

For a representation $U$ of the finite Galois group through
which all the data factor, and a subgroup $J$, write
$c_J(U)=\dim U-\dim U^J$. For $T=\operatorname{Ad}\rho$ and
the five-dimensional permutation representation $W$ we have
\[
  2c_J(T)\le3c_J(\rho)+c_J(\det\rho),\qquad
  c_J(W)\le 2c_J(\rho)+2c_J(\psi_{(5)}).
\]
Indeed if $\rho$ is trivial on $J$, both left sides vanish.
Otherwise $c_J(W)\le4$ and $c_J(T)\le3$. If $c_J(\rho)=1$,
the complement of the fixed line has nontrivial character
$\det\rho|_J$, so the two off-diagonal lines of the adjoint
are nontrivial and $c_J(T)=2$. In this last case the
projective image of $J$ is cyclic of order two, three or five,
equal to the order of the determinant on $J$. The corresponding
values of $c_J(W)$ are $2,2,4$, since the invariant dimension
is the number of orbits. In the order-five case $\psi_{(5)}$
is nontrivial on $J$.

We also have $c_J(T)\le c_J(W)\le 2c_J(T)$.
For nontrivial projective image, $c_J(T)$ is two or three by
faithfulness and determinant one. Also $2\le c_J(W)\le4$
since $A_5$ contains no transposition. If $c_J(W)=2$, the
orbit sizes are $3,1,1$ or $2,2,1$. The even permutations
preserving each orbit form a cyclic group of order three or
two, respectively, so $c_J(T)=2$.

The conductor exponent
is the sum over the lower ramification groups $J_i$, $i\ge0$,
of $c_{J_i}$ weighted by $|J_i|/|J_0|$, with $J_0$ inertia.
Moreover the conductor of $W$ is $D_K$ by induction of the
trivial character of the point stabilizer. See
\cite[Def.~2.8.4, p.~85, Thms.~2.8.15(2)--(3) and 2.8.17, pp.~88--89]{Snyder}.
This proves all the divisibilities in \eqref{eq:quinticbound},
also at wild primes.

The first bound gives a direct finite search. The lattice of
algebraic integers of trace zero, in the trace hyperplane of the
five real embeddings, has covolume at most $\sqrt{5D_K}$.
Indeed the full lattice has covolume $\sqrt{D_K}$ by the integral
basis determinant. If the image of the trace is $g\Z$, the layer
spacing is $g/\sqrt5$, and adjoining one vector of trace $g$
to a lattice basis in the hyperplane gives a full basis. In
orthonormal coordinates in the hyperplane take a cube of side
$2(M f_5)^{1/4}$. Its volume exceeds the covolume, so two distinct
points agree modulo the lattice, by integrating the sum of its
translates over a fundamental domain. Their difference is a nonzero
algebraic integer of trace zero and Euclidean length at most
$4(M f_5)^{1/4}$. It generates $K$ since degree five is prime and
the integer cannot be rational. Thus it suffices to use monic
quintics with zero quartic coefficient and with coefficient of
$X^{5-j}$ bounded in absolute value by
$\binom{5}{j}4^j(M f_5)^{j/4}$.
The lattice facts use the integral basis of \cite[Ch.~2]{Milne}.

\proofstep{Inert primes}
The normal closure of a totally real field is totally real.
For $p$ unramified in $E$, inertness in $K$ means that
$\sigma_p$ is a five-cycle, by the permutation of the five
embeddings under Frobenius. Indeed the cycles on the residue
embeddings have lengths the residue degrees. Every $p\nmid M$
is unramified in $E$ for a field in $\mathcal K(M,\psi)$, since $T$ is
faithful and $N(T)\mid M^2$. For a matched parameter the prime
sum in the second condition tends to
\[
         \frac l{60}\left(12\,\frac{1+\sqrt5}{2}
                          +12\,\frac{1-\sqrt5}{2}\right)=l/5,
\]
by Chebotarev as in Lemma~\ref{lem:artinauto}. The adjoint of the matched parameter gives one of the two $T$,
hence equality of its traces with $u_p$. The adjoint eigenvalues
are $1,z,z^{-1}$ for the ratio $z$ of the two original eigenvalues.
Thus $P_j(u_p)=\chi_T(\sigma_p^j)$ and each product in
\eqref{eq:signquintic} is a square.
Here the comparison includes the conductors, so no additional
good primes are omitted.

Conversely a nonzero upper limit gives a match with projective
parameter through $\operatorname{Gal}(E/\Q)$ by
Theorem~\ref{th:artinprobe} and Proposition~\ref{prop:rank2images}.
Since the projective order is sixty this map is faithful, so
the preceding formula applies. This proves the limit assertion.
Two matches are isomorphic by Chebotarev and character theory
applied over a common Galois extension. Hence their projective
kernels coincide, giving uniqueness by conjugacy of the index-five
subgroups.

\proofstep{The approximate condition}
First, \eqref{eq:closequintic} implies
\eqref{eq:signquintic}. For $-1\le t\le3$ we have
$|P'_j(t)|\le j^2$. Indeed put $t=1+2\cos\theta$ and use
$|\sin j\theta|\le j|\sin\theta|$ by induction, taking limits
at the endpoints. If $u_p\le3$ this gives
\[
 |P_j(u_p)-P_j(\chi_T(\sigma_p))|\le(\sqrt5-1)/2\qquad(1\le j\le k_p).
\]
Here $P_j(\chi_T(\sigma_p))=\chi_T(\sigma_p^j)$, and every
nonzero value has modulus at least $(\sqrt5-1)/2$. If $u_p>3$,
\eqref{eq:closequintic} forces $\chi_T(\sigma_p)=3$, and
$P_j(u_p)>3$ by taking $z>1$ in its definition.
This proves the implication.

Suppose henceforth that \eqref{eq:signquintic} holds.
Put $A=\operatorname{Ad}\pi_h$ and let $\tau$ be the unitary
cuspidal representation realizing $T$ by
Proposition~\ref{prop:rank2images}. Write $N(B)$ for the finite
conductor of an automorphic representation or pair. Put
$Q=N(A\times\widetilde\tau)$ and denote the degree of the
local inverse Euler polynomial of this pair by $d'_p$. We claim
\begin{equation}\label{eq:tameconduct}
\begin{gathered}
 N(A)\mid M^3,\quad N(\tau)\mid M^2,\qquad
 Q\prod_{p\mid M}p^{d'_p}\mid M^9,\\
 L_\infty(s,A\times\widetilde\tau)=\GR(s)^9 .
\end{gathered}
\end{equation}

First compare the completed standard functions of $\pi_h$ with
$h$, and of $\tau$ with $T$. For $h$ use Lemma~\ref{lem:fe}
and for $T$ use \cite[Def.~2.9.1, Thm.~2.9.2]{Snyder}. For the
automorphic standard functions use \cite[\S3.1, pp.~6--7]{Thorner}
and \cite[(2.4), p.~5]{TZ}. In each quotient there are only
finitely many finite factors, the gamma factors and a conductor
power. Every finite inverse root at these omitted places has
modulus strictly below $\sqrt p$ by the latter bound and
Lemma~\ref{lem:half}, or has modulus one for an Artin factor.
All gamma shifts have real part greater than $-1/2$. The
divisor of the quotient therefore lies strictly to the left of
$1/2$. The same holds for the dual quotient, so reflection
forces both divisors to be empty. Each finite polynomial
agrees by the vertical progressions in
Proposition~\ref{prop:comparison}. On each fixed vertical line
each gamma factor has at most one pole. After duplication the gamma
multisets agree as well. Indeed the signed multiplicity of a
shift $a$ is the excess of pole orders at $-a$ minus that at
$-a+2$. Finally the only remaining quotient is a positive
conductor ratio to the power $s/2$. By the functional equations
its modulus agrees at real $s$ and $1-s$, forcing ratio one.
Thus $N(\pi_h)=M$ and $N(\tau)=N(T)$. In particular both
representations are unramified off $M$, also apparent from the
full degrees of their local polynomials at those primes.

At infinity the shifts are two copies of $e\in\{0,1\}$ for
$\pi_h$ and three copies of zero for $\tau$, since $E$ is
totally real. The same holds for the respective duals, by
applying the comparisons to the dual equations.
For the real Weil parameters use \cite[\S\S3.1--3.2,
pp.~8--10]{AdTak}. A two-dimensional irreducible contributes
a complex gamma function, with consecutive shifts after
duplication, and is therefore excluded. A character
$\operatorname{sgn}^\epsilon|\cdot|^{t-\epsilon}$ has shift
$t$ and dual shift $2\epsilon-t$. The equalities of both
multisets show that $\pi_h$ has two copies of
$\operatorname{sgn}^e$ and $\tau$ has three trivial characters.
The adjoint is trivial of dimension three, proving the gamma
claim by tensoring. We use the symmetric-square transfer with
its local parameters as in Section~\ref{sec:eight}.

For conductor exponents we retain the local degree of the Euler
factor in the estimate. Write $m=v_p(M)$ and denote the
Weil--Deligne parameters of $\pi_h,A,\widetilde\tau$ by
$V,U,R$ respectively. Thus $U=\operatorname{Ad}V$.
The parameters $U,R$ have determinant one. For a parameter
$D$ with nilpotent operator $N_D$ put
$d(D)=\dim(\ker N_D)^{I_p}$. This is the degree of the inverse
Euler polynomial, and the conductor exponent satisfies
\[
 a(D)+d(D)=\dim D+\operatorname{Sw}(D),\qquad
 \operatorname{Sw}(D)=\sum_{i\ge1}\frac{|J_i|}{|J_0|}c_{J_i}(D).
\]
Indeed the monodromy term adds
$\dim D^{I_p}-d(D)$ to the Artin exponent of the Weil action.
Use an additive character of conductor $\Z_p$. See
\cite[pp.~6--7 and (6)--(7), p.~11]{GRcond}
and \cite[pp.~1--2 and \S1.3, p.~7]{BH}, with the local
correspondence for pairs \cite[Thm.~1.2.2, \S\S3.1.6--3.1.8]{Wedhorn}.
In particular we use these formulas for $U\otimes R$, with the
sum of the two nilpotent operators on their respective factors.

One may use the same finite extension to compute all the Swan
terms. Indeed a power of Frobenius centralizes the finite inertia
image. On each eigenspace of this power the Weil action becomes
finite after an unramified twist making the power trivial.
Here we use Frobenius semisimplicity, and the twist does not
change inertia. Such a finite action factors through a finite
Galois quotient. To see this, its kernel on inertia is open there,
closed in the full Galois group and normal by density. Modulo this
kernel the closed subgroup generated by a Frobenius lift is
isomorphic to $\widehat\Z$ by projection to the unramified
quotient. Hence a finite-order action of the lift compatible with
conjugation on inertia extends continuously. Pass to the compositum
and use invariance of the Artin exponent under inflation
\cite[Thm.~2.8.8, p.~86]{Snyder}.

For $m>0$ we have $d(V)\le1$, hence
$\operatorname{Sw}(V)\le m-1$.
On each $J_i$ the inequality $c_{J_i}(U)\le2c_{J_i}(V)$
follows by splitting off the fixed line when the latter
codimension is one. Thus
$\operatorname{Sw}(U)\le2(m-1)$, giving $a(U)\le 2m+1\le3m$.
Also
$\operatorname{Sw}(R)\le2(m-1)$. Indeed $a(R)\le2m$,
and if inertia acts nontrivially, the determinant-one
condition forces codimension at least two for its fixed space.
Otherwise the Swan term is zero.

For $i\ge1$ put $x_i=c_{J_i}(U)$ and $y_i=c_{J_i}(R)$.
Both sequences are nonincreasing and take values in
$\{0,2,3\}$. Tensoring the two fixed spaces gives
\[
 c_{J_i}(U\otimes R)\le 3x_i+3y_i-x_i y_i.
\]
The positive supports are nested initial segments. If the
support of $x$ is contained in that of $y$, then $x_i y_i\ge2x_i$,
and in the opposite case $x_i y_i\ge2y_i$. Thus the weighted
sum of the products is at least twice the smaller Swan term.
Consequently
\[
 \operatorname{Sw}(U\otimes R)\le 8(m-1),\qquad
 a(U\otimes R)+d(U\otimes R)\le 9+8(m-1)\le9m.
\]
Since the pair is unramified when $m=0$, this proves
\eqref{eq:tameconduct}.

\proofstep{A smoothed sum}
Suppose $A\not\simeq\tau$. Let $L(s)$ be the finite Rankin--Selberg
function of $A,\widetilde\tau$ and let
$L^S(s)=\sum a_n n^{-s}$ omit the primes dividing $M$.
Since both representations have trivial central character,
there is no imaginary norm twist between them. Therefore
$Q^{s/2}\GR(s)^9 L(s)$ is entire of order one and satisfies
reflection about $1/2$ with root number of modulus one
\cite[\S3.2, pp.~7--8]{Thorner},
\cite[Thm.~9.2]{Cogdell}. Here $\det T$ and the adjoint
determinant are both trivial. The local inverse roots of the
finite product, also at bad primes, have modulus below $p$
by \cite[p.~6, following (2.8)]{TZ}. Thus $|a_n|\le n d_9(n)$,
where $d_j$ is defined by $\zeta(s)^j=\sum d_j(n)n^{-s}$.

Choose a prime $q$ between $Z=(100M)^{10/9}$ and $3Z/2$.
Indeed the bound for $\theta(x)=\sum_{p\le x}\log p$ in
\cite[Thm.~1, p.~3]{Trudgian} gives relative error at most
$\sqrt{8/(17\pi)}\,v^{1/2}e^{-v}<1/5$
for $v=\sqrt{\log x/6.455}$ and $x\ge149$, since $v^{1/2}e^{-v}$
has maximum $(2e)^{-1/2}$. Both endpoints exceed $149$.
Set $Y=q^9$, so $(100M)^{10}\le Y$ and $eY<B$ since
$e(3/2)^9<(8/5)^{10}$. In particular $q>M$.

Let $w$ be the $362$-fold convolution of the uniform probability
density on $[-1/362,1/362]$. This is continuous, nonnegative,
supported on $[-1,1]$, and satisfies $0\le w(u)\le w(0)$ with
$w(0)\ge1/2$. Indeed it is the autocorrelation of the $181$-fold
convolution, and has integral one. Its bilateral Laplace transform is
\[
 F(s)=\int w(u)e^{su}\,du
     =\left(\frac{\sinh(s/362)}{s/362}\right)^{362}.
\]
Fourier inversion on the line three and a shift of line give
\[
 I=\sum_n a_n w(\log(n/Y))
  =\frac1{2\pi i}\int_{\Re s=3}L^S(s)F(s)Y^s\,ds
  =\frac1{2\pi i}\int_{\Re s=-79/2}L^S(s)F(s)Y^s\,ds .
\]
First insert $e^{\epsilon s^2}$ for
$0<\epsilon<1$. The shift of the line of integration then follows from the order
bound, since the reciprocal gamma factors and omitted Euler
polynomials are entire of order at most one. On the line three
absolute convergence allows summation under the integral. Inversion
there can also be seen by integrating the Gaussian against $w$,
which convolves $w$ with
$(4\pi\epsilon)^{-1/2}\exp(-u^2/(4\epsilon))$ before sending
$\epsilon$ to zero. This converges to $w$ by continuity and
uniform boundedness. Dominated convergence on both lines follows
from the absolute bounds below, since on each line
$|e^{\epsilon s^2}|\le e^{(\Re s)^2}$.

On the new line $s=-79/2+it$,
\[
 |L^S(s)|\le M^{747/2}3^9
                  \left(\frac{|s|}{2\pi}\right)^{360}.
\]
Indeed on the reflected line the full dual function is bounded
by $\zeta(79/2)^9\le3^9$. The conductor factor and the
omitted Euler polynomials together contribute a factor at most
\[
 Q^{40}\prod_{p\mid M}(1+p^{81/2})^{d'_p}
 \le\left(Q\prod_{p\mid M}p^{d'_p}\right)^{83/2}
 \le M^{747/2}
\]
by \eqref{eq:tameconduct}. The ratio of real
gamma factors in absolute value is
\[
 \left|\frac{\GR(1-s)}{\GR(s)}\right|
 =\left|\frac{\GR(s+80)}{\GR(s)}\right|
 =\prod_{j=0}^{39}\frac{|s+2j|}{2\pi}
 \le\left(\frac{|s|}{2\pi}\right)^{40}
\]
by conjugation and the gamma recurrence. Finally
$|F(s)|\le e^{|\Re s|}(362/|s|)^{362}$ on both lines.
Thus the integrals converge absolutely and
\[
 |I|\le
 \frac{3^9e^{79/2}362^{362}}{(2\pi)^{360}}\,
 Y^{-79/2} M^{747/2}<1/8 ,
\]
using $\int |s|^{-2}\,dt/(2\pi)<1$ on the new line.
Indeed the constant is below $10^{750}$ by $362/(2\pi)<100$,
and $Y^{-79/2}\le (100M)^{-395}$.

\proofstep{A positive coefficient at a ninth power}
At a common good prime let $C_p$ be the nine-dimensional
tensor product of the two Satake matrices. The first has
eigenvalues $1,z,z^{-1}$ with $z=\alpha_p/\beta_p$, so
\[
 \tr(C_p^j)=P_j(u_p)\chi_T(\sigma_p^j)\ge0
                 \qquad(1\le j\le k_p).
\]
For the second factor we used the real character of $T$.
We have, as formal series,
\[
 \det(1-XC_p)^{\mp1}
      =\exp\left(\pm\sum_{j\ge1}\frac{\tr(C_p^j)}{j}X^j\right).
\]
Through degree $k_p$ the coefficients of the reciprocal
of the polynomial are nonnegative and dominate the absolute values
of the corresponding coefficients of the polynomial itself.
Indeed the triangle inequality applies term by term in the
exponential. Multiplicativity thus gives $a_n\ge0$ for
$n\le B$. At $q$ the ninth coefficient of the polynomial
has absolute value $|\det C_q|=1$, so $a_{q^9}\ge1$.

Every term in $I$ has $n\le B$ by support. Consequently
$I\ge w(0)\ge1/2$, contradicting the upper bound.
Thus $A\simeq\tau$, giving the claimed exact trace identities,
and Lemma~\ref{lem:recoverad} and Proposition~\ref{prop:comparison}
give the match. This finishes the proof.
\end{proof}

The bounds above give a finite criterion, not a practical
computation for large $M$. In
particular an empty set $\mathcal K(M,\psi)$ would preclude a finite
parameter for a form of this type. To exclude the form itself would require
an additional argument.

\subsection{The squarefree icosahedral contribution}
\label{sec:squarefreeico}
\sectionopening{In this subsection, we count, using Hypothesis~\ref{hyp:artinhol}, the primitive threshold forms of squarefree level with a given icosahedral projective field, following Booker and Str\"ombergsson (Proposition~\ref{prop:squarefreeico}), and show that their Hecke eigenvalues lie in $\Z[\zeta_{60}]$ (Corollary~\ref{cor:icosreal}). The count is used in Subsection~\ref{sec:icocount}.}

We spell out the squarefree rule of Booker and Str\"ombergsson
\cite[\S5.1, Prop.~5.1 and the discussion through Rem.~5.3,
pp.~34--36]{BS}. The count below is theirs on the Galois side.
Proposition~\ref{prop:finiteconverse} realizes each counted
line with its full classical Hecke system. The determinant
condition matters when several primes have inertia of order five.

Let $K$ be a totally real quintic field with normal closure $E$
of group $A_5$, and let $M$ be squarefree. Write $K\in\mathcal A(M)$
if $E$ ramifies at the finite primes of $M$
and no others, and if each $p\mid M$ has one of the following
factorizations in $K$. All residue degrees in the table are one.
\[
\begin{array}{c|ccc}
 j&2&3&5\\ \hline
 \text{ramification indices}&2,2,1&3,1,1&5\\
 \text{condition}&p\equiv1\bmod2&p\equiv1\bmod3&p\equiv1\bmod5
\end{array}
\]
Write $M_j$ for the product of primes in column $j$, and
$\omega(n)=\#\{p\mid n\}$.

\begin{prop}\label{prop:squarefreeico}
By Hypothesis~\ref{hyp:artinhol}, primitive threshold forms of squarefree level $M$ with a finite
matching parameter of projective field $E$ exist exactly for
$K\in\mathcal A(M)$. They are counted as normalized eigenforms.
Then
\[
 M\text{ is odd},\qquad M_2\equiv1\bmod4,\qquad
 D_K=M^2 M_5^2,\qquad N(T)=M^2.
\]
There are $2^{1+\omega(M)}$ such forms in all, with primitive
characters modulo $M$. For a prescribed $\psi$ there are none
unless its local factors $\psi_p$ have order $j$ for $p\mid M_j$.
Subject to these orders, there are $2^{\omega(M_2)}$ forms for
each of the two $T$ satisfying
\begin{equation}\label{eq:localicos}
  \chi_T|_{I_p}=1+\psi_p+\psi_p^{-1}\qquad(p\mid M_5).
\end{equation}
Here take the same $T$ at all these primes and interpret the
local characters on inertia by the cyclotomic action.
If $M_5=1$ both choices qualify.
\end{prop}

\begin{proof}
\proofstep{Orbits}
Write $D,I$ for a decomposition group and its inertia subgroup
in $\operatorname{Gal}(E/\Q)$ at $p$. Their orbits on the five
points (the embeddings of $K$) give the usual ramification description. Each $D$-orbit
corresponds to one prime of $K$, the $I$-orbits within it have
size the ramification index, and their number is the residue
degree. Indeed the point stabilizer $H$ has local decomposition
and inertia $D\cap H,I\cap H$ in the normal closure over the
corresponding conjugate of $K$. The two indices are the local
degree and ramification index by multiplicativity. Two points
give the same prime exactly when related by $D$, by transitivity
of the stabilizer on primes upstairs
\cite[\S5.1, p.~34]{BS}.

\proofstep{Necessity}
For a matched $\rho$ the Artin conductor is $M$. At each
$p\mid M$ the formula for this conductor forces tame inertia
with a one-dimensional fixed space. Thus the two inertia
characters are $1$ and the restriction of the determinant.
The latter is nontrivial and of order $j=|I|$, since the
ratio of the two characters realizes the projective image.
The conductor of the determinant divides $M$, hence equals it,
and the local character has order $j\mid p-1$. In particular
$M$ is odd. The two distinct inertia lines are preserved by
the decomposition group, since the fixed line and its unitary
orthogonal complement are preserved. Therefore $D$ is cyclic
as a finite subgroup of the diagonal projective torus.
The only element orders other than one in $A_5$ are $2,3,5$,
so $D=I$. Their cycles give the table. At all other finite
primes $\rho$ is unramified. This proves necessity.

\proofstep{Sufficiency}
Conversely, the table forces $D=I$ cyclic of order $j$. For
the two cases $j=2,3$, the even permutations
preserving each indicated orbit form this cyclic group, so the
conclusion follows from the orbit description. For $j=5$,
inertia is transitive of prime degree five. Its wild subgroup
is a normal $p$-group, whose orbits must all have the same
size. Since $p\ne5$ it acts trivially. Thus inertia is cyclic
of order five. Frobenius acts by the $p$th power on tame inertia.
Indeed $g\mapsto g(\varpi)/\varpi$ reduced in the residue field
is independent of the uniformizer $\varpi$, has kernel the
wild subgroup, and intertwines conjugation with residue action.
See \cite[Thm.~7.58, Cor.~7.59]{Milne}. Here $p\equiv1\bmod5$,
so $D$ centralizes $I$, proving the assertion by the centralizer
calculation in Theorem~\ref{th:quintic}. Summing the tame
codimensions in the permutation representation and in $T$
gives the displayed discriminant and conductor.

\proofstep{Projective embeddings}
There are exactly two projective embeddings up to conjugacy,
indexed by the two $T$. Indeed an adjoint of an embedding
cannot have an invariant line. A line character of $A_5$ is
trivial, and fixing a nonzero traceless matrix would place
the image in an abelian group, the invertible elements of the
two-dimensional algebra generated by that matrix modulo scalars.
Thus the adjoint is irreducible, and the two possibilities
are both realized by the exterior square construction. If
the adjoints are equivalent, rescale an intertwiner to be an
isometry by uniqueness up to scalar of the invariant bilinear
form. Negate it if needed to make its determinant one. The
matrix argument in Lemma~\ref{lem:recoverad} gives projective
conjugacy. Also the centralizer of either embedding is trivial,
since in the adjoint it must be scalar by irreducibility, and
the only scalar in the special orthogonal group in dimension
three is the identity.

\proofstep{Linear lifts}
Choose one embedding and a finite linear lift $\rho_0$ as in
Lemma~\ref{lem:recoverad}. This uses only the cocycle part of
that proof. At every finite prime the projective decomposition
group is cyclic, also at the unramified primes. Hence locally
the lift is a sum of two characters, since its image consists
of scalar multiples of powers of a single finite-order matrix.
One can cancel either character on inertia by a global finite
character unramified outside this prime. Indeed by local
Kronecker--Weber over $\Q_p$, all finite abelian characters
on inertia coming from the local Galois group factor through
the action on $p$-power roots of unity. Roots of unity of order
prime to $p$ give only unramified extensions. The desired
character of the cyclotomic inertia group extends globally
using that same action, since the $p$-power cyclotomic extension
is totally ramified at $p$. See \cite[Ch.~I, Thm.~4.8, Rem.~4.14
and the proof of Thm.~4.16, pp.~47--50]{CFT}. Multiply these
characters over the finitely many ramified primes of the lift.
The new lift $\rho$ has conductor $M$. Outside $M$ both
characters on inertia have been cancelled. At $p\mid M$ the
two restrictions now consist of the trivial character and a
tame character of order $j$. Complex conjugation acts by a
scalar of square one since $E$ is totally real. Thus the
determinant $\epsilon$ is even. Its odd-order factors are
even and each order-two factor is the quadratic character
modulo $p$, giving $M_2\equiv1\bmod4$.

Any other lift of that same projective homomorphism differs
by a finite scalar character. To retain conductor $M$ it must
be unramified away from $M$ and restrict at each $p\mid M$
either to $1$ or to $\epsilon_p^{-1}$, since precisely one
inertial line must be fixed. Every choice occurs by taking a
product of local Dirichlet factors and occurs just once, since
a global character trivial on all finite inertia groups is
trivial \cite[Ch.~I, Lem.~4.17]{CFT}. Distinct choices give
inequivalent representations by triviality of the projective
centralizer. Their local determinants are $\epsilon_p$ or
$\epsilon_p^{-1}$, equal precisely in the order-two case.
These exhaust the choices of the prescribed order for $j=2,3$.
For $j=5$, the unordered pair is determined by the inertia
trace of the adjoint, which gives exactly \eqref{eq:localicos}.
The other adjoint interchanges the two distinct pairs at each
such prime, as seen from the five-cycle traces. Thus each
embedding gives $2^{\omega(M)}$ lifts and the prescribed
determinant multiplicity is as stated. Apply
Proposition~\ref{prop:finiteconverse}.
\end{proof}

For context Doud and Moore \cite[\S4, Table~1, pp.~8--9]{DM}
report the six prime conductors $1951,2141,3701,3821,8501,9461$
below $10^4$ and give defining quintics. This enumeration concerns
finite parameters. Neither the count nor the criterion of
Theorem~\ref{th:quintic} excludes additional primitive threshold
forms lacking such a parameter.

\begin{cor}\label{cor:icosreal}
For every form counted in Proposition~\ref{prop:squarefreeico}
and every $p\mid M_j$,
\[
             b_p^{2j}=\psi^{(p)}(p)^j,\qquad
        \psi^{(p)}=\prod_{\ell\mid M,\,\ell\ne p}\psi_\ell .
\]
Every normalized Hecke eigenvalue on the form or the span of
its degeneracy images belongs to $\Z[\zeta_{60}]$.
\end{cor}
\begin{proof}
Since $D=I$ projectively, one can multiply an arithmetic Frobenius
lift by an inertia element so its action is a scalar. This scalar
is the invariant-line eigenvalue $b_p$. Its square is the
determinant evaluated on the adjusted lift $\varphi$, namely
$\psi^{(p)}(p)\psi_p(\varphi)$. The local factor
$\psi_p(\varphi)$ has order dividing $j$. One cannot discard
it just from the choice of a projectively trivial lift.

For any element the determinant has order dividing $30$ and so
does the ratio of its eigenvalues, by the element orders
in $A_5$. Multiplying the determinant by this ratio or its
inverse gives the square of either eigenvalue. Thus both
eigenvalues have order dividing $60$. Apply
Theorem~\ref{th:reduction}.
\end{proof}

\subsection{A lower bound from totally real quintics}
\label{sec:icocount}
\sectionopening{In this subsection, we apply Proposition~\ref{prop:squarefreeico} to the totally real $A_5$ quintics of the table \cite{PARIA5}, verifying the discriminants and ramification directly, and prove using Hypothesis~\ref{hyp:artinhol} the lower bound of Theorem~\ref{th:icocount} for the number of icosahedral forms at squarefree levels below $10^6$.}

We apply the preceding rules to the public PARI table
\cite{PARIA5}, crediting the field search to Allombert and
Page \cite[\S\S1, 3.1 and 5, pp.~2353--2355]{AllPage}.
The latter report states a generalized Riemann hypothesis for
its computations and describes the question of Maass realization
at the time. We use the polynomials only as candidates, prove
the required properties directly, and make no claim of
completeness of the field search. The analytic result used for
realizing the forms is
Proposition~\ref{prop:finiteconverse}.

\begin{thm}\label{th:icocount}
By Hypothesis~\ref{hyp:artinhol}, at squarefree levels below $10^6$ there are at least
$58\,052$ distinct normalized primitive threshold eigenforms
with icosahedral parameter. The examples occupy $5\,460$
levels and have $11\,198$ distinct projective representations
up to conjugacy. At least $1\,484$ of the forms have quadratic
character. Each reflection parity occurs at least $3\,688$
times. At level $384\,177$ alone one quadratic character has
at least eight forms of each parity.
\end{thm}

\begin{proof}
We give the finite calculation, including how to verify the
field discriminants in the presence of an index in the power
basis. All polynomial and matrix computations below are over integers
or prime fields. Divide the entries in \cite{PARIA5} into the
ten parts numbered $0$ through $9$ for totally real quintics
with group $A_5$ ordered by conductor, as specified there.
Take each entry $([a_0,\ldots,a_5],M)$ with $0<M<10^6$
squarefree and put $f(X)=\sum_{i=0}^5 a_i X^i$. In every
case $a_5=1$. The reported $M$ serves only as a proposed
ramification product.

\proofstep{Reality, discriminant and group}
Compute the power sums $s_0,\ldots,s_8$ of the roots by
$s_0=5$ and
\[
 s_k=-\sum_{1\le j<k,\,j\le5}a_{5-j}s_{k-j}
       -\mathbf1_{k\le5}k a_{5-k},
\]
where the last term is omitted if $k>5$. This is obtained
by comparing coefficients of $f'/f$ at infinity.
All leading principal minors of $H=(s_{i+j})_{0\le i,j<5}$
are positive and $\det H=d^2$ with $d>0$ integral and $M\mid d$.
The Vandermonde factorization identifies this determinant with
the polynomial discriminant, implying separability and Galois
group contained in $A_5$. Positivity of $H$ implies total
reality. Indeed a nonreal conjugate pair would allow a real
polynomial of degree at most four taking the values $i,-i$
on the pair and zero elsewhere by interpolation. Its coefficient
vector would have negative quadratic form.

For each prime $q\le101$ with $q\nmid d$ count the roots of
$f$ modulo $q$ by substitution. For every entry some such $q$
gives two roots and some gives zero. The simple reductions
identify these counts with fixed-point counts of Frobenius,
hence the group contains a three-cycle and a five-cycle.
Its order is $15,30$ or $60$. In order $15$ the subgroup of
order five would be normal by the Sylow congruence, whereas
its normalizer in $A_5$ has order ten since there are six such
subgroups. Index two contradicts simplicity. Thus the group
is $A_5$ and $f$ is irreducible. At the same level each pair
of entries is distinguished by unequal root counts at some
$q\le23$ with both reductions separable. This distinguishes
their fields and even their normal closures by conjugacy of
the index-five subgroups.

\proofstep{The maximal order at a prime}
Write $K=\Q[X]/(f)$. For each $p\mid d$ start with
$A=\Z[X]/(f)$ and $v=2v_p(d)$. Use the power basis and
multiply modulo $f$. The following procedure is the
multiplier-ring algorithm of Zassenhaus
\cite[Thm.~4.5 and its proof, pp.~17--18]{Lenstra}.
We give the steps and a proof of the stopping rule.

\begin{enumerate}
\item Compute $R=\ker(x\mapsto x^{p^t})$ on $A/pA$, with
$t$ least such that $p^t\ge5$. This is its nilradical by
the dimension bound on the powers of a nilpotent element.
Let $J$ be the inverse image in $A$.
\item Compute the kernel $U$ of
\[
  A/pA\longrightarrow\operatorname{End}_{\mathbf F_p}(J/pJ),
           \qquad x\longmapsto(y\mapsto xy).
\]
Stop if $U=0$. Otherwise replace $A$ by $p^{-1}$ times the
inverse image of $U$ in $A$, decrease $v$ by $2\dim U$,
and repeat. One can stop immediately at $v=0$.
For a subspace given by a basis in reduced echelon form, a basis
of its inverse image consists of lifts of these basis vectors and
$p$ times the standard basis vectors at the nonpivot positions. Recompute the multiplication
table by expressing products in the new basis.
\end{enumerate}

Indeed $p\in J$, so the new lattice is precisely
$\{x\in K:xJ\subset J\}$. It is a ring containing $A$,
integral by its action on the lattice $J$. Its index over
$A$ is $p^{\dim U}$, giving the stated decrease in the
discriminant valuation by change of basis. This ensures
termination. If $p\mid[\mathcal O_K:A]$ then the nonzero
$p$-torsion of $\mathcal O_K/A$ contains a nonzero class
killed by $J$. In fact $R$ is a nilpotent ideal since it is
generated by finitely many nilpotent elements in a commutative
ring. Apply the highest power of $J$ with nonzero image on
that torsion. For a representative $x$ of the resulting
class, $xJ\subset A$ and $xJ\subset\sqrt{p\mathcal O_K}$.
But $A\cap\sqrt{p\mathcal O_K}=J$. Indeed a power of an
element of the intersection lies in $p\mathcal O_K$.
Taking a further high power puts it in $pA$ locally at $p$
since the index is finite, and for an element in $A$ this
is equivalent to membership in $pA$. Thus $px$ would give
a nonzero member of $U$. This proves maximality at $p$ upon
stopping. In particular $v=v_p(D_K)$ and $A/pA$ identifies
with $\mathcal O_K/p\mathcal O_K$.

At each $p\nmid M$ the final $v$ is zero. Outside $d$ this
holds automatically. Thus all these primes are unramified
in $K$ by \cite[Thm.~3.35]{Milne}, hence in $E$ since inertia
acts trivially on all five points. For $p\mid M$ verify
$x^p-x\in R$ on the final five basis vectors modulo $p$.
This holds in every case, so the residue fields are all
$\mathbf F_p$. The column $j$ is then read as follows.
\[
\begin{array}{c|c|c|r}
 (v,\dim R)&\text{additional condition}&j&\text{occurrences}\\ \hline
 (2,2)&R^2=0&2&2548\\
 (2,2)&R^2\ne0&3&4499\\
 (4,4)&\text{none}&5&4815
\end{array}
\]
Indeed by the Chinese remainder theorem the reduction is the
product of $\mathcal O_K/\mathfrak p^e$ over the primes above
$p$, with nilradical in each factor given by the maximal
ideal. Thus $\dim R=5-\#\{\mathfrak p\mid p\}$ and
$R^2=0$ exactly when every $e\le2$. These are all the
observed pairs and $p\equiv1\bmod j$ holds throughout.
Moreover $M_2\equiv1\bmod4$ for every entry.

\proofstep{Totals}
Record each entry
in the column indexed by the number of prime factors of $M$.
Count $2^{1+\omega(M)}$ forms for it by
Proposition~\ref{prop:squarefreeico}.
\[
\begin{array}{c|rrrrrr|r}
 \omega(M)&1&2&3&4&5&6&\text{total}\\\hline
 K&1335&2563&1415&275&10&1&5599\\
 \text{forms}&5340&20504&22640&8800&640&128&58052
\end{array}
\]
There are $5325$ levels occurring once, $131$ twice and four
three times. This gives $143$ pairs to be separated by root counts.
Different levels have different ramification sets. Each field
gives two projective representations, and the distinct linear
representations give distinct normalized forms. Restricting
the sum to $M=M_2$ gives $1484$ forms. For $355$ fields some
$p\mid M_2$ satisfies $p\equiv3\bmod4$. Twisting by the
quadratic character at this prime preserves level and
determinant, and changes the scalar at complex conjugation
to its negative. For those entries the sum of $2^{\omega(M)}$
is $3688$, proving the asserted bounds for each parity.

The full calculation involves $13\,285$
verifications at primes of $d$ outside $M$, and $21\,293$ strict
enlargements of orders in all. A shorter calculation needs only
those auxiliary primes dividing the fourth leading minor of
$H$. Indeed nonidentity inertia in $A_5$ has at most three
orbits on the five roots, leaving at most three distinct
reductions modulo a prime above $p$. By the Vandermonde
factorization $H$ then has rank at most three modulo $p$.
The shorter calculation uses $3849$ auxiliary primes counted with
the entries and $11\,050$ strict enlargements. Both calculations take
at most $14$ strict enlargements at any one prime.

\proofstep{An individual example}
For $M=384177=3\cdot79\cdot1621$ an entry is
\[
 f(X)=X^5-2X^4-91X^3-37X^2+1665X+1968.
\]
The five minors are $5,926,2655199,113933067828,M^2$.
Root counts modulo two and five are two and zero, respectively.
At the primes of $M$ the two double roots followed by the
simple root are
\[
      (0,2,1),\quad(31,72,33),\quad(261,1604,1135).
\]
Here even the order calculation is immediate. If any $p\mid M$
divided the index, its valuation in the index would be one and
the field would be unramified at $p$. The map of the two orders
modulo $p$ would have one-dimensional kernel by this index.
But the two-dimensional nilradical of the power basis reduction
must map to zero in the reduced target. Thus all three primes
have $j=2$. This gives sixteen forms of the unique primitive
quadratic character modulo $M$, paired by twisting at three.
\end{proof}

The estimate counts examples, with no upper bound on the dimensions
of the corresponding Maass spaces.

\section{Comparison with an infinite exceptional set}\label{sec:sparse}
\sectionopening{In this section, we prove a comparison criterion which allows the two trace sequences to differ at infinitely many primes: if $\sum_p|a_p-b_p|p^{-1/2-u}=O(\log(1/u))$ as $u\downarrow0$, then all local factors, the conductors and the archimedean gamma factors agree, and this holds in particular if $\#\{p\le X:a_p\ne b_p\}=O(X^{3/7}/\log X)$ (Proposition~\ref{prop:sparse}). Lemma~\ref{lem:r4_omitted} shows that for the omitted primes of Section~\ref{sec:missing} the fourth moment bound of Proposition~\ref{prop:four} suffices. Proposition~\ref{prop:sparse} is used in Proposition~\ref{prop:atommatch}, in Subsection~\ref{sec:oneaverage} and in Sections~\ref{sec:frobclass}, \ref{sec:residual} and~\ref{sec:eight}.}

A construction on a large set of primes may leave out infinitely
many primes. The following criterion allows this, and it compares
traces only. It is intended for the comparison with an Artin
$L$-function whose automorphy is not assumed. For two automorphic
systems stronger density theorems are available, for example
\cite[Thm.~1.1, p.~561]{Wong}.

\begin{prop}\label{prop:sparse}
Compare $h$ with another primitive form at the threshold or a finite
Galois representation as in Proposition~\ref{prop:comparison}. At
common good primes write $Q_p=1-b_p X+d_pX^2$ and $B_p=1-a_p X+e_pX^2$.
Suppose as $u\downarrow0$ that
\begin{equation}\label{eq:sparsedis}
 \sum_p |a_p-b_p|p^{-1/2-u}=O(\log(1/u)).
\end{equation}
Then all local factors, the conductors and the archimedean gamma
factors agree. It suffices that
$\#\{p\le X\text{ common good}:a_p\ne b_p\}=O(X^{3/7}/\log X)$.
\end{prop}

The method for determining the divisor on the critical line comes
from Liu \cite[proof of Thm.~14.1, pp.~53--55]{Liu}.
We give the argument since the present coefficients can be complex
and unbounded. We normalize the logarithm itself and bound the
growth of the quotient by harmonic averaging. We use no assertion
about the holomorphy or the zeros of individual Artin $L$-functions.

\begin{proof}
\proofstep{The quotient on $\Re s>1/2$}
Write $\mathcal R(s)$ for the quotient of the completed functions
with $h$ in the numerator. Its meromorphic functional equation is
$\mathcal R(s)=c\overline{\mathcal R(1-\bar s)}$, $|c|=1$.
On $\Re s>1/2$ we claim that
\begin{equation}\label{eq:rquot}
 \mathcal R(s)=(M/D)^{s/2}
       \left(\frac{\GR(s)}{\GR(s+1)}\right)^j E(s),
 \qquad E(s)=\prod_p\frac{B_p(p^{-s})}{Q_p(p^{-s})}
\end{equation}
for the difference $j$ of the two multiplicities of $\GR(s)$,
with $E$ nowhere zero there.

Use the local power series
\[
 \log B_p(X)-\log Q_p(X)=\sum_{k\ge1}c_{p,k}X^k
\]
with zero constant term, now at all primes. For a power series
$f=\sum_kf_kX^k$ put $\|f\|_r=\sum_k|f_k|r^k$. At
$r=p^{-1/2-u}$ these norms are finite even at $u=0$, by
Lemma~\ref{lem:half} and finite order, and
$\|fg\|_r\le\|f\|_r\|g\|_r$.
By the proof of Proposition~\ref{prop:means}, all inverse roots
divided by $\sqrt p$ tend to zero; for finite order this is immediate.
Hence for all large $p$
\[
 \|B_p-1\|_r\le1/2,\qquad \|Q_p-1\|_r\le1/2 .
\]
Subtract the two logarithm series. Since
$\|f^n-g^n\|_r\le n2^{1-n}\|f-g\|_r$ for $\|f\|_r,\|g\|_r\le1/2$,
\[
 \Big\|\sum_kc_{p,k}X^k\Big\|_r\le2\|B_p-Q_p\|_r
 =2\big(|a_p-b_p|r+|e_p-d_p|r^2\big).
\]
Since $|e_p-d_p|\le2$ and
$\sum_p p^{-1-2u}\le\log\zeta(1+2u)$, we obtain
\begin{equation}\label{eq:lognorm}
 \sum_{p,k}|c_{p,k}|p^{-k(1/2+u)}\ll\log(1/u).
\end{equation}
This gives an analytic logarithm of $E$ in the open half-plane
and proves \eqref{eq:rquot} by continuation. By the functional
equation all zeros and poles of $\mathcal R$ lie on $\Re s=1/2$.

\proofstep{The divisor}
On the Bohr compactification of $\R$ use its characters $\gamma_t$
restricting to $x\mapsto e^{-itx}$ on $\R$. Its dual is $\R$ with
the discrete topology \cite[pp.~190, 192]{Favorov}. For
$0<u<1/2$ sufficiently small put masses
\[
 \frac{c_{p,k}p^{-k(1/2+u)}}{\log(1/u)}
          \quad\text{at the image of } k\log p .
\]
The resulting finite complex measures have uniformly bounded total
variation by \eqref{eq:lognorm}. Choose a measure $\mu$ in the
intersection over $\epsilon>0$ of the weak-star closures for
$0<u<\epsilon$. Such a measure exists by compactness of the closed
ball in the dual of the continuous functions on this compact
Hausdorff group, identified with regular measures
\cite[Thm.~4.6 and Example~4.2, pp.~40, 43]{Remling}.
For every $t\in\R$,
\[
 \int\gamma_t\,d\mu=\lim_{u\downarrow0}
 \frac{\log E(1/2+u+it)}{\log(1/u)}
 =-\operatorname{ord}_{1/2+it}\mathcal R.
\]
Indeed, all other factors in \eqref{eq:rquot} are analytic and
nonzero at the point. If the order is $m$, a local factorization of
$E$ gives $m\log u+O_t(1)$ for the logarithm. Two continuous
branches along this segment differ by a fixed integer multiple of
$2\pi i$. Thus the complex limit exists.

The transform $t\mapsto\int\gamma_t\,d\mu$ has bounded integer values
and hence finite range. For each nonzero value $\nu$ take, by
interpolation, a polynomial equal to $1$ at $\nu$ and to $0$ at the
other values. Evaluate it at $\mu$, with convolution as
multiplication and the point mass at the identity as unit. Since each
$\gamma_t$ is multiplicative, the resulting transform is the
indicator of the level set $\{t:\operatorname{ord}_{1/2+it}\mathcal R=-\nu\}$.
Cohen's idempotent theorem \cite[Thm.~2, p.~190]{Favorov} places
this set in the ring generated by cosets of subgroups of $\R$ with
its discrete topology. By meromorphy it is locally finite in the
usual topology. Rosenthal's theorem \cite[Thm.~3 and (4), p.~190]{Favorov}
therefore gives a finite union of two-sided arithmetic progressions,
up to a finite set.

\proofstep{A direct proof of the last step}
A set obtained from finitely many cosets by unions, intersections
and complements is a finite union of sets
\[
 (b+G)\setminus\bigcup_{i=1}^q (b_i+G_i),
\]
obtained by deciding for each coset whether the points lie in it and
intersecting those cosets which contain them. Take $b$ in such a set
and $0\ne v\in G$. For each $i$ the integers $n$ with
$b+nv\in b_i+G_i$ form the empty set, one integer, or one residue
class not containing $0$. Some integer $1\le n\le(q+1)^{q+1}$ lies
outside all these sets. Indeed, if an excluded class has modulus at
most $q+1$, restrict to multiples of that modulus and express the
other excluded sets in the new variable. This removes that class.
After at most $q$ steps each remaining excluded set contains at most
one of the first $q+1$ positive integers. The bound follows by
multiplying back the moduli.

Thus arbitrarily small nonzero $v\in G$ would contradict local
finiteness at $b$. Hence a nontrivial such $G$ has a least positive
element, since a sequence approaching its positive infimum must
eventually be constant by the gap at zero. Division by this element
shows that $G$ is cyclic. The excluded sets on the resulting lattice
are periodic up to finitely many points, as required.

The intersection of two progressions is empty, a point or another
progression, by intersecting their difference groups.
Inclusion--exclusion expresses the full divisor as
an integer combination of points $z$ and progressions $z+ih\Z$,
$h>0$, on the central line.

\proofstep{Growth of the quotient}
Form $H$ as the product, with these signed multiplicities, of the
functions $s-z$ for points and $1-e^{-a(s-z)}$, $a=2\pi/h$, for
progressions. Then $\mathcal R/H$ extends to an entire nowhere-zero
function. On $\Re s\ge1/2$ we have
\begin{equation}\label{eq:gamdiff}
 \frac{\GR'}{\GR}(s+1)-\frac{\GR'}{\GR}(s)
   =\int_0^\infty \frac{e^{-s x}}{1+e^{-x}}\,dx .
\end{equation}
This follows by subtracting the series for the logarithmic
derivatives as in Section~\ref{sec:completion}. Integrating the
bounded difference along segments from $1$ gives
$\big|\log|\GR(s)/\GR(s+1)|\big|=O(1+|s|)$. Each progression factor
satisfies
\[
 |1-e^{-a(\Re s-1/2)}|\le|1-e^{-a(s-z)}|\le1+e^{a|\Re s-1/2|},
\]
and the lower bound is $\gg\min(1,|\Re s-1/2|)$. The point factors
satisfy logarithmic bounds of the same type.
By \eqref{eq:lognorm}, \eqref{eq:rquot} and the functional equation,
off the line
\[
 \left|\log|\mathcal R(s)/H(s)|\right|\ll
  1+|s|+\log^+(1/|\Re s-1/2|).
\]
The last term has uniformly bounded integral over any unit disk.
The disk mean-value property for the real part of an entire logarithm
therefore gives an $O(1+|s|)$ bound everywhere. The Fourier
coefficients of this real part on the circles $|s|=R$ bound each
Taylor coefficient of degree $n\ge1$ of the logarithm by
$O((1+R)R^{-n})$. Letting $R\to\infty$ gives
$\mathcal R(s)=H(s)e^{As+C}$.

\proofstep{Recovery of the primes}
Compare logarithmic derivatives with \eqref{eq:rquot} on a fixed
line $\Re s=\sigma$ sufficiently far to the right. Both sides are
Laplace transforms of measures on $[0,\infty)$ which are finite
after multiplication by $e^{-\sigma x}$. The contributions are:
\begin{itemize}
\item constants: a measure supported at $0$;
\item a point $z$: the density $e^{zx}\,dx$;
\item the gamma quotient: the density in \eqref{eq:gamdiff};
\item a progression: $a\sum_{n\ge1}e^{naz}\delta_{na}$, by the
geometric series;
\item $E'/E$: the mass $-k(\log p)c_{p,k}$ at $k\log p$.
\end{itemize}
The damped measures have the same atoms. Indeed average either
transform on $\sigma+it$, $-T\le t\le T$, against $e^{itx_0}$.
The resulting sinc kernel is bounded by one and tends pointwise
to the indicator of $x_0$, so dominated convergence applies.

Each $a$ is rationally commensurable with $\log p$ for at most one
prime $p$, since $\log p/\log p'\in\Q$ for $p\ne p'$ would
contradict unique factorization. Thus $c_{p,k}=0$ for all $k$ and
all primes outside a finite set. Hence $B_p=Q_p$ there, and
Proposition~\ref{prop:comparison} completes the comparison.

\proofstep{Counting exceptional primes}
For either trace sequence we have
\begin{equation}\label{eq:eighth}
 \sum_p |b_p|^8 p^{-1-2u}\ll \log(1/u)
\end{equation}
at common good primes. For finite order or bounded traces this
follows from $\sum_pp^{-1-2u}\le\log\zeta(1+2u)$. For the primitive
automorphic system take the unitary cuspidal representation $\pi$ of
Proposition~\ref{prop:four}.

In the dihedral case induction from a unitary Hecke character gives
$|b_p|\le2$. In the tetrahedral and octahedral cases the local
character identities of \cite[pp.~180, 185]{KS} give
$|b_p|^2\in\{0,1,2,4\}$ outside a finite set. See the calculation
in the proof of Theorem~\ref{th:polyhedral} under \emph{The two
nonmonomial cases}, which uses only those identities up to this
point. Thus the bounded trace estimate applies in all three cases.

Otherwise
$\Pi=\operatorname{Sym}^4\pi\otimes\omega_\pi^{-2}$ is cuspidal,
where $\omega_\pi$ is the central character
\cite[proof of Prop.~5.1, pp.~583--585, especially (iii) on p.~584
and the discussion on p.~585]{Wong}. Its central character is
trivial since the symmetric fourth power has determinant
$\omega_\pi^{10}$, so it is unitary and has the normalization of
\cite[\S3.2]{Thorner}. Expanding the symmetric polynomial and using
$\overline b_p=b_p/d_p$, its trace at unramified primes is
\[
 \lambda_p=|b_p|^4-3|b_p|^2+1,\qquad\text{so}\qquad
 |b_p|^8\ll1+|\lambda_p|^2 .
\]
Apply \cite[(3.5), p.~8]{Thorner} to $\Pi$ and its dual. The
absolute values of the coefficients of the logarithmic derivative
include $|\lambda_p|^2\log p$ at such primes. Integrating the bound
$1/\eta+O_\Pi(1)$ from $\eta=2u$ to $1$ yields
\[
 \sum_p |\lambda_p|^2(p^{-1-2u}-p^{-2})\ll_\Pi \log(1/u).
\]
The terms with $p^{-2}$ are summable by the same estimate at
$\eta=1$, proving \eqref{eq:eighth}. A fixed finite set of primes
does not affect this estimate.

For the set $S_*$ of primes with $a_p\ne b_p$, H\"older's
inequality gives
\[
 \sum_{p\in S_*}\frac{|a_p-b_p|}{p^{1/2+u}}
 \le \left(\sum_p\frac{|a_p-b_p|^8}{p^{1+2u}}\right)^{1/8}
      \left(\sum_{p\in S_*}p^{-3/7-6u/7}\right)^{7/8}.
\]
The first factor is $O(\log(1/u)^{1/8})$ by \eqref{eq:eighth} and
$|a_p-b_p|^8\le2^7(|a_p|^8+|b_p|^8)$.
The second sum is $O(\log(1/u))$ by the counting hypothesis:
group the primes into $2^n\le p<2^{n+1}$ and use
$\sum_{n\ge1}2^{-6nu/7}/n=-\log(1-2^{-6u/7})$. This proves
\eqref{eq:sparsedis}.
\end{proof}

\begin{lem}\label{lem:r4_omitted}
Let $S'$ be a set of primes with $\#\{p\in S':p\le X\}=O(X^{1/8})$,
as for the omitted primes of Section~\ref{sec:missing}. Then for
every $\epsilon>0$
\[
 \sum_{\substack{p\in S'\\ X\le p<2X}}|b_p|
 =O_\epsilon\big(X^{1/4+\epsilon+3/32}\big),
\]
and hence $\sum_{p\in S'}|b_p|p^{-1/2}<\infty$.
\end{lem}
\begin{proof}
By the first bound of Proposition~\ref{prop:four},
$\sum_{X\le p<2X}|b_p|^4\ll_\epsilon X^{1+4\epsilon}$, the finitely
many primes of $S$ being irrelevant. H\"older's inequality gives
\[
 \sum_{\substack{p\in S'\\ X\le p<2X}}|b_p|
 \le\Big(\sum_{X\le p<2X}|b_p|^4\Big)^{1/4}
    \big(\#\{p\in S':p<2X\}\big)^{3/4}
 \ll_\epsilon X^{1/4+\epsilon}X^{3/32}.
\]
Since $1/4+3/32<1/2$, summing over $X=2^n$ gives the convergence.
\end{proof}

A common coefficient field alone does not give a comparison
representation.

\section{When a compact parameter has finite image}\label{sec:compact}
\sectionopening{In this section, we show that a compact parameter $r:H\to U(2)$ with dense Frobenius classes, compatible finite quotients and traces of bounded height has finite image, so that the matching hypothesis of Theorem~\ref{th:reduction} holds (Proposition~\ref{prop:compact}); Lemma~\ref{lem:r4_profinite} treats a subgroup of trace two and profinite quotients. In Subsection~\ref{sec:r4_atom} the height bound is replaced by a nonzero atom of the trace distribution (Lemma~\ref{lem:atom} and Proposition~\ref{prop:atommatch}, with the sufficient conditions of Lemmas~\ref{lem:r4_height} and~\ref{lem:r4_denominators}), using the comparison of Section~\ref{sec:sparse}. In Subsection~\ref{sec:r4_sign} we exclude the twist and the second alternative of Theorem~\ref{th:cor} by a recurrence condition and a geometric condition (Lemmas~\ref{lem:r4_frequent} and~\ref{lem:r4_twist}, Proposition~\ref{prop:geom}). Lemma~\ref{lem:atom} is used in Section~\ref{sec:projatom}.}

\begin{prop}\label{prop:compact}
Suppose a primitive system over $\Q$ admits a compact group $H$, a
continuous homomorphism $r:H\to U(2)$ and elements $x_p\in H$ for
almost all primes such that
\[
 \det(1-Xr(x_p))=Q_p(X).
\]
Assume their conjugacy classes together are dense in $H$, and for each
finite continuous quotient of $H$ there is a finite Galois extension
of $\Q$ with a homomorphism from its Galois group to that quotient
carrying arithmetic Frobenius to the image class of $x_p$ for almost
all $p$. If the traces at these $x_p$ are algebraic integers of uniformly
bounded degree with every conjugate uniformly bounded in absolute value,
then Theorem~\ref{th:reduction}'s matching hypothesis holds.
\end{prop}
\begin{proof}
For degree at most $d$ and bound $C\ge1$, the coefficients of the monic
minimal polynomials are integers bounded by $(1+C)^d$, by expanding in
the roots. Thus there are only finitely many trace values. By
continuity and density the same finite set contains $\tr r(H)$.

For a unitary matrix $U$,
\[
 \tr\big((I-U)^*(I-U)\big)=4-2\Re\tr U .
\]
Hence $\{g\in H:\tr r(g)=2\}=\ker r$, and this set is open, being
the inverse image of the isolated value $2$. Finitely many open
cosets of $\ker r$ cover the compact group $H$, so $r(H)$ is finite.
The finite quotient assumption applied to $r(H)$ gives the required
representation.
\end{proof}

The trace argument also gives the following simplification.

\begin{lem}\label{lem:r4_profinite}
Let $r:H\to U(2)$ be a continuous homomorphism of a compact group.
If $J\subset H$ and $\tr r(j)=2$ for every $j\in J$, then the closed
normal subgroup $N$ generated by $J$ lies in $\ker r$. If moreover
$H/N$ is profinite, then $r(H)$ is finite, without any assumption on
the traces.
\end{lem}
\begin{proof}
By the identity in the proof of Proposition~\ref{prop:compact},
$J\subset\ker r$, and $\ker r$ is a closed normal subgroup. Thus $r$
factors through $H/N$. Every neighborhood of the identity in a
profinite group contains an open subgroup. Choose one mapping into
$\{U:\|U-I\|_{\rm op}<1\}$. This set contains no nontrivial subgroup
of $U(2)$. Indeed, for an eigenvalue $e^{it}\ne1$, $0<|t|\le\pi$,
some positive multiple $k|t|$ lies in $[\pi/3,4\pi/3]$, and then
$|e^{ikt}-1|\ge1$. Hence the open subgroup lies in the kernel of the
map induced on $H/N$. This kernel is open, hence of finite index in
the compact group $H/N$, and $r(H)$ is finite.
\end{proof}

Inferring profinite descent from finite image and then using that
descent to prove finite image would be circular.

\subsection{A nonzero atom in the trace distribution}\label{sec:r4_atom}
\sectionopening{In this subsection, we show that a compact unitary representation whose trace takes a fixed nonzero value with positive probability has finite image (Lemma~\ref{lem:atom}), and deduce the conclusion of Theorem~\ref{th:reduction} from agreement outside a sparse set, the moments of the trace and a positive weight of nonzero traces of bounded height (Proposition~\ref{prop:atommatch}). Lemmas~\ref{lem:r4_height} and~\ref{lem:r4_denominators} give two sufficient conditions for the height assumption, and the end of the subsection explains how the identities of Section~\ref{sec:spectral} give the moment assumption.}

The following rank-two observation allows weaker arithmetic
hypotheses when the elements $x_p$ have the expected distribution.
The value zero has to be treated separately, since an infinite
compact group of unitary matrices can have an entire component of
trace zero. For example, take all diagonal matrices
$\diag(z,\bar z)$, $|z|=1$, together with their products by
$\m0{1}{1}0$.

\begin{lem}\label{lem:atom}
Let $r:H\to U(2)$ be a continuous representation of a compact group
with normalized invariant probability measure. If the trace takes
some fixed nonzero value on a set of positive measure, $r(H)$
is finite.
\end{lem}
\begin{proof}
Write $F=\tr r$, $A=\{g:F(g)=c\}$ with $c\ne0$, and let
$\delta>0$ be its measure. The functions
\[
 P_m(F(g))=\big(1-|F(g)-c|^2/16\big)^m
\]
take values in $[0,1]$ and decrease to $\mathbf1_A$. Choose $m$
with $\int_{H\setminus A}P_m(F)<\delta/4$.
By continuity and compactness, for all $h$ sufficiently near the
identity,
\[
 P_m(F(gh^j))>1/2\qquad(g\in A,\ j=1,2).
\]
By right invariance the sets $\{g\in A:gh^j\notin A\}$ have measure
less than $\delta/2$ each. Hence some $g$ gives $g,gh,gh^2\in A$.

Set $U=r(g)$ and $V=r(h)$. The characteristic identity
$V^2=(\tr V)V-(\det V)I$ gives
\[
 c=\tr(UV^2)=(\tr V)c-(\det V)c .
\]
Since $c\ne0$, the matrix $V$ has eigenvalue one. If $V\ne I$, use
an orthonormal eigenbasis in which $V=\diag(1,z)$ with $z\ne1$.
Then $\tr(UV)=\tr U$ forces $U_{22}=0$. Since $U$ is unitary,
\[
 |U_{21}|^2+|U_{22}|^2=1,\qquad |U_{11}|^2+|U_{21}|^2=1,
\]
so $U_{11}=0$, contrary to $\tr U=c$. Thus a neighborhood of the
identity lies in $\ker r$. Since $H$ is compact, $\ker r$ has
finite index.
\end{proof}

For a complex number $z$ define $H_*(z)$ to be the maximum of its
degree and the absolute values of the integer coefficients of its
primitive irreducible polynomial with positive leading term. Set
$H_*(z)=\infty$ for transcendental $z$. Counting polynomials shows
that $\{z:H_*(z)\le B\}$ is finite for every $B$.

\begin{prop}\label{prop:atommatch}
Let $H,r$ satisfy the group assumptions of Lemma~\ref{lem:atom}
and suppose elements $x_p\in H$ are given at all sufficiently large
primes with the finite quotient property of
Proposition~\ref{prop:compact}. Put $F=\tr r$, $a_p=F(x_p)$.
Assume
\begin{enumerate}
\item $\#\{p\le X:a_p\ne b_p\}=O(X^{3/7}/\log X)$,
\item for each polynomial $P(z,\bar z)$ we have
$W_{X,1}(P(a,\bar a))\to\int_H P(F,\bar F)$,
\item for some fixed $B$,
$\limsup_{X\to\infty}W_{X,1}(\mathbf1_{0<|b_p|,\ H_*(b_p)\le B})>0$.
\end{enumerate}
Then the entire conclusion of Theorem~\ref{th:reduction} about
finite Galois matching and cyclotomic eigenvalues holds.
\end{prop}
\begin{proof}
Each prime has weight at most $(X+1)e^{-X}$ in $W_{X,1}$, so by the
first condition the primes with $a_p\ne b_p$ have total weight
$O(e^{-4X/7})$ there. Since $\{z:H_*(z)\le B\}$ is finite, the first
and third conditions give a value $c\ne0$ and an unbounded sequence of $X$
along which $W_{X,1}(\mathbf1_{a_p=c})$ is bounded below by a fixed
positive number. Each $P_m$ from the proof of Lemma~\ref{lem:atom}
majorizes this indicator, so by the second condition its integral
has the same lower bound. Dominated convergence as $m\to\infty$
gives a nonzero atom, and Lemma~\ref{lem:atom} applies.

Use the finite quotient $r(H)$ to obtain a Galois representation
with these traces outside a finite set.
Proposition~\ref{prop:sparse} gives the matching, without a
determinant assumption on the elements $x_p$. The oldform conclusion
now follows as before.
\end{proof}

\begin{lem}\label{lem:r4_height}
In Proposition~\ref{prop:atommatch} assume the first condition, and
suppose there are $C\ge0$ and an unbounded sequence of $X$ along which
\[
 W_{X,1}\big(\min\{X,\ \log(2+H_*(b_p))\}\big)\le C .
\]
Then the third condition holds with $B=e^{16(C+1)}$.
\end{lem}
\begin{proof}
For every $X$ the primes with $a_p\ne b_p$ contribute
$O(e^{(-4/7+7/32)X})$ to $W_{X,1}(|b|^2)$ by
Proposition~\ref{prop:four}. At the other primes
$|b_p|=|a_p|\le2$, so $|b_p|^2\le4\cdot\mathbf1_{b_p\ne0}$, and
\eqref{eq:means} gives
\[
 W_{X,1}(\mathbf1_{b_p\ne0})\ge1/4-o(1).
\]
For $X>16(C+1)$ along the given sequence, Chebyshev's inequality
bounds the weight of the primes with $\log(2+H_*(b_p))>16(C+1)$ by
$C/(16(C+1))<1/16$. The other primes satisfy $H_*(b_p)\le B$. Hence
$W_{X,1}(\mathbf1_{0<|b_p|,\ H_*(b_p)\le B})\ge3/16-o(1)$ along the
sequence.
\end{proof}

\begin{lem}\label{lem:r4_denominators}
Suppose the $b_p$ lie in a common number field of degree $d$, and
there are $R\ge1$ and a set $\mathcal S$ of primes with
$\limsup_{X\to\infty}W_{X,1}(\mathbf1_{p\in\mathcal S,\ b_p\ne0})>0$
such that for each $p\in\mathcal S$ there is a positive integer
$D_p\le R$ with $D_pb_p$ integral and $|\sigma b_p|\le R$ for every
conjugate $\sigma b_p$. Then the third condition of
Proposition~\ref{prop:atommatch} holds with $B=(R(1+R))^d$.
\end{lem}
\begin{proof}
Let $k\le d$ be the number of distinct conjugates of $b_p$. The
polynomial
\[
 \prod_{\sigma}\big(D_pX-D_p\sigma b_p\big)
 =D_p^k\prod_\sigma(X-\sigma b_p),
\]
the product over the distinct conjugates, has integer coefficients,
since its coefficient of $X^i$ is $D_p^i$ times an elementary
symmetric function of the algebraic integers $D_p\sigma b_p$. Its
coefficients are bounded by $D_p^k(1+R)^k\le(R(1+R))^d$. Removing
its content only decreases them, and $k\le d\le(R(1+R))^d$. Hence
$H_*(b_p)\le B$ for $p\in\mathcal S$.
\end{proof}

Neither bound follows from a common field alone.

The second condition of Proposition~\ref{prop:atommatch} follows from
the identities with positive lengths of Section~\ref{sec:spectral}
alone, for all the functions $g=F^i\bar F^j$, $i,j\ge0$, extended
trivially on $\R$, with $m_g=\int_Hg$ and the same summability of
real frequencies. Here require $A_g(\log p)=g(x_p)$ outside a
finite set depending on $g$, and $|A_g(x)|\le2^{i+j}$ everywhere.
As for the second moment in Subsection~\ref{sec:booker}, $-D_g'(s)$
has at most a simple pole at one, of residue $m_g$, on the line
$\Re s=1$. The terms of $D_g$ with $j\ge2$ are regular there. The
measure given by the terms with $j=1$ has variation on an interval of length $l$ bounded by
$2^{i+j}W_{X,l}(1)$. So the complex case of Lemma~\ref{lem:taub}
gives the limit for each monomial, and linear combinations give it
for polynomials. This uses a family of spectral identities beyond
the finitely many types in Theorem~\ref{th:spectral}.

\subsection{How to exclude the negative sign before finite descent}\label{sec:r4_sign}
\sectionopening{In this subsection, we give a sufficient condition for the first alternative of Theorem~\ref{th:cor} which, unlike Proposition~\ref{prop:booker}, uses no Galois representation. A recurrence condition on the elements $x_p$ (Lemma~\ref{lem:r4_frequent}) makes the frequency $\tau$ of Theorem~\ref{th:cor} vanish (Lemma~\ref{lem:r4_twist}), and a geometric condition on an orthogonal representation of $H$ excludes the second alternative (Proposition~\ref{prop:geom}). Together with Proposition~\ref{prop:atommatch} this gives a conditional criterion for the algebraicity of all Hecke eigenvalues.}

The geometric assumptions below, at the two ends of an inequality
between inner products, are not established for a general system.

Use a compact group $H$, a continuous representation $r:H\to U(2)$ and elements
$x_p\in H$ as before, but initially require no agreement with $h$.
Take $u_p,v_p$ to be the eigenvalues of $r(x_p)$ and put $a_p=u_p+v_p$.
We call a set $T$ of primes \emph{frequent} if there is $c>0$ such
that for every $0<l\le1/4$,
\[
 \liminf_{X\to\infty}W_{X,l}(\mathbf1_T)\ge cl.
\]
Assume the primes with
$x_p\in O$ are frequent for every identity neighborhood $O$ in $H$.

\begin{lem}\label{lem:r4_frequent}
Let $H$ be a compact matrix group with normalized Haar measure, and
suppose $W_{X,l}(P(x_p))\to l\int_H P$ for all continuous $P$ and
$0<l\le1/4$. Then for every neighborhood $O$ of the identity the set
$\{p:x_p\in O\}$ is frequent.
\end{lem}
\begin{proof}
For $C$ large the function $P(g)=\max(0,1-C\|g-I\|)$ is supported in
$O$, so $0\le P\le\mathbf1_O$ and
$\liminf_XW_{X,l}(\mathbf1_{x_p\in O})\ge l\int_HP$. Here
$\int_HP>0$, since $P>0$ on a nonempty open set, which has positive
Haar measure because finitely many of its translates cover $H$.
\end{proof}

\begin{lem}\label{lem:r4_twist}
Assume that the primes with $x_p\in O$ are frequent for every
neighborhood $O$ of the identity. Let $\tau\in\R$, and suppose that
either $a_pp^{-i\tau}=b_p$ for almost all $p$, or
$W_{X,l}(|b_p+a_pp^{-i\tau}|^2)\to0$ for every $l>0$. Then $\tau=0$.
\end{lem}
\begin{proof}
No finite order of $u_pv_p$ is needed. We have $b_p=d_p\bar b_p$,
where $d_p$ ranges over a finite set $\Delta$ of complex numbers of
modulus one. Suppose $\tau\ne0$. Choose a closed arc of the unit
circle of positive length at distance at least $\kappa>0$ from
$\Delta$. Fix $0<l\le1/4$ with $2|\tau|l$ less than the length of
that arc. There are arbitrarily late intervals $[X,X+l)$ on which
$e^{-2i\tau x}$ lies on the arc.

For $\ell_p$ in such an interval and $z=\pm2p^{-i\tau}$, using
$|d_p|=1$,
\[
 2|z-b_p|\ \ge\ |z-d_p\bar z|
      =2|p^{-2i\tau}-d_p|\ge2\kappa.
\]
Let $O$ be a neighborhood of the identity on which
$|\tr r-2|<\kappa/2$. For $x_p\in O$ we get
\[
 |b_p\mp a_pp^{-i\tau}|\ge|b_p\mp2p^{-i\tau}|-|a_p-2|
 >\kappa/2
\]
for both signs. By frequency these primes have positive lower
limiting weight in those intervals. This contradicts both
alternatives.
\end{proof}

\paragraph{A test using the second prime powers.}
Under the frequency assumption above there is also an analytic way
to exclude the negative sign. Assume the hypotheses of
Theorem~\ref{th:cor}. Write $A(s)$ for the auxiliary self-product of
Proposition~\ref{prop:r2_pole}(2). Suppose $A$ is meromorphic near
$1$ with at most a simple pole there, and that
\[
             A(s)L(s)\overline{L(\bar s)}
\]
continues holomorphically along the real interval $[1/2,1)$.
Then $a_p=b_p$ for almost all $p$. No continuation down to $1/4$
and no determinant continuation is needed.

Indeed Lemma~\ref{lem:r4_twist} gives $\tau=0$. In the negative
alternative $L$ has a zero at $1$ by the pole-order calculation in
Theorem~\ref{th:cor}. Multiplying the displayed product by $D^S(s)$
therefore gives a function holomorphic also at $1$, by
Lemma~\ref{lem:self}. Its Dirichlet coefficients are nonnegative:
the coefficient of $p^{-js}$ in its Euler logarithm is
$|\alpha_p^j+\beta_p^j+u_p^j+v_p^j|^2/j$.
The series must converge at $1/2$. Indeed, if its real abscissa of
convergence were $\sigma_0\ge1/2$, expand at a real point just to
the right of $\sigma_0$ in powers of the displacement to the left.
Holomorphy at $\sigma_0$ gives a disk about that point reaching
strictly past $\sigma_0$. Termwise differentiation and summation
of nonnegative terms there give convergence past $\sigma_0$.

On a fixed identity neighborhood we have $|a_p-2|<1/10$ whenever
$x_p$ belongs to it. Discard primes with $|a_p+b_p|\ge1/10$.
By the negative alternative these contribute $o(1)$ in $W_{X,1/4}$, so
the remaining primes in the neighborhood have weight bounded below
by a positive constant in every sufficiently late such interval.
There $|b_p+2|<1/5$, whence
\[
 |a_p^2+b_p^2-2e_p-2d_p|
 \ge 8-(4.1)(0.1)-(4.2)(0.2)-4>2.
\]
This is the absolute power sum at $j=2$. The coefficient at $p^2$
is thus at least two. The sum of $1/p$ over these primes diverges,
since the interval starting at $X=k/4$ contributes at least a fixed
positive multiple of $1/(k+1)$. This contradicts convergence at
$1/2$. The positive alternative now gives the assertion.

\paragraph{Allowing a simple pole at the endpoint.}
Retain the preceding hypotheses, but require holomorphic continuation
only along $(1/2,1)$. Suppose also that the projective image of $r$
is infinite and that \eqref{eq:projlaw} holds for $Y(x)=|\tr r(x)|^2$.
Set
\[
 B(s)=D^S(s)A(s)L(s)\overline{L(\bar s)}.
\]
The conclusion still holds if $B(1/2+u)=O(u^{-1})$ as $u\downarrow0$.
In particular a simple pole is harmless here.

To prove this, suppose the negative alternative holds. The argument
above gives convergence of the nonnegative series for $B$ to the
right of $1/2$. For real $s>1/2$ its logarithm is the sum of the
nonnegative Euler logarithms there. Indeed, truncating to finitely
many primes and finitely many powers before exponentiating gives
series increasing coefficientwise to the series for $B$.
In particular, writing $Y_p=Y(x_p)$ and
$J_p=|a_p^2+b_p^2-2e_p-2d_p|^2/2$, we have
\[
                 \log B(1/2+u)\ge\sum_{p\notin S}J_p p^{-1-2u}.
\]

Write $\mathbb E$ for Haar expectation and $q=\Pr(Y>0)$.
We have $\mathbb E Y=1$ by Theorem~\ref{th:cor} and
\eqref{eq:projlaw}. The circle argument in the proof of
Proposition~\ref{prop:c27}, with trivial finite quotient, gives
$Y$ the law of $4a^2\cos^2 t$, where $a$ is the modulus of the
first diagonal entry in the basis there and $t$ is independent and
uniform modulo $2\pi$. Thus $\Pr(a>0)=q$, $2\mathbb E a^2=1$ and
$\mathbb E Y^2=6\mathbb E a^4$. Cauchy--Schwarz gives
\[
 \mathbb E[(Y-2)^2\mathbf1_{Y>0}]
 =6\mathbb E a^4-4+4q
 \ge \frac{3}{2q}-4+4q\ge 2\sqrt6-4.
\]

On $Y_p\ge\eta>0$ and $|a_p+b_p|\le\epsilon<\sqrt\eta/2$,
the identities $e_p=a_p/\bar a_p$ and $d_p=b_p/\bar b_p$ give
$|e_p-d_p|\le2\epsilon/\sqrt\eta$. Since $a_p^2=e_pY_p$,
we obtain $J_p=2(Y_p-2)^2+O_\eta(\epsilon)$.
The discarded primes with $|a_p+b_p|>\epsilon$ have weight $o(1)$
in unit intervals. Multiply the lower bound by a continuous cutoff
between zero and one, zero below $\eta$ and one above $2\eta$.
Apply \eqref{eq:projlaw} by uniform polynomial approximation on
$[0,4]$, then let $\epsilon$ and $\eta$ tend to zero in that order.
This gives $\liminf_X W_{X,1}(J)\ge4\sqrt6-8>1$.

Choose $1<c<4\sqrt6-8$. Each sufficiently late unit interval starting
at an integer $k$ contributes at least $c e^{-2u(k+1)}/(k+1)$ to
the sum bounding $\log B$ from below. Summation gives
$\log B(1/2+u)\ge c\log(1/u)-O(1)$ by the power series of
$-\log(1-e^{-2u})$. This contradicts the asserted endpoint bound.
The argument still needs continuation on the open interval.
Continuation across the line $\Re s=1$ alone does not give it.

\paragraph{The geometric condition.} Let $\mathcal V$ be a real Hilbert
space, $\gamma$ an orthogonal action of $H$ on $\mathcal V$ with
$g\mapsto\gamma(g)X$ continuous for each $X$, and let
$v:\R\to\mathcal V$ be nonzero at some point. Take the
directions $\nu$ to be
\[
 \nu=0,\qquad
 \nu=v(0)\ \text{ if }\
 \langle v(0),v(t)\rangle\ge0\ \text{ for every }t\in\R.
\]
For every such $\nu$, every neighborhood $O$ of the identity
and every frequent set
\begin{equation}\label{eq:return}
 T\subset\{p:x_p\in O,\ |b_p|\le3\},
\end{equation}
require the following for $t_1,t_2$ with $|t_1-t_2|\le1/8$,
allowing $t_1=t_2$. There is a real Hilbert space $W$,
a linear isometry $J:\mathcal V\to W$ and a single vector $D\in W$
of norm at most one with $\langle J\nu,D\rangle\ge0$. For $i=1,2$
there are linear isometries $E_i:W\to W_i$ into real Hilbert spaces,
vectors $\eta_i\in W_i$ of norm at most one and $g_i\in O$ such that
\begin{equation}\label{eq:inner}
 \langle E_iD,\eta_i\rangle=\tfrac12 c_i,\qquad
 \langle E_i J\gamma(g_i)X,\eta_i\rangle
       =\langle X,v(t_i)\rangle\quad(X\in\mathcal V).
\end{equation}
Here each $c_i$ must be a limit of $\Re b_p$ along a sequence
of primes in $T$ tending to infinity, with possibly different
sequences for $i=1,2$. The sequences of primes may depend on
$t_1,t_2$. The common vector $D$ and its inequality in the direction
$\nu$ are essential.

\begin{prop}\label{prop:geom}
Under this geometric condition and the recurrence just stated,
\eqref{eq:cor} and \eqref{eq:reflection} imply
$\{u_p,v_p\}=\{\alpha_p,\beta_p\}$ for almost all $p$.
\end{prop}
\begin{proof}
\proofstep{Reduction}
By Theorem~\ref{th:cor} and Lemma~\ref{lem:r4_twist}, the frequency
$\tau$ of Theorem~\ref{th:cor} is zero, and it remains to rule out
$W_{X,l}(|b_p+a_p|^2)\to0$ for every $l>0$. Suppose this holds.
Given any $O$ and $0<\epsilon<1$, shrink $O$ to a
neighborhood with $|\tr r-2|<\epsilon^2/2$. The primes in this
smaller neighborhood with $|b_p+a_p|>\epsilon^2/2$ have weight
at most $4\epsilon^{-4}W_{X,l}(|b_p+a_p|^2)$, tending to zero for
each $l$. The remaining set is frequent with the same lower bound
and satisfies $|b_p+2|\le\epsilon^2$, hence \eqref{eq:return}.
In particular every possible $c_i$ is at most $-2+\epsilon^2$.

\proofstep{The inequality}
Fix $X\in\mathcal V$ and shrink $O$ further at the outset so that
$\|\gamma(g)X-X\|<\epsilon$ throughout $O$.
Equation \eqref{eq:inner} gives
$\|E_iD+\eta_i\|^2\le2+2(-1+\epsilon^2/2)=\epsilon^2$.
By Cauchy--Schwarz, using the isometries,
\[
 |\langle X,v(t_i)\rangle+\langle JX,D\rangle|
 \le \epsilon(1+\|X\|).
\]

\proofstep{The two directions}
First take $\nu=0$. Subtract the expressions inside the two
absolute values for $i=1,2$ and apply the triangle inequality; the
common term $\langle JX,D\rangle$ cancels.
Letting $\epsilon$ decrease to zero gives $v(t_1)=v(t_2)$ since
$X$ was arbitrary. Subdividing any interval proves that $v$ is
constant, so $v(0)\ne0$ and the second choice of $\nu$ is allowed.
Now take $\nu=X=v(0)$ and $t_1=t_2=0$. The left side is at least
$\|v(0)\|^2$ by the sign condition on $D$. This is impossible for
small $\epsilon$.
\end{proof}

Consequently, if in addition the moment, finite quotient and
positive weight height conditions of Proposition~\ref{prop:atommatch}
hold, that proposition applies with a finite exceptional set.
This deduces the algebraicity of all Hecke eigenvalues from the
correlation, conditional on constructing the data above.
The Hilbert space argument by itself does not construct the
isometries, the nonzero vector $v(0)$, or the simultaneous
equations \eqref{eq:inner}.
\section{An arithmetic criterion using one frequency}\label{sec:purity}
\sectionopening{In this section, we study an arithmetic hypothesis with one fixed modulus $B$ on the real traces $A_{p,j}$, Hypothesis~\ref{hyp:scalar}, and show that it places all $A_{p,j}$ in one number field with denominators of exponential size and an archimedean comparison \eqref{eq:archmatch} (Proposition~\ref{prop:scalar}, Subsection~\ref{sec:r4_field}). Bounds on occasional intervals (Proposition~\ref{prop:occasional} and Lemmas~\ref{lem:r4_den} and~\ref{lem:r4_average}, Subsection~\ref{sec:r4_occasional}) or a condition at one small modulus at a time (Proposition~\ref{prop:smallmod}, Subsection~\ref{sec:r4_smallmod}) then give units, and Hypothesis~\ref{hyp:persist} on translated terms gives modulus one at every embedding (Lemmas~\ref{lem:r4_translate} and~\ref{lem:three}, Proposition~\ref{prop:pure}, Subsection~\ref{sec:r4_arch}).\par
Subsection~\ref{sec:r4_example} gives elements of $\mathrm{SU}(2)$ satisfying Hypothesis~\ref{hyp:scalar} and Hypotheses~\ref{hyp:one}--\ref{hyp:power}, but not Hypothesis~\ref{hyp:persist}, with infinite image (Proposition~\ref{prop:counter} and Corollary~\ref{cor:counter}). These results are used in Sections~\ref{sec:residual}, \ref{sec:onescale}, \ref{sec:phase}, \ref{sec:cubic} and~\ref{sec:null}.}

In this section we allow all primitive systems, whether or not a
compact realization has been found. We work on a fixed cofinite
set $\mathcal P$ of good primes. Write $\mu(q)=\ell_q/q$,
$\ell_q=\log q$, let $m$ be a positive multiple of the orders of the
$d_p$, and form the real traces
\[
 A_{p,j}=2\Re t_{p,j},\qquad A_p=A_{p,1},\qquad
 \mathcal U_p=\{\alpha_p,\beta_p,\alpha_p^{-1},\beta_p^{-1}\}
\]
with multiplicities. Since $\bar t_{p,j}=d_p^{-j}t_{p,j}$,
$A_{p,j}$ is the sum of the $j$th powers of the members of
$\mathcal U_p$.

By a compact realization in this section we mean that
$\det(1-Xr(x_p))=Q_p(X)$ at the primes used. Then
$F=\tr(r\oplus\bar r)$ satisfies $A_{p,j}=F(x_p^j)$. Passing to the
real trace may annihilate the first coefficient: if $d_p=-1$,
then $\bar t_{p,1}=-t_{p,1}$ and $A_p=0$. The powers
\begin{equation}\label{eq:multm}
 A_{p,mj}=2(\alpha_p^{mj}+\alpha_p^{-mj})
\end{equation}
avoid this difficulty in the proofs below.

For a real number $v$ put $\|v\|_{\Z}=\min_{a\in\Z}|v-a|$.
Consider the following estimate, with a single fixed modulus.
\begin{hyp}\label{hyp:scalar}
There are an integer $B\ge4$, a real $C\ge2$ and a bound $p_0$
such that for every $p\in\mathcal P$, $p>p_0$, every $j\ge1$
and every real $s$ with
$\|s A_{p,j}-1/B\|_{\Z}<B^{-4}$,
\begin{equation}\label{eq:scalar}
 \sum_{\substack{q\in\mathcal P,\ 1/2\le j\ell_p-\ell_q\le C\\
                  \|s A_q\|_{\Z}\ge B^{-4}}}\mu(q)\ge 1/C .
\end{equation}
\end{hyp}

For $p>p_0$ and $j\ge1$ write
\[
 \mathcal Q(p,j)=\{q\in\mathcal P:\ 1/2\le j\ell_p-\ell_q\le C\}
\]
for the set of primes in \eqref{eq:scalar}.

Unlike in Section~\ref{sec:samplecriterion}, here the modulus is
fixed, the estimate applies to every power at each large prime, and
the conclusion has positive logarithmic weight.
We do not deduce this estimate from the three earlier hypotheses.

For example, a possible analytic application would use the $B$
multiples $0,s,\ldots,(B-1)s$ and the rounded values of $B$ times the
argument modulo $B$. At $A_{p,j}$ these values are respectively
$0,1,\ldots,B-1$, and at each $A_q$ with $\|sA_q\|_{\Z}<B^{-4}$
they are all zero. Indeed the errors from these residues modulo $B$
are at most $B(B-1)B^{-4}<1/2$. The additional difficulty is to
obtain the lower bound \eqref{eq:scalar} uniformly. In particular,
deducing \eqref{eq:scalar} from the assumption that all the values
lie in a number field would not by itself prove the common field
assertion below.

\subsection{From the scalar estimate to a field and denominators}\label{sec:r4_field}
\sectionopening{In this subsection, we show that Hypothesis~\ref{hyp:scalar} places all $A_{p,j}$, $p>p_0$, in one real number field $E$, with the denominator bound \eqref{eq:stationary}, integrality of $\mathcal U_p$ outside $DB_0$, and the archimedean comparison \eqref{eq:archmatch} (Proposition~\ref{prop:scalar}). The key step is the lattice statement \eqref{eq:order}. These results are used in the rest of this section and in Section~\ref{sec:onescale}.}

\begin{prop}\label{prop:scalar}
Assume Hypothesis~\ref{hyp:scalar}. The $A_{p,j}$ for $p>p_0$
belong to a single number field $E\subset\R$. There exist integers
$D,B_0\ge1$ such that
\begin{equation}\label{eq:stationary}
 D B_0^{\lceil2j\ell_p\rceil} A_{p,j}\in\mathcal O_E
 \qquad(p>p_0,\ j\ge1).
\end{equation}
For $p>p_0$ all four members of $\mathcal U_p$ are algebraic of degree at most
$4[E:\Q]$. They and their inverses are integral outside the primes
dividing $DB_0$. For each embedding $\sigma:E\to\C$ and all large $p$,
uniformly in $j\ge1$ with $A_{p,j}\ne0$, one has
\begin{equation}\label{eq:archmatch}
 \sum_{\substack{q\in\mathcal P,\ 1/2\le j\ell_p-\ell_q\le C\\
       |\sigma A_q|\ge B^{-3}|\sigma A_{p,j}|}}\mu(q)\ge 1/C .
\end{equation}
In particular $|\sigma A_p|\ll p^{6\log B}$.
\end{prop}
\begin{proof}
\proofstep{Rational-linear functions}
First, in \eqref{eq:scalar} one may replace $x\mapsto sx$, on the
finitely many arguments involved, by any rational-linear function
$\lambda$ on their rational span. Indeed choose a rational basis and
divide all basis elements by a common integer, so that the arguments
are integer combinations of the resulting $w_i$. The vectors
$(s w_i)_i$, $s\in\R$, are dense modulo one: for each nonzero
integer vector $h$, direct integration gives
$T^{-1}\int_0^T\ee(s h\cdot w)\,ds\to0$ as $T\to\infty$. This gives the product integral as the limit for a
product of trigonometric polynomials.

Products of nonnegative continuous triangular functions supported in
a prescribed open box give the same limit by uniform approximation,
using convolution with the kernels $K_l$ of Lemma~\ref{lem:boxes}.
Indeed their mass is one and their integral outside any fixed
neighborhood of zero tends to zero by the stated tail estimate. The
product integral is positive when each triangle has positive area.
Thus $(\lambda(w_i))_i$ can be approximated modulo one arbitrarily
closely by $(sw_i)_i$. The strict inequality
$\|\lambda(A_{p,j})-1/B\|_\Z<B^{-4}$ and the strict inequalities
$\|\lambda(A_q)\|_\Z<B^{-4}$ persist under this approximation, which
proves the assertion.

\proofstep{The lattice statement}
Let $x=A_{p,j}$, and let $\mathcal Q'$ be obtained from
$\mathcal Q(p,j)$ by deleting primes of total weight strictly less
than $1/C$. Let $L$ be the integer span of the $A_q$,
$q\in\mathcal Q'$. We claim
\begin{equation}\label{eq:order}
 B_0 x\in L,\qquad B_0=\operatorname{lcm}(1,2,\ldots,B^4).
\end{equation}
Extend any rational-linear function used below to the deleted
arguments by completing a rational basis. If $x$ lies outside
the rational span of $L$, take $\lambda(x)=1/B$ and
$\lambda(L)=0$, contradicting the rational-linear form of
\eqref{eq:scalar}.

Otherwise take an integer basis of $L$. Such a basis exists by
clearing denominators of the generators in a rational basis and using
that subgroups of $\Z^d$ are free. For the latter, project onto the
first coordinate, lift a generator of its image if it is nonzero,
and use induction on the kernel. Let $h$ be the order of $x$ modulo
$L$. The coordinates of $hx$ together with $h$ have greatest common
divisor one. By B\'ezout one can choose $\lambda$ integral on $L$
with $\lambda(x)$ any multiple of $1/h$ modulo one. If $h>B^4$, the
multiple nearest to $1/B$ contradicts the rational-linear form of
\eqref{eq:scalar}. This proves
\eqref{eq:order}, including the case $x=0$.

\proofstep{The field $E$}
Let $L_0$ be the integer span of the $A_q$ for $q\le p_0$ in
$\mathcal P$. Applying \eqref{eq:order} with $\mathcal Q'=\mathcal Q(p,j)$
and induction on $\lceil2j\ell_p\rceil$ gives
\[
 B_0^{\lceil2j\ell_p\rceil} A_{p,j}\in L_0 .
\]
Indeed each $q\in\mathcal Q(p,j)$ has $\lceil2\ell_q\rceil\le\lceil2j\ell_p\rceil-1$
or $q\le p_0$. The rational span of all $A_{p,j}$ is therefore
finite dimensional.

Hence for each $p>p_0$ the sequence \eqref{eq:multm} satisfies a
nontrivial rational linear relation between distinct positive
indices, say $\sum_{j\le J}c_jA_{p,mj}=0$ with $c_j\in\Q$ and
$c_J\ne0$. Multiplying by $\alpha_p^{mJ}$ and using \eqref{eq:multm}
gives a polynomial equation for $\alpha_p^m$ of degree $2J$ with
leading coefficient $2c_J\ne0$. Hence $\alpha_p$, and then $\beta_p$,
are algebraic. A finite rational basis chosen from the $A_{p,j}$
with $p>p_0$ generates the required field $E$. The subgroup
$L_0\cap E$ is finitely generated by the same subgroup argument, so
one fixed $D$ makes it integral. This proves \eqref{eq:stationary},
even if some of the values defining $L_0$ were transcendental.

\proofstep{Integrality}
The monic polynomial of the multiset $\mathcal U_p$ is
\[
 X^4-A_pX^3+\tfrac12(A_p^2-A_{p,2})X^2-A_pX+1 .
\]
It lies in $E[X]$, proving the degree bound. To prove integrality at
every place outside $DB_0$ without introducing a factor of two, put
$z=\alpha_p^m+\alpha_p^{-m}=A_{p,m}/2\in E$. If $v(z)<0$ at such a
place, then
\[
 v(A_{p,mj})=v(2)+jv(z)\qquad(j\ge1),
\]
since $\alpha_p^{mj}+\alpha_p^{-mj}$ is a monic polynomial of degree
$j$ in $z$ with integral coefficients and has a unique term of least
valuation. This contradicts \eqref{eq:stationary}. Hence the roots
of $X^{2m}-zX^m+1$ are integral there, as are their inverses, and
these roots include $\mathcal U_p$. Here and below we use additive
prime-ideal valuations, with $v(0)=+\infty$, as in
\cite[Thm.~3.7, Cor.~3.13, Ex.~3.26(c), pp.~49--56]{Milne}.

\proofstep{The archimedean comparison}
For $p$ sufficiently large, $\mathcal Q(p,j)$ contains only primes
$q>p_0$. For $x=A_{p,j}\ne0$ apply \eqref{eq:scalar} in its
rational-linear form with
$\lambda(y)=\Re(\sigma y/(B\sigma x))$. Since
$\|\lambda(y)\|_{\Z}\le|\sigma y|/(B|\sigma x|)$, this gives
\eqref{eq:archmatch}.

Finally, by \eqref{eq:archmatch} with $j=1$, each nonzero $A_p$
with $p$ beyond a fixed bound has some $q\in\mathcal Q(p,1)$ with
\[
 |\sigma A_q|\ge B^{-3}|\sigma A_p|,\qquad \ell_q\le\ell_p-1/2 .
\]
At most $\lceil2\ell_p\rceil$ such steps reach the finitely many
primes below that bound. This gives $|\sigma A_p|\ll B^{6\ell_p}=p^{6\log B}$.
\end{proof}

\subsection{Bounds on occasional intervals}\label{sec:r4_occasional}
\sectionopening{In this subsection, we show that under Hypothesis~\ref{hyp:scalar} the bounds \eqref{eq:tiny} on occasional intervals make the members of $\mathcal U_p$ units, of modulus one at every embedding, and hence roots of unity in one finite group (Proposition~\ref{prop:occasional}). Lemmas~\ref{lem:r4_den} and~\ref{lem:r4_average} give two sufficient conditions for \eqref{eq:tiny}. Proposition~\ref{prop:occasional} is used in Subsections~\ref{sec:r4_smallmod} and~\ref{sec:r4_arch} and in Sections~\ref{sec:onescale} and~\ref{sec:phase}.}

For $y\in E$ let $\operatorname{den} y$ be the least positive rational
integer $n$ with $ny$ integral. At each nonzero prime ideal $v$ of
$\mathcal O_E$ and each embedding $\sigma:E\to\C$ put
\[
 L_v(y)=\max(0,-v(y)),\qquad
 L_\sigma(y)=\log\max(1,|\sigma y|).
\]
We say that such a function $L$ satisfies the \emph{interval bound}
if for each $\epsilon>0$ there are arbitrarily large $X$ with
\begin{equation}\label{eq:tiny}
 \sum_{\substack{X-C\le\ell_q\le X,\ q\in\mathcal P\\
                  L(A_q)>\epsilon X}}\mu(q)<1/C .
\end{equation}
The values of $X$ may depend on $L$ and $\epsilon$. For finite places
we need only the places above the finitely many primes dividing
$DB_0$.

\begin{prop}\label{prop:occasional}
Under Hypothesis~\ref{hyp:scalar}, the interval bounds for the specified
finite places imply that the members of $\mathcal U_p$ are algebraic
units for all sufficiently large $p$. Independently the interval bounds
for all embeddings imply that all complex conjugates of these algebraic
numbers have modulus one. If both hold, the good inverse roots outside
a finite set belong to a single finite group of roots of unity.
\end{prop}
\begin{proof}
\proofstep{Chains}
Fix $p$ sufficiently large for the estimates above. For $X$ as in
\eqref{eq:tiny}, choose the least positive integer $j$ with
$Y=mj\ell_p>X$. Consider the chains
\[
 x_0=A_{p,mj},\ x_1=A_{q_1},\ \ldots,\ x_k=A_{q_k},\qquad
 h_0=Y,\ h_i=\ell_{q_i},
\]
with $1/2\le h_{i-1}-h_i\le C$, $h_{k-1}>X\ge h_k$, and $q_k$ not
among the primes counted in \eqref{eq:tiny}. Thus $x_k$ lies in the
interval of \eqref{eq:tiny} and satisfies $L(x_k)\le\epsilon X$.
Each chain has $k\le K=1+\lceil2m\ell_p\rceil$, independently of
$X$. All $h_i$ are large once $X$ is large.

\proofstep{Finite places}
Since the excluded primes have weight less than $1/C$,
\eqref{eq:order}, applied to $x_{i-1}$, expresses $B_0x_{i-1}$ as an
integer combination of the possible values of $x_i$. Hence
\[
 L_v(A_{p,mj})\le\epsilon X+K v(B_0).
\]
If $v(z)<0$ for $z=A_{p,m}/2$, then the left side is
$-jv(z)-v(2)$ for large $j$. Divide by $j$ and let $X$ increase
along the chosen sequence, then let $\epsilon$ decrease to zero.
This excludes a negative valuation. The polynomial
$X^{2m}-zX^m+1$ now gives the first assertion, together with
Proposition~\ref{prop:scalar} at the other places.

\proofstep{Embeddings}
For an embedding, follow one chain, choosing $x_i$ by
\eqref{eq:archmatch} at each nonzero value; this is possible because
the excluded weight is strictly less than $1/C$. We get
\[
 |\sigma A_{p,mj}|\le B^{3K}\exp(\epsilon X).
\]
Let $R_p(\sigma)$ be the largest modulus of a root of the quartic
after applying $\sigma$. Its roots are the images of $\mathcal U_p$
under an extension of $\sigma$, obtained by taking a root of the
transformed minimal polynomial at each adjunction. Since
$\alpha_p\beta_p=d_p$ and $d_p^m=1$, if $R_p(\sigma)>1$ then
\eqref{eq:multm} gives
\[
 |\sigma A_{p,mj}|
 \ge 2\big(R_p(\sigma)^{mj}-R_p(\sigma)^{-mj}\big).
\]
Taking logarithms and passing to the same limits gives a
contradiction. The quartic is reciprocal, so all roots have modulus
one. Every conjugate occurs this way, by extending its embedding
to include $E$.

\proofstep{Roots of unity}
Finally the degrees are bounded. The minimal polynomials of these
algebraic integers and of all their positive powers have uniformly
bounded integer coefficients, by expansion in roots of modulus one.
There are only finitely many possible roots. Two equal powers of each
nonzero root give a root of unity, and one common multiple of their
orders suffices.
\end{proof}

\begin{lem}\label{lem:r4_den}
Let $v$ be a place of $E$ over the rational prime $l$. Then
\[
 L_v(y)\le v(l)\log(\operatorname{den}y)/\log l\qquad(y\in E),
\]
so the interval bound for $L(y)=\log\operatorname{den}y$ implies the
interval bound for $L_v$. The interval bound for
$\log\operatorname{den}$ holds if there are $\delta>0$, an integer
$D'\ge1$ and a set $\mathcal S$ of primes with
$\#\{q\in\mathcal S:q\le x\}=O(x^{1-\delta})$ such that
$\operatorname{den}A_q\le D'$ for $q\in\mathcal P\setminus\mathcal S$.
\end{lem}
\begin{proof}
Since $(\operatorname{den}y)y$ is integral,
$-v(y)\le v(\operatorname{den}y)=v(l)\operatorname{ord}_l(\operatorname{den}y)$,
and $\operatorname{ord}_l(n)\le\log n/\log l$. For the second
assertion let $\epsilon X>\log D'$. Then only primes of $\mathcal S$
occur in \eqref{eq:tiny}, and their weight in the interval is
$O(e^{(1-\delta)X}\cdot Xe^{C-X})=O_C(Xe^{-\delta X})$, which is less
than $1/C$ for large $X$.
\end{proof}

Thus the integer form of Theorem~\ref{th:jumps} could give this
part if its estimates hold for $\operatorname{den}A_p$.

The following sufficient condition for each individual interval bound
specifies no exceptional set.

\begin{lem}\label{lem:r4_average}
Let $L$ be one of the functions $L_v$, $L_\sigma$ or
$\log\operatorname{den}$. If
\[
 \liminf_{Y\to\infty} Y^{-2}
 \sum_{\substack{q\in\mathcal P\\p_0<q\le e^Y}}\mu(q)L(A_q)=0 ,
\]
then $L$ satisfies the interval bound.
\end{lem}
\begin{proof}
If \eqref{eq:tiny} fails for some $\epsilon$, then for all
sufficiently large $X$
\[
 \sum_{\substack{X-C\le\ell_q\le X,\ q\in\mathcal P}}\mu(q)L(A_q)
 \ge\epsilon X/C,
\]
since $L\ge0$. Summing over the disjoint intervals with right end
points $Y,Y-2C,\ldots$ above $Y/2$ gives a lower bound
$\gg_{C,\epsilon}Y^2$ for the sum in the hypothesis, a
contradiction.
\end{proof}

In particular one can allow heights growing with the prime.

\subsection{One small modulus at a time}\label{sec:r4_smallmod}
\sectionopening{In this subsection, we replace the estimate of large simultaneous denominators by a condition at one prime $l\mid DB_0$ at a time, \eqref{eq:lowdigit}, and show that it gives the finite-place conclusion of Proposition~\ref{prop:occasional} (Proposition~\ref{prop:smallmod}). The proof uses the uniform exponential bound \eqref{eq:stationary} and a quantitative form of the approximation in the proof of Proposition~\ref{prop:scalar}. Proposition~\ref{prop:smallmod} is used in Section~\ref{sec:onescale}.}

\begin{prop}\label{prop:smallmod}
Assume Hypothesis~\ref{hyp:scalar}. For each prime $l\mid DB_0$ suppose
that for all sufficiently large $X$ at most $e^{X/7}$ primes
$p\in\mathcal P$ with $X/8\le\ell_p\le X$ admit a real $s$ satisfying
\begin{equation}\label{eq:lowdigit}
\begin{gathered}
 |s|\le e^{X^2},\qquad
 \|s A_p-1/l\|_{\Z}\le e^{-X},\\
 \#\{q\in\mathcal P:q<p,\ \|s A_q\|_{\Z}>e^{-X}\}\le \sqrt p.
\end{gathered}
\end{equation}
Then the finite-place conclusion of Proposition~\ref{prop:occasional}
holds.
\end{prop}
\begin{proof}
\proofstep{Coordinates}
We first show that a rational-linear function on the relevant
algebraic numbers can be realized modulo one to within $e^{-X}$
by $x\mapsto sx$ with $|s|\le e^{X^2}$. Choose a rational basis
$w_1,\ldots,w_d$ of $E$ consisting of algebraic integers. By finite
generation in the proof of Proposition~\ref{prop:scalar} there is one
integer $D_0\ge1$ such that $D_0$ times the coordinates of every
element of $L_0\cap E$ in this basis are integers. For $q\in\mathcal P$
with $p_0<q\le e^X$ write
\[
 A_q=D_X^{-1}\sum_i n_{qi}w_i,\qquad
 D_X=D_0 B_0^{\lceil2X\rceil},\qquad
 n_{qi}\in\Z,\quad |n_{qi}|\le e^{cX}
\]
for a fixed $c\ge1$. The last bound follows by applying all
embeddings and inverting their fixed matrix $(\sigma w_i)_{\sigma,i}$,
using the growth estimate of Proposition~\ref{prop:scalar}.

There are $d$ embeddings, by successively adjoining generators and
counting the distinct roots at each step in characteristic zero. The
matrix $(\sigma w_i)_{\sigma,i}$ is invertible since distinct
embeddings are linearly independent. Indeed a shortest nonzero linear
relation $\sum_\sigma c_\sigma\sigma=0$ could be shortened by applying
it to $xy$ and subtracting $\tau(y)$ times its value at $x$, where
$\tau$ is one embedding occurring in it and $y$ distinguishes $\tau$
from another.

\proofstep{Simultaneous approximation}
For a prescribed rational-linear $\lambda:E\to\R$, approximate
$\lambda(w_i/D_X)$ modulo one simultaneously by $s w_i/D_X$
to within $\delta=e^{-(c+2)X}$. We give explicit bounds.
Use $K_J$ of Lemma~\ref{lem:boxes} with $J=\lceil\delta^{-4}\rceil$.
For $0<\|h\|_\infty\le J$ we have $|h\cdot w|\gg_E J^{1-d}$, by
taking the nonzero integer norm and bounding the other conjugates by
$O_E(J)$, with the basis fixed. The average of
$\ee(s h\cdot w/D_X)$ over $s\in[0,e^{X^2}]$ is
$O_E(D_X J^{d-1}e^{-X^2})$.

Consider products of at most $d$ trigonometric polynomials of degree
less than $J$ with coefficients bounded by one, one for each
coordinate. For these the error from the product integral is
therefore at most $e^{-X^2/2}$ for large $X$. Convolve the interval
of length $\delta$ at each prescribed value with $K_J$. As in
Lemma~\ref{lem:boxes}, the product average is at least
$\delta^d-e^{-X^2/2}$, and the part outside the desired box is
at most $d(\delta^{d-1}+e^{-X^2/2})/(J\delta)$, strictly smaller.
This gives the approximation, and the total error on each $A_q$ is
at most $d e^{cX}\delta\le e^{-X}$.

\proofstep{Counting}
Fix $v$ over $l\mid DB_0$. Choose a large $X_0$ and $H\ge0$ large
enough to bound $L_v(A_q)$ for $q\in\mathcal P$, $p_0<q\le e^{X_0}$. Let
\[
 S=\{q\in\mathcal P:q>p_0,\ L_v(A_q)>H\}.
\]
We claim $\#\{q\in S:\ell_q\le Y\}\le e^{Y/4}$ for every $Y$.
Otherwise let $X$ be the least $Y$ for which this fails; then
$X=\ell_p>X_0$ for some $p\in S$. For
every $p'\in S$ with $X/8\le\ell_{p'}\le X$, at most $(p')^{1/4}$
smaller primes lie in $S$ by minimality.

The subgroup generated over $\Z$ by the $w_i$ and the $A_q$ with
$p_0<q<p'$, $q\notin S$, lies in $\{x:v(x)\ge-H\}$. The order of
$A_{p'}$ modulo this subgroup is finite and divisible by $l$, since
multiplication by an integer prime to $l$ does not change the
valuation. As in \eqref{eq:order}, choose a rational-linear function
integral on this subgroup taking $A_{p'}$ to $1/l$ modulo one. The
approximation just proved gives \eqref{eq:lowdigit} at $p'$, since
the primes $q\le p_0$ and the at most $(p')^{1/4}$ primes of $S$
together number at most $\sqrt{p'}$ when $X_0$ is large.

The count up to $X$ is therefore at most $e^{X/8}+e^{X/7}\le e^{X/4}$,
a contradiction. All lower bounds on $X_0$ were independent of $H$.
The resulting exceptional set has weight tending to zero in the
intervals $X-C\le\ell_q\le X$, proving \eqref{eq:tiny} for $v$.
\end{proof}

The hypothesis of Proposition~\ref{prop:smallmod} is a separate
assumption. In particular the rounding tolerances in
Section~\ref{sec:samplecriterion}, where the modulus tends to
infinity, do not automatically give \eqref{eq:lowdigit} at a fixed
small modulus.

\subsection{A second criterion for the archimedean assertion}\label{sec:r4_arch}
\sectionopening{In this subsection, we give a second criterion for the archimedean assertion of Proposition~\ref{prop:occasional} which does not assume \eqref{eq:tiny} at the embeddings. A relation between translated traces (Lemma~\ref{lem:r4_translate}) suggests Hypothesis~\ref{hyp:persist}, which detects an exact growth rate; with the real case of the six exponentials theorem (Lemma~\ref{lem:three}) it gives modulus one at every embedding where it holds (Proposition~\ref{prop:pure}). These results are used in Section~\ref{sec:phase}.}

For $1\le k\le4$ let $e_k(p,n)$ be the $k$th elementary symmetric
function of the $n$th powers of the members of $\mathcal U_p$.
For $p>p_0$,
\[
 \big(e_1,e_2,e_3,e_4\big)(p,n)
 =\big(A_{p,n},\ (A_{p,n}^2-A_{p,2n})/2,\ A_{p,n},\ 1\big).
\]

\begin{lem}\label{lem:r4_translate}
In a compact realization, for every $x\in H$, every prime $p$ at which
it holds and every $n\ge1$,
\begin{equation}\label{eq:translate4}
 F(x)=\sum_{k=1}^4(-1)^{k+1}e_k(p,n)F(x x_p^{-kn}).
\end{equation}
\end{lem}
\begin{proof}
The eigenvalues of $M=(r\oplus\bar r)(x_p)^n$ are the $n$th powers of
the members of $\mathcal U_p$, since $r(x_p)$ is unitary. By
Cayley--Hamilton,
\[
 M^4-e_1M^3+e_2M^2-e_3M+e_4=0 .
\]
Multiply by $M^{-4}$ and by $(r\oplus\bar r)(x)$, and take traces.
\end{proof}

We do not assert that $x_q x_p^{-kn}$ is the element $x_{q'}$ of
some prime $q'$.

\begin{hyp}[Persistence of a translated term]\label{hyp:persist}
Fix an embedding $\sigma$ and put $a_q=|\sigma A_q|$ for
$q>p_0$ in $\mathcal P$. Consider sequences $X_i,Y_i\to+\infty$
with $Y_i>0$ such that $a_q/Y_i$ stays uniformly bounded on each
fixed interval $|\ell_q-X_i|\le L$, with bound allowed to depend on $L$.
Suppose that for some $c,L>0$,
\[
 \limsup_{i\to\infty}
 \sum_{|\ell_q-X_i|\le L,\ a_q\ge cY_i}\mu(q)>0.
\]
For at least three distinct $p>p_0$ in $\mathcal P$ with $p\nmid DB_0$,
require a width $W>0$ and a number $\eta>0$ such that for arbitrarily
large positive integers $n$,
\begin{equation}\label{eq:shifttrans}
 \max_{1\le k\le4}\left(
 |\sigma e_k(p,n)|
 \limsup_{i\to\infty}
 \max_{|\ell_q-X_i+kn\ell_p|\le W}\frac{a_q}{Y_i}
 \right)\ge\eta .
\end{equation}
The maxima over primes use the same domain as $a_q$ and are zero
when empty. The constants may depend on $p$ and the sequences but
must work as $n$ grows.
\end{hyp}

The order of limits in \eqref{eq:shifttrans} is important. It would
suffice, for example, to obtain along a subsequence a positive upper
limit of the weight of primes in one of the shifted intervals with
$|\sigma(e_k(p,n) A_q)|>\eta Y_i$, for every fixed $n$ and almost
all $p$, with the exceptional primes independent of $n$. A result
with this conclusion for a real or imaginary part suffices too.
The identity \eqref{eq:translate4} alone does not justify the
passage from $x_q$ to $x_qx_p^{-kn}$ or from the intervals
$|\ell_q-X_i|\le L$ to the shifted intervals.

\begin{lem}\label{lem:three}
If $p_1,p_2,p_3$ are distinct primes and $p_i^\gamma$ are all
algebraic for a real number $\gamma$, then $\gamma$ is rational.
\end{lem}
\begin{proof}
We include the real case of the six exponentials argument needed
here.

\proofstep{An auxiliary determinant}
Suppose $\gamma$ irrational. With $n\ge2$ put $N=n^6$.
Form $N$ distinct real numbers $w$ and $N$ distinct real numbers
$z$ by
\[
 w=\sum_{i=1}^3 h_i\log p_i,\quad 1\le h_i\le n^2,\qquad
 z=a+b\gamma,\quad 1\le a,b\le n^3 ,
\]
with integers $h_i,a,b$. Distinctness follows by unique factorization
and irrationality. The determinant $D_n(t)=\det(e^{twz})_{w,z}$
is nonzero at $t=1$. Otherwise a nonzero real linear combination
of the $N$ exponentials $e^{wz}$, as functions of $w$, would vanish
at $N$ points. Dividing by the term of least exponent and applying
Rolle's theorem reduces the number of terms by one, contrary to
induction starting at a single term.

\proofstep{Lower bound}
All entries at $t=1$ lie in a fixed number field, being products of
powers of $p_i$ and $p_i^\gamma$ with exponents at most $n^5$. After
multiplying each entry by $H^{3n^5}$, for one fixed positive integer
$H$ clearing the denominators of the three algebraic numbers, they
are integral. At every embedding these new entries are at most
$\exp(O(n^5))$ in absolute value. Thus the nonzero integral
determinant has each conjugate bounded by $N!\exp(O(Nn^5))$. Taking
its nonzero integer norm and undoing the scaling gives
\[
 \log|D_n(1)|\ge-O(n^{11}).
\]

\proofstep{Upper bound}
In the Taylor expansion at zero, a choice of equal powers of $t$
in two columns gives proportional columns. Thus $D_n$ vanishes to
order at least $J=N(N-1)/2$. On $|t|=2$ we have
$|D_n(t)|\le N!\exp(O(Nn^5))$. The maximum principle applied to
$D_n(t)/t^J$ gives
\[
 \log|D_n(1)|\le-J\log2+O(n^{11}),
\]
a contradiction since $J\asymp n^{12}$.
\end{proof}

\begin{prop}\label{prop:pure}
Under Hypothesis~\ref{hyp:scalar}, for each embedding $\sigma$ for
which Hypothesis~\ref{hyp:persist} holds, the corresponding quartic
roots have modulus one at all sufficiently large $p$. Thus the
finite-place part of Proposition~\ref{prop:occasional} together with
persistence at all embeddings suffices for the same finite set
of roots of unity.
\end{prop}
\begin{proof}
\proofstep{The exponent $\gamma$}
With $\log 0=-\infty$, put
\[
 \gamma=\limsup_{q\to\infty}\log(a_q)/\ell_q .
\]
This is bounded above by Proposition~\ref{prop:scalar}. For any
sufficiently large fixed $p$ with $R_p(\sigma)>1$,
\eqref{eq:archmatch} applied to \eqref{eq:multm} gives a prime $q$
with $|\ell_q-mj\ell_p|\le C$ and
\[
 a_q\ge 2 B^{-3}\big(R_p(\sigma)^{mj}-R_p(\sigma)^{-mj}\big)
\]
for all large $j$. Thus $\gamma\ge\log R_p(\sigma)/\ell_p$.
It suffices to exclude $0<\gamma<\infty$. In this case
$R_p(\sigma)\le p^\gamma$ at every sufficiently large $p$.
For the three primes used below we need this bound also if the sets
$\mathcal Q(p,j)$ for small $j$ contain primes $q\le p_0$. For every
$p>p_0$ the same proof works by taking $j$ large enough, since then
\eqref{eq:scalar} only involves $q>p_0$.

\proofstep{Sequences for persistence}
For each integer $i\ge1$ take $T_i$ large, equal to some $\ell_q$ with
$\log a_q\ge(\gamma-1/(2i))T_i$. Choose $q_i$ maximizing
\[
 \log a_q-\gamma\ell_q-i^{-1}|\ell_q-T_i|.
\]
The maximum exists since the expression tends to $-\infty$ as
$q\to\infty$ for fixed $i,T_i$. It is at least $-T_i/(2i)$.
For fixed $i$ we may take $T_i$ so large that the maximum is not
attained at $\ell_q\le i$, by comparison with that finite set.
Put $X_i=\ell_{q_i}$, $Y_i=a_{q_i}$. Then
\begin{equation}\label{eq:peak}
 \frac{a_q}{Y_i}\le
 \exp\big(\gamma(\ell_q-X_i)+i^{-1}|\ell_q-X_i|\big).
\end{equation}
Also
\[
 \log Y_i\ge\gamma X_i+i^{-1}(|X_i-T_i|-T_i/2)\ge(\gamma-1/(2i))X_i .
\]
Thus both sequences tend to infinity. By \eqref{eq:archmatch}
with $j=1$ they satisfy the required positive mass condition.

\proofstep{Conclusion}
For a fixed $p$ given by persistence, \eqref{eq:peak} bounds the upper
limit of the maximum over a shifted interval in \eqref{eq:shifttrans}
by $e^{\gamma W}p^{-kn\gamma}$. On the other hand
\[
 |\sigma e_k(p,n)|\le\binom4k R_p(\sigma)^{kn}.
\]
If $R_p(\sigma)<p^\gamma$, all four products tend to zero as
$n$ increases. Hence $R_p(\sigma)=p^\gamma$ at three distinct primes.
Lemma~\ref{lem:three} applies because the modulus of an algebraic
number is algebraic. Write $\gamma=a/b>0$ with positive integers
$a,b$. At any of the three primes take a root $\xi$ of the
transformed quartic with $|\xi|=p^\gamma$. Both $\xi$ and its complex
conjugate are units at all places over $p$ by \eqref{eq:stationary}
and $p\nmid DB_0$ (work in a normal closure). But
$(\xi\bar\xi)^b=p^{2a}$ is not a unit there. This contradiction
proves the assertion.
\end{proof}

\paragraph{A sufficient test at one fixed prime.}
In rank two one can handle the finite and infinite places together
if one can sample a sum of two translates. Fix $p\in\mathcal P$ above
$p_0$ and put $z_n=A_{p,mn}/2$, $h_n=mn\ell_p$. In a compact
realization put $U=r(x_p)^{mn}$, $V=r(x_q)$. Since $\det U=1$,
\[
  2\Re\tr(VU^{-1})+2\Re\tr(VU)=z_n A_q,\qquad z_{2n}=z_n^2-2.
\]
Indeed $U+U^{-1}=z_n I$ and $z_n$ is real. The matrices $U$ and
$U^{-1}$ are unitarily conjugate by interchange of eigenlines.
This need not be conjugacy inside $r(H)$. In particular, placing
both terms at the same shorter length is an additional requirement.

\begin{prop}\label{prop:pairshift}
Assume Hypothesis~\ref{hyp:scalar}. Suppose that for arbitrarily
large integers $n$ the following holds for $j=n,2n$. Outside a set
$\mathcal E_j$ of primes with
\[
  \sum_{q\in\mathcal E_j,\ X-C\le\ell_q\le X}\mu(q)<1/C
                  \qquad\text{for all sufficiently large }X,
\]
every sufficiently large $q\in\mathcal P$ satisfies, for all real $s$,
\[
 \|s z_j A_q-1/B\|_{\Z}<B^{-4}
 \quad\Longrightarrow\quad
 \max_{\substack{r\in\mathcal P\\|\ell_r-\ell_q+h_j|\le C}}
                \|s A_r\|_{\Z}\ge B^{-4},
\]
where the empty maximum is zero. The cutoffs may depend on $j$.
Then all sufficiently large good primes have inverse roots in a
single finite group of roots of unity. In a compact realization
with dense union of the indicated conjugacy classes, $r(H)$ is finite.
\end{prop}

\begin{proof}
Fix any $L$ from Subsection~\ref{sec:r4_occasional}.
For each admissible $n$ choose $j=n$ or $2n$ as follows.
At an embedding $\sigma$ take $|\sigma z_j|\ge1$, possible since
$|w|<1$ implies $|w^2-2|>1$. At a finite place take $v(z_j)\le v(2)$,
since $v(z_n)>v(2)$ implies $v(z_{2n})=v(2)$.
The rational-linear approximation in Proposition~\ref{prop:scalar}
applies to the new test, which requires only one choice of $j$. At an embedding,
for $z_j A_q\ne0$ take
$\lambda(y)=\Re(\sigma y/(B\sigma(z_j A_q)))$.
At a finite place the lattice argument of \eqref{eq:order}, without
deletions, puts $B_0 z_j A_q$ in the integer span of the indicated
$A_r$. Thus for all large $q$ outside $\mathcal E_j$,
\[
 L(A_q)\le K_L+\max_{|\ell_r-\ell_q+h_j|\le C} L(A_r),
 \qquad K_\sigma=3\log B,\qquad K_v=v(2B_0).
\]
Here and below take primes of $\mathcal P$ above $p_0$ in maxima,
adjoining zero. Zero targets cause no difficulty.

If $r$ in this maximum is exceptional, apply the original scalar
test at $(r,1)$. Discard the primes of $\mathcal E_j$ in
$\mathcal Q(r,1)$. Their weight is strictly below $1/C$.
By \eqref{eq:archmatch} or \eqref{eq:order}, $L(A_r)$ is bounded
by $K_L$ plus the maximum over the remaining primes, all shorter.
Consequently for $M_j(X)$ the maximum of $L(A_q)$ over
$\ell_q\le X$ outside $\mathcal E_j$, we have for large $X$
\[
 M_j(X)\le\max\{C_j,2K_L+M_j(X-h_j+C)\},
\]
where $C_j$ covers all the finitely many initial exceptions to the
estimates. Iteration with $h_j>C$ gives
$\limsup_{X\to\infty}M_j(X)/X\le 2K_L/(h_j-C)$.
Given $\epsilon>0$, first choose $n$ so large that this is below
$\epsilon$, then let $X$ grow with $j$ fixed. Only $\mathcal E_j$
can contribute to \eqref{eq:tiny}, proving that bound.
Proposition~\ref{prop:occasional} gives the assertion about roots.
The trace now takes only finitely many values on the dense union,
including any finitely many exceptional classes. Continuity and the
open-kernel argument of Proposition~\ref{prop:compact} finish the proof.
\end{proof}

\paragraph{Translating in only one direction.}
There is a variant which uses only negative powers of the translating
element. It requires three fixed primes, and no uniformity as those
primes vary.

\begin{prop}\label{prop:oneshift}
Assume Hypothesis~\ref{hyp:scalar} and a compact realization.
For each of three distinct $p\in\mathcal P$ above $p_0$ with
$p\nmid DB_0$, impose the test of Proposition~\ref{prop:pairshift}
with $z_j A_q$ replaced by
\[
 T_j(q)=F(x_q x_p^{-mj}),\qquad j=n,2n .
\]
Use the same exceptional set for the two tests at each $n$, with
the weight bound there. The set and the unbounded sequence of $n$
may depend on $p$. Then the conclusions of that proposition hold.
\end{prop}
\begin{proof}
Fix an embedding or a finite place of $E$ and use the corresponding
$L$ of Subsection~\ref{sec:r4_occasional}. Set
\[
 \gamma=\limsup_{q\to\infty,\ q\in\mathcal P}L(A_q)/\ell_q .
\]
This is finite by Proposition~\ref{prop:scalar}. For each of the three
primes define
\[
 \rho_p=\begin{cases}
 \log R_p(\sigma)/\ell_p &\text{at an embedding},\\
 L_v(z_1)/(m\ell_p)&\text{at a finite place}.
 \end{cases}
\]
Then $L(z_n)\le \rho_p h_n+\log 2$ and $\rho_p\le\gamma$.
Indeed at an embedding $z_n$ is a sum of reciprocal powers,
so if $R_p(\sigma)>1$ the reverse triangle inequality and
\eqref{eq:archmatch} at $(p,mn)$ give the latter bound as in
Proposition~\ref{prop:pure}. At a finite place $L_v(z_n)=nL_v(z_1)$
by the monic recurrence used after \eqref{eq:stationary}.
Apply \eqref{eq:order} to $A_{p,mn}=2z_n$. The loss in bounding
$L_v(z_n)$ by the maximum of $L_v(A_q)$ for
$q\in\mathcal Q(p,mn)$ is at most $v(2B_0)$, independent of $n$.

For fixed admissible $n$ and every sufficiently large nonexceptional
$q$, the lattice argument of \eqref{eq:order} first gives
$T_j(q)\in E$ for both $j$, since $B_0T_j(q)$ belongs to the integer
span of the traces in its shifted interval. The same argument at a
finite place and the rational-linear test at an embedding give
\[
 L(T_j(q))\le K_L+\max_{|\ell_r-\ell_q+h_j|\le C} L(A_r)
\]
with $K_L$ as above. Now the quadratic equation for $U$ gives
$I=z_n U^{-1}-U^{-2}$, hence
$A_q=z_n T_n(q)-T_{2n}(q)$. The common exceptional set allows both
bounds at the same $q$. As before, remove any exceptional $r$ at
a loss of at most $K_L$ by one use of the original scalar test.
For $M(X)$ the maximum outside this exceptional set up to length $X$,
\[
 M(X)\le\max\{C_{p,n},\ \rho_p h_n+2\log 2+2K_L+M(X-h_n+C)\}.
\]
The original scalar test also gives $L(A_q)\le K_L+M(\ell_q)$ for
all sufficiently large exceptional $q$. Iterating first at fixed
$n$ with $h_n>C$ gives
$\gamma\le(\rho_p h_n+2\log 2+2K_L)/(h_n-C)$.
Letting $n$ tend to infinity gives $\gamma=\rho_p$ at each prime.

If $\gamma>0$ at a finite place, two distinct primes would have a
rational ratio of logarithms, since the valuations are integers.
At an embedding, $p^\gamma=R_p(\sigma)$ is algebraic at all three
primes, so Lemma~\ref{lem:three} gives $\gamma\in\Q$. The unit
contradiction at the end of Proposition~\ref{prop:pure} applies.
Thus $\gamma=0$ for every $L$. This implies \eqref{eq:tiny}, and
Proposition~\ref{prop:occasional} and the same compactness argument
give the conclusions.
\end{proof}

The test on $T_j(q)$ concerns actual translated values. Nothing in
the quadratic identity identifies a translate with a prime in its
shifted interval.

\paragraph{A criterion using only averages of the original traces.}
One can dispense with the compact realization in the test itself.
For real $s$ and $X\ge0$ define
\[
 P_s(X)=\sum_{\substack{q\in\mathcal P,\ q>p_0\\ X-C\le\ell_q\le X}}
                \mu(q)\|s A_q\|_{\Z}^2,\qquad
 P_s^*(X)=\sup_{0\le t\le X} P_s(t).
\]
The total weight in each interval is bounded by a constant $M$ by
\eqref{eq:means}. Put $c_0=1/(CB^8)$.

\begin{thm}\label{th:pastphase}
Under Hypothesis~\ref{hyp:scalar}, the good inverse roots outside a
finite set belong to a single finite group of roots of unity if and
only if the following estimate holds. For every $K,\delta>0$ there
are arbitrarily large $H$ such that for all sufficiently large $X$
and every $0\le s\le e^{KX}$,
\begin{equation}\label{eq:pastphase}
          P_s(X)\ge c_0\quad\Longrightarrow\quad
                     P_s^*(X-H)\ge e^{-\delta H}.
\end{equation}
The threshold for $X$ may depend on $K,\delta,H$.
\end{thm}

\begin{proof}
If the roots have the stated property, there are only finitely many
values of $A_q$. Fix one representative prime for each. If $P_s(X)\ge
c_0$, one of these values has squared distance after multiplication
by $s$ at least $c_0/M$. Its representative contributes at least
this much times its weight to the interval ending at its own logarithm.
The minimum of the representative weights is positive, proving
\eqref{eq:pastphase}.

Conversely, suppose the roots fail the conclusion. For some $L$ as in
Subsection~\ref{sec:r4_occasional} we have
$\gamma=\limsup_{q\to\infty}L(A_q)/\ell_q>0$ by
Proposition~\ref{prop:occasional}. The rate is finite by
Proposition~\ref{prop:scalar}. Put $\kappa=\gamma/2$. Choose successive
strict records $X=\ell_p$ of $L(A_p)-\kappa\ell_p$ tending to infinity.
Such records exist since the differences are unbounded. Thus
\[
 L(A_q)\le L(A_p)-\kappa H \qquad(p_0<q,\ \ell_q\le X-H).
\]
Fix a sufficiently large $H$ before taking these records. We construct
a rational-linear $\lambda:E\to\R$ with
\[
 \|\lambda(A_p)-1/B\|_{\Z}<B^{-4}/2,\qquad
 \max_{p_0<q,\ \ell_q\le X-H}\|\lambda(A_q)\|_{\Z}\le e^{-\kappa H}.
\]
At an embedding take $\lambda(y)=\Re(\sigma y/(B\sigma A_p))$.
At a finite place let $J$ be the integer span of the earlier $A_q$
in the maximum. If $a$ is a positive integer with $a A_p\in J$,
then $v(a)\ge\kappa H$ by the ultrametric inequality, since
$v(A_p)=-L(A_p)$ at large records. For $H$ large this excludes
all $1\le a\le B^4$. The basis and B\'ezout argument proving
\eqref{eq:order} now gives $\lambda$ integral on $J$ and taking
$A_p$ to within $B^{-4}/2$ of $1/B$ modulo one. If $A_p$ lies
outside the rational span of $J$, assign its value directly.

The simultaneous approximation in the proof of
Proposition~\ref{prop:smallmod} gives
$\|s A_q-\lambda(A_q)\|_{\Z}\le e^{-X}$ for all $p_0<q\le e^X$
with $0\le s\le e^{KX}$ for a fixed sufficiently large $K$.
Indeed, with $D_X,J'$ denoting the denominator and the kernel
order there, both are at most exponential in $X$. The product
integral error is $O_E(D_X(J')^{2d-1}e^{-KX})$, where $d=[E:\Q]$.
Choose $K$ so this is little-oh of the box volume
$e^{-d(c+2)X}$ in that proof. The estimate is uniform in the
target box, hence independent of $H$ and of the record.

For large records the scalar test at $(p,1)$ gives $P_s(X)\ge c_0$,
whereas $P_s^*(X-H)\le4M e^{-2\kappa H}$. Taking $\delta=\kappa$
contradicts \eqref{eq:pastphase} for every sufficiently large $H$,
as required.
\end{proof}

This reduces the additional estimate to a comparison of ordinary
prime sums at the same real frequency. It does not establish
\eqref{eq:pastphase} for a general threshold form.

\begin{bridge}[A single power moment]\label{lem:onepower}
For a continuous representation $r:H\to U(2)$ of a compact group
with Haar probability $dh$, we have
\[
 r(H)\text{ is finite}\quad\Longleftrightarrow\quad
 \int_H\Re\tr(r(h)^n)\,dh>1\quad\text{for some integer }n\ge2.
\]
\end{bridge}
\begin{proof}
For finite image take twice its exponent. Conversely put
$V=\C^2$. On writing the two eigenvalues separately we obtain
\[
 \tr(r(h)^n)=\tr(\operatorname{Sym}^n r(h))-
 \det r(h)\,\tr(\operatorname{Sym}^{n-2}r(h)).
\]
Averaging a representation gives a projection onto its fixed vectors,
by left invariance and the normalization of $dh$. Thus the integral
is an integer, and if it exceeds one there are two independent
invariants in $\operatorname{Sym}^n V$. Regard them as homogeneous
polynomials on $V^*$. Their ratio defines a nonconstant rational
function on the projective line, invariant under the dual action.
After cancellation each fiber is finite, by the polynomial equation
for that fiber. The union of the fibers through three distinct points
is therefore a finite invariant set. A projective transformation fixing
those three points is the identity (use coordinates $0,1,\infty$),
so the projective image is finite. Scalar matrices in $r(H)$ fix a
nonzero invariant of degree $n$, hence their scalars are $n$th roots
of unity. This proves the assertion. Equality at the threshold occurs
for the circle $\diag(1,z)$ for every $n\ge2$.

\end{proof}

In particular, suppose a compact realization satisfies, for a single
$n\ge2$,
\[
 \lim_{X\to\infty}
 \frac{\sum_{q\in\mathcal P,\ \ell_q\le X}\mu(q) A_{q,n}}
      {\sum_{q\in\mathcal P,\ \ell_q\le X}\mu(q)}
 =2\int_H\Re\tr(r(h)^n)\,dh .
\]
A limit greater than two suffices. Under Theorem~\ref{th:pastphase}'s
hypotheses and estimate, take $n$ twice the order of the resulting
group of roots of unity. Then $A_{q,n}=4$ outside a finite set, so
the prime average tends to four by \eqref{eq:means}. Only the displayed
identity at this $n$ is needed to deduce finite image. To obtain
Galois matching one still needs the finite quotient compatibility
of Proposition~\ref{prop:compact} for the quotient $r(H)$.

\paragraph{From moving intervals to the power moment.}
Here is the precise averaging result needed before any assertion of
purity. Let $K$ be a compact group with Haar probability $dk$ and
$\pi:K\to H$ a continuous surjective homomorphism. For each
$q\in\mathcal P$ let $\nu_q$ be a probability measure on $K$ such
that $\pi(k)$ is conjugate to $x_q$ for $\nu_q$-almost every $k$.
Suppose that for continuous compactly supported $G$ on $K\times\R$,
\[
 \sum_{q\in\mathcal P}\mu(q)\int_K G(k,\ell_q-j)\,d\nu_q(k)
 \longrightarrow \int_{K\times\R}G(k,t)\,dk\,dt
 \qquad(j\to\infty,\ j\in\Z).
\]
In fact two tests suffice. Take $w(t)=\max(1-|t|,0)$ and use
$G(k,t)=w(t)$ and $G(k,t)=w(t)F(\pi(k)^n)$. The limits are one
and $\int_H F(h^n)\,dh$, since the pushforward of $dk$ is an
invariant probability and $\int w=1$. On the left the second test
gives exactly the sum with summands $\mu(q)w(\ell_q-j)A_{q,n}$
by conjugacy. Sum both relations over $1\le j\le J=\lfloor X\rfloor$
and divide by $J$. These averages retain their limits. On $[1,J]$
the translates of $w$ sum to one by linear interpolation. Outside
this interval the error in replacing their sum by $\mathbf1_{[0,X]}$
is bounded by one and confined to $[0,1]\cup[J,J+1]$. The resulting
error after division is $O(1/J)$ by \eqref{eq:means} and
$|A_{q,n}|\le4$. Taking the ratio proves the preceding moment identity.
This argument uses neither finite image nor a choice of representatives
of the conjugacy classes compatible across primes.

\begin{bridge}[Descent on completely split primes]\label{lem:splitdescent}
One can also test a particular finite Galois extension $L/\Q$
directly. Write $D=\operatorname{Gal}(L/\Q)$. In the preceding
setting suppose there is a continuous surjection of groups
$u:K\to D$ and, away from finitely many primes, $u(k)$ lies in the
arithmetic Frobenius class at $q$ for $\nu_q$-almost every $k$.
Here arithmetic Frobenius acts by $x\mapsto x^q$ on residues.
Assume the moving interval limit also for the two tests
\[
 w(t)|\tr r(\pi(k))|^2,\qquad
 w(t)\mathbf1_{\ker u}(k)\,\tr r(\pi(k)).
\]
For the latter use real and imaginary parts. The indicator is continuous
because $\ker u$ is open and closed. Then
\[
 \lim_{X\to\infty}\frac1X
 \sum_{\substack{q\in\mathcal P,\ \ell_q\le X\\
                 q\ \mathrm{splits\ completely\ in}\ L}}
 \mu(q)t_{q,1}
 =
 \begin{cases}
 2/|D| & \text{if }r\circ\pi\text{ factors through }u,\\
 0 & \text{otherwise}.
 \end{cases}
\]
\end{bridge}
\begin{proof}
Put $V=r\circ\pi$. Summing the first test as above and using
\eqref{eq:means} on successive unit intervals gives
$\int_K|\tr V(k)|^2\,dk=1$ since $t_{q,1}=b_q$ at good primes.
This is the dimension of the commuting algebra by averaging conjugation
on matrices, whose trace is $|\tr V(k)|^2$. Thus $V$ is irreducible,
since an invariant line would give a nonscalar commuting orthogonal
projection. The second test gives the integral of $\tr V$ over
$\ker u$ with respect to $dk$. Each coset has mass $1/|D|$, so this
integral equals $\dim(\C^2)^{\ker u}/|D|$. Normality makes the fixed
space $K$-invariant, proving the formula.

In the nonzero case define $\rho(u(k))=V(k)$. For each remaining
unramified prime choose $k$ satisfying both class conditions, possible
since both have full measure. Then
$\det(1-X\rho(\mathrm{Frob}_q))=Q_q(X)$. Composing with restriction
from $G_\Q$ gives the required finite representation. With geometric
Frobenius instead, one takes the dual, since inverse transpose
inverts the eigenvalues. This test needs the joint averages and a
field with nonzero split sum limit. The separate marginal distributions
alone do not supply them.

\end{proof}

\paragraph{Recovering the determinant from a trace match.}
There is a shortcut at the earlier stage where only the first
alternative of Theorem~\ref{th:cor} has been obtained. Suppose
$\tau=0$ (for example by Lemma~\ref{lem:r4_twist}), so that
$\tr r(x_p)=b_p$ for almost all $p$. In this paragraph we do
\emph{not} assume the compact realization of the full polynomials.
Assume the conjugacy classes of the $x_p$ remain dense in $H$ after
any finite deletion, and suppose a continuous character
$d:H\to U(1)$ satisfies $d(x_p)=d_p$ for almost all $p$.
Require only the following compatibility for quadratic characters:
for every continuous surjective homomorphism $H\to\{1,-1\}$ its values at the
$x_p$ agree almost everywhere with a nontrivial quadratic Dirichlet
character. Then either the full polynomials agree almost everywhere
or Theorem~\ref{th:selftwist} applies to $h$.

Indeed put $\eta=\det r/d$. For a unitary two by two matrix $U$
we have $\tr U=\det U\,\overline{\tr U}$, by adding its eigenvalues.
Together with $b_p=d_p\bar b_p$ this gives
\[
  (\eta(x)-1)\tr r(x)=0\qquad(x\in H)
\]
by continuity and density, since the left side is a class function.
If the trace vanishes, the characteristic equation gives
$r(x)^2=-\det r(x)\,I$, of nonzero trace. Applying the identity
at $x^2$ therefore gives $\eta(x)^2=1$ in this case too.
If $\eta$ is trivial, the characteristic polynomials agree by their
two coefficients. Otherwise the associated quadratic character is
$-1$ only at primes of vanishing trace, apart from finitely many
exceptions. This proves the assertion. In particular the second
continuation in \eqref{eq:reflection} can be dispensed with for this
dichotomy. The quadratic branch proves cyclotomic integrality for
all lifts without having to identify $r$ with the inducing model.

\begin{bridge}[One cyclic quotient]\label{lem:cyclicdet}
Suppose $r:H\to U(2)$ is a continuous representation of a compact group and
$\tr r(x_p)=b_p$ for almost all primes of a primitive form $h$.
Suppose the conjugacy classes of these points remain dense after
finite deletions. Then $(\det r)^{2m}=1$ for $m$ the order of $\psi$.
If the quotient by $\ker(\det r)$ satisfies the Frobenius compatibility
in Proposition~\ref{prop:compact}, then either the full polynomials
agree almost everywhere or Theorem~\ref{th:selftwist} applies.
\end{bridge}
\begin{proof}
We have
\[
 ((\det r(x))^m-1)\tr r(x)=0
\]
by density, since at a prime of nonzero trace we have
$\det r(x_p)=b_p/\bar b_p=\psi(p)$. If $\tr r(x)=0$, then $\tr r(x^2)=-2\det r(x)\ne0$.
Applying the identity at $x^2$ in this case gives $(\det r)^{2m}=1$ everywhere. Thus the kernel
of the determinant is open even before finiteness of $r(H)$ is known.

Suppose just that this cyclic quotient has the compatibility of
Proposition~\ref{prop:compact}. Its inclusion in $U(1)$ then gives
a finite Galois character whose arithmetic Frobenius values are
$\det r(x_p)$ for almost all $p$. By reciprocity for the abelian
extension fixed by its kernel
\cite[Ch.~V, \S3, Thms.~3.5--3.6, pp.~156--158]{CFT},
these are values of a Dirichlet character $\chi$. Indeed one can
include the real place in the modulus, and the ray group of $\Q$
of modulus $a\infty$ is $(\Z/a\Z)^\times$ by taking the positive
generator of a fractional ideal prime to $a$ modulo $a$.

If $\chi=\psi$ on the common units, the polynomials agree. Otherwise
put $\xi=\chi\bar\psi$ on those units. Then $\xi(p)b_p=b_p$ for
almost all $p$. As in the proof of Theorem~\ref{th:selftwist},
twist the cuspidal representation of $h$ by the unitary character
attached to $\xi$. Both representations are unitary cuspidal, and
their traces differ at only finitely many unramified primes.
If the original representation is nondihedral, so is its twist,
and \cite[Thm.~1, p.~1]{WaljiSMO} forces them to be isomorphic.
Comparison of central characters gives $\xi^2=1$, so this is a
nontrivial quadratic self-twist. In the dihedral case a nontrivial
quadratic self-twist already exists. Thus in either case
Theorem~\ref{th:selftwist} applies. This argument uses no lift of
$\psi$ to $H$ and leaves only the determinant quotient to check
for the trace-to-polynomial dichotomy.

\end{proof}

\begin{bridge}[Divisor switching over $\Q$]\label{lem:switchrankone}
Let $c$ be completely multiplicative with $|c(n)|=1$.
Fix a nonzero smooth $W$ supported in $(1,2)$. There cannot be,
for every $\epsilon>0$, constants $A\ge0$ and $C$ such that
for every modulus $q\ge1$, every Dirichlet character $\chi\bmod q$
(including imprimitive characters), $Y\ge q$ and $t\in\R$,
\[
 \left|\sum_{n\ge1}c(n)\chi(n)W(n/Y)n^{it}\right|
 \le C Y^{1/4}q^{1/4+\epsilon}(1+|t|)^A .
\]
\end{bridge}
\begin{proof}
Write $a_n=c(n)W(n/X)$ and
$E_q(t)=\sum_{b\bmod q}|\sum_{n\equiv b\bmod q}a_n n^{it}|^2$.
For $q<X$, separate the classes according to $g=(b,q)$.
Writing $n=gm$, the classes of $m$ are units modulo $q/g$.
By character orthogonality their contribution is the average of
the squared sums in the assertion at $(Y,q')=(X/g,q/g)$, since
$|c(g)g^{it}|=1$. Thus
\[
 E_q(t)\ll_\epsilon X^{1/2}q^{1/2+2\epsilon}(1+|t|)^{2A}
 \sum_{g\mid q}g^{-1-2\epsilon}
 \ll_\epsilon X^{1/2}q^{1/2+2\epsilon}(1+|t|)^{2A}.
\]
We need the exponent $A$ for only one fixed $\epsilon$ on the
small moduli. Take $\epsilon=1/8$ and an integer $B>A+2$.
Choose $0<\delta<1/4$ with $(2B+3)\delta<1$.
Put $H=X^\delta$, $Q=X/H$. For a nonnegative nonzero smooth
$U$ supported in $(1,2)$ consider $\sum_q U(q/Q)E_q(0)$.
Using the bound again with $\epsilon=\delta/8$ gives
$O(X^{1/2}Q^{3/2+\delta/4})=o(XQ)$. Its diagonal equals
$\sum_q U(q/Q)\sum_n|a_n|^2\gg XQ$ by Riemann sums.

In the off-diagonal put $d=|m-n|/q$. This bijective change of
divisor gives
\[
 \sum_{1\le d\le H}\ \sum_{m\equiv n\bmod d}
 a_m\bar a_n U\bigl(|m-n|/(dQ)\bigr).
\]
The added diagonal vanishes. On the support of the coefficients
write $u=\log(m/X)$, $v=\log(n/X)$. Multiply
$U(H|e^u-e^v|/d)$ by fixed smooth cutoffs in both variables equal to
one on $[0,\log2]$ and supported in $(-1,1)$, and extend with period
two. Its Fourier coefficients at $(j,k)$ are
\[
 \ll_B H^{2B}(1+|j|)^{-B}(1+|k|)^{-B}.
\]
Indeed the function vanishes near the diagonal, and integration by
parts $B$ times in each nonzero frequency introduces a factor $O_B(H^{2B})$
by the chain rule. The absolutely convergent Fourier series recovers
the function, for instance by Fej\'er summation. For each mode
Cauchy--Schwarz over the residue classes bounds the inner sum
without its Fourier coefficient by
$\sqrt{E_d(\pi j)E_d(-\pi k)}$. Summing the convergent series and
then the moduli gives $O(X^{1/2}H^{2B+7/4})=o(XQ)$.
This contradicts the diagonal lower bound.
\end{proof}

\begin{bridge}[Primitive twists suffice for the long sums]\label{lem:longrankone}
Let $c$ and $W$ be as in Lemma~\ref{lem:switchrankone}.
Fix a finite set of primes $S$. Suppose for every primitive Dirichlet
character $\chi$ of conductor $f$, including $f=1$, there is a product
\[
 D_\chi(s)=\prod_p(1-\lambda_{\chi,p}p^{-s})^{-1},
 \qquad |\lambda_{\chi,p}|\le1,\qquad
 \lambda_{\chi,p}=c(p)\chi(p)\quad(p\notin S,\ p\nmid f).
\]
Suppose each $D_\chi$ continues holomorphically with polynomial
growth on $-1/8\le\Re s\le2$, with growth constants allowed to
depend on $\chi$. Suppose also that for $a_\chi\in\{0,1\}$,
$0<N_\chi\ll_\eta f^{1+\eta}$ for every $\eta>0$ uniformly in
$\chi$, and $|\omega_\chi|=1$, the functions
\[
 \Lambda_\chi(s)=N_\chi^{s/2}\GR(s+a_\chi)D_\chi(s)
 \quad\text{satisfy}\quad
 \Lambda_\chi(s)=\omega_\chi\overline{\Lambda_\chi(1-\bar s)}
\]
where both sides are defined in the strip.
Then the forbidden bounds in Lemma~\ref{lem:switchrankone} hold.
Consequently these hypotheses cannot all hold simultaneously.
\end{bridge}
\begin{proof}
Fix $\epsilon>0$ and $0<b<\min(1/8,\epsilon/8)$.
On $s=-b+iv$ the dual Euler product is bounded by $\zeta(1+b)$.
The gamma quotient in absolute value is $O_b(1+|v|)$ uniformly
in the parity. Indeed put $z=(a_\chi-b+iv)/2$ and $h=1/2+b$.
Apart from a constant power of $\pi$ the quotient has modulus
$|\Gamma(z+h)/\Gamma(z)|$. This is
$|zB(z+h,1-h)/\Gamma(1-h)|$, and the beta integral is bounded in
absolute value by $B(\Re z+h,1-h)$ since both arguments have positive
real part. Hence
\[
 |D_\chi(-b+iv)|\ll_b f^{(1+b)(1/2+b)}(1+|v|).
\]

Let $\psi$ modulo $q$ be induced by $\chi$. For $\Re s>1$ the
Dirichlet series of $c\psi$ is $D_\chi(s)$ times
\[
 \prod_{p\mid q}(1-\lambda_{\chi,p}p^{-s})
 \prod_{p\in S,\ p\nmid q}
   \frac{1-\lambda_{\chi,p}p^{-s}}{1-c(p)\psi(p)p^{-s}}.
\]
To avoid poles of the second product, first omit \emph{all} primes
of $S$ from the sum. The correction is now the polynomial
$\prod_{p\mid q\ \mathrm{or}\ p\in S}(1-\lambda_{\chi,p}p^{-s})$.
On the left line its modulus is $\ll_{b,S}q^{2b}$, since
$1+p^b\le p^{2b}$ outside a fixed finite set.

For $Y\ge1$ insert Mellin inversion of $W(n/Y)$, initially on
$\Re s=2$, using the corrected series at $s-it$. The transform
$\widehat W(s)=\int_0^\infty W(x)x^{s-1}\,dx$ decays faster than
any inverse power of $|\Im s|$ uniformly on the strip, by repeated
integration by parts. Thus the horizontal integrals tend to zero
for each fixed twist and $t$. On moving to $\Re s=-b$, the integral
is bounded by
\[
 \ll_{b,S,W} Y^{-b} q^{2b} f^{(1+b)(1/2+b)}(1+|t|),
\]
using $1+|v-t|\le(1+|v|)(1+|t|)$. To restore the omitted primes,
write $n=dm$ with $d$ supported on $S$ and $m$ prime to $S$.
For $d\le Y$ apply this estimate at $Y/d$, dropping the factor
$(Y/d)^{-b}\le1$. For $Y<d<2Y$ only $m=1$ is possible.
There are $O_S((1+\log(2Y))^{|S|})$ possible $d$ in total.

Since $f\le q$ and $2b+(1+b)(1/2+b)\le1/2+4b$, the full sum is
$\ll_{b,S,W} Y^b q^{1/2+4b}(1+|t|)$.
For $Y\ge q$, use $Y^{b-1/4}\le q^{b-1/4}$ and $5b<\epsilon$.
This proves the required estimate.
\end{proof}

The important restriction here is the precise form of the local factors.
An abstract completion need not have a single real gamma factor
or degree at most one at the exceptional primes. To deduce a
Dirichlet match by contradiction one must establish the hypotheses
of Lemma~\ref{lem:longrankone}, or comparable bounds, whenever
there is no such match. No statement about the location of zeros
was needed for this implication.

\begin{bridge}[Reflection inside the positive half-plane]\label{lem:striprankone}
Keep $c,W,S$ as in Lemma~\ref{lem:longrankone}. For each primitive
$\chi$ of conductor $f$ suppose that
\[
 D_\chi(s)=\exp\left(\sum_p\sum_{k\ge1}
 \frac{a_\chi(p,k)}{kp^{ks}}\right)\qquad(\Re s>1),
\]
where $|a_\chi(p,k)|\le1$ and $a_\chi(p,k)=(c(p)\chi(p))^k$
for $p\notin S$, $p\nmid f$. Assume holomorphic continuation to
$\Re s>0$ with $\log^+|D_\chi(s)|$ of at most polynomial growth in
$|\Im s|$ on closed vertical strips there, possibly depending on $\chi$.
For arbitrarily small $0<b<1/8$ suppose, uniformly in $\chi,v$, that
\[
 |D_\chi(b+iv)|\le C_b f^{(1+b)(1/2-b)}
 (1+|v|)^{J_b}|D_\chi(1-b+iv)|,\qquad J_b\ge0.
\]
These assumptions also imply the forbidden bounds of
Lemma~\ref{lem:switchrankone}.
\end{bridge}
\begin{proof}
Fix such a $b$. For $\delta>0$ put
$F(s)=D_\chi(s)\exp(-\delta\cos(s-b))$ on $b\le\Re s\le1+b$.
The damping has modulus
$\exp(-\delta\cos(\Re s-b)\cosh(\Im s))$. Thus $F$ is bounded,
and the reflection inequality persists for $F$ because the damping
is stronger on the left than at $1-b$. Choose $A$ with
$A(1-2b)>J_b$ and put
\[
 M=\sup_{v\in\R}|F(b+iv)|(1+|v|)^{-A}.
\]
This number is finite and positive by the identity theorem.
On the right boundary $|F|\le\zeta(1+b)$ by absolute convergence.
For each real $v$ apply the maximum principle to
$F(s)\exp((s-b-iv)^2)$. Its left and right bounds are respectively
$L=C_A M(1+|v|)^A$ and $R=e\zeta(1+b)$, since
$(1+|u-v|)^A e^{-(u-v)^2}$ is bounded. Dividing by
$L^{1+b-s}R^{s-b}$ and sending the horizontal sides of a rectangle
to infinity gives at $1-b+iv$ the bound $L^{2b}R^{1-2b}$ for $F$.
Reflection and the supremum now give
\[
 M\ll_{b,A} f^{(1+b)(1/2-b)}M^{2b},
 \qquad M\ll_{b,A} f^{(1+b)/2}.
\]
The constants are independent of $\delta$. The same rectangle
argument at any intermediate point, followed by $\delta\downarrow0$,
gives polynomial vertical growth throughout the strip and the last
bound times $(1+|v|)^A$ on its left edge.

For $\psi\bmod q$ induced by $\chi$ multiply $D_\chi$ by
\[
 \exp\left(\sum_{p\in S\ \mathrm{or}\ p\mid q}\sum_{k\ge1}
 \frac{(c(p)\psi(p))^k-a_\chi(p,k)}{kp^{ks}}\right).
\]
This restores the series of $c\psi$ on $\Re s>1$. The correction
is holomorphic on $\Re s>0$ and on $\Re s\ge b$ has modulus at most
$\prod_{p\in S\ \mathrm{or}\ p\mid q}(1-p^{-b})^{-2}\ll_{S,b}q^b$,
since each factor is at most $p^b$ for sufficiently large $p$.
Mellin inversion as in Lemma~\ref{lem:longrankone}, now from $1+b$
to $b$, gives the bound
\[
 \ll_{S,b,W,A} Y^b q^{1/2+3b/2}(1+|t|)^A
\]
where the vertical integral converges by rapid decay and
$1+|v-t|\le(1+|v|)(1+|t|)$. Since $Y\ge q$, choose $5b/2<\epsilon$
to conclude.
\end{proof}

Thus neither continuation through zero nor a zero-free half-plane
is essential to this argument. For example, if a completion
$e^{r_\chi s+G_\chi(s)}D_\chi(s)$ with real $r_\chi$ has equal
moduli at $b+iv$ and $1-b+iv$, the reflection estimate follows from
\[
 r_\chi\le\tfrac{1+b}{2}\log f+O_b(1),\qquad
 \Re(G_\chi(1-b+iv)-G_\chi(b+iv))
 \le J_b\log(1+|v|)+O_b(1).
\]
The second bound follows directly for the normalized integral
\[
 G_\chi(s)=\int_0^\infty a_\chi(x)
 \frac{(s-1)e^{-x}+(e^{-sx}-e^{-x})/x}{1-e^{-2x}}\,dx,
 \qquad |a_\chi(x)|\le1,
\]
with measurable $a_\chi(x)$, independent of $s$. Here the real
variable coefficient is separate from the prime-power coefficients.
Indeed, the kernel vanishes at $s=1$ and its derivative is
$(e^{-x}-e^{-sx})/(1-e^{-2x})$. For $b\le\Re s\le R$, $R\ge2$,
the derivative is $O(\min(|s-1|,1/x))$ on $0<x\le1$ by integration
on the segment from $1$ to $s$ and the triangle inequality.
On $x\ge1$ it is $O(e^{-bx})$. These bounds justify integration and
differentiation on compact subsets of the right half-plane and yield
$|G_\chi'(s)|\ll_{b,R}1+\log(1+|\Im s|)$ by splitting the first
integral at $1/(1+|s-1|)$. Integrating horizontally proves the claimed
bound. Integrating instead from $1$ gives
$|G_\chi(s)|\ll_{b,R}(1+|s|)^2$, so the strip growth required of
$D_\chi$ follows whenever the completed function has finite order.
The remaining analytic ingredients include existence of the holomorphic
reflected completions and the bound for $r_\chi$.

\begin{bridge}[The conductor of a finite-order twist]\label{lem:rankonescale}
Let $\alpha$ be a fixed unitary character of a group with $\alpha^N=1$.
For each primitive Dirichlet character $\chi$ of conductor $f$ let
$\theta$ be a unitary character of the same group representing the twist.
Write $r_{\alpha\theta}=r_\chi$ in the completion above. Suppose the
real scales on the characters used below satisfy $r_{\bar g}=r_g$ and
$r_\theta=\tfrac12\log f+O(1)$. For $0\le j<N$ put $\beta=\theta\alpha^j$.
Require just the following upper bound with $B$ independent of $\chi,j$:
\[
 \sum_{i,k=1}^4 t_i t_k r_{g_i\bar g_k}\le B,\qquad
 (g_1,g_2,g_3,g_4)=(1,\alpha,\beta,\alpha\beta),\quad
 (t_1,t_2,t_3,t_4)=(1,-1,1,-1).
\]
Then $r_\chi=\tfrac12\log f+O_{\alpha,B}(1)$, with the calibration
constant understood. In particular the scale bound after
Lemma~\ref{lem:striprankone} holds for every $b>0$.
\end{bridge}
\begin{proof}
Set $s_j=r_{\theta\alpha^j}$ with indices modulo $N$. The two diagonal
blocks of size two each contribute $2(r_1-r_\alpha)$. Each cross
block contributes $2s_j-s_{j+1}-s_{j-1}$ by conjugation symmetry.
Thus for $d_j=s_j-s_{j-1}$,
\[
 d_j-d_{j+1}\le L,\qquad L=|B|/2+2|r_\alpha-r_1|.
\]
Starting at a maximum of $d_j$ and stepping forward to a minimum
gives $\max d_j-\min d_j\le(N-1)L$. Since $\sum_jd_j=0$,
$|s_1-s_0|\le(N-1)L$, including when $N=1$. Now $s_0=r_\theta$.
\end{proof}

Here the bound tests only $|(1-\alpha)(1+\beta)|^2$. Indeed,
\eqref{eq:maxcond} for these four characters at $y=4$ gives the
required inequality with $B=4C+16M$ if
$|K_4(g)-r_g|\le M$. The derivative estimate above gives such an
$M$ for all the normalized integrals with $|a_g|\le1$.
For the ordinary Dirichlet completion the normalization in
Subsection~\ref{sec:r3_conductors} gives
$r_\theta=\tfrac12\log f+(\GR'/\GR)(1+\delta_\chi)$
because the normalized integral has derivative zero at $1$.
Only two parities occur. The application requires the same calibration
on the chosen lifts. Lemma~\ref{lem:cyclicdet} supplies $N=2m$ for
$\alpha=\det r$ under its density and trace hypotheses. No comparison
of this determinant with a Dirichlet character enters the proof.
The upper bound on these squares and the reflected completions for
the determinant twists still require independent justification.
In particular the prime-conductor family in
Proposition~\ref{prop:conductors} alone does not cover these tests.

\begin{bridge}[Reflection and one local trace test]\label{lem:striptrace}
For each product $g=g_i\bar g_k$ in Lemma~\ref{lem:rankonescale}
use the functions $H_g,D_g,\mathcal G_{A_g}$ of
Subsection~\ref{sec:r3_positive}, with $|A_g|\le1$, $m_g\in\{0,1\}$,
and conjugate data for $\bar g$. Here $D_g$ is a logarithm.
Suppose there is a multiset $Z_g$ in $0\le\Re\rho\le1$, invariant
under $\rho\mapsto1-\bar\rho$, with $Z_{\bar g}=\overline{Z_g}$ and
$\sum_{\rho\in Z_g}(1+|\rho|^2)^{-1}<\infty$.
Require \eqref{eq:positiveformula} only on the open positive half-line,
replacing its left side by
$\sum_{\rho\in Z_g}\int\phi(x)e^{\rho x}\,dx$.
Then for real $r_g=r_{\bar g}$ the functions
$\Lambda_g(s)=e^{r_gs}H_g(s)$ have the entire continuation, growth
and reflection of Lemma~\ref{lem:r3_entire}.

Fix one even nonnegative smooth $h$ supported in $(-\log2,\log2)$
with $h(0)=1$. Put
\[
 T_g=\sum_{\rho\in Z_g}\int_\R h(x)e^{(\rho-1/2)x}\,dx .
\]
Then $T_g=2r_g+O_h(1)$ uniformly. In particular the inequality of
Lemma~\ref{lem:rankonescale} is equivalent, allowing a change of
constant, to
\[
 \sum_{i,k=1}^4 t_it_k T_{g_i\bar g_k}\le C_h
 \quad\text{as a one-sided upper bound, uniformly in $\chi,j$.}
\]
\end{bridge}
\begin{proof}
The cutoffs in Lemma~\ref{lem:r3_logsecond} still give
$(\log H_g)''(s)=-\sum_\rho(s-\rho)^{-2}$ on $\Re s>1$.
Indeed replacing $1/2$ by $\Re\rho$ in the cutoff estimates leaves
uniform exponential decay at infinity for each such $s$, and two
integrations by parts give domination by $C_s/(1+|\Im\rho|^2)$.
In the product of Lemma~\ref{lem:r3_entire} replace $it$ by
$w=\rho-1/2$, counting $w=0$ separately. The same quadratic
remainder bound proves convergence and subquadratic logarithmic
growth. Reflection permutes the factors by $w\mapsto-\bar w$,
leaving only the sign from the central zeros. As before, comparison
of second logarithmic derivatives leaves an exponential of an affine
function, and cancelling the real part of its slope gives the stated
$r_g$ and reflection.

For $a=3/2$ write $w=u+iv$. On the line $s=2+it$ this product gives
\[
 \Re\frac{\Lambda_g'}{\Lambda_g}(2+it)
 =\sum_{w}\frac{a-u}{(a-u)^2+(t-v)^2}.
\]
Indeed the real parts of the regularizing terms $1/w$ cancel in
reflected pairs and are absolutely summable since $|u|\le1/2$
away from the finitely many small $w$. The remaining slope is
purely imaginary. Put $k(x)=h(x)e^{a|x|}$ and
$\widehat k(t)=\int_\R k(x)e^{-itx}\,dx$.
Integration by parts twice on the two half-lines gives
$\widehat k(t)=O_h((1+t^2)^{-1})$, including the derivative jump.
Integrate the last display against $\widehat k(t)\,dt/\pi$.
The integral in absolute value for each summand is
$O_h((1+v^2)^{-1})$ by splitting at $|t|=|v|/2$ and using
$1\le a-u\le2$. Thus summation commutes with integration.
By Fourier inversion, using
$\int_\R e^{-b|x|}e^{-itx}\,dx=2b/(b^2+t^2)$ for $b>0$,
each contribution is
\[
 \int_\R k(x)e^{-(a-u)|x|}e^{ivx}\,dx
 =\int_\R h(x)e^{u|x|}e^{ivx}\,dx.
\]
Averaging over $u$ and $-u$ replaces $e^{u|x|}$ by $\cosh(ux)$,
so the total is exactly $T_g$.

On the Euler product side the constant $r_g$ contributes
$2r_g k(0)=2r_g$. The absolutely convergent series for $D'_g$
contributes zero since $k(\pm j\log p)=0$ for $j\ge1$.
The pole polynomial contributes $O_h(1)$, and the integral of
the archimedean derivative is uniformly bounded by the estimate
after Lemma~\ref{lem:striprankone}, since
$\log(2+|t|)/(1+t^2)$ is integrable. This proves the formula,
and $\sum_{i,k}|t_it_k|=16$ proves both implications.
\end{proof}

For $g=\alpha\theta$ with $m_g=0$ and the required prime data,
$D_\chi$ of Lemma~\ref{lem:striprankone} is $e^{D_g}$ on $\Re s>1$.
Dividing $\Lambda_g$ by the nonvanishing exponential of
$r_gs+\mathcal G_{A_g}(s)$ continues it holomorphically to $\Re s>0$.
Thus reflection here suffices with the scale estimate of
Lemma~\ref{lem:rankonescale}. For the trace bound, if
\eqref{eq:spectral} holds with the indicated strip sums for the
single test $\phi(x)=e^{-x/2}h(x)$, then \eqref{eq:maxtrace}
on $(\phi\circ x)|(1-\alpha)(1+\beta)|^2$ gives the upper bound
$16\int_\R\phi(x)(1+e^x)\,dx$ in the Haar normalization of
Section~\ref{sec:spectral}. The square vanishes at the identity.
The positive-half-line identity alone does not evaluate a test
nonzero at the origin. An independent construction of the symmetric
multisets with that identity and control of this last trace, together
with exclusion of poles for the unmatched twists, is still needed.

\begin{bridge}[One test for the determinant ratio]\label{lem:ratioone}
Let $h$ be primitive and nonmonomial. Suppose $r:H\to U(2)$ is
a continuous representation of a compact group, with $\tr r(x_p)=b_p$ at almost all
primes. Suppose also that a continuous unitary character $\theta$
of $H$ has $\theta(x_p)=\psi(p)$ there. Put $g=(\det r)\bar\theta$.
Then
\[
 \liminf_{u\downarrow0}
 \frac{\sum_{b_p\ne0}p^{-1-u}}{\log(1/u)}\ge\frac9{16}.
\]
Consequently $g$ is trivial if the positive-length identity of
Lemma~\ref{lem:striptrace} holds for this one character, with
$m_g=\int_H g\,dh$ for Haar probability, $|A_g|\le1$ and
$A_g(\log p)=g(x_p)$ at almost all primes. In this assertion the
spectral sum may use any nonnegative measure $\nu$ on the closed
critical strip with $\int(1+|\rho|^2)^{-1}\,d\nu(\rho)<\infty$.
Neither reflection nor integral multiplicities are required.
\end{bridge}
\begin{proof}
Omit finitely many primes throughout. Write $Y_p=|b_p|^2$ and
denote summation with weights $p^{-1-u}/\log(1/u)$ by $M_u$.
We have $0\le Y_p\le4$, and the good Satake parameters are unitary:
at nonzero trace their determinant equals $b_p/\bar b_p=\psi(p)$
for both pairs, and at zero trace they are opposite with product
of modulus one.

We claim
\[
 M_u(1)\to1,\quad M_u(Y)\to1,\quad M_u((Y-1)^2)\to1,\quad
 \liminf M_u(Y(Y-2)^2)\ge1.
\]
Indeed for any unitary cuspidal representation used here the
incomplete self Rankin--Selberg product has a simple pole at one,
as in the pole calculation of Lemma~\ref{lem:probeorth}.
Its logarithm at $1+u$ is $\log(1/u)+O(1)$, and all terms of degree
at least two total $O(1)$ by unitary Satake parameters and
$\sum_p\sum_{j\ge2}p^{-j}<\infty$. Apply this to the trivial
character, $\pi$ of $h$, and its adjoint, cuspidal in the
nonmonomial case \cite[\S2.2, p.~179]{KS}. The adjoint trace is
$Y_p-1$. For the cube twisted by $\omega_\pi^{-1}$ the trace is
$b_p(Y_p-2)$, giving the last claim if cuspidal. Otherwise the
nonmonomial cube identity in the proof of Theorem~\ref{th:polyhedral}
gives $Y_p\in\{0,1,4\}$, so $Y_p(Y_p-2)^2\ge Y_p$.
The pointwise inequality
\[
 Y(Y-2)^2\le4(Y-2)^2\mathbf1_{Y>0}
 =4(Y-1)^2-8Y+16\mathbf1_{Y>0}-4
\]
now gives the claimed lower bound.

At every nonzero trace $g(x_p)=1$, so
$\liminf\Re M_u(g(x_p))\ge 2(9/16)-1=1/8$.
On the other hand let $D_g$ be the Euler logarithm of
Subsection~\ref{sec:r3_positive}. The cutoff argument of
Lemma~\ref{lem:r3_logsecond} applies by integration against $\nu$,
as in Lemma~\ref{lem:striptrace}. It gives
\[
 u^2 D_g''(1+u)\longrightarrow m_g-\nu(\{1\}).
\]
Indeed the archimedean second derivative stays bounded near one,
and $u^2/(1+u-\rho)^2$ tends to $\mathbf1_{\rho=1}$,
bounded in modulus by $1$ on $|\rho|\le4$ and by $4/|\rho|^2$
elsewhere for $0<u<1$. Integrating twice gives
$D_g(1+u)/\log(1/u)\to m_g-\nu(\{1\})$: the error bounded by
$\epsilon/v^2$ on $u\le v\le v_0$ contributes at most
$\epsilon\log(v_0/u)$ after integration against $v-u$, and the
initial affine terms at $v_0$ are bounded. Higher prime powers
again contribute $O(1)$ before division. Thus $m_g\ge1/8$.
Translation invariance forces $g=1$, as required.
\end{proof}

This argument uses a lift of the known central character on the same
group as the trace. The positive-length identity must hold with
the Haar pole coefficient for the ratio itself. A formula for the
ordinary Dirichlet character alone does not give this compatibility.

\begin{bridge}[Prime measures in place of prime representatives]\label{lem:ratiomeasure}
Keep $h,H,r,\theta,g$ of Lemma~\ref{lem:ratioone}, but replace the
points and both matching conditions by probability measures $\mu_p$
on $H$ with
\[
 \int_H F\,d\mu_p=b_p,\qquad \int_H\theta\,d\mu_p=\psi(p),
 \qquad F=\tr r
\]
outside a finite set of primes. Suppose $r$ is irreducible. For
each $q=g,|F|^2$ require the positive-length identity as in
Lemma~\ref{lem:ratioone}, with its own nonnegative strip measure,
$m_q=\int_H q\,dh$, $A_q(\log p)=\int_H q\,d\mu_p$ and
$|A_q|\le\dim q$ (respectively $1,4$). Then $\det r=\theta$.
In particular the conclusion needs no pointwise prescription for
the determinant at zero traces.
\end{bridge}
\begin{proof}
Again $|b_p|\le2$. In fact the two roots of the good Hecke
polynomial have modulus one: divide them by a square root of
$\psi(p)$ to obtain product one and real sum in $[-2,2]$, since
$b_p=\psi(p)\bar b_p$. Thus the moment calculation of
Lemma~\ref{lem:ratioone} applies. Put
\[
 V_p=\int_H |F-b_p|^2\,d\mu_p=A_{|F|^2}(\log p)-Y_p.
\]
The endpoint calculation there works unchanged with the bound
four on the coefficients. Since $\int_H|F|^2\,dh=1$ by
irreducibility (averaging conjugation projects onto the scalars),
$\limsup M_u(V)\le1-1=0$. Thus $M_u(V)\to0$.

The equality for $\theta$ gives $\theta=\psi(p)$ almost surely
by zero variance. Using $F=(\det r)\bar F$ and
$b_p=\psi(p)\bar b_p$, we obtain
$|b_p||1-g|\le2|F-b_p|$ almost surely. In particular
\[
 Y_p(1-\Re A_g(\log p))\le2V_p .
\]
To avoid dividing by a small trace, take
\[
 P(Y)=1-\frac{(4-Y)(Y-2)^2}{16}
     =\frac{Y(Y-2)^2-4Y^2+16Y}{16}.
\]
On $[0,4]$ we have $0\le P(Y)\le1$ and $P(Y)\le5Y/4$
by expansion. Since $M_u(Y^2)\to2$, the same moments give
$\liminf M_u(P(Y))\ge9/16$. Writing $a_p=\Re A_g(\log p)$,
we have
\[
 a_p\ge 2P(Y_p)-1-P(Y_p)(1-a_p)
      \ge 2P(Y_p)-1-\tfrac52 V_p,
\]
where the first difference is $(1-P(Y_p))(1+a_p)$.
Hence $\liminf M_u(a)\ge1/8$, and the endpoint calculation
for $g$ proves the assertion.
\end{proof}

\begin{bridge}[A correlation suffices]\label{lem:ratiocorrelation}
In Lemma~\ref{lem:ratiomeasure} suppose the fourth symmetric
power is cuspidal. Retain the central character mean and the two
positive-length identities, but replace the trace mean by the
following condition for some $\tau\in\R$:
\[
 \limsup_{u\downarrow0}\left|\Re M_u\left(
 \bar b_p p^{-i\tau}\int_H F\,d\mu_p\right)\right|>\frac{\sqrt{15}}4 .
\]
Then $\tau=0$ and $\det r=\theta$. No bound on $|b_p|$ is assumed.
\end{bridge}
\begin{proof}
Write $Y_p=|b_p|^2$ and
\[
 B(Y)=\max\left\{0,1-\frac{((Y-2)^2-1)^2}{9}\right\}.
\]
For $Y\ge0$, $B(Y)\le1$ and $B(Y)\le8Y/3$, since the polynomial
inside the maximum is $8Y/3-Y^2((Y-4)^2+6)/9$.
We have $\liminf M_u(B(Y))\ge2/3$. Indeed, use just the
Euler logarithm calculation in the proof of
Theorem~\ref{th:c4_squarefree} for the polynomial $L(x)$ there.
The symmetric powers through four are cuspidal by the classification
in the proof of Theorem~\ref{th:polyhedral}. Thus the normalized sum
of $L(x_{p,k})$ with weights $1/(kp^{k(1+u)})$ divided by
$\log(1/u)$ tends to $1-(1-2+3-4+5)/9=2/3$.
Terms with $k\ge2$ contribute at most $o(1)$ because $L\le1$.
For $k=1$ we increase the summands by taking the positive part.
Also $\limsup M_u(Y)\le1$ by retaining just the first powers
in the nonnegative self Rankin--Selberg logarithm of $\pi$.

Take a sequence on which the real parts converge to $c$ with
$|c|>\sqrt{15}/4$. They are bounded by Cauchy--Schwarz and
$\limsup M_u(A_{|F|^2}(\log p))\le1$ as before. Along this sequence
\[
 V_p=\int_H|c p^{-i\tau}F-b_p|^2\,d\mu_p,\qquad
 \limsup M_u(V)\le c^2+1-2c^2=1-c^2 .
\]
Since $c$ is real, $Z=c p^{-i\tau}F$ satisfies
$Z=p^{-2i\tau}(\det r)\bar Z$. The same pointwise argument
therefore gives $Y_p(1-a_p)\le2V_p$ for
$a_p=\Re(p^{-2i\tau}A_g(\log p))$. Hence
\[
 a_p\ge2B(Y_p)-1-\tfrac{16}3 V_p,\qquad
 \liminf M_u(a)\ge\tfrac13-\tfrac{16}3(1-c^2)>0
\]
along the sequence. Apply the endpoint calculation of
Lemma~\ref{lem:ratioone} at $s=1+2i\tau+u$. The term from $(s-1)^{-2}$
survives multiplication by $u^2$ only for $\tau=0$. For the spectral
integral, $|u/(s-\rho)|\le1$ throughout the strip and
$|u/(s-\rho)|\le2/|\rho|$ for $|\rho|>2(2+2|\tau|)$ and $0<u<1$.
Thus dominated convergence and the same two integrations give
\[
 \lim_{u\downarrow0}M_u(a)
   =\mathbf1_{\tau=0}m_g-\nu_g(\{1+2i\tau\}).
\]
Positivity forces $\tau=0$ and $g=1$.
\end{proof}

In particular, suppose the auxiliary trace in Theorem~\ref{th:cor}
is $a_p=\int_H F\,d\mu_p$ and the other hypotheses of
Lemma~\ref{lem:ratiocorrelation} hold. Both alternatives give its
correlation condition at the selected frequency. Indeed, for a
sign $\epsilon=\pm1$ the unit-interval means of
$E_p=|a_p p^{-i\tau}-\epsilon b_p|^2$ tend to zero.
Thus $M_u(E)\to0$: on $n\le\log p<n+1$, $n\ge1$, the unnormalized
sum is at most $e^{-un}W_{n,1}(E)/n$, and
$\sum_{n\ge1}e^{-un}/n=-\log(1-e^{-u})$.
Likewise $M_u(Y)\to1$ by \eqref{eq:means}, using the lower
weight $e^{-u(n+1)}/(n+1)$ as well. Cauchy--Schwarz gives
$M_u(\bar b_p a_p p^{-i\tau})\to\epsilon$.
This identifies the frequency and determinant in either case.
It does not exclude the negative sign.

\begin{bridge}[The sign with compatible determinants]\label{lem:ratiosign}
Assume Theorem~\ref{th:cor}'s hypotheses, with
$a_p=\int_H F\,d\mu_p$, and the remaining hypotheses of
Lemma~\ref{lem:ratiocorrelation}. Write $L$ for the mixed
product in Theorem~\ref{th:cor} and $A$ for the auxiliary
self-product of Proposition~\ref{prop:r2_pole}. Suppose
\[
 M_u(|e_p-\psi(p)|)\to0,\qquad
 B(s)=D^S(s)A(s)L(s)\overline{L(\bar s)} .
\]
Assume $A$ is meromorphic near one with at most a simple pole,
$B$ continues holomorphically along $(1/2,1)$ from the right,
and $B(1/2+u)=O(u^{-\gamma})$ for some $\gamma<4$.
Then $a_p=b_p$ at almost all primes.
\end{bridge}
\begin{proof}
By Lemma~\ref{lem:ratiocorrelation} and the argument following it,
$\tau=0$. Suppose the negative alternative holds. Then $L$ has
a zero at one by Theorem~\ref{th:cor}'s pole calculation, so $B$
is regular there by Lemma~\ref{lem:self}. As in
Subsection~\ref{sec:r4_sign}, its nonnegative Dirichlet
coefficients give convergence to the right of $1/2$ and
\[
 \log B(1/2+u)\ge
 \tfrac12\sum_{p\notin S}
 \frac{|a_p^2+b_p^2-2e_p-2\psi(p)|^2}{p^{1+2u}} .
\]
Here only positivity and continuation enter the convergence
argument. No frequency of visits to the identity is needed.
The unit-interval limits for $|a_p|^2$ and $|b_p|^2$ give
$M_v(|a|^2),M_v(|b|^2)\to1$ by the preceding summation argument.
To compute the mean square in the last display,
let $N_v$ denote summation over $p\notin S$, $k\ge1$ with weights
$1/(kp^{k(1+v)}\log(1/v))$, and put $Z_{p,k}=x_{p,k}+2$
as in \eqref{eq:highermean}. Thus $Z_{p,1}=Y_p=|b_p|^2$.
By the same Euler logarithms used in Lemma~\ref{lem:ratiocorrelation},
\[
 N_v((Z-1)^2)\to1,\qquad N_v((Z^2-3Z+1)^2)\to1 .
\]
Since $N_v(1)\to1$ and $Z^4\ll1+(Z^2-3Z+1)^2$, we have
$N_v(Z^4)=O(1)$. The weight of $k\ge2$ tends to zero, so
Cauchy--Schwarz removes those terms from the first limit.
Thus $M_v(Y^2)\to2$ and $M_v(Y^4)=O(1)$.

Use the weighted norms $\|z\|_{j,v}=M_v(|z|^j)^{1/j}$.
The negative alternative gives $\|a+b\|_{2,v}\to0$.
Since $|a_p|\le2$ and $\|b\|_{8,v}=O(1)$, interpolation gives
$\|a+b\|_{4,v}\le\|a+b\|_{2,v}^{1/3}\|a+b\|_{8,v}^{2/3}\to0$.
Hence $\|a^2-b^2\|_{2,v}\to0$ by factoring, and
$\|e-\psi\|_{2,v}\to0$ by boundedness and the mean hypothesis.
Consequently the second power sum differs from
$2(b_p^2-2\psi(p))=2\psi(p)(Y_p-2)$ by $o(1)$ in this second norm.
Its squared norm tends to $4\lim M_v((Y-2)^2)=8$.
Taking $v=2u$ gives
$\liminf_{u\downarrow0}\log B(1/2+u)/\log(1/u)\ge4$,
a contradiction. The positive alternative proves the claim.
\end{proof}

If the auxiliary pairs are obtained from the matrices $r(x_p)$
with $\mu_p$ point masses, their determinants agree with $\psi(p)$
by Lemma~\ref{lem:ratiocorrelation}. For general measures, after
that lemma each matrix has determinant $\psi(p)$ almost surely.
Its mean trace divided by a square root of $\psi(p)$ lies in
$[-2,2]$, so a unitary pair with this mean trace and determinant
$\psi(p)$ exists. But at a zero mean trace the original pair
could have had a different determinant. The continuation assumptions
must be checked for the very pairs used in the sign test.

\begin{bridge}[Replacing the auxiliary self-product]\label{lem:ratioaux}
Keep the hypotheses of Lemma~\ref{lem:ratiosign} up to and
including $M_u(|e_p-\psi(p)|)\to0$. In place of the assumptions
on $A,B$, suppose that
\begin{enumerate}
\item the spectral measure for $q=|F|^2$ has only finitely many
support points in every compact set, and $A_q(2\log p)\ge0$
outside a finite set of primes,
\item $L$ continues holomorphically along $(1/2,1)$ from the right
and $|L(1/2+u)|=O(u^{-\delta})$ for some $0\le\delta<3/2$.
\end{enumerate}
Then $a_p=b_p$ at almost all primes. The spectral masses need
not be integers.
\end{bridge}
\begin{proof}
Suppose the negative alternative holds, so again $\tau=0$ and
$L$ has a zero at one. Let $S'$ be $S$ together
with the exceptions in the prime coefficient hypotheses. Write $U_{p,j}=u_p^j+v_p^j$. Replace $A$ in $B$ by
\[
 A_*(s)=\exp\left(D_q^{S'}(s)+R(s)\right),\qquad
 R(s)=\sum_{p\notin S'}\sum_{j\ge2}
 \frac{|U_{p,j}|^2-A_q(j\log p)}{jp^{js}},
\]
also multiplying $A_*$ by the original auxiliary self-factors
at $S'\setminus S$. They are regular and nonzero on $\Re s>0$
by unitarity. Here $D_q^{S'}$ is the
Euler logarithm of Subsection~\ref{sec:r3_positive} omitting $S'$.
Thus only the first powers change. By Cauchy--Schwarz,
$A_q(\log p)\ge |a_p|^2$, so the resulting product $B_*$
still has nonnegative Euler logarithm coefficients. In particular
the prime-square lower bound of Lemma~\ref{lem:ratiosign} is unchanged.

The correction $R$ is holomorphic for $\Re s>1/2$ by absolute
convergence. The second derivative formula in
Lemma~\ref{lem:striptrace} gives, near each real $s_0\in[1/2,1]$,
\[
 (D_q^{S'})''(s)=
 \frac{\mathbf1_{s_0=1}-\nu_q(\{s_0\})}{(s-s_0)^2}
 +\text{a holomorphic function}.
\]
Indeed the other spectral terms converge normally on a sufficiently
small disk by local finiteness and weighted summability. The omitted
Euler logarithms and the archimedean term are regular there.
This identity continues the germ from the right by two integrations.
In particular $\exp D_q^{S'}$ locally equals a nonvanishing holomorphic
factor times $(s-s_0)^{\nu_q(\{s_0\})-\mathbf1_{s_0=1}}$ on the
right of $s_0$, whenever reached along the real line.

At one the two mixed zeros cancel the two possible simple poles
from $D^S$ and $\exp D_q^{S'}$. Thus at each real point above $1/2$
reached from the right, $B_*$ either extends holomorphically or
tends to zero from the right, since any remaining nonintegral
exponent is positive. The nonnegative Dirichlet series converges
throughout $\Re s>1/2$. Otherwise at its real abscissa of convergence
the first possibility contradicts the Taylor argument in
Subsection~\ref{sec:r4_sign}, and the second contradicts the
constant coefficient one. The same reasoning excludes any intervening
zero on the interval of convergence. At $1/2$ the local description
shows that $\exp D_q^{S'}$ stays bounded.

By the fourth-norm convergence in Lemma~\ref{lem:ratiosign},
$M_v(|a|^4)\to2$. Hence $|U_{p,2}|^2=(|a_p|^2-2)^2$
has mean tending to two.
The terms $j\ge3$ of $R$ are bounded at $1/2$, so the sign
of $A_q(2\log p)$ yields
\[
 \limsup_{u\downarrow0}\frac{\Re R(1/2+u)}{\log(1/u)}\le1.
\]
As $D^S$ is regular at $1/2$, the corresponding limsup for
$\log B_*$ is at most $1+2\delta<4$, contradicting the unchanged
prime-square lower bound.
\end{proof}

In particular, in the second condition of Lemma~\ref{lem:ratioaux}
it suffices that the first product in \eqref{eq:reflection} continue
holomorphically along the real interval $[1/2,1)$ for all sufficiently
large $w$, with the same fixed $S$. Indeed, under the negative
alternative $\tau=0$ and some arbitrarily large $w$ satisfy
$\Re(a_w\bar b_w)<0$, since $M_v(a\bar b)\to-1$.
For any such $w$ the prefactor $a_w-b_w w^{s-1}$ is nonzero on
the real axis. Division therefore continues $C^S$ with bounded
values near $1/2$. The identity in the proof of Theorem~\ref{th:cor}
gives
\[
 L(s)=C^S(s)\prod_{p\notin S}(1-e_p\bar d_p p^{-2s})^{-1}.
\]
The product converges absolutely for $\Re s>1/2$ and has modulus
at most $\zeta(1+2u)$ at $s=1/2+u$. Thus $\delta=1$ suffices.
Continuation across the line $\Re s=1$ alone does not supply this
interval.

For the determinant take $c(p)=\det r(x_p)$ and assign the value
one at omitted primes. To use Lemma~\ref{lem:switchrankone} one must
prove the displayed bounds in the absence of a Dirichlet match.
In particular estimates only for primitive twists of fixed modulus
would not suffice. If a rank-one argument gives
$c(p)=\chi(p)p^{it}$ almost everywhere, then $t=0$: raising to a
common multiple $D$ of the two finite orders gives
$Dt\log p\in2\pi\Z$ for almost every prime. For $t\ne0$ two such
primes would have rationally proportional logarithms, contrary to
unique factorization.

\subsection{A compact example separating the hypotheses}\label{sec:r4_example}
\sectionopening{In this subsection, we construct elements $x_p\in\mathrm{SU}(2)$ whose traces lie in $\Z[\sqrt2]$, are equidistributed for the Sato--Tate measure and satisfy Hypothesis~\ref{hyp:scalar}, while Hypothesis~\ref{hyp:persist} fails at the other real embedding (Proposition~\ref{prop:counter}); they also satisfy Hypotheses~\ref{hyp:one}--\ref{hyp:power} (Corollary~\ref{cor:counter}). So the condition on translated intervals needs more than comparisons of powers at one prime at a time, and none of these hypotheses forces finite image. The example is recalled in Section~\ref{sec:selector}.}

The system below is an abstract system of polynomials. We do not
assert that it comes from an automorphic form.

\begin{prop}\label{prop:counter}
There are elements $x_p\in\mathrm{SU}(2)$, one for each prime, in the
standard two-dimensional representation, for which the following hold.
\begin{enumerate}
\item All power traces belong to $\Z[\sqrt2]$ and the inverse roots
are algebraic units. The conjugacy classes are dense and for every
continuous class function $P$ and $l>0$,
\[
 W_{X,l}(P(x_p))\ \longrightarrow\
 l\int_{\mathrm{SU}(2)}P(g)\,dg
\]
with normalized invariant measure.
\item Hypothesis~\ref{hyp:scalar} holds for the doubled real traces
$A_{p,j}=2\tr(x_p^j)$.
\item At the other real embedding $\tau$ of $\Q(\sqrt2)$ one has
$|\tau A_p|\asymp\sqrt p$ for all large $p$, and
Hypothesis~\ref{hyp:persist} fails.
\end{enumerate}
\end{prop}
\begin{proof}
\proofstep{A counting estimate}
For each large power of two $U$ use the finite set
\[
 \mathcal T_U=\{t\in\Z[\sqrt2]: |t|\le2,\quad
             \sqrt U/8\le\tau t\le\sqrt U/4\}.
\]
For fixed bounded intervals $I,J$ of positive length,
$\#\{t\in\Z[\sqrt2]:\ t\in I,\ \tau t\in\sqrt U J\}$ equals
\begin{equation}\label{eq:landmarkcount}
 \frac{|I|\,|J|}{2\sqrt2}\sqrt U+o(\sqrt U).
\end{equation}
Indeed write $t=a+b\sqrt2$. The condition
$t-2b\sqrt2\in\sqrt U J$ restricts $b$ to an interval of length
$|J|\sqrt U/(2\sqrt2)$, up to $O_I(1)$ values at the ends. For the
other $b$ the number of $a$ is the periodization of $\mathbf1_I$
at $b\sqrt2$. The mean of each nonconstant integer Fourier mode over
a block of consecutive $b$ tends to zero uniformly in the first
$b$ of the block, by the geometric sum. Approximation as in the proof
of Proposition~\ref{prop:scalar}, bounding indicators of intervals
above and below by continuous functions, gives the mean $|I|$. This
proves \eqref{eq:landmarkcount}.

\proofstep{The construction}
Consider the finite sequence in which each $t\in\mathcal T_U$ occurs
$\lfloor U^{1/8}\sqrt{4-t^2}\rfloor$ times. It has length
$\asymp U^{5/8}$, and its empirical probability measure tends to
$\sqrt{4-t^2}\,dt/(2\pi)$ on $[-2,2]$, by \eqref{eq:landmarkcount}
and a partition of $[-2,2]$ into short intervals. Assign its terms
cyclically to the primes $U\le p<2U$ in increasing order, writing
$t_p$ for the term assigned to $p$. Take $x_p$ diagonal with
determinant one and trace $t_p$. At the finitely many initial primes
take $x_p=I$. Integrality of the power traces and the unit assertion
follow from the polynomial $X^2-t_p X+1$.

\proofstep{Equidistribution}
On any subinterval of the block $U\le p<2U$, for a function $P$ of
the terms, the weighted sum of $P(t_p)$ differs from the empirical
mean of $P$ times the total prime weight by
$O(\|P\|_\infty U^{5/8}(\log U)/U)$. Indeed the unweighted partial
sums of the centered function are bounded by twice the length of the
sequence times $\|P\|_\infty$, so partial summation applies with the
decreasing weights $\mu(p)$. A fixed logarithmic interval meets a
bounded number of blocks. Since conjugacy classes are parametrized by
their trace, \eqref{eq:means} proves the asserted limiting law.

To identify the measure, write an element of $\mathrm{SU}(2)$ as
$\m{a}{b}{-\bar b}{\bar a}$ with $|a|^2+|b|^2=1$. Its trace is
$2\Re a$, and multiplication preserves the round measure of this
unit three-sphere by orthogonality. In the coordinates
$(\cos u,\sin u\,\omega)$, $\omega$ on the unit two-sphere, this
measure is proportional to $\sin^2u\,du\,d\omega$. The substitution
$t=2\cos u$ gives the density $\sqrt{4-t^2}\,dt/(2\pi)$. Its full
support also gives density of the conjugacy classes. The group is
connected, so all its continuous finite quotients are trivial.

\proofstep{A decomposition of the traces}
We verify Hypothesis~\ref{hyp:scalar} uniformly in the power and in
$s$. Take $B=32$, $Q=p^j$, and choose dyadic $U$ with
$Q/8<U\le Q/4$. For $p$ large, $2<\tau t_p\le\sqrt p/4$. The
larger root $\lambda_p$ for this embedding lies strictly between
$1$ and $\sqrt p/4$. Thus, writing $t=\tr(x_p^j)$, we have
\[
 |t|\le2,\qquad
 |\tau t|=\lambda_p^j+\lambda_p^{-j}\le 2(\sqrt p/4)^j
       \le \sqrt Q/2<2\sqrt U.
\]
We can write $t=512y+z$ with $y,z\in\Z[\sqrt2]$ satisfying
\[
 |y|,|z|\le1/4,\qquad
 |\tau y|,|\tau z|\le\sqrt U/64 .
\]
In fact choose $y$ with $|y-t/512|\le1/5120$ and
$|\tau y-\tau t/512|=O(1)$ uniformly in $t$. To do this write
$y=a+b\sqrt2$ and take a block of a fixed sufficiently large number
of consecutive $b$ beginning at
$\lfloor(t-\tau t)/(1024\sqrt2)\rfloor$. Its residues $b\sqrt2$
modulo one are $1/5120$-dense, by the uniform block argument
above applied to a fixed finite partition. Choose $a$ accordingly.
Then $z=t-512y$ has $|z|\le1/10$ and $|\tau z|=O(1)$, giving all
the required bounds for large $U$.

\proofstep{The scalar estimate}
If $\|2st-1/B\|_{\Z}<B^{-4}$, then for at least one of $v=y,z$,
\[
 \|2sv\|_{\Z}\ge (1/B-B^{-4})/513>2B^{-4}.
\]
For each $w\in\Z[\sqrt2]$ with $|w|\le1/2$ and
$10\sqrt U/64\le\tau w\le14\sqrt U/64$, both $w,w+v$ belong to
$\mathcal T_U$ and have absolute value at most one. By the triangle
inequality modulo one, at least one $t'\in\{w,w+v\}$ has
$\|2st'\|_{\Z}\ge B^{-4}$. By \eqref{eq:landmarkcount} this gives
$\gg\sqrt U$ distinct such values $t'$, since any value occurs in at
most two pairs. Each occurs $\gg U^{1/8}$ times in the sequence.

Therefore the proportion of terms $t'$ of the sequence with
$\|2st'\|_{\Z}\ge B^{-4}$ is bounded below by an absolute positive
constant. Partial summation as above, uniform for indicators, and
\eqref{eq:means} with $l=\log 2$ give a positive lower bound on the
weight of the corresponding primes $q$ in this block. All satisfy
$1/2\le\log Q-\ell_q\le\log8$. One fixed large $C$ works for
\eqref{eq:scalar}.

\proofstep{Failure of persistence}
Finally the traces generate $\Q(\sqrt2)$ because their conjugates
grow while the original traces are bounded. We have
$|\tau A_q|\asymp\sqrt q$. With $Y_i=e^{X_i/2}$ for any $X_i\to\infty$
the initial mass condition holds by \eqref{eq:means}. At a fixed
large $p$ the products in \eqref{eq:shifttrans} are at most
$O(e^{W/2}(\lambda_p/\sqrt p)^{kn})$, tending to zero.
Increasing $p_0$ to exclude the initial blocks proves the failure
of persistence.
\end{proof}

The second moment of the standard trace is one, by integrating $t^2$
against the density above (put $t=2\cos u$). For the doubled trace it
is four. The missing hypothesis must distinguish the elements $x_p$
more finely than these averages over conjugacy classes and the
scalar comparisons.

\begin{cor}\label{cor:counter}
The polynomials of Proposition~\ref{prop:counter}, with $\mathcal P$
all primes, also satisfy each of Hypotheses~\ref{hyp:one}--\ref{hyp:power}
for the projection \eqref{eq:realproj}.
\end{cor}
\begin{proof}
\proofstep{Four differences}
Here $g_{p,r}=\tr(x_p^r)$ is real. We prove that for $s\ge1$,
$Q=p^r\ge e^{K s}$ with a sufficiently large absolute $K$,
and any deletion of at most $2\sqrt Q$ primes, there exist
four remaining primes $q_i<Qe^{-s}$ such that
\begin{equation}\label{eq:fourshift}
 g_{p,r}=h(g_{q_1}-g_{q_2})+(g_{q_3}-g_{q_4}),
 \qquad h=\lceil1024e^{s/2}\rceil .
\end{equation}
The primes need not be distinct. Choose a dyadic
$Qe^{-s}/4<U\le Qe^{-s}/2$. For $t=g_{p,r}$ we have $|t|\le2$
and $|\tau t|\le2\sqrt Q$, also at the initial primes. As in
the preceding proof write $t=hy+z$ with
$|y|,|z|\le1/4$ and $|\tau y|,|\tau z|\le\sqrt U/64$.

For uniformity in $s$ the approximation now needs
$|y-t/h|\le1/(10h)$ and $|\tau y-\tau t/h|\ll h$.
Indeed write $(1+\sqrt2)^j=a_j+b_j\sqrt2$ and choose the first
$j\ge1$ with $b_j\ge40h$. Then $b_j\le120h$ since
$b_{j+1}=a_j+b_j\le3b_j$, and $a_j^2-2b_j^2=\pm1$.
Thus $(a_j,b_j)=1$ and
$|\sqrt2-a_j/b_j|<1/b_j^2$. Any block of $b_j$ consecutive
multiples of $\sqrt2$ modulo one is within $1/b_j$ of a translate
of the grid $b_j^{-1}\Z$, by comparing the displacements from the
first term. Use such a block starting at
$\lfloor(t-\tau t)/(2h\sqrt2)\rfloor$ for the coefficient of
$\sqrt2$ in $y$ and adjust its integer coefficient. This gives
the asserted approximation. Since $|\tau t|/h\le\sqrt U/256$
and $|\tau z|\ll h^2$, the bounds follow on increasing $K$.

\proofstep{Surviving primes}
Each of $v=y,z$ can be written as $(w+v)-w$ using any of the
$\gg\sqrt U$ choices of $w$ in the central rectangle of the
preceding proof. Both values have absolute value at most one.
Every such value occurs at $\gg U^{1/2}/\log U$ primes in the block.
In fact there are $\gg U/\log U$ primes by \eqref{eq:means}, the
sequence has length $\asymp U^{5/8}$, and each full cycle contains
$\gg U^{1/8}$ copies. Thus deleting $2\sqrt Q$ primes removes
all primes of at most $O(\sqrt{Q/U}\log U)$ central values.
For sufficiently large $K$ this is less than half the number of
available pairs for each $v$, since $\sqrt Q\log U/U\ll
e^s(\log Q)/\sqrt Q$. Hence both differences survive, proving
\eqref{eq:fourshift}.

\proofstep{The three hypotheses}
At any step $j$ in the hypotheses of
Section~\ref{sec:samplecriterion} and for any finite nonempty set
$V$ of real numbers, \eqref{eq:fourshift} gives
\[
 \log N_j(V,g_{p,r})
 \le \sum_{i=1}^4\log N_j(V,g_{q_i})
        +\frac{H_j}{\log b}\log(2h+7).
\]
Indeed in each coordinate the error from taking the same integer
combination of rounded values is at most $h+3/2$, and reduction
modulo $b$ respects the integer combination. The last term is
$o(H)$ at fixed $s$.

Choose $\eta=1/16$. In Hypothesis~\ref{hyp:one} use $r=1$
and delete the exceptional primes allowed there at $p$. For
$p\ge e^{Ks}$, the separation condition \eqref{eq:sep} would give
$H\le4\eta H+o(H)$. Therefore only smaller primes can occur, and
their total logarithmic weight is at most $e^{Ks}Ks\le e^{Cs}$ for
a fixed sufficiently large $C$.

In Hypothesis~\ref{hyp:flag} take a step with $H_j-H_{j+1}\ge H/L$,
use \eqref{eq:fourshift} with its parameter $s$ equal to $1$, and again delete the
exceptional primes of that step. The requirement for $\ell_q<\ell_p$
alone would imply $H/L\le4\eta L^{-8}H+o(H)$, impossible for fixed
$L$ and sufficiently large $H$. All primes $p$ of $T$ are large once
$X$ is large.

Finally in Hypothesis~\ref{hyp:power} take this parameter equal to $1$ and $Q=p^r$
sufficiently large. All four primes lie in the range $q\le p^{2r}$
after deleting the exceptions, leading again to $H\le4\eta H+o(H)$.
All error bounds are uniform in the deleted sets and in the tuples.
\end{proof}

In particular a compact parameter, the three sampling estimates,
Hypothesis~\ref{hyp:scalar}, integrality and even the full
distribution of conjugacy classes do not by themselves force finite
image. The example makes no assertion about the analytic
continuations or the geometric origin of an actual Hecke system.

\section{Comparison with an arbitrary Frobenius class function}
\label{sec:frobclass}
\sectionopening{In this section, we show that if the normalized coefficients $b_p$ are approximated, in the sense of \eqref{eq:frerror}, by the values $f(\sigma_p)$ of an arbitrary class function $f$ on a finite Galois group, then all Hecke eigenvalues are cyclotomic integers (Theorem~\ref{th:frobclass} and Corollary~\ref{cor:frobclass}); the key formula is \eqref{eq:jensenfr}. Subsections~\ref{sec:gaussvary}--\ref{sec:pairpacket} give criteria in which the Galois group may vary, applying \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu} (see also \cite[Thm.~1.1, p.~1]{AP}), or Hypothesis~\ref{hyp:artinhol}, as stated there (Theorems~\ref{th:gaussvary} and~\ref{th:packets}, Propositions~\ref{prop:gausssigned}, \ref{prop:score} and~\ref{prop:pairpacket}).\par
Subsections~\ref{sec:compactmarks}--\ref{sec:realmarks} reduce the existence of a degree-two Galois representation to an energy estimate on five sampled primes (Propositions~\ref{prop:fivemarks}, \ref{prop:markprojection}, \ref{prop:orbitmarks} and~\ref{prop:classicalpairs}). Subsections~\ref{sec:r5_arch} and~\ref{sec:r5_matrix} prove that the spectral parameter vanishes (Corollary~\ref{cor:arch}) and treat matrix coefficients on a profinite group (Proposition~\ref{prop:matrix}), and Subsections~\ref{sec:separate} and~\ref{sec:oneaverage} extend Theorem~\ref{th:frobclass} to the families of Section~\ref{sec:fields} over a number field, first place by place (Theorem~\ref{th:separate}) and then with one trace for each rational prime (Theorem~\ref{th:rattraces}).\par
Theorem~\ref{th:frobclass} is used in Section~\ref{sec:towermom}, formula \eqref{eq:jensenfr} and Theorem~\ref{th:separate} in Section~\ref{sec:eight}, and Subsection~\ref{sec:markprojection} in Sections~\ref{sec:newtonrank} and~\ref{sec:projectiontower} and in Subsection~\ref{sec:geometricpower}.}

For algebraicity it suffices that the traces depend on one finite
Galois group. No choice of matrices, no integer multiplicities of
irreducible characters and no compatibility with powers is required.
The hypothesis is a vanishing normalized error along one sequence.
This allows complex coefficients in a sum of logarithmic derivatives
and avoids the integrality of the divisor used in
Proposition~\ref{prop:sparse}.

\begin{thm}\label{th:frobclass}
Let $L/\Q$ be finite Galois with group $G$ of exponent $N_G$,
and let $f:G\to\C$ be any function constant on conjugacy classes.
Suppose that over the primes $p\nmid M$ unramified in $L$, with
arithmetic Frobenius class $\sigma_p$,
\begin{equation}\label{eq:frerror}
 \liminf_{u\downarrow0}
 \frac{\sum_p |b_p-f(\sigma_p)|p^{-1/2-u}}{\log(1/u)}=0.
\end{equation}
It suffices to have equality $b_p=f(\sigma_p)$ outside a set
of counting function $o(x^{3/7}/\log x)$.
Then every inverse root of every $Q_p$, including at the level
primes, is an $N_G$th root of unity. All normalized Hecke eigenvalues
on $h$ and its degeneracy images lie in $\Z[\zeta_{N_G}]$.
In particular the case $p\parallel M$ with descending character
cannot occur. Moreover $f(1)=2$, and at every prime unramified
in $L$ the degree of $Q_p$ is two and
\[
 f(\sigma_p^j)=\alpha_p^j+\beta_p^j\qquad(j\ge1).
\]
\end{thm}

\begin{proof}
The counting assertion follows from the last paragraph of the proof
of Proposition~\ref{prop:sparse}, since $f$ is bounded. The second
sum in its H\"older bound is now $o(\log(1/u))$. Indeed the dyadic
blocks beyond any fixed large cutoff have the same majorant times
an arbitrarily small constant, and the initial blocks are bounded.

\proofstep{The functions used in the comparison}
Write $f=\sum_i c_i\chi_i$, a finite complex linear combination of
characters of representations $\rho_i$ induced from one-dimensional
characters of cyclic subgroups. These span the class functions.
Indeed, for $g\in G$, express the indicator of $g$
on $H=\langle g\rangle$ using the characters of $H$ by finite Fourier
inversion. Inducing one of these characters $\theta$ gives at $x$
the value
\[
 \frac1{|H|}\sum_{\substack{y\in G\\y^{-1}xy\in H}}
                  \theta(y^{-1}xy),
\]
by summing over the fixed cosets of $x$ on $G/H$. The same expression
with the indicator is $|C_G(g)|/|H|$ on the class of $g$ and zero
elsewhere, where $C_G(g)$ is its centralizer. This proves the claim.

\proofstep{The comparison function}
Use the Artin completions $\Lambda_i$ of these representations as in
Proposition~\ref{prop:comparison}, with the two gamma multiplicities
now summing to $\dim\rho_i$. Put
\[
 D(s)=\frac{\Lambda_h'}{\Lambda_h}(s)
       -\sum_i c_i\frac{\Lambda_i'}{\Lambda_i}(s).
\]
Each term has at most simple poles. At every point $z$ its residue
before weighting is the order of a meromorphic function, counting
poles negatively. For each of the completed functions the orders
at $z$ and $1-\bar z$ coincide by its own functional equation.
Consequently the residues of $D$ at those two points are equal,
even though $c_i$ need not be real. We will never raise a meromorphic
function to a complex power.

\proofstep{Growth}
Each $\Lambda_i$
is a quotient of entire functions $F$ with
\[
 \log^+|F(s)|\ll_F(1+|s|)^{3/2}.
\]
For induction from $H$
use the abelian extension $L/L^H$. Its one-dimensional character
corresponds to a finite order Hecke character of $L^H$ by
\cite[Ch.~V, Thms.~3.5--3.6]{CFT}, with arithmetic Frobenius at
unramified primes. Induction preserves the completed Artin $L$-function
\cite[Thms.~2.5.9, 2.6.2, 2.8.17 and 2.9.2]{Snyder}.
For the growth assertion even equality of the finite Euler products
outside finitely many places suffices. At an unramified $p$, an
orbit of $\sigma_p$ on $G/H$ of length $d$ corresponds to a prime
of residue degree $d$ of $L^H$. Indeed the embeddings of $L^H$
in $L$ correspond to these cosets, and reduction gives the residue
embeddings with Frobenius permuting the $d$ choices above that
prime. Equivalently one can take a primitive integral generator
and reduce its conjugates away from its discriminant
\cite[Thm.~3.41]{Milne}. The induction matrix around this orbit
has multiplier $\theta(y^{-1}\sigma_p^d y)$, so its factor
$1-\theta(y^{-1}\sigma_p^d y)p^{-ds}$ is exactly the finite
polynomial for that prime.

For a finite order Hecke character the completion after multiplication
by $s(s-1)$ in the trivial case is entire of order one
\cite[\S2, (2.3), pp.~4--5]{TZ}. Here the rank is one, the character
is unitary and trivial on the connected positive real scalars,
and the only poles to restore are those at zero and one for the
trivial character. A complex gamma factor equals $\GR(s)\GR(s+1)$ by duplication.
At real places finite order allows just the two signs.
Finite changes in Euler factors and conductor give quotients
of entire functions of at most exponential type. Any difference of
gamma factors also satisfies this growth bound, since the
reciprocal gamma function has the indicated bound by its product
\[
 1/\Gamma(z)=z e^{\gamma_0 z}\prod_{n\ge1}(1+z/n)e^{-z/n},
\]
with Euler's constant $\gamma_0$. Indeed for $n>2|z|$ the log tail
is $O(\sum |z|^2/n^2)$, and the upper log bound for the first terms
is $O((1+|z|)\log(2+|z|))$. The product follows directly by writing
the Euler limit for $\Gamma$ used in Section~\ref{sec:correlation}.
For $\Lambda_h$ the same growth bound follows from the Mellin integral
in Lemma~\ref{lem:fe}. The integrand apart from the Mellin power
decays like $O(e^{-c y})$ at infinity and $O(e^{-c/y})$ at zero
for some $c>0$ by the Fourier expansions. For $y\ge1$ bound
$y^{|s|+1}e^{-cy/2}$ by its maximum and integrate $e^{-cy/2}$,
and at zero first substitute $1/y$. The resulting logarithmic bound
is again $O((1+|s|)\log(2+|s|))$.

\proofstep{The boundary of absolute convergence}
Let $s_{p,j}$ denote the $j$th power sum of the inverse roots of
$Q_p$ at any prime, with empty sum zero. Write
\[
 u_{p,j}=s_{p,j}-\sum_i c_i
 \tr\big(\rho_i(\mathrm{Frob}_p)^j\mid V_i^{I_p}\big).
\]
The logarithm of the finite part in the comparison, initially far
to the right by expanding each Euler logarithm separately, is
\[
 P(s)=\sum_{p,j\ge1}\frac{u_{p,j}}{j p^{js}}.
\]
It converges absolutely for $\Re s>1/2$. To prove this and its boundary
behavior, take a sequence $u\downarrow0$ attaining the limit zero
in \eqref{eq:frerror}. Ignore finitely many primes where the logarithm
series are regular on the line by Lemma~\ref{lem:half}.
In the remaining Euler logarithms of $h$ replace $Q_p$ by
$1-f(\sigma_p)X+\psi(p)X^2$. By the power series norm estimate in
Proposition~\ref{prop:sparse} the total contribution to the
absolute sum on $\Re s=1/2+u$ is at most $2\sum_p |b_p-f(\sigma_p)|p^{-1/2-u}
=o(\log(1/u))$ along the sequence.
The transformed first terms vanish in the difference. All inverse
roots in the modified expression are uniformly bounded, so terms
with $j\ge3$ converge absolutely even on the line after discarding
finitely many further primes. The second power difference is now
\[
 f(\sigma_p)^2-2\psi(p)-f(\sigma_p^2).
\]
It is a bounded class function of Frobenius in
the compositum of $L$ and $\Q(\zeta_M)$, since arithmetic Frobenius
raises $\zeta_M$ to the $p$th power. These terms are absolutely
summable with the indicated weights for $\Re s>1/2$. The asserted
absolute convergence holds in the whole open half-plane by
monotonicity of the absolute sums.

\proofstep{The values on the boundary}
For each fixed $t\ne0$ along the chosen sequence we have
\begin{equation}\label{eq:vanishfr}
 P(1/2+u+it)=o(\log(1/u)).
\end{equation}
Only the bounded class function at $j=2$ needs proof.
For each conjugacy class in the compositum, subtract its proportion
from the indicator. The partial sum to $x$ of this difference is
$o(x/\log x)$ by Chebotarev \cite[Thm.~8.31]{Milne} and
$\pi(x)\ll x/\log x$. The latter bound follows from
\eqref{eq:means} by summing the dyadic counts down to $\sqrt x$.
Partial summation against $x^{-1-2u-2it}$ gives $o(\log(1/u))$,
since
$\int_2^\infty x^{-1-2u}\,dx/\log x=O(\log(1/u))$
by splitting at $e^{1/u}$. The constant part contributes $O_t(1)$
by the Euler logarithm of $\zeta(1+2u+2it)$, since its higher powers
converge absolutely there and $\zeta$ is regular and nonzero at
$1+2it$ by the argument of Proposition~\ref{prop:means}.
This gives \eqref{eq:vanishfr}.

In the right half-plane $\Re s>1/2$, $D$ is the sum of $P'(s)$,
a constant and logarithmic derivatives of gamma factors regular
there. Thus it has no poles there, and reflection of residues gives
the same on the left. At $z=1/2+it$ integration of the local Laurent
expansion of $D$ gives
\[
 P(z+u)=(\operatorname{res}_z D)\log u+O_z(1).
\]
Equation \eqref{eq:vanishfr} leaves just a possible pole at $1/2$.

\proofstep{Recovering the prime powers}
For any entire function $F$ of the growth just established and
$s$ with $F(s)\ne0$ we have
\begin{equation}\label{eq:jensenfr}
 (F'/F)'(s)=-\sum_\rho\frac{1}{(s-\rho)^2}
\end{equation}
with absolute convergence and multiplicities.

To prove \eqref{eq:jensenfr}, center the disk at $s$ and take radii $R$ avoiding zeros on the
circle. Divide $F(s+z)$ by the product over $w=\rho-s$, $|w|<R$,
of $R(z-w)/(R^2-\bar w z)$. These factors have modulus one on
the boundary. The quotient has an analytic logarithm on the closed
disk, whose real part at zero is
\[
 \log|F(s)|+\sum_{|w|<R}\log(R/|w|).
\]
By the boundary mean this is at most $O_s(R^{3/2})$.

Using radii
between $2R$ and $3R$ gives $O_s(R^{3/2})$ zeros inside radius
$R$, proving summability by dyadic grouping. The mean absolute
value of the real part on the boundary is also $O_s(R^{3/2})$,
by its upper bound and the lower bound on its mean. Its second
Fourier coefficient bounds the second derivative of that logarithm
at zero by $O_s(R^{-1/2})$. The correction terms from
$R^2-\bar w z$ contribute at most $\sum_{|w|<R}|w|^2/R^4
=O_s(R^{-1/2})$. Letting $R$ tend to infinity proves
\eqref{eq:jensenfr}. For a quotient take differences.

Apply this formula to the terms of $D$. Absolute convergence allows
regrouping by point, and the coefficients are exactly the residues
computed above. Hence
\[
 D'(s)=-\frac{\operatorname{res}_{1/2}D}{(s-1/2)^2}.
\]
On a fixed line far to the right each $(\GR'/\GR)'(s+e)$ tends
to zero as $|\Im s|\to\infty$ by the absolutely dominated series
$\sum_{n\ge0}(s+e+2n)^{-2}$ for $e=0,1$. We conclude that
\[
 P''(s)=\sum_{p,j\ge1}j(\log p)^2 u_{p,j}p^{-js}
          \ \longrightarrow\ 0
\]
on this line as $|\Im s|\to\infty$. Multiplying by
$e^{it j_0\log p_0}$ and averaging over $s=\sigma+it$,
$-T\le t\le T$, extracts the term for $(p_0,j_0)$ by absolute
convergence and unique factorization. Thus $u_{p,j}=0$ for
every $p,j$.

\proofstep{Roots of unity}
At any prime the power sums on the Artin side are periodic in
$j$ of period $N_G$, including on inertia invariants. If the
distinct nonzero inverse roots on the other side are $\gamma_a$
with multiplicities $m_a$, we obtain
\[
 \sum_a m_a(\gamma_a^{N_G}-1)\gamma_a^j=0\quad(j\ge1).
\]
For $k$ distinct roots the equations with $1\le j\le k$ have
coefficient matrix given by an invertible Vandermonde matrix
times an invertible diagonal. Thus every
$\gamma_a^{N_G}=1$. At any common good prime, $j=N_G$ gives
$f(1)=2$. At every unramified prime of $L$ the same index now
gives degree two, and every $j$ gives the asserted power identity.
The primitive and degeneracy calculations of Section~\ref{sec:old} finish
the proof. In particular a descending character with $p\parallel M$
would have $|b_p|=p^{-1/2}$, impossible here.
\end{proof}

\begin{cor}\label{cor:frobclass}
Suppose $T$ is a fixed finite set of possible complex values outside
$o(x^{3/7}/\log x)$ primes up to $x$. It suffices for the cyclotomic
conclusion of Theorem~\ref{th:frobclass} to know that an injective
map $\iota$ of $T$ into some set takes $b_p$ to a function of $\sigma_p$ on a finite
Galois group outside the same exceptional set. In particular
$\iota$ can be reduction at one prime that separates the elements of $T$.
Neither a group representation nor the cubic separation of
Theorem~\ref{th:oneprime} is needed here.
\end{cor}
\begin{proof}
Every class occurs outside the exceptions by Chebotarev, so the
class function $\iota(b_p)$ takes its values in $\iota(T)$.
Compose it with the inverse of $\iota$ on $\iota(T)$ and apply
Theorem~\ref{th:frobclass}.
\end{proof}

The theorem also constrains the values of $f$. For example,
the negative of a character of degree two cannot satisfy
\eqref{eq:frerror}, since its value at the identity is $-2$.
More precisely, the proof gives the following.

\begin{lem}\label{lem:r5_values}
Under the hypotheses of Theorem~\ref{th:frobclass}, for every
$g\in G$ there is an unordered pair $\{\alpha,\beta\}$ of $N_G$th
roots of unity with $f(g^j)=\alpha^j+\beta^j$ for all $j\ge1$; in
particular $f(g^{-1})=\overline{f(g)}$. At every prime $p$, including
the ramified ones,
\[
 s_{p,j}=\frac1{|I_p|}\sum_{i\in I_p} f(\varphi_p^j i)\qquad(j\ge1),
\]
where $\varphi_p$ is a lift of Frobenius and $I_p$ is inertia.
Moreover $P$ vanishes identically and $D$ has no residue at $1/2$.
\end{lem}
\begin{proof}
For the first assertion take any unramified prime $p$ with
$\sigma_p$ the class of $g$, which exists by Chebotarev, and use the identity
$f(\sigma_p^j)=\alpha_p^j+\beta_p^j$ of Theorem~\ref{th:frobclass};
then $f(g^{-1})=f(g^{N_G-1})=\bar\alpha+\bar\beta$. Averaging over
$I_p$ in each $\rho_i$ projects onto its invariant space, so the
displayed formula is the identity $u_{p,j}=0$ proved there. Hence
$P=0$, and the residue of $D$ at $1/2$ vanishes by the relation
$P(z+u)=(\operatorname{res}_z D)\log u+O_z(1)$ at $z=1/2$.
\end{proof}

We have not shown that $f$ itself is a character of $G$. Nor does
a finite set of possible traces furnish a partition of the primes
by Frobenius classes.

\subsection{A Gaussian comparison on varying finite Galois extensions}
\label{sec:gaussvary}
\sectionopening{In this subsection, applying the conclusion of \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu} (see also \cite[Thm.~1.1, p.~1]{AP}), including the location of the zeros, we prove Theorem~\ref{th:gaussvary}: a primitive threshold form $h$ has a finite Galois match if and only if the Gaussian sums $Z_h$ over its zeros are approximated by nonnegative combinations $L_w$ of the corresponding sums for Artin $L$-functions, where the finite Galois group may change along the approximation. The uniform estimates for Artin $L$-functions needed for this are proved in Lemma~\ref{lem:artinuniform}. The theorem and its notation are used in Subsections~\ref{sec:signedprofiles}--\ref{sec:packets}.}

One need not find a single finite Galois extension in advance.
We give two equivalent approximation problems in which the
extension may change along the sequence. One uses only a sequence
of arguments accumulating at zero. The other controls only the
positive part of a difference on an expanding interval.
The contribution of Artin $L$-functions of high degree or conductor
is controlled by the comparison at zero alone.

By \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu},
applied with $F=\Q$ (see also \cite[Thm.~1.1, p.~1]{AP}), for every finite-image
representation $\sigma$ of $G_\Q$ the function $F_\sigma$ defined below is entire and all its zeros
lie on $\Re s=1/2$; in particular it is nonzero at $0$ and $1$. We call this the input of this subsection. No assertion
on the zeros of the Maass $L$-function is used.

For a finite-image
complex representation $\sigma$ of $G_\Q$, put
\[
 d_\sigma=\dim\sigma,\quad m_\sigma=\dim\sigma^{G_\Q},\quad
 A_\sigma=d_\sigma+\log N(\sigma),\qquad
 F_\sigma(s)=[s(s-1)]^{m_\sigma}\Lambda_\sigma(s).
\]
All such representations here are continuous. We use the Artin
conductor and completion of Proposition~\ref{prop:comparison},
in arbitrary rank. Thus $F_\sigma$ is entire with zeros
$1/2+i\gamma$, counted with multiplicity. Write $\mu_\sigma$
for counting measure on these real ordinates. With
$F_h=\Lambda_h$ for a primitive threshold form $h$, put
\[
 Z_V(a)=\sum_{F_V(\rho)=0}
   \exp\big((\rho-1/2)^2+a(\rho-1/2)\big),\qquad V=h,\sigma.
\]
These functions are entire in $a$.

Indeed the real parts of
the zeros are bounded by absolute Euler convergence and reflection,
and \eqref{eq:jensenfr} gives a polynomial bound on their count.
For the Artin $L$-functions one can use the growth argument before
\eqref{eq:jensenfr}. More explicitly, express the character as a
linear combination of induced characters there. The first
logarithmic derivatives of the completions satisfy the same
linear relation, first on a right half-plane by the local trace
formulas and additivity of the conductor exponents, and then
meromorphically. This gives both the counting bound and
\eqref{eq:jensenfr} by addition of residues, including the
polynomial removing the poles.

For a finite Galois group $G$ over $\Q$ and a real function
$w$ on $G$, use unitary models of its irreducible representations
and put
\begin{equation}\label{eq:labelprofile}
 q_\sigma=\left\|\frac1{|G|}\sum_{g\in G}w(g)\sigma(g)^{-1}
         \right\|_{\rm HS}^2,\quad
 L_w(a)=\sum_{\sigma\in\widehat G}q_\sigma Z_\sigma(a),\quad
 D_w(a)=\Re Z_h''(a)-L_w''(a)\quad(a\in\R).
\end{equation}
The norm squared is $\tr(BB^*)$ for the displayed matrix $B$.
In particular $q_\sigma\ge0$ and $q_{\bar\sigma}=q_\sigma$.
By conjugation the measure $\sum q_\sigma\mu_\sigma$ is
symmetric and $L_w$ is real and even on the real line.
We compare the Artin and Maass $L$-functions on that line only.
Write $x_+=\max(x,0)$.

\begin{thm}\label{th:gaussvary}
The following conditions are equivalent.
\begin{enumerate}
\item The primitive form $h$ has a finite Galois match.
\item There are $G,w$ as above such that $D_w(a)=0$ for every
real $a$.
\item For every positive integer $r$ there are $G,w$ such that
\[
       |D_w(a)|\le 1/r\quad
          \text{for }a\in\{0,1,1/2,\ldots,1/r\}.
\]
\item Allowing $G,w$ to depend on $T$, one has
\begin{equation}\label{eq:onesidedprofile}
 \liminf_{T\to\infty}\inf_{G,w}
 \left((D_w(0))_++\frac1T\int_0^T(D_w(a))_+\,da\right)=0 .
\end{equation}
\end{enumerate}
\end{thm}

The quantities in these conditions also have a geometric interpretation
in the system of \cite[Defs.~2.2--2.6 and Thm.~2.8(ii),
pp.~8--11]{Syn}. For the axes there, take a totally imaginary
Galois field, adjoining $i$ to the given field if necessary.
Inflate $w$ to this larger quotient. Averaging over the kernel
of the map onto $G$ annihilates every additional irreducible
matrix coefficient, since its invariant subspace under that
normal subgroup is zero. Thus the energy is unchanged.

Take the Gaussian
$k(t)=(2\pi)^{-1/2}e^{-t^2/2}$ and the two signed thicknesses
$p_b(t,g)=e^{-t/2}k(t-b)w(g)$ for $b=0,a$. They satisfy the
decay condition of that paper, including derivatives. Subtract
$p_0+p_a$ from two poles, choosing one pole width to cancel
the corresponding mass, so its adjusted width is zero.
Write $\ell_w(a)$ for the resulting degree-one length.
The cited formula gives
\[
 \ell_w(a)=\frac12\sum_{\sigma}q_\sigma
     \int e^{-\gamma^2}|1+e^{i a\gamma}|^2\,d\mu_\sigma(\gamma),
 \qquad L_w(a)=\ell_w(a)-\tfrac12\ell_w(0).
\]
Indeed the Fourier transform of the translated Gaussian at $\gamma$
is $e^{i a\gamma-\gamma^2/2}$ with the positive exponential,
and the group measure is uniform probability. This computation
explains the use of the real part for $h$ and the absence of
a dimension multiplier in \eqref{eq:labelprofile}. The proof
below uses only the explicit sums. The existence of the
geometric system alone does not imply either approximation
property.

\paragraph{Uniform estimates for finite-image representations.}
Write $a_\sigma(p^j)$ for the trace of the $j$th power of
arithmetic Frobenius on inertia invariants. Put
\[
 \mathcal W_X(u)=\sum_p\frac{\log p}{p}
                         e^{-(\log p-X)^2}u(p).
\]
In the following lemma the implied constants are absolute.
\begin{lem}\label{lem:artinuniform}
For every $\sigma$ as above, possibly reducible,
\begin{align}
 \mu_\sigma([-U,U])&\ll A_\sigma(1+U)\log(2+U)\quad(U\ge0),
       \label{eq:artinmass}\\
 \int \gamma^2 e^{-\gamma^2}\,d\mu_\sigma(\gamma)&\asymp A_\sigma.
       \label{eq:profilecontrol}
\end{align}
For irreducible $\sigma,\tau$ and $X\ge1$,
\begin{equation}\label{eq:artinprime}
 \mathcal W_X\big(a_\sigma(p)\overline{a_\tau(p)}\big)
 =\sqrt\pi\,\mathbf1_{\sigma\simeq\tau}
     +O\big(e^{-X/2}(d_\sigma A_\tau+d_\tau A_\sigma)\big).
\end{equation}
All primes, including ramified ones, occur here.
\end{lem}
\begin{proof}
\proofstep{The zero count}
Write $F=F_\sigma$, $d=d_\sigma$, $N=N(\sigma)$ in this step.
For $x\ge2$ one has
\begin{equation}\label{eq:artinpoisson}
 \int\frac{x^2}{x^2+\gamma^2}\,d\mu_\sigma(\gamma)
 =x\Re\frac{F'}F(1/2+x)
 =\frac x2(\log N+d\log x)+O(dx).
\end{equation}
Indeed for any $s,s_0$ off the zeros,
\[
 \frac{F'}F(s)-\frac{F'}F(s_0)
   =\int\left(\frac1{s-1/2-i\gamma}
                  -\frac1{s_0-1/2-i\gamma}\right)d\mu_\sigma(\gamma)
\]
by \eqref{eq:jensenfr}, since the derivatives agree, the
difference vanishes at $s=s_0$ and the series is locally normally
convergent off the poles. Use $s=1/2+x,s_0=1/2-x$ and the
functional equation.

For the estimate, the logarithmic
derivative of the finite part is $O(d)$ by absolute convergence,
and $m_\sigma\le d$. For a real gamma factor,
$(\GR'/\GR)'(u)=1/(2u)+O(u^{-2})$ for $u\ge1$ by integral
comparison in the series after \eqref{eq:jensenfr}. Integration
gives $(\GR'/\GR)(u)=\tfrac12\log u+O(1)$.

Taking $x=\max(2,U)$ proves \eqref{eq:artinmass} and hence
the upper estimate in \eqref{eq:profilecontrol}. For the lower
estimate subtract \eqref{eq:artinpoisson} at $x=R$ from that
at $x=2R$ for a sufficiently large fixed $R$. The right side
is at least a constant times $A_\sigma$. The kernel on the left is
\[
       \frac{3R^2\gamma^2}{(4R^2+\gamma^2)(R^2+\gamma^2)}.
\]
Its integral over $|\gamma|>U$ is
$O_R(A_\sigma\log(2+U)/U)$ for $U>2R$ by dyadic summation.
Take $U$ large but fixed. On the remaining interval the kernel
is bounded by a constant times $\gamma^2 e^{-\gamma^2}$.
This proves \eqref{eq:profilecontrol}, even if the central
zero has high multiplicity.

\proofstep{The prime sums}
For the prime estimate first fix any $\sigma$. We claim
\begin{equation}\label{eq:artingprime}
 \sum_{p,j\ge1}\frac{\log p}{p^j}e^{-(j\log p-X)^2}a_\sigma(p^j)
 =\sqrt\pi\,m_\sigma+O(e^{-X/2}A_\sigma).
\end{equation}
The notation $\sum_{p,j\ge1}$ sums over primes and positive
integers. Integrate the negative logarithmic derivative of
the finite $L$-function on the line two against
\[
  \sqrt\pi\,\exp\big((s-1)^2/4+(s-1)X\big)\,\frac{ds}{2\pi i}.
\]
The Gaussian integral gives the left side by absolute convergence.
Move to $\Re s=1/4$. The polynomial correction at one gives
$\sqrt\pi\,m_\sigma$. The crossed zeros contribute
$O(e^{-X/2}\int e^{-\gamma^2/4}d\mu_\sigma)=O(e^{-X/2}A_\sigma)$.

We justify the shift without a choice of horizontal lines
uniform in the representation. Express $F'/F$ by the difference
formula above with $s_0=2$. On both lines each difference of
reciprocals is bounded by $C(1+|\Im s|)^2/(1+\gamma^2)$.
This follows from the distances of both lines from $1/2$ and
$1+|\gamma|\le(1+|\Im s|)(1+|\Im s-\gamma|)$.
The value at two is $O(A_\sigma)$ by the Euler and gamma
bounds. Thus the integrals may be shifted term by term, with
the sum absolutely convergent on each line. The subtracted
gamma derivatives of the logarithms are regular in the strip
and $O(1+|\Im s|)$ per factor by integration of their
absolutely bounded derivatives there. The conductor and
polynomial terms are elementary. The integral on the new line
is therefore $O(e^{-3X/4} A_\sigma)$, proving
\eqref{eq:artingprime}.

\proofstep{Pairs of representations}
Apply this to $\sigma\otimes\bar\tau$ for the irreducibles
in the statement. Its invariant multiplicity is the indicated
Kronecker delta. Its log conductor is at most
$d_\tau\log N(\sigma)+d_\sigma\log N(\tau)$ by tensoring
fixed spaces on each ramification subgroup. The same argument
at inertia bounds the difference between its first trace
and the product of the two traces by
$d_\tau c_{I_p}(\sigma)+d_\sigma c_{I_p}(\tau)$. Indeed the
tensor of the fixed spaces is Frobenius-stable and the quotient
of the full inertia invariants by this space has dimension
at most that bound. Since $p^{-1}e^{-(\log p-X)^2}\ll e^{-X}$,
the total replacement error is $O(e^{-X}(d_\sigma A_\tau+
d_\tau A_\sigma))$.

Finally
$\sum_{p^j\le y,\,j\ge2}\log p\ll \sqrt y$ for $y\ge2$.
The term $j=2$ uses $\sum_{p\le u}\log p\ll u$ from
\eqref{eq:means}, and the remaining terms are
$O(y^{1/3}\log y)$. Grouping $j\log p-X$ in unit intervals
gives a total contribution $O(d_\sigma d_\tau e^{-X/2})$ of the higher powers.
This proves \eqref{eq:artinprime}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gaussvary}]
\proofstep{The match gives the approximations}
If $\rho$ matches $h$, use its finite quotient and take
$w=\sqrt2\,\chi_\rho$ when $\rho$ is self-dual, otherwise
$w=\chi_\rho+\overline{\chi_\rho}$. The representation is
irreducible by the norm argument in Proposition~\ref{prop:finiteconverse}.
For a character $\chi_\rho$ the matrix in \eqref{eq:labelprofile}
is zero away from $\rho$ and equals $I/d_\rho$ there, by
Schur orthogonality. Thus the weights are one in the first
case and $1/2,1/2$ in the second, giving $L_w=\Re Z_h$
on the real line by Proposition~\ref{prop:comparison}.
The second condition plainly implies both approximations.

\proofstep{Compactness at varying levels}
Choose pairs $(G,w)$ satisfying the third condition as $r\to\infty$
or approaching the infimum in the fourth to within $1/T$
along a sequence $T\to\infty$ realizing the lower limit.
Index them by $j$. View the weights $q_{j,\sigma}$ as finitely supported
on the set of all isomorphism classes of irreducible finite-image
representations of $G_\Q$, by inflation and extension by zero.
Put
\[
 \mu_j=\sum_\sigma q_{j,\sigma}\mu_\sigma,\qquad
 d\nu_j(t)=t^2e^{-t^2}d\mu_j(t),\qquad
 \widehat\nu_j(a)=\int e^{iat}d\nu_j(t).
\]
These are positive symmetric measures and
$\widehat\nu_j=-L_{w_j}''$. At zero, either assumption gives
\begin{equation}\label{eq:gaussbudget}
 \sum_\sigma q_{j,\sigma} A_\sigma\ll
        \nu_j(\R)\le -\Re Z_h''(0)+o(1)
\end{equation}
by \eqref{eq:profilecontrol}. Thus the $\mu_j$ have the
uniform interval bound in \eqref{eq:artinmass} with a fixed
constant. In particular
$\int|t|e^{-t^2}d\mu_j(t)$ is uniformly bounded.

Every sequence tending to infinity has a subsequence with
$\mu_j$ convergent on continuous functions of compact support
to a symmetric locally finite positive measure $\mu$. For
example apply the following elementary selection to the finite
measures $(1+t^2)^{-1}\mu_j$ on the line, whose tails
are uniformly $O(\log(2+U)/U)$ outside $[-U,U]$ for $U\ge2$.
Take a diagonal limit of the cumulative masses at rational
endpoints and extend the resulting increasing function by
right continuity. Squeezing at continuity points then gives
convergence against continuous functions of compact support by
step approximation.
Consequently $\widehat\nu_j$ converges locally uniformly in
the complex plane to the transform of
$d\nu=t^2e^{-t^2}d\mu$ by the uniform Gaussian tails and
equicontinuity on compact sets.

\proofstep{A one-sided bound}
Put $H(a)=\Re Z_h''(a)$ on the real axis. In the third
condition, the limit satisfies $H=-\widehat\nu$ there by
the identity theorem, using the entire extension given by
averaging $Z_h''(a)$ with $\overline{Z_h''(\bar a)}$.
In particular $H$ is bounded, so we can take $T=r$ below. In the fourth condition we have
$H_+\le (D_{w_T})_++\nu_T(\R)$, since
$D_{w_T}=H+\widehat\nu_T$. In either case
\begin{equation}\label{eq:gausspos}
               \int_0^T H(a)_+\,da=O(1+T).
\end{equation}

\proofstep{Excluding zeros off the line}
Use the multiset of centered zeros $\lambda=\rho-1/2$ of $F_h$
together with their complex conjugates, each occurrence now
weighted by $1/2$. Denote their total weights by $c_\lambda$,
so that
\[
 H(a)=\sum_{\lambda=\beta+i\gamma} b_\lambda e^{\lambda a},
       \qquad b_\lambda=c_\lambda\lambda^2 e^{\lambda^2}.
\]
We show that \eqref{eq:gausspos} even along the chosen sequence
forces every $\beta$ to vanish.

Fix a real ordinate $\eta$. For each distinct $\lambda$ with
$|\gamma|\le T$ and $\gamma\ne\eta$, take the probability
measure defined by
\[
 u_\lambda=\pi/|\gamma-\eta|,\qquad
       \frac{e^{\beta u_\lambda}\delta_0+\delta_{u_\lambda}}
                         {1+e^{\beta u_\lambda}}.
\]
Let $K_{\eta,T}$ be their convolution, the unit mass at zero
for an empty collection. Its support lies in $[0,L_{\eta,T}]$
with $L_{\eta,T}=\sum u_\lambda=O_\eta(\sqrt T)$.
Indeed only finitely many ordinates have $|\gamma|\le2|\eta|+2$,
and the $O(T^{3/2})$ zero count from \eqref{eq:jensenfr} gives
the bound on the others by dyadic summation. Each included
exponential $e^{(\lambda-i\eta)v}$ has integral zero against
$K_{\eta,T}$, by the factor corresponding to $\lambda$.
In $0\le x+v\le T$ the contribution to $H(x+v)$ from
$|\gamma|>T$ is $O(e^{-T^2/2})$, by boundedness of the
real parts and the same polynomial count.

Take first $\eta=0$ and put $L=L_{0,T}$. All the surviving
real exponents have $b_\lambda\ge0$. Thus
$\int H(x+v)dK_{0,T}(v)\ge -C e^{-T^2/2}$ for $0\le x\le T-L$.
Writing $H=H_+-H_-$ and integrating in $x$ gives
\[
 \int_L^{T-L} H_-(x)\,dx
 \le\int_0^T H_+(x)\,dx+O(Te^{-T^2/2})=O(T).
\]
Indeed each translated interval $[v,T-L+v]$ contains
$[L,T-L]$ and lies in $[0,T]$.

If some exponent has positive real part, take its ordinate
$\eta$ and let $\beta_*>0$ be the largest real part at that
ordinate. Put $J_T(\beta)=\int e^{\beta v}dK_{\eta,T}(v)$.
For $T/3\le x\le T/2$ we have
\[
 \int e^{-i\eta(x+v)}H(x+v)\,dK_{\eta,T}(v)
   =\sum_{\beta+i\eta} b_{\beta+i\eta}e^{\beta x}J_T(\beta)
       +O(e^{-T^2/2}).
\]
The sum has finitely many terms. Its largest exponent has
nonzero coefficient and dominates the others uniformly,
since $J_T$ is increasing and $J_T(\beta_*)\ge1$.
Thus the magnitude is $\gg_\eta e^{\beta_*x}$. On the other
hand its integral in $x$ in absolute value is $O(T)$, by
the preceding interior bound for $|H|$, since all the
translated intervals lie inside $[L,T-L]$ for $T$ large.
This contradiction and reflection prove that all zeros
of $F_h$ are on the critical line.

\proofstep{Recovering the spectral measure}
Let $\mu_h$ count the ordinates of $F_h$, averaged with their
reflections about zero, and set $d\nu_h(t)=t^2e^{-t^2}d\mu_h(t)$.
Then $H=-\widehat\nu_h$. In the third condition we have
$\widehat\nu=\widehat\nu_h$ from the identity theorem.
In the fourth condition, the mean of $D_{w_T}$ over $[0,T]$
is $O(1/T)$, since the mean of $e^{iat}$ there is at most
$2/(T|t|)$ in modulus for $t\ne0$ and
$\int |t|e^{-t^2}d(\mu_T+\mu_h)(t)$ is uniformly bounded.
Together with \eqref{eq:onesidedprofile} this gives
\[
    \frac1T\int_{-T}^T
         |\widehat\nu_T(a)-\widehat\nu_h(a)|\,da\longrightarrow0
\]
by evenness.

For any real $t_0$ integrate the two transforms against
$(1-|a|/T)_+e^{-iat_0}\,da/T$. Use $\nu$ itself in the third
condition, $\nu_T$ along the chosen subsequence in the fourth.
The difference tends to zero. The corresponding kernel on
measures is
\[
          \left(\frac{\sin(T(t-t_0)/2)}{T(t-t_0)/2}\right)^2,
\]
with value one at $t=t_0$. The integral for $\nu_h$ tends to
its mass at $t_0$. For the other measure the upper limit is
at most $\nu(\{t_0\})$. Indeed outside any fixed neighborhood
the kernel tends uniformly to zero and inside it is bounded by
one. Majorize its restriction there by a continuous cutoff
equal to one on the neighborhood, and then shrink the support
to $t_0$. Thus $\nu$ dominates every atom of $\nu_h$. The
latter is purely atomic and \eqref{eq:gaussbudget} bounds
the full mass of $\nu$ by $\nu_h(\R)$. Hence
\begin{equation}\label{eq:gaussmeas}
                 \mu=\mu_h+c\,\delta_0
\end{equation}
for a real $c$. This step prevents extra continuous spectral
mass from entering when the groups vary.

\proofstep{The local factors and the degree}
Pass to a further subsequence giving simultaneous limits of
\[
 \sum_\sigma q_{j,\sigma}m_\sigma,\qquad
 \sum_\sigma q_{j,\sigma}d_{\sigma,e'},\qquad
 \sum_\sigma q_{j,\sigma}a_\sigma(p^k)
       \quad(e'=0,1,\ p\text{ prime},\ k\ge1).
\]
Here $d_{\sigma,e'}$ is the multiplicity of $(-1)^{e'}$ at
complex conjugation. Write the limits as $m,D_{e'},v_{p,k}$.
The last limit is real by the symmetry of the weights. Put
$g(s)=(\GR'/\GR)'(s)$, write $s_{p,k}$ for the power sums
of the inverse roots of $Q_p$, and let $(-1)^e$ be the
parity of $h$. By \eqref{eq:jensenfr}, passing to the limit
in the averages of $(F_\sigma'/F_\sigma)'$ and subtracting
the analogous expression for $h$ averaged with its conjugate,
we obtain for $\Re s>2$
\begin{align*}
 -\frac{c}{(s-1/2)^2}
 ={}&-m\big(s^{-2}+(s-1)^{-2}\big)
       +\sum_{e'=0,1}D_{e'}g(s+e')-2g(s+e)\\
 &+\sum_{p,k\ge1}k(\log p)^2
                   (v_{p,k}-\Re s_{p,k})p^{-ks}.
\end{align*}
Indeed the left side follows from \eqref{eq:gaussmeas} by
the uniform integrability of the tails against $(1+t^2)^{-1}$.
The Euler series on the right is absolutely dominated by
\eqref{eq:gaussbudget} and Lemma~\ref{lem:half}.
As after \eqref{eq:jensenfr}, on the line three the gamma
terms tend to zero at infinite height. Extracting the individual
frequencies in the absolutely convergent series gives
\begin{equation}\label{eq:gausslocal}
                   v_{p,k}=\Re s_{p,k}\quad\text{for all }p,k.
\end{equation}
The remaining identity is meromorphic. Comparing the double
poles at negative even and negative odd integers gives
$D_e=2$ and $D_{1-e}=0$, and then $m=c=0$. In particular
\[
             \lim_j\sum_\sigma q_{j,\sigma}d_\sigma=2 .
\]
All inverse roots of $Q_p$ have modulus at most one.
Indeed their power sums together with those of the conjugate
roots are bounded by \eqref{eq:gausslocal} and
\eqref{eq:gaussbudget}. The generating series for these sums
is a sum of $\gamma X/(1-\gamma X)$ over these two multisets of roots.
There is no cancellation at a pole, so its radius of
convergence at least one proves the assertion. At good primes
both moduli are therefore one by the determinant.

\proofstep{From varying levels to one representation}
Let $u_j(p)=\sum_\sigma q_{j,\sigma}a_\sigma(p)$.
These functions are uniformly bounded and converge at each
prime to $u(p)=\Re b_p$ by \eqref{eq:gausslocal}. From
\eqref{eq:artinprime} and \eqref{eq:gaussbudget},
\[
 \sqrt\pi\,\|q_j-q_i\|_2^2
       =\mathcal W_X(|u_j-u_i|^2)+O(e^{-X/2}),
\]
uniformly in $i,j$. In fact the sum of the errors over pairs
$\sigma,\tau$ is at most a constant times the square of the bound on
$\sum q_{j,\sigma}A_\sigma$. At each fixed $X$ the prime sum
tends to zero by dominated convergence. Taking $X$ arbitrarily
large proves that the weights are Cauchy in $\ell^2$. Their
limit $q$ is nonnegative and satisfies
$\sum d_\sigma q_\sigma\le 2$ by taking finite partial sums.
The same estimates with $i$ omitted or replaced by a fixed
irreducible $\tau$ give
\begin{align}
 \lim_{X\to\infty}\mathcal W_X(|u|^2)&=\sqrt\pi\,\|q\|_2^2,
 \label{eq:gaussl2}\\
 \lim_{X\to\infty}\mathcal W_X(u\overline{a_\tau})
                        &=\sqrt\pi\,q_\tau .\label{eq:gaussproj}
\end{align}

\proofstep{A degree-two constituent}
When a bounded prime function has $W_{X,l}$-limit $cl$
for every $l>0$, its $\mathcal W_X$-limit is $c\sqrt\pi$.
To see this, approximate the Gaussian on a fixed compact
interval by steps and sum the tails by unit intervals using
the uniform bound on $W_{Y,1}(1)$ from \eqref{eq:means}.
Since $u^2=(|b_p|^2+\Re b_p^2)/2$, \eqref{eq:means} and
Lemma~\ref{lem:probeorth} applied to $\pi_h$ and its dual
give
\[
   \|q\|_2^2=\tfrac12(1+\mathbf1_{\pi_h\simeq\widetilde\pi_h})
         \ge \tfrac12.
\]
Both unramified parameters have modulus one as just proved.
By Proposition~\ref{prop:rank1} and \eqref{eq:gaussproj} all
degree-one components vanish. If all remaining degrees were
at least three then $\sum q_\sigma\le2/3$, which would imply
$\|q\|_2^2\le4/9$. Thus some irreducible $\tau$ of degree two
has $q_\tau>0$. This \emph{fixed} representation is automorphic
by the results of Subsection~\ref{sec:artinprobe}. By \eqref{eq:gaussproj}
and Lemma~\ref{lem:probeorth} its automorphic realization
is $\pi_h$ or $\widetilde\pi_h$. Taking its dual if necessary
and using Proposition~\ref{prop:comparison} proves the match.
\end{proof}

The conditions allow arbitrary growth of $[F:\Q]$ for the varying
Galois fields $F$. Positivity, the comparison at zero and
the degree recovered from the real gamma factors are all used.
No construction of the approximating pairs $(G,w)$ from a general
Maass form is known here.

\subsection{Positive and signed approximations}
\label{sec:signedprofiles}
\sectionopening{In this subsection, we show that the third condition of Theorem~\ref{th:gaussvary} may be weakened to real weights with a controlled negative part \eqref{eq:negbound}, and that without \eqref{eq:negbound} every primitive threshold form satisfies the signed condition with Dirichlet characters alone (Proposition~\ref{prop:gausssigned}). Only the first assertion requires the input of Subsection~\ref{sec:gaussvary}. Proposition~\ref{prop:gausssigned} is not used later.}

We keep the input of Subsection~\ref{sec:gaussvary}: the conclusion of \cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu}
(see also \cite[Thm.~1.1, p.~1]{AP}), including the location of
the zeros. The finite
sampling condition in Theorem~\ref{th:gaussvary} still suffices with
a controlled negative part, even for representations of unbounded
degree; this first assertion below uses that input.
Without any such control, every form satisfies a signed variant using
only abelian groups.

\begin{prop}\label{prop:gausssigned}
In the third condition of Theorem~\ref{th:gaussvary}
one may allow arbitrary finite real weights $q_{j,\sigma}$
symmetric under conjugation, provided that their negative parts
$q^-_{j,\sigma}=(-q_{j,\sigma})_+$ satisfy
\begin{equation}\label{eq:negbound}
  \sup_j\sum_\sigma A_\sigma q^-_{j,\sigma}<\infty,\qquad
  \limsup_j\sum_\sigma d_\sigma q^-_{j,\sigma}<
                          \frac{\sqrt5-2}{2}.
\end{equation}
Without \eqref{eq:negbound}, every primitive
threshold form admits real conjugation-symmetric weights on
nontrivial Dirichlet characters alone such that
\[
   \sum_\xi q_{j,\xi} Z_\xi(a)\longrightarrow
          \tfrac12\big(Z_h(a)+\overline{Z_h(\bar a)}\big)
\]
locally uniformly on $\C$. They may be taken with signed
total mass two, signed log conductor $\log M$ and the same
archimedean parity as $h$.
\end{prop}

\begin{proof}
\proofstep{Weights with a controlled negative part}
In the signed case apply \eqref{eq:profilecontrol} first to
the negative part. Its contribution in absolute value at zero
to the second derivative is bounded. Thus the positive part
is bounded there too, and
$\sum_\sigma |q_{j,\sigma}|A_\sigma\ll1$. Take the limits of
positive and negative measures separately. The identity theorem
gives $H=-\widehat\nu$ now for a finite signed measure $\nu$.
Hence the exclusion of off-line zeros applies. Integrating this
identity against the triangular kernel in the proof of
Theorem~\ref{th:gaussvary} gives equality at each atom.

There is also no continuous remainder.
The finite signed difference $\nu-\nu_h$ has identically zero
Fourier transform. Convolution with any Gaussian of positive
variance gives zero by Fourier inversion for the Gaussian and
absolute integrability. Integrating against continuous functions
of compact support and sending the variance to zero proves
$\nu=\nu_h$. Thus \eqref{eq:gaussmeas} holds. All the steps
from that equation through \eqref{eq:gaussproj} use only the
absolute weight bound, giving signed degree limit two, squared
norm at least $1/2$ and no linear components.

Write $\beta$ for the limit superior in \eqref{eq:negbound}.
In the $\ell^2$ limit the negative and positive parts have
degree sums at most $\beta$ and $2+\beta$ respectively, by
checking finite partial sums. If all supported degrees were
at least three, we would get
\[
             \|q\|_2^2\le\frac{(2+\beta)^2+\beta^2}{9}
                           <\frac12 .
\]
As before, a nonzero degree-two component suffices.

\proofstep{Dirichlet characters}
For the second assertion let $Y$ tend to infinity through
integers and take a prime $P>Y^4$. Prescribe a real function
$f_P$ on $(\Z/P)^\times$ by
\[
 f_P(1)=2,\qquad f_P(p^k)=\Re s_{p,k}\quad(p^k\le Y),\qquad
 f_P(x^{-1})=f_P(x),\qquad f_P(-x)=(-1)^e f_P(x).
\]
There is no conflict. Distinct integers between $1$ and $Y$
are distinct modulo $P$ even up to sign and inversion since
their sums and products are smaller than $P-1$ for $Y$ large.
The same size bound excludes a negative self-inverse relation
at a prescribed argument. Fill the remaining elements with
zero in odd parity, or in even parity with a common constant
making the mean zero. The function has sup norm $O(\sqrt Y)$
by Lemma~\ref{lem:half}, since only $O(Y)$ arguments were
prescribed. Its expansion in characters has real coefficients
symmetric under conjugation, all supported on nontrivial
characters of the prescribed parity. Each has conductor $P$
and the sum of the coefficients is two.

Repeat at a prime $P'>P^2$. Combine the two expansions with
weights $\theta,1-\theta$ chosen so that
$2\theta\log P+2(1-\theta)\log P'=\log M$. These real weights
are bounded independently of $Y$. The resulting coefficients
are the promised $q_{j,\xi}$, with $j=Y$. Their prime power
traces match the real parts exactly for $p^k\le Y$.
For larger prime powers the combined trace is $O(\sqrt Y)$
by the sup norms, using zero when the prime is the modulus.
The coefficient sum and signed log conductor ensure exact
agreement of the gamma and conductor contributions in the
first logarithmic derivatives.

\proofstep{Convergence of the zero sums}
Put $G_a(s)=\exp((s-1/2)^2+a(s-1/2))$.
For each completion $F$ in this comparison,
\[
 \sum_{\rho}G_a(\rho)
  =\frac1{2\pi i}\int_{(u)}
       \left(G_a(s)\frac{F'}F(s)+
       G_a(1-s)\frac{F^{*\,\prime}}{F^*}(s)\right)ds,\qquad u>2,
\]
where $F^*(s)=\overline{F(\bar s)}$ and the sum is over its
zeros. To verify this, shift from $u$ to $1-u$ using the
difference expansion of $F'/F$ proved from \eqref{eq:jensenfr}
as in Lemma~\ref{lem:artinuniform}, now allowing zeros off
the line for $h$. On both vertical lines each subtracted
reciprocal is $O_{u,F}((1+|\Im s|)^2/(1+|\rho|^2))$,
taking the subtraction point $u$. Both integrals therefore
converge after taking absolute values term by term. Each
crossed pole contributes $G_a(\rho)$, and reflection gives
the formula. The difference of the compared logarithmic
derivatives on the line $u$ is
\[
          O\left(\sum_{n>Y}(\log n)n^{1/2-u}\right)
\]
by the power trace bounds. The right side tends to zero,
and the integrals of the Gaussian kernels are bounded in
absolute norm for $a$ in compact sets. This proves the
convergence, also for derivatives by Cauchy's formula.
\end{proof}

In particular, under the input of Subsection~\ref{sec:gaussvary},
this signed construction cannot satisfy the two bounds \eqref{eq:negbound} along any subsequence. Its support
has degree one only, incompatible with the norm and vanishing
of the linear components in the first part of the proof.

\subsection{Changing the comparison on moving prime intervals}
\label{sec:score}
\sectionopening{In this subsection, under the input of Subsection~\ref{sec:gaussvary}, we prove Proposition~\ref{prop:score}: $h$ has a finite Galois match if and only if, for every large $X$, the prime coefficients $b_p$ have normalized correlation greater than $1/\sqrt2$ near $\log p=X$ with a complex combination $v_X$ of Artin traces of controlled conductor. The Gaussian interval sums introduced here are used in Subsections~\ref{sec:packets} and~\ref{sec:pairpacket}.}

We now allow complex coefficients, changing conductors and a fixed
error. We use the same input on Artin $L$-functions as in
Subsection~\ref{sec:gaussvary}. With center $X$ on the logarithmic scale
let
\[
       \langle u,v\rangle_X=\frac1{\sqrt\pi}\mathcal W_X(u\bar v),
       \qquad \|u\|_X^2=\langle u,u\rangle_X,\qquad
       r_\sigma=\begin{cases}3&d_\sigma=1,\\d_\sigma&d_\sigma\ge2.\end{cases}
\]
The larger weight at degree one keeps varying abelian characters
from contributing a large normalized correlation.

\begin{prop}\label{prop:score}
Under the input of Subsection~\ref{sec:gaussvary}, a primitive threshold form with prime coefficients $b$ has a
finite Galois match if and only if for every sufficiently large
real $X$ one can take a finitely supported family of complex
numbers $c_{X,\sigma}$ indexed by irreducible finite-image
representations of $G_\Q$, such that with
\[
 B_X=\sum_\sigma r_\sigma |c_{X,\sigma}|>0,\qquad
 v_X(p)=\sum_\sigma c_{X,\sigma}a_\sigma(p)
\]
one has
\begin{equation}\label{eq:score}
 \sum_\sigma |c_{X,\sigma}|A_\sigma=o(e^{X/2}B_X),\qquad
 \liminf_{X\to\infty}\frac{2|\langle b,v_X\rangle_X|}{B_X}>
               \frac1{\sqrt2}.
\end{equation}
For example, for $B_X\le2+o(1)$ the second condition follows
from $\limsup_{X\to\infty}\|b-v_X\|_X<1-1/\sqrt2$.
\end{prop}

\begin{proof}
\proofstep{Necessity and the approximation criterion}
We have $\|b\|_X\to1$ by \eqref{eq:means}. The Gaussian
approximation by steps used above works also for $|b|^2$,
since $W_{Y,1}(|b|^2)$ is uniformly bounded in $Y$ by the
same proposition. The same applies to $1$ and, by
Cauchy--Schwarz, to $b$ times any bounded prime function for
which the moving means exist with limits proportional to the
length. The assertion about approximation now follows by
Cauchy--Schwarz. For necessity take the matched character alone.

\proofstep{A single two-dimensional representation at each $X$}
For sufficiency choose $\eta>0$ so that the normalized
correlation is greater than $1/\sqrt2+2\eta$ for all sufficiently
large $X$. Fix a small $\delta>0$ and put
\[
 \mathcal E_X=\{\sigma:\ A_\sigma/r_\sigma<\delta e^{X/2}\}.
\]
For fixed $\delta$ the terms with $\sigma\notin\mathcal E_X$
contribute $o(1)$ to the normalized correlation. Indeed their total
$r_\sigma |c_{X,\sigma}|$ is $o(B_X)$ and
$|a_\sigma(p)|\le r_\sigma$. By \eqref{eq:artinprime}
every $\sigma\in\mathcal E_X$ satisfies
\[
     \|2a_\sigma/r_\sigma\|_X^2=4/r_\sigma^2+O(\delta).
\]
If $d_\sigma\ne2$, Cauchy--Schwarz bounds the normalized
individual correlation by $(1+o(1))\sqrt{4/9+O(\delta)}$,
strictly less than $1/\sqrt2$ for small $\delta$ and large $X$.
The triangle inequality therefore gives some two-dimensional
$\sigma\in\mathcal E_X$ with
$|\langle b,a_\sigma\rangle_X|>1/\sqrt2+\eta$.

There cannot be two inequivalent such representations at
the same $X$. Their two vectors have Gram matrix $I+O(\delta)$
by \eqref{eq:artinprime}. The sum of the squared correlations
is then at most $(1+O(\delta))\|b\|_X^2$ by the operator norm
of this Gram matrix. This contradicts the strict bounds if
$\delta$ is chosen sufficiently small in terms of $\eta$.

\proofstep{The same representation for all large $X$}
For each fixed representation the strict inequality
defining $\mathcal E_X$ and the strict lower bound on the correlation
define an open set of $X$. Indeed the Gaussian series are
locally uniformly convergent by \eqref{eq:means}. These open
sets are pairwise disjoint on a sufficiently late half-line
and cover it. Connectedness forces one fixed $\sigma$ to work
on the whole half-line. This representation is automorphic
by Subsection~\ref{sec:artinprobe}. Lemma~\ref{lem:probeorth} with
its finite-image side first gives vanishing correlation unless
it matches $\pi_h$. Apply Proposition~\ref{prop:comparison}.
\end{proof}

The argument needs control of the comparison on
overlapping prime intervals. The proof gives no conclusion
from a large correlation on just an arbitrary sparse sequence
of centers.

\subsection{Three Frobenius samples}
\label{sec:packets}
\sectionopening{In this subsection, for $h$ with cuspidal $\operatorname{Sym}^4\pi_h$, we compute the moments $1,1,2,5,14$ of $R_p=|b_p|^2$ (Lemma~\ref{lem:packetmom}) and prove that, under the input of Subsection~\ref{sec:gaussvary}, $h$ has a finite Galois match if and only if $b_p/2$ can be approximated on three independent Frobenius samples by a \emph{single} linear functional applied to a function $F$ on a finite Galois group (Theorem~\ref{th:packets}); for a fixed group Hypothesis~\ref{hyp:artinhol} suffices. Corollary~\ref{cor:packetincrement} restates this as an energy increment criterion. Lemma~\ref{lem:packetmom} is used in Subsections~\ref{sec:pairpacket}, \ref{sec:compactmarks} and~\ref{sec:r3_fourth}, and Theorem~\ref{th:packets} and Corollary~\ref{cor:packetincrement} in Subsections~\ref{sec:pairpacket} and~\ref{sec:compactmarks}.}

We give a finite group variant of the sampling argument. The
number of samples can be held fixed even if the groups change.
The distinction between the average of three separate errors
and simultaneous approximation by a \emph{single} linear
functional will be important.

Suppose $\operatorname{Sym}^4\pi_h$ is cuspidal. Keep the notation
of Subsection~\ref{sec:score}, and restrict prime sums to $p\nmid M$.
For a fixed representation this deletion does not affect the
limits. Write
\[
 R_p=|b_p|^2,\qquad
 L_X(u)=\frac{1}{\sqrt\pi}\mathcal W_X(\mathbf1_{p\nmid M}u).
\]

\begin{lem}\label{lem:packetmom}
For $j=0,1,2,3,4$ respectively, $L_X(R^j)$ tends to
$1,1,2,5,14$. The same limits multiplied by $l$ hold for
$W_{X,l}$ for every fixed $l>0$.
\end{lem}

\begin{proof}
For $j=0,1$ this is Proposition~\ref{prop:means} and the Gaussian
approximation in Subsection~\ref{sec:score}. The adjoint, the cube twisted
by $\omega_{\pi_h}^{-1}$ and the fourth power twisted by
$\omega_{\pi_h}^{-2}$ are unitary cuspidal with traces
\[
                R-1,\qquad b(R-2),\qquad R^2-3R+1
\]
by Section~\ref{sec:eight} and Subsection~\ref{sec:polyhedral}, as shown at the start of
the cuspidal case in the proof of Theorem~\ref{th:artinprobe}; that step
uses only the functoriality results of Gelbart--Jacquet \cite{GelJac}, Kim--Shahidi and
Kim, not Hypothesis~\ref{hyp:artinhol}. For each of these three traces $a$,
we claim that $W_{X,l}(|a|^2)\to l$. Indeed the diagonal part of
the proof of Lemma~\ref{lem:probeorth}, which uses only Rankin--Selberg
theory and not Hypothesis~\ref{hyp:artinhol}, gives this with the higher
powers included, without using temperedness. In particular the
first-power sums are bounded on unit intervals. For the $j$th
symmetric power here, $2\le j\le4$, write
$B_p=\max(|\alpha_p|,|\beta_p|)$ for the original degree-two
parameters. Then
\[
     B_p^{2j}\ll 1+|a(p)|^2
\]
since $B_p\le |b_p|+1$ and $|a|^2$ is monic of degree $j$ in $R$.
It follows from the individual atoms that
$\sup_{p\ge Y,\ p\nmid M} B_p^{2j}/p\to0$. The $r$th power sum
is bounded by $(j+1)B_p^{jr}$. Thus the same geometric-series
argument as in Proposition~\ref{prop:means}, using
$W_{X/r,l/r}(B^{2j})\ll_l 1$, removes all higher powers.
For the finitely many small primes one has $B_p^{2j}<p$
already by $B_p\le p^{7/64}$ \cite[Appendix~2]{Kim}, see also \cite[p.~2]{Walji}.
Expanding the three squares in order proves the remaining
interval limits and then the Gaussian limits.
\end{proof}

For sampling, use the probability on good primes
\[
 \mathbb P_X(p)=\frac{R_p}{L_X(R)}
           \frac{\log p}{p\sqrt\pi}\,e^{-(\log p-X)^2}.
\]
In particular the first three moments of $R$ under this law tend
to $2,5,14$. Let $G$ be the Galois group of a finite Galois
extension of $\Q$. Given $p$, choose a lift $\varphi_p$ of
arithmetic Frobenius at a prime above $p$ and take
$g=k\varphi_p i k^{-1}$ with $i$ uniform in inertia and $k$
uniform in $G$, independently. The law is independent of the
choices. We call $(p,g)$ a Frobenius sample. Take three independent
samples $(p_i,g_i)$ and one independent uniform $y\in G$, common to
all three. Let $F:G\to H$ have pointwise norm at most one in a
finite-dimensional complex Hilbert space. Let $\mathcal S_\epsilon$
be the event that some complex linear functional $\ell$ of norm at
most one satisfies
\begin{equation}\label{eq:sampletarget}
      |\ell(F(g_i y))-b_{p_i}/2|\le\epsilon
                  \qquad (1\le i\le 3),
\end{equation}
and put $P_X(F,\epsilon)=\mathbb P_X(\mathcal S_\epsilon)$.
The functional can depend on all three samples and on $y$. No multiplicative
relation between values of $F$ is required.

Write $F_\sigma$ for the orthogonal projection onto the span of
the matrix entries of the irreducible representation $\sigma$,
with coefficients in $H$, for uniform probability on $G$.
All $L^2$ norms of such functions below use this probability.
Regard $\sigma$ also as a representation of $G_\Q$.

\begin{thm}\label{th:packets}
Under the input of Subsection~\ref{sec:gaussvary}, the following are
equivalent for $h$ as above.
\begin{enumerate}
\item There is a finite Galois match for $h$.
\item For every $\epsilon>0$ there is a fixed $G$ such that for
arbitrarily large $X$ one can take $H,F$ as above with
$P_X(F,\epsilon)>1-\epsilon$.
\item For all sufficiently large real $X$ there are $G,H,F$
depending on $X$, with $P_X(F,\epsilon_X)\to1$ for some
$\epsilon_X\to0$, satisfying the following conditions for
some fixed $B>0$. Put $v_\sigma=\|F_\sigma\|_2^2$ and
$\alpha=\sum_{d_\sigma=1}v_\sigma$. With empty maximum zero,
require
\begin{equation}\label{eq:packetbudget}
 \max_{\substack{d_\chi=1\\N(\chi)>X^B}}v_\chi
       \le\alpha/8+o(1),\qquad
 \sum_\sigma\frac{A_\sigma}{d_\sigma}v_\sigma
                         =o(e^{X/2}).
\end{equation}
The first condition holds in particular if $\alpha=o(1)$.
\end{enumerate}
For the equivalence of conditions 1 and 2, the zero-location part of
\cite[Thm.~1.1 and the Remark after it, pp.~3--4]{Liu} is not used: Hypothesis~\ref{hyp:artinhol} suffices.
\end{thm}

\begin{proof}
\proofstep{The match gives the approximations}
Given a match, take its finite image and unitary realization
$\rho$, with $H$ the matrices of size two in Hilbert--Schmidt
norm. Put $F(g)=\rho(g)/\sqrt2$ and
$\ell(V)=\tr(V\rho(y)^*)/\sqrt2$. The matching conductor and
local factors in Proposition~\ref{prop:comparison} give
\eqref{eq:sampletarget} with zero error. The sole constituent
of $F$ is of degree two, giving \eqref{eq:packetbudget}.

\proofstep{A convolution estimate}
Use inner products linear in the first variable. Set
\[
 U_X F(y)=\mathbb E_X[\bar b_p F(gy)],\qquad
 c_\sigma=\mathbb E_X[b_p\overline{a_\sigma(p)}]
          =\frac{L_X(bR\overline{a_\sigma})}{L_X(R)} .
\]
Here the expectation averages $(p,g)$ and holds $y$ fixed.
Schur averaging gives
\[
 \mathbb E[\sigma(g)\mid p]=\frac{a_\sigma(p)}{d_\sigma}I,\qquad
 \|U_X F\|_2^2
   =\sum_\sigma\frac{|c_\sigma|^2}{d_\sigma^2}\|F_\sigma\|_2^2.
\]
Indeed the inertia average is the orthogonal projector onto
invariants, then the conjugacy average is scalar with unchanged
trace. Averaging $\sigma(k)A\tau(k)^*$ for matrix units $A$
gives zero for inequivalent irreducibles and the normalized
trace times the identity for equal ones, by the intertwining
property. This proves orthogonality of the matrix entries.
They span since the regular representation decomposes
orthogonally into irreducibles by invariant complements, and
its matrix entries include every point mass. The same
calculation applies coordinate by coordinate in $H$.

Suppose there is no match. For fixed $G$,
\begin{equation}\label{eq:sampleupper}
             \limsup_{X\to\infty}\ \sup_{H,F}\|U_XF\|_2^2
                       \le \frac59 .
\end{equation}
In fact $bR=2b+b(R-2)$ is a sum of traces in ranks two and
four, counting the first twice. The finite-image irreducibles
of ranks one and two are automorphic by Subsection~\ref{sec:artinprobe},
so for them $c_\sigma\to0$ by Lemma~\ref{lem:probeorth}
and Gaussian approximation. For the other ranks, the prime
squared norm of $a_\sigma$ tends to one by Chebotarev as in
Lemma~\ref{lem:artinauto}, while $L_X(|bR|^2)\to5$.
Cauchy--Schwarz and $\sum_\sigma\|F_\sigma\|_2^2\le1$
give \eqref{eq:sampleupper}.

\proofstep{Simultaneous approximation}
We claim that along \emph{any} sequence $X\to\infty$ on which
$P_X(F,\epsilon)\to1$ for some $\epsilon=\epsilon_X\to0$,
\begin{equation}\label{eq:packetstrict}
                 \liminf\|U_X F\|_2^2>\frac58 .
\end{equation}
The groups, spaces and functions may all change along the
sequence. Write $R_i=R_{p_i}$, $Z_i=\bar b_{p_i}F(g_i y)$.
Form a real symmetric matrix $Q$ of order three with entries
\[
 D_i=Q_{ii}=R_i-R_i^2/4,\qquad
 C_{ij}=Q_{ij}=\Re\langle Z_i,Z_j\rangle-R_iR_j/4
                      \quad(i\ne j).
\]
On $\mathcal S_0$ this matrix is positive semidefinite. Indeed
subtract from the real Gram matrix the real Gram matrix of
$\ell(Z_i)=R_i/2$, then increase each diagonal entry by
$R_i-\|Z_i\|^2$. On $\mathcal S_\epsilon$ the same
argument gives $Q\ge-O(\epsilon)I$ for $\epsilon\le1$,
since $|b_{p_i}|\le2+2\epsilon$ there.
All entries are uniformly integrable, also on the complement of
$\mathcal S_\epsilon$, being
bounded by a constant times $1+\sum_i R_i^2$ with bounded
$3/2$ moment. Thus the negative part of the sum of the entries
tends to zero in mean. By conditional independence given $y$,
that sum has expectation
\[
 3\,\mathbb E_X D_1+6\big(\|U_X F\|_2^2
                               -(\mathbb E_X R_1)^2/4\big)
            =6\left(\|U_X F\|_2^2-\frac58\right)+o(1).
\]
This proves the weak inequality.

If equality held in the limit on a subsequence, the sum of the
entries would tend to zero in probability. Then every partial sum
$\sum_j Q_{ij}$ would tend to zero in probability as well. Indeed
on $\mathcal S_\epsilon$ the matrix $Q'=Q+O(\epsilon)I$ can be taken
positive semidefinite of bounded norm, so
$\|Q'\mathbf1\|^2\le\|Q'\|\mathbf1^t Q'\mathbf1$.

Add a fourth independent sample with the same $y$. Subtracting
the sums $\sum_jQ_{1j}$ for the triples $(1,2,3)$ and $(1,2,4)$ gives
$C_{13}-C_{14}\to0$ in probability. By exchangeability and
$\sum_jQ_{1j}\to0$, we get $C_{12}+D_1/2\to0$, and similarly
$C_{12}+D_2/2\to0$. Independence of $D_1,D_2$ and uniform
integrability now give
\[
 \mathbb E_X|D_1-\mathbb E_X D_1|
       \le \mathbb E_X|D_1-D_2|\longrightarrow0 .
\]
Consequently $D_i\to3/4$ and $C_{12}\to-3/8$ in probability.
Since $D_i=1-(R_i-2)^2/4$ and $\mathbb E_X R_i\to2$, the law
of $R_i$ converges to equal masses at $1,3$. Indeed the distance
to that two-point set tends to zero in probability and in mean.
With $A_i=\{R_i\le2\}$, we find
\[
 \mathbb E_X[\mathbf1_{A_1}\mathbf1_{A_2}
                    \Re\langle Z_1,Z_2\rangle]
       \longrightarrow \frac14\left(-\frac38+\frac14\right)
                        =-\frac1{32}.
\]
But this expectation is
$\mathbb E_y\|\mathbb E_X[\mathbf1_{A_1} Z_1\mid y]\|^2\ge0$.
This proves \eqref{eq:packetstrict}.

In condition 2 take $\epsilon=1/n$, fix the group given by that
condition, and then take $X>n$ large enough that
\eqref{eq:sampleupper} holds with error $1/n$ and
$P_X(F,1/n)>1-1/n$.
This contradicts \eqref{eq:packetstrict} if there is no match.

\proofstep{Changing groups}
Under condition 3 choose a fixed small $\eta>0$ so that
$\|U_X F\|_2^2>5/8+3\eta$ for all large $X$.
For a fixed $\delta>0$ discard types with
$A_\sigma/d_\sigma\ge\delta e^{X/2}$. They contribute $o(1)$
to $\|U_XF\|_2^2$ by \eqref{eq:packetbudget},
since $|c_\sigma|/d_\sigma\le\mathbb E_X |b_p|\le\sqrt{2+o(1)}$.

\proofstep{Characters of small conductor}
For linear characters of conductor $q\le X^B$ we have
$c_\chi=o(1)$ uniformly. Apply Harcos and Thorner
\cite[Thm.~2.1 and (2.1)--(2.2), pp.~3--4]{HarTh}
over $\Q$ to each of the fixed cuspidal representations
giving $bR$ and the trivial character of rank one. The
central characters are unitary. The narrow ray classes modulo
$qM$ are the invertible residue classes, and all main terms
vanish since the two ranks differ even after a twist. At
$\log t=X+O(1)$ use exponent $B+3$ in that theorem. Summing
the errors over at most $qM$ classes with the conjugate character
weights gives $O(tX^{-3})$ for the sum of logarithmic derivative
coefficients up to $t$ so weighted, away from $qM$. Partial
summation with weight $1/t$ thus gives $o(1)$ over any fixed
interval in $\log t-X$. The higher powers can be dropped
uniformly since
$\sum_p\sum_{k\ge2}(\log p)p^{-k(1-21/64)}<\infty$
by the bound used in Lemma~\ref{lem:packetmom}. The prime
coefficients include $\log p$ and the linear trace is zero
at primes dividing $q$. Step approximation and the bounded
unit-interval sums for $|b|^3$ give the claimed Gaussian limit.

\proofstep{The remaining types}
Among remaining linear types, the Gram matrix for the vectors
$\sqrt{v_\chi}a_\chi$ with respect to $L_X$ has diagonal main
terms $v_\chi$ and entry errors
$O(\delta+o(1))\sqrt{v_\chi v_{\chi'}}$ by \eqref{eq:artinprime}.
The $o(1)$ accounts for the fixed deleted primes. The error matrix
thus has norm $O(\delta)+o(1)$ by Cauchy--Schwarz and
$\sum_\chi v_\chi\le1$. The squared norm of the operator sending
a function to its inner products with these vectors equals the
norm of the Gram matrix. Apply this to $bR/L_X(R)$ of squared
norm $5+o(1)$. The total linear contribution is at most
$5\alpha/8+O(\delta)+o(1)$ by \eqref{eq:packetbudget}.

In the remaining degrees \eqref{eq:artinprime} gives
\[
   \frac{|c_\sigma|^2}{d_\sigma^2}
      \le\frac{L_X(R^3)}{L_X(R)^2}
                      \left(\frac1{d_\sigma^2}+O(\delta)\right).
\]
For $\delta$ small the right side is less than $5/8$ in
every degree at least three. The total weight in degrees at
least two is at most $1-\alpha$. Taking $\delta$ sufficiently
small in terms of $\eta$, we conclude that some remaining type of
degree two satisfies $|c_\sigma|^2>5/2+4\eta$.

There is at most one such type up to equivalence. The two
distinct prime traces would have Gram matrix $I+O(\delta)+o(1)$
for $L_X$, by \eqref{eq:artinprime} and the bounded traces at
the finitely many deleted primes. The sum of their squared
correlations with $bR/L_X(R)$ would be at most
$(1+O(\delta)+o(1))(5+o(1))$, a contradiction for sufficiently
small $\delta$ in terms of $\eta$. The strict conductor and
correlation bounds define open sets on a late real half-line,
as in Proposition~\ref{prop:score}. Here one uses
Lemma~\ref{lem:packetmom} for local uniform convergence. They
cover the half-line and are disjoint, so a single fixed type
works throughout. Its correlation vanishes in the absence
of a match by the degree-two argument above. This proves
the last implication.
\end{proof}

\begin{cor}\label{cor:packetincrement}
Under the input of Subsection~\ref{sec:gaussvary} (for a fixed group
$G_s$ Hypothesis~\ref{hyp:artinhol} suffices), suppose a nonempty set
of states $s$ has bounded real energies $E(s)$. For each state let there be a fixed finite Galois group
$G_s$ and, along an unbounded sequence of $X$, functions $F$
as above. Suppose with probability $1-o_s(1)$ there is a
common functional $\ell$ as above and for each of the three
samples a new state $s_i$ with
\[
 E(s_i)\ \ge\ E(s)+|\ell(F(g_i y))-b_{p_i}/2|^2-o_s(1),
\]
where the errors are uniform over the samples with this property at
that state. Then $h$ has a finite Galois match. The same holds with
varying groups if for each state all sufficiently large real
$X$ are allowed and \eqref{eq:packetbudget} holds at that state with the same $B$
for all states.
\end{cor}

\begin{proof}
Choose $s_n$ within $n^{-2}$ of the supremum. For this state
at sufficiently large permitted $X$, all three errors in
\eqref{eq:sampletarget} are at most $\sqrt2/n$ except on a set
of probability at most $1/n$. This gives condition 2. In
the varying case take strictly increasing cutoffs tending to
infinity so that beyond the $n$th cutoff these bounds and
\eqref{eq:packetbudget} with both upper errors below $1/n$
hold at $s_n$. Use $s_n$ between consecutive cutoffs. This
gives condition 3.
\end{proof}

The Gram matrix argument needs the common functional.
A separate bounded interpolation for each sample only controls its
size. Constructing simultaneous interpolations, or the states
providing them, remains an additional problem.

\subsection{Two samples for a fixed field}
\label{sec:pairpacket}
\sectionopening{In this subsection, we prove that for a fixed finite Galois group two Frobenius samples suffice in condition 2 of Theorem~\ref{th:packets}, and hence two new states suffice in Corollary~\ref{cor:packetincrement} (Proposition~\ref{prop:pairpacket}). Among inputs on Artin $L$-functions, the proof uses only Hypothesis~\ref{hyp:artinhol}.}

There is a sharpening of condition 2 of Theorem~\ref{th:packets}
which uses the phase of $b$ and a second weight. Write
$P_X^{(2)}(F,\epsilon)$ for the probability of the event
$\mathcal S^{(2)}_\epsilon$ defined by \eqref{eq:sampletarget} for
$i=1,2$ only.

\begin{prop}\label{prop:pairpacket}
In condition 2 of Theorem~\ref{th:packets} one may replace
$P_X$ by $P_X^{(2)}$. Consequently two new states suffice in
the fixed-group case of Corollary~\ref{cor:packetincrement}.
This uses Hypothesis~\ref{hyp:artinhol} only; no
assertion on the location of zeros is used.
\end{prop}
\begin{proof}
\proofstep{Types of small degree}
Necessity follows from the same matrix realization. Suppose
there is no match and the hypothesis with two samples holds.
For irreducible $\sigma$ of the fixed group at a given
$\epsilon$, inflate to the compositum with the field of
the finite character $\psi$ of $h$, and form
$\sigma^*=\sigma^\vee\otimes\psi$. This is an involution on
irreducible types. If $d_\sigma=3$ and $\sigma^*\simeq\sigma$,
then
\[
 (\det\sigma)^2=\psi^3,\qquad \eta=(\det\sigma)/\psi,\qquad
 \eta^2=\psi .
\]
Now $\sigma/\eta$ is self-dual of determinant one. Its
invariant bilinear form is nondegenerate by irreducibility
and symmetric by Schur's lemma and odd dimension. The image
thus embeds in $\mathrm{SO}_3(\C)\simeq\mathrm{PGL}_2(\C)$
as in Lemma~\ref{lem:recoverad}. Proposition~\ref{prop:rank2images},
including its abelian extension assertion, realizes $\sigma$
automorphically. In particular for all such types, and for
$d_\sigma\le2$, we have
\[
 L_X(b\overline{a_\sigma})\to0,\qquad
 L_X(bR\overline{a_\sigma})\to0 .
\]
This follows by Lemma~\ref{lem:probeorth} applied to the two
cuspidal traces in the proof of Theorem~\ref{th:packets}.

\proofstep{An upper bound}
Use the bounded real weight $w(R)=\min(\sqrt R,2)$. Define
\[
 V_XF(y)=\mathbb E_X[w(R_p)\bar b_p F(gy)],\qquad
 t_\sigma=\frac{L_X(bRw\overline{a_\sigma})}{L_X(R)} .
\]
The squared prime norm $L_X(|bRw|^2)/L_X(R)^2$ is at most
$L_X(R^4)/L_X(R)^2=14+o(1)$. For a fixed group the prime
traces are asymptotically orthonormal by Chebotarev as in
Lemma~\ref{lem:artinauto}. Hence for $d_\sigma\ge4$ we have
$|t_\sigma|^2/d_\sigma^2\le14/16+o(1)$. For a three-dimensional
type inequivalent to $\sigma^*$ we have
$t_{\sigma^*}=\overline{t_\sigma}+o(1)$, since $b_p=\psi(p)\bar b_p$
and $a_{\sigma^*}(p)=\psi(p)\overline{a_\sigma(p)}$ at good
unramified primes. The pair of orthogonal traces therefore
gives $|t_\sigma|^2/d_\sigma^2\le14/18+o(1)$ by Bessel's inequality.
For all remaining types subtract $b(2R-16/27)$ from $bRw$
in the correlation, which changes it by $o(1)$ as proved above.
Since
\[
       0\le R(2-w(R))\le32/27\qquad(R\ge0)
\]
by maximizing at $\sqrt R=4/3$, Cauchy--Schwarz gives
$|t_\sigma|\le16/27+o(1)$. The calculation for $U_X$ thus proves
for each fixed group that
\[
        \limsup_{X\to\infty}\ \sup_{H,F}\|V_XF\|_2^2\le14/16 .
\]
Take $\epsilon=1/n$ and, after fixing the group, an allowed
$X>n$ so large that this upper bound holds with error $1/n$.

\proofstep{A lower bound}
Conversely, on this sequence the two-by-two Gram inequality
for \eqref{eq:sampletarget} gives, with
$D_+(R)=\max(R-R^2/4,0)$,
\[
 C_{12}\ge-\sqrt{D_+(R_1)D_+(R_2)}-o(1)
\]
on $\mathcal S^{(2)}_{1/n}$, uniformly. This follows by adding $O(1/n)$
to the diagonal before taking the determinant. Multiply by
$w(R_1)w(R_2)$ and average. By the same uniform integrability
as for the triples, the complement of $\mathcal S^{(2)}_{1/n}$
contributes $o(1)$. Moreover
$\mathbb E_X D_+=3/4+o(1)$, since $R\le(2+2/n)^2$ except on a
set of probability tending to zero. We obtain
\[
 \|V_XF\|_2^2\ge
       \tfrac14(\mathbb E_X Rw)^2
        -\mathbb E_X(w^2)\mathbb E_X D_+-o(1).
\]
Here $\mathbb E_X w^2\le2+o(1)$ and
$\mathbb E_X Rw=\mathbb E_X R^{3/2}+o(1)$, again by uniform
integrability. Let $P$ be the cubic matching $u^{3/2}$ and
its first derivative at $1$ and $3$. For $u>0$ away from
the nodes, repeated Rolle applied to
$t^{3/2}-P(t)-a(t-1)^2(t-3)^2$ with $a$ chosen for a zero
at $u$ gives $a>0$, since the fourth derivative of $t^{3/2}$
is positive. Thus $P(u)\le u^{3/2}$ also at zero by continuity.

The limiting first three moments of $R$ equal those for equal
masses at $1$ and $3$. Therefore
\[
 \liminf\mathbb E_X Rw\ge\lim\mathbb E_X P(R)
   =\frac{1+3\sqrt3}{2},\qquad
 \liminf\|V_XF\|_2^2\ge\frac{4+6\sqrt3}{16}>\frac{14}{16}.
\]
This contradiction proves the assertion. The statement for
new states follows by the same supremum argument as before.
\end{proof}

\subsection{Selecting five samples on a compact group}
\label{sec:compactmarks}
\sectionopening{In this subsection, for $h$ with cuspidal $\operatorname{Sym}^4\pi_h$ and conjugacy classes $[g_p]$ equidistributed in a compact group $K$ as in \eqref{eq:compactlaw}, we prove that if $b_p$ is asymptotically orthogonal to the characters of $K$ of dimension one and two, then one can choose five samples at distinct primes, avoiding any prescribed set of probability at most $10^{-5}$, for which the quantities $A$ and $B$ satisfy $A-B>1/1500$ (Proposition~\ref{prop:fivemarks}). This selection is used in Subsections~\ref{sec:markprojection} and~\ref{sec:realmarks}.}

Here the choice of a finite collection of primes is separated
from the construction of a common approximation on that
collection. There is no assumption of a Galois realization
or automorphy of the comparison characters in this subsection.
The conclusion will only be a correlation. Continue to assume
that $\operatorname{Sym}^4\pi_h$ is cuspidal.

Let $K$ be a compact subgroup of a unitary matrix group, with
bi-invariant probability $dk$, and prescribe conjugacy classes
$[g_p]$ in $K$ for $p\nmid M$. Fix $0<l\le1$ and put
$L(u)=W_{X,l}(u)/l$. Suppose that for every continuous class
function $f$,
\begin{equation}\label{eq:compactlaw}
              L(f(g_p))\ \longrightarrow\ \int_K f(k)\,dk .
\end{equation}
Let $F:K\to H$ be continuous into a complex Hilbert space and
have norm at most one pointwise. 
For the remainder of this subsection we sample only primes
with $R_p\le4$. This restriction is made before any samples are
selected. Set
\[
 q(r)=\frac{3+2r}{5},\qquad P(r)=5r^2-12r+3,\qquad
 m=L(q(R)\mathbf1_{R\le4}),\quad
 u=L(Rq(R)\mathbf1_{R>4}).
\]
Draw $p$ with distribution $L(q(R)\mathbf1_{R\le4}\cdot)/m$
and take $g=k g_p k^{-1}$ for an independent uniform $k\in K$.
We call $(p,g)$ a sample. For five samples with $b_i=b_{p_i}$,
and a common translate $y$ drawn independently with law $dk$,
write
\[
       A=\frac1{10}\sum_{i=1}^5 R_{p_i},\qquad
       B=\left\|\frac15\sum_{i=1}^5\bar b_i F(g_i y)\right\|.
\]

\begin{prop}\label{prop:fivemarks}
Suppose that
\begin{equation}\label{eq:markcancel}
 L(b_p\overline{\chi_\sigma(g_p)})\longrightarrow0
\end{equation}
for every irreducible continuous unitary representation
$\sigma$ of $K$ of dimension one or two, with character
$\chi_\sigma$. For all sufficiently large $X$, even after
excluding an arbitrary measurable set of samples of probability
at most $10^{-5}$, there exist five remaining samples at distinct
primes and a common $y$ satisfying
\begin{equation}\label{eq:selection}
      |b_i|\le2,\qquad A-B>1/1500 .
\end{equation}
The assertion holds uniformly on any fixed compact family of
functions $F$ in the uniform metric.
\end{prop}

\begin{proof}
\proofstep{The truncation}
We bound the effect of the truncation by the fourth-power trace.
Indeed $P(R)=1+3(R-1)+5(R^2-3R+1)$, and
$L(P(R)^2)\to35$ by Lemma~\ref{lem:packetmom}.
For $r\ge4$ we have
\[
 35rq(r)\le\frac{44}{175}P(r)^2,\quad
 35r^2q(r)\le\frac65P(r)^2,\quad
 35r(r-4)q(r)\le\frac4{25}P(r)^2.
\]
To verify, substitute $r=4+x$, giving $P(r)=35+28x+5x^2$
and $5q(r)=11+2x$. Each right side dominates its left
side coefficient by coefficient. Thus $0\le u\le44/175+o(1)$
and
\[
    1-u/4-o(1)\le m\le 1-5u^2/6+o(1).
\]
The upper bound uses Cauchy--Schwarz on the tail with the
second polynomial inequality. For
$D=L((R-R^2/4)q(R)\mathbf1_{R\le4})$ we have
\[
  D\le 3/5+1/25+o(1)=16/25+o(1),\qquad
  m\mathbb E R=7/5-u+o(1)
\]
by the third inequality and the untruncated moments.

\proofstep{The averaging operator}
Use $U F(y)=\mathbb E[\bar b_p F(gy)]$. The scalar multiplier
of $mU$ on the entries of $\sigma$ has modulus
\[
       \frac{|L(bq(R)\mathbf1_{R\le4}
                           \overline{\chi_\sigma(g_p)})|}{d_\sigma}
\]
by the Schur averaging calculation in the proof of
Theorem~\ref{th:packets}, which uses no hypothesis on Artin
$L$-functions.
For $d_\sigma\ge3$, the character has limiting squared
norm one by \eqref{eq:compactlaw} and Schur orthogonality.
Since $L(Rq(R)^2)\to53/25$ and $q(R)\ge11/5$ on the tail,
Cauchy--Schwarz bounds the squared multiplier by
\[
           H(u)+o(1),\qquad H(u)=\frac{53/25-11u/5}{9}.
\]
For dimensions one and two subtract $7b/5$ from the
\emph{truncated} function by \eqref{eq:markcancel}. The
remaining expression is $2b(R-2)/5$ on $R\le4$ and $-7b/5$
on $R>4$. Put $v=L(R\mathbf1_{R>4})$. Since
$L(R(R-2)^2)\to1$, its tail is at least $4v$, and
$\sqrt R\le R/2$ there, the bound $|\chi_\sigma|\le d_\sigma$
gives a multiplier of modulus at most
\[
 \tfrac25\sqrt{1-4v+o(1)}+\tfrac7{10}v+o(1)
     \le\tfrac25+o(1)
\]
by the tangent bound for the square root at one. The square
of $2/5$ is smaller than $H(44/175)$, giving the same bound
in all dimensions.

No uniformity in the character in \eqref{eq:compactlaw} is needed. If $K\subset U(r)$, normalize
$(1+\Re\tr(k)/r)^n$ to have integral one. These kernels
concentrate at the identity, since the continuous base has its
unique maximum there and every nonempty open set has positive
measure by a finite covering by translates. Convolving $F$ with
them gives uniform approximations in the span of finitely many
matrix entries with coefficients in $H$. Indeed the kernel
at $k^{-1}y$ is a polynomial in the entries and their conjugates,
hence a sum of entries of finite tensor products with the
conjugate representation, decomposable by invariant orthogonal
complements. On each such finite sum the multiplier bound
applies by orthogonality. The operator norm on uniform functions
is at most $\mathbb E |b_p|=O(1)$. Approximation and a finite
net in the compact-family case give
\[
               \|mUF\|_2^2\le H(u)+o(1).
\]

\proofstep{Five samples}
Take five independent samples for this calculation. Conditional
independence given $y$ and the diagonal bound
$\|\bar b_i F(g_i y)\|^2\le R_{p_i}$ give
\begin{align*}
 m^2\mathbb E(A^2-B^2)
 &\ge \frac45\left(\frac{(m\mathbb E R)^2}{4}
                         -\|mUF\|_2^2-\frac{mD}{4}\right)\\
 &\ge \frac45\left(\frac{(7/5-u)^2}{4}
           -H(u)-\frac4{25}(1-5u^2/6)\right)-o(1).
\end{align*}
The polynomial on the last line is decreasing on the interval
$[0,44/175]$, and its value at the latter point
exceeds $1/310$ by substitution. Since $m\le1+o(1)$, this
also gives $\mathbb E(A^2-B^2)>1/310$ for large $X$.
The probability of a repeated prime is $o(1)$ since each
prime has probability $O_l((1+X)e^{-X})$. Discard repetitions
and samples in the prescribed exceptional set. As $A\le2$, the
positive contribution removed in this way is at most
$4\cdot5\cdot10^{-5}+o(1)$. Thus some remaining choice has
$A^2-B^2>4/1500$.
Since $A+B\le4$, this proves \eqref{eq:selection}.
\end{proof}

The selection is deterministic and occurs \emph{after} the
exceptional set has been specified. Even a very short $l$
may be used if it is fixed before $X$ tends to infinity. For
$F(g)=\rho(g^{-1})v$ with $\rho$ unitary the common $y$ can
be dropped from $B$. This follows by factoring out the same
isometry $\rho(y^{-1})$ from all five vectors. The condition
\eqref{eq:markcancel} at degree one holds, for instance, if
each such character on $g_p$ is a fixed Dirichlet character
times a fixed power $p^{it}$ for real $t$, up to finitely many
exceptions. This follows from Proposition~\ref{prop:rank1}.

\subsection{A sufficient projection estimate}
\label{sec:markprojection}
\sectionopening{In this subsection, we prove an energy increment criterion on the five samples of Proposition~\ref{prop:fivemarks}: if at every state one can construct vectors satisfying the two pairing conditions and the projection estimate \eqref{eq:scalarprojection}, then some two-dimensional character of the compact group correlates with $b_p$ (Proposition~\ref{prop:markprojection}). Proposition~\ref{prop:orbitmarks} is a version for metric cones and group orbits, and Lemma~\ref{lem:farfrompairs} produces the common vector $D$ from intersection inequalities. The estimate \eqref{eq:scalarprojection} and the inequalities \eqref{eq:farnorm}--\eqref{eq:farpair} are studied in Sections~\ref{sec:newtonrank} and~\ref{sec:projectiontower} and in Subsection~\ref{sec:geometricpower}; a realization by Hecke correspondences is given in Subsection~\ref{sec:realmarks}.}

As in Subsection~\ref{sec:compactmarks}, $\operatorname{Sym}^4\pi_h$ is
assumed cuspidal. We give an energy argument using only selected
samples. A single scalar estimate averaged over the five samples
replaces a possible requirement that the entire projected vector
descend to a prescribed subspace.

\begin{prop}\label{prop:markprojection}
Suppose a nonempty set of states has energies $0\le E(s)\le1$.
At each state fix data $K,[g_p],l$ as in
\eqref{eq:compactlaw}, satisfying \eqref{eq:markcancel} in
degree one, and a compact family of functions $F$ as in
Proposition~\ref{prop:fivemarks}. The group and the interval
length $l$ may depend on $s$. Assume the following construction
is possible for arbitrarily large $X$ at each fixed state.

Choose $F$ in the family and an exceptional set of samples of
probability at most $10^{-5}$. If any remaining quintuple
at distinct primes and common translate satisfies
\eqref{eq:selection}, at least one such choice gives the data
below. Write $E=E(s)$, $t=10^{-4}$, and
$\operatorname{av} u_i=\tfrac15\sum_i u_i$. All errors denoted
$o(1)$ tend to zero for the fixed state as $X\to\infty$ through
the allowed values.
\begin{enumerate}
\item There are vectors $x_i$ and a common vector $D$ in a
Hilbert space, with
\[
 \operatorname{av}\|x_i\|^2\le E+o(1),\qquad
 \|\operatorname{av}\bar b_i x_i\|\le B+o(1),\qquad
 \|D\|\le1+o(1).
\]
The first two conditions hold for a common isometric copy
of the $F(g_i y)$ if $\|F(g)\|^2\le E$ pointwise.
\item There are vectors $w_i$ in this space satisfying
\[
 \operatorname{av}\Re\langle x_i,w_i\rangle\ge E-o(1),\qquad
 \operatorname{av}\Re(\bar b_i\langle w_i,D\rangle)
                                \ge A-o(1).
\]
\item There are orthogonal projections $P_i$, possibly
different, and new states $s_i$ with
$\operatorname{av} E(s_i)\ge\operatorname{av}\|P_iw_i\|^2-o(1)$.
For $z_i=x_i+t b_i D$ assume
\begin{equation}\label{eq:scalarprojection}
 \operatorname{av}\left(
   2\Re\langle z_i,(1-P_i)w_i\rangle-\|(1-P_i)z_i\|^2
                 \right)\le 4\cdot10^{-8}.
\end{equation}
\end{enumerate}
Then for some state there is a two-dimensional irreducible
continuous unitary representation of its group for which
\eqref{eq:markcancel} fails. If the groups and the classes $[g_p]$ are
finite Galois groups and Frobenius classes, then by
Hypothesis~\ref{hyp:artinhol} this gives a finite match.
\end{prop}

\begin{proof}
If all degree-two correlations vanished, Proposition~\ref{prop:fivemarks}
would give the quintuple, hence the indicated construction,
at every state along an unbounded sequence. Positivity of
$\|P_i(w_i-z_i)\|^2$ gives
\[
 \|P_iw_i\|^2\ge
   2\Re\langle z_i,w_i\rangle-\|z_i\|^2
   -2\Re\langle z_i,(1-P_i)w_i\rangle+\|(1-P_i)z_i\|^2 .
\]
Also, by the common vector bound,
\[
 \operatorname{av}\|z_i\|^2
  \le E+2t\Re\left\langle\operatorname{av}\bar b_i x_i,D\right\rangle
                  +2At^2+o(1)
  \le E+2tB+2At^2+o(1).
\]
Combining gives
\[
 \operatorname{av} E(s_i)\ge
      E+2t(A-B)-2At^2-4\cdot10^{-8}-o(1).
\]
As $A\le2$, the increase is at least
$2t/1500-4t^2-4\cdot10^{-8}-o(1)>4\cdot10^{-8}$
for sufficiently large allowed $X$. Start within $4\cdot10^{-8}$
of the supremum to obtain a contradiction. At finite Galois
level, by Hypothesis~\ref{hyp:artinhol}, every degree-two irreducible
has an automorphic realization as in Subsection~\ref{sec:artinprobe}. Lemma~\ref{lem:probeorth} and
Proposition~\ref{prop:comparison} then give the last assertion.
\end{proof}

For example, if $J_i$ is an isometry into another Hilbert space
with distinguished vector $\eta_i$, one may put
$w_i=J_i^*\eta_i$. The two relevant pairings are then with
$J_i x_i$ and $J_iD$. The latter vectors must be images of
the \emph{same} $D$. The first pairing asks for recovery of
the old energy after specialization, the second asks for the
Hecke eigenvalue. If a state transferred back from a subspace
has vector the image of $P_i w_i$ under an isometry, its squared
norm is the energy needed in part 3. In particular one may
use $P_i=\tau_i\tau_i^*$ for an isometric embedding $\tau_i$
of the transferable space.

The projection estimate is only a comparison of mean squared
distances. Its left side equals
\[
       \operatorname{av}\big(\|(1-P_i)w_i\|^2
                          -\|(1-P_i)(w_i-z_i)\|^2\big).
\]
It follows if $w_i$ lies in the transferable subspace for
every $i$, but it does not require this. Orthogonal projection
alone does not give the estimate. Indeed taking $w_i=z_i$ to
be unit vectors perpendicular to the respective subspaces
makes the last display one.

\paragraph{An orbit variant for local pairings.}
A different form of the projection argument is useful
when the local data come from filtrations. Pairwise
numerical covariances need not come from a single
Hilbert space. For example take independent uniformly distributed
random variables $A,B$ with values in $\Z/2\Z$, put $C=A+B$,
$D=(A,B)$, and prescribe the Shannon entropy as squared norm,
zero pairing for independent
pairs and pairing with $D$ equal to the squared norm
for any function of $D$. A simultaneous Hilbert
realization would have
$\|D-A-B-C\|^2=(2+3-6)\log2<0$.

We give a sufficient condition that only uses the
geometry of each individual sample.

Use complete metric cones with vertex $0$, dilations
by positive real numbers and the following properties.
Write $|x|=d(x,0)$, $(x,y)=(|x|^2+|y|^2-d(x,y)^2)/2$.
The pairing is positively homogeneous in each variable.
There is a geodesic interpolation $[x,y]_s$, $0\le s\le1$,
satisfying
\[
 d(w,[x,y]_s)^2\le (1-s)d(w,x)^2+s\,d(w,y)^2-s(1-s)d(x,y)^2,
\]
with equality at the vertex. These assumptions include
the real Hilbert case. They imply uniqueness of the
interpolation by taking $w$ at the same fraction on
another geodesic. The operation $x\boxplus y=2[x,y]_{1/2}$
then satisfies
\[
     |x\boxplus y|^2=|x|^2+2(x,y)+|y|^2,\qquad
     (w,x\boxplus y)\ge(w,x)+(w,y)
\]
by the two midpoint formulas.

\begin{prop}\label{prop:orbitmarks}
Keep the assumptions on states, groups, functions and selection
of Proposition~\ref{prop:markprojection}. Its conclusion
still follows if the three conditions on the selected
data are replaced as follows. At each selected sample
take such a cone with $x_i,y_i,w_i$ and a finite
group $G_i$ of isometries fixing the vertex.
Let $P_i$ denote nearest-point projection to the
common fixed set and $z_i=x_i\boxplus t y_i$. Require
\begin{align*}
 \operatorname{av}|x_i|^2&\le E+o(1),&
 \operatorname{av}|y_i|^2&\le2A+o(1),&
 \operatorname{av}(x_i,y_i)&\le B+o(1),\\
 \operatorname{av}(w_i,x_i)&\ge E-o(1),&
 \operatorname{av}(w_i,y_i)&\ge A-o(1),&
 \operatorname{av} E(s_i)&\ge\operatorname{av}|P_iw_i|^2-o(1).
\end{align*}
Here $s_i$ are new states. In place of
\eqref{eq:scalarprojection} require
\begin{equation}\label{eq:orbitmark}
 \operatorname{av}_i\left(2(w_i,z_i)
       -2\mathbb E_{g\in G_i}(w_i,gz_i)-d(z_i,P_i z_i)^2\right)
                                                \le4t^2+o(1)
\end{equation}
with uniform group averages.
\end{prop}
\begin{proof}
Suppress $i$ and consider
$F(q)=\mathbb E_g d(q,gz)^2$. Its midpoint inequality
makes any minimizing sequence Cauchy by comparing
$F$ at the midpoint to its infimum. Completeness and
continuity give a minimizer, unique by the same inequality.
It is fixed by invariance and hence equals $Pz$,
since at a fixed point $F(q)=d(q,z)^2$.
Use the interpolation inequality from $Pz$ to $w$,
subtract the minimum, divide by $s$ and let $s\downarrow0$.
This gives
\[
       d(w,Pz)^2+d(z,Pz)^2\le\mathbb E_g d(w,gz)^2.
\]
Dilations commute with vertex-preserving isometries.
Indeed the ray through $x$ is determined at fractions
up to one by uniqueness of the segment from $0$,
and at larger factors by the equality
$(x,y)=|x||y|$ for points on the same ray, which
forces their normalized vectors to be equal.
Minimizing $d(w,rPw)^2$ in $r\ge0$ now gives
$|Pw|^2=|w|^2-d(w,Pw)^2$, including the case $Pw=0$.
Since $Pz$ is fixed,
\[
 |Pw|^2\ge |w|^2-d(w,Pz)^2
       \ge 2\mathbb E_g(w,gz)-|z|^2+d(z,Pz)^2 .
\]
Average and use \eqref{eq:orbitmark} and the two
midpoint formulas. The increase of the mean energy of the new states
is at least $2t(A-B)-2At^2-4t^2-o(1)$. The same
supremum argument as before proves the claim.
\end{proof}

In the Hilbert space variant use real inner products,
$y_i=b_iD$ and the group generated by $2P_i-1$.
Averaging over this group gives exactly the projection
and recovers \eqref{eq:scalarprojection} up to the
permitted vanishing error. More generally it would
suffice to bound the average difference
$(w_i,z_i)-\mathbb E_g(w_i,gz_i)$ by $2t^2+o(1)$.
Control for just one transformation of a large group
does not give this average. The pairings with the actual
samples and the inequality for the new states remain essential.

\paragraph{Producing the second pairing from inequalities.}
We give a sufficient collection of numerical intersection
bounds for obtaining a common vector. The proof shows which
errors must be small before dividing by a parameter tending
to zero. We work over the reals for this
calculation. After complexification a phase at a sample can be
inserted by multiplying its two vectors $w_i,x_i$ by that phase.

Write the intersection form on triples with third entry in a
real Hilbert space as
\[
          (a,b,Z)\cdot(a',b',Z')
                    =ab'+ba'-2\langle Z,Z'\rangle .
\]
Assume there are \emph{common} triples $(a_j,b'_j,Z_j)$, with
$Z_j\in H_0$, $a_j,b'_j\ge0$, and $u_j>0$ tending to zero with
\begin{equation}\label{eq:farnorm}
    a_j+b'_j\le2,\qquad
    a_j b'_j-\|Z_j\|^2\ge1-(1+o(1))u_j^2 .
\end{equation}
For each of the finitely many samples independently, take a
linear isometry $J:H_0\to H_1$, a real $\xi$, $s_1=1$,
$s_2=e^{-\xi}$, and a real number $c$. Take a bounded measurable
real function $\varphi$ of mean zero and second moment one on a
probability space with measure $\mu$, and put
\[
              \psi=\frac{c\varphi}{2\cosh(\xi/2)}.
\]
Use the sets $U=\{\varphi>q\}$, $q\in\Q$, the empty set
and their complements. Suppose each is assigned a vector
$N(U)\in H_1$, with $N(U^c)=-N(U)$ and
\begin{equation}\label{eq:nearbound}
 e^{\xi/2}\left\|\sum_U r_U N(U)\right\|
 \le\left\|\sum_U r_U(\mathbf1_U-\mu(U))\right\|_{L^2(\mu)}
\end{equation}
for all finite real combinations. This includes $N(\varnothing)=0$.
For $m=\mu(U)$ and some $z\ge0$ impose the one-sided inequality
\begin{align}
 &\big(z+s_1(1/2-m),\,z-s_2(1/2-m),\,N(U)\big)
            \cdot(a_j-1,b'_j-1,JZ_j)\notag\\
 &\hspace{35mm}\ge
       -(s_1+s_2)u_j\int_U\psi\,d\mu-o_U(u_j).
                                            \label{eq:farpair}
\end{align}
The same $z$ is used for complements. For example an error
$O_U(\theta_j^2+u_j^2\int\psi^2\,d\mu)$ works for
$\theta_j=u_j^{3/5}$. In Section~\ref{sec:newtonrank} we derive
\eqref{eq:farpair} from explicit rank and intersection
hypotheses and give a sharp example for the rank calculation.

\begin{lem}\label{lem:farfrompairs}
The contraction in \eqref{eq:nearbound} sending
$\mathbf1_U-\mu(U)$ to $e^{\xi/2}N(U)$ extends to $\varphi$.
Denote its value by $\eta$ and put $w=J^*\eta$ at that sample.
There is a single $D\in H_0$ of norm at most one such that
$\langle w,D\rangle=c/2$ at every sample.
\end{lem}
\begin{proof}
\proofstep{The vector $\eta$}
Equation \eqref{eq:nearbound} makes the indicated linear map
well-defined and continuous on its span. Subdividing an interval
containing the range of $\varphi$ by rational cuts of mesh
tending to zero approximates $\varphi$ uniformly by linear
combinations of the level indicators and a constant. Subtract
the means and use completeness to obtain $\eta$, of norm at
most one.

\proofstep{The common vector}
For a fixed $U$ put
$H_j=s_1(b'_j-1)-s_2(a_j-1)$. The expression on the left of
\eqref{eq:farpair} equals
\[
    z(a_j+b'_j-2)+(1/2-m)H_j-2\langle N(U),JZ_j\rangle.
\]
Its first term is nonpositive. After dropping it, the
complementary inequality supplies the opposite bound, since
$\int\psi\,d\mu=0$. Thus
\[
 \left|(1/2-m)H_j-2\langle N(U),JZ_j\rangle
                   +(s_1+s_2)u_j\int_U\psi\,d\mu\right|=o_U(u_j).
\]
Taking $U=\varnothing$ gives $H_j=o(u_j)$. As
$a_j b'_j\le1$ by \eqref{eq:farnorm}, the vectors $Z_j/u_j$
have norm at most $1+o(1)$. Pairing with a fixed centered
step approximation and then passing to $\varphi$ therefore gives
\[
 \lim_j\langle J^*\eta,Z_j/u_j\rangle
     =\frac{e^{\xi/2}(s_1+s_2)}2\int\varphi\psi\,d\mu
     =c/2.
\]
In detail the approximation error in the pairing is at most
$1+o(1)$ times the $L^2$ error by \eqref{eq:nearbound},
and the integrals converge by Cauchy--Schwarz. Project $Z_j/u_j$
onto the span of the finitely many $w$ and take a convergent
subsequence in this finite-dimensional space. The limit is
the required $D$.
\end{proof}

For use with \eqref{eq:scalarprojection} one may instead
use $Z_j/u_j$ itself for sufficiently large $j$,
provided that estimate holds for those vectors. A projection
preserving the pairings with the $w_i$ need not preserve the
other terms in \eqref{eq:scalarprojection}. Neither
\eqref{eq:farnorm} nor \eqref{eq:farpair} constructs the
transferable subspace or establishes its comparison with the
specialized vectors. These issues, the numerical intersection
bounds, and the construction of compatible conjugacy classes
$[g_p]$ for a general threshold form must be addressed simultaneously. The next
subsection exhibits a realization of the numerical bounds
alone.

\subsection{A classical realization of the common pairing}
\label{sec:realmarks}
\sectionopening{In this subsection, we construct, for a primitive form $h$ of character $\psi$, a real function $\varphi$ on a finite cover of $\Gamma_0(M)\backslash\HH$ which is an eigenfunction of symmetric Hecke correspondences with real eigenvalues $c_p=\theta_p^{-1}b_p$ (Lemma~\ref{lem:realmarks}), and we show that it realizes the data of Lemma~\ref{lem:farfrompairs} with zero error (Proposition~\ref{prop:classicalpairs}). We then explain why this realization alone does not give the energy increment of Proposition~\ref{prop:markprojection}, and give an enlargement preserving all the centered inner products, with the exact condition \eqref{eq:orthodisk} of Lemma~\ref{lem:r5_orthodisk}. The formula \eqref{eq:neariso} is used in Subsection~\ref{sec:area-pairing}.}

We can construct the second pairing in
Proposition~\ref{prop:markprojection} directly from the Hecke
correspondence, including for a character that has no
Dirichlet square root.

\begin{lem}\label{lem:realmarks}
Let $h$ be a nonzero primitive form of character $\psi$ at
level $M$, and $m$ the order of $\psi$. On a finite cover of
$\Gamma_0(M)\backslash\HH$ with its normalized measure there
is a real bounded Lipschitz function $\varphi$ of mean zero and
second moment one. At every $p\nmid M$ there is a symmetric
correspondence with $p+1$ branches, whose summation operator
$\mathcal H_p$ satisfies
\[
       \mathcal H_p\varphi=\sqrt p\,c_p\varphi,\qquad
       c_p=\theta_p^{-1}b_p\in\R,\qquad
       \theta_p^2=\psi(p).
\]
The phases may be chosen as values of a single character of
a free abelian group on fixed lifts of the residue classes.
\end{lem}

\begin{proof}
\proofstep{The function $\varphi$}
Write $\Gamma=\Gamma_0(M)$. Use the quotient
\[
       \mathcal X=\Gamma\backslash(\HH\times\mu_{4m}),\qquad
       \gamma(z,v)=(\gamma z,\psi(a_\gamma)v)
\]
where $a_\gamma$ is the top left entry and $\mu_{4m}$ is
the group of $4m$th roots of unity. We allow a disconnected
cover and use the orbifold convention at elliptic points.
The character in this action is the inverse of the multiplier
of $h$, since $a_\gamma d_\gamma\equiv1\bmod M$. Use normalized
hyperbolic area on a fundamental region and uniform probability
on the second factor. The area is finite by the fundamental
region description in Subsection~\ref{sec:fourier}. Set
\[
   \varphi(z,v)=\frac{\sqrt2\,\Re(vh(z))}
                 {\left(\int_{\mathcal X}|h(z)|^2\right)^{1/2}}.
\]
This descends, and averaging $v,v^2$ gives the two moments.

\proofstep{The Lipschitz bound}
For the Lipschitz assertion use the quotient of hyperbolic
distance plus the discrete distance in the fiber. In the disk
coordinate $z=x_0+iy_0(1+w)/(1-w)$ about any $x_0+iy_0$ the
equation becomes
$\Delta_{\rm Eucl} h=-(1-|w|^2)^{-2}h$, by the chain rule.
If $g(r)$ is either angular Fourier coefficient of order
$\pm1$, then $f(r)=g(r)/r$ satisfies
\[
          (r^3 f'(r))'=-r^2(1-r^2)^{-2}g(r).
\]
Taylor expansion gives bounded $f,f'$ near zero. Integrating
gives $|f'(r)|\le16\|h\|_\infty/27$ for $0<r\le1/2$.
Since $|f(1/2)|\le2\|h\|_\infty$, both linear Taylor coefficients
in $w,\bar w$ are bounded uniformly at the origin. This bounds
the hyperbolic differential at every center. Integrate along
paths for fixed $v$, and use boundedness for distinct $v$.

\proofstep{The phases}
Take a free abelian group mapping onto $(\Z/M\Z)^\times$,
for example with one generator for each unit. Choose a
square root of the value of $\psi$ on each generator and extend
multiplicatively. Evaluation on a fixed lift for each unit
gives the claimed $\theta_p$ in $\mu_{2m}$. It need not
descend to a character modulo $M$.

\proofstep{The correspondences}
For an integral matrix $T$ of determinant $p$ with lower left
entry divisible by $M$ lift its action to
\[
                (z,v)\longmapsto
        (Tz,\theta_p^{-1}\psi(a_T)v).
\]
Both left and right composition by $\Gamma$ are compatible
since the upper left entries multiply modulo $M$. Taking one
matrix per left $\Gamma$-orbit thus gives a well-defined
multiset of images on the quotient. The representatives are
$\m1j0p$ for $0\le j<p$ and $\diag(p,1)$. Indeed the gcd of
the first column is $1$ or $p$, and the lower entry can be
cleared by left multiplication by an element of $\Gamma$,
since that gcd is prime to $M$. Translation then gives the
unique reduced upper right entry.

\proofstep{Symmetry}
For the reverse edge take $T^\#=pT^{-1}$. Its phase is
$\theta_p^{-1}\psi(d_T)$, inverse to the original one because
$a_Td_T\equiv p\bmod M$. This gives an involution on oriented
edges, since $(\gamma T\delta)^\#=\delta^{-1}T^\#\gamma^{-1}$.
It preserves the measure obtained by summing over branches
and integrating over starting points. Indeed split the
fundamental region for each representative $T$ according to
the $\gamma\in\Gamma$ bringing $Tz$ back to that region.
Up to null boundaries and stabilizers, each piece maps
bijectively to its reversed piece by a hyperbolic isometry
and a permutation of the phases. The central element $-I$
acts trivially since $\psi$ is even. This proves symmetry
and self-adjointness. Applied to $v h(z)$ the sum over
branches gives $\theta_p^{-1}v\sqrt p\,T_p h(z)$ by
\eqref{eq:T}. The scalar $\theta_p^{-1}b_p$ is real by
Lemma~\ref{lem:adj}. Taking the real part proves the formula.
\end{proof}

\begin{prop}\label{prop:classicalpairs}
For any finite collection of good primes satisfying
$|b_p|\le2$, the data in Lemma~\ref{lem:farfrompairs}
exist with common vector $D=\varphi$ and values $c=c_p$
as in Lemma~\ref{lem:realmarks}. Both intersection bounds
\eqref{eq:farnorm} and \eqref{eq:farpair} hold with equality
and zero error. In particular these data exist for the samples
selected by Proposition~\ref{prop:fivemarks}.
\end{prop}
\begin{proof}
Use the real Hilbert space of square integrable functions on
$\mathcal X$ for all the spaces, $J=1$, and let $P_\varphi$
be projection onto the line spanned by $\varphi$. For any
$\xi$ put
\[
 N_p(U)=\frac{e^{-\xi/2}}{2\sqrt p}
       P_\varphi\mathcal H_p(\mathbf1_U-\mu(U))
   =e^{-\xi/2}\frac{c_p}2\left(\int_U\varphi\,d\mu\right)\varphi .
\]
Here $\mu$ is the probability measure just constructed. The
second equality follows from symmetry. Thus complements
negate the vectors, and \eqref{eq:nearbound} follows by
Cauchy--Schwarz since $|c_p|\le2$. Conversely the contraction
bound on centered level indicators implies $|c_p|\le2$ by
approximating $\varphi$ by their span. Take
$(a_j,b'_j,Z_j)=(1,1,u_j\varphi)$ at every sample. The norm
identity is immediate. The two sides of \eqref{eq:farpair}
are both
\[
        -u_j e^{-\xi/2}c_p\int_U\varphi\,d\mu ,
\]
since $(1+e^{-\xi})/(2\cosh(\xi/2))=e^{-\xi/2}$.
The extended contraction takes $\varphi$ to $(c_p/2)\varphi$.
After inserting the phase $\theta_p$ at that sample we have
$w_i=(b_i/2)D$, as required for the second pairing.
\end{proof}

\paragraph{A limitation of this realization.}
This construction gives no passage from a state to new states.
In fact one cannot in general require that it also produce the
first pairing and transfer each whole vector with its full norm. If $w_i=b_iD/2$
and the first pairing holds on a selected quintuple, then
\[
     E\le\frac12\Re\langle\operatorname{av}\bar b_i x_i,D\rangle
              +o(1)\le B/2+o(1).
\]
If the full squared norms transferred, the mean energy of the
new states would be at least $A/2-o(1)$. This already contradicts
\eqref{eq:selection} for states approaching the supremum of
the energy, whenever such quintuples are available at those
states. A larger realization can have components of $w_i$
orthogonal to $D$ which contribute to the first pairing.
Controlling those components under specialization is a
distinct requirement.

\paragraph{Preserving all the centered inner products.}
One can realize \eqref{eq:nearbound} with equality for every
combination while keeping the intersection bounds unchanged.
We give an explicit enlargement. On the real mean-zero
subspace $H_*$ of $L^2(\mathcal X)$ put
\[
        T_p=(c_p/2)P_\varphi,\qquad
        S_p=(1-P_\varphi)+\sqrt{1-c_p^2/4}\,P_\varphi.
\]
These are self-adjoint and $T_p^2+S_p^2=1$. Use
$\widetilde H=H_*\oplus H_*$ and $\widetilde D=(\varphi,0)$.
For $f_U=\mathbf1_U-\mu(U)$ replace $N_p(U)$ by
\[
     \widetilde N_p(U)=e^{-\xi/2}(T_p f_U,S_p f_U).
\]
The projection onto the first summand recovers $N_p(U)$,
and, writing $s_1=1$, $s_2=e^{-\xi}$,
\begin{equation}\label{eq:neariso}
 \langle\widetilde N_p(U),\widetilde N_p(V)\rangle
     =s_1s_2\big(\mu(U\cap V)-\mu(U)\mu(V)\big).
\end{equation}
Take $Z_j=u_j\widetilde D$ and $J=1$. The extended contraction
takes $\varphi$ to the unit vector
$(c_p\varphi/2,\sqrt{1-c_p^2/4}\,\varphi)$, and the proof of
Proposition~\ref{prop:classicalpairs} for the pairings is
unchanged. On complexifying and restoring the phase, one can
even prescribe \emph{any} unit vector $w_p$ with
$\langle w_p,\widetilde D\rangle=b_p/2$. Indeed the
perpendicular part has the prescribed length. A unitary fixing
$\widetilde D$ carries one such part to any other by extending
an isometry on their span. Apply that unitary also to the
underlying vectors before multiplication by the phase.
In the real intersection calculation one may use the real
inner product given by the real part.

The first pairing can be imposed at one sample exactly when the
following inequality holds.

\begin{lem}\label{lem:r5_orthodisk}
Let $\widetilde D$ be a unit vector in a complex Hilbert space,
let $|b_p|\le2$, and let $x$ be a vector with $\|x\|^2=E\le1$.
Put $a=\langle x,\widetilde D\rangle$. After enlarging the space by
a further orthogonal summand if necessary, there is a unit vector
$w_p$ with $\langle w_p,\widetilde D\rangle=b_p/2$ and
$\langle x,w_p\rangle=E$ if and only if
\begin{equation}\label{eq:orthodisk}
       |a-E b_p/2|^2\le E(1-E)(1-|b_p|^2/4).
\end{equation}
\end{lem}
\begin{proof}
Cauchy--Schwarz for the perpendicular parts gives
$|E-a\overline b_p/2|^2\le(E-|a|^2)(1-|b_p|^2/4)$, equivalent
to \eqref{eq:orthodisk}. Conversely prescribe the component
of $w_p$ along the perpendicular part of $x$ to achieve the
desired inner product, then fill the remaining length in an
orthogonal direction. If that part of $x$ is zero the inequality
already forces $E=a\overline b_p/2$. This proves sufficiency
including the boundary cases.
\end{proof}

For finitely many samples this
construction can be carried out separately at each sample but
with the same $\widetilde D$. The scalar $a$ for the different
samples must accordingly come from a common unit functional on
the original vectors. Thus independent choices of isometries
for the complementary summands alone do not settle the
simultaneous problem. They also supply no comparison of the
energies under transfer.

\subsection{Vanishing of the spectral parameter}\label{sec:r5_arch}
\sectionopening{In this subsection, we extend Theorem~\ref{th:frobclass} to cusp forms of arbitrary positive Laplace eigenvalue $1/4-\nu^2$ and show that the approximation \eqref{eq:frerror} forces $\nu=0$ and determines the value of $f$ at complex conjugation (Corollary~\ref{cor:arch}). The corollary is not used later.}

The comparison also gives a converse at the real place.
Let $c_\infty$ denote the conjugacy class of complex conjugation
in $G$.
\begin{cor}\label{cor:arch}
Suppose a bounded smooth primitive weight-zero cusp form of parity
$(-1)^e$ and positive Laplace eigenvalue $1/4-\nu^2$ satisfies
\eqref{eq:frerror} for some finite $L/\Q$ and class function $f$ as
in Theorem~\ref{th:frobclass}. Here primitivity and Hecke normalization
are as in Sections~\ref{sec:intro}--\ref{sec:old} with the indicated Laplace eigenvalue.
Then $\nu=0$ and $f(c_\infty)=2(-1)^e$.
\end{cor}
\begin{proof}
\proofstep{The Bessel function}
Since the spectral restriction is now part of the conclusion, we
give the analytic changes. We have $\nu$ purely imaginary or real
with $|\Re\nu|<1/2$. In the expansion \eqref{eq:exp} replace $K$
by the real function
\[
 K_\nu(t)=\tfrac12\int_{\R}e^{-t\cosh u+\nu u}\,du .
\]
Indeed it satisfies $t^2v''+tv'-(t^2+\nu^2)v=0$ by integrating
$\partial_u^2(e^{-t\cosh u})$ against $e^{\nu u}$ twice by parts.
Substitution $u=w/\sqrt t$ and dominated convergence give
$K_\nu(t)\sim \sqrt{\pi/(2t)}e^{-t}$, since after removing
$e^{-t}$ the integrand is bounded by
$\exp(-w^2/2+|\Re\nu|\,|w|)$ for $t\ge1$. On $t\ge T$ with
$T$ sufficiently large it is positive. A second solution there is
$K_\nu(t)\int_T^t du/(u K_\nu(u)^2)$ by differentiation, and grows
like a positive constant times $e^t/\sqrt t$. Boundedness selects
the first solution, which continues by uniqueness to every $t>0$.
The constant term vanishes by cuspidality.

\proofstep{Decay and coefficient bounds}
At $t\ge T$ the two-sided asymptotic bounds give the same cusp
decay and derivative estimates by comparing the modes with their
values at a sufficiently large fixed height. Evaluation at $t=T$
gives $|c(k)|\ll_\nu\|h\|_\infty\sqrt{|k|/h_0}$ for period $h_0$.
Thus the finite-dimensionality proof applies to the tails, and the
operator, newspace, Fricke and strict inverse-root arguments apply
unchanged. They use only the common mode function, uniqueness of
coefficients, the group actions and decay. In particular the
coefficient at one is nonzero. For Parseval use
$y=T/(\pi X)$ on $X/2<n\le X$ so that $2\pi n y\in[T,2T]$,
and sum the dyadic bounds to get
$\sum_{n\le X}|c_h(n)|^2\ll_{\nu,h}X$.

\proofstep{The Mellin transforms}
For the two Mellin integrals use
\[
 K_\nu(t)=\tfrac12(t/2)^{-\nu}
       \int_0^\infty e^{-u-t^2/(4u)}u^\nu\frac{du}{u},
\]
by substituting $u=(t/2)e^v$ in the defining integral. This gives
\begin{align*}
 \int_0^\infty K_\nu(t)t^{w-1}dt
   &=2^{w-2}\Gamma((w+\nu)/2)\Gamma((w-\nu)/2),\\
 \int_0^\infty K_\nu(t)^2t^{w-1}dt
   &=2^{w-3}
     \frac{\Gamma(w/2)^2\Gamma(w/2+\nu)\Gamma(w/2-\nu)}{\Gamma(w)} .
\end{align*}
For the second identity insert two copies of the integral. Integration
in $t$ contributes $\Gamma(w/2-\nu)$ and the factor
$(u_1u_2/(u_1+u_2))^{w/2-\nu}$ in addition to the power of two.
In the remaining integral the sum $u_1+u_2$ contributes
$\Gamma(w/2+\nu)$ and their first proportion contributes the beta
factor $\Gamma(w/2)^2/\Gamma(w)$. Both computations converge
absolutely for $\Re w>2|\Re\nu|$, as is seen by replacing the
exponents by their real parts.

\proofstep{The comparison}
Consequently Lemma~\ref{lem:fe} now holds with gamma product
$\GR(s+e+\nu)\GR(s+e-\nu)$, by the same Mellin integral and
change of variables. The order bound in Theorem~\ref{th:frobclass}
is unchanged. In the unfolding of Lemma~\ref{lem:self} the second
Mellin integral replaces the old one and is nonzero on
$\Re s>2|\Re\nu|$. Thus the continuation and boundary argument
hold in this half-plane, which contains the line of real part one.
The Tauberian proof of \eqref{eq:means} still works. In particular
the inverse roots divided by $\sqrt p$ tend to zero as required
in the proof of Theorem~\ref{th:frobclass}. The gamma factors are
regular and nonzero on $\Re s\ge1/2$ and their logarithmic second
derivatives tend to zero up any far right vertical line. Hence
the proof from \eqref{eq:frerror} through $u_{p,j}=0$ applies
verbatim with the new gamma shifts. The counting variant is not
needed in this argument.

\proofstep{The gamma factors}
As $P=0$, there is no residue at $1/2$, so $D'=0$. Put
$a_\pm=\sum_i c_i\dim V_i^\pm$, where the signs indicate eigenspaces
of complex conjugation. With $J=(\GR'/\GR)'$ we obtain
\[
 J(s+e+\nu)+J(s+e-\nu)=a_+J(s)+a_-J(s+1).
\]
The double poles of $J$ are $0,-2,-4,\ldots$, all with leading
coefficient one. If $\nu\ne0$, then $-e-\nu$ is not an integer,
so its pole on the left cannot occur on the right. The two terms on
the left cannot cancel a pole. Hence $\nu=0$, and comparison at
$0$ and $-1$ gives $a_+-a_-=2(-1)^e$, which is $f(c_\infty)$.
\end{proof}

\subsection{A sufficient condition on matrix coefficients}\label{sec:r5_matrix}
\sectionopening{In this subsection, we show that if $b_p$ is approximated in the sense of \eqref{eq:frerror} by a bounded matrix coefficient $F$ of a unitary representation of a profinite Galois group $\mathcal G$, then $F$ is the character of a two-dimensional irreducible representation of a finite quotient which matches the form (Proposition~\ref{prop:matrix}).}

The class function need not be given at a fixed finite level if
one has the following bound. Let $\mathcal G$ be the inverse limit
of a sequence of finite Galois groups over $\Q$ from nested fields,
with their surjective restriction maps. For each prime $p$ choose
$\sigma_p\in\mathcal G$ inducing a lift of arithmetic Frobenius at a
chosen prime above $p$. Only its image class at the unramified
primes of each fixed finite extension will be used. Such choices are
possible by lifting a compatible chain of primes and using compactness
for the Frobenius lifts. Equivalently, at each finite level choose
a Frobenius lift in the decomposition group and take a diagonal
subsequence of its restrictions to earlier levels. The residue map
and its compatibility under restriction are as in
\cite[Ch.~8, p.~141, footnote~2, and p.~142]{Milne}.

\begin{prop}\label{prop:matrix}
Suppose $F:\mathcal G\to\C$ is a class function of the form
\[
 F(g)=\langle U(g)v,w\rangle,\qquad \|v\|\,\|w\|\le2,
\]
where $U$ is a strongly continuous unitary representation on a
complex Hilbert space, with inner product linear in the first variable.
Suppose a primitive threshold form satisfies
\[
 \liminf_{u\downarrow0}
 \frac{\sum_{p\nmid M}|b_p-F(\sigma_p)|p^{-1/2-u}}{\log(1/u)}=0.
\]
Then $F$ is the character of one irreducible representation of
dimension two factoring through a finite quotient of $\mathcal G$. This representation
matches the form at every prime in the sense of
Theorem~\ref{th:reduction}.
\end{prop}
\begin{proof}
\proofstep{The mean on $\mathcal G$}
On continuous functions that factor through a finite quotient use the
normalized counting mean of that quotient. It is independent of the
quotient, since all fibers have equal size. These functions approximate
every continuous function uniformly by compactness and the basis
of neighborhoods given by cosets of the kernels. Thus the mean
extends continuously, defining the squared norm $\|f\|_2^2$ as the
mean of $|f|^2$. A continuous function of norm zero vanishes, since
every nonempty open set contains a coset of positive measure.
For continuous class functions the mean equals the limit of
$W_{X,1}(f(\sigma_p))$. For a finite quotient this follows from Chebotarev
and partial summation as in Theorem~\ref{th:frobclass}. Indeed the
error $o(x/\log x)$ in a class count relative to its expected
fraction gives $o(1)$ after weighting by $(\log p)/p$ on the
interval, and \eqref{eq:means} handles the total. Uniform approximation
by class functions follows by averaging finite approximants under
conjugation.

\proofstep{Norm and orthogonality}
For some fixed $u<1/4$ with $u>0$ the discrepancy sum is finite.
As $|b_p|\ll p^{7/64}$ at good primes, the contribution to
$W_{X,1}(|b_p-F(\sigma_p)|^2)$ is at most the sum times
$O((1+X)\exp((-1/2+u+7/64)X))$, tending to zero. Consequently
$\|F\|_2=1$ by \eqref{eq:means}. Also $F$ is orthogonal to every
one-dimensional character of a finite quotient, by
Proposition~\ref{prop:rank1} and Cauchy--Schwarz. Indeed such a
character factors through a finite abelian extension of $\Q$ and
hence a cyclotomic field by \cite[Ch.~I, Thm.~4.16, p.~49]{CFT}.
On unramified primes outside its modulus it gives a Dirichlet
character by arithmetic Frobenius.

\proofstep{Approximation by characters}
We show that $F$ is a uniform limit of sums of irreducible
characters of finite quotients satisfying
\begin{equation}\label{eq:coeffnorm}
 F_j=\sum_\pi a_{\pi,j}\chi_\pi,\qquad
 \sum_\pi (\dim\pi)|a_{\pi,j}|\le2.
\end{equation}
Let $N_j$ be the kernel of the $j$th finite quotient. In the closed convex hull
of $U(N_j)v$ take the unique vector $v_j$ of smallest norm. A
minimizing sequence is Cauchy by the parallelogram identity applied
to pairs and their midpoints, which also proves uniqueness.
Thus $v_j$ is fixed by $N_j$, $\|v_j\|\le\|v\|$, and $v_j\to v$
because the entire orbit lies in any prescribed ball about $v$
for large $j$. By normality its translates span a finite-dimensional
representation of the quotient. Project $w$ onto that span and
average the resulting coefficient under conjugation in the quotient.
This gives a class function $F_j$ converging uniformly to $F$.

In each irreducible summand of dimension $d$, averaging a matrix
under conjugation gives its trace times $I/d$, since the average
commutes with the group and each eigenspace is invariant. Thus
the summand's coefficient after averaging is the character times
the inner product of the two vector components divided by $d$.
Sum, group equal characters and use Cauchy--Schwarz to get
\eqref{eq:coeffnorm}. Irreducible characters form an orthonormal
set for our mean, identifying characters inflated to larger quotients.
Indeed the average on the space of maps between two irreducibles
of $A\mapsto\pi(g)A\pi'(g)^{-1}$ projects onto the space of
intertwiners. Its trace is the character inner product, and its
rank is zero or one by irreducibility and the eigenspace argument.

\proofstep{Conclusion}
Writing $a_\pi=\langle F,\chi_\pi\rangle$ for this mean, passage
to the limit on finite sets gives $\sum_\pi(\dim\pi)|a_\pi|\le2$.
Also $\sum_\pi|a_\pi|^2=1$, since the distances to finite character
spans tend to zero by \eqref{eq:coeffnorm}. With the one-dimensional
terms absent,
\[
 2\ge\sum_\pi(\dim\pi)|a_\pi|\ge2\sum_\pi|a_\pi|
   \ge 2\bigg(\sum_\pi |a_\pi|^2\bigg)^{1/2}=2 .
\]
Equality forces only one term of modulus one in dimension two.
Thus $F=c\chi_\pi$ pointwise. Apply Theorem~\ref{th:frobclass}
to this function on a finite quotient to get $F(1)=2$, so $c=1$.
The recovered power identities give matching polynomials at
almost all primes, and Proposition~\ref{prop:comparison} finishes.
\end{proof}

\subsection{Recovering separate places over a number field}
\label{sec:separate}
\sectionopening{In this subsection, for the families of Section~\ref{sec:fields} over a number field $F$, we realize each simultaneous tuple of eigenvalues in a cuspidal representation of $\GL_2(\A_F)$ (Lemma~\ref{lem:fieldpi}), separate ideals by ray classes (Lemma~\ref{lem:ray}), and prove that approximation of the traces by a class function of Frobenius gives every local factor and cyclotomic eigenvalues (Theorem~\ref{th:separate}). Lemma~\ref{lem:ray} and Theorem~\ref{th:separate} are used in Section~\ref{sec:eight} and Subsection~\ref{sec:firsttower}, and Theorem~\ref{th:separate} in Subsection~\ref{sec:oneaverage}.}

We return to the families of Section~\ref{sec:fields}. Equal norms
cause an ambiguity in recovering individual local factors. We
remove it by twisting through a suitable finite ray class group.
In particular the finite-image hypothesis of Proposition~\ref{prop:F}
can be weakened to dependence on Frobenius of just the traces
outside finitely many primes.

\begin{lem}\label{lem:fieldpi}
Every simultaneous tuple $b_v$ of good eigenvalues of a nonzero
family in Section~\ref{sec:fields} occurs in a unitary cuspidal representation
$\pi$ of $\GL_2(\A_F)$ with finite-order central character. At every
$v\nmid\mathfrak n$ its standard Euler polynomial is
$1-b_v X+\chi(v)X^2$, with $X=(\Nm v)^{-s}$.
\end{lem}
\begin{proof}
\proofstep{The adelic function}
Take a simultaneous eigenfamily. For positive determinant at all real
places put
\[
 \Phi(g_\infty,x)=(\mathcal F(x)|g_\infty)(0,1)
 \qquad(x\in\GL_2(\A_{F,f})).
\]
This is left $\GL_2^+(F)$-invariant. Extend by left $\GL_2(F)$-invariance
to all components. Indeed any pattern of signs occurs for some
$t\in F^\times$ since $F$ is dense in $F\otimes_\Q\R$ by a rational
basis. Multiply on the left by $\diag(t,1)$ to reach positive
determinants. Two choices differ on the left by an element of
$\GL_2^+(F)$. The resulting function is nonzero by transitivity,
smooth at infinity and right invariant by $\mathcal K_1$ at finite
places.

\proofstep{Boundedness}
It is bounded. For each of the finitely many retained components
the lift in Proposition~\ref{prop:F} is a cusp form on the real points
of restriction of scalars of $\SL_2$. To check all the rational
parabolics, over an algebraic closure the group is a product of
copies of $\SL_2$, one per embedding of $F$. In a product, a
parabolic is a product of parabolics. Here this can be seen by
conjugating to contain the upper triangular groups and using the
two Bruhat cells in each factor. If some Weyl element occurs in
a coordinate, conjugating its upper unipotents gives all the lower
ones in that coordinate. Since the embeddings are transitive under
Galois, a proper rational parabolic therefore chooses a line in
every coordinate, conjugate under Galois. Each line is defined over
its copy of $F$ by taking the ratio of its coordinates. They come
from one line over $F$, hence one conjugate by $\SL_2(F)$ of the
upper triangular group. Integration over its unipotent radical is,
up to normalization, exactly the horizontal mean imposed in
Section~\ref{sec:fields}. In fact after this conjugation write the infinite
argument as a translation times a positive dilation times a compact
element. Left translations add to the first coordinate and the right
compact factor contributes a constant phase. The period lattice for
the integral and the prescribed one have a common sublattice.

The other automorphic form conditions were proved in
Proposition~\ref{prop:F}. The split central torus is trivial. Hence
\cite[Thm.~7.9 and the proof of Thm.~8.4, pp.~22--24]{Borel}
gives boundedness on the whole group. This bounds each retained
component, since the phases have modulus one. The links by
$\diag(t,1)$ with totally positive $t$ give the same bound on all
components, and hence on $\Phi$.

\proofstep{The central character}
Scalar ideles act by a finite-order character $\omega$. Indeed,
given a scalar idele $z$, multiply it by $a\in F^\times$ so that
$az_v$ is a unit congruent to one modulo $\mathfrak n$ at the
level places, by finite approximation as in Section~\ref{sec:fields}.
Write $(az)_f=t_{\mathfrak b}u$, with $u$ a scalar unit idele
in $\mathcal K_1$. The fractional ideal $\mathfrak b$ is prime to
$\mathfrak n$. By \eqref{eq:central}, extended multiplicatively to
fractions, the action on $\Phi$ has scalar
\[
 \chi(\mathfrak b)\prod_{w\ {\rm real}}\operatorname{sgn}(a_w z_w)^{k_w}.
\]
The formula on the positive components suffices since scalars
commute with the left action. Since $\Phi\ne0$ this is independent
of choices and multiplicative. It is locally constant by the formula,
trivial on $F^\times$, and has finite image by Proposition~\ref{prop:F}.
In particular $\omega_v(\varpi_v)=\chi(v)$ at good places, and
$\omega_v$ is trivial on units there. The quotient modulo the center
has finite volume \cite[Lecture~2, p.~17]{Cogdell}, so the bounded
function belongs to the space with this unitary central character
and finite squared norm.

\proofstep{Cuspidality}
For the adelic constant term take a fractional ideal $\mathfrak d$
so small that
$x^{-1}n(\widehat{\mathfrak d})x\subset\mathcal K_1$, where
$n(u)=\m1u01$ and the hat denotes the product of the local lattices.
A fundamental set for $F\backslash\A_F$ is an archimedean
parallelepiped for $\mathfrak d$ times $\widehat{\mathfrak d}$,
by finite approximation and $F\cap\widehat{\mathfrak d}=\mathfrak d$.
We may shrink $\mathfrak d$ further. For positive determinants the
constant term reduces to the mean of
$\mathcal F(x)|n(u_\infty)g_\infty$ at the base point.
Here $\mathcal F(x)=f_{\mathfrak a}|\gamma^{-1}$ with
$\gamma\in\GL_2^+(F)$. Factor $\gamma^{-1}=\delta b$ with
$\delta\in\SL_2(F)$ and $b$ upper triangular by matching first
columns. Conjugating $n(u_\infty)$ through $b$ scales its argument
by some $r\in F^\times$. Choose $r\mathfrak d$ inside a period
lattice of $f_{\mathfrak a}|\delta$. The mean is zero at the point
given by $bg_\infty$, with a phase independent of $u_\infty$.
For other signs conjugate first by the rational diagonal used to
extend $\Phi$. Scaling the integration variable by $t\in F^\times$
preserves probability measure on the additive quotient. This proves
cuspidality.

\proofstep{An irreducible constituent}
By \cite[Thms.~3.6--3.7, Def.~3.5]{Cogdell} choose an irreducible
summand of the cuspidal Hilbert space onto which $\Phi$ has nonzero
orthogonal projection. The projection commutes with right translations
and preserves the $\mathcal K_1$ invariance and all good eigenvalues.
At such a place the local representation is spherical and generic.
By \cite[Cor.~4.1.2, Prop.~7.2 and Thm.~7.1]{Cogdell}
the two spherical double cosets for $\diag(\varpi,1)$ and $\varpi I$
act by $\sqrt{\Nm v}$ times the sum and by the product of the two
standard inverse roots, respectively, with compact volume one.
Comparison with \eqref{eq:field} and the scalar calculation gives
the asserted polynomial.
\end{proof}

\begin{lem}\label{lem:ray}
Given finitely many distinct nonzero integral ideals and a finite
set of excluded primes, there is a finite modulus supported away
from these primes and the given ideals for which their ray classes
are all distinct.
\end{lem}
\begin{proof}
Consider any two of the ideals. If their quotient is nonprincipal
nothing is needed. Otherwise let the quotient be $(a)\ne\mathcal O$.
Choose a prime $v$ with $v(a)\ne0$ and a rational prime $\ell$
dividing neither $v(a)$ nor the residue characteristic at $v$.
Let
\[
 E=F(\zeta_\ell,\sqrt[\ell]{u}:u\in\mathcal O^\times).
\]
This is a finite Galois extension by \cite[Thm.~5.1]{Milne}.
It is unramified at $v$. Inertia must permute the roots of each
defining polynomial preserving their reductions. Those reductions
are distinct since the constants and $\ell$ are units there.
Consequently $a$ is not an $\ell$th power in $E$, by its valuation.
The splitting field $E(\sqrt[\ell]{a})$ of the enlarged collection
of polynomials is Galois over $F$. A nonidentity element above
the identity of $\operatorname{Gal}(E/F)$ moves every root of
$X^\ell-a$, since it fixes $\zeta_\ell$. The same holds for its
conjugates.

By \cite[Thm.~8.31]{Milne} choose a prime $\mathfrak r$ with this
Frobenius class, avoiding all excluded primes, the given ideals,
the primes over $\ell$ and the support of $(a)$. Modulo
$\mathfrak r$ all global units are $\ell$th powers but $a$ is not.
Indeed Frobenius fixes the reductions of the unit radicals and
moves those of the radicals of $a$, which are distinct. Hence
no generator of $(a)$ can be congruent to one at $\mathfrak r$.
Take the product of the distinct primes selected for all pairs.
\end{proof}

\begin{thm}\label{th:separate}
Let $(b_v)$ be one simultaneous tuple as in Lemma~\ref{lem:fieldpi}.
Let $L/F$ be finite Galois with group $G$ of exponent $N_G$, and
$f:G\to\C$ any class function. Suppose over good primes unramified
in $L$ that
\begin{equation}\label{eq:frfield}
 \liminf_{u\downarrow0}
 \frac{\sum_v |b_v-f(\sigma_v)|(\Nm v)^{-1/2-u}}{\log(1/u)}=0 ,
\end{equation}
where $\sigma_v$ is arithmetic Frobenius. For any $\pi$ as in
Lemma~\ref{lem:fieldpi} write $s_{v,k}$ for the $k$th power sum
of the nonzero inverse roots of the standard Euler factor at $v$.
Then for every finite prime $v$ and $k\ge1$,
\[
 s_{v,k}=\frac{1}{|I_v|}\sum_{i\in I_v} f(\varphi_v^k i),
\]
where $\varphi_v$ lifts Frobenius and $I_v$ is inertia in $G$.
All these inverse roots are $N_G$th roots of unity. In particular
$b_v\in\Z[\zeta_{N_G}]$ at every good place. If each simultaneous
tuple admits its own $L$ and $f$ satisfying \eqref{eq:frfield},
one cyclotomic ring contains the eigenvalues of every individual
good operator on the family space.
\end{thm}
\begin{proof}
\proofstep{Places of equal norm grouped together}
The proof of Theorem~\ref{th:frobclass} extends to $F$ with
the following facts. The argument also applies to any
unitary cuspidal $\pi$ of degree two with finite-order central
character and the indicated discrepancy away from finitely many
primes.

\begin{enumerate}
\item By \cite[\S2.1, (2.1)--(2.4), pp.~4--5]{TZ}, for the standard
$L$-function the finite factors have at most two nonzero inverse roots
of modulus at most $(\Nm v)^{3/10}$, including at ramified places.
All real gamma shifts in the product, after replacing each complex
gamma by two real gammas, have real part at least $-3/10$.
The completed function is entire of order one. Their normalization
on positive real scalars holds since the central character has finite
order. For reflection use \cite[Thm.~9.1]{Cogdell} with $n=2$,
$m=1$ and the trivial character. The dual local parameters are the
complex conjugates by \cite[\S2.1]{TZ}, and the exponential conductor
factor has no divisor. Thus the orders agree at $z$ and $1-\bar z$.
For the induced characters on the other side use the same cyclic
subgroup expansion, now with base field $F$ in
\cite[Def.~2.9.1, Thm.~2.9.2]{Snyder}. The inducing field is $L^H$
over $F$ and its finite-order Hecke characters still have the order
bound above in degree one after removing the possible poles.

\item The determinant at unramified places is a finite-order idele
class character evaluated at uniformizers. It factors on ideals
away from finitely many primes through a ray class group. Indeed
the character is trivial on sufficiently small local unit groups at
those primes, on the full unit groups elsewhere, and on the connected
component at infinity. A totally positive generator congruent to
one for that modulus therefore gives value one. Use the corresponding
ray class field \cite[Ch.~V, Thms.~3.5--3.6]{CFT} in the compositum
for the second-power difference.
\item $\#\{v\text{ prime of }F:\ \Nm v\le x\}=O_F(x/\log x)$, since each rational prime has at most $[F:\Q]$
primes above it. Thus all the absolute convergence and partial
summation estimates hold with $\Nm v$ in place of $p$, using
\cite[Thm.~8.31]{Milne} for natural density over $F$. At nonzero
height the constant term in the class function contributes
$O_t(1)$ by the Euler logarithm of $\zeta_F(1+2u+2it)$, using
\cite[(2.3) and the following sentence]{TZ} in degree one for
the trivial character. Its only pole on that line is at one and
there are no zeros there.
\end{enumerate}

In particular the polynomial replacement contributes
$o(\log(1/u))$ along the sequence of \eqref{eq:frfield} by the
strict exponent $3/10<1/2$, and the terms of degree at least three
after replacement converge absolutely on the boundary. The residues
off the center vanish by the same reflection and integration.
Formula \eqref{eq:jensenfr} and the vertical limit apply unchanged
since $(\GR'/\GR)'(s+\mu)$ tends to zero for every fixed shift
$\mu$ on a sufficiently far right vertical line. Write
\[
 U_{v,k}=s_{v,k}-\frac1{|I_v|}\sum_{i\in I_v} f(\varphi_v^k i).
\]
This is the difference of power sums by the inertia projection
calculation in Section~\ref{sec:frobclass}. At frequency $j\log p$ the
second derivative of the finite logarithm now gives
\begin{equation}\label{eq:pooled}
 \sum_{\substack{v\mid p\\ d_v\mid j}}d_v U_{v,j/d_v}=0,\qquad
 (\Nm v=p^{d_v}).
\end{equation}
Indeed the factor $k(\log\Nm v)^2$ for $k=j/d_v$ equals
$j d_v(\log p)^2$.

\proofstep{Separating the places}
Fix $p,j$ and use Lemma~\ref{lem:ray} for the ideals $v^{j/d_v}$
in \eqref{eq:pooled}, excluding every prime over $p$. For each
character $\eta$ of the resulting ray class group use the twist
$\pi\otimes(\eta\circ\det)$ and multiply $f$ by $\eta$ on the
compositum with the ray class field, pulling back both functions.
Here on ideles evaluate $\eta$ on the fractional ideal of a
representative congruent to one at the modulus, obtained by
multiplication by a global element. Two choices have quotient
generated by an element congruent to one there. Thus this realizes
the character with the required uniformizer convention. On the
Galois side the identification is by arithmetic Frobenius as in
\cite[Ch.~V, Thms.~3.5--3.6]{CFT}. Twisting is an isometry onto
its image on cuspidal spaces by multiplication by
$\eta(\det g)$, since unipotents have determinant one. It preserves
irreducibility, and the new central character is $\omega\eta^2$.
The discrepancy outside the finitely many excluded primes has
unchanged modulus.

At a place unramified for $\eta$, every standard inverse root of
$\pi_v$ is multiplied by $\eta(v)$, even when $\pi_v$ is ramified.
Indeed the Whittaker functions of the twist are
$\eta_v(\det g)W(g)$ since the Whittaker functional is unchanged
on unipotents. In the local integrals
\[
 \int_{F_v^\times}W(\diag(y,1))|y|_v^{s-1/2}\,d^\times y
\]
this substitutes $\eta(v)X$ for $X=(\Nm v)^{-s}$. Thus the normalized
generator of the fractional ideal of these integrals undergoes exactly
this substitution by \cite[Lecture~6, pp.~45, 47, Thm.~6.1 and
Def.~6.1]{Cogdell}. For the inertia average at $v\mid p$ the
multiplier is $\eta(v)^k$ at power $k$, since the ray class field
is unramified there and inertia in the compositum maps onto inertia
in $L$. Indeed the kernel on inertia fixes both fields, and the
ramification index of the compositum is at least that in $L$ by
multiplicativity. Inertia order equals this index
\cite[Ch.~8, pp.~141--142]{Milne}.

Applying \eqref{eq:pooled} after each twist gives
\[
 \sum_{\substack{v\mid p\\d_v\mid j}}
      d_v U_{v,j/d_v}\,\eta(v^{j/d_v})=0
 \qquad\text{for every }\eta.
\]
The ideals have distinct classes. Orthogonality of the finite
abelian characters separates every summand, proving $U_{v,k}=0$
on taking $j=k d_v$. As in Theorem~\ref{th:frobclass}, periodicity
in $k$ and the Vandermonde determinant now give the claimed orders.
Finally apply the finite tuple argument of Proposition~\ref{prop:F}
to take a common multiple of the exponents.
\end{proof}

The conclusion at a level place concerns the standard local factor of
$\pi$. An eigenvalue on an arbitrary choice of vectors there would
require a separate operator calculation. The operators in
\eqref{eq:field} are specified only at good places.
\subsection{One trace for each rational prime}\label{sec:oneaverage}
\sectionopening{In this subsection, for unitary cuspidal $\pi$ on $\GL_2(\A_F)$ with finite-order central character, we prove the bound \eqref{eq:d2} for places of degree two when the normal closure of $F$ is solvable over $F$ (Lemma~\ref{lem:d2}, with the moment bound \eqref{eq:unimoment}), and show that approximation of the sums $B_p$ of the degree-one traces by a class function of Frobenius determines all local factors, the archimedean shifts, and gives cyclotomic eigenvalues (Theorem~\ref{th:rattraces}). Theorem~\ref{th:rattraces} is used in Subsection~\ref{sec:firsttower}, \eqref{eq:unimoment} in Section~\ref{sec:towermom} and Subsection~\ref{sec:moreclasses}.}

For algebraicity it can suffice to know only the sum of the
degree-one traces. Two issues arise: a place of degree two
contributes to the logarithm on its line of convergence, and the
sum does not determine which place over a rational prime
contributes which trace. An estimate for a quadratic Asai transfer
handles the first, and positivity of the multiplicities of the
roots of a product of polynomials the second.

Throughout this subsection $\pi$ is unitary cuspidal on
$\GL_2(\A_F)$ with finite-order central character $\omega$,
$n=[F:\Q]$, $q_v=\Nm v=p^{d_v}$ at $v\mid p$, and $Q_v$ is the
standard polynomial in $q_v^{-s}$. Use the notation $s_{v,k}$ of
Theorem~\ref{th:separate}, with $b_v=s_{v,1}$. At a rational
prime of good reduction put
\[
             B_p=\sum_{\substack{v\mid p\\ d_v=1}}b_v .
\]
Sums in the hypotheses can omit a fixed finite set of rational
primes, including all ramification.

\begin{lem}\label{lem:d2}
Let $K$ be the normal closure of $F/\Q$. If $K/F$ has solvable
Galois group, then as $u\downarrow0$
\begin{equation}\label{eq:d2}
       \sum_p p^{-1-2u}\sum_{\substack{v\mid p\\d_v=2}} |b_v|^2
                           \ll_\pi \log(1/u).
\end{equation}
This includes every Galois $F/\Q$ and every $F$ of degree at most five.
\end{lem}
\begin{proof}
\proofstep{A moment estimate}
For any unitary cuspidal
representation $\tau$ of a general linear group over any number
field, write $\lambda_\tau(w)$ for the sum of its unramified
inverse roots. Outside a finite set of places
\begin{equation}\label{eq:unimoment}
             \sum_w |\lambda_\tau(w)|^2 q_w^{-1-u}
                          \ll_\tau\log(1/u).
\end{equation}
Indeed take the real logarithm of the incomplete Rankin--Selberg
product for $\tau$ and its dual at $1+u$. All powers have
nonnegative coefficients, the first being the specified square.
The product converges in $\Re s>1$ and has a simple pole at one
by \cite[\S2.2, (2.7)--(2.8), pp.~5--6]{TZ}. One can first
take the logarithms of the finite products, since the local
pair roots are strictly smaller in modulus than $q_w$ by the
bounds there. A unitary norm twist to normalize the central
character on the positive real scalars cancels out of this
product. By Cauchy--Schwarz the estimate extends to finite
isobaric sums of such representations.

\proofstep{Base change to $K$}
Write $H=\operatorname{Gal}(K/F)$. Base change $\pi$ to $K$
along a tower of cyclic extensions of prime degree, obtained
from a composition series of $H$. At each step use
\cite[Thm.~26.1, (26.7), p.~188]{Arthur}. Away from finitely
many primes the Satake eigenvalues are raised to the relative
residue degree, so in a tower these exponents multiply. If
cuspidality first fails at some step, parts (iii)--(iv) give
two unitary characters there, since the rank is two. The original
roots then have modulus one at all the primes under consideration,
so \eqref{eq:d2} follows from $\sum_p p^{-1-2u}\le\log\zeta(1+2u)$.

Suppose instead that $\pi_K$ is cuspidal. It is $H$-invariant,
since at almost all places its Satake parameters depend only
on the underlying place of $F$ and the residue degree. Apply
strong multiplicity one \cite[Thm.~4.3]{Cogdell} to each
conjugate. Fix $g\in\operatorname{Gal}(K/\Q)$ with
$g^2\in H$ and $g\notin H$. Set
\[
       E=K^{\langle g^2\rangle},\qquad E_0=K^{\langle g\rangle}.
\]
Here $E$ contains $F$, and $E/E_0$ is quadratic. By cyclic
descent \cite[Cor.~1, p.~501]{Rajan}
there is a cuspidal $\pi_E$ of rank two over $E$ whose base
change is $\pi_K$. Indeed $K/E$ is cyclic, possibly of composite
degree, and $\pi_K$ is unitary and invariant under its group.
The descended central character is unitary since its modulus
is a real power of the norm \cite[Prop.~1.1, pp.~9--10]{Rohrlich}
and it becomes unitary on base change, as seen on
unramified determinants.

\proofstep{The Asai transfer}
Consider the Asai transfer $A$ of $\pi_E$ for $E/E_0$. This is
an isobaric automorphic representation on $\GL_4(\A_{E_0})$
by \cite[\S2, pp.~1361--1362]{Krish}. At a split prime $w$
its unramified parameters are the four products of parameters
at the two primes above $w$. At an inert unramified prime $w$
with $W$ above it, if $\alpha',\beta'$ are the parameters at $W$,
the polynomial in $X=q_w^{-s}$ is
\[
          (1-\alpha' X)(1-\beta' X)(1-\alpha'\beta' X^2).
\]
Indeed $q_W=q_w^2$ and a uniformizer at $w$ is one at $W$,
so the formula for principal series on p.~1362 of \cite{Krish}
gives these three factors. Thus $\lambda_A(w)=\lambda_{\pi_E}(W)$.

The cuspidal summands of $A$ are unitary. For any
$\epsilon>0$ there are arbitrarily large split $w$ for which
both traces above $w$ have modulus at most $q_w^\epsilon$.
In fact the other split primes have convergent sum of $q_w^{-1}$
by \eqref{eq:unimoment} at any sufficiently small fixed positive
$u<2\epsilon$. All split primes together have divergent sum,
by the pole of $\zeta_E$ and the absolute convergence of the
inert and higher-power terms of its logarithm at one. At the
chosen split places each rank-two parameter has modulus between
$(2q_w^\epsilon)^{-1}$ and $2q_w^\epsilon$, by the unitary
determinant and the trace bound. Thus a summand of rank $r$
has determinant of modulus between $(2q_w^\epsilon)^{-2r}$
and $(2q_w^\epsilon)^{2r}$. This modulus is a fixed real power
of $q_w$ by \cite[Prop.~1.1]{Rohrlich}. Letting $q_w$ grow
and then $\epsilon$ decrease gives exponent zero. We may therefore
apply \eqref{eq:unimoment} to $A$.

\proofstep{Places of degree two}
Given $v\mid p$ of degree two outside the finite exceptional
set, take a prime $\mathfrak P$ of $K$ over $v$ and for $g$ take
its arithmetic Frobenius over $p$. The decomposition group is
$\langle g\rangle$ and its intersection with $H$ has index
two in it, by multiplicativity of residue degrees. Thus this $g$
is among those just considered. Below $\mathfrak P$ the primes
$W$ of $E$ and $w$ of $E_0$ have norms $p^2$ and $p$, respectively,
so $w$ is inert. The residue degrees of $\mathfrak P$ over $W$
and over $v$ are both $\operatorname{ord}(g^2)$. Hence the two
pairs of parameters at $W$ and $v$, raised to this same power,
agree as multisets. Their maximum moduli agree, and the smaller
modulus at $W$ is at most one. Consequently
\[
               |b_v|\le 2+|\lambda_A(w)|.
\]
Sum over the finitely many $g$, applying \eqref{eq:unimoment}
with $2u$ in place of $u$. The multiplicity for a given $g,w$
is at most one since $w$ determines $W$ and then $v$.
This proves \eqref{eq:d2}. The last assertion follows because
$H$ acts faithfully on the other $n-1$ embeddings of $F$, and
$S_4$ is solvable by the series through $A_4$ and its normal
Klein four group.
\end{proof}

\begin{thm}\label{th:rattraces}
Assume \eqref{eq:d2}, for instance by Lemma~\ref{lem:d2} or
a uniform bound on the degree-two traces. Let $L/\Q$ be any
finite Galois extension, with group $G$ of exponent $N_G$.
For a class function $f:G\to\C$ suppose
\begin{equation}\label{eq:firstpooled}
 \liminf_{u\downarrow0}
     \frac{\sum_p |B_p-f(\sigma_p)| p^{-1/2-u}}{\log(1/u)}=0
\end{equation}
with arithmetic Frobenius $\sigma_p$. It suffices that
$\#\{p\le x:B_p\ne f(\sigma_p)\}=o(x^{3/7}/\log x)$.
Then $f(1)=2n$ and for every $p$ and $j\ge1$,
\begin{equation}\label{eq:poolednew}
 \sum_{\substack{v\mid p\\d_v\mid j}}d_v s_{v,j/d_v}
   =\frac1{|I_p|}\sum_{i\in I_p} f(\varphi_p^j i)
\end{equation}
with inertia and a Frobenius lift in $G$. Every inverse root
of $Q_v$ satisfies $\alpha^{N_G/\gcd(N_G,d_v)}=1$, even at
omitted places. All $b_v$ belong to $\Z[\zeta_{N_G}]$.
In the real gamma factors of the standard completion of $\pi$ the
only shifts are $0,1$ with multiplicities
$(2n+f(c_\infty))/2$ and $(2n-f(c_\infty))/2$, respectively,
where $c_\infty$ is complex conjugation in $G$.

If $f$ is a rational linear combination of characters of complex
representations of $G$, the same conclusions hold with a finite
lower limit in \eqref{eq:firstpooled}, in particular with
$O(x^{3/7}/\log x)$ exceptions in the counting form.
\end{thm}
\begin{proof}
\proofstep{Bounds for the parameters}
Write $H_v$ for the larger modulus of the two unramified
parameters of $\pi$ at $v$. Outside finitely many places
\begin{equation}\label{eq:heightfield}
  H_v\le q_v^{3/26},\qquad
  \sum_v H_v^8 q_v^{-1-u}\ll_\pi\log(1/u).
\end{equation}
Indeed $\Pi_4=\operatorname{Sym}^4\pi$ is an isobaric sum
of unitary cuspidal representations of ranks at most five,
with the unramified symmetric-power parameters, by the results
and decompositions given at the start of Section~\ref{sec:eight}.
Hence $H_v^4\le q_v^{1/2-1/26}$ by \cite[(2.4), p.~5]{TZ}.
A unitary norm twist has no effect on this estimate.
Since the smaller modulus is $H_v^{-1}$, if $H_v\ge2$ the
other four terms in the trace have total modulus at most
$H_v^4\sum_{a\ge1}4^{-a}=H_v^4/3$. Thus
$H_v^8\ll1+|\lambda_{\Pi_4}(v)|^2$ and the second estimate
follows from \eqref{eq:unimoment} and the logarithm of $\zeta_F$.
Since $B_p$ has at most $n$ terms, we obtain
$\sum_p |B_p-f(\sigma_p)|^8 p^{-1-u}\ll\log(1/u)$.
H\"older as at the end of Proposition~\ref{prop:sparse}
now gives the counting assertions. The second sum there can
be taken with exponent $3/7+u$ since
$(1/2+u-(1+u)/8)\cdot 8/7=3/7+u$.

\proofstep{The comparison function}
As in Theorem~\ref{th:frobclass} write $f=\sum_i c_i\chi_i$
using characters induced from cyclic subgroups. Form $D$ from
the completed standard logarithmic derivative for $\pi$ minus
the linear combination with weights $c_i$ of the completed
Artin logarithmic derivatives for $\chi_i$. By the growth
and reflection arguments in Theorems~\ref{th:frobclass} and
\ref{th:separate}, the residues agree at $z$ and $1-\bar z$,
and \eqref{eq:jensenfr} applies to each summand. For the
rational variant we may form the same derivative using the
given representation characters. Indeed for a character,
expanding in the induced characters gives identical finite
logarithmic derivatives by inertia averaging, and identical
gamma logarithmic derivatives by evaluating at $1,c_\infty$.
The exponential factors can change only an additive constant.
Hence the residues in the rational variant have a common
denominator by the meromorphy in
\cite[Thm.~2.9.2]{Snyder}.

\proofstep{Absolute convergence}
Write $u_{p,j}$ for the left side minus the right side of
\eqref{eq:poolednew}. The logarithm for the finite part is
\[
                      P(s)=\sum_{p,j\ge1}\frac{u_{p,j}}{j p^{js}} .
\]
In fact the polynomial on the automorphic side is
$\mathcal Q_p(X)=\prod_{v\mid p}Q_v(X^{d_v})$.
The $d_v$ roots of $Z^{d_v}=\alpha$ from the linear
factor $1-\alpha X$ in $Q_v$ contribute zero to the $j$th
power sum unless $d_v\mid j$, when they give
$d_v\alpha^{j/d_v}$. The Artin side uses the projection onto
inertia invariants. The logarithms of individual omitted
factors converge absolutely even on $\Re s=1/2$, since by
\cite[(2.4)]{TZ} the inverse roots of $\mathcal Q_p$ have
modulus at most $p^{3/10}$, and the other inverse roots have
modulus one. Outside the omitted set the terms with $j\ge3$
converge absolutely there by \eqref{eq:heightfield}, since
$3(1/2-3/26)>1$. At $j=2$ put
\[
 h_p=\frac{u_{p,2}}2
    =\frac12\left(
       \sum_{\substack{v\mid p\\d_v=1}}(b_v^2-2\omega_v(\varpi_v))
       +2\sum_{\substack{v\mid p\\d_v=2}}b_v-f(\sigma_p^2)\right).
\]
By \eqref{eq:heightfield}, \eqref{eq:d2} and the bounded number
of terms,
\[
             \sum_p |h_p|^2p^{-1-2u}\ll\log(1/u).
\]
Cauchy--Schwarz gives the same estimate with $|h_p|$.
At $j=1$ use \eqref{eq:firstpooled} on a sequence realizing
the lower limit. By monotonicity of the absolute sums, $P$
therefore converges absolutely in $\Re s>1/2$. In that half-plane
$D$ equals $P'$ plus gamma logarithmic derivatives and a constant.
All gamma shifts have real part greater than $-1/2$ as in
Theorem~\ref{th:separate}. Thus $D$ has no poles in that
half-plane or, by reflection, in the opposite open half-plane.

\proofstep{The residues on the central line}
Write $r_t$ for its residue at $1/2+it$. Integrating from
the right gives $P(1/2+u+it)/\log(1/u)\to-r_t$.
When the lower limit is zero only $h_p$ contributes on the
chosen sequence. For any fixed finite set of distinct $t$, the
vectors $(p^{2it})_p$ in weights $p^{-1-2u}/\log(1/u)$ have
Gram matrix tending to the identity by the pole of $\zeta(s)$
and its nonvanishing at $1+i\tau$ for $\tau\ne0$, as in
Theorem~\ref{th:frobclass}. Their inner products against
$(h_p)_p$, conjugate-linear in the vectors $(p^{2it})_p$,
converge to $-r_t$. The sum of the squared inner products is bounded by the
largest Gram eigenvalue times the squared norm of $(h_p)_p$.
The latter is bounded independently of the finite set, so
$\sum_t |r_t|^2<\infty$.

By \eqref{eq:jensenfr} we have
$D'(s)=-\sum_t r_t/(s-1/2-it)^2$ with absolute convergence.
On a fixed far right vertical line the mean absolute value
for $|\Im s|\le T$ tends to zero. Indeed the sum of $|r_t|$
for $|t|\le 2T$ is $O(T^{3/4})$ by Cauchy--Schwarz and the
$O(T^{3/2})$ count of locations proved with \eqref{eq:jensenfr},
and each kernel has bounded integral on the line. The other
terms are bounded uniformly by a constant times the tail
of $\sum_{|t|\ge1}|r_t|/t^2$. The gamma terms in $D'$ tend
to zero at infinite height. Extracting each frequency
$j\log p$ from $P''$ now gives $u_{p,j}=0$ as in
Theorem~\ref{th:frobclass}.

\proofstep{The rational variant}
For the rational variant the total absolute sum on the sequence
is $O(\log(1/u))$. After clearing the common denominator,
the divisor argument of Proposition~\ref{prop:sparse} applies
to the normalized logarithms on this sequence. The transforms
are the negatives of the scaled residues, which are integers
of bounded magnitude and have locally finite support. Thus the
residues are a finite linear combination of isolated points
and counting measures on two-sided progressions. In the formula
for $D'$ each progression with step $h$ in height gives the
second logarithmic derivative of $1-e^{-a(s-z)}$ with
$a=2\pi/h$ and a point $z$ of the progression, by
\eqref{eq:jensenfr}. Extracting frequencies eliminates all
but finitely many primes, since the series for this derivative
uses only positive integer multiples of $a$ and at most one
$\log p$ is commensurable with each $a$. Hence $P'$ is a
finite sum of local logarithmic derivatives. At any one of
these primes, collect the weights of equal inverse roots.
A nonzero remaining weight would produce a progression of
poles in $\Re s<1/2$ by the strict modulus bounds above.
Each progression from another prime meets it at most once,
and the gamma poles have only finitely many imaginary parts.
This contradicts the absence of poles of $D$ there. This
proves \eqref{eq:poolednew} also in this case.

\proofstep{Roots of unity and the gamma shifts}
The right side of \eqref{eq:poolednew} is periodic in $j$
with period $N_G$. The Vandermonde argument of
Theorem~\ref{th:frobclass} applied to $\mathcal Q_p$ shows
that every one of its inverse roots has $N_G$th power one.
All roots of $Z^{d_v}=\alpha$ occur with positive multiplicity,
so $\alpha^{N_G/\gcd(N_G,d_v)}=1$. In fact $d_v\mid N_G$
whenever $Q_v$ is nonconstant, since quotients of these roots
include a primitive $d_v$th root. Taking $j=N_G$ at a common
unramified prime gives $f(1)=2n$. Finally $P'=0$, so the
gamma logarithmic derivatives in $D$ have zero total residue
at every point, including on the central line where all are
regular. If $m(a)$ is the signed multiplicity of shift $a$ in
their difference, the negative residue at $-a$ equals
$\sum_{k\ge0}m(a-2k)$. Subtract the sum at $a-2$ to get
$m(a)=0$. This proves the assertion about the shifts.
\end{proof}

The result applies in particular to each tuple of
Lemma~\ref{lem:fieldpi}. A single class function per tuple
suffices, and one can take the least common multiple of the
finitely many exponents as in Theorem~\ref{th:separate}.
No base change to the field $L$ is required.

\paperpart{Prime levels and finitely many trace values}\label{part:traces}

\section{Recovering a Galois representation from one reduction}
\label{sec:residual}
\sectionopening{In this section, we assume that the normalized eigenvalues $b_p$ take values in a finite set $T$ and prove that one reduction $\lambda(b_p)=\tr\bar\rho(\mathrm{Frob}_p)$ of them, by a residual representation of a single finite Galois group, already gives a complex Galois representation matching the whole system, with eigenvalues in $\Z[\zeta_{M_K}]$ (Theorem~\ref{th:oneprime}). The separation condition \eqref{eq:forbidden} holds at all but finitely many places when $T$ consists of algebraic numbers, and we give an explicit bound for the residue characteristic (Lemma~\ref{lem:r6_bigchar}). Theorem~\ref{th:oneprime} is used in Subsection~\ref{sec:r3_groups} and in Section~\ref{sec:frobclass}.}

Once the good traces lie in a finite set, there is an alternative
to constructing a compact parameter with the finite quotient property.
We still need information from Galois representations. The following
theorem needs one reduction of the trace and permits an infinite
exceptional set.

For comparison, Kim and Yamauchi \cite[Thm.~1.1 and \S6, pp.~2--3 and 14--15]{KY}
use a family of residual representations in a conditional construction
for general $\GL_n$. Here finiteness of the possible complex traces is
assumed in advance. We give the argument directly using the cubic
identity for two-dimensional pseudocharacters, for which see
\cite[\S4, (4.3), Prop.~4.1 and Thm.~4.2, pp.~7--8]{Chenevier}.

\begin{thm}\label{th:oneprime}
Let $h$ be a primitive threshold form with normalized eigenvalues $b_p$, and let $T$ be a finite nonempty set of complex numbers of cardinality $K$.
Write $T_2=T\cup\{2\}$. Let $\lambda:\Z[T]\to k$ be a ring homomorphism
to a finite field which distinguishes the elements of $T_2$ and sends
no nonzero number of the following form to zero,
\begin{equation}\label{eq:forbidden}
 abc-ad-be-cf+g+h,\qquad a,b,c,d,e,f,g,h\in T_2 .
\end{equation}
Suppose that for one finite Galois extension $L/\Q$ there is a
representation $\bar\rho:\operatorname{Gal}(L/\Q)\to\GL_2(k)$ with
\begin{equation}\label{eq:residual}
 b_p\in T,\qquad \lambda(b_p)=
       \tr\bar\rho(\mathrm{Frob}_p)
\end{equation}
outside $O(x^{3/7}/\log x)$ exceptional primes up to $x$.
Then there is a complex two-dimensional representation of
$\operatorname{Gal}(L/\Q)$ matching the entire system of the
primitive form, including the factors at ramified primes.
Every Hecke eigenvalue on its degeneracy images lies in
$\Z[\zeta_{M_K}]$, where $M_K=\operatorname{lcm}(1,2,\ldots,2K-1)$.
\end{thm}
\begin{proof}
\proofstep{A class function with values in $T$}
Write $G=\operatorname{Gal}(L/\Q)$. Each conjugacy class occurs
as arithmetic Frobenius at a positive proportion of the primes
by Chebotarev \cite[Thm.~8.31, p.~147]{Milne}. Here the base is
$\Q$ and the extension is finite and Galois. Inversion would
merely permute the classes. The exceptional set is $O(x^{3/7}/\log x)$, while each class
contains $\gg x/\log x$ primes up to $x$, so it meets non-exceptional
primes. Thus $\tr\bar\rho(\sigma)$ lies in $\lambda(T)$
for every $\sigma\in G$. There is a unique class function
$t:G\to T$ lifting the trace. It satisfies $t(1)=2$ by injectivity
on $T_2$ and $t(\mathrm{Frob}_p)=b_p$ wherever \eqref{eq:residual}
holds.

\proofstep{The cubic identity}
For two-by-two matrices $X,Y$ over any field subtract their
Cayley--Hamilton identities from that of $X+Y$. Expansion of the
determinants gives
\[
 XY+YX-(\tr X)Y-(\tr Y)X+
 ((\tr X)(\tr Y)-\tr(XY))I=0.
\]
Multiply by $Z$ and take traces. Applied to the residual matrices
of $x,y,z\in G$ this proves the reduction modulo $\lambda$ of
\begin{align*}
 0={}&t(x)t(y)t(z)-t(x)t(yz)-t(y)t(xz)-t(z)t(xy)\\
    &+t(xyz)+t(yxz).
\end{align*}
Condition \eqref{eq:forbidden} therefore gives the identity over
$\C$. It is trilinear after extending $t$ linearly to $\C[G]$,
so holds there. For every idempotent $u$ put $x=y=z=u$ to obtain
\[
 t(u)(t(u)-1)(t(u)-2)=0 .
\]

\proofstep{The function $t$ is a character}
The regular
representation is a direct sum of irreducible unitary representations
by averaging an inner product and taking invariant orthogonal
complements. Let $\pi$ run over the distinct types in this sum,
each realized in one orthonormal basis, and write $d_\pi=\dim\pi$.
The map from $\C[G]$ to the product of the corresponding matrix
algebras is injective by faithfulness of the regular representation.
It is onto since
\[
 \frac{d_\pi}{|G|}\sum_{g\in G}\overline{\pi(g)_{ij}}\,g
\]
maps to the $(i,j)$ matrix unit in the $\pi$ factor and zero
elsewhere. Indeed the average of $\pi'(g) A\pi(g)^{-1}$ is an
intertwiner. It is zero for distinct types by its kernel and image,
and scalar for identical types by taking an eigenspace. In the
latter case the scalar is $\tr A/d_\pi$. Taking $A$ a matrix unit
gives the displayed assertion.

Since $t(xy)=t(yx)$, it vanishes on off-diagonal matrix units and
takes a common value $m_\pi$ on diagonal units in each factor,
by multiplying matrix units in the two orders. Each $m_\pi$ is
$0,1$ or $2$ by the idempotent calculation. Thus $t$ is the trace
of $\rho=\bigoplus_\pi\pi^{\oplus m_\pi}$ of dimension $t(1)=2$.
Proposition~\ref{prop:sparse} now gives the full matching. No
determinant congruence or bound on the order of the residual group
was used.

\proofstep{The orders of the eigenvalues}
For $g\in G$ let $a,b$ be the eigenvalues of $\rho(g)$ and let
$n$ be the order of $\rho(g)$. The ordered pairs $(a^j,b^j)$ for $0\le j<n$
are distinct by diagonalizability. A nonzero trace $z=a+b$ determines
the unordered pair: $a,b$ are roots of unity since $G$ is finite, so
$\bar z=a^{-1}+b^{-1}=z/(ab)$ and $ab=z/\bar z$.
If $s$ pairs have equal entries and $w$ have zero trace, then
$s\ge1$ and $w$ is either $0$ or $s$, by counting the solutions
of $(a/b)^j=1,-1$ in $\Z/n\Z$. Hence
\[
 K\ge s+\tfrac12(n-s-w)+\mathbf1_{w>0}
 \ \ge\ \tfrac12(n+1).
\]
Thus $n\le2K-1$. The exponent divides $M_K$, and
Theorem~\ref{th:reduction} proves the last assertion.
\end{proof}

The separation conditions of Theorem~\ref{th:oneprime} hold at almost
all places when $T$ is algebraic.

\begin{lem}\label{lem:r6_bigchar}
Let $T$ be a finite set of algebraic numbers, and let
$\lambda:\Z[T]\to k$ be the reduction at a place of $\Q(T)$ with
finite residue field $k$.
\begin{enumerate}
\item Outside a finite set of places, $\lambda$ distinguishes the
elements of $T_2$ and sends no nonzero number \eqref{eq:forbidden}
to zero.
\item If $T$ consists of algebraic integers with all conjugates of
modulus at most two, this holds at every place of residue
characteristic greater than $24^{[\Q(T):\Q]}$.
\end{enumerate}
\end{lem}
\begin{proof}
For the first assertion one need only avoid the denominators of the
entries, the nonzero differences in $T_2$, and the nonzero values
in \eqref{eq:forbidden}.

For the second, each relevant algebraic integer has all conjugates
bounded by
\[
 8+3\cdot4+2\cdot2=24,
\]
so the absolute value of its nonzero norm is at most
$24^{[\Q(T):\Q]}$ \cite[Prop.~2.19 and Cors.~2.20--2.21]{Milne}.
The norm divided by the number is itself an algebraic integer in
the same field, being a product of the remaining conjugates. Thus a
prime ideal dividing the number contains its norm as well, and its
residue characteristic is at most $24^{[\Q(T):\Q]}$.
\end{proof}

Consequently either pair of conditions in
Section~\ref{sec:purity} giving finite root orders would reduce the
remaining comparison to a single residual trace at one sufficiently
large characteristic. The construction of such a reduction with
\eqref{eq:residual} is an additional arithmetic problem, even if the
traces are known to be algebraic.

The theorem also applies if the only information from Galois theory
is a function on one finite Galois group with values in $k$
satisfying the residual trace identities, including centrality and
the value two at the identity.

\clearpage
\section{A spectral interval at every prime level through 229}
\label{sec:primes}
\sectionopening{In this section, we determine the weight-zero cuspidal spectrum of $\Gamma_1(P)$ in $0<\lambda\le63/250$ for every prime $P\le229$ (Theorem~\ref{th:primes}). Subsection~\ref{sec:r6_signs} extends the trace formula of Proposition~\ref{prop:gap} to prime levels and to the difference of the two parities (Lemma~\ref{lem:r6_difftrace}). Subsection~\ref{sec:r6_integer} gives the certified enclosures of the traces and identifies the line of level $193$ with positive spectral parameter (Lemma~\ref{lem:r6_line193}).\par
Subsection~\ref{sec:r6_163} constructs the two tetrahedral lines of level $163$ (Proposition~\ref{prop:r6_163}) and completes the proof of Theorem~\ref{th:primes}. Subsection~\ref{sec:otherA4} constructs tetrahedral forms of prime levels $277,349,397$ (Proposition~\ref{prop:otherA4}), and Subsection~\ref{sec:r6_fricke} determines the signs at $163$ a second time by the Fricke involution (Lemma~\ref{lem:r6_fricke}). Theorem~\ref{th:primes} and Proposition~\ref{prop:otherA4} are used in Subsections~\ref{sec:prime379} and~\ref{sec:level547}, and the functional equation \eqref{eq:tetfe} in Subsection~\ref{sec:finiteconverse}.}

The positive matrix calculation in Proposition~\ref{prop:gap} can
be shared between levels. Four of the levels will also use
matrices of determinant $-1$. The assertion at the endpoint is
consistent with the computations discussed in Section~\ref{sec:intro}.
In particular, the two forms of conductor $163$ are the tetrahedral
examples of \cite[Table~5.1 and p.~37]{BS}.

\begin{thm}\label{th:primes}
For each prime $P\le229$, the entire weight-zero cuspidal
spectrum on $\Gamma_1(P)$ in
\[
                      0<\lambda\le 63/250
\]
is as follows. Every line in the table occurs with multiplicity one at
$\lambda=1/4$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$P$ & Characters & Lines\\
\midrule
$163$ & both order-three characters & one tetrahedral line for each\\
$229$ & quadratic character & the dihedral line of Theorem~\ref{th:229}\\
other primes in the range & & none\\
\bottomrule
\end{tabular}
\end{center}
At $163$ both lines are odd. The two normalized systems are
complex conjugates with all eigenvalues in $\Z[\zeta_6]$ and
$a_{163}=-1$. For $\chi(2)=\omega=\ee(1/3)$ they begin with
\[
 a_2=-\bar\omega,\quad a_3=-\omega,\quad a_5=0,\quad
 a_7=\bar\omega,\quad a_{11}=\omega .
\]
On the spans of their degeneracy images at multiples of $163$
all eigenvalues belong to $\Z[\zeta_{12}]$.
\end{thm}

\subsection{The count with signs}\label{sec:r6_signs}
\sectionopening{In this subsection, we adapt the trace formula \eqref{eq:wordtrace} of Proposition~\ref{prop:gap} to the even characters of a prime level $P$, and we prove the formula \eqref{eq:difftrace} for the difference $D_j$ of the even and odd traces, summed over the matrices \eqref{eq:negW} of determinant $-1$ (Lemma~\ref{lem:r6_difftrace}). Both are evaluated in Subsection~\ref{sec:r6_integer}.}

Keep $b,H,g,X,Y,Z,J$ from Proposition~\ref{prop:gap}.
Now take $P$ variable, $m=\max(1,(P-1)/2)$ and the least positive
generator $a$ modulo $P$. Take $\chi_j(a)=\ee(j/m)$,
$0\le j\le\lfloor m/2\rfloor$. These choices cover the even
characters up to conjugation. As at $229$ the space for
$\Gamma_1(P)$ is the sum of the character spaces. Denote the
combined trace by $S_j$ as before, omitting the constant for $j=0$.

Formula \eqref{eq:wordtrace} applies with one correction. For a
counted matrix scalar modulo $P$, add $P$ to the weight $R_j(t)$
for that matrix only. Indeed the scalar is $\pm1$, and it fixes
$P+1$ lines instead of the single line belonging to a repeated
root in the nonscalar case. The elliptic terms need no correction.
In (2.39) of \cite{BS} their factors $1+(\frac{D}{P})$,
$D=-4,-3$, count the distinct roots modulo $P$, including a
single root when $P\mid D$. At $2$ the two counts are respectively
one and zero, as one checks directly. Multiplying by the character
average therefore still gives $R_j(t)$, also for $j=0$ when the
average is one. The additional $\log\gcd(P,2)$ terms cancel on
summing the parities.

For $P\in\{197,223,227\}$ and $j>0$, and for $(P,j)=(163,27)$,
we use in addition the difference
$D_j$ of the even and odd traces. Put
\[
 J_2=\int_0^{3b}g'(u)\log(2\sinh(u/2))\,du,\qquad
 D_t^-=\sqrt{t^2+4},\qquad \ell_t^-=2\log((t+D_t^-)/2).
\]
For a determinant-minus-one matrix $W$ of positive trace $t$,
let $R_j^-(W)$ be the sum of $\Re\chi_j(x)$ over distinct roots
of $x^2-tx-1$ modulo $P$, with an additional $P\Re\chi_j(x)$
if $W=xI\bmod P$.

\begin{lem}\label{lem:r6_difftrace}
Let $P\in\{197,223,227\}$ and $j>0$, or $(P,j)=(163,27)$. Then
\begin{align}
 D_j={}&g(0)\left(2\gamma_0-\log\frac{P^2}{2\pi^2}\right)-2J_2+
       4\sum_{P\nmid n}\frac{\Lambda(n)}n
                 g(2\log n)\Re\chi_j(n)\notag\\
 &+\sum_{t=1}^{3827}\frac{2\ell_t^-g(\ell_t^-)}{D_t^-}
                  \sum_W\frac{R_j^-(W)}{r(W^2)}.
 \label{eq:difftrace}
\end{align}
Here the inner sum uses precisely the matrices
\begin{equation}\label{eq:negW}
 W=\m A{b'}cd,\quad A+d=t,\quad Ad-b'c=-1,\quad
              0\le d<\min(b',c),\quad A\ge\max(b',c).
\end{equation}
\end{lem}

\begin{proof}
\proofstep{The first line}
Use \cite[(2.39)--(2.41), pp.~14--15,
and pp.~24--25]{BS}. The identity, elliptic and first digamma
terms cancel. The difference of the constants $C_{\chi,\epsilon}$
is two. The second digamma integral thus appears with factor
$-1/\pi$, giving $2\gamma_0g(0)-2J_2-H(0)/2$. The last summand
cancels against the nontrivial character term. Only the even
parity contributes to the prime sum since $\chi_j$ is even of
prime conductor. It gives the same term as for $S_j$.

\proofstep{The second line}
For the second line of \eqref{eq:difftrace}, the hyperbolic
classes of determinant $-1$ and nonzero trace occur with factor
$1/4$ in \cite[(2.23), (2.50)--(2.51)]{BS}, doubled for the
parity difference and again for pairing the two signs of trace.
Trace zero corresponds to reflections already handled by the
nonhyperbolic terms. The denominator is
$e^{\ell_t^-/2}+e^{-\ell_t^-/2}=D_t^-$ and the support condition
is $t<2\sinh(3b/2)$, whose right side lies between $3827$ and
$3828$. The same centralizer action on lines applies with
$x^{-1}$ replaced by $-x^{-1}$, since the lower right entry is
now $-x^{-1}$. The characters are even. The roots occur in pairs
$x,-x^{-1}$ or are repeated, so the sum equals its real part.

\proofstep{Positive words for the square}
It remains to justify the use of the positive words for the
\emph{square}. For $t>0$ one has
\[
          W^2=tW+I,\qquad \tr W^2=t^2+2.
\]
Consequently $W$ is determined by its square with positive-trace
representatives. Conjugacy and the orientation-preserving
centralizer are both detected by the square. In particular each
distinct cyclic rotation of the square beginning in $L$ and
ending in $R$ recovers one conjugate of $W$.
For such a rotation
\[
 W^2=tW+I=\m{tA+1}{tb'}{tc}{td+1}
\]
has positive entries, with $tA+1\ge\max(tb',tc)$ and
$\min(tb',tc)\ge td+1$.
Thus $b',c>0$, $d\ge0$, $tb'\ge td+1$ and $tc\ge td+1$.
If $d>0$, then $A=(b'c-1)/d\ge\max(b',c)$.
If $d=0$ then $b'=c=1$ and $A=t\ge1$.
Conversely \eqref{eq:negW} gives these two inequalities for
$W^2$ and hence exactly these rotations. If the word for $W^2$
has $r$ runs of $L$ and is the $k$th power of its shortest
period, we count $r/k$ matrices with primitive generator length
$2\ell_t^-/k$. This gives the asserted factor. The bound
$r\le17$ follows from
$\tr((LR)^{18})=33\,385\,282>3827^2+2$.
\end{proof}

\subsection{Integer checks and the level 193 contribution}\label{sec:r6_integer}
\sectionopening{In this subsection, we bound the combined traces $S_j$ at prime levels $P\le229$ by integer arithmetic. For the characters in Lemma~\ref{lem:r6_difftrace} we also bound $(S_j\pm D_j)/2$ separately. Only the three traces in the table below have upper endpoint at least $0.97502$. At level $193$ the excess comes from a cuspidal line with positive spectral parameter $r_0$ (Lemma~\ref{lem:r6_line193}), so only levels $163$ and $229$ remain; they are treated in Subsection~\ref{sec:r6_163} and in Theorem~\ref{th:229}.}

Use the same arithmetic as in
the calculation at $229$. For $J_2$ subtract $\log u$ as for $J$.
The remaining logarithm has argument
$\sinh(z/2)/(z/2)$ of real part at least $\cos(1/2)$ and
modulus at most $e^{8.75}$ on the same disks. Its principal value
has modulus less than ten. The same $10^6$ integrand bound and
quadrature error work. We get
\[
              10^{10}J_2\in[-2469777746,-2469777745].
\]
For determinant $-1$ start with one term $d=0$ for
each $1\le t\le3827$. Its square is $L^tR^t$, with one run.
For $1\le d\le1913$, take $d<b'\le3827-d$ coprime to $d$,
$c>d$ with $c\equiv (b')^{-1}\bmod d$ and
$b'c\le(3827-d)d+1$. Compute $A=(b'c-1)/d$ and count Euclidean
divisions on the column $(tA+1,tc)$ of $W^2$ as before. The
numbers for odd $r=1,\ldots,17$ are
\[
 3827,\quad133623,\quad720855,\quad1229363,\quad788135,\quad
 192589,\quad15679,\quad346,\quad1 .
\]
The numbers for even $r$ are zero.
One can check the enumeration by fixing $b',d$ instead. Namely,
for $1\le b'\le3827$, $0\le d<b'$ and $\gcd(b',d)=1$,
take all $b'\le A\le3827-d$ with $Ad\equiv-1\bmod b'$.
Then $c=(Ad+1)/b'$ satisfies $d<c\le A$ since
$A\ge b'$ and $A(b'-d)\ge1$. This parametrization includes $d=0$.

Accumulate both signs with
common integer multiplier $\operatorname{lcm}(1,\ldots,18)$.

For either sign check scalar reduction directly by divisibility
of $b',c,A-d$ by $P$. It suffices to check positive determinant
when $t\equiv\pm2\bmod P^2$ and negative determinant when
$P^2\mid t^2+4$, by $(A-d)^2+4b'c=t^2-4\det W$ and the earlier
determinant expansion. In the latter case a scalar has square
$-1$ modulo $P$ and character value $(-1)^j$. Among the four
levels examined, the negative-determinant correction occurs only for $P=197$, $t=2786$,
with total reciprocal run weight $7/9$. Group by
$x\pm x^{-1}\bmod P$ for the two determinant signs, and evaluate
the character from the table of powers of $a$.

For the interval computation consider the two numbers $(S_j\pm D_j)/2$
separately at $197,223,227$ with $j>0$, and $S_j$ elsewhere. Over the fifty levels
this gives $1463$ numbers. The following are the only three with
upper endpoint at least $0.97502$. The last entry, below the second
rule, gives the largest remaining upper endpoint. As in
Proposition~\ref{prop:gap} the enclosures use the indicated scale.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
$P$ & $a$ & $j$ & $10^{10} S_j$\\
\midrule
163 & 2 & 27 & $[10395918160,10395918161]$\\
193 & 5 & 48 & $[17996510336,17996510337]$\\
229 & 6 & 57 & $[10421783988,10421783989]$\\
\midrule
229 & 6 & 56 & $[9750130049,9750130050]$\\
\bottomrule
\end{tabular}
\end{center}

At $163$ for $j=27$ a separate calculation gives
\[
 10^{10}(S_j+D_j)/2\in[106000548,106000549],\qquad
 10^{10}(S_j-D_j)/2\in[10289917611,10289917612].
\]
In particular an eigenvalue $1/4$ in the cubic character spaces
must have odd parity.

At $193$ the indicated character is quadratic. One contribution
to this trace comes from a positive spectral parameter outside our
interval. In $\Q(\sqrt{193})$ put
\[
 \epsilon=(3528264+253970\sqrt{193})/2,\quad R=\log\epsilon,
 \qquad r_0=\pi/(2R).
\]

\begin{lem}\label{lem:r6_line193}
The number $\epsilon$ is the least unit greater than one of
$\Q(\sqrt{193})$ in the indicated embedding, it has norm $-1$,
and together with $-1$ it generates the units. There is a cuspidal
line of level $193$, quadratic character, odd parity and spectral
parameter $r_0$, and $14<R<16$, $0.098<r_0<0.113$.
\end{lem}
\begin{proof}
\proofstep{The fundamental unit}
The first assertion follows from a finite integer computation. For
$1\le y\le253970$ and $z=\pm4$ take
$x=\lfloor\sqrt{193y^2+z}\rfloor$. Retaining $x^2=193y^2+z$
and $x\equiv y\bmod2$ gives just $(3528264,253970,-4)$.
For any smaller unit $v>1$ one has
$y=(v-\Nm(v)/v)/\sqrt{193}\le(v+1/v)/\sqrt{193}$
and $v+1/v<\epsilon+1/\epsilon$, so the range of $y$
suffices. Division by powers of $\epsilon$ now proves generation
of the units together with $-1$.

\proofstep{The Hecke character and the line}
Take trivial finite component and the character at infinity
$\operatorname{sgn}(x_1x_2)|x_1/x_2|^{ir_0}$ in the convention
of \cite[\S\S3.1--3.2, (3.1)--(3.4), pp.~25--27]{BS}.
The two signs cancel at $\epsilon$ and the character is trivial
at $-1$. It therefore gives a character on principal ideals,
which extends to fractional ideals by taking roots on generators
of the finite class group, one cyclic quotient at a time.
Conjugation changes $r_0$ to $-r_0$, giving a different character
as seen already on the principal ideals generated by $n+\sqrt{193}$
for large integers $n$. The Maass construction and cuspidality
criterion there give a cuspidal line of level $193$, quadratic
character, odd parity and parameter $r_0$.
The interval computation gives $14<R<16$ and $0.098<r_0<0.113$.
\end{proof}

By Lemma~\ref{lem:r6_line193}, $r_0^2>1/500$, while the polynomial
lower bound in Proposition~\ref{prop:gap} at $0.113$ gives
$H(r_0)>0.84$. Subtracting just this line leaves less than $0.96$.
For every trace other than the entries $(163,2,27)$ and $(229,6,57)$
of the table we have now excluded the proposed interval by
$H(r)>0.97506$ there. For these two entries there can be at most
one line per character, including the conjugate character at $163$.
Theorem~\ref{th:229} deals with level $229$.

\subsection{The two lines at level 163}\label{sec:r6_163}
\sectionopening{In this subsection, we construct, for each cubic character $\chi$ modulo $163$, the tetrahedral representation $\rho=\bar\chi\otimes\rho_0$ from an explicit octic polynomial, compute all its Euler factors, prove the twisted functional equations \eqref{eq:tetfe}, and obtain from the converse theorem the odd cuspidal line of eigenvalue $1/4$ (Proposition~\ref{prop:r6_163}). With Subsection~\ref{sec:r6_integer} this completes the proof of Theorem~\ref{th:primes}. The construction and \eqref{eq:tetfe} are used again in Subsection~\ref{sec:otherA4}.}

The tetrahedral representation and the associated wave form
are constructed in \cite[Proposition~5.1, Table~5.1 and p.~37]{BS}.
We give the details of the arithmetic normalization.

\begin{prop}\label{prop:r6_163}
Let $P=163$ and let $\chi$ be a character of order three modulo $P$.
There is an irreducible representation
$\rho:\operatorname{Gal}(\bar\Q/\Q)\to\GL_2(\C)$ with projective
image $A_4$, determinant $\chi$ and conductor $P$, such that
$L(s,\rho)=\sum_{n\ge1}a_nn^{-s}$ has $a_P=-1$ and all
$a_n\in\Z[\zeta_6]$. There is a primitive weight-zero cusp form of
level $P$, character $\chi$, eigenvalue $1/4$ and odd parity in the
convention of Lemma~\ref{lem:fe}, whose normalized Hecke eigenvalues
are the $a_n$, also for $P\mid n$. For $\chi(2)=\ee(1/3)$ the
eigenvalues $a_2,a_3,a_5,a_7,a_{11}$ are those of
Theorem~\ref{th:primes}. Its line is the whole cuspidal space of
character $\chi$ with $0<\lambda\le63/250$, and all eigenvalues on
the span of its degeneracy images lie in $\Z[\zeta_{12}]$.
\end{prop}

\begin{proof}
\proofstep{The finite representation}
Set $P=163$. Let $K$ be generated by a root of
\[
                     u(x)=x^4-x^3-7x^2+2x+9 .
\]
This polynomial has no root modulo five, and modulo two it is
$(x+1)(x^3+x+1)$, with the cubic irreducible. These two
factorizations exclude all proper monic factors over $\Z$. The signs at
$-2,-3/2,-1,2,3$ alternate, so all four roots are real. The
resultant of $u,u'$ is $26569=163^2$. Thus the Galois group of
the splitting field is transitive in $A_4$ by the Vandermonde
determinant. It contains a three-cycle by reduction modulo two,
since Frobenius permutes the distinct reductions of the roots by
squaring. Its order is divisible by twelve, so it is $A_4$.
For any prime other than $163$ the reductions remain distinct,
so inertia fixes every root. The discriminant of the field $K$
is $163^2$, since the polynomial discriminant differs by a
square index (change of basis in the trace pairing), and
\cite[Thm.~4.9, p.~72]{Milne} excludes field discriminant one.
Thus we have a power basis, and
$u\bmod163=(x-36)^3(x-56)$ gives factorization
$\mathfrak p_1^3\mathfrak p_2$ by \cite[Thm.~3.41]{Milne}.
The inertia image in $A_4$ fixes the root reducing to $56$, is
nontrivial and hence has order three.

\proofstep{An explicit double cover}
The following construction also determines all the local
signs. The octic polynomial below is the defining polynomial
in the public data \cite{LMFDB}, cf.\ \cite[Table~1]{BLS};
we prove the properties of the extension that we use. Let $y_1,\ldots,y_4$ be the roots of $u$,
and let $F$ be their splitting field. Put $v_i=y_i^2-8$.
Then
\[
 \prod_i v_i=u(\sqrt8)u(-\sqrt8)=17^2-8\cdot6^2=1.
\]
Thus each $v_i$ is a unit. The first three roots in increasing
order have $|y_i|<2$, so the product identity shows that all
$v_i$ are negative. The identity
\[
 \prod_i(X^2-y_iX+2)=X^4u(X+2/X)
 =X^8-X^7+X^6-4X^5+5X^4-8X^3+4X^2-8X+16
\]
identifies the splitting field $F'$ of the octic with
$F(\sqrt{v_1},\ldots,\sqrt{v_4})$. Indeed $X+2/X$ recovers
the corresponding root of $u$.

For $i\ne j$ write $s=y_i+y_j$, $a=y_i y_j$. We claim
\begin{equation}\label{eq:double}
 v_i v_j=
 \left(\frac{s^4-3s^3-11s^2+30s-16}
                 {(y_i-y_j)(1-2s)}\right)^2 .
\end{equation}
The identity follows from a polynomial computation. With $a'$ the
product of the other pair, Vi\`ete's formulas give
\[
 a+a'=s^2-s-7,\qquad (1-2s)a=-2-s(s^2-s-7),\qquad aa'=9 .
\]
In particular $s\ne1/2$ by the middle equation. Substituting
for $a$ in the last equation gives
$U(s)=s^6-3s^5-11s^4+27s^3-3s^2-11s+1=0$.
Put $D=1-2s$, $A=-2-s(s^2-s-7)$, and
$R=s^4-3s^3-11s^2+30s-16$. Direct expansion gives
\[
 ((A+8D)^2-8s^2D^2)(s^2D-4A)-DR^2
                 =4(s^3-2s^2-12s+8)U(s).
\]
Since $v_i v_j=(a+8)^2-8s^2$, this proves \eqref{eq:double}.

It follows that $F'=F(\sqrt{v_1})$, a quadratic extension of
the totally real field $F$. It is unramified at every finite
prime of $F$, including those over two. Indeed inertia over $F$
must preserve the reductions of the two roots of $X^2-y_1X+2$,
which are distinct by the unit discriminant. Let
$G=\operatorname{Gal}(F'/\Q)$, and write $z$ for the nonidentity
element over $F$. It is central, equals complex conjugation and
changes all four signs. Every lift $g$ of a double transposition
$(ij)(kl)$ has $g^2=z$. In fact the right side of
\eqref{eq:double} has a square root in $F$ changing sign on
interchanging $y_i,y_j$. Hence $g$ negates
$\sqrt{v_i}\sqrt{v_j}$, so the product of its two signs on this
pair is $-1$.

The preimage of the Klein four group is therefore the quaternion
group. Indeed two lifts $I,J$ of distinct nonidentity elements
satisfy $I^2=J^2=(IJ)^2=z$, giving $JI=zIJ$ and all eight
elements. Take a generator $c$ of inertia over $P$ in $G$,
of order three since $F'/F$ is unramified. It permutes the
three pairs of noncentral elements cyclically by conjugation.
Take $J=cIc^{-1}$ and $K'=cJc^{-1}$. Then $IJ=K'$ after
changing the three signs together if necessary.
Thus $G$ is the semidirect product of this quaternion group
with $\langle c\rangle$. A faithful representation $\rho_0$
of determinant one is given by
\[
 I\longmapsto I_0=\m{i}00{-i},\qquad
 J\longmapsto J_0=\m01{-1}0,\qquad
 c\longmapsto-\tfrac12(1+I_0+J_0+I_0J_0).
\]
Multiplication gives $z\mapsto-1$, the matrix of $c$ has
trace $-1$ and determinant one, and it conjugates $I_0$ to
$J_0$ and $J_0$ to $I_0J_0$. Its order is three, proving
faithfulness together with the eight distinct quaternion
matrices. No eigenline of $I_0$ is fixed by $J_0$.
The only scalar matrices are the two central ones.

\proofstep{The determinant and all Euler factors}
The cyclic cubic quotient $A_4/V_4$ cuts out the cubic subfield
of $\Q(\zeta_P)$. Indeed both cubic fields ramify only at $P$
and there totally, for the cyclotomic one by
\cite[Prop.~6.2]{Milne}. Their compositum has exponent three
and cyclic inertia at $P$, by \cite[Thm.~7.58 and Cor.~7.59]{Milne}
since $P$ does not divide the degree and the residue field is
finite. The field fixed by inertia is unramified at all finite
primes and hence is $\Q$ by \cite[Thm.~4.9]{Milne} and the
discriminant criterion \cite[Thm.~3.35]{Milne}.
Thus the compositum has degree three. For either cubic character
$\chi$ modulo $P$ view it as a character of $G$ by this quotient.
It is even and has value $\chi(p)$ on arithmetic Frobenius at
$p\ne P$ by the action on the $P$th roots of unity.
Set
\[
                   \rho=\bar\chi\otimes\rho_0 .
\]
Then $\det\rho=\chi$. At complex conjugation $\rho$ is $-1$.
Thus the representation is even in the determinant convention
of \cite{LMFDB}, and the corresponding Maass form is odd in
the convention of Lemma~\ref{lem:fe}.
On inertia at $P$ the two primitive cube roots in $\rho_0$
become $1$ and $\chi(c)$ for the generator $c$. This gives
conductor $P$ by the tame Artin conductor formula
\cite[(3.46), p.~64]{Rohrlich}.

At $P$ the projective decomposition group normalizes the inertia
group of order three, so it belongs to that same group since it
must fix the unique root of $u$ fixed by inertia. Thus an arithmetic
Frobenius lift can be adjusted by inertia to be $1$ or $z$. This
fixed root reduces to $56$ by the factorization of $u\bmod P$,
and inertia fixes the two roots above it, since it has odd
order. Frobenius interchanges them because
$56^2-8\equiv31$ and $31^{81}\equiv-1\bmod163$. Thus the
adjusted lift is $z$ and its eigenvalue on the invariant line
is $-1$. This agrees with the factor $1+X$ in the underlying
data of \cite{LMFDB} for both conjugates.

Write $L(s,\rho)=\sum_{n\ge1}a_n n^{-s}$ using the inertia
invariants. We have proved $a_P=-1$. At any $p\ne P$ the
following rule uses only reductions of $u$ and a quadratic over
the residue field.
\begin{enumerate}
\item If $u$ has no root modulo $p$, the projective class is a
double transposition and $a_p=0$.
\item If $u$ has four roots modulo $p$, choose any root $y$.
Then $a_p=2$ if $X^2-yX+2$ splits over $\mathbf F_p$,
and $a_p=-2$ otherwise.
\item If $u$ has one root $y$ modulo $p$, then
$a_p=-\bar\chi(p)$ if this quadratic splits, and
$a_p=\bar\chi(p)$ otherwise.
\end{enumerate}
Indeed these are all the fixed-point counts in $A_4$.
If Frobenius fixes all four roots of $u$, the lift is $1$ or $z$,
distinguished by the action on either root of $X^2-yX+2$ over a
root $y$. If it fixes exactly one root, the lift has order three or
six. Its cube is determined by the same action on two points, and
the trace of $\rho_0$ is respectively $-1$ or $1$. The argument
works also at two since the two roots of $X^2-yX+2$ over a single
root $y$ have distinct reductions.
For instance at $2,3,7,11$ the unique roots are $1,0,2,7$,
respectively. The two quadratics at $2,3$ split and the other
two are irreducible. This gives the signs in
Theorem~\ref{th:primes}.

The eigenvalues of $\rho_0$ have orders dividing four or six
by the element orders just computed. Twisting by a cubic
character leaves orders dividing twelve.
Consequently the Euler polynomials are in $\Z[\zeta_6][X]$,
all $a_n\in\Z[\zeta_6]$, and the inverse roots have orders
dividing twelve. Write $(-1)^e$ for the scalar at complex
conjugation, so $e=1$.

\proofstep{The twisted functional equations}
We justify the passage to the classical normalization, including
the prime dividing the level. Langlands' theorem
\cite[Thm.~3.3, p.~18]{Langlands} gives holomorphy of
$L(s,\rho)$. Indeed this finite representation of the Galois
group gives a two-dimensional representation of the Weil group
of $\Q$ by the natural map to the finite Galois quotient, with
projective image the tetrahedral group $A_4$.
See also \cite[p.~1090]{Booker}, \cite[p.~2]{BLS}.
In what follows we use $z$ for complex conjugation.
For a primitive character $\psi$ of odd prime conductor $q\ne P$
or the trivial character of conductor $q=1$, put
$\psi(-1)=(-1)^\delta$ with $\delta\in\{0,1\}$. Set
\[
 A(s,\psi)=\GR(s+[e+\delta]_2)^2
           \sum_{n\ge1}a_n\psi(n)n^{-s},\qquad
 c_n=(-1)^e W(\rho)\overline{a_n},
\]
where $[\,]_2$ is reduction to $\{0,1\}$ and $W(\rho)$ is the
Artin root number. Let $C(s,\bar\psi)$ use $c_n,\bar\psi$.
The Euler product for $A$ is the finite part of the twist
times its gamma factors. The character $\psi$ is unramified at $P$, so the conductor
exponent there remains one. At $q>1$ the unramified $\rho$
acquires tame scalar inertia with no fixed vector, giving
exponent two. The conductor is $Pq^2$, and the gamma factors
follow from the eigenvalues of $z$. The dual has the conjugate coefficients. We claim
\begin{equation}\label{eq:tetfe}
 A(s,\psi)=(-1)^{e-\delta}\chi(q)\psi(P)
       \frac{\tau(\psi)^2}{q}(Pq^2)^{1/2-s} C(1-s,\bar\psi),
\end{equation}
with $\tau(\psi)=\sum_{a\bmod q}\psi(a)\ee(a/q)$ and
$\tau(1)=1$.

For the twisting factor we use
the arithmetic convention of \cite[(3.3)--(3.6), pp.~49--51]{Rohrlich}
throughout. By dimension-zero Brauer induction
\cite[p.~79, paragraph before (4.36)]{Rohrlich}, on the finite
Galois group cut out by $\rho$ write
\[
 [\rho]-2[1]=\sum_i n_i\operatorname{Ind}_{K_i/\Q}
                 ([\xi_i]-[\xi_i']),\qquad n_i\in\Z
\]
with $\xi_i,\xi_i'$ one-dimensional over the same intermediate
field $K_i$. We identify these with finite order Hecke
characters. Tensoring by $\psi$ twists each inducing character
by $\psi\circ\Nm_{K_i/\Q}$. Indeed restriction of $\psi$ to
the subgroup has this value on unramified Frobenius by its
residue degree, which determines the finite character by
Chebotarev \cite[Thm.~8.31]{Milne}. Tensoring commutes with
induction in this formula by the action on cosets. The root
number of each induction equals the Hecke root number, and
one takes ratios for differences by \cite[(3.14)--(3.26),
pp.~53--54]{Rohrlich}. For $q>1$ compare these ratios before
and after twisting, using \cite[Prop.~2.1 and (2.39)--(2.43),
pp.~29, 34--35]{Rohrlich}.

\begin{itemize}
\item At $v\nmid q\infty$ an unramified twist $\mu$ multiplies
the local root number of $\xi$ by
$\mu(\pi_v)^{a_v(\xi)+d_v}$, since it is trivial on all units
in the Gauss sum. Here $\pi_v$ is a uniformizer and $d_v$ the
different exponent. The latter cancels in each ratio.
As $\mu(\pi_v)=\psi(\Nm v)$, the product gives $\psi(P)$
by the conductor induction rule \cite[(3.47)--(3.50)]{Rohrlich},
whose discriminant factors likewise cancel.
\item At $v\mid q$, the field $K_i$ and both inducing characters
are unramified. The twist has conductor exponent one by
surjectivity of the residue norm and primitivity. Its local
Gauss sum is the same in numerator and denominator. The ratio
of root numbers is $\xi_i(v)/\xi_i'(v)$, since the unramified
characters are evaluated on a uniformizer. The product with
exponents $n_i$ is $\chi(q)$. In fact on each Frobenius cycle
of cosets the determinant of an induced character is the
permutation sign times its value at the corresponding prime.
The signs cancel in the ratios.
\item At a real place the local factor $i^{-h}$ for sign
exponent $h=0,1$ changes by $i^{-\delta}(-1)^{h\delta}$.
The first factor cancels in each ratio. Complex places give
no change. The total sign is $(-1)^{2e\delta}=1$ since the
difference of the real sign multiplicities, with weights $n_i$,
counts the minus eigenspace of $[\rho]-2[1]$ at $z$. Indeed
each pair of complex embeddings in an induction contributes
one eigenvalue of each sign for both inducing characters.
\end{itemize}
Finally $2[\psi]$ contributes
$(i^{-\delta}\tau(\psi)/\sqrt q)^2$ by the same formulas over
$\Q$ (the local character on units at $q$ is $\bar\psi$, and
its value on $q$ is one). Thus
$W(\rho\otimes\psi)=W(\rho)\chi(q)\psi(P)(-1)^\delta\tau(\psi)^2/q$.
This proves \eqref{eq:tetfe} by the Artin functional equation,
and $q=1$ is the untwisted equation.

\proofstep{Application of the converse theorem}
Every twisted completion just used is meromorphic by Brauer
induction. The untwisted $A$ and $C$ are entire, since the finite
parts are entire and the functional equation handles the possible
gamma poles in $\Re s\le0$. They have finite order. Indeed
Brauer induction gives quotients of products of the order-one
entire functions in \cite[\S2, (2.3)]{TZ} and polynomial and
exponential factors as in Section~\ref{sec:frobclass}. To see directly
that an entire quotient $U/V$ of such functions has finite
order, take circles of radius $2R$ about a point where $V\ne0$.
Jensen's formula bounds the mean of $\log^-|V|$ by that of
$\log^+|V|$ plus a constant. The mean of $\log^+|U/V|$ is
therefore $O(R^2)$, and the Poisson kernel on the inner disk
of radius $R$ is bounded by three times the uniform density.
This gives the required bound there by subharmonicity.

Now use \cite[Thm.~3.1, p.~12, (2.49)--(2.51) and
(3.1)--(3.3)]{HO}. The coefficient bound required there holds
with exponent $1/2$, since $|a_n|=|c_n|\le d(n)\le2\sqrt n$
by the Euler polynomials, with $d(n)$ the number of positive
divisors. The odd primes outside $P$ meet every reduced
progression infinitely often by Chebotarev for cyclotomic
fields. The equation is exactly \eqref{eq:tetfe}, and the
clearing polynomial is one. We obtain a Maass form with
nebentypus $\chi$, eigenvalue $1/4$ and Fourier
coefficients $a_n/2$ at positive indices in the $\sqrt y K_0$ convention. The
constant terms of it and its Fricke transform vanish by
entireness and their (3.3). This proves cuspidality, since
the only cusps for $\Gamma_0(P)$ are represented by infinity
and zero. Indeed a reduced column $(x,y)^t$ is a first column
in $\Gamma_0(P)$ when $P\mid y$, and otherwise is a second
column there by solving $uy-vx=1$ with $P\mid v$.

\proofstep{The line and its eigenvalues}
The line is nonzero since $a_1=1$, and its conjugate gives the
second cubic character. Each is the entire corresponding space
by the trace bounds of Subsection~\ref{sec:r6_integer}. Multiplying
the first form by two, the
first positive coefficient of its $T_n$-translate is $a_n$ by
\eqref{eq:coeff}. Hence these are precisely the eigenvalues,
also for $P\mid n$. Primitivity follows from the conductor of
$\chi$. The exponent of $\rho(G)$ divides $12$.
Indeed $g^3$ belongs to the quaternion subgroup for every $g\in G$,
and every element of that subgroup has fourth power one.
Theorem~\ref{th:reduction} therefore gives the assertion for
degeneracy images at all multiples of $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:primes}]
By Subsection~\ref{sec:r6_integer} and Lemma~\ref{lem:r6_line193},
for every prime $P\le229$ other than $163$ and $229$ there is no
cuspidal spectrum of $\Gamma_1(P)$ in $0<\lambda\le63/250$. At $163$
and $229$ there is at most one line for each of the characters in
the table, including the conjugate character at $163$, and none for
the other characters; at $163$ such a line has odd parity.
Theorem~\ref{th:229} deals with level $229$. At $163$
Proposition~\ref{prop:r6_163} gives the line for each cubic character,
with the stated eigenvalues.
\end{proof}

\subsection{Three further tetrahedral constructions}\label{sec:otherA4}
\sectionopening{In this subsection, we construct for $P=277,349,397$ and either cubic character modulo $P$ a primitive threshold form with a tetrahedral Artin representation of conductor $P$ (Proposition~\ref{prop:otherA4}), by explicit quartic and octic extensions as in Subsection~\ref{sec:r6_163}. The proposition is used in Subsections~\ref{sec:prime379} and~\ref{sec:level547}.}

We give the arithmetic details needed in Theorem~\ref{th:prime379}.
For previous computations of the representations up to twist see
\cite[Table~1]{BLS}, and for a general existence criterion
see \cite[Thm.~1, p.~3]{Uttenthal}. We use explicit extensions
so that the parity and the factor at the conductor can both be
read off without a class group computation.

\begin{prop}\label{prop:otherA4}
For $P=277,349,397$ and either cubic character $\chi\bmod P$
there exists a primitive threshold form of character $\chi$.
Its reflection sign is $+$ at $277$ and $-$ at $349,397$.
It has a tetrahedral Artin representation of conductor $P$,
and $a_P=1$. Its normalized eigenvalues belong to
$\Z[\zeta_6]$, and those on all its degeneracy images belong
to $\Z[\zeta_{12}]$.
\end{prop}

\begin{proof}
\proofstep{The quartic fields}
Use the following polynomials and elements of $K=\Q(y)$ with
$u(y)=0$.
\[
\begin{array}{c|l|l|r}
 P &u(T)&v(y)&\operatorname{disc}u\\ \hline
 277&T^4-T^3-11T^2+4T+12&y+3&(4P)^2\\
 349&T^4-T^3-10T^2+3T+20&1-y^2-y&P^2\\
 397&T^4-13T^2-2T+19&y^2-12&(4P)^2
\end{array}
\]
For $P=277,349$ the polynomial $u$ alternates in sign at $-3,-2,0,2,4$,
starting positive. For $P=397$ use $-10/3,-3,0,2,4$.
The discriminants are the resultants of $u,u'$. Modulo three
the factorizations, in order, are
\[
 T(T^3+2T^2+T+1),\quad (T+1)(T^3+T^2+T+2),\quad
 (T+1)(T^3+2T^2+1).
\]
Each cubic has no root. Modulo $13,11,17$, respectively, one has
\[
\begin{array}{l}
 (T^2+6T+7)(T^2+6T+11),\\
 (T^2+4T+9)(T^2+6T+1),\\
 (T^2+3T+4)(T^2+14T+9).
\end{array}
\]
Each quadratic has nonsquare discriminant. As at $163$ this
proves irreducibility and shows that the splitting field $F$
is totally real with group $A_4$.

\proofstep{Ramification of $F$}
For $P=277,397$, where $\operatorname{disc}u$ is even, use the following elements
$l,h$ of $K$. Each displayed equation $g(l)=0$ or $g(h)=0$
is checked by substitution and reduction modulo $u$.
\[
\begin{array}{c|l|l}
P &\text{element}&g(X)\\\hline
277& l=(y^3-3y^2-9y+14)/4&X^4-17X^2-26X-1\\
   & h=(y^3+y^2-9y-10)/4&X^4+X^3-16X^2-3X+1\\
397& l=(y^2-y-7)/2&X^4+X^3-13X^2-12X+16\\
   & h=(y^3-10y-1)/2&X^4-X^3-34X^2+41X+125
\end{array}
\]
Thus $1,y,l,h$ are integral and the absolute determinant of
the change from the powers of $y$ is $1/4$. Their discriminant
is $P^2$. For $349$ the powers themselves suffice. In each
case this discriminant is the square of the determinant of
the $4\times4$ matrix of conjugates of the basis. At any finite
prime away from $P$ the four vectors of conjugates, one for each
embedding, remain distinct modulo that prime, so inertia fixes
every embedding of $K$ and is trivial on $F$. At $P$ the reductions
of $u$ are
\[
 (T+79)^3(T+39),\quad (T+84)^3(T+96),\quad
 (T+107)^3(T+76)
\]
respectively. Inertia fixes the root of $u$ whose reduction is the simple root, and must be
nontrivial by \cite[Thms.~3.35 and 4.9]{Milne}. It has order
three.

\proofstep{The quadratic extension $F'/F$}
Write $y_i$ for the four roots and $v_i=v(y_i)$. The norms of
$v(y)$ are $9,1,1$ by taking the resultants of $u,v$. At $277$
all four $v_i$ are positive. At $349$ there is one root below
$-2$ and two above $1$ since $u(1)>0$, so three of the $v_i$
are negative. At $397$ the three smallest roots have absolute
value at most $10/3$, giving the same conclusion. In both cases
the norm forces the fourth sign to be negative.

Let $F'=F(\sqrt{v_1},\ldots,\sqrt{v_4})$. At every odd prime
of $F$ the valuations of the $v_i$ are even. Indeed only
$P=277$ above three needs checking. Exactly one $y_i$ reduces
to zero at such a prime and the product of the $v_i$ is $9$.
Since $F$ is unramified at three, the valuation of that $v_i$
is two. Removing a square leaves a unit at each odd prime, so
the two square roots of that unit have distinct reductions and
inertia fixes them. At two use the following pairs $(w,k)$ with
$w^2-4k=v(y)$, verified by reduction modulo $u$.
\[
\begin{array}{c|l|l}
P&w&k\\\hline
277&1+l+h&2+l\\
349&y^3-2y^2-4y+7&2y^2-y-3\\
397&y&3
\end{array}
\]
The polynomial $X^2-wX+k$ has unit discriminant at two.
Consequently $F'/F$ is unramified at every finite prime.

We claim that for $i\ne j$ and $s=y_i+y_j$,
\begin{equation}\label{eq:morepairs}
 v_i v_j=\left(\frac{R(s)}{(a-2s)(y_i-y_j)}\right)^2,
 \qquad u(T)=T^4-aT^3+bT^2+cT+d ,
\end{equation}
where $2R$ is given by
\[
\begin{array}{c|l}
 277 &s^4-2s^3-22s^2-3s+8\\
 349 &4s^5-10s^4-72s^3+112s^2+14s\\
 397 &-s^5+s^4+25s^3-25s^2-56s+12 .
\end{array}
\]
To check the identity put
\[
 D=a-2s,\quad E=b-s(a-s),\quad J=-c-sE,\quad
 H=J(ED-J)-dD^2.
\]
Comparing coefficients as in \eqref{eq:double} gives
$D y_i y_j=J$ and $H=0$. In particular $D\ne0$ since
$J(a/2)$ equals $13/8,17/8,2$ respectively. Writing
$v(T)=v_0+v_1T+v_2T^2$, put $M=v_0D-v_2J$, $B=v_1+v_2s$.
Thus $v_i=M/D+By_i$ and similarly for $v_j$. Direct multiplication
gives the polynomial identity
\[
 4\big((s^2D-4J)(M^2+MBsD+B^2JD)-DR^2\big)=H Q ,
\]
where $Q$ is given by
\[
\begin{array}{c|l}
 277& 2s^3-3s^2-31s+16\\
 349&32s^5-80s^4-560s^3+848s^2-304s+48\\
 397&2s^5-4s^4-38s^3+96s^2-216s+32 .
\end{array}
\]
This proves \eqref{eq:morepairs} after clearing denominators.

It follows that $[F':F]\le2$. To see equality even in the
totally positive case, take a lift $g$ of $(ij)(kl)$ to the
Galois extension $F'/\Q$. The product
$\sqrt{v_i}\sqrt{v_j}$ is one of the two square roots in
\eqref{eq:morepairs} and is negated by $g$. Hence
$g^2(\sqrt{v_i})=-\sqrt{v_i}$. This proves equality and
gives the quaternion relations above. The nonidentity element
$z$ over $F$ is central. Complex conjugation is $1$ at $277$
and $z$ at $349,397$.

\proofstep{The representation and the form}
The construction of $\rho_0$ by the matrices $I_0,J_0,c$ and
the identification of the cubic quotient in the proof of
Proposition~\ref{prop:r6_163} used only
these group relations, the ramification just proved and
$P\equiv1\bmod3$. Thus $\rho=\bar\chi\otimes\rho_0$ is again
irreducible with determinant $\chi$, conductor $P$ and inertia
characters $1,\chi$ there. The adjusted Frobenius at $P$ fixes
both square roots above the root of $u$ whose reduction is the
simple root.
Indeed, in the three cases the values of $v$ at that root are
\[
 v(-39)\equiv83^2\bmod277,\qquad
 v(-96)\equiv168^2\bmod349,\qquad
 v(-76)\equiv172^2\bmod397 .
\]
They are nonzero, so the two reductions are distinct. This
selects $1$ over $z$ and gives $a_P=1$.
The traces of $\rho_0$ are among $0,\pm1,\pm2$ by the
element orders, and the eigenvalues of $\rho$ have orders
dividing twelve.

Apply the proof of \eqref{eq:tetfe} and the converse theorem
in the proof of Proposition~\ref{prop:r6_163} with $e=0,1,1$
respectively. There $e$ enters only through
the action of complex conjugation on the two coordinates, and
the gamma factors and signs in that calculation retain $e$
throughout. This gives a cusp form with positive coefficients
$a_n/2$ and reflection sign $(-1)^e$. It is a Hecke eigenform
even without using a dimension bound. Indeed the reciprocal
Euler polynomials give
\[
 a_{pn}+\chi(p)a_{n/p}=a_p a_n
\]
at every prime, interpreting the middle coefficient as zero
when $p\nmid n$. By \eqref{eq:coeff} these relations give the
$T_p$ eigenvalue equations, since the negative coefficients
are determined by parity. The Hecke relations give the other
indices. The conductor of $\chi$ forces primitivity. Finally
the Euler polynomials have coefficients in $\Z[\zeta_6]$ and
Theorem~\ref{th:reduction} gives the asserted bound on the
fields of the degeneracy spaces.
\end{proof}

\subsection{A second determination of the signs by the Fricke involution}\label{sec:r6_fricke}
\sectionopening{In this subsection, we prove the identity \eqref{eq:primefricke} between the Fricke eigenvalue, $a_P$ and the normalized Gauss sum at a prime level (Lemma~\ref{lem:r6_fricke}), and use it with the derivative identity of Lemma~\ref{lem:fe} at the fixed point $i/\sqrt{163}$ to determine the signs of $a_{163},a_2,a_3,a_7,a_{11}$ in Theorem~\ref{th:primes} by a finite computation \eqref{eq:163sign}, without the octic polynomial of Subsection~\ref{sec:r6_163}.}

We determine the signs at $163$ in Theorem~\ref{th:primes} a
second time, using only the projective polynomial $u$ and the
possible orders of the lifts, not the octic extension.

\begin{lem}\label{lem:r6_fricke}
Let $P$ be prime and $\chi$ a nontrivial character modulo $P$. Let
$h$ be primitive of level $P$ and character $\chi$ with $a_1=1$.
Put $\widetilde h(z)=\overline{h(-\bar z)}$ and write
$h|W_P=w\widetilde h$, as in Lemma~\ref{lem:fe}. Then
\begin{equation}\label{eq:primefricke}
 w a_P=T,\qquad T=\frac1{\sqrt P}
                \sum_{a\bmod P}\chi(a)\ee(a/P),
\end{equation}
and $|T|=1$.
\end{lem}
\begin{proof}
We have $\widetilde h|W_P=w^{-1}h$. At indices coprime to $P$
we have $\bar\chi(n)a_n=\bar a_n$ by the adjoint relation and
the recurrences. At multiples of $P$ use $a_{Pn}=a_P a_n$.
Thus for $u_a=\m1{a/P}01$ the Gauss sum gives
\[
 \sum_{a\in(\Z/P)^\times}\chi(a)h|u_a
   =\sqrt P\,T\big(\widetilde h(z)-\frac{\bar a_P}{\sqrt P}\widetilde h(Pz)\big).
\]
The factor $1/\sqrt P$ compensates for the change from $\sqrt y$
to $\sqrt{Py}$ in the Fourier expansion. The additive Fourier
transform of $\chi$ at $n$ is
$\bar\chi(n)\sqrt P\,T$ by substitution for a unit and by
nontriviality otherwise. Orthogonality gives $|T|=1$.
For $ab\equiv-1\bmod P$ we have
\[
 u_a W_{P^2}=P\m a{(-1-ab)/P}P{-b}u_b .
\]
The middle matrix belongs to $\Gamma_0(P)$ and
$\chi(a)\chi(-b)=1$. Applying $W_{P^2}$ to the preceding sum
therefore gives
\[
 \sqrt P\,a_P h(Pz)-h(z)
  =\sqrt P\,T w^{-1}\big(h(Pz)-\frac{\bar a_P}{\sqrt P}h(z)\big).
\]
Here the sum over nonzero $b$ on the left was evaluated by
adding the zero term and applying $U_P$ at $Pz$. Independence
of $h(Pz)$ and $h(z)$ gives \eqref{eq:primefricke}.
\end{proof}

Now set $P=163$ and $\chi(2)=\omega=\ee(1/3)$. By the parity
calculation both cubic lines are odd. Apply the derivative
identity of Lemma~\ref{lem:fe} at the fixed point $i/\sqrt P$.
The factor $2P^{-3/4}$ from the two signs and the normalization
of the derivative cancels. We obtain
\begin{equation}\label{eq:163sign}
 tF+T\bar F=0,\qquad
 t=a_P=\pm1,\quad F=\sum_{n\ge1}a_n K_n,\quad
 K_n=nK_0(n\rho_0),\quad \rho_0=2\pi/\sqrt P .
\end{equation}

At primes $2,3,5,7,11,13,17,19$ the exponents of $\omega$ in
$\chi$ are $1,2,0,1,2,0,0,2$, respectively, by successive
doubling modulo $163$. At $p=5,13,17$ no $0\le x<p$ is a
zero of $u\bmod p$. Thus Frobenius fixes no root of
$u$ in $A_4$, so its order there is two and $a_p=0$.
At the other five primes the projection to $A_4/V_4$ is
nontrivial. The eigenvalue ratio has order three, which gives
$a_p^2=\chi(p)$ by adding this ratio, its inverse and two.
Write $a_p=s_p\bar\chi(p)$ with $s_p=\pm1$. Put
$(a,b,c,d)=(s_2,s_3,s_7,s_{11})$. By multiplicativity and the
Euler polynomials, the only nonzero composite terms up to $20$ are
\[
  a_6=ab,\quad a_8=-a,\quad a_{14}=ac\omega,\quad a_{16}=-\bar\omega.
\]

The integer enclosures of Section~\ref{sec:rank} give
\[
 \begin{gathered}
 .492<\rho_0<.493,\qquad
 .997<\Re T<.998,\qquad .068<\Im T<.069,\\
 \begin{array}{c|rrrrrrrrrr}
 n&1&2&3&6&7&8&11&14&16&19\\ \hline
 \lfloor1000K_n\rfloor&937&861&661&220&146&95&25&6&2&0 .
 \end{array}
 \end{gathered}
\]
To reproduce the two Gauss sum bounds sum the exponentials
at $(2^j\bmod P)/P+(j\bmod3)/3$ for $0\le j<162$, using
the trigonometric approximants there with error $2^{-60}$ in
each coordinate before division by $\sqrt P$. For the tail use
$K_0(x)\le e^{-x}\sqrt{\pi/(2x)}$, $d(n)\le2\sqrt n$ and
$e^{-\rho_0}<u_0=.62$ by the cubic Taylor lower bound for
$e^{.492}$. Then
\[
 \sum_{n\ge21}|a_n|K_n
 \le3.6\,u_0^{21}\left(\frac{21}{1-u_0}+
                  \frac{u_0}{(1-u_0)^2}\right)<.01 .
\]

Set $1000T_0=1037+79\omega$. Form $1000F_0=X+Y\omega$ by
taking the integers in the table with their coefficients,
so
\[
 D=861a+146c-2,\quad X=937+220ab-95a-D,\quad
 Y=661b+25d+6ac-D.
\]
We have $|T-T_0|<.002$ by $1.732<\sqrt3<1.733$,
$|F-F_0|<.02$ by the ten roundings and the tail, and
$|F_0|<4$ by summation. It follows from \eqref{eq:163sign}
that $|tF_0+T_0\bar F_0|<.05$. For each of the sixteen tuples
in $\{-1,1\}^4$ and each $t$ form
\[
 M=1000tX+1037(X-Y)+79Y,\qquad
 N=1000tY+79X-1037Y.
\]
By multiplication in $\Z[\omega]$ the inequality
$|tF_0+T_0\bar F_0|<.05$ becomes $M^2-MN+N^2<50000^2$. For $t=1$ the minimum is $166593563533$.
For $t=-1$ the smallest two values with multiplicity are
$5927857$ and $6747373609$. The minimum occurs at
$(-1,-1,1,1)$. These integers give the claimed values, and
complex conjugation handles the other character. This
determines the signs without the factorization of the octic at
any of these primes.

\section{From several scales of rounding to integral inverse roots}
\label{sec:onescale}
\sectionopening{In this section, we prove that if the traces $t_p$ lie in one number field, then an estimate on progressions of shifts at several scales (Hypothesis~\ref{hyp:progression}) gives a common denominator for the $A_p$ outside a sparse set and Hypothesis~\ref{hyp:scalar}, hence units of bounded degree (Theorem~\ref{th:progression}). Subsection~\ref{sec:r6_progressions} states the hypothesis and the theorem. Subsection~\ref{sec:r6_firstbound} bounds the heights (Lemmas~\ref{lem:fastbox} and~\ref{lem:firstbound}), Subsection~\ref{sec:r6_twoscales} gives the common denominator with two intermediate scales (Lemmas~\ref{lem:r6_sweep} and~\ref{lem:r6_denominator}), and Subsection~\ref{sec:r6_fixedmod} returns to a fixed modulus (Lemma~\ref{lem:r6_fixedmod}) and completes the proof.\par
Subsection~\ref{sec:r6_span} removes the multiple in \eqref{eq:order} (Proposition~\ref{prop:span}), and Subsection~\ref{sec:r6_fixedprime} treats the remaining finitely many primes under Hypothesis~\ref{hyp:fixedprime} (Corollary~\ref{cor:fixedprime}). Theorem~\ref{th:progression} gives the standing assumptions of Section~\ref{sec:phase}, and Lemma~\ref{lem:fastbox} is used in Sections~\ref{sec:selector} and~\ref{sec:null}.}

This section connects the field argument of Section~\ref{sec:samplecriterion}
to the integrality and growth arguments of Section~\ref{sec:purity}.
We prove a conditional implication using only one real trace at
each prime or prime power, one coefficient in each rounding operation and progressions
of equally spaced shifts. In particular the fixed modulus in
Hypothesis~\ref{hyp:scalar} will be obtained \emph{after} bounding
denominators on a large set. The order of these steps matters since
the shifts needed to approximate a rational-linear functional can be
arbitrarily large.

\subsection{A sufficient estimate on progressions}\label{sec:r6_progressions}
\sectionopening{In this subsection, we define concentrated and separating sets of shifts and the scales \eqref{eq:ladder}, state Hypothesis~\ref{hyp:progression}, and state Theorem~\ref{th:progression}, which is proved in Subsections~\ref{sec:r6_firstbound}--\ref{sec:r6_fixedmod}.}

Use $A_{p,r}$, $A_p$, $\ell_p$, $\mu(p)$ and $\mathcal P$ from
Section~\ref{sec:purity}. In this section $P\ge2$ and $L\ge1$ are integers, $B=P^L$, $H=\log B$. Set
\[
 R_j(x)=\lfloor Bx+1/2\rfloor\bmod P^{L-j}\quad(0\le j<L),
\]
and take $R_L$ constant. We say that a set $U$ of real shifts is
\emph{concentrated} at $y$ for $(j,\eta)$ if
\[
 \#\{R_j(uy):u\in U\}\le e^\eta,\qquad
 \|Buy\|_{\Z}\le\eta^2\quad(u\in U).
\]
For $j=L$ this holds by convention, with no condition.
For $j<L$ we say that $U$ \emph{separates} $y$ at step $j$ for
$\eta$ if
\[
 R_j(uy)\ (u\in U)\ \text{are distinct},\qquad
 \|Buy\|_{\Z}\le\eta^2\quad(u\in U),
\]
and $U$ is concentrated at $y$ for $(j+1,\eta)$.

The scales are as follows, for an integer $C\ge2$.
Use integers $n_0,\ldots,n_I$, $I\ge0$, with
$n_0\ge\max(C,64(1+H))$, and end at $n=n_I$. For a real number
$Q_*\ge2$ require that for $0\le i<I$ there be real
$Q_i\ge Q_*$ and $\delta_i>0$ with
\begin{equation}\label{eq:ladder}
 2n_i\le n_{i+1}\le Q_i H,\qquad Q_i^C\le2^{n_i},
 \qquad \sum_{i<I}(\sqrt{\delta_i}+Q_i^{-1})\le1/C .
\end{equation}
At each such step some set $U_i$ must come within $2^{n_i/2}$
of every point of $[0,2^{n_{i+1}+1}]$. Require also
\[
 \#\{q\in\mathcal P:\ q\le x,\ U_i\text{ is not concentrated at }
   A_q\text{ for }(0,\delta_i H)\}\le Q_i x^{1/4}
 \qquad(1\le x\le Q_i^C).
\] With $I=0$ all these intermediate
requirements are vacuous.

\begin{hyp}\label{hyp:progression}
There exists an integer $C\ge2$ for which the following bound
holds. Choose $P,L$ and the scales as above, an integer
$b\ge\max(C,C^2 L n_0/H)$ and $s>0$. Use
\[
       Q_*=(2b)^{20}\max(1,s^{-1})\exp(b^8s),
       \qquad \eta=H/b^8,\qquad
       n\ge64(1+\log b),\quad b^C\le2^n .
\]
Let $T\subset\mathcal P$ be finite. For each $p\in T$ suppose
there exists an integer $r\ge1$ such that for each $0\le j<L$ one can
choose $v\in\R$ and
\[
 U=\{0,v,\ldots,(P-1)v\}\subset[-2^{n/2},2^{n/2}],\qquad |U|=P
\]
which separates $A_{p,r}$ at step $j$ for $\eta$.
Suppose that, outside a set of primes of cardinality
$\le2p^{r/2}$ or $\mu$-weight $\le b^{-8}\min(s,1)$, the
following hold at $q\in\mathcal P$:
\begin{align*}
 s/2\le r\ell_p-\ell_q\le b^8s&\quad\Longrightarrow\quad
             U\text{ is concentrated at }A_q\text{ for }(j,\eta),\\
 s/2\le \ell_q-r\ell_p\le b^8s&\quad\Longrightarrow\quad
             U\text{ is concentrated at }A_q\text{ for }(j+1,\eta).
\end{align*}
The exceptions and the shifts may depend on $p,r,j$. Then
$\sum_{p\in T}\ell_p\le Q_*^C$.
\end{hyp}

The bound is uniform in the final scale $n$. At fixed $b,s,L$,
even a singleton $T=\{p\}$ with $\log p>Q_*^C$ is excluded, provided
the intermediate scales are available. This is the use of
\eqref{eq:ladder}. The hypothesis is an additional analytic
estimate and is not proved here. The first step below will
only use $I=0$, and the second will only use $I=2$.

\begin{thm}\label{th:progression}
Suppose the $t_p$ for $p\in\mathcal P$ belong to one number
field, for instance under Hypotheses~\ref{hyp:one}--\ref{hyp:power} by Theorem~\ref{th:sample}. Under
Hypothesis~\ref{hyp:progression} there is $D>0$ integral with
$D A_p$ integral for $p\in\mathcal P$ outside a sparse set.
Moreover Hypothesis~\ref{hyp:scalar} holds. Consequently all
good inverse roots at sufficiently large primes are algebraic
units of bounded degree, with their conjugates bounded by a
fixed power of $p$. With Hypothesis~\ref{hyp:persist} at each
embedding these inverse roots belong to one finite group of
roots of unity.
\end{thm}

\subsection{Simultaneous approximation and the first size bound}\label{sec:r6_firstbound}
\sectionopening{In this subsection, we fix a lattice $\mathcal L$ in the field $E$ of the traces and the height $h$, prove a simultaneous approximation in intervals of polynomial length (Lemma~\ref{lem:fastbox}), and deduce from Hypothesis~\ref{hyp:progression} with $I=0$ and estimate \textup{(I)} of Subsection~\ref{sec:jumps} that $h(A_q)\le\ell_q^A$ outside a sparse set (Lemma~\ref{lem:firstbound}). Both lemmas are used in Subsections~\ref{sec:r6_twoscales}--\ref{sec:r6_fixedprime}, and Lemma~\ref{lem:fastbox} also in Section~\ref{sec:selector}.}

Take a number field $E\subset\R$ containing all $A_{p,r}$.
It exists by adjoining the character values and conjugates
and passing to the real subfield, using the recurrence for
$t_{p,r}$. Fix a rational basis $w_1,\ldots,w_d$ of algebraic
integers in $E$, and put $\mathcal L=\sum_i\Z w_i$.
For a vector of coordinates write
\[
  y=\frac{\sum_i a_i w_i}{d(y)},\qquad
  a_i\in\Z,\quad d(y)\in\Z_{>0},\quad \gcd(d(y),a_1,\ldots,a_d)=1 .
\]
Use $h(y)=\log_2\max(d(y),\max_i|a_i|)$ as the height.
We do not need $\mathcal L$ to be the full ring of integers.

\begin{lem}\label{lem:fastbox}
There is an integer $K_0\ge1$ such that for any positive integer
$D$, any $z\in\R^d$ and $0<\epsilon\le1/4$, each interval
of length $(D/\epsilon)^{K_0}$ contains a $v$ with
\[
                  |v w_i-z_i-Dm_i|\le\epsilon
                     \quad(m_i\in\Z,\ 1\le i\le d).
\]
\end{lem}
\begin{proof}
Repeat the box estimate in Proposition~\ref{prop:smallmod}
with $\delta=\epsilon/D$ and
$J=\lceil 100d\,\delta^{-4}\rceil$. By the integer norm,
\[
 |u\cdot w|\gg_w J^{1-d}\qquad(u\in\Z^d,\ 0<\|u\|_\infty<J).
\]
The normalized interval average of
$\ee(vu\cdot w/D)$ has modulus $O_w(DJ^{d-1}\delta^{K_0})$,
independent of the left endpoint. For products of the convolved
indicators the total error from nonconstant frequencies is at
most $O_w(DJ^{2d-1}\delta^{K_0})\le\delta^d/4$ on taking
$K_0$ large, since $D\le1/\delta$. The product mean is at least
$3\delta^d/4$ and the contribution from outside the desired box
at most $d(\delta^{d-1}+\delta^d/4)/(J\delta)$ as in
Lemma~\ref{lem:boxes}. This proves the claim.
\end{proof}

\begin{lem}\label{lem:firstbound}
Under the assumptions of Theorem~\ref{th:progression} there is
a set $O\subset\mathcal P$ with sparse complement and an integer
$A\ge2$ with $h(A_q)\le\ell_q^A$ for $q\in O$.
\end{lem}
\begin{proof}
We verify estimate \textup{(I)} of Subsection~\ref{sec:jumps} for the
numbers $h_p=h(A_p)$, with zero outside $\mathcal P$. Write
$Y$ for the height parameter there. We choose the constants
in the following order. Fix a large integer
$J\ge100(1+K_0)(1+d)$, then $b\ge 4C^2J$, then an integer
$K\ge1000 b^8$, increasing these bounds if necessary.
For $Y\ge K$ take
\[
 t=\lfloor KY/10\rfloor,\quad L=1,\quad P=B=2^t,\quad
 H=t\log2,\quad I=0,\quad n_0=n=Jt .
\]
These choices satisfy the scale and $b$ inequalities in
Hypothesis~\ref{hyp:progression}, including
$\eta=H/b^8\ge 2+Y$. In particular the distance requirement is
automatic. Suppose $KY<h(y)\le2KY$. We construct a progression
of $B$ shifts which separates $y$ at step $0$ for $\eta$ and is
concentrated for $(0,\eta)$ at every $y'$ with $h(y')\le Y$.

\proofstep{The progression}
Write $a=(a_i)$, $D=d(y)$. If $D\ge B^4$, choose integers
$z_i$ with $a\cdot z$ congruent modulo $D$ to the nearest integer
to $D/B$. Otherwise some $|a_i|>2^{KY}$, and we choose
$z_i=D/(Ba_i)$ at this index and all other $z_k=0$. In both cases
\[
 \|a\cdot z/D-1/B\|_{\Z}\le B^{-4},\qquad
                     \|z_i\|_{\Z}\le B^{-6}.
\]
Use Lemma~\ref{lem:fastbox} with $\epsilon=2^{-4KY}$ to choose
$0\le v\le 2^{6K_0KY}$, with $v w_i$ as prescribed modulo $D$.
Then $Bv\le2^{n/2}$ and
$\|vy-1/B\|_{\Z}\le B^{-4}+d2^{-2KY}$.
Consequently the rounded values $R_0(uvy)$ for integral $0\le u<B$
are $u$ modulo $B$, since even $B^2$ times this error is below
$1/2$. For $y'$ as above, $vy'$ is within
$d2^Y(B^{-6}+\epsilon)$ of a rational of denominator $d(y')$.
Consequently $R_0(uvy')$ has at most $3d(y')$ possibilities
as $u$ varies. Indeed the ideal arguments before rounding have
one residue modulo $B$ for each $u\bmod d(y')$, and the error
is less than $1/2$. This count is at most $3\cdot2^Y\le e^\eta$.

\proofstep{Application of the hypothesis}
Apply Hypothesis~\ref{hyp:progression} to the sets $T$ of
\textup{(I)}, with $r=1$ and spacing $2s$ for the $s\ge1$ there.
All the earlier primes in the first interval of the hypothesis are
among those with $\ell_q\le\ell_p-s$, and the exceptional count
allowed in \textup{(I)} is sufficient. There is no condition on
later primes as $L=1$. Thus $\sum_{p\in T}\ell_p\le ((2b)^{20}e^{2b^8s})^C$,
as required on increasing the constant in \textup{(I)}.
Step~1 of Theorem~\ref{th:jumps} only used this estimate on
nonnegative heights. It proves the lemma after removal of the
finitely many small primes.
\end{proof}

\subsection{Two intermediate scales suffice for the denominator}\label{sec:r6_twoscales}
\sectionopening{In this subsection, we construct sets of shifts concentrated at all $A_q$ of bounded denominator in a range of primes (Lemma~\ref{lem:r6_sweep}), and use them as the intermediate scales of \eqref{eq:ladder}, with $I=2$, to verify estimate \textup{(II)} of Subsection~\ref{sec:jumps}; this gives one integer $D$ with $DA_q\in\mathcal L$ for all $q\in O$ (Lemma~\ref{lem:r6_denominator}). The denominator $D$ is used in Subsections~\ref{sec:r6_fixedmod}--\ref{sec:r6_fixedprime}.}

For $p\in O$ put $d_p'=d(A_p)$, and take the empty set of
denominators outside $O$. Degrees in the integer form of
Subsection~\ref{sec:jumps} are $\log_2 d_p'$. In particular the result
of Step~1 there holds by Lemma~\ref{lem:firstbound}. We will
verify \textup{(II)} for this $O$. We only need this particular
$O$ in Steps~2 and~3. Below $C$ continues to mean the constant
of Hypothesis~\ref{hyp:progression}.

The following approximation is used in \eqref{eq:ladder}.

\begin{lem}\label{lem:r6_sweep}
There is a fixed $K_1$ with the following property. Let $Q$ be
large and suppose
\[
 \log_2 d_q'\le Y\quad(q\in O,\quad
                \log Q-1\le\ell_q\le C\log Q).
\]
For any $B$ and $\eta'\ge 2+Y$ there is a set of shifts, within distance
\begin{equation}\label{eq:sweepbound}
             \exp\big(K_1(H+(\log Q)^A)\big)
\end{equation}
of every real number, which is concentrated for $(0,\eta')$ at
all these $A_q$. For $1\le x\le Q^C$ it is not concentrated at $A_q$ for at most
$Q x^{1/4}$ primes $q\in\mathcal P$ with $q\le x$.
\end{lem}
\begin{proof}
It suffices that each $v w_i$ be within
$\epsilon=(4dB\,2^{(C\log Q)^A})^{-1}$ of an integer.
Then $v A_q$ is within $1/(4B)$ of a multiple of $1/d_q'$.
Modulo $B$, the number $BvA_q$ lies within $1/4$ of one
of the $d_q'$ classes $Bj/d_q'$ with $0\le j<d_q'$.
Each class thus gives at most three rounded values.
Their total number is at most $3d_q'\le3\cdot2^Y\le e^{\eta'}$.
The distance to the nearest integer is at most $1/2\le(\eta')^2$. Lemma~\ref{lem:fastbox} with $D=1$ gives
\eqref{eq:sweepbound}. For $1\le x\le Q^C$ all primes up to $x$
at which the set is possibly not concentrated therefore number at most
$Q/e+O(x^{1/8})\le Q x^{1/4}$ for large $Q$.
\end{proof}

\begin{lem}\label{lem:r6_denominator}
Under the assumptions of Theorem~\ref{th:progression}, with $O$ as
in Lemma~\ref{lem:firstbound}, there is an integer $D\ge1$ such
that $d_q'\mid D$ for every $q\in O$. In particular $DA_q$ is
integral for $q\in O$.
\end{lem}
\begin{proof}
\proofstep{The scales}
Fix a positive integer $M$. Write $Y$ for the height parameter
of \textup{(II)} and $D,P$ for its positive integers, with
$P\ge2$. Suppose that
\begin{equation}\label{eq:twodata}
 X^{1/M}\le Y\le X^M,\quad
 \log_2 P\le Y,\quad X^{-M}\le s\le1,\quad
 \log_2 d_q'\le Y\quad(q\in O,\ X\le\ell_q\le 2CX).
\end{equation}
We claim that the bound in \textup{(II)} holds with an exponent
independent of $M$.
Put $\delta=(8C)^{-2}$. Take a fixed integer
$K_2\ge4/\delta$, and choose
\[
 L=\left\lceil K_2Y/\log P\right\rceil,\qquad
 B=P^L,\quad K_2Y\le H\le 2K_2Y,\qquad n_0=\lceil K_3 H\rceil
\]
for a sufficiently large fixed $K_3\ge\max(C,128)$.
Take $b=\lceil C^2(K_3+1)L\rceil$, use spacing
$s'=s/b^8$ and hence $Q_*=(2b)^{20}b^8e^s/s\le(2b)^{20}b^8e/s$.
In particular $b\ll L\ll Y/\log_2 P$, with constants independent
of $M$. Take
\[
 I=2,\quad Q_0=X^W,\quad Q_1=e^{2X},\qquad
 n_1=\lfloor X^W\rfloor,\quad n_2=\lfloor e^{2X}\rfloor,
 \quad \delta_0=\delta_1=\delta ,
\]
where the fixed integer $W$ is larger than $A+M+2$ and so
large in terms of $M$ that $X^W\ge Q_*$ for large $X$.

These satisfy the numerical inequalities in \eqref{eq:ladder}
for all large $X$ since $H\gg X^{1/M}$ and $H\ll X^M$.
For $Q_0$ the height bound
$(C\log Q_0)^A=o(X^{1/M})$ suffices to use
Lemma~\ref{lem:r6_sweep} with $\eta'=\delta H$.
Its distance is at most $2^{n_0/2}$ by choosing
$K_3>4K_1/\log2$ before choosing $W$. For $Q_1$ we have
$[2X-1,2CX]\subset[X,2CX]$, so \eqref{eq:twodata} suffices
because $\delta H\ge2+Y$. The distance in
\eqref{eq:sweepbound} is now at most $2^{n_1/2}$ by the choice
of $W$. This verifies both intermediate requirements. The final
$n=n_2$ satisfies all size bounds in the hypothesis.

\proofstep{The rational-linear functional}
For $p\in T$ of \textup{(II)}, the exponents of $d_p'$ at
primes dividing $P$ are exactly those of $DP$. Let $D_*$ have
the same exponents as $D$ at these primes. At all other primes
take the exponents of the least common multiple of $d_q'$ over
$q\in O$ with $\ell_q\le X+1$. Then $A_p$ has exact order
$P$ modulo $D_*^{-1}\mathcal L$. The nonexceptional $A_q$
with $\ell_q<\ell_p$ belong to $D_*^{-1}\mathcal L$,
and those with $\ell_q\ge\ell_p$ belong to $(P D_*)^{-1}\mathcal L$.
Choose a rational-linear $\lambda:E\to\Q$ integral on
$D_*^{-1}\mathcal L$ with $\lambda(A_p)\equiv1/P\bmod1$.
Indeed the coordinates of $P D_* A_p$ in the basis $w_i$ have
gcd coprime to $P$ by the exact order, so use B\'ezout.

\proofstep{The progressions}
Let $D'$ be the least common multiple of the $d_q'$ in the
above finite range, including all their factors. Then
$\log D'\le e^{X+1}(X+1)^A$. For each $0\le j<L$, use
Lemma~\ref{lem:fastbox} with modulus $D'$ and prescribed coordinates
$\lambda(w_i)/P^j$, with
\[
   \epsilon=e^{-X^{A+M+3}}.
\]
We obtain $0\le v\le 2^{n/2}/P$, since
$K_0(\log D'+\log(1/\epsilon))+\log P=o(e^{2X})$.
Consequently for each $q$ in the range,
\[
 \big\|v A_q-P^{-j}\lambda(A_q)\big\|_{\Z}
 \le d\,2^{(X+1)^A}\epsilon .
\]
Even after multiplication by $BP$ this bound is smaller than
$\min(1/4,\eta^2)$, as $\log(BP)=O(X^M)$ and
$\eta=H/b^8$ is at worst polynomially small.

Take the progression of length $P$ with difference $v$.
The integer $B P^{-j}\lambda(A_p)$ is
$P^{L-j-1}$ times a number congruent to one modulo $P$,
giving $P$ distinct rounded values at step $j$ and just one at
step $j+1$. For earlier nonexceptional primes
$B P^{-j}\lambda(A_q)$ is a multiple of $P^{L-j}$.
For later nonexceptional primes it is a multiple of
$P^{L-j-1}$. Thus we have the required rounded values and distance
bounds. The intervals of Hypothesis~\ref{hyp:progression}
lie within the ranges used in \textup{(II)}, since $b^8s'=s$.
Besides the $\sqrt p$ exceptions there, at most
$O(e^{(\ell_p+1)/8})\le\sqrt p$ primes lie outside $O$ for
large $X$, uniformly in $\ell_p\ge X/8$.

\proofstep{Conclusion}
We obtain, with a fixed exponent $C'$ independent of $M$,
\[
        \sum_{p\in T}\ell_p\le Q_*^C
                 \le \left(\frac{2Y}{s\log_2 P}\right)^{C'}.
\]
Indeed the base on the right is at least two and
$Q_*\ll (Y/\log_2 P)^{28}/s$. Increasing $C'$ to at least
$2C$ makes the assumed upper endpoint in \textup{(II)}
sufficient for \eqref{eq:twodata}. Steps~2 and~3 of
Theorem~\ref{th:jumps} now give an integer $D\ge1$ such that
$d_q'\mid D$ for every $q\in O$. In particular $D A_q$ is
integral there. The dependence of $D_*$ on $p$, $D$ and $P$ did not
enter the bound for $\log D'$.
\end{proof}

\subsection{Returning to a fixed modulus}\label{sec:r6_fixedmod}
\sectionopening{In this subsection, we use the denominator $D$ of Lemma~\ref{lem:r6_denominator} to make sets of shifts concentrated at all $A_q$, $q\in O$, at every scale (Lemma~\ref{lem:r6_fixedmod}), so that \eqref{eq:ladder} holds for arbitrarily many scales with $L=1$ and a fixed $B=P$, and we complete the proof of Theorem~\ref{th:progression}. The same scales are used in Subsections~\ref{sec:r6_span} and~\ref{sec:r6_fixedprime}.}

We next keep $L=1$ and a sufficiently large $B=P$ fixed, and
let $n$ be arbitrarily large. The coefficient bounds on $O$
and divisibility by $D$ give a stronger form of
Lemma~\ref{lem:r6_sweep}.

\begin{lem}\label{lem:r6_fixedmod}
There is a fixed $K_4$ such that for $Q$ large there is a set of
shifts, within distance
\[
                  \exp\big(K_4(H+(\log Q)^A)\big)
\]
of every real number, which is concentrated for $(0,H/Q^2)$ at each
$A_q$ with $q\in O$, $\ell_q\le C\log Q$. It is
concentrated at every $A_q$ with $\ell_q\le C\log Q$ except possibly at primes of the sparse complement of $O$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{lem:fastbox} with modulus $D$ and $z_i=0$ for all $i$. Take $\epsilon=(8dB Q^4\,2^{(C\log Q)^A})^{-1}$.
Since $d_q'\mid D$, each $Bv A_q$ is within $1/(8Q^4)$ of
a multiple of $B$. All rounded values are zero, with the required
distance bound.
\end{proof}

Choose an integer $K_5\ge\max(C,128,4K_4/\log2)$,
then an integer $b\ge C^2(K_5+1)$ and use spacing one.
With $B$ sufficiently large depending on these choices, take
\[
 n_0=\lceil K_5 H\rceil,\qquad
 n_i=2^i n_0,\quad Q_i=n_i,\quad \delta_i=n_i^{-2}.
\]
Then $Q_i\ge Q_*$, $Q_i^C\le2^{n_i}$ and $2n_i\le Q_i H$.
The infinite sum of $\sqrt{\delta_i}+Q_i^{-1}$ is $4/n_0$.
Lemma~\ref{lem:r6_fixedmod} applies at every step
since $K_4(\log n_i)^A\le n_i(\log2)/4$ uniformly for
$n_i\ge n_0$ large. Hence all finite initial segments satisfy
\eqref{eq:ladder}. In particular there is no bound on the
accessible shift size as $I$ varies.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:progression}]
We may assume $B\ge4$ and $H/b^8\ge1$. For
$p\in\mathcal P$ with $\ell_p>Q_*^C$, take any $r\ge1$ and
any $\theta$ with $\|\theta A_{p,r}-1/B\|_{\Z}<B^{-4}$.
Choose $I$ so large that $B|\theta|\le2^{n_I/2}$.
The shifts $u\theta$, $0\le u<B$, give all residues modulo $B$
at $A_{p,r}$ and are concentrated at each earlier $A_q$ with
$\|\theta A_q\|_{\Z}<B^{-4}$. This is exactly the rounding
calculation after Hypothesis~\ref{hyp:scalar}.
If the remaining primes with
$1/2\le r\ell_p-\ell_q\le b^8$ had total $\mu$-weight
at most $b^{-8}$, the singleton $T=\{p\}$ would contradict
Hypothesis~\ref{hyp:progression}. This proves
Hypothesis~\ref{hyp:scalar} with constant $b^8$.

Apply Propositions~\ref{prop:scalar} and~\ref{prop:occasional}.
The finite-place interval bounds hold by the common denominator
on $O$, since its complement has weight tending to zero on
every interval of fixed length. For the conjugate bounds, apply
\eqref{eq:archmatch} to $j=2$ as well as $j=1$ to see that
the quartic coefficients have polynomial growth at each
embedding. Explicitly, the bound for the first traces gives
$|\sigma A_{p,2}|\ll p^{12\log B}$ by a predecessor $q\le p^2$
when $A_{p,2}\ne0$, and the usual monic polynomial root bound
suffices. Finally apply Proposition~\ref{prop:pure} under its
additional assumption.
\end{proof}

In this argument only the hypotheses on actual prime data are
conditional. The step from a common field to a common denominator
uses both the allowance for many shifts at different scales
and the condition on later primes at a coarser resolution. The estimate
on a single fixed modulus was not used to produce the field or the
first denominator.

\subsection{Exact integer combinations of earlier traces}\label{sec:r6_span}
\sectionopening{In this subsection, we use the progressions of Subsection~\ref{sec:r6_fixedmod} with $B=P=l$ for each prime $l\mid B_0$ to show that $A_{p,r}$ is an integer combination of the earlier first traces $A_q$, $\delta\le r\ell_p-\ell_q\le W$, even after deleting a set of small weight (Proposition~\ref{prop:span}).}

The same progressions give an improvement of \eqref{eq:order}.
The multiple there can be removed, even after deletion of a
set of small weight. No separate estimate on small moduli is
needed here.

\begin{prop}\label{prop:span}
Under the assumptions of Theorem~\ref{th:progression} there
are $0<\delta<1/2$ and $W>1$ with the following property.
For all sufficiently large $p\in\mathcal P$ and all $r\ge1$,
start with the primes $q\in\mathcal P$ satisfying
\[
                     \delta\le r\ell_p-\ell_q\le W .
\]
After deleting any subset of total $\mu$-weight at most $\delta$,
the remaining $A_q$ generate an additive group containing $A_{p,r}$.
\end{prop}

\begin{proof}
Fix a prime $l\mid B_0$, with $B_0$ as in \eqref{eq:order}.
Use Hypothesis~\ref{hyp:progression} with $B=P=l$ and $L=1$.
In this paragraph $H=\log l$ is fixed, possibly small.
Take $n_0$ sufficiently large, set $b=\lceil C^2n_0/H\rceil$,
and use
\[
 s=b^{-8},\qquad n_i=2^i n_0,\quad Q_i=(2b)^{32}+4n_i,\qquad
 \delta_i=Q_i^{-2}.
\]
Here $Q_*=(2b)^{20} b^8 e\le Q_i$, $2n_i\le Q_i H$ and
$\log Q_i=O_l(\log n_i)$ uniformly. Thus $Q_i^C\le2^{n_i}$,
$\sum_{i\ge0}2/Q_i\le1/n_0$, and all initial and final size
bounds hold by choice of $n_0$. Lemma~\ref{lem:r6_fixedmod}
applies with these $Q_i$, since $1/8<(\log 2)^2$
and $K_4(H+(\log Q_i)^A)\le n_i(\log2)/2$ for all $i$.
If necessary the constant $K_4$ is increased for the fixed $l$.
We may therefore take arbitrarily many steps.

Now let $x=A_{p,r}$ and let $\mathcal M$ be the group generated
by the remaining traces. Use the union of the original interval
of Hypothesis~\ref{hyp:scalar} and the intervals $[b^{-8}/2,1]$
in the variable $r\ell_p-\ell_q$, for the finitely many $l\mid B_0$.
Choose $W$ at least the original upper endpoint and choose $\delta$
less than the original allowed deletion weight, all the $b^{-8}/2$
and all the $b^{-16}$. We enlarge the union to the full interval
$[\delta,W]$. For large $p$, \eqref{eq:order} implies that the order
$h$ of $x$ modulo $\mathcal M$ divides $B_0$.

If $l\mid h$, the integer basis argument in the proof of
Proposition~\ref{prop:scalar} supplies a rational-linear functional
integral on $\mathcal M$ and taking $x$ to $1/l$ modulo one.
Approximate it by multiplication by $v$ on this finite set of
arguments, modulo one, to within
$\min(1/4,\eta^2)/(2l^2)$ where $\eta=H/b^8$.
Thus $\{0,v,\ldots,(l-1)v\}$ separates $x$ at step $0$ for $\eta$,
and is concentrated at every remaining trace. Choose enough
steps to include these shifts within the final size bound.
The deleted primes in the shorter interval have weight at most
$b^{-16}$, and there is no condition on later primes. Hence $\ell_p\le Q_*^C$.
The bound depends only on $l$ and the fixed data. For all large
$p$ this excludes every prime divisor of $h$, proving the assertion.
\end{proof}

\subsection{The additional estimate at a fixed prime}\label{sec:r6_fixedprime}
\sectionopening{In this subsection, we state a variant of Hypothesis~\ref{hyp:progression} at one fixed prime and high powers (Hypothesis~\ref{hyp:fixedprime}) and show that it extends the conclusions of Theorem~\ref{th:progression} to every prime of $\mathcal P$ (Corollary~\ref{cor:fixedprime}).}

The bound on $\sum_{p\in T}\ell_p$ gives nothing at a small
prime, however high a power $A_{p,r}$ we consider. The following
additional hypothesis singles out one prime before letting the
exponent grow.

\begin{hyp}\label{hyp:fixedprime}
With $C$ as in Hypothesis~\ref{hyp:progression}, for every
$p\in\mathcal P$ and integer $b\ge C$ there exists an integer
$Q_*\ge2$ such that the following holds. Take $L=1$, $B=P\ge2$,
$H=\log B$, $b\ge C^2 n_0/H$, and the scales of
\eqref{eq:ladder} with this $Q_*$, including the intermediate
quietness and covering requirements, with $I\ge1$ and $n=n_I\ge Q_*$.
For $r\ge Q_*$ no progression
\[
      U=\{0,v,\ldots,(B-1)v\}\subset[-2^{n/2},2^{n/2}],\qquad |U|=B,
\]
separates $A_{p,r}$ at step $0$ for $H/b^8$ while
being concentrated for $(0,H/b^8)$ at $A_q$ for all but at most
$p^{r/2}$ primes $q\in\mathcal P$ with $q\le p^{2r}$.
\end{hyp}

\begin{cor}\label{cor:fixedprime}
Add Hypothesis~\ref{hyp:fixedprime} to the assumptions of
Theorem~\ref{th:progression}. Then the inverse roots at
\emph{every} prime of $\mathcal P$ are algebraic units.
If also Hypothesis~\ref{hyp:persist} holds at each embedding,
the inverse roots throughout $\mathcal P$ belong to a common
finite group of roots of unity.
\end{cor}
\begin{proof}
\proofstep{Finite places}
Only finitely many primes need the additional hypothesis. Fix one
such $p$. Choose $K_5,b$ as in Subsection~\ref{sec:r6_fixedmod}, then
$Q_*$ as in Hypothesis~\ref{hyp:fixedprime}, then $B\ge4$
so large that $H/b^8\ge1$ and $n_0=\lceil K_5 H\rceil\ge Q_*$.
The same construction with $n_i=2^i n_0$, $Q_i=n_i$,
$\delta_i=n_i^{-2}$ works for arbitrarily large $I$.

Let $x=A_{p,r}$, $r\ge Q_*$. Suppose the order of $x$ modulo
$D^{-1}\mathcal L$ is greater than $B^4$. As in \eqref{eq:order}
there is a rational-linear map integral on $D^{-1}\mathcal L$
and taking $x$ within $B^{-4}$ of $1/B$ modulo one.
Approximate it by multiplication by $v$ on $x$ and all $A_q$
with $q\le p^{2r}$, keeping this strict inequality and making
$\|v A_q\|_{\Z}<B^{-4}$ for $q\in O$ in this range.
Taking $I$ large puts the progression with difference $v$ in
the permitted interval. It separates $x$ at step $0$, and every
$q\in O$ gives only the rounded value zero. The exceptional count
is $O(p^{r/4})$ by sparsity, at most $p^{r/2}$ for all large
$r$. This contradicts Hypothesis~\ref{hyp:fixedprime}.
Consequently $D\operatorname{lcm}(1,\ldots,B^4) A_{p,r}$ is
integral for all sufficiently large $r$. The valuation argument
of Proposition~\ref{prop:scalar} on $r=mj$ now gives integrality
of the roots and their inverses at every finite place.

\proofstep{Archimedean places}
For the archimedean conclusion let $\sigma$ be an embedding of
$E$. Under persistence at all embeddings, Theorem~\ref{th:progression}
bounds $|\sigma A_q|$ by four for all large $q$.
The finitely many other first traces are bounded as well.
If a transformed root at $p$ has modulus greater than one,
\eqref{eq:multm} gives $|\sigma x|\to\infty$ along $r=mj$.
Use instead the rational-linear functional
$y\mapsto\Re(\sigma y/(B\sigma x))$. It sends $x$ to $1/B$,
and for all large $j$ sends every $A_q$ within $B^{-4}$ of
zero. Approximate it as above on the finite set of arguments. The same
contradiction now holds with no exceptions. Reciprocity gives
modulus one, and the finite-degree argument of
Proposition~\ref{prop:occasional} finishes the proof.
\end{proof}

Both conclusions concern the specified primes $\mathcal P$.
A prime outside that set, in particular a prime dividing the
level, need not satisfy either progression estimate.

\section{Detecting growth by one integer frequency}
\label{sec:phase}
\sectionopening{In this section, under Hypothesis~\ref{hyp:scalar} and the finite-place conclusion of Proposition~\ref{prop:occasional}, we show that the inverse roots have modulus one at the given real embedding (Lemma~\ref{lem:boundedactual}), and that a condition on the distances $\|s_ivA_q\|_{\Z}$ for one integer frequency $s_i$ at each height (Hypothesis~\ref{hyp:integerfreq}) puts all inverse roots in one finite group of roots of unity (Theorem~\ref{th:integerfreq}). In Subsection~\ref{sec:r6_lift} we deduce Hypothesis~\ref{hyp:integerfreq} from a condition on rational-linear maps (Hypothesis~\ref{hyp:additive}, Proposition~\ref{prop:liftphase}), motivated by the translation identity \eqref{eq:translate2} of a compact realization. These results are used in Section~\ref{sec:selector}.}

For the archimedean step we give another sufficient condition.
It uses the original real prime traces, even when the offending
embedding is complex. Only one integer frequency at each height
will be needed. We also show how a statement about translations
of a compact representation would supply this condition.

Throughout this section assume Hypothesis~\ref{hyp:scalar}
and the finite-place conclusion of Proposition~\ref{prop:occasional}.
These follow, for example, under the hypotheses of
Theorem~\ref{th:progression}. We may increase $p_0$ so that
for $p\in\mathcal P$, $p>p_0$, all the inverse roots are
algebraic units and all $A_{p,r}$ lie in $\mathcal O_E$.
In what follows the indices $p,q$ are restricted to this set.
A fixed initial deletion does not affect \eqref{eq:scalar} when
the height $j\ell_p$ of $A_{p,j}$ tends to infinity.

\begin{lem}\label{lem:boundedactual}
Under the standing assumptions of this section, at the given embedding of $E$ all the inverse roots in this set
have modulus one. In particular $|A_q|\le4$.
\end{lem}
\begin{proof}
Fix $p$. For large $r$ with $A_{p,r}\ne0$ take
$s=1/(B A_{p,r})$ in \eqref{eq:scalar}. The primes counted
there have $2|b_q|\ge |A_q|\ge B^{-3}|A_{p,r}|$.
Thus
\[
  \frac{|A_{p,r}|^2}{4CB^6}\le
           \sum_{r\ell_p-C\le\ell_q\le r\ell_p}|b_q|^2\mu(q).
\]
The right side is bounded by Proposition~\ref{prop:means},
enlarging the interval by one at its upper end.
Taking $r=mj$ in \eqref{eq:multm} excludes either root having
modulus greater than one, and the product has modulus one.
\end{proof}

Put
\[
 Z_{p,n}=A_{p,mn}/2=\alpha_p^{mn}+\alpha_p^{-mn}\in\mathcal O_E .
\]
Indeed the last sum is integral and the first expression is in $E$.
For $X_i\to\infty$ and positive integers $s_i$, write
\begin{equation}\label{eq:residueD}
 D(v,Y)=\limsup_{i\to\infty}
 X_i\max_{\ell_q\le X_i-Y}\|s_i v A_q\|_{\Z},
 \qquad v\in\mathcal O_E,\quad Y\in\R .
\end{equation}
This quantity can be infinite. The maximum over an empty set is zero.

\begin{hyp}\label{hyp:integerfreq}
Suppose $\log s_i=O(X_i)$ and
\begin{equation}\label{eq:phaseinput}
 0<D(1,0)<\infty,\qquad D(1,Y)\ll e^{-\delta Y}\quad(Y\ge0)
\end{equation}
for some $\delta>0$. Then for at least three distinct primes $p$
one has
\begin{equation}\label{eq:phasetest}
          \limsup_{n\to\infty}D(Z_{p,n},mn\ell_p)^{1/n}\ge1.
\end{equation}
\end{hyp}

Thus \eqref{eq:phasetest} allows a subexponential decrease in $n$.
The order is to fix $p,n$ before taking the upper limit over
the frequencies. For a variant using just one real statistic
at each cutoff, \eqref{eq:phasetest} is unchanged on replacing
$D$ there by
\[
 \left(\limsup_i X_i^2\max_{\ell_q\le X_i-Y}
               \big(1-\cos(2\pi s_i v A_q)\big)\right)^{1/2}.
\]
Indeed $8\|u\|_{\Z}^2\le1-\cos(2\pi u)\le2\pi^2\|u\|_{\Z}^2$.

\begin{thm}\label{th:integerfreq}
Under the standing assumptions of this section,
Hypothesis~\ref{hyp:integerfreq} implies that all the inverse
roots in the indicated set of primes lie in one finite group of
roots of unity. It is enough to consider frequencies with
\[
       \limsup_i\frac{\log s_i}{X_i}\le
       G:=\sum_{\sigma:E\hookrightarrow\C}
       \limsup_{q\to\infty}\frac{\log\max(1,|\sigma A_q|)}{\ell_q}
       \le 6([E:\Q]-1)\log B .
\]
Conversely, for such a finite group of roots the premise
\eqref{eq:phaseinput} is impossible.
\end{thm}

\begin{proof}
\proofstep{The peak sequence}
Write $\gamma_\rho$ for the summand defining $G$ at $\rho$.
The bound follows from Proposition~\ref{prop:scalar} and
Lemma~\ref{lem:boundedactual}. For every $p$ under consideration,
\begin{equation}\label{eq:localrate}
                         R_p(\rho)\le p^{\gamma_\rho}
\end{equation}
by applying the rational-linear variant of \eqref{eq:scalar} (first paragraph of the proof of Proposition~\ref{prop:scalar}) to
arbitrarily large powers $mj$ as in Proposition~\ref{prop:pure}.
If all $\gamma_\rho$ vanish we are done by the bounded-degree
argument of Proposition~\ref{prop:occasional}. Suppose then
that $\gamma=\gamma_\sigma>0$. As in \eqref{eq:peak}, choose
$q_i$ with $X_i=\ell_{q_i}\to\infty$,
$Y_i=|\sigma A_{q_i}|$, $\log Y_i/X_i\to\gamma$, and
\[
        |\sigma A_q|\le Y_i\exp(-(\gamma-1/i)(X_i-\ell_q))
                    \quad (\ell_q\le X_i).
\]

\proofstep{Choice of the frequency}
Let $\iota$ be the given real embedding. Use the following
weights $h_\rho>0$ for $\rho\ne\iota$, with conjugate embeddings
given equal weights. Put
\[
 h_\sigma=h_{\bar\sigma}=(X_iY_i)^{-1},\qquad
 h_\rho=\frac{1}{X_i^2\max(1,\max_{\ell_q\le X_i}|\rho A_q|)}
            \quad(\rho\notin\{\iota,\sigma,\bar\sigma\}).
\]
Take $h_\iota$ making $\prod_\rho h_\rho=1$. Then
$\log h_\iota\le(G+o(1))X_i$. This follows by bounding each
$\rho$ past a fixed threshold by $q^{\gamma_\rho+\epsilon}$,
then letting $\epsilon$ decrease to zero.

There exists a nonzero $u_i\in\mathcal O_E$ such that
$|\rho u_i|\asymp_E h_\rho$ at every embedding, uniformly in
the weights. Use a fixed rational basis of
algebraic integers. In the space of real embedding coordinates
and real and imaginary parts of one from each complex pair,
their integer span is a lattice of full rank by the independence
argument of Proposition~\ref{prop:smallmod}. A centered box of
half-lengths $C_E h_\rho$ in these coordinates, repeating a
complex weight twice, has volume $(2C_E)^{[E:\Q]}$.
Choose $C_E$ so this exceeds the volume of a fundamental
parallelepiped. Translating the pieces in lattice translates
of the parallelepiped back into it gives two distinct points
with the same residue, by volume. Their difference has the
required upper bounds. The lower bounds follow at once since
the product of the moduli is a nonzero absolute integer norm.

We may multiply $u_i$ by one of finitely many fixed nonzero
integers of $E$ to ensure
\begin{equation}\label{eq:avoidphase}
      X_i\left|\sum_{\rho\in\{\sigma,\bar\sigma\}}
                          \rho(u_i A_{q_i})\right|\gg1 .
\end{equation}
The sum is over distinct embeddings. For real $\sigma$ this
already holds. Otherwise choose $w\in\mathcal O_E$ with
$\sigma w$ nonreal, and use $1$ or $w$ since
$\max(|\Re z|,|\Re((\sigma w)z)|)\gg_w |z|$.
All the weight bounds are preserved up to fixed factors.
Take $s_i=\tr_{E/\Q}(u_i)$, changing the sign of $u_i$ if
necessary. This is a positive integer for large $i$ since the
identity coordinate grows and all others tend to zero. Also
$\limsup_i(\log s_i)/X_i\le G$.

\proofstep{The distances to the nearest integer}
For each fixed $v\in\mathcal O_E$, uniformly for $\ell_q\le X_i$,
\[
\begin{aligned}
 s_i v A_q-\tr_{E/\Q}(u_i v A_q)
   &=\sum_{\rho\ne\iota}\rho(u_i)\big(v A_q-\rho(v A_q)\big)\\
   &=-\sum_{\rho\in\{\sigma,\bar\sigma\}}
                         \rho(u_i v A_q)+o_v(X_i^{-1}).
\end{aligned}
\]
In fact $|A_q|\le4$ by Lemma~\ref{lem:boundedactual},
$X_i h_\sigma=1/Y_i\to0$, and for all the other nonidentity
embeddings $h_\rho\max(1,|\rho A_q|)\le X_i^{-2}$.
The field trace is an integer, and the right side tends
uniformly to zero, so its absolute value gives the distance
to the nearest integer. By \eqref{eq:avoidphase} the resulting
$D(1,0)$ is positive. The peak estimate gives, with one constant
independent of $v,Y$,
\[
                    D(v,Y)\ll |\sigma v|e^{-\gamma Y}\qquad (Y\ge0).
\]
In particular \eqref{eq:phaseinput} holds. For $v=Z_{p,n}$
we have $|\sigma v|\le2R_p(\sigma)^{mn}$. Therefore
\[
 D(Z_{p,n},mn\ell_p)\ll 2(R_p(\sigma)/p^\gamma)^{mn}.
\]
By \eqref{eq:phasetest} and \eqref{eq:localrate} the equality
$R_p(\sigma)=p^\gamma$ holds at three distinct primes.
Lemma~\ref{lem:three} makes $\gamma=a/b$ rational with $a,b\ge1$. For
a transformed root $\xi$ with $|\xi|=p^\gamma$, both $\xi$ and $\bar\xi$
are algebraic units by the standing assumption, so $(\xi\bar\xi)^b=p^{2a}$
would be a unit, which is absurd.

\proofstep{The converse}
Conversely a finite group of roots gives only finitely many
first traces. For any fixed $Y$ the maximum in \eqref{eq:residueD}
eventually includes a representative of each one. Hence
$D(1,Y)=D(1,0)$ for every $Y$, inconsistent with
\eqref{eq:phaseinput}.
\end{proof}

\subsection{Lifting small residues to additive maps}\label{sec:r6_lift}
\sectionopening{In this subsection, we derive the translation identity \eqref{eq:translate2} of a compact realization, state a condition on rational-linear maps $L_i:E\to\R$ (Hypothesis~\ref{hyp:additive}), and prove that it implies Hypothesis~\ref{hyp:integerfreq} (Proposition~\ref{prop:liftphase}); the key estimate is \eqref{eq:unwrap}. Hypothesis~\ref{hyp:additive} is deduced from two estimates on a compact group in Section~\ref{sec:selector}.}

The use of one integer frequency is related to translations
as follows. Suppose the system has a compact realization as
in Section~\ref{sec:purity}, with elements $x_p$ and doubled
trace $F$. For each $p,n$ one has the two-term identity
\begin{equation}\label{eq:translate2}
 F(x)=Z_{p,n} F(x x_p^{-mn})- F(x x_p^{-2mn}).
\end{equation}
Indeed both blocks of $(r\oplus\bar r)(x_p)^{mn}$ have
determinant one and trace $Z_{p,n}$. Apply their common
quadratic equation as in \eqref{eq:translate4}. The following
extra condition concerns values at primes, where the translation
in \eqref{eq:translate2} cannot be applied directly.

\begin{hyp}\label{hyp:additive}
Let $X_i\to\infty$ and let $L_i:E\to\R$ be rational-linear.
Suppose $|L_i(A_q)|$ is uniformly bounded on every fixed
interval $|\ell_q-X_i|\le W$, with a bound depending on $W$.
Suppose also that for some $W,c>0$,
\[
     \limsup_i \sum_{|\ell_q-X_i|\le W,\ |L_i(A_q)|>c}\mu(q)>0 .
\]
For at least three distinct primes $p$ there exist $B'>0$
and $\eta>0$ such that for arbitrarily large integers $n$
one of
\[
 (v,Y)=(Z_{p,n},mn\ell_p),\qquad (v,Y)=(1,2mn\ell_p)
\]
satisfies
\begin{equation}\label{eq:additivemass}
 \limsup_i\sum_{|\ell_q-X_i+Y|\le B',\ |L_i(v A_q)|>\eta}\mu(q)>0.
\end{equation}
\end{hyp}

\begin{prop}\label{prop:liftphase}
Under the standing assumptions of this section, Hypothesis~\ref{hyp:additive} implies
Hypothesis~\ref{hyp:integerfreq}. For this implication it suffices
to consider rational-linear maps $L_i$ tending pointwise to zero.
\end{prop}
\begin{proof}
\proofstep{The maps $L_i$}
Take sequences in \eqref{eq:phaseinput}. Let $\mathcal V$
be the set of $v$ for which $D(v,Y)<\infty$ for some $Y$.
The additive subgroup $\mathcal M\subset\mathcal O_E$ generated
by all $v A_q$, $v\in\mathcal V$, has an integer basis
$w_1,\ldots,w_d$. Indeed $\mathcal O_E$ is contained in the
trace dual of the lattice of any rational basis of algebraic
integers. That dual is free of finite rank since the trace
pairing is nondegenerate (pair a nonzero element with its
inverse). Now apply the subgroup argument of
Proposition~\ref{prop:scalar}. Define
\[
 L_i(w_j)=X_i\left(s_iw_j-\lfloor s_iw_j+1/2\rfloor\right),
\]
and extend rational-linearly to $E$ by taking zero on a fixed
complement. Each $w_j$ is a fixed integer combination of the
products $vA_q$, $v\in\mathcal V$. For each fixed $v\in\mathcal V$ and $q$ the
distance $\|s_i v A_q\|_{\Z}$ is $O_{v,q}(1/X_i)$.
Consequently $L_i$ is pointwise bounded and
\[
    L_i(v A_q)\equiv X_i s_i v A_q\bmod X_i\Z
                    \quad(v\in\mathcal V).
\]

\proofstep{The estimate \eqref{eq:unwrap}}
For each fixed $v,Y$ with $D(v,Y)<\infty$ we claim
\begin{equation}\label{eq:unwrap}
 \limsup_i\max_{\ell_q\le X_i-Y+W}|L_i(v A_q)|
       \le B^{3\lceil2W\rceil}D(v,Y)\qquad(W\ge0).
\end{equation}
In particular one needs to exclude a nonzero multiple of $X_i$
in the congruence. Use the rational-linear variant of
\eqref{eq:scalar} with argument $L_i(v\,\cdot\,)$ divided by
$B L_i(v A_q)$ whenever the denominator is nonzero.
For all sufficiently large $q$, uniformly in $i$, we obtain
\[
 |L_i(v A_q)|\le B^3\max_{\ell_h\le\ell_q-1/2}|L_i(v A_h)|.
\]
In fact a set of predecessors of weight at least $1/C$ achieves
the corresponding lower bound in $[\ell_q-C,\ell_q-1/2]$.
Let $K$ bound the finitely many initial values for this $v$ and
exceed $D(v,Y)+1$. Induct on $q$ up to $\ell_q\le X_i-Y$.
For large $i$ each next absolute value is at most
$B^3K<X_i/2$. It therefore equals $X_i\|s_i v A_q\|_{\Z}$
and so is at most $K$. The initial values also equal the
absolute nearest residues for large $i$. This proves equality
in \eqref{eq:unwrap} for $W=0$. Applying the predecessor
inequality in successive intervals of length $1/2$ gives the
rest, since all initial primes are now below the cutoff.

\proofstep{The initial mass condition}
For $v=1$ the bounds just proved apply on each fixed interval.
Since $D(1,Y)\to0$, choose $Y_0>0$ so that
$D(1,Y_0)<D(1,0)/4$. On a subsequence a maximum exceeding
$D(1,0)/2$ occurs in $X_i-Y_0<\ell_q\le X_i$.
The positive predecessor weight above gives the initial
mass hypothesis for $L_i$, with width $Y_0+C$ and any
$0<c<B^{-3}D(1,0)/2$.

\proofstep{Maps tending to zero}
Pass to a further subsequence on which the finitely many
basis values of $L_i$ converge. Their limiting map $L$ is zero
at every fixed $A_q$, by \eqref{eq:unwrap} with $v=1$ and
arbitrarily large $Y$. For any $v,Y$ with finite $D(v,Y)$,
\eqref{eq:unwrap} at $W=0$ also gives
$|L(v A_q)|\le D(v,Y)$ at \emph{every} $q$.
Consequently $L_i-L$ tends pointwise to zero, retains the
initial mass, and obeys \eqref{eq:unwrap} with an extra factor
two on the right, keeping the original upper limits $D$.

\proofstep{Conclusion}
Apply Hypothesis~\ref{hyp:additive} to $L_i-L$.
For a prime $p$ supplied by it the second pair cannot work
for large $n$ since $D(1,2mn\ell_p)\to0$.
For the first pair we have either $D(Z_{p,n},mn\ell_p)=\infty$
or, by \eqref{eq:unwrap},
\[
       D(Z_{p,n},mn\ell_p)\ge\frac{\eta}{2B^{3\lceil2B'\rceil}} .
\]
This holds for arbitrarily large $n$ and yields
\eqref{eq:phasetest}.
\end{proof}

\section{Two estimates on a compact group which imply the integer frequency condition}
\label{sec:selector}
\sectionopening{In this section, for a compact realization with equidistributed conjugacy classes (Lemma~\ref{lem:r6_equidist}), we state two estimates: a finite-dimensionality condition for the possible limit functions of an array (Hypothesis~\ref{hyp:rank}), and a comparison of displacements of integer vectors in metric spaces (Hypothesis~\ref{hyp:metric}). Subsection~\ref{sec:r6_limits} shows that Hypothesis~\ref{hyp:rank} gives a continuous limit $\Phi$ of the array (Proposition~\ref{prop:extract}), using the simultaneous approximation of Lemma~\ref{lem:r6_attainall}. Subsection~\ref{sec:r6_displace} proves that the two hypotheses imply Hypothesis~\ref{hyp:additive}, hence that the inverse roots lie in a finite group of roots of unity (Theorem~\ref{th:distance}). Both hypotheses are studied further in Sections~\ref{sec:ranktest} and~\ref{sec:separation}, and Theorem~\ref{th:distance} is used in Section~\ref{sec:projatom}.}

We next separate two issues in passing from the representation
identity \eqref{eq:translate2} to a statement about primes.
One concerns compactness of a family of functions in moving
intervals. The other concerns the effect of translating one such
interval by powers of a fixed prime. We formulate the required
estimates independently of the unknown embeddings and of the
vectors of growing traces. Neither estimate is established here
for general Maass systems.

Assume the setting of Section~\ref{sec:phase}. Suppose $K$ is a compact
metric group with a bi-invariant Borel probability measure $dh$,
$x_q\in K$, and $r:K\to{\rm U}(2)$ is a continuous representation
giving the compact realization. In particular
$F(x)=2\Re\tr r(x)$ is real and $A_q=F(x_q)$. Write
\[
 Z=K\times\R,\qquad dz=dh\,dt,\qquad
 z_{i,q,h}=(h x_q h^{-1},\ell_q-X_i).
\]
Assume that the weighted means of every continuous class
function on $K$ tend on intervals of fixed logarithmic length
to that length times its integral, as in Proposition~\ref{prop:counter}.
For $X_i\to\infty$ define the positive measures
\[
  \int f\,d\mu_i=\sum_q\mu(q)\int_K f(z_{i,q,h})\,dh .
\]

\begin{lem}\label{lem:r6_equidist}
Under these assumptions $\int f\,d\mu_i\to\int f\,dz$ for every
continuous compactly supported $f$ on $Z$, and for every indicator
$f$ of a bounded Borel set with null boundary. Every nonempty open
subset of $Z$ has positive volume.
\end{lem}
\begin{proof}
For continuous $f$ approximate uniformly by step functions
in the second variable on a fixed bounded interval. Conjugacy
averaging a continuous function on $K$ gives a continuous class
function of the same integral, and the interval masses are
bounded. The same convergence holds for indicators of bounded
Borel sets with null boundary, by continuous approximation
using the distance to the closure and to the complement.
Every nonempty open set has positive volume since finitely
many translates of any nonempty open set in $K$ cover $K$.
\end{proof}

\subsection{Which limits have to be controlled?}\label{sec:r6_limits}
\sectionopening{In this subsection, we consider arrays $y_i(q)$ with the approximation property \eqref{eq:attainable}, which holds for the arrays of Hypothesis~\ref{hyp:additive} by Lemma~\ref{lem:r6_attainall}, define their possible functions by \eqref{eq:possibletest}, and prove that under Hypothesis~\ref{hyp:rank} a subsequence converges locally in measure, in the sense of \eqref{eq:lawlimit}, to a continuous function $\Phi$ on $Z$ (Proposition~\ref{prop:extract}). Lemma~\ref{lem:r6_attainall} and Proposition~\ref{prop:extract} are used in the proof of Theorem~\ref{th:distance}.}

Consider real numbers $y_i(q)$ bounded uniformly on
$|\ell_q-X_i|\le W$ for every fixed $W$. We use only arrays
with the following approximation property. For each $t\in\R$
there exist real $s_i$ with $|s_i|\le e^{O_t(X_i)}$ such that
for each fixed $W$,
\begin{equation}\label{eq:attainable}
 \max_{|\ell_q-X_i|\le W}\|s_i A_q-t y_i(q)\|_{\Z}\longrightarrow0 .
\end{equation}
The following stronger simultaneous assertion is useful below.

\begin{lem}\label{lem:r6_attainall}
Given any rational-linear maps $L_i:E\to\R$, one sequence $s_i$
of size $e^{O(X_i)}$ satisfies
\begin{equation}\label{eq:attainall}
 \max_{|\ell_q-X_i|\le W}\|s_i v A_q-L_i(v A_q)\|_{\Z}
       \longrightarrow0
       \qquad(v\in\mathcal O_E,\ W>0\ \text{fixed}).
\end{equation}
In particular every array $y_i(q)=L_i(A_q)$ of
Hypothesis~\ref{hyp:additive} has the property \eqref{eq:attainable}.
\end{lem}
\begin{proof}
Choose an integral basis $w_j$ of $\mathcal O_E$,
which exists by the trace-dual argument above. At all embeddings
the $A_q$ have polynomial growth by Proposition~\ref{prop:scalar}.
By inverting the embedding matrix the coordinates of $v A_q$
are integers of absolute value $O_{v,W}(e^{aX_i})$ for a
single $a>0$. Apply Lemma~\ref{lem:fastbox} with $D=1$ to
approximate $L_i(w_j)$ modulo one by $s_i w_j$ within
$e^{-(a+1)X_i}$. This proves \eqref{eq:attainall}, and applying
it to $t L_i$ proves \eqref{eq:attainable}.
\end{proof}

Call a measurable, locally bounded real function $\phi$ on $Z$
\emph{possible} for an array along a subsequence if it has the
following property. Use any nonnegative continuous compactly
supported $\kappa$ with $\int\kappa\,dz=1$. For each $\epsilon>0$
there is $\eta>0$ such that for every continuous
$H:Z\times\R\to[0,1]$ with Lipschitz constant at most one in
the last variable,
\begin{equation}\label{eq:possibletest}
\begin{split}
 \liminf_i\sum_q\mu(q)\int_K\kappa(z_{i,q,h})
              H(z_{i,q,h},y_i(q))\,dh\le\eta\\
 \Longrightarrow\qquad
 \int_Z\kappa(z)H(z,\phi(z))\,dz\le\epsilon .
\end{split}
\end{equation}
Here and only here the lower limit is taken along that subsequence.
The parameter $\eta$ may depend on $\phi,\kappa,\epsilon$ and
the subsequence, and must work for all $H$.

\begin{hyp}\label{hyp:rank}
For each array satisfying the boundedness and
\eqref{eq:attainable}, the real span of all right translates
of its possible functions along all subsequences has finite
dimension modulo equality almost everywhere.
\end{hyp}

\begin{prop}\label{prop:extract}
Under Hypothesis~\ref{hyp:rank}, there is a subsequence and
a continuous $\Phi:Z\to\R$ such that for every fixed $W,\epsilon>0$,
\begin{equation}\label{eq:lawlimit}
 \sum_{|\ell_q-X_i|\le W}\mu(q)\int_K
   \mathbf1_{\{|y_i(q)-\Phi(z_{i,q,h})|>\epsilon\}}\,dh
       \longrightarrow0
\end{equation}
on the subsequence. If the interval of the initial mass condition
of Hypothesis~\ref{hyp:additive} for $y_i$ has positive lower
limiting mass, then $\Phi\ne0$.
\end{prop}
\begin{proof}
\proofstep{Partitions and limit densities}
We give a construction with finite partitions so that no
regularity of a conditional distribution is required.
Partition $Z$ into strips $K\times[j,j+1)$, $j\in\Z$, and
refine on each strip by nested finite Borel partitions of
diameters tending to zero, with null boundaries. For example,
at each scale use a finite cover of the closed strip by small
balls and take successive differences and common refinements.
Radii with null boundary are available since disjoint spheres
in a bounded set can have positive measure for only countably
many radii.

Also partition the real value axis into half-open dyadic intervals
$J$ of lengths $1,1/2,1/4,\ldots$. For each $J$ let
$\mu_{i,J}$ be defined by restricting the sum in $\mu_i$ to
$y_i(q)\in J$. Pass to a single subsequence along which for
every set $D$ of the partitions at every level and every $J$, the limits
$m_J(D)=\lim_i\mu_{i,J}(D)$ exist. There are only countably
many choices and the masses on each strip are bounded.
For $|D|=\int_D dz$ we have $0\le m_J(D)\le |D|$.

On a fixed strip let $h_{J,k}$ be constant
$m_J(D)/|D|$ on each set $D$ of positive volume of the partition
of level $k$, and zero on the null sets. Refinement preserves the
integrals over the sets of coarser levels. For $l\ge k$ this gives
\[
  \|h_{J,l}-h_{J,k}\|_2^2
         =\|h_{J,l}\|_2^2-\|h_{J,k}\|_2^2.
\]
The squared norms are bounded by one. Thus there is an
$L^2$ limit $h_J$ with values in $[0,1]$ almost everywhere.
For a direct justification take a subsequence whose successive
$L^2$ distances are summable. Their $L^1$ distances are also
summable, so the pointwise limit exists almost everywhere,
and bounded convergence and the Cauchy estimate give the
full $L^2$ convergence.

Doing this on all strips gives
\[
                 \lim_i\int f\,d\mu_{i,J}=\int f h_J\,dz
\]
for every continuous compactly supported $f$, first on the sets of
the partitions by construction and then by uniform continuity there.
The $h_J$ add under dyadic refinement, and sum to one at
each fixed resolution. Indeed only finitely many intervals
at a given resolution can occur on a fixed strip by boundedness,
so both assertions hold already for $h_{J,k}$ outside null
sets of the partitions. Take a common exceptional null set for
these properties.

\proofstep{Possible functions}
At each other $z$ choose a unit interval with $h_J(z)>0$,
then successively one of its two dyadic halves $J'$ with
$h_{J'}(z)>0$. The nested
closures determine a real number. The two extreme choices
$\phi_-(z),\phi_+(z)$, always choosing the leftmost or the
rightmost available interval, are measurable limits of simple
functions on each strip and are locally bounded. Set them to
zero on the null set. Either choice, or a measurable selection
between these two choices taking only their values, satisfies
\eqref{eq:possibletest}. Indeed take a fixed resolution
$\lambda<\epsilon/4$ and write $J(z)$ for the chosen interval
of length $\lambda$. Choose $\tau>0$ so that the $\kappa\,dz$
mass where $h_{J(z)}(z)<\tau$ is at most $\epsilon/4$, possible
by positivity almost everywhere. With $c_J$ the center of $J$,
put
\[
             H_J(z)=\max(0,H(z,c_J)-\lambda/2).
\]
Then $H_J(z)\le H(z,u)$ on $J$ and
$H(z,\phi(z))\le H_{J(z)}(z)+\lambda$. Thus
\[
 \int\kappa(z)H(z,\phi(z))\,dz
 \le\epsilon/4+\lambda+\tau^{-1}\sum_{|J|=\lambda}
                                  \int\kappa H_J h_J\,dz .
\]
The sum is bounded by the lower limit in
\eqref{eq:possibletest} since it is the limit for the lower
approximants. Take $\eta=\tau\epsilon/4$.

\proofstep{Uniqueness of the possible function}
If $\phi_+>\phi_-$ on a set of positive volume, split a
bounded part of positive volume into arbitrarily many
positive-volume disjoint sets. This is possible by slicing
at different heights since the second coordinate has Lebesgue
measure. Switching from $\phi_-$ to $\phi_+$ on any one of the
pieces gives another possible function. Their differences from
$\phi_-$ are independent by disjoint supports. This contradicts
Hypothesis~\ref{hyp:rank}. Write $\phi$ for the common value.
Every interval $J$ of positive $h_J(z)$ has $\phi(z)$ in its
closure almost everywhere, since its descendants give a
choice between the two extremes.

\proofstep{A continuous representative}
Let $V$ be its finite-dimensional space of right translates
and their real linear combinations modulo null sets.
There exist continuous compactly supported $f_1,\ldots,f_d$
for which $u\mapsto(\int f_j u\,dz)_j$ is an isomorphism from
$V$ onto $\R^d$. Indeed these pairings separate $V$.
On a compact strip, Borel sets can be approximated from inside
by closed sets and outside by open sets to any given volume
error. This holds for closed sets by shrinking neighborhoods,
is preserved under complement and finite union, and passes to
countable unions by first taking an inner finite union and
using summable outer errors. Consequently one can approximate
an indicator of a bounded Borel set in $L^1$ by continuous
compactly supported functions taking values in $[0,1]$, using
distances to the closed inner set and the complement of the
open outer set in a slightly larger strip. Pairing with such
approximations of the indicators of the sets where a function is
positive or negative separates locally bounded functions
modulo equality almost everywhere.

For $g\in Z$ the coordinates of the translate $u(\,\cdot\,g)$
are continuous in $g$, since $\int f_j(xg^{-1})u(x)\,dx$
is continuous by compact support and local boundedness.
Let $\theta$ be nonnegative continuous of integral one supported
in a small compact neighborhood of the identity. The average
$\int\theta(g)\phi(xg)\,dg$ is continuous in $x$ by substitution
$y=xg$. Its class lies in $V$. Indeed expand every translate in
a fixed basis using the continuous coordinates above, then
integrate. Equality almost everywhere follows by Fubini on
bounded strips. As the support shrinks, the coordinates tend
to those of $\phi$. Continuous representatives in $V$ form
a subspace, necessarily closed in these coordinates. Hence
$\phi$ has a continuous representative $\Phi$.

\proofstep{Convergence in measure}
Finally, for any nonnegative continuous compactly supported
$\kappa$ consider the joint values with
$H(z,u)=\min(1,|u-\Phi(z)|)$. At resolution $\lambda$ replace
$u$ in $J$ by $c_J$, with an error at most $\lambda\int\kappa\,d\mu_i$.
The limit of the resulting sum is
$\sum_J\int\kappa H(z,c_J)h_J(z)\,dz$, at most
$\lambda\int\kappa\,dz$ by the closure property.
Let $\lambda\to0$ and use $\kappa$ equal to one on the requested
interval to prove \eqref{eq:lawlimit}. The initial mass condition
then precludes $\Phi=0$.
\end{proof}

\subsection{Comparing displacements of integer vectors}\label{sec:r6_displace}
\sectionopening{In this subsection, we introduce the finite-dimensional space $\mathcal W$ of right translates of $F$ with coordinate vectors $w(g)$, state the displacement estimate Hypothesis~\ref{hyp:metric}, and prove that Hypotheses~\ref{hyp:rank} and~\ref{hyp:metric} imply Hypothesis~\ref{hyp:additive}, and hence the finite group of roots of unity (Theorem~\ref{th:distance}).}

We give a separate geometric estimate sufficient for the change
of interval. It involves the same vector space at all scales.
Write $R_gF(x)=F(xg)$ for $g\in K$ and let $\mathcal W$ be the
real span of these functions. It has finite dimension $d$
since $\Re\tr(r(x)r(g))$ is a linear combination of the real
and imaginary parts of the four entries of $r(x)$. Fix a
basis, write $w(g)\in\R^d$ for the coordinate vector of $R_g F$
and use the maximum norm on $\R^d$. This vector depends
continuously on $g$. Indeed one can recover the coordinates
from evaluations at a fixed choice of $d$ points, since point
evaluations separate the space.

We need the following properties of the distances. In
particular they will be required for \emph{arbitrary} sequences
of real frequencies in the stated size range, without assuming
that they arise from a field embedding.

\begin{hyp}\label{hyp:metric}
There exists $0<\rho<1/4$ with the following property. Let
$U\subset Z$ be nonempty open with compact closure, and let
$X_i\to\infty$. There exist $0<a<1/2$ and $W>0$ such that for
at least three distinct $p$ there are $\epsilon,\delta>0$
and the data below. All these constants are fixed before
choosing any positive power of $p$.

For each $i$ use a metric space with an isometric action $T_i$
of $\Z^d$, numbers $H_i\to\infty$, elements $h_i\in K$ and
$g_i$ conjugate to $x_p$, and points $P_{i,k}$ for $k\ge0$.
These objects except $H_i$ may depend measurably on an auxiliary
probability variable. Write $d_i$ for the distance and
$\mathbb E_i$ for integration in that variable. The following
estimates are required.
\begin{enumerate}
\item For each fixed $k\ge0$,
$\mathbb E_i d_i(P_{i,0},P_{i,k})\to0$.
\item For $|s_i|\le e^{O(X_i)}$, $v\in\mathcal O_E$ fixed,
and $k\ge0$ fixed, use any measurable $m_i\in\Z^d$ with
\[
       \|m_i-H_i s_i v w(h_i g_i^{-k})\|_\infty\le 2 .
\]
Write $D_i(k,m_i)=d_i(P_{i,k},T_i(m_i)P_{i,k})$.
If
\begin{equation}\label{eq:silentcost}
 \sum_{\substack{|\ell_q-X_i+k\ell_p|\le W\\
                  \|s_i v A_q\|_{\Z}>\delta}}\mu(q)\to0,
\end{equation}
then $\limsup_i\mathbb E_i D_i(k,m_i)\le\epsilon$.
\item With $k=0$, $v=1$ and the same rounding allowance, if
\begin{equation}\label{eq:audiblecost}
 \sum_q\mu(q)\int_K\mathbf1_U(z_{i,q,h})
         \mathbf1_{\{\|s_i A_q-a\|_{\Z}>\rho a\}}\,dh\to0 ,
\end{equation}
then $\liminf_i\mathbb E_i D_i(0,m_i)\ge3\epsilon$.
\end{enumerate}
\end{hyp}

The point of the rounding allowance is that two translations
can be rounded separately and their integer vectors then
subtracted \emph{exactly}. The first estimate allows comparison
of their displacements at a common point, also when the vectors
grow rapidly. If a construction yields pseudometrics one may
identify points at distance zero. If it yields a product of
several integer lattices with the same vector multiplied in
the factors by fixed integers, restrict the action to this
diagonal homomorphism, provided the rounding tolerance in
each factor includes twice the corresponding absolute multiplier.

\begin{thm}\label{th:distance}
Under the standing assumptions of this section, including the
compact realization and the stated limiting law of the elements $x_q$,
Hypotheses~\ref{hyp:rank} and~\ref{hyp:metric} imply
Hypothesis~\ref{hyp:additive}. In particular the inverse roots
at the indicated primes belong to a common finite group of
roots of unity.
\end{thm}
\begin{proof}
\proofstep{The frequencies $s_i$}
Pass to a subsequence on which the initial mass condition of
Hypothesis~\ref{hyp:additive} holds with positive lower limit.
Apply Proposition~\ref{prop:extract} to $y_i(q)=L_i(A_q)$ on
this sequence. Along the resulting subsequence let $\Phi$ be
the nonzero continuous function supplied there.
Choose $z_0$ with $b=\Phi(z_0)\ne0$ and a relatively compact
open neighborhood $U$ on which $|\Phi(z)-b|\le\rho |b|/4$.
Invoke Hypothesis~\ref{hyp:metric}. Apply \eqref{eq:attainall}
to the maps $(a/b)L_i$ on this subsequence, obtaining a
single sequence $s_i$. For $z_{i,q,h}\in U$,
\[
 \|s_i A_q-a\|_{\Z}
 \le o(1)+(a/|b|)|L_i(A_q)-\Phi(z_{i,q,h})|+\rho a/4
\]
uniformly as $i\to\infty$. Thus \eqref{eq:lawlimit} gives
\eqref{eq:audiblecost}.

\proofstep{If neither alternative holds}
For each $p$ supplied by the estimate put
$\eta=\delta |b|/(2a)$. Fix any $n\ge1$ and write $k=mn$.
If neither choice in \eqref{eq:additivemass} holds for
$B'=W$ and this $\eta$, their nonnegative sums tend to zero,
also on our subsequence. For $(j,v)=(k,Z_{p,n}),(2k,1)$
this implies \eqref{eq:silentcost} at index $j$, since
\[
 \|s_i v A_q\|_{\Z}\le(a/|b|)\,|L_i(v A_q)|+o_{p,n}(1)
\]
on the corresponding fixed intervals by \eqref{eq:attainall}.
We may use $v=Z_{p,n}$ because the power traces divided by two
are integral at these particular exponents.

\proofstep{The contradiction}
By \eqref{eq:translate2}, valid also at any conjugate of $x_p$,
\[
 w(h_i)=Z_{p,n} w(h_i g_i^{-k})-w(h_i g_i^{-2k}).
\]
Round the two terms on the right after multiplication by
$H_i s_i$ to nearest integer vectors $u_i,u_i'$.
Their difference approximates $H_i s_i w(h_i)$ to within one.
For any integer vector $m'$ and any two points $P,Q$, the
displacements under $T_i(m')$ differ by at most $2d_i(P,Q)$
by the triangle inequality and isometry. At one point the
displacement is subadditive in $m'$ and unchanged under negation.
Consequently
\[
\begin{split}
 D_i(0,u_i-u_i')\le{}&D_i(k,u_i)+D_i(2k,u_i')\\
          &+2d_i(P_{i,0},P_{i,k})+2d_i(P_{i,0},P_{i,2k}).
\end{split}
\]
Taking expectations and limits gives $3\epsilon\le2\epsilon$,
a contradiction. Thus at least one pair works for every $n$,
with $W,\eta$ independent of $n$. This proves
Hypothesis~\ref{hyp:additive}. Proposition~\ref{prop:liftphase}
and Theorem~\ref{th:integerfreq} give the last assertion.
\end{proof}

The two estimates make different demands. A finite-dimensional
space of translates of $F$ is automatic. Finite dimension for
the possible functions in Hypothesis~\ref{hyp:rank} is an
additional assertion about high frequencies. A metric on the
compact group itself also supplies no reason for the two
displacement inequalities of Hypothesis~\ref{hyp:metric}
to hold at translated heights.

\section{At most eight traces per character value}\label{sec:eight}
\sectionopening{In this section, we prove that if the values $A_{g_v}(b_v)$ of polynomials $A_g$ of degree at most eight, indexed by a character value $g_v$, are small in the mean \eqref{eq:smallpoly}, then all local parameters have finite image and all standard inverse roots are roots of unity of bounded order (Theorem~\ref{th:eight}). For primitive forms this gives Corollary~\ref{cor:eight}, and with the classification of Kim and Shahidi it settles every form whose normalized fourth symmetric power is not cuspidal (Theorem~\ref{th:polyhedral}, Subsection~\ref{sec:polyhedral}).\par
In Subsection~\ref{sec:sicosa} we state what a conditional theorem of Ramakrishnan gives for cuspidal fourth power (Proposition~\ref{prop:sicosa}). Theorem~\ref{th:polyhedral} is Theorem~C of the introduction and is used in Subsection~\ref{ssec:main12}, Section~\ref{sec:cubic} and Section~\ref{sec:towermom}; Theorem~\ref{th:eight} and Corollary~\ref{cor:eight} are used again in Section~\ref{sec:nine} and Section~\ref{sec:cubic}.}

A finite set of possible traces need not come with any description of
the primes giving each trace. If the set is small enough, no such
description is needed. The distinction between the trace and the
absolute value is important here: four absolute values suffice.

\begin{thm}\label{th:eight}
Let $F$ be a number field and $\pi$ a unitary cuspidal representation
of $\GL_2(\A_F)$ with finite-order central character $\omega$.
At unramified finite places write $q_v=\Nm v$ and let $b_v$ be the
sum of the two standard inverse roots, of product $\omega_v(\varpi_v)$.
Let $\xi$ be a finite tuple of finite-order idele class characters,
including $\omega$, and write $C$ for its finite image. At a place
unramified for the tuple put $g_v=\xi_v(\varpi_v)$.

For each $g\in C$ choose a polynomial $A_g\in\C[X]$
of degree at most eight, with $A_1$ nonzero. We allow $A_g=0$
for $g\ne1$. Suppose $b_v$ is bounded and
\begin{equation}\label{eq:smallpoly}
 \liminf_{u\downarrow0}
  \frac{\sum_v |A_{g_v}(b_v)|q_v^{-1/2-u}}{\log(1/u)}=0 ,
\end{equation}
where both conditions omit any fixed finite set containing the
ramified places. Then at every finite place the local parameter of
$\pi$ has zero monodromy and finite image. At every place where
its underlying Weil representation is a sum of two characters
$\mu,\lambda$ we have, with local class field notation,
\begin{equation}\label{eq:alla}
 A_{\xi_v(y)}\big(\mu(y)+\lambda(y)\big)=0
                    \qquad (y\in F_v^\times).
\end{equation}
If $m$ is the exponent of $C$ and $d=\deg A_1$, all nonzero
standard inverse roots at all finite places have orders dividing
\[
             m\,\operatorname{lcm}(1,2,\ldots,2d-1).
\]
In particular $A_1(2)=0$ and $d\ge1$.

One may replace zero in \eqref{eq:smallpoly} by a finite upper
bound on the lower limit if each coefficient, as a function of $g$,
is a rational linear combination of characters of $C$.
\end{thm}

\begin{cor}\label{cor:eight}
For a primitive $h$ of level $M$ as in Section~\ref{sec:old}, suppose that
outside finitely many good primes, for each fixed value of $\psi(p)$
there are at most eight possible complex values of $b_p$, or at most
four possible values of $|b_p|$. In fact it suffices to have
this restriction only for $\psi(p)=1$, assuming bounded traces
at the other primes. Then the Hecke eigenvalues on the span of
the degeneracy images of $h$, at every multiple of $M$, lie in
$\Z[\zeta_{m\operatorname{lcm}(1,\ldots,15)}]$ with
$m=\operatorname{ord}(\psi)$. In particular a prime $p\parallel M$
with descending character is impossible, and $b_p$ at a prime of
full character conductor is a root of unity.

The same conclusion holds with $o(\sqrt x/\log x)$ exceptions up
to $x$ if the omitted traces are uniformly bounded. For example, the
condition
\[
                      |b_p|^2\in\{0,1,2,4\}
\]
allows $O(\sqrt x/\log x)$ such exceptions.
\end{cor}

We first give the analytic argument. The number eight comes from
taking pairs of symmetric powers through the fourth. Taking a
logarithmic derivative permits completely arbitrary coefficients in
the polynomials. In particular an algebraic relation over a specified
number field is not part of the first hypothesis.

\subsection{Products and local parameters}\label{sec:r7_products}
\sectionopening{In this subsection, we fix the conventions on symmetric powers, Weil--Deligne representations and Rankin--Selberg functions used in the proof of Theorem~\ref{th:eight}, express $(\tr V)^n$, $n\le8$, through the products \eqref{eq:twosym} (Lemma~\ref{lem:r7_twosym}), and define the combination $D_\eta$ with its local identities \eqref{eq:eightlog} and \eqref{eq:weilpoly}. These conventions are used again in Section~\ref{sec:nine} and in Proposition~\ref{prop:sicosa}.}

We use the following conventions and results.

\begin{enumerate}
\item For $0\le i\le4$, $\Pi_i=\operatorname{Sym}^i\pi$ is a sum in
the sense of isobaric induction of unitary cuspidal representations
of general linear groups. Here $\Pi_0$ is the trivial character and
$\Pi_1=\pi$. At every finite place its parameter is the symmetric
power of the parameter of $\pi_v$. We use Gelbart--Jacquet \cite{GelJac},
Kim--Shahidi and Kim in the formulation of
\cite[\S1, pp.~177--178, \S\S2.1--3.3, pp.~179--181]{KS}.
Their convention uses the local correspondence at every place
and $A^i(\pi)=\Pi_i\otimes\omega^{-1}$. In particular we undo
this twist. Their \S2.1 and \S3.1 give the induced decompositions
in the monomial case, Theorem~2.2.2 and \S3.2 the nonmonomial
case with reducible isobaric cube, and p.~178 the assertion on
unitary induction when the cube is cuspidal. In the monomial case
the inducing character is unitary since its restriction to base
ideles has unitary modulus and the modulus of an idele class
character is a real power of the norm. In the nonmonomial case the
self-twists have finite order by comparing central characters.
For the cube see also \cite[Thm.~B and Thm.~6.1]{KS3}.
For the fourth power see \cite[Thm.~B, p.~140, \S\S7.1--7.3 and
Thm.~7.3.2, pp.~167--169]{Kim}. There $\operatorname{Sym}^4(\pi)$ is
obtained from the exterior square of the cube through
$\wedge^2\operatorname{Sym}^3=(\operatorname{Sym}^4\otimes\det)\oplus\det^3$,
and the cube is compatible with the local correspondence at every
place by \cite[Thm.~B]{KS3}. The exterior square transfer of a
cuspidal representation of $\GL_4$ is compatible with the local
correspondence at every finite place, including those over two and
three, by \cite{Henniart}. When $\operatorname{Sym}^3\pi$ is cuspidal
this applies to it, hence $\operatorname{Sym}^4(\pi)$ is compatible at
every finite place. When
$\operatorname{Sym}^3\pi$ is not cuspidal, $\pi$ is dihedral or
tetrahedral, and the explicit decompositions of
\cite[\S\S2.1, 3.1--3.2 and Thm.~2.2.2]{KS} express
$\operatorname{Sym}^4(\pi)$ through idele class characters, automorphic
induction and Gelbart--Jacquet lifts, each compatible with the local
correspondence at every place.

\item For a finite place use geometric Frobenius $\Phi$ corresponding
to a uniformizer under the local Artin map. Write $(V,N)$ for
a Frobenius-semisimple Weil--Deligne representation, suppressing
the symbol for its action. Thus $\Phi N\Phi^{-1}=q_v^{-1}N$.
The polynomial in $q_v^{-s}$ for $L(s,V)$ uses the action of
$\Phi$ on $(\ker N)^{I_v}$, where $I_v$ is inertia. For a pair
one uses the tensor product, with the sum of the two monodromy
operators acting on their respective factors. Direct sums give
products. Twists, determinant, contragredients and these pair
factors agree under the local correspondence. See
\cite[\S1.1.10, Thm.~1.2.2, \S\S3.1.6--3.1.8, 3.2.1, 4.2.2]{Wedhorn}.
The convention here evaluates an unramified idele character on
$\varpi_v$. It does not change the arithmetic Frobenius convention
for the finite Galois characters used elsewhere in this paper.

\item For a unitary idele class character $\eta$ we use the completed
functions
\[
 \Lambda\big(s,\Pi_i\times(\Pi_j\otimes\eta)\big)
 \qquad(0\le i,j\le4),
\]
meaning the product over pairs of cuspidal summands. We allow
poles in the completions. Each such function is meromorphic,
a quotient of entire functions with logarithmic upper growth
$O((1+|s|)^{3/2})$, and satisfies a functional equation to the
contragredient pair at $1-s$, up to a nowhere vanishing exponential
of a linear polynomial. The infinite factors are products of
$\GR(s+\delta)$ with fixed shifts, after duplication. These
are \cite[Thms.~9.1--9.2, PDF p.~78]{Cogdell} and
\cite[\S2.2, (2.6)--(2.8) and the completion on p.~6]{TZ}.
In degree one the characters are cuspidal in this convention.
The normalization in the latter reference is obtained by twisting
each unitary cuspidal factor by an imaginary power of the norm
to make its central character trivial on the positive real scalars.
Restoring the powers translates $s$ by a purely imaginary constant,
so the asserted growth follows from order one after clearing the
possible two poles. Twisting by a unitary character preserves
cuspidality and unitarity as in Theorem~\ref{th:separate}.
\end{enumerate}

\begin{lem}\label{lem:r7_twosym}
Let $0\le n\le8$ be an integer and let $V$ be a two-dimensional complex vector space. Then the
character $(\tr V)^n$ is an integral linear combination of characters of
\begin{equation}\label{eq:twosym}
 \operatorname{Sym}^i V\otimes\operatorname{Sym}^j V
                    \otimes(\det V)^a,\qquad 0\le i,j\le4.
\end{equation}
\end{lem}

\begin{proof}
Split $n=i+j$ with $i,j\le4$. The trace of $\operatorname{Sym}^k$
on eigenvalues $x,y$ is $H_k(x,y)$ from \eqref{eq:cauchy}.
Use $(x+y)H_k=H_{k+1}+xyH_{k-1}$ with $H_{-1}=0$ to expand
each of $(x+y)^i,(x+y)^j$. This calculation is an identity of
traces on every matrix, by triangularization.
\end{proof}

Expand the coefficients of $A_g$ in characters of $C$ by finite
Fourier inversion. Combining these expansions with Lemma~\ref{lem:r7_twosym}
gives a finite family of pairs as above with coefficients $c_a\in\C$,
using twists by powers of $\omega$ and by characters composed with
$\xi$. Include a further common unitary twist $\eta$ on the second
member of each pair. Write $\Lambda_a$ for the resulting completion,
and put
\[
 D_\eta(s)=\sum_a c_a\frac{\Lambda_a'}{\Lambda_a}(s).
\]
Thus at an unramified place the corresponding combination of
finite Euler logarithms is
\begin{equation}\label{eq:eightlog}
 \sum_{k\ge1}\frac{\eta_v(\varpi_v)^k}{kq_v^{ks}}\,
       A_{g_v^k}(\alpha_v^k+\beta_v^k),
 \qquad b_v=\alpha_v+\beta_v .
\end{equation}
At any finite place let $W_{a,v}$ denote the tensor parameter
for this pair including the twists. At the level of the underlying
Weil representations, for every Weil element $w$,
\begin{equation}\label{eq:weilpoly}
 \sum_a c_a\,\tr(w\mid W_{a,v})
      =\eta_v(w) A_{\xi_v(w)}(\tr(w\mid V_v)),
\end{equation}
where $V_v$ is the parameter of $\pi_v$.
The notation for characters uses local reciprocity on the
abelianization. In \eqref{eq:weilpoly} one has taken neither
inertia invariants nor a monodromy kernel.

\subsection{The contribution of the prime squares}\label{sec:r7_squares}
\sectionopening{In this subsection, we begin the proof of Theorem~\ref{th:eight}, which occupies Subsections~\ref{sec:r7_squares}--\ref{sec:r7_phase}. We show that the incomplete combination $D^S$ is holomorphic on $\Re s>1/2$ and that its residues $r_t$ on the line $\Re s=1/2$ satisfy \eqref{eq:ressq}; under the rational hypothesis they form point masses and arithmetic progressions instead. The bound \eqref{eq:ressq} is used again in Subsection~\ref{sec:r7_boundary} and Section~\ref{sec:cubic}.}

\begin{proof}[Proof of Theorem~\ref{th:eight}]
\proofstep{Holomorphy on $\Re s>1/2$}
Fix $\eta$. Exclude a finite set $S$ of places containing all
ramification in the calculation and the places omitted in
\eqref{eq:smallpoly}. Write $L_a^S$ for the Euler product
outside $S$ in the $a$th function. Each such incomplete
function is meromorphic by the completed result and removal of
finitely many factors. Write
\[
                  D^S=\sum_a c_a (L_a^S)'/L_a^S.
\]
This is the derivative of the sum $B$ in \eqref{eq:eightlog}
over $v\notin S$, first far to the right. The sum is absolutely
convergent on $\Re s>1/2$ after a fixed enlargement of $S$.
Indeed $\alpha_v,\beta_v$ have bounded sum and product of
modulus one, so their moduli are bounded by some $H\ge1$.
The polynomial values in \eqref{eq:eightlog} are $O(H^{8k})$.
Take all $q_v\le4H^{16}$ into $S$. The terms with $k\ge3$
now converge absolutely even on the line $\Re s=1/2$, by a
geometric sum and $\sum_v q_v^{-3/2}<\infty$.
The terms with $k=2$ have bounded numerators. The first powers
converge by taking any smaller positive $u$ in the sequence
exhibiting the finite lower limit. Thus $D^S$ is holomorphic
in that open half-plane.

\proofstep{The residues on the line}
Let $r_t$ be its residue at $1/2+it$, counted as zero at a
regular point. The poles are at most simple. Integration from
the right gives
\[
           \lim_{u\downarrow0}\frac{B(1/2+u+it)}{\log(1/u)}=-r_t.
\]
In the case of \eqref{eq:smallpoly} with zero lower limit we claim
\begin{equation}\label{eq:ressq}
                         \sum_{t\in\R}|r_t|^2<\infty .
\end{equation}
Along the chosen sequence only the terms $k=2$ contribute to
the limit. Use weights and entries
\[
 w_v(u)=\frac{q_v^{-1-2u}}{\log(1/u)},\qquad
 h_v=\tfrac12\eta_v(\varpi_v)^2 A_{g_v^2}(\alpha_v^2+\beta_v^2).
\]
For any fixed finite set of distinct $t$ the functions
$v\mapsto q_v^{2it}$ have Gram matrix in these weights tending
to the identity. Indeed the sum of the weights tends to one
by the simple pole of $\zeta_F$, and
$\sum_v q_v^{-1-2u+i\tau}=O_\tau(1)$ for fixed $\tau\ne0$ by
the Euler logarithm and nonvanishing on the line, as in the
proof of Theorem~\ref{th:separate}. Omission of $S$ is harmless.
The inner products of $h$ with these functions tend to $-r_t$.
The sum of their squared moduli is bounded by the largest
eigenvalue of the Gram matrix times $\sum_v w_v|h_v|^2$,
by applying Cauchy--Schwarz to the inner product with an arbitrary
unit linear combination. The limiting upper bound $\sup|h_v|^2$
is independent of the finite set. This proves \eqref{eq:ressq}.

\proofstep{Rational coefficients}
For the rational-coefficient variant multiply all $c_a$ by a
single positive integer to make them integers. Then the $r_t$
are integers with this scaling. Along the chosen sequence the
sum of absolute values of all terms of $B(1/2+u)$ is
$O(\log(1/u))$, by the estimates above with the finite lower
limit. The divisor argument of Proposition~\ref{prop:sparse}
applies to these coefficients at frequencies $k\log q_v$.
Indeed the weak-star limit there may be taken just along this
sequence, its transform is $-r_t$, and the support is locally
finite by meromorphy. Thus in this case the residues, after
reversing the scaling, are a finite linear combination of
point masses and of counting measures on two-sided arithmetic
progressions of heights.

\subsection{Reduction to finitely many rational primes}\label{sec:r7_finiteprimes}
\sectionopening{In this subsection, we continue the proof of Theorem~\ref{th:eight}. We locate all residues of the completed combination $D_\eta$, using the functional equations and \eqref{eq:jensenfr}, and conclude that the finite part of $D_\eta$ is a sum of logarithmic derivatives supported at finitely many rational primes. This is used in Subsection~\ref{sec:r7_reflect}.}

\proofstep{Residues off the line}
For the completed logarithmic derivative $D_\eta$, the residues
in $\Re s>1/2$ come only from the finitely many places in $S$
and the gamma factors. They form a finite linear combination of
point masses and vertical progressions, since the gamma factors
have only finitely many poles in this half-plane. The same holds
on $\Re s=1/2$ after subtracting the residues $r_t$.

In $\Re s<1/2$ apply the functional equations term by term.
The incomplete part of each dual completed function is
$\overline{L_a^S(\bar s)}$. Indeed for a unitary representation
the unramified inverse roots of its dual are the complex
conjugates of its own, by \cite[\S2.1, (2.1)]{TZ}, and the pair
factors at these places take products of inverse roots. Thus
at $1-z$ this dual incomplete part has the same order as
$L_a^S$ at $1-\bar z$. The sum of the orders with weights $c_a$
is zero for $\Re z<1/2$, by holomorphy of $D^S$ at $1-\bar z$.
This uses equality of orders before weighting, so there is no
conjugation of $c_a$. Only the reflected omitted factors and
gamma factors remain. Their residues are again a finite
combination of point masses and vertical progressions.

\proofstep{Mean values on a vertical line}
By \eqref{eq:jensenfr} the derivative $D_\eta'(s)$ is the sum
over all these residues $r(z)$ of $-r(z)/(s-z)^2$.
The series regroups absolutely, and the number of locations
in $|z|\le R$ is $O((1+R)^{3/2})$ by the same disk estimate.
Fix a line $\Re s=\sigma$ far to the right. Terms from finitely
many points have mean absolute value tending to zero on the
segments $|\Im s|\le T$. The same holds for the contribution
of \eqref{eq:ressq}. For $|t|\le2T$ the integral of
$|\sigma-1/2+i(y-t)|^{-2}$ over $|y|\le T$ is bounded
independently of $t$. The sum of $|r_t|$ in this range is
$O(T^{3/4})$ by Cauchy--Schwarz and the count of locations.
The remaining tail is bounded uniformly by a constant times
$\sum_{|t|>2T}|r_t|/t^2=o(1)$. This proves the assertion after
division by $2T$.

\proofstep{Finitely many rational primes}
A vertical progression $z+ih\Z$ with $h>0$ contributes the second
logarithmic derivative of $1-\exp(-a(s-z))$, $a=2\pi/h$, times
its weight, again by \eqref{eq:jensenfr}. On the chosen line
its absolutely convergent series has frequencies in $a\Z_{>0}$.
On the Euler side the gamma contributions tend to zero at
infinite height by the series used after \eqref{eq:jensenfr}.
Therefore averaging against $\exp(iyj\log p)$ on $s=\sigma+iy$
extracts zero for every $j\ge1$ and every rational prime $p$
except possibly those whose logarithm is commensurable with one
of finitely many $a$. Each $a$ admits at most one such $p$.
Consequently the finite part of $D_\eta$ is a sum of logarithmic
derivatives supported at finitely many rational primes, after
grouping terms of equal norm. Indeed differentiation multiplies
the coefficient at frequency $j\log p$ by $-j\log p\ne0$.
We can delete each vanishing group as a meromorphic identity
since its series is identically zero far to the right.

\subsection{Reflecting a local factor}\label{sec:r7_reflect}
\sectionopening{In this subsection, we continue the proof of Theorem~\ref{th:eight}. Comparing the second logarithmic derivatives on the two sides of the functional equations at the finitely many primes of Subsection~\ref{sec:r7_finiteprimes}, and using the identity \eqref{eq:monodromy} for a monodromy operator, we obtain the vanishing \eqref{eq:localpoly} of the combined local traces at every finite place. The identities \eqref{eq:monodromy}--\eqref{eq:localpoly} are used again in Subsection~\ref{sec:r7_localcomp} and in the proof of Proposition~\ref{prop:sicosa}.}

\proofstep{A monodromy identity}
For each summand at $v$, abbreviate $W=W_{a,v}$, and let
\[
 K=(\ker N)^{I_v},\qquad J=(\operatorname{im}N)^{I_v},
 \qquad U=(W/NW)^{I_v}.
\]
Inertia has finite image, so averaging makes passage to invariants
exact. In particular the dual local factor uses $U^\vee$, since the
kernel of the dual monodromy is the annihilator of $NW$.
For $k\ge1$ write $t(X)=\tr(\Phi^{-k}\mid X)$. We have
\[
 t(W^{I_v})=t(U)+t(J)=t(K)+q_v^{-k}t(J).
\]
For the second equality use $N\Phi^{-k}=q_v^{-k}\Phi^{-k}N$ to
identify the action on the quotient by $K$. Consequently
\begin{equation}\label{eq:monodromy}
 t(U)-q_v^k t(K)=(1-q_v^k)t(W^{I_v}).
\end{equation}

\proofstep{Comparison of the two sides}
Let $D_\eta^\vee$ use the contragredient pairs, with the same
coefficients $c_a$. The functional equations give
\[
                 (D_\eta^\vee)'(s)=D_\eta'(1-s).
\]
Take $\Re s$ sufficiently large on the left and use the finite
set of rational primes just obtained on the right. For a local
inverse root $z$ on $K$, its contribution on the right is
$(\log q_v)^2 x/(1-x)^2$ with $x=z q_v^{s-1}$. Since
$x/(1-x)^2=x^{-1}/(1-x^{-1})^2$, the coefficient of $q_v^{-ks}$
is $k(\log q_v)^2 q_v^k z^{-k}$. For the dual on the left we
obtain $k(\log q_v)^2 t(U)$ after summation over its roots.
For any specified rational prime $p$ we may retain it in the
finite set, even if its grouped logarithmic derivative vanishes.
This avoids making any assertion about the individual places above
it before they are separated. On either side the differentiated
gamma logarithms tend to zero at infinite height. On the reflected
line use the gamma recurrence to move the real part to the right,
producing only finitely many rational terms tending to zero.
Choose the vertical line avoiding their poles.

Extract frequency $j\log p$ as above and use \eqref{eq:monodromy}.
Writing $q_v=p^{f_v}$ and $k=j/f_v$ for each term, cancel
$j(\log p)^2(1-p^j)$ to obtain
\begin{equation}\label{eq:wpool}
 \sum_{\substack{v\mid p\\ f_v\mid j}}f_v
       \sum_a c_a\tr(\Phi_v^{-k}\mid W_{a,v}^{I_v})=0 .
\end{equation}
All comparisons were made for each fixed $\eta$. We need no
uniformity of the exceptional finite set as $\eta$ varies.

\proofstep{Separating the places over $p$}
Now replace $\eta$ by its product with each of the ray characters
used in the proof of Theorem~\ref{th:separate} for the ideals $v^k$
occurring in \eqref{eq:wpool}. Each inner sum acquires the inverse
of that character at $v^k$, since the ray characters are unramified
above $p$. By Lemma~\ref{lem:ray} and orthogonality we conclude
\begin{equation}\label{eq:localpoly}
              \sum_a c_a\tr(\Phi_v^{-k}\mid W_{a,v}^{I_v})=0
       \qquad(v\text{ finite},\ k\ge1,\ \eta\text{ unitary}).
\end{equation}
Thus the reflection recovers the underlying Weil traces, even
before we have excluded monodromy.

\subsection{Recovering the phase on a single line}\label{sec:r7_phase}
\sectionopening{In this subsection, we complete the proof of Theorem~\ref{th:eight}. Varying the twist $\eta$ on the local units turns \eqref{eq:localpoly} into the pointwise identity \eqref{eq:alla}, which bounds the orders of the uniformizer values; the irreducible case is treated separately. We then deduce Corollary~\ref{cor:eight}.}

\proofstep{Extending a character of the local units}
Suppose first that the underlying Weil representation is a sum
of characters $\mu,\lambda$. Every finite character of
$\mathcal O_v^\times$ occurs as the restriction of some unitary
idele class character $\eta$. We construct $\eta$, taking the
global units into account. Prescribe that character on the $v$-units and
the trivial character on other finite units. On the roots of
unity of $F$ cancel its value by an angular character at one
complex place, or a sign at a real place if $F$ is totally real.
This is possible since the image of the roots of unity in any
complex embedding is cyclic of the same order. On the remaining
units cancel the product by a character
$\exp(i\ell((\log|x_w|_w)_{w\mid\infty}))$. Indeed the logarithms
of a basis modulo torsion are linearly independent by
\cite[Thm.~5.9, p.~90]{Milne}, so one can prescribe the requisite
real arguments on them by a real linear functional $\ell$.
The resulting character of the finite units times the infinite
group is trivial on the global units. Extend by one on $F^\times$.
This is consistent by the intersection just checked. Extend
further to the idele group by adjoining successively the individual
prime uniformizers. If a least positive power is already in the
subgroup, choose a root of its value, and otherwise choose any
unit value. This defines a continuous character since it is
continuous on the original open subgroup.

\proofstep{The split case}
Projecting onto inertia invariants in \eqref{eq:localpoly} is
averaging over inertia. By \eqref{eq:weilpoly} and local reciprocity,
after dividing by $\eta_v(\varpi_v^{-k})$ we obtain
\[
 \int_{\mathcal O_v^\times}\eta_v(u)
  A_{\xi_v(\varpi_v^{-k}u)}
  \big(\mu(\varpi_v^{-k}u)+\lambda(\varpi_v^{-k}u)\big)\,du=0 ,
\]
where $du$ is probability Haar measure. Inertia maps onto the
units so the pushforward measure is Haar. Every function involved
on the units factors through a finite quotient. Taking all
characters of a quotient through which the polynomial expression
factors gives its pointwise vanishing by Fourier inversion.

Take $u=1$ and $k=mj$ for all $j\ge1$. Since $\mu\lambda=\omega_v$,
the numbers $z^j+z^{-j}$ with $z=\mu(\varpi_v)^{-m}$ are roots
of $A_1$. Thus $d\ge1$, and all $z^j$ lie in the union of at
most $d$ sets of at most two elements, by solving the quadratic
for each sum. Consequently $z$ has finite order. One of the sums
is then $2$, which admits only one inverse image. The order is
therefore at most $2d-1$. Both
characters have finite image since they have finite image on
units, and $\mu(\varpi_v),\lambda(\varpi_v)$ satisfy the asserted
order bound. Varying $k$ modulo a common period of their
uniformizer values and those of $\xi_v$ now gives \eqref{eq:alla}
at every $y$. Taking $y=1$ gives $A_1(2)=0$. Such split places
exist, for instance all unramified places. As $\Phi_v$ now has
finite order, $\Phi_v N\Phi_v^{-1}=q_v^{-1}N$ implies $N=0$.

\proofstep{The irreducible case}
If the underlying representation is irreducible, the kernel of
the nilpotent $N$ is a nonzero stable space, so $N=0$. The
inertia image is finite and normalized by $\Phi_v$, so a power
of $\Phi_v$ centralizes it. This power commutes with the entire
Weil image and is scalar by irreducibility, since any eigenspace
is stable. Its determinant has finite order. Thus $\Phi_v$ has
finite order and the whole image is finite. In this case inertia
has no fixed vectors, since such vectors would give a stable
space and an unramified irreducible representation has dimension
one. There is no standard inverse root to bound. In the split
case the only such roots come from unramified characters among
$\mu,\lambda$, as required.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eight}]
\proofstep{The polynomials $A_g$}
Use the unitary cuspidal $\pi$ of Proposition~\ref{prop:four}
and $\xi=\omega$, whose value on a good uniformizer is $\psi(p)$.
For each value $g$ take the polynomial with the indicated traces
as roots, or take
\[
                 A_g(X)=\prod_{a}(X^2/g-a^2)
\]
over the indicated absolute values $a$. Indeed $\bar b_p=b_p/\psi(p)$
at good primes. Use the constant one for an empty set of values.
If the restriction is assumed only for $\psi(p)=1$, set the other
polynomials equal to zero.
In the example the factors are $X^2/g-j$ with $j=0,1,2,4$, giving
rational combinations of characters as coefficients. The exceptional
counts imply the two forms of the weighted condition by partial
summation. Explicitly the dyadic block $[2^n,2^{n+1})$ contributes
$O(2^{-nu}/n)$, with a factor tending to zero in the little-oh
case, and $\sum_{n\ge1}2^{-nu}/n=\log(1/u)+O(1)$.

\proofstep{The standard polynomials at the level primes}
The standard polynomials of $\pi$ agree with $Q_p$
even at the level primes. At good primes this is the spherical
comparison of Proposition~\ref{prop:four}. Compare the standard
functional equation for $\pi$ from \cite[Thm.~9.1]{Cogdell}
with Lemma~\ref{lem:fe}. In their quotient the finite factors
are at only finitely many primes, and all inverse roots there
and in the dual quotient have modulus strictly less than
$\sqrt p$, by Lemma~\ref{lem:half} and \cite[(2.4), p.~5]{TZ}.
The dual quotient again has finite support since the good roots
are conjugated. Any uncancelled factor would have a vertical
progression of zeros or poles to the left of $1/2$. Its reflection
lies to the right of $1/2$, where the dual finite quotient is
regular and nonzero. The finitely many gamma factors on either
side contribute only finitely many points on the two vertical
lines, and any other prime progression meets the given one at
most once, as in Proposition~\ref{prop:comparison}. This is
impossible. Hence every $Q_p$ is the standard polynomial.

\proofstep{Conclusion}
Apply Theorem~\ref{th:eight} and the oldform calculation of
Theorem~\ref{th:reduction}. In the displayed example the four
linear factors in $X^2/g$ give the same condition in every class.
At any split place put $r=(\mu/\lambda)(\varpi_v)$.
Then $r+r^{-1}\in\{-2,-1,0,2\}$ by \eqref{eq:alla}, so $r^{12}=1$
and $\mu(\varpi_v)^{24m}=\lambda(\varpi_v)^{24m}=1$. Thus
$\Z[\zeta_{24m}]$ suffices in this example.
\end{proof}

\subsection{Forms whose fourth symmetric power is not cuspidal}
\label{sec:polyhedral}
\sectionopening{In this subsection, we apply Corollary~\ref{cor:eight} to the polyhedral cases of the classification of Kim and Shahidi. Together with Theorem~\ref{th:selftwist} this settles every threshold form whose normalized fourth symmetric power is not cuspidal (Theorem~\ref{th:polyhedral}). We also read off the tetrahedral case directly from an identity of automorphic representations. Theorem~\ref{th:polyhedral} is used in Subsection~\ref{ssec:main12}, Subsection~\ref{sec:r7_noncusp}, Section~\ref{sec:cubic} and Section~\ref{sec:towermom}.}

\begin{thm}\label{th:polyhedral}
Let $h$ be a primitive threshold form at level $M$ with character $\psi$ of order $m$, and
let $\pi$ be the unitary cuspidal representation of
Proposition~\ref{prop:four}. Suppose that
$A^4(\pi)=\operatorname{Sym}^4(\pi)\otimes\omega_\pi^{-1}$ is not a
cuspidal representation of $\GL_5(\A_\Q)$. Then every Hecke eigenvalue
of $h$, and of every lift of $h$ to a multiple of $M$, is a cyclotomic
integer. More precisely they lie in $\Z[\zeta_{2t}]$ with $t$ as in
Theorem~\ref{th:selftwist} if $\pi$ is monomial, and in
$\Z[\zeta_{24m}]$ otherwise. In the nonmonomial case $b_p$ is a root of
unity at every prime of full character conductor, and $p\parallel M$
with descending character does not occur.
\end{thm}

\begin{proof}
By \cite[Thm.~3.3.7, pp.~178 and 185]{KS}, $A^4(\pi)$ is not cuspidal
exactly in three cases. Either $\pi$ is monomial, or $\pi$ is not
monomial and $A^3(\pi)$ is not cuspidal, or $A^3(\pi)$ is cuspidal and
$A^3(\pi)\simeq A^3(\pi)\otimes\eta$ for a nontrivial quadratic $\eta$.
We use the local trace consequences of the decompositions,
so that the calculation also works without passing through
an associated Weil representation.

\proofstep{The monomial case}
If $\pi$ is monomial, then $\pi\otimes\tilde\eta\simeq\pi$ for a nontrivial
idele class character $\tilde\eta$ with $\tilde\eta^2=1$ \cite[\S2.1,
p.~179]{KS}. It corresponds to a quadratic Dirichlet character $\eta$
\cite[\S2.1, pp.~27--29]{Rohrlich}. At a good prime with $\eta(p)=-1$ the
parameters satisfy $\{\alpha_p,\beta_p\}=\{-\alpha_p,-\beta_p\}$, hence
$\beta_p=-\alpha_p$ and $b_p=0$. Theorem~\ref{th:selftwist} applies.

\proofstep{The two nonmonomial cases}
In the other two cases put $y_p=|b_p|^2=b_p^2/\psi(p)$ at
a good prime. Twisting the symmetric cube by $\omega_\pi^{-1}$
and the symmetric fourth by $\omega_\pi^{-2}$ gives traces
$b_p(y_p-2)$ and $y_p^2-3y_p+1$, by the two-variable
symmetric-power recursion. We may discard finitely many primes
for all the comparisons.

If the cube is not cuspidal, Theorem~2.2.2 and \S3.2 of
\cite[p.~180]{KS} give a nontrivial character $\mu$ with $\mu^3=1$ and
$b_p(y_p-2)=b_p(\mu(p)+\mu(p)^2)$. Thus $y_p\in\{0,1,4\}$.
Otherwise use Theorem~3.3.7(3) of \cite[p.~185]{KS}. The
quadratic self-twist forces $b_p(y_p-2)=0$ at inert primes in
the corresponding quadratic field $E$. Over $E$ the adjoint
of the base change has a self-twist by a character $\kappa$.
At a split prime both components of the base change at the places
$v\mid p$ are $\pi_p$ \cite[(26.7), p.~188]{Arthur}, so the adjoint
trace there is $y_p-1$ by direct computation. So if even
one of the two values $\kappa(v)$ differs from one, $y_p=1$.
If both equal one, the fourth-power decomposition in the same
theorem of Kim and Shahidi gives
\[
                     y_p^2-3y_p+1=2+(y_p-1).
\]
Indeed the induced pair contributes the two inverse character
values at the places over $p$, and the quadratic twist of the
adjoint contributes $y_p-1$. Thus $y_p=0$ or $4$ in this last
case. Together the possibilities for $|b_p|$ are contained in
$\{0,1,\sqrt2,2\}$. The displayed
example of Corollary~\ref{cor:eight}, with finitely many exceptions,
gives the remaining assertions.
\end{proof}

In the tetrahedral case the bound on $r$ can be read off from an identity of
automorphic representations, without the Weil group. By
\cite[Thm.~2.2.2, p.~180]{KS} there is a character $\mu$ with $\mu^3=1$
\cite[\S3.2, p.~180]{KS} and $A^3(\pi)=(\pi\otimes\mu)\boxplus(\pi\otimes\mu^2)$.
At a good $p$ where $\mu$ is unramified, write $\beta=\beta_p$, $r=\alpha_p/\beta$,
and $c=\mu_p(p)$. Comparing parameters, the multisets
$\beta\{r^2,r,1,r^{-1}\}$ and $\beta\{cr,c,c^2r,c^2\}$ agree. If $c=1$ the
second set is $\{r,1,r,1\}$, which forces $r^2\in\{1,r\}$ and so $r=\pm1$.
If $c\ne1$, the element $1$ of the first set equals one of $cr,c,c^2r,c^2$.
Hence $r\in\{c^2,c\}$, a primitive cube root of unity. In both cases
$r^6=1$, in accordance with the proof.

In these two nonmonomial cases Kim and Shahidi
\cite[p.~178 and Prop.~3.3.8, p.~186]{KS} also give a
two-dimensional representation of the Weil group with projective
image $A_4$ or $S_4$, respectively, corresponding to $\pi$.
The calculation above uses only the automorphic decompositions.
Corollary~\ref{cor:eight} gives a direct passage to every prime,
including the phases at full character conductor.
With Theorem~\ref{th:polyhedral} the general problem therefore reduces to
primitive threshold forms with cuspidal $A^4(\pi)$. This includes the
expected icosahedral forms, for which Kim and Shahidi conjecture a
noncuspidal sixth power \cite[Conjecture, p.~186]{KS}.

\subsection{A conditional result for cuspidal fourth power}
\label{sec:sicosa}
\sectionopening{In this subsection, we state what the conditional theorem of Ramakrishnan on s-icosahedral forms gives for primitive threshold forms with cuspidal $A^4(\pi)$: if a partner $\pi'$ satisfying \textup{(sI-2)} and \textup{(sI-3)} exists, the Hecke eigenvalues lie in $\Z[\zeta_{60m}]$ (Proposition~\ref{prop:sicosa}). The proof uses the local comparison \eqref{eq:monodromy}--\eqref{eq:localpoly} of Subsection~\ref{sec:r7_reflect}. We distinguish the automorphic partner $\pi'$ from the Artin partner used in Theorem~A.}

Following \cite[p.~2]{RamIco}, a cusp form $\pi$ on $\GL_2$ over a number
field is solvable polyhedral if $\operatorname{Sym}^m(\pi)$ is not cuspidal for
some $m\le4$. It is s-icosahedral relative to a cusp form $\pi'$ if
\cite[pp.~2--3]{RamIco}
\begin{enumerate}
\item[(sI-1)] $\pi$ is not solvable polyhedral,
\item[(sI-2)] $\operatorname{Sym}^3(\pi)\simeq\operatorname{Sym}^3(\pi')$, and
\item[(sI-3)] $L^S(s,\pi;\operatorname{Sym}^5)=L^S(s,\operatorname{Ad}(\pi')\times\pi\otimes\omega^2)$
outside a finite set $S$ of places.
\end{enumerate}

\begin{prop}\label{prop:sicosa}
Let $h$ be a primitive threshold form of level $M$, with character
$\psi$ of order $m$. Write $\pi$ for its unitary cuspidal
representation and $\omega$ for its central character.
Suppose $A^4(\pi)$ is cuspidal. Then \textup{(sI-1)} holds.
If a cuspidal $\pi'$ satisfies \textup{(sI-2)} and \textup{(sI-3)},
then $\pi$ is tempered and every Hecke eigenvalue on every span
of degeneracy images of $h$ belongs to $\Z[\zeta_{60m}]$.
At a good prime the ratio of the two inverse roots has order
$1,2,3$ or $5$.
\end{prop}

\begin{proof}
By \cite[Thm.~3.3.7, pp.~178, 185--186]{KS}, $\pi$ is
nonmonomial with cuspidal symmetric cube. The adjoint lift
is cuspidal by \cite[\S2.2, p.~179]{KS}. This proves (sI-1).
Since $\omega$ has finite order, Theorem~A of
\cite[pp.~3--4]{RamIco} applies to the pair and gives temperedness.
We prove the explicit order assertion separately. It is important
to control the roots as well as the coefficients of the Euler
polynomials when passing to higher levels.

\proofstep{A formal difference of parameters}
Use the local normalizations and the symmetric-power and
Rankin--Selberg theorems of Section~\ref{sec:eight} for both forms.
The central character $\omega'$ of $\pi'$ has finite order
since $(\omega')^6=\omega^6$ by (sI-2).
For the local parameters $V,V'$ with $\Delta=\det V$,
use the formal difference
\[
 \mathcal D=(\operatorname{Sym}^4 V\otimes V)
    -(\operatorname{Sym}^3 V\otimes\Delta)
    -(\operatorname{Ad} V'\otimes V\otimes\Delta^2).
\]
The first two terms have character difference
$\tr\operatorname{Sym}^5 V$, by the recurrence for $H_j$.
At primes outside a finite set, all power traces of $\mathcal D$
on Frobenius therefore vanish. Indeed equality of the incomplete
Euler products in (sI-3) implies equality of their Dirichlet
coefficients in a right half-plane of absolute convergence.
For uniqueness one isolates the first differing term by multiplying
by the corresponding $n^s$ and taking $s\to+\infty$.
Convergence far to the right follows already from
$|\alpha_p|,|\beta_p|<\sqrt p$ and the same unramified bound for
$\pi'$ by \cite[(2.4), p.~5]{TZ}. The prime-power coefficients
determine the logarithm of each factor at zero.

\proofstep{The local comparison}
Tensor all three terms by the same unitary idele class character
$\eta$. At the unramified primes each power trace is multiplied
by the same scalar, so the resulting sum of finite logarithmic
derivatives is supported on finitely many primes. Its three terms
are ordinary Rankin--Selberg expressions, since the adjoint is
a determinant twist of the symmetric square. Thus the proof of
\eqref{eq:monodromy}--\eqref{eq:localpoly} applies directly.
It uses the functional equations for the individual pairs and
the finite support just proved. In particular at every finite
$p$, the signed sum of traces of $\Phi^{-k}$ on the inertia
invariants of the underlying representations of
$\mathcal D\otimes\eta$ is zero for $k\ge1$, for every such $\eta$.

If $V$ is irreducible as a Weil representation there is no
inverse root at $p$, as in the proof of Theorem~\ref{th:eight}.
Otherwise the underlying $V$ is a sum of two characters and
the same is true of $V'$. In fact the two symmetric cubes are
isomorphic at this place by (sI-2) and local compatibility of
the cube \cite[Thm.~B and Thm.~6.1]{KS3}. Any commutator in
the image of $V'$ has trivial symmetric cube. The kernel of
the symmetric cube consists of scalar cube roots of unity,
as is seen on a diagonal matrix and on a nontrivial Jordan block.
A commutator has determinant one, so is the identity. The abelian
image splits into characters by Frobenius semisimplicity and
finiteness of inertia.

Projecting onto inertia invariants and varying $\eta$ on
$\Z_p^\times$ as after \eqref{eq:localpoly} now gives pointwise
vanishing of the character of $\mathcal D$ at $p^{-k}$ for every
$k\ge1$. Thus the two multisets of eigenvalues on the positive
and negative sides have the same power sums for every positive
power, and hence the same multisets by the logarithms of
their Euler polynomials. Invert the eigenvalues to use $p$
instead of $p^{-1}$. Denote the two values on $V$ by $\alpha,\beta$,
their ratio by $r=\alpha/\beta$, and the analogous ratio for
$V'$ by $t$. By the cube identity and the equality just proved,
\begin{align*}
 \{1,r,r^2,r^3\}&\sim\{1,t,t^2,t^3\},\\
 \{1,r,\ldots,r^5\}&=\{r^2,r^3\}\{1,t,t^{-1}\}.
\end{align*}
Here $\sim$ allows multiplication by a single nonzero scalar,
and the product on the right takes all six products with
multiplicity. In the second line we cancelled the four weights
of $\operatorname{Sym}^3 V\otimes\Delta$ and divided by $\beta^5$.

\proofstep{The order of $r$}
If $r$ has infinite order or order at least six, the only
nonidentity ordered quotients in the first multiset occurring
at least three times are $r$ and $r^{-1}$. Even at order six
the coinciding quotients $r^3,r^{-3}$ occur only twice in total.
As $t$ occurs at least three times and is nonidentity, it must
be $r^{\pm1}$. At order four the same conclusion follows since
$t$ must be a fourth root giving four distinct powers. In either
case cancellation in the second line gives
$\{1,r^5\}=\{r^2,r^3\}$, impossible. Hence $r$ has order
$1,2,3$ or $5$. As $\alpha^2=r\omega_p(p)$ and
$\beta^2=r^{-1}\omega_p(p)$, both have order dividing $60m$.
Any standard inverse roots are among them. Apply the comparison
of $Q_p$ with the standard polynomials in the proof of
Corollary~\ref{cor:eight}, then Theorem~\ref{th:reduction}.
\end{proof}

In the motivating Galois example with trivial determinant,
the partner corresponds to the conjugation
$\sqrt5\mapsto-\sqrt5$ \cite[pp.~1--3]{RamIco}. An abstract
conjugation of eigenvalues gives no proof that the conjugate
system occurs in the cuspidal spectrum. Even starting with
one modular even icosahedral representation, the modularity of
its conjugate needs justification. For a finite Galois representation
over $\Q$, Hypothesis~\ref{hyp:artinhol}, which holds by
\cite[Thm.~1.1, p.~3]{Liu} (see also \cite{AP}), and the converse
theorem of Subsection~\ref{sec:artinprobe} give this justification for
both systems separately. To apply Proposition~\ref{prop:sicosa}
directly to $\pi$, one needs a cuspidal $\pi'$ and both identities
\textup{(sI-2)} and \textup{(sI-3)}. Theorem~A instead applies
the rank-two image assertion \cite[(27.1)]{LiuMA} over $\Q$ and
\cite[Thms.~27.26(2) and~1.6(C2)]{LiuMA} to the newform of $\pi$.
This gives the Artin partner without constructing $\pi'$.

\section{Nine traces on one arithmetic progression}\label{sec:nine}
\sectionopening{In this section, we prove that if on one arithmetic progression $p\equiv1\bmod D$ the bounded traces $b_p$ satisfy $|P(b_p)|$ small in the mean \eqref{eq:ninedis} for a real monic polynomial $P$ of degree nine, then all inverse roots of all $Q_p$ are roots of unity (Theorem~\ref{th:nine}). The cases with a noncuspidal symmetric power are reduced to Section~\ref{sec:eight} in Subsection~\ref{sec:r7_noncusp}. In the remaining case we use the degree-forty representation $B$ of Subsection~\ref{sec:r7_degnine}, attached to the split group $E_8$, with the local divisor \eqref{eq:torusgamma} (Lemma~\ref{lem:r7_torusgamma}); Subsection~\ref{sec:r7_boundary} shows that the local gamma terms are constant (Lemma~\ref{lem:r7_jconst}) and Subsection~\ref{sec:r7_localcomp} concludes. Theorem~\ref{th:nine} is used in Sections~\ref{sec:projatom}, \ref{sec:toeplitz} and~\ref{sec:cubic}.}

The ninth symmetric power has a useful partial functional equation.
We show how to use it without a zero-counting estimate for the
exceptional-group $L$-function. This covers the five absolute
values from the icosahedral character table.

\begin{thm}\label{th:nine}
Let $h$ be a normalized primitive form of level $M$ and character
$\psi$. Write $f$ for the conductor of $\psi$. Fix a multiple $D$
of $f$ with the same prime divisors as $f$, allowing $D=f=1$.
Suppose the good traces $b_p$ are bounded. Suppose that among
the good primes $p\equiv1\bmod D$ the trace $b_p$ takes at most
nine fixed values outside $o(\sqrt x/\log x)$ exceptions up to $x$.
Then every inverse root of every $Q_p$ is a root of unity.
All eigenvalues on the spans of the degeneracy images, at all
multiples of $M$, belong to a single ring $\Z[\zeta_l]$.
In particular a prime $p\parallel M$ with descending character
is impossible. No particular set of traces is prescribed at
the primes outside the progression.

More generally, let $P$ be a real monic polynomial of degree nine.
It suffices, besides boundedness, to have
\begin{equation}\label{eq:ninedis}
 \sum_{\substack{p\nmid M\\p\equiv1\bmod D}}
       |P(b_p)|p^{-1/2-u}=o(\log(1/u)).
\end{equation}
When $P$ has rational coefficients $O(\log(1/u))$ suffices.
\end{thm}

For the first assertion let the roots of $P$ be the real values
among the nine, padded with zeros; non-real values do not occur
since $\overline{b_p}=b_p$ on this progression. Partial summation as in Corollary~\ref{cor:eight}
gives \eqref{eq:ninedis}. Two examples permitting
$O(\sqrt x/\log x)$ exceptions with bounded traces are
\[
\begin{array}{ll}
 |b_p|^2\in\{0,1,2,3,4\},&
  P(X)=X\prod_{j=1}^4(X^2-j),\\[2pt]
 |b_p|^2\in\{0,1,4,(3\pm\sqrt5)/2\},&
  P(X)=X(X^2-1)(X^2-4)(X^4-3X^2+1).
\end{array}
\]
The second set corresponds to ratios $\alpha_p/\beta_p$ of
orders $1,2,3,5$, since $|b_p|^2=2+\alpha_p/\beta_p+\beta_p/\alpha_p$.
Neither example requires the traces on the progression to have
a known distribution among these values.

For context, Booker \cite[Thm.~1.1, pp.~1--2]{BookerIco}
studies a pair of nonisomorphic cuspidal systems whose normalized
coefficients are conjugate algebraic integers in $\Q(\sqrt5)$.
Under his hypotheses he obtains the icosahedral distribution of
traces, weak symmetric-power lifts and a power saving in the count
of nontempered primes. Theorem~\ref{th:nine} requires only one
system and allows an arbitrary set of nine real values, but uses
boundedness together with a stronger sparsity condition than an
unspecified power saving. It gives no assertion that a finite
Galois representation exists.

\subsection{The cases with a noncuspidal lift}\label{sec:r7_noncusp}
\sectionopening{In this subsection, we prove Theorem~\ref{th:nine} when one of the symmetric powers $\Pi_i$, $2\le i\le4$, is not cuspidal. In the monomial case the inducing character has finite order (Lemma~\ref{lem:r7_finiteorder}); in the nonmonomial case we use Theorem~\ref{th:polyhedral} and Theorem~\ref{th:eight}. Lemma~\ref{lem:r7_finiteorder} and its proof are used again in Sections~\ref{sec:intervalcrit}, \ref{sec:projatom} and~\ref{sec:toeplitz}.}

Take $\pi$ from Proposition~\ref{prop:four} with central character
$\omega$. As proved in Corollary~\ref{cor:eight} before applying
its support hypothesis, the standard polynomials of $\pi$ are
$Q_p$ at every prime. We first treat the cases in which one of
$\Pi_i$, $2\le i\le4$, is not cuspidal.

In the monomial case use \cite[\S2.1, p.~179]{KS}. There is a
quadratic field $E$ and a unitary Hecke character $\theta$ of $E$
inducing $\pi$, with local Weil parameters given by induction.

\begin{lem}\label{lem:r7_finiteorder}
Under the hypotheses of Theorem~\ref{th:nine}, suppose that $\pi$ is
monomial, induced from the unitary Hecke character $\theta$ of the
quadratic field $E$. Then $\theta$ has finite order.
\end{lem}

\begin{proof}
Suppose $\theta$ has infinite order. The function
$|P(z+z^{-1})|^2$ on the unit circle is a Laurent polynomial
$\sum_j a_j z^j$ with $a_0>0$, by integration. For prime ideals
$\mathfrak q$ of $E$ outside the ramification set consider
\[
 \sum_{\Nm\mathfrak q\equiv1\bmod D}
 \frac{|P(\theta(\mathfrak q)+\theta(\mathfrak q)^{-1})|^2}
      {(\Nm\mathfrak q)^{1+u}} .
\]
This stays bounded as $u\downarrow0$. Prime ideals of degree two
have summable weights, and at split primes of the progression the
two character values are the two inverse roots of product one.
Here boundedness follows from \eqref{eq:ninedis} at any fixed
small positive argument below $1/2$ and boundedness of $P$ on
$[-2,2]$.

On the other hand insert character orthogonality modulo $D$.
For $j\ne0$, each $\theta^j(\eta\circ\Nm_{E/\Q})$ with $\eta$ a
Dirichlet character modulo $D$ is nontrivial. Its prime sum with
weight $(\Nm\mathfrak q)^{-1-u}$ is bounded at zero by the
Euler logarithm, just as for $\zeta_F$ above. Indeed a unitary
Hecke character is a purely imaginary norm twist of one with the
normalization of \cite[\S2.1, (2.3)]{TZ}. There is no zero on
the line and a pole at one only for the trivial character.
For $j=0$ at least the trivial $\eta$ produces a logarithmic
divergence with positive coefficient $a_0/\varphi(D)$ and all
other divergent contributions have the same sign. This is a
contradiction.
\end{proof}

By Lemma~\ref{lem:r7_finiteorder} the local
induced matrices are permutations with nonzero entries roots of
unity of bounded order. Their restrictions to inertia invariants
give the conclusion of Theorem~\ref{th:nine} in the monomial case.

For nonmonomial $\pi$ with noncuspidal cube or fourth power,
the trace comparison in Theorem~\ref{th:polyhedral} gives
$|b_p|^2\in\{0,1,2,4\}$ at almost every prime. Apply
Theorem~\ref{th:eight} with the determinant character included
in $\xi$, since $X^2/\omega$ converts a trace to its squared
absolute value. This proves Theorem~\ref{th:nine} in all the cases just
considered by the oldform calculation.

\subsection{A degree-nine character and its local factors}\label{sec:r7_degnine}
\sectionopening{In this subsection, we assume that $\Pi_3,\Pi_4$ are cuspidal and write $P(\tr V)$ as $\tr B$ plus a combination of the products \eqref{eq:twosym}, for the forty-dimensional representation $B$. The $L$-function of $B$ comes from the split group $E_8$ and satisfies the partial functional equation \eqref{eq:exceptionalfe}. We compute the divisor of its local gamma factors (Lemma~\ref{lem:r7_torusgamma}) and check that this computation applies at every prime where an inverse root is needed. These facts are used in Subsections~\ref{sec:r7_boundary} and~\ref{sec:r7_localcomp}.}

Suppose henceforth that $\Pi_3,\Pi_4$ are cuspidal. For a
two-dimensional parameter $V$ put $S_i=\operatorname{Sym}^i V$,
$\delta=\det V$, and form the forty-dimensional representation
\[
            B=(S_3\otimes\delta^{-1})\otimes\bigwedge^2 S_4 .
\]
The character of $B$ equals
\[
      \tr S_9+\delta\,\tr S_7+2\delta^2\tr S_5
              +2\delta^3\tr S_3+\delta^4\tr S_1 .
\]
Indeed on $x,y$ the ten weights of the exterior square are
$x^{8-i-j}y^{i+j}$ with $0\le i<j\le4$. Multiply their sum
by $H_3(x,y)/(xy)$ and collect by the exponent of $y$.
Since $H_9$ is monic of degree nine in $x+y$ with all other
terms of degree at most seven in $x+y$, the difference
$P(\tr V)-\tr B$ is an integral combination, with the coefficients
of $P$ allowed as additional scalars, of the traces in
\eqref{eq:twosym}. For example, in the icosahedral case the
homogeneous identity is
\[
 \tr B-\delta\,\tr(S_3\otimes S_4)-2\delta^2\tr(S_1\otimes S_4)
 =\tr S_9-\delta^2\tr S_5-\delta^3\tr S_3 .
\]
The right side equals $x^9(1+t)(1-t^3)(1-t^5)$ for $t=y/x$.
At $\delta=1$ this is the second polynomial above evaluated at $x+y$.

For each character $\eta$ modulo $D$, viewed as an idele class
character with good uniformizer value $\eta(p)$, use the split
$E_8$ construction in \cite[proof of Prop.~4.7, pp.~190--191]{KS}
with the two cuspidal representations
\[
          \Pi_3\otimes\omega^{-1}\eta,\qquad \Pi_4 .
\]
We give the details needed for its use at omitted places. The
parabolic is the one called $E_8-2$ in
\cite[\S\S2.7 and 2.7.2, pp.~562--564]{KimLS}. In that numbering its omitted
simple root is $\alpha_4$. Write $H=\GL_4\times\GL_5$.
The Levi subgroup in $H$ is
\[
       L=\ker\big((A,B')\mapsto\det(B')/(\det A)^2\big).
\]
Indeed in the diagonal cocharacter lattices with coordinate bases
$E_i,F_j$, the indicated coroot map sends the simple coroots
numbered $1,2,3$ to $E_i-E_{i+1}$ in order, those numbered
$7,6,5,8$ to $F_j-F_{j+1}$ in order, and coroot $4$ to
$E_4+F_4+F_5$. These form an integral basis of the lattice
$\sum y_j=2\sum x_i$ of $L$. Subtract $(\sum x_i)$ times coroot
$4$ and the two remaining sums vanish. The derived group is
$\SL_4\times\SL_5$ and this is the torus and derived group
identification in the cited construction.

The homomorphism $c(u)=(u^{-2}I_4,u^{-3}I_5)$ is a central
section of the displayed determinant quotient. Thus
$H=L\times c(\GL_1)$. The external tensor product restricts
irreducibly to $L$ since the other factor acts by scalars.
Automorphic restriction is injective by the product decomposition,
the quotients modulo center agree and the unipotent radicals
of proper parabolics are unchanged. The restriction is therefore
cuspidal. It is globally generic since the Whittaker integral is
a product of the two general linear integrals, each nonzero on
suitable vectors by the cuspidal expansion
\cite[Lecture~4, \S\S1--2, pp.~30--31, PDF pp.~34--35]{Cogdell}. The required
nondegenerate rational character on the maximal unipotent can
be obtained by diagonal conjugation in $H(\Q)$ and hence in
$L(\Q)$ by the central splitting. Choose the standard additive
character on $\A/\Q$ with real component $\ee(x)$ and unramified
at every finite prime. Use the generic character $\chi_0$ from
the pinning throughout, including in the rank-one groups below.
It is compatible with the Weyl representatives by
\cite[pp.~282--283]{Shahidi}. There is no compatibility condition on
the two central characters.

The first constituent $r_1$ of the dual action is the standard
four-dimensional representation tensored with the exterior
square of the standard five-dimensional representation.
There is no extra determinant twist.
In the coroot lattice above the squared root norm is
$\sum x_i^2+\sum y_j^2-(\sum x_i)^2$, by checking the Gram
matrix on the eight simple coroots. A root of level one has
$\sum x_i=1$, $\sum y_j=2$ and norm squared two. Its weight
is therefore $E_i+F_j+F_k$ with $j<k$, and all forty choices
occur in the Levi Weyl orbit of the omitted coroot. The level
is the coefficient of that coroot as in
\cite[\S1, pp.~278--279]{Shahidi}. In particular twisting the
four-dimensional factor by $\eta$ twists each weight exactly once.

For $S$ containing the infinite place, the ramified primes and
any further fixed primes, the resulting partial function $L^S_B$
is meromorphic and satisfies
\begin{equation}\label{eq:exceptionalfe}
 L^S_B(s)=\prod_{v\in S}\gamma_v(s)\ (L^S_B)^\vee(1-s).
\end{equation}
The dual on the right uses the contragredient weights. At an
unramified prime the pair of local components has Satake weights as in the
calculation of $B$ above, including the twist $\eta$.
For meromorphic continuation see \cite[proof of Prop.~4.7, p.~191]{KS}.
For the individual local terms we use
\cite[Thm.~3.5(1)--(4), pp.~289--290, especially
(3.9), (3.13) and (3.14)]{Shahidi}. The group is split, the
parabolic maximal and the representation globally generic cuspidal, as
required there. Each finite $\gamma_v$ is a nonzero rational
function of $p^{-s}$, and the infinite one is an exponential
of a linear polynomial times a quotient of products of shifted
real gamma factors at $s$ and $1-s$. We do not assume
compatibility with tensor parameters for arbitrary ramified
representations in this exceptional group.

We need only the following local calculation at a prime $p$.

\begin{lem}\label{lem:r7_torusgamma}
Suppose that the local components at $p$ of the two general linear
representations have supercuspidal supports consisting of characters
$a_i$ and $d_j$ of $\Q_p^\times$, either all unramified or all unitary.
Then up to a nonzero exponential of a linear polynomial the factor
$\gamma_p$ of \eqref{eq:exceptionalfe} is
\begin{equation}\label{eq:torusgamma}
 \gamma_p(s)\ \doteq\
 \prod_{\substack{i,\ j<k\\ \chi=a_i d_j d_k\ \mathrm{unramified}}}
 \frac{1-\chi(p)p^{-s}}{1-\chi(p)^{-1}p^{s-1}} .
\end{equation}
\end{lem}

Only the divisor of $\gamma_p$ is used below.

\begin{proof}
\proofstep{Reduction to the torus}
The argument includes ramified inducing characters.
By \cite[Thm.~2.2.9, \S2.2.10 and \S4.3.3]{Wedhorn} each local
component embeds in a normalized induction of the characters in
its supercuspidal support in some order. In fact use the
subrepresentation description there by $Z$ of segments and
then the embedding for each segment. The underlying Weil
representation, forgetting monodromy, gives precisely these characters.
The product decomposition of $H$ preserves normalized induction
on restriction to $L$, since the root subgroups and modulus
are unchanged. Apply (3.13) of \cite{Shahidi} with inducing Levi
the split torus. As detailed in \cite[Prop.~3.9 and the discussion
immediately preceding it, p.~572]{KimLS}, the factors in a
reduced decomposition for the torus are indexed by the positive
coroots sent to negative ones. The level-one part gives one
rank-one factor for each weight of $r_1$ on that torus, with
the inducing character evaluated on the corresponding coroot.
This uses the embedding alone, without an assumption that the
monodromy factors through a torus. The root enumeration above gives the characters
$a_i d_j d_k$.

\proofstep{The rank-one factors}
On an unramified torus character the rank-one factor has the
asserted divisor by \cite[Thm.~3.5(1)]{Shahidi}, including for
nonunitary unramified characters. For a unitary torus character,
globalize each coordinate in a split basis to a unitary Hecke
character of $\Q$ unramified outside $p$ and infinity. Explicitly
use the inverse of the desired restriction to $\Z_p^\times$ as
Dirichlet character modulo a power of $p$, with the associated
sign at infinity. Then multiply by an imaginary power of the
idele norm to prescribe the value at $p$. Apply (3.14) to the
resulting torus cusp form in the split rank-one Levi used for
this factor. The torus has no proper parabolic, its genericity
condition is empty and the coroot gives the one-dimensional
Hecke character in the Euler product. Its rank-one functional
equation can also be computed as a $\GL_1$ equation by
\cite[Thm.~9.2, $n=1$]{Cogdell}, pairing with the trivial
character. The partial Euler products and their duals agree,
and the infinite factors agree up to exponentials by (3.9).
At $p$ the $\GL_1$ local factor is $(1-\chi(p)p^{-s})^{-1}$
for an unramified character and one otherwise, by
\cite[\S\S1.2.2, 3.2.1]{Wedhorn}. Comparing the two equations
proves the asserted rank-one divisor. Equivalently any discrepancy
would recur on a vertical progression at $p$ which a finite
number of archimedean gamma factors could not cancel. This
proves \eqref{eq:torusgamma}.
\end{proof}

The needed cases of \eqref{eq:torusgamma} follow
without a local conductor formula. At any prime where the standard
polynomial has positive degree the inertia-fixed subspace of
the underlying Weil representation is nonzero and stable.
If the determinant is unramified the whole space is inertia-fixed,
since the action of the finite inertia image is semisimple.
The underlying Weil representation is then a pair of unramified
characters by Frobenius semisimplicity. This applies at the good
primes and also at $p\parallel M$ with descending character, even
though the latter case has monodromy. Twists $\eta$ modulo $D$
are unramified at all these primes, since $D$ has the same prime
divisors as $f$.

At a prime of full character conductor there is a single
inertia-fixed line and a distinct ramified inertia character, the
restriction of $\omega_p$. Both lines are Weil-stable since
the two isotypic spaces are invariant under conjugation.
Monodromy commutes with inertia and is nilpotent, so is zero.
Write the characters as $\mu,\lambda$ with $\mu$ unramified.
Then $\mu(p)=b_p$ is of modulus one by
Proposition~\ref{prop:bad}, so both characters are unitary.
Their restrictions to units factor through the modulus $p^{v_p(D)}$.
For both types of primes, the underlying characters on the symmetric
powers are the monomials in the two characters by local compatibility.
The determinant and Dirichlet twists preserve the asserted conditions.
Hence Lemma~\ref{lem:r7_torusgamma} applies at every prime where we need
an inverse root.

\subsection{Boundary values without an exceptional zero count}\label{sec:r7_boundary}
\sectionopening{In this subsection, we add the logarithmic derivatives of the functions of Subsection~\ref{sec:r7_degnine}, twisted by all characters modulo $D$, to obtain $F=G'$, whose coefficient at $p^{-ks}$ for $p\notin S$ is $-A_{p,k}\log p$, and compare $F(s)$ with $\overline{F(1-\bar s)}$ through \eqref{eq:jumpnine}. Using only meromorphy of the exceptional-group functions, we prove that the local terms $J_p$ are constant (Lemma~\ref{lem:r7_jconst}). This is used in Subsection~\ref{sec:r7_localcomp}.}

Choose $S$ as above, sufficiently large for the convergence
argument below. Add the partial logarithmic derivatives for $B$
and the lower terms realizing $P(\tr V)-\tr B$, with their real
coefficients, over all $\eta$ modulo $D$. Write $F(s)$ for the
result. In particular each of the exceptional-group functions
occurs with coefficient \emph{one}. By orthogonality $F=G'$
far to the right, where
\[
 G(s)=\sum_{p\notin S,\ k\ge1}
        \frac{A_{p,k}}{kp^{ks}},\qquad
 A_{p,k}=\varphi(D)\,\mathbf1_{p^k\equiv1\bmod D}
                      P(\alpha_p^k+\beta_p^k).
\]
Enlarge $S$ so that $p>4H^{18}$ outside $S$ with
$H\ge1$ bounding the moduli of the good inverse roots.
The convergence argument of Subsection~\ref{sec:r7_squares} applies with
$H^{9k}$ replacing $H^{8k}$, so $G$ is holomorphic for
$\Re s>1/2$. At $s=1/2+it$ write $r_t$ for the residue of $F$.
It is real, since all weights are real.

Take logarithmic derivatives in the partial functional equations.
Since the dual incomplete functions have conjugated coefficients
as in Subsection~\ref{sec:r7_finiteprimes}, the result is
\begin{equation}\label{eq:jumpnine}
 F(s)+\overline{F(1-\bar s)}
       =J_\infty(s)+\sum_{p\in S,\ p<\infty}J_p(s)=J(s).
\end{equation}
Here $J_p$ is the same weighted sum of logarithmic derivatives
of the local gamma factors. Any constant from a global exponential
may be included in $J_\infty$. For ordinary pairs the factors
are the dual local $L$-factor at $1-s$ divided by the local
$L$-factor at $s$, up to an exponential. This follows by moving
the omitted factors in the completed equations to the other side.

\begin{lem}\label{lem:r7_jconst}
Under the hypotheses of Theorem~\ref{th:nine}, suppose that
$\Pi_3,\Pi_4$ are cuspidal, and let $S$ and $J_p$ be as above. In the
case of the bound $O(\log(1/u))$ for rational $P$, enlarge $S$ by
finitely many primes. Then $J_p$ is constant for every finite $p\in S$.
Any given prime may be included in the initial $S$.
\end{lem}

\begin{proof}
\proofstep{The residues on the critical line}
Suppose first that \eqref{eq:ninedis} holds with little-oh. Then
$\sum_t |r_t|^2<\infty$ by precisely the argument of
\eqref{eq:ressq}, using $A_{p,2}/2$ as the bounded entries.
If a pole is not a zero or pole of any lower ordinary factor,
its residue is an integer since the exceptional coefficients
are one. Only finitely many such nonzero residues are possible.
The lower functions have $O((1+T)^{3/2})$ zeros and poles in
the disk of radius $T$, by the growth and disk argument of
Subsection~\ref{sec:r7_finiteprimes}. Removing finitely many local factors adds
$O(1+T)$ points, including the removed gamma poles. Hence
\begin{equation}\label{eq:resnine}
          \sum_{|t|\le T}|r_t|=O((1+T)^{3/4})=o(T)
\end{equation}
by Cauchy--Schwarz. We used meromorphy, without any growth
assertion for the exceptional-group functions.

\proofstep{Regularity of $J$ on the critical line}
There is no pole of $J$ on the critical line. At a pole of $F$
the principal parts on the left cancel since $r_t$ is real.
Each $J_p$ is individually regular there. Otherwise periodicity
in $\Im s$ would give infinitely many poles which the other
finitely many primes and the archimedean term could not cancel.
Indeed each other prime contributes only finitely many vertical
progressions of incommensurable period, and $J_\infty$ has at
most finitely many poles on the line. Each $J_p$ is therefore
a smooth periodic function on the line. The archimedean term
is smooth there too.

\proofstep{Boundary values}
In the sense of distributions in $t$ we have
\begin{equation}\label{eq:jumpdist}
 \lim_{u\downarrow0}2\Re F(1/2+u+it)
            = J(1/2+it)+2\pi\sum_\tau r_\tau\delta_\tau .
\end{equation}
For a compactly supported test function subtract the finitely
many principal parts near its support. The regular part has
the indicated boundary value by \eqref{eq:jumpnine}, since
the subtracted parts are imaginary on the line away from
their poles. The terms $2r_\tau u/(u^2+(t-\tau)^2)$ tend to
$2\pi r_\tau\delta_\tau$ by scaling, which proves the identity.

\proofstep{Integration against $e^{i\lambda t}$}
Take $w$ smooth, real and compactly supported of integral one.
Integrate \eqref{eq:jumpdist} against $T^{-1}w(t/T)e^{i\lambda t}$
for fixed nonzero $\lambda$, then let $T\to\infty$. We justify
taking the boundary on the Euler side. With $Y\ge2$ the mass
\[
       \sum_{\substack{p\notin S,\ k\ge1\\ k\log p\le Y}}
              |A_{p,k}|p^{-k/2}\log p \ll Y\log(2Y)
\]
follows by inserting $u=1/Y$ in the absolute sum for $G$,
which is $O(\log(2Y))$, and multiplying by $eY$.
The Fourier transform $\widehat w(v)=\int w(t)e^{-ivt}\,dt$
decays faster than any negative power by integration by parts.
Thus the boundary value of the integrated series is obtained termwise,
and as $T\to\infty$ only the frequencies $\pm k\log p=\lambda$
survive, by dominated convergence with the same bound for $T\ge1$.
For $\lambda=k\log p>0$, $p\notin S$, the resulting value is
$-A_{p,k}p^{-k/2}\log p$. For $\lambda$ a nonzero integral
multiple of $\log p$ at $p\in S$ it is zero.

The residue contribution tends to zero by \eqref{eq:resnine}.
The archimedean contribution also tends to zero. On the line
$J_\infty=O(\log(2+|t|))$ and its derivative with respect to $t$
is $O((1+|t|)^{-1})$. For large height these bounds follow by
moving the fixed shifts to the right by the gamma recurrence,
bounding the differentiated digamma series by
$O(\sum_{n\ge1}(n^2+t^2)^{-1})$ and integrating. Use smoothness
on bounded intervals and integrate by parts against $e^{i\lambda t}$.
Finally a smooth periodic function has an absolutely convergent
Fourier series by two integrations by parts and Fourier uniqueness.
Integration of $J_p$ against $T^{-1}w(t/T)e^{i\lambda t}$ therefore
extracts only its frequency $\lambda$, if present. The periods for different primes are incommensurable.
Taking all nonzero integral multiples of $\log p$ shows that
$J_p$ is constant for every $p\in S$, hence constant as a
meromorphic function. This conclusion holds with any additional
fixed prime in $S$.

\proofstep{The rational case with the bound $O(\log(1/u))$}
For the rational-polynomial case with only the big-oh bound,
the divisor argument of Subsection~\ref{sec:r7_squares} gives, in place of
\eqref{eq:resnine}, a finite linear combination of individual points
and progressions of heights. Indeed all coefficients of the ordinary
pairs become integers after clearing denominators. Each progression
$\tau+h\Z$ contributes zero to the limit unless
$h\lambda\in2\pi\Z$. This follows by summing by parts against
the bounded geometric partial sums in the other case, since
$w((\tau+nh)/T)$ has uniformly bounded total variation in $n$.
For $p\notin S$, taking $\lambda=k\log p$ therefore gives
$A_{p,k}=0$ for every $k$ except possibly at a finite set of
rational primes, one per progression. Add those primes to $S$.
Now $F=0$ identically by its series, so \eqref{eq:jumpnine}
gives $J=0$ with the new $S$. The same Fourier argument for
periodic functions, now without any residues, gives constancy of
all $J_p$. We may include any desired prime in the initial $S$ in
this argument as well.
\end{proof}

\subsection{Conclusion of the local comparison}\label{sec:r7_localcomp}
\sectionopening{In this subsection, we complete the proof of Theorem~\ref{th:nine}. The constancy of $J_p$ (Lemma~\ref{lem:r7_jconst}), together with \eqref{eq:monodromy} and Lemma~\ref{lem:r7_torusgamma}, gives $P(z^j+z^{-j})=0$ for $z=\mu(p)^{-m}$ and all $j\ge1$, as in Subsection~\ref{sec:r7_phase}.}

Fix a prime $p$ where $Q_p$ has positive degree and include
it in $S$. By Lemma~\ref{lem:r7_jconst}, $J_p'=0$. For an ordinary pair, the
second logarithmic derivative of the local gamma factor at $1-s$
has coefficient at $p^{-ks}$ equal to
\[
 k(\log p)^2\big(t(U)-p^k t(K)\big)
       =k(\log p)^2(1-p^k)\tr(\Phi^{-k}\mid W^{I_p})
\]
with the notation and computation of \eqref{eq:monodromy}.
Here one expands with $\Re s$ sufficiently large. For $B$
the identical formula follows from \eqref{eq:torusgamma}
using the underlying characters and zero monodromy, since
the right side only depends on these characters. In particular any monodromy
at $p\parallel M$ is harmless for this calculation.

Write $\mu,\lambda$ for the underlying pair of characters of
$\pi_p$. Divide out the nonzero common factor
$k(\log p)^2(1-p^k)$ and average over units for inertia invariants
as in \eqref{eq:localpoly}. The vanishing of the sum gives
\[
 \int_{\Z_p^\times}
       \left(\sum_{\eta\bmod D}\eta_p(p^{-k}u)\right)
       P\big(\mu(p^{-k}u)+\lambda(p^{-k}u)\big)\,du=0 .
\]
Let $m$ be the exponent of $(\Z/D\Z)^\times$, equal to one
for the trivial group. For $m\mid k$, every $\eta_p(p^{-k})=1$.
The restrictions of the characters to units are exactly the
inverses of the local Dirichlet characters, with equal multiplicities
by the Chinese remainder theorem. The sum is therefore
$\varphi(D)$ on the kernel of reduction modulo $p^{v_p(D)}$
and zero elsewhere, using the full unit group when $p\nmid D$.
On this kernel $\mu,\lambda$ are both trivial, and it has
positive measure. Also $\omega_p^m=1$. We obtain
\[
           P(z^j+z^{-j})=0\quad(j\ge1),\qquad z=\mu(p)^{-m}.
\]
As in Subsection~\ref{sec:r7_phase}, $z$ has order at most $17$. Thus both
uniformizer values are roots of unity of order dividing
$m\,\operatorname{lcm}(1,\ldots,17)$. The relation with $\Phi$
forces monodromy to vanish, and every inverse root at $p$ is
one of those values. This proves Theorem~\ref{th:nine} in the
remaining case by Theorem~\ref{th:reduction}.

In particular this argument addresses the bad-prime phase even
when the available information on the good primes is just the
size of a set of traces. It provides no proof that an arbitrary
primitive threshold form satisfies that size restriction.

\section{An interval criterion without a bound on the traces}
\label{sec:intervalcrit}
\sectionopening{In this section, we prove that if the primes with $|b_p|^2\in(0,1)\cup(2,39/11)$ have lower weight less than $l/6$ on intervals $X\le\log p<X+l$, then all standard inverse roots are roots of unity of bounded order (Theorem~\ref{th:intervalcrit}); no bound on the traces is assumed. The proof combines the mean values \eqref{eq:highermean} of the symmetric powers through the fourth with a polynomial $Q\le1$, and an equidistribution argument in the monomial case. The mean values \eqref{eq:highermean} are used again in Section~\ref{sec:projatom} and Section~\ref{sec:cubic}, and the theorem in Section~\ref{sec:towermom}.}

The next sufficient condition measures the frequency of traces in
two short ranges. There is no size condition at the remaining
primes. As in Section~\ref{sec:correlation}, $W_{X,l}$ denotes the sum
with weights $(\log p)/p$ on $X\le\log p<X+l$ excluding a fixed
finite set.
\begin{thm}\label{th:intervalcrit}
Let $h$ be primitive and set
\[
 \mathcal B=\{p\nmid M:\ |b_p|^2\in (0,1)\cup(2,39/11)\}.
\]
If for some $l>0$
\begin{equation}\label{eq:intervalcrit}
           \liminf_{X\to\infty} W_{X,l}(\mathbf1_{\mathcal B})<l/6,
\end{equation}
all standard inverse roots at all finite primes are roots of
unity of bounded order. Hence all Hecke eigenvalues on the
degeneracy spans are in a single cyclotomic ring.
The same holds if the lower natural density or the lower
Dirichlet density of $\mathcal B$ among the primes is below $1/6$.
In particular it suffices that $|b_p|$ be an integer outside a
set of lower natural density less than $1/6$.
\end{thm}

\begin{proof}
Use the cuspidal representation $\pi$ as in Section~\ref{sec:nine}.
If $\pi$ is nonmonomial and one of the symmetric powers through
four is noncuspidal, the proof in that section already gives
the conclusion without any prior boundedness or sparsity
hypothesis. If $\pi$ is monomial with finite-order inducing
character the conclusion also holds (Subsection~\ref{sec:r7_noncusp}). We prove the lower bound
$l/6$ in every other case.

\proofstep{Cuspidal symmetric powers}
Suppose $\Pi_i$ is cuspidal for $1\le i\le4$. Set
\[
 x_{p,k}=(\alpha_p/\beta_p)^k+(\beta_p/\alpha_p)^k
         =|\alpha_p^k+\beta_p^k|^2-2,\qquad x_p=x_{p,1}.
\]
These numbers are real and at least $-2$ by
$\overline{t_{p,k}}=d_p^{-k}t_{p,k}$. The squared absolute values
of the $k$th power sums for $\Pi_2,\Pi_3,\Pi_4$ are respectively
\[
 T_2(x)=(x+1)^2,\qquad T_3(x)=(x+2)x^2,\qquad
 T_4(x)=(x^2+x-1)^2,\qquad x=x_{p,k}.
\]
This follows by dividing $H_i(\alpha_p^k,\beta_p^k)$ by the
$i$th power of a square root of $d_p^k$, of modulus one.

For each $i=2,3,4$ we have
\begin{equation}\label{eq:highermean}
 \sum_{\substack{p\notin S,\ k\ge1\\X\le k\ell_p<X+l}}
        \frac{\ell_p}{p^k}T_i(x_{p,k})\longrightarrow l .
\end{equation}
Indeed take the incomplete Rankin--Selberg product $D_i$ for
$\Pi_i\times\widetilde\Pi_i$. Its Euler logarithm converges
absolutely for $\Re s>1$ with nonnegative coefficients
$T_i(x_{p,k})/k$ by \cite[\S2.2, (2.7)--(2.8), pp.~5--6]{TZ}.
Convergence of the logarithm also follows by first
taking the logarithm of each finite partial product on the real
axis. Local inverse roots have modulus less than $p$, and these
partial products tend to a finite value. The sum is nondecreasing
and hence convergent. The central characters of the $\Pi_i$ are
finite order by the determinant formula for symmetric powers.
The product has a simple pole at one by the positive incomplete
residue in \cite[(2.8) and the next paragraph]{TZ}. Removing
finitely many more unramified factors preserves that pole, and
there is no other pole on the line by
\cite[Thm.~9.2]{Cogdell}. The inequality
$3+4\cos t+\cos(2t)\ge0$ applied to the Euler logarithm gives
\[
 D_i(\sigma)^3|D_i(\sigma+it)|^4|D_i(\sigma+2it)|\ge1\quad(\sigma>1),
\]
excluding any zero on the line by taking $\sigma\downarrow1$.
Apply Lemma~\ref{lem:taub} to $-D_i'(1+z)/D_i(1+z)$ to obtain
\eqref{eq:highermean}.

Use the polynomial
\[
 Q(x)=\frac{6(T_3(x)+T_2(x))+5-11T_4(x)}{36}
     =\frac{x(x+1)(x+2)(17-11x)}{36}.
\]
It is at most one since
$36(1-Q(x))=(x-1)^2(11x^2+38x+36)\ge0$. On $[-2,\infty)$ it
is positive only on $(-2,-1)\cup(0,17/11)$. By
\eqref{eq:highermean} and the zeta calculation in
Proposition~\ref{prop:means} the corresponding sum with $Q$ in
place of $T_i$ tends to $l/6$. Terms with $k\ge2$ contribute
at most $o(1)$ by the upper bound one and the convergent sum
$\sum_p\ell_p/(p(p-1))$. They need no absolute lower bound.
The terms with $k=1$ are bounded above by
$W_{X,l}(\mathbf1_{\mathcal B})$, proving the claimed inequality.

\proofstep{An inducing character of infinite order}
In the notation of Lemma~\ref{lem:r7_finiteorder}, let
$\theta$ have infinite order. The character
$\kappa=\theta^2/(\omega\circ\Nm_{E/\Q})$ also has infinite
order. At split unramified primes the two values of $\kappa$
are the ratios of the two inverse roots in opposite orders.
The values of $\kappa$ at prime ideals $\mathfrak q$ of $E$
are uniformly distributed on the circle in the following
precise sense. With weights $\log\Nm\mathfrak q/\Nm\mathfrak q$
on $X\le\log\Nm\mathfrak q<X+l$ the total mass tends to $l$
and the weighted sum of every fixed nonzero integer power
tends to zero. The first assertion follows by applying
Lemma~\ref{lem:taub} to the negative logarithmic derivative
of $\zeta_E$ as for the rational field.
For the second apply the complex case of the same lemma to the
negative logarithmic derivative at $1+z$ for the powers of
$\kappa$. There is no pole or zero on the line by
\cite[(2.3)]{TZ}, since even an imaginary norm twist of the
trivial character is excluded. Indeed the restriction of
$\theta$ to positive rational idele scalars at infinity
is trivial. In fact on pulling the induced determinant back
by the norm one obtains $\theta$ times its conjugate under the
quadratic involution, by restriction of the induced parameter
\cite[\S2.1, p.~179]{KS}. On a positive real scalar $t$ this gives
$\theta_\infty(t)^2=\omega_\infty(t^2)=1$, and connectedness
gives the claim. Thus $\kappa$ also has trivial restriction there.
The variations are dominated by the measure for $\zeta_E$.
Higher prime powers and prime ideals of degree two have
vanishing mass by absolute summability.

Approximation by trigonometric polynomials gives the same
distribution for continuous functions, and bracketing by continuous
functions gives it for arcs. The angular proportion on which
$2\cos t\in(-2,-1)\cup(0,17/11)$ is
$1/3+\arcsin(17/22)/\pi$. Two degree-one primes occur over
each split prime. Hence the split primes alone give a lower
limit for $W_{X,l}(\mathbf1_{\mathcal B})$ at least
$\tfrac12(1/3+\arcsin(17/22)/\pi)l>l/6$.

\proofstep{Passing to densities}
In both cases the lower bound holds for every fixed $l>0$.
For any $\epsilon>0$ and fixed $l$ every interval
$X\le\log p<X+l$ with $X$ sufficiently large has weight at least
$(1/6-\epsilon)l$. Summing over consecutive intervals gives the same lower proportion for the weights
$\ell_p/p$ up to $x$. Partial summation against
$p^{-u}/\ell_p$ gives lower Dirichlet density at least $1/6$,
using the first limit of \eqref{eq:means} for the denominator.
For ordinary counts take the last $J$ intervals before $\log x$.
In the $j$th of them, counted from $\log x$, $j=1,\ldots,J$, each weight is at most
$e^{jl}\log x/x$, giving the lower bound
\[
 \liminf_{x\to\infty}\frac{\#\{p\le x:p\in\mathcal B\}}{x/\log x}
       \ \ge\ (1/6-\epsilon)l\sum_{j=1}^J e^{-jl}.
\]
Use the prime number theorem \cite[Thm.~8.31]{Milne}
for the trivial extension. Let $J\to\infty$, $l\downarrow0$,
then $\epsilon\downarrow0$. Finally no nonnegative integer
has square in the two open ranges.
\end{proof}

\subsection{Testing algebraicity on squarefree composite indices}
\label{sec:c4_squarefree}
\sectionopening{In this subsection, we give an equivalent condition for
algebraicity in \eqref{eq:question} using only products of distinct
primes. Theorem~\ref{th:c4_squarefree} also detects a failure at a
prime dividing the level. The argument uses the Euler logarithms
from the proof of Theorem~\ref{th:intervalcrit}.}

\begin{thm}\label{th:c4_squarefree}
Let $f\in S_N(\chi)$ be a nonzero joint eigenform, with eigenvalues
$a_n$. Fix any integer $j\ge2$. Let $\mathcal E_j$ be the set of
squarefree integers $n$ with at least $j$ prime divisors for which
$a_n$ is transcendental. If some $a_n$ is transcendental, then
\[
 \sum_{n\in\mathcal E_j}n^{-1-u}\gg_{f,j} u^{-2/3}
 \qquad (u\downarrow0).
\]
Consequently all $a_n$ are algebraic if and only if
\[
 \#\{n\le X:n\in\mathcal E_j\}=o\big(X/(\log X)^{1/3}\big).
\]
It also suffices that
\[
 \#\{pq\le X:\ p\ne q\text{ primes},\ a_{pq}\notin\overline{\Q}\}
   =o(X/\log X).
\]
\end{thm}

\begin{proof}
By Lemma~\ref{lem:heckecoeff} and \eqref{eq:coeff},
$a_{mn}=a_m a_n$ for $(m,n)=1$, and the recurrence at each prime
has algebraic coefficients apart from $a_p$ itself. Thus some
$a_p$ is transcendental. Fix such a $p$, allowing $p\mid N$.
Let $h$ be the primitive form giving $f$ in
Theorem~\ref{th:reduction}. Theorem~\ref{th:polyhedral} excludes
the noncuspidal fourth symmetric power. Hence the symmetric powers
of degrees one through four are cuspidal, by the classification
used in that proof.

\proofstep{Nonzero prime eigenvalues}
Omit a finite set $S$ including $p$ and all primes dividing $N$.
At every remaining prime $q$ we have $a_q=b_q$. Write
$\mathcal P_0=\{q\notin S:b_q\ne0\}$. With the notation of
\eqref{eq:highermean}, put $T_0=1$ and $T_1(x)=x+2$.
For $0\le i\le4$,
\[
 \sum_{q\notin S}\sum_{k\ge1}
 \frac{T_i(x_{q,k})}{kq^{k(1+u)}}=\log(1/u)+O(1).
\]
Indeed these are the real logarithms of the incomplete zeta
function and the four Rankin--Selberg products with their duals.
Each has a simple pole with positive residue at one, as in the
proofs of Proposition~\ref{prop:means} and
\eqref{eq:highermean}. Now
\[
 L(x)=1-\frac{(x^2-1)^2}{9}
 =1-\frac{T_4(x)-2T_3(x)+3T_2(x)-4T_1(x)+5T_0(x)}9 .
\]
We have $L\le1$ on the real line and $L(-2)=0$.
Since $x_{q,1}=|b_q|^2-2$, the terms for $k=1$ are bounded
above by those for $\mathbf1_{\mathcal P_0}(q)$. The contribution
for $k\ge2$ is bounded above by $\sum_q1/(q(q-1))$. Thus
\[
 \sum_{q\in\mathcal P_0} q^{-1-u}\ge
      \tfrac23\log(1/u)-O(1).
\]
We also need an interval variant. With the same linear combination
in \eqref{eq:highermean}, the terms for $i=0,1$ have limit $1$
on $X\le k\log q<X+1$ by the same logarithmic derivative argument
as for $i=2,3,4$, using zeta and the first symmetric power.
The upper bound from $k\ge2$ tends to zero by convergence of
$\sum_q(\log q)/(q(q-1))$. Hence
\[
 \liminf_{X\to\infty}\sum_{\substack{q\in\mathcal P_0\\
                  X\le\log q<X+1}}\frac{\log q}{q}\ge\tfrac23.
\]
In particular $\#\{q\in\mathcal P_0:q\le x\}\gg x/\log x$
by taking $X=\log x-1$.

\proofstep{Multiplication by the fixed prime}
For squarefree $m$ supported on $\mathcal P_0$ we have $a_m\ne0$.
At least one of $a_m,a_{pm}$ is transcendental, since their
quotient $a_{pm}/a_m=a_p$ is transcendental. The pairs
$\{m,pm\}$ are disjoint as $m$ varies. Their contribution for
$m$ with at least $j$ prime divisors is bounded below by
\[
 p^{-1-u}\left(\prod_{q\in\mathcal P_0}(1+q^{-1-u})
             -O_j\big((1+\log(1/u))^{j-1}\big)\right).
\]
Indeed the omitted terms with $i<j$ factors have sum at most
$(\sum_q q^{-1-u})^i/i!$, and $\sum_q q^{-1-u}\le\log\zeta(1+u)$.
The logarithm of the product differs from
$\sum_{q\in\mathcal P_0}q^{-1-u}$ by a bounded quantity.
This proves the lower bound. The displayed counting condition
would give $o(u^{-2/3})$ by partial summation, since
\[
 \int_2^\infty x^{-1-u}(\log x)^{-1/3}\,dx
 \le u^{-2/3}\int_0^\infty e^{-v}v^{-1/3}\,dv.
\]
The converse follows from $\mathcal E_j=\varnothing$.

\proofstep{Products of just two primes}
Suppose the last counting condition holds. For any fixed prime $r$,
$\#\{q\le x:\ q\ne r,\ a_{rq}\notin\overline{\Q}\}=o(x/\log x)$
by applying the condition at $rx$.
Choose $q\in\mathcal P_0$ with $a_{pq}$ algebraic. Next choose
$l\in\mathcal P_0$ distinct from $q$ with both $a_{pl}$ and
$a_{ql}$ algebraic, using the bound for $r=p,q$ together.
Then $a_{ql}\ne0$ and
\[
                  a_p^2=\frac{a_{pq}a_{pl}}{a_{ql}},
\]
a contradiction.
\end{proof}

The criterion concerns algebraicity alone. Neither the required
exception estimates nor a common cyclotomic ring follow from the
nonvanishing estimate for $\mathcal P_0$.

\section{A compact criterion using only the absolute traces}
\label{sec:projatom}
\sectionopening{In this section, we show that the comparison of $|b_p|$ with the absolute traces $|\tr r(x_p)|$ of a compact group $H\to U(2)$, together with the limiting law \eqref{eq:projlaw}, already gives cyclotomic integrality once $|\tr r|^2$ has an atom at a nonzero value (Theorem~\ref{th:projatom}). An atom forces finite projective image, and the rotation groups of the sphere reduce the question to the polynomials of Section~\ref{sec:nine}. Corollary~\ref{cor:compactclose} applies this in the situation of Theorem~\ref{th:distance}; it is used in Proposition~\ref{prop:sep}, and the argument is referred to in Sections~\ref{sec:compact}, \ref{sec:selector} and~\ref{sec:toeplitz}.}

The small sets of values in Section~\ref{sec:nine} have a further consequence.
For the algebraicity question one can stop a compact-group
construction before identifying any of its finite quotients
with Galois groups. In fact comparison of absolute values suffices.

\begin{thm}\label{th:projatom}
Suppose $h$ is primitive with bounded good traces. Let $r:H\to U(2)$
be a continuous representation of a compact group with invariant
probability measure $dh$. Put $Y(x)=|\tr r(x)|^2$ and choose
$x_p\in H$ at the good primes. Suppose
\begin{align}
 W_{X,1}(P(Y(x_p)))&\longrightarrow\int_H P(Y(x))\,dh(x)
             &&\text{for each polynomial $P$},\label{eq:projlaw}\\
 \sum_{p\nmid M}\big|\,|b_p|-|\tr r(x_p)|\,\big|p^{-1/2-u}
        &=O(\log(1/u)) &&(u\downarrow0).\label{eq:projerr}
\end{align}
If $Y$ has a positive atom at a nonzero value, all inverse roots
of the $Q_p$ are roots of unity of bounded order, giving
cyclotomic integrality on every degeneracy span.
The atom hypothesis follows already if for some fixed $B$,
\[
 \limsup_{X\to\infty}
 W_{X,1}(\mathbf1_{0<|b_p|,\ H_*(|b_p|^2)\le B})>0 .
\]
Equality of the absolute values outside $O(\sqrt x/\log x)$
exceptions up to $x$ implies \eqref{eq:projerr}.
\end{thm}
\begin{proof}
\proofstep{The atom}
The last assertion follows by partial summation. The weighted
absolute differences in \eqref{eq:projerr} have sums over the
intervals $X\le\log p<X+1$, with weights $\ell_p/p$, tending to
zero. Indeed take $u=1/X$, giving an upper bound
$O((X+1)e^{-X/2}\log X)$ on such an interval. Hence boundedness gives \eqref{eq:projlaw} with
$|b_p|^2$ in place of $Y(x_p)$ by the mean value estimate on
a fixed bounded interval. For the height assertion choose
one nonzero value $c$ of $|b_p|^2$ recurring with positive
lower weight on a subsequence, using the finiteness in
Section~\ref{sec:compact}. Apply the last moment identity to
$(1-(Y-c)^2/A^2)^j$, with $A$ larger than the range of either
variable and $c$. Then let $j\to\infty$ by dominated convergence.
This gives the required atom.

\proofstep{An atom forces finite projective image}
Let $E=\{x:Y(x)=c\}$ have positive measure with $c>0$.
As in Lemma~\ref{lem:atom}, for all $h_0$ near the identity
there is an $x$ with $x,xh_0,xh_0^2\in E$. Indeed the preceding
polynomials approximate the indicator of $E$ in integral
and uniformly equal one on $E$ before translation, so the
same two exceptional-set bounds apply. Diagonalize
$r(h_0)=\diag(\lambda_1,\lambda_2)$ in an orthonormal basis
and write $U=r(x)$ in that basis. The numbers
\[
           \Re\!\left(U_{11}\overline{U_{22}}
                          (\lambda_1/\lambda_2)^j\right),
               \qquad j=0,1,2 ,
\]
are equal by expanding the three squared traces. Both diagonal
entries are nonzero, since in a two-by-two unitary matrix
their moduli agree and the trace is nonzero. A circle of
positive radius has at most two points on a vertical line.
Hence $\lambda_1/\lambda_2$ equals $1$ or $-1$. Near the identity
the latter is impossible. Thus all elements of some neighborhood
act by scalars. This gives an open kernel for the action by
conjugation, of finite index by compactness.

\proofstep{The monomial case}
First consider monomial $\pi$. For finite-order induction
the conclusion follows as in Section~\ref{sec:nine}.
For infinite-order induction, the equidistribution proved in
Section~\ref{sec:intervalcrit} gives a continuous distribution of
$|b_p|^2$ on the split primes, as the pushforward of the angular
measure by $2+2\cos t$. Inert primes have trace zero. More
explicitly, for every continuous function supported away from zero
the split-prime limit is one half the angular integral and the
inert-prime sum vanishes. This disagrees with a law of finite
support, since an open subinterval of $(0,4)$ missing that
support has positive angular preimage. The moment convergence
determines the integrals of continuous functions by uniform polynomial approximation
on a compact interval. The projective finiteness just proved
makes $Y$ finitely valued, a contradiction.

\proofstep{The nonmonomial case}
In the nonmonomial case $\Pi_2$ is cuspidal
by \cite[\S2.2, p.~179]{KS}. Formula \eqref{eq:highermean} for $i=2$ needs
only cuspidality of $\Pi_2$. For bounded good traces the higher
powers in this formula contribute $o(1)$. In fact at large $p$
the inverse roots are uniformly bounded, so the weighted
sum over powers at least two is $O(\ell_p/p^2)$ per prime.
At each smaller unramified $p$ the local self-product has
all inverse roots of modulus strictly less than $p$ by
\cite[\S2.2, p.~6]{TZ}. Thus the tail from that prime also
tends to zero. It follows that
\[
                        \int_H (Y-1)^2\,dh=1 .
\]

Conjugation on the complex space $V$ of traceless two-by-two
matrices has trace $Y-1$ by subtracting the scalar line from
the full matrix space. Let $G$ be its finite image, which has
uniform measure by invariance. Averaging the action of $G$ on
$\mathrm{End}(V)$ gives a projection onto the commuting
endomorphisms of trace $\int_H(Y-1)^2=1$. Thus the only
commuting endomorphisms are scalars. On the real subspace of
traceless Hermitian matrices the action is by rotations. Indeed
unitary conjugation preserves $\tr(A^2)$ there and in an
eigenbasis is a rotation on the real two-plane of off-diagonal
entries fixing the diagonal axis. This action is faithful
since the real subspace spans $V$. It preserves no unoriented
axis, since orthogonal projection onto such a line would give
a nonscalar commuting endomorphism after complexification.

\proofstep{A rotation count}
Count pairs consisting of a nonidentity rotation and a fixed
point on the unit sphere. There are $2(|G|-1)$ pairs. Group the
points into orbits with stabilizer sizes $n_i\ge2$. Counting
again gives
\[
                \sum_i (1-1/n_i)=2-2/|G| .
\]
The group is nontrivial by the absence of an invariant line.
One orbit gives too small a sum, and four give too large a sum.
With two orbits, both stabilizers must have order $|G|$,
which would give an invariant axis. For three in increasing
order, $\sum_i 1/n_i>1$ forces $n_1=2$. If $n_2=2$ then
$|G|=2n_3$ and the third orbit has size two, giving an invariant
line through the difference of its points. Hence $n_2=3$ and
$n_3=3,4$ or $5$.

Every rotation order divides one of these stabilizer orders.
Its angle is the argument of the eigenvalue ratio on the
two-dimensional unitary space, up to sign. Consequently all
values of $Y$ lie in one of
\[
              \{0,1,2,4\},\qquad
              \{0,1,4,(3\pm\sqrt5)/2\}.
\]
For the first set take $P(X)=X^3(X^2-1)(X^2-2)(X^2-4)$,
and for the second take the second polynomial of
Section~\ref{sec:nine}. On $p\equiv1\bmod f$ the trace is real
and $P$ vanishes at both choices of sign of $|\tr r(x_p)|$.
Hence by the derivative bound on a fixed compact interval,
$|P(b_p)|\ll\big|\,|b_p|-|\tr r(x_p)|\,\big|$ there.
Use the rational case of Theorem~\ref{th:nine} with $D=f$.
\end{proof}

\begin{cor}\label{cor:compactclose}
In the situation of Theorem~\ref{th:distance}, the hypotheses
there give cyclotomic integrality for the original primitive
form and all its degeneracy spans, at all indices.
No additional finite quotient property of $K$ is needed for
this assertion.
\end{cor}
\begin{proof}
That theorem gives a common finite group containing the roots
at all sufficiently large good primes. This bounds the good
traces and gives only finitely many squared absolute values
there. The compact realization gives \eqref{eq:projerr} and
the assumed limiting law gives \eqref{eq:projlaw}. Since the
second moment in \eqref{eq:means} tends to one on intervals of
length one and the traces are bounded, some nonzero squared value
has positive limiting upper weight. Apply Theorem~\ref{th:projatom}.
\end{proof}

\section{A finite criterion on the moments of eigenvalue ratios}
\label{sec:toeplitz}
\sectionopening{In this section, we replace the compact group of Section~\ref{sec:projatom} by a finite set $R$ of the unit circle carrying the limiting distribution $\nu$ of the ratios $z_p=\alpha_p/\beta_p$. If the moments $a_j$ of $\nu$ are integers for $5\le j\le\max(9,|R|)$, all inverse roots are roots of unity of bounded order (Theorem~\ref{th:toeplitz}). The proof is a computation with the Toeplitz Gram matrices $G_n=(a_{|j-k|})$ and reduces to Theorem~\ref{th:nine}. Theorem~\ref{th:toeplitz} is used in Section~\ref{sec:cubic}.}

One can replace the compact group by a finite set and a condition
of integrality of scalar moments. Write $z_p=\alpha_p/\beta_p$
at the good primes, with either ordering of the roots. For
$0<u<1$ assign mass $p^{-1-u}/(2\log(1/u))$ to each of $z_p$
and $z_p^{-1}$, counting twice in case of equality. The total
mass tends to one by the Euler logarithm of the zeta function.

\begin{thm}\label{th:toeplitz}
Suppose $h$ is primitive with bounded good traces. Let $R$ be
a finite subset of the unit circle, stable under inversion and
containing $1$. Suppose the pairs $z_p,z_p^{-1}$ belong to $R$
outside $O(\sqrt x/\log x)$ exceptions up to $x$. Suppose that
along a sequence $u\downarrow0$ the masses on $R$ converge to
a probability measure $\nu$ giving each point of $R$ positive
mass. Put
\[
       a_j=\int_R(z^j+z^{-j})\,d\nu(z).
\]
If $a_j$ is an integer for $5\le j\le\max(9,|R|)$, then all
inverse roots of all $Q_p$ are roots of unity of bounded order,
with cyclotomic integrality on every degeneracy span.
\end{thm}

\begin{proof}
\proofstep{The first four moments}
We may suppose that $\Pi_i$ is cuspidal through $i=4$.
Indeed the nonmonomial exceptions and finite-order induction
are covered by Section~\ref{sec:nine}. Infinite-order induction
contradicts the finite support condition by the split-prime
argument of Section~\ref{sec:projatom}. For $i=1,2,3,4$ the self-product
Euler logarithm gives
\[
  \int_R\left|\sum_{k=0}^i z^k\right|^2\,d\nu=1 .
\]
At prime level this is the squared absolute trace for $\Pi_i$
when $z_p\in R$, since the two inverse roots then have modulus
one. The exceptional primes contribute $O(1)$ before
normalization by partial summation and boundedness. All
higher powers also contribute $O(1)$ as in Section~\ref{sec:projatom},
and the pole at one is simple. Expanding the squares and
subtracting consecutive identities gives
\[
                    (a_0,a_1,a_2,a_3,a_4)=(2,-1,0,0,0).
\]

\proofstep{The first nonzero moment after degree four}
The matrix $G_n=(a_{|j-k|})_{0\le j,k\le n}$ is the Gram matrix
of the functions $\sqrt2\,z^j$ in $L^2(\nu)$, by inversion
symmetry. Its rank is at most $|R|$. There must be a first
$t\ge5$ with $a_t\ne0$, with $t\le |R|$, since otherwise
$G_{|R|}$ would be the positive definite tridiagonal matrix
of inner products of the independent vectors $e_j-e_{j+1}$.
Here the $e_j$ are orthonormal. Now
\[
                    1+a_t=\int_R|1+z+\cdots+z^t|^2\,d\nu>0
\]
by the mass at one. Also $a_t\le2$, with equality only if
$z^t=1$ on $R$, which would give $a_{t-1}=a_1$. Hence $a_t=1$.

Realize $G_t$ by the independent vectors
$e_0-e_1,\ldots,e_{t-1}-e_t,e_0+e_t$ in $\R^{t+1}$.
Thus $t+1\le |R|$. Put $c=a_{t+1}$. The projection of the
next vector onto this span has coordinates
\[
           c/2,\quad -c/2,\quad
                \underbrace{-1-c/2,\ldots,-1-c/2}_{t-1}.
\]
Indeed the successive differences are $c,1,0,\ldots,0$ and
the two extreme coordinates sum to $-1$. Thus
\[
                   c^2/2+(t-1)(1+c/2)^2\le2.
\]
The value $-2$ is excluded by the mass at one, and $c\ge0$
is impossible. It follows that $c=-1$ and $5\le t\le7$.

\proofstep{The last determinants}
For $t=7$ one has $\det G_9=-(2a_9+1)^2$, impossible.
For $t=6$ the determinant of $G_8$ is $-2a_8(2a_8+1)$, so
$a_8=0$. For $t=5$ the determinant of $G_7$ is $1-4a_7^2$,
so $a_7=0$. Then $\det G_8=2a_8(1-a_8)$.
We give the four determinant calculations.
Write $v=a_n$. For $S\subset\{0,\ldots,n\}$ let
$D(\varnothing)=1$ and, writing $S=\{s_1<\cdots<s_k\}$, put
\[
 D(S)=\sum_{j=1}^k(-1)^{k+j}a_{|k-1-s_j|}\,
                   D(S\setminus\{s_j\}).
\]
This is the expansion of the determinant of the submatrix of $G_n$
with lines $0,\ldots,k-1$ and columns $S$ along its last line.
The three entries for $v=-1,0,1$ from this recursion determine
the determinant since only two corners depend on $v$.
\[
\begin{array}{cc|rrr}
 t&n&-1&0&1\\\hline
 7&9&-1&-1&-9\\
 6&8&-2&0&-6\\
 5&7&-3&1&-3\\
 5&8&-4&0&0
\end{array}
\]
In the case $(t,n)=(5,8)$ we have $a_7=0$.

Put $\Phi_j(X)=1+X+\cdots+X^{j-1}$ for $j=3,5$. In the
three remaining cases the following polynomials have their
coefficient vectors, in ascending order, in the kernel of
$G_8$, as is verified by multiplication.
\[
\begin{array}{cc|l}
 t&a_8&\text{polynomial}\\\hline
 5&0& X^8+X^7-X^5-X^4-X^3+X+1\\
 5&1& (X^2-1)(X^2+1)\Phi_5(X)\\
 6&0& (X^2-1)\Phi_3(X)\Phi_5(X)
\end{array}
\]
The Gram identity implies vanishing on all of $R$. The first
polynomial does not vanish at $1$. The other two give respectively
orders in $\{1,2,4,5\}$ and $\{1,2,3,5\}$. Since
$|b_p|^2=2+z_p+z_p^{-1}$, the first of these uses the
polynomial
\[
                 X(X^2-2)(X^2-4)(X^4-3X^2+1)
\]
on the progression $p\equiv1\bmod f$ of Section~\ref{sec:nine}.
The second uses the corresponding polynomial with $X^2-1$
in place of $X^2-2$. Apply the rational case of
Theorem~\ref{th:nine}.
\end{proof}

The masses themselves in the case of cuspidal lifts through
four are determined. Writing $x=z+z^{-1}$, the moments of
$x$ of degrees zero through four are $1,-1,2,-3,6$.
\[
\begin{array}{c|ccccc}
 & x=2 & -2 & c & (-1+\sqrt5)/2 & (-1-\sqrt5)/2\\\hline
 c=0&1/40&1/8&1/4&(3-\sqrt5)/10&(3+\sqrt5)/10\\
 c=-1&1/60&1/4&1/3&1/5&1/5
\end{array}
\]
Substitution checks the five moments and the Vandermonde
determinant gives uniqueness, allowing zero masses initially.

\paragraph{What the extra integrality means.}
If there are only finitely many exceptional primes, one
sufficient analytic condition in the cuspidal case is
meromorphy near $s=1$ of
\[
             \prod_{p\notin S}\prod_{k=-j}^j
                    (1-z_p^k p^{-s})^{-1},
              \qquad 5\le j\le\max(9,|R|),
\]
where $S$ includes all exceptions and all bad primes.
These are the normalized even symmetric products at the
remaining primes. Their real Euler logarithms divided by
$\log(1/u)$ at $s=1+u$ tend along the chosen sequence to
$1+a_1+\cdots+a_j$ by absolute convergence of the terms
of order at least two at $s=1$. Meromorphy makes the limit
the signed pole order. Successive differences give the stated
integrality. Neither that meromorphy nor full support, including
an atom at $1$, is assumed to be automatic.

For example, the first four conditions on the moments alone
allow very different laws. On the $23$rd roots of unity put
masses
\[
          \frac{1-\cos(2\pi k/23)+\epsilon\cos(10\pi k/23)}{23},
          \qquad 0\le k<23,\qquad
          0<\epsilon<1-\cos(2\pi/23).
\]
They are positive, symmetric and sum to one. Finite Fourier
orthogonality gives $(a_1,a_2,a_3,a_4)=(-1,0,0,0)$ but
$a_5=\epsilon$. This is a probability example only.
\section{A variational estimate for the dimension of the limit functions}
\label{sec:ranktest}
\sectionopening{In this section, we return to the two estimates of Section~\ref{sec:selector} and give an explicit sufficient condition for the first one, Hypothesis~\ref{hyp:rank}. It is formulated as Hypothesis~\ref{hyp:score} on a sequence of numbers $C_e$, and Proposition~\ref{prop:scorerank} bounds $\dim_\R V$ under it. In Subsection~\ref{sec:r7_maximum} we derive the inequalities of Hypothesis~\ref{hyp:score} from maximization problems on a metric space (Lemmas~\ref{lem:r7_strongmax}, \ref{lem:r7_lastindex} and~\ref{lem:r7_sums}), and in Subsection~\ref{sec:r7_firstmove} we obtain a first displacement \eqref{eq:firstmove} (Lemma~\ref{lem:r7_firstmove}). Proposition~\ref{prop:scorerank} is used in Proposition~\ref{prop:sep}; \eqref{eq:rankbase}, \eqref{eq:ranklower} and \eqref{eq:strongmax} are used again in Sections~\ref{sec:null} and~\ref{sec:partialdigits}.}

The condition uses maximization problems indexed by the length of a
binary expansion. The upper bound comes from the squared norm of a
vector of probabilities, not from counting possible values point by
point. The estimates linking this model to the elements $x_p$ are
additional hypotheses.

Fix one of the arrays in Hypothesis~\ref{hyp:rank} and let $V$
be the real span in that hypothesis, before taking any closure.
Regard functions on $Z$ modulo equality almost everywhere and
use locally bounded measurable representatives.
Take positive constants $C_*,D_0,L_0\ge1$.
For arbitrarily large integers $N$ set
\begin{equation}\label{eq:rankbase}
 B=N+\lceil\sqrt N\rceil,\qquad b=2^B,\qquad
 n=\lceil C_* I B\log 2\rceil .
\end{equation}
Here $I\to\infty$ with $N$ fixed. In particular
$2^N b^j\le\exp(n/C_*)$ for $0\le j<I$. This choice keeps
$n/(NI)$ bounded while making $2^N/b$ small.

Use a nonnegative continuous compactly supported function $\kappa$
on $Z$ with $\int\kappa\,dz=1$. Write $d\lambda=\kappa\,dz$.
The variable $x$ ranges over $\{0,1\}^{\Z_{>0}}$. A shift is a
measurable function of $z$ and finitely many coordinates of $x$
with values in $\R/\Z$. Write $U_l(x)$ for $2^{-N}$ times the
integer whose binary expansion is given by the coordinates
$x_{(l-1)N+1},\ldots,x_{lN}$. Thus $U_l$ takes values in $[0,1)$,
and these blocks of coordinates are disjoint for different $l$.
Given any finite family $\psi_1,\ldots,\psi_r$ in $V$, put
\[
             G(z,x)=\sum_{l=1}^r U_l(x)\psi_l(z).
\]
We use $G$ as a real function before reducing modulo one.

\begin{hyp}\label{hyp:score}
For the stated $N$, each $\kappa$ and each fixed family as above,
there exist, for arbitrarily large $I$, real numbers
$C_e(\Delta_0,\ldots,\Delta_e)$ for shifts at the indices
$0,\ldots,e$, $0\le e<I$. Set $C_{-1}=0$ and denote
$C_e(0,\ldots,0,G)$ by $C_e[G]$. All errors $o(1)$ below
tend to zero with $I$, uniformly in $e$, with $N,\kappa,r$
and the functions fixed.
\begin{enumerate}
\item At zero the full sequence admits a comparison
\begin{equation}\label{eq:ranklower}
 C_{I-1}(0)\ge\sup_{t\ge0}(2tu-t^2v)-o(I),
 \qquad u\ge\tau_N I,\qquad 0<v\le I+2D_0 n/N ,
\end{equation}
where $\tau_N\to\tau>0$ is independent of $\kappa$ and the family.
\item For changes before the last index, with $\Delta_e=\Delta'_e$,
\[
 |C_e(\Delta)-C_e(\Delta')|\le
 L_0\sum_{j<e}\int
  \left(2^N\sup_x\|\Delta_j(z,x)-\Delta'_j(z,x)\|_{\Z}\right)^{1/3}
 d\lambda(z)+o(1).
\]
\item Take disjoint measurable sets $E_l$ on each of which
$\sup_x\|G(z,x)-U_l(x)\|_{\Z}\le 2^{-N}$. Write
$w_l=\lambda(E_l)$, $\beta=1-\sum w_l$. For each $e$ there
exist $d\ge0$ and real numbers $H,R$ with
\begin{align}
 C_e[G]&\le H+2R+o(1),&
 H&\le C_{e-1}(0)-d^2, \label{eq:rankdelete}\\
 R&\le \|w\|_2 d+L_0(\beta+N^{-1/2})+o(1).\label{eq:rankterminal}
\end{align}
\item The shifts from the family satisfy
\begin{equation}\label{eq:keepV}
 C_e(0)\le C_e\big((b^{j-e}G\bmod1)_{0\le j\le e}\big)+o(1).
\end{equation}
\end{enumerate}
\end{hyp}
It suffices to define the numbers at the three arguments used for each
$e$, with the second comparison only for the last two. A common
auxiliary parameter in the definition of the numbers $C_e$, if used,
must stay the same on passing from $e$ to $e-1$.

\begin{prop}\label{prop:scorerank}
Under Hypothesis~\ref{hyp:score},
\[
                  \dim_\R V\le\frac{1+2D_0 C_*\log 2}{\tau^2}.
\]
In particular, if the hypothesis holds separately for each array,
Hypothesis~\ref{hyp:rank} follows.
\end{prop}
\begin{proof}
\proofstep{Sets on which $G$ is close to $U_l$}
Take $r$ independent functions $\phi_j\in V$, and write $\phi$ for
their column. The essential range of $\phi$ spans $\R^r$. Indeed
the complement of the essential range is a union of open balls
with null inverse image, and a countable base gives a countable
such union. A functional annihilating the range would give a
linear dependence almost everywhere. Form an invertible matrix
from $r$ points of the essential range as columns, and take
$\psi$ to be its inverse applied to $\phi$. The essential range
of $\psi$ contains every coordinate vector $\mathbf e_l$. Thus
there are disjoint relatively compact measurable sets $E_l$
of positive measure on which
$\|\psi-\mathbf e_l\|_\infty<2^{-N}/r$. To get relative
compactness intersect with sufficiently large compact strips.
These sets satisfy the hypothesis of \eqref{eq:rankterminal},
and $\sup_x|G|\le 1+2^{-N}$ on their union.

\proofstep{Concentrating $\kappa$}
Take a sequence of $\kappa$ converging in $L^1(dz)$ to
$\sum_l \mathbf1_{E_l}/(r\,\operatorname{vol}(E_l))$, with
support in one fixed compact strip. On a compact
metric strip every Borel set can be enclosed between a closed
and an open set of arbitrarily small measure difference. The
class with this property contains closed sets by shrinking
neighborhoods, is closed under complements, and is closed under
countable unions by taking summable errors and a finite inner
union using continuity of measure. This also suffices for the
completion up to a null set. Interpolate by distances between the
closed set and the complement of the open set, cutting off
continuously outside a larger strip and normalizing the resulting
sum. Thus $w_l\to1/r$ and $\beta\to0$. Moreover
\[
                 \limsup_\kappa\int\sup_x |G|^{1/3}\,d\lambda
                       \le(1+2^{-N})^{1/3}
\]
along this sequence. Indeed let $K\times[-T,T]$ be the compact strip containing
the supports and put $\kappa_\infty=\sum_l \mathbf1_{E_l}/(r\operatorname{vol}(E_l))$
and $\vartheta(z)=\sup_x|G(z,x)|^{1/3}$. Since $G$ depends on finitely many
coordinates of $x$, the supremum is a maximum of finitely many measurable
functions, so $\vartheta$ is measurable. Since $0\le U_l<1$,
\[
 \vartheta(z)^3\le M(z):=\sum_{l=1}^r|\psi_l(z)|,
\]
and $M$ is locally bounded, each $\psi_l$ being a finite linear
combination of locally bounded representatives of elements of $V$.
Hence $\vartheta\le M_0:=\sup_{K\times[-T,T]}M^{1/3}<\infty$ there, and
\[
 \Big|\int \vartheta\,\kappa\,dz-\int \vartheta\,\kappa_\infty\,dz\Big|\le M_0\|\kappa-\kappa_\infty\|_{L^1}\to0 .
\]
Finally $\kappa_\infty$ is a probability density supported on $\bigcup_l E_l$,
where $\sup_x|G|\le1+2^{-N}$, so $\int \vartheta\,\kappa_\infty\,dz\le(1+2^{-N})^{1/3}$.

\proofstep{Summing over $e$}
First fix $\kappa$. By \eqref{eq:rankdelete} and
\eqref{eq:rankterminal}, keeping the negative square,
\[
 C_e[G]-C_{e-1}(0)\le
        \sum_l w_l^2+2L_0(\beta+N^{-1/2})+o(1)
\]
since $2\|w\|_2d-d^2\le\|w\|_2^2$.
Using \eqref{eq:keepV} and the comparison before the last index,
we may replace $C_e[G]$ on the left by $C_e(0)$ with an additional
error at most
\[
         L_0\frac{2^{(N-B)/3}}{1-2^{-B/3}}
               \int\sup_x |G|^{1/3}\,d\lambda+o(1).
\]
Indeed use $\|b^{j-e}G\|_{\Z}\le b^{j-e}|G|$ and sum a geometric
series. Sum over $e$, divide by $I$, and use
\eqref{eq:ranklower} at $t=u/v$ for large $N$.
Let $I\to\infty$, then concentrate $\kappa$ as above. We get
\[
 \frac{\tau_N^2}{1+2D_0 C_*(B/N)\log 2}
 \le \frac1r+\frac{2L_0}{\sqrt N}+
    L_0\frac{2^{(N-B)/3}}{1-2^{-B/3}}(1+2^{-N})^{1/3}.
\]
Letting $N\to\infty$ along the stated sequence proves the claim.
The order of limits allows all rates in $I$ to deteriorate with
the height of the concentrating kernels.
\end{proof}

\subsection{The inequalities at a maximum}\label{sec:r7_maximum}
\sectionopening{In this subsection, we give more elementary conditions which imply the estimates of Hypothesis~\ref{hyp:score}, and explain why a squared distance is useful. The basic inequality \eqref{eq:strongmax} at a maximum (Lemma~\ref{lem:r7_strongmax}) gives \eqref{eq:ranklower} and \eqref{eq:rankdelete}--\eqref{eq:rankterminal}; Lemma~\ref{lem:r7_lastindex} gives the comparison before the last index, and Lemma~\ref{lem:r7_sums} reduces \eqref{eq:keepV} to generators. The inequality \eqref{eq:strongmax} is used again in Subsection~\ref{sec:r7_firstmove} and Section~\ref{sec:partialdigits}.}

On a pointed
metric space write $\|y\|=d(0,y)$ and
\[
            [y,x]=(\|y\|^2+\|x\|^2-d(y,x)^2)/2 .
\]
For every set of retained indices $J$ and shifts on them put
\[
 g(y)=\sum_{j\in J} R_j(\Delta_j,y)-P(y),
\]
with the same function $P$ under deletion. Take $P\ge0$, $P(0)=0$
with zero admissible.

\begin{lem}\label{lem:r7_strongmax}
Suppose there is a point
$Y$ such that $g(Y)=\|Y\|^2$ and $g(y)\le[Y,y]$ for all admissible
$y$, the admissible set being common and containing $Y$.
Define $C(g)=\|Y\|^2$ and take the empty value zero. Then for all
admissible $y$
\begin{equation}\label{eq:strongmax}
  2g(y)-\|y\|^2\le C(g)-d(y,Y)^2 ,
\end{equation}
with equality at $Y$. On a convex subset of a real Hilbert space
the same inequality holds whenever $g$ is concave and $Y$
maximizes $2g(y)-\|y\|^2$, with $C(g)$ that maximum.
\end{lem}

\begin{proof}
In the first case $2g(y)-\|y\|^2\le2[Y,y]-\|y\|^2=\|Y\|^2-d(y,Y)^2$,
with equality at $y=Y$ since $g(Y)=\|Y\|^2$.
In the Hilbert space case put $f(y)=2g(y)-\|y\|^2$.
By maximality, concavity of $g$ and the squared norm identity,
for $0<s<1$ we have
\[
 f(Y)\ge f((1-s)Y+sy)
 \ge (1-s)f(Y)+s f(y)+s(1-s)\|Y-y\|^2 .
\]
Subtract $(1-s)f(Y)$, divide by $s$ and let $s\downarrow0$.
\end{proof}

For \eqref{eq:ranklower} it suffices to have points $y_t$
at zero shifts with $g(y_t)\ge t\tau_N I$ and
$\|y_t\|^2\le t^2(I+2D_0n/N)$. In a Hilbert space the norm
bound follows for $y_t=t(\sum_j v_j+w)$ with $I$ mutually
orthogonal unit vectors and a perpendicular $w$ of norm squared
at most $2D_0n/N$. The lower bound for $g(y_t)$ is an additional
requirement. For example, if each of the $I$ terms $R_j(0,y_t)$ is
at least $t((3/4)^2-1/16)$ after subtraction of its part of $P(y_t)$,
then $\tau_N=1/2$.

Deleting the last term gives $g_-$ with optimizer $Y_-$.
Use \eqref{eq:strongmax} for $g_-$ at $y=Y$ to obtain
\eqref{eq:rankdelete} with $d=d(Y,Y_-)$, $H=2g_-(Y)-\|Y\|^2$
and $R=R_e(G,Y)$. If $R$ is bounded by
$\sum_l w_l c_l$ plus the stated errors with
$\sum_l c_l^2\le d^2$, then \eqref{eq:rankterminal} follows
by Cauchy--Schwarz. Such a bound on the $c_l$ holds, for example,
if they are coordinates of $Y-Y_-$ in orthonormal directions
in a Hilbert space. It also suffices to have a point $A$ and
another point $A'$ with $d(A,A')=\|w\|_2$,
$[A,Y_-]=[A',Y_-]$ and
\[
 |[A,Y]-[A',Y]-[A,Y_-]+[A',Y_-]|
                      \le d(A,A')d(Y,Y_-),
\]
with $R\le [A,Y]-[A',Y]$ plus the errors. This formulation
uses only the indicated inequality on four points.

\begin{lem}\label{lem:r7_lastindex}
In the situation of Lemma~\ref{lem:r7_strongmax}, fix $j$ and all
other shifts, and let $Y'$ maximize after deleting $j$.
Suppose each $R_j(\Delta,y)$ is one-Lipschitz in $y$ and
vanishes at $Y'$. Suppose further that for
$D(y)=R_j(\Delta,y)-R_j(\Delta',y)$ one has
\[
 |D(y)-D(Y')|\le
 \frac{L_0}2 d(y,Y')\int
 (2^N\sup_x\|\Delta(z,x)-\Delta'(z,x)\|_{\Z})^{1/3}\,d\lambda(z).
\]
Then, with $Y$ the maximizer for the shift $\Delta$ at $j$,
\[
     d(Y,Y')^2\le R_j(\Delta,Y)-R_j(\Delta,Y')\le d(Y,Y'),
\]
so $d(Y,Y')\le1$ for either choice of shift. The two maxima for
$\Delta$ and $\Delta'$ differ by at most twice the larger of the
two values $|D|$ at the two maximizers.
\end{lem}

\begin{proof}
Write $f_-$ for the objective after deletion and
$f=f_-+2R_j(\Delta,\cdot)$ for the original objective.
By \eqref{eq:strongmax},
\[
 2d(Y,Y')^2\le f(Y)-f(Y')+f_-(Y')-f_-(Y)
 =2\big(R_j(\Delta,Y)-R_j(\Delta,Y')\big).
\]
The other inequality follows from the Lipschitz bound.
Evaluating one
objective at the maximizer of the other bounds the change of
the maximum by twice the larger of the two absolute values of
$D$ there.
\end{proof}

By Lemma~\ref{lem:r7_lastindex} and the bound on $D$, changing the
shifts one at a time gives the stated
sum in the comparison before the last index.
All these implications apply separately for each fixed $I$ and $e$.
For fixed $I$ and a fixed finite comparison, errors tending to
zero in a preliminary limit may be discarded before taking $I$
large.

Finally it suffices to prove \eqref{eq:keepV} on generators
if one can control shifts starting at a nearly optimal value.
More precisely, fix $N,\kappa$ and the families to be combined.
Use one common family of numbers $C_e$ and a common unbounded sequence
of $I$ for the comparisons being combined.
For a family $\Delta$ of shifts at all $e<I$ require for every
$\epsilon>0$ some $\eta>0$ such that for all sufficiently large
$I$ and all $e<I$,
\[
 C_e(\delta)\ge C_e(0)-\eta
     \quad\Longrightarrow\quad
 C_e(\delta+\Delta)\ge C_e(0)-\epsilon .
\]

\begin{lem}\label{lem:r7_sums}
If two families of shifts satisfy the condition just displayed,
then so does their sum.
\end{lem}

\begin{proof}
For the sum of two families first choose $\eta$ for the second,
then use it in place of $\epsilon$ for the first.
\end{proof}

By Lemma~\ref{lem:r7_sums} the condition is closed under finite sums.
Thus it suffices to handle separately
each possible function, each right translation, real multiplier
and single block $U_l$. The implication with the initial
$\delta$ arbitrary is important in this reduction.

\subsection{A first displacement}\label{sec:r7_firstmove}
\sectionopening{In this subsection, we show that the lower comparison \eqref{eq:ranklower} with fixed $N$ produces an index $e$ with $R_e(0,Y)\ge c_0/2$ at the maximizer, and hence the displacement bound \eqref{eq:firstmove} for a suitable isometry (Lemma~\ref{lem:r7_firstmove}). This concerns the other estimate of Section~\ref{sec:selector}, and \eqref{eq:firstmove} is the starting point of Subsection~\ref{sec:r7_keep}.}

One may also take, for example,
$b=2$ and $n=\lceil C_*(N+I)\log2\rceil$ instead of
\eqref{eq:rankbase}, provided the lower bound for $g(y_t)$ holds at
this size too and $\|y_t\|^2\le t^2(I+2D_0n/N)$ as before.
The same size condition $2^N b^j\le\exp(n/C_*)$ holds for $j<I$.
For either choice of parameters the comparison \eqref{eq:ranklower}
gives, for fixed sufficiently large $N$,
\[
 \frac1I\sum_{e=0}^{I-1}(C_e(0)-C_{e-1}(0))
 =\frac{C_{I-1}(0)}I
 \ge \frac{\tau_N^2}{1+2D_0 n/(NI)}-o(1).
\]
As $I\to\infty$ the ratio $n/(NI)$ tends to $C_*\log 2/N$
for $b=2$ and to $C_*B\log 2/N$ for \eqref{eq:rankbase}.
Since $\tau_N\to\tau>0$ and $B/N\to1$, we may take
$c_0=\tau^2/(2+4D_0C_*\log 2)$ for large $N$ and then large
$I$ along the available sequence. The threshold for $I$ may
depend on $\kappa$. Fix an $e$ attaining an increment at least $c_0$.

\begin{lem}\label{lem:r7_firstmove}
Let $e$ be an index with $C_e(0)-C_{e-1}(0)\ge c_0$, in the setting
of Lemma~\ref{lem:r7_strongmax}, and let $Y$ be the corresponding
maximizer. Then
\[
 R_e(0,Y)\ge c_0/2 .
\]
Suppose an isometry
$\gamma$ satisfies $R_e(U_1,\gamma Y)=R_e(0,Y)$, with
$R_e(U_1,Y)\le\epsilon_N$ and $R_e(U_1,\cdot)$ one-Lipschitz.
Then
\begin{equation}\label{eq:firstmove}
                    d(Y,\gamma Y)\ge c_0/2-\epsilon_N .
\end{equation}
\end{lem}

\begin{proof}
Let $Y_-$ maximize the objective after deleting $e$.
Evaluating that objective at $Y$ in \eqref{eq:strongmax} gives
\[
 C_e(0)-2R_e(0,Y)\le C_{e-1}(0)-d(Y,Y_-)^2 .
\]
Thus $2R_e(0,Y)\ge c_0+d(Y,Y_-)^2$.
For the second,
$c_0/2\le R_e(U_1,\gamma Y)\le R_e(U_1,Y)+d(Y,\gamma Y)
\le\epsilon_N+d(Y,\gamma Y)$.
\end{proof}

In terms of binary expansions the relevant simultaneous
change is explicit. Write $U_1=j/2^N$. On the coordinate blocks of
residues modulo $2^{N+e}$, indexed by $0\le k\le e$, add $2^k j$
modulo $2^{N+e}$, leaving fixed the independent block which determines
$j$. This is a permutation with inverse subtraction, and
the change of the last fraction modulo one is exactly $U_1$.
The induced action and the conditions on $R_e(U_1,\cdot)$ at $Y$ and
$\gamma Y$ are additional
requirements. In particular \eqref{eq:firstmove} alone gives
no information on whether this displacement survives passage
to a quotient at a prime.

\section{Separation of real frequencies at translated heights}
\label{sec:separation}
\sectionopening{In this section, we formulate a separation condition for real frequencies at translated heights, Hypothesis~\ref{hyp:sep}, which contains no metric, and prove that it implies Hypothesis~\ref{hyp:metric} (Proposition~\ref{prop:sep}). In Subsection~\ref{sec:r7_keep} we show that two estimates on successive levels keep the displacement \eqref{eq:firstmove} after reduction at one prime (Lemmas~\ref{lem:r7_retained} and~\ref{lem:r7_baseretain}), and in Subsection~\ref{sec:r7_action} we show that these estimates, together with estimates for a lattice action, imply Hypothesis~\ref{hyp:sep} (Proposition~\ref{prop:r7_freqsep}). The displacement estimates of this section are referred to in Sections~\ref{sec:null} and~\ref{sec:partialdigits}.}

Use $F,\mathcal W,w,d$ of Section~\ref{sec:selector}, writing
$w(1)$ for the coordinates of $F$. For real $s,t$ put
\begin{align*}
 A_i^*(s)&=\sum_q\mu(q)\int_K\mathbf1_U(z_{i,q,h})
                  \mathbf1_{\{\|s A_q-a\|_{\Z}>\rho a\}}\,dh,\\
 B_{i,k}^*(t)&=\sum_{|\ell_q-X_i+k\ell_p|\le W}
                 \mu(q)\mathbf1_{\{\|t A_q\|_{\Z}>\delta\}}.
\end{align*}
Take $L_i=\exp(X_i^{3/2})$ at positive $X_i$.

\begin{hyp}\label{hyp:sep}
For some $0<\rho<1/4$ and each $U,X_i$ as in
Hypothesis~\ref{hyp:metric} there are $0<a<1/2$ and $W>0$
such that for at least three distinct $p$ there are $\delta,\eta>0$
with the following property for all sufficiently large $i$.
If $0\le k,l\le X_i/(4\ell_p)$ are integers, $|s|,|t|,|v|\le L_i$
and $A_i^*(s),B_{i,k}^*(t),B_{i,l}^*(v)<\eta$, then
\begin{equation}\label{eq:freqsep}
         \|sF-t R_{x_p^{-k}}F-v R_{x_p^{-l}}F\|_\infty>\rho a .
\end{equation}
\end{hyp}

\begin{prop}\label{prop:sep}
Hypothesis~\ref{hyp:sep} implies Hypothesis~\ref{hyp:metric}.
In particular, in the setting of Section~\ref{sec:selector}, the
variational hypotheses for all the arrays together with this
separation imply cyclotomic integrality at every prime.
\end{prop}
\begin{proof}
\proofstep{A metric on the lattice}
Let $H_i=2^{\lfloor X_i^2\rfloor}$. In the lattice $\Z^d$ take
the symmetric set of all $m$ such that
\[
 \|m-H_i t w(x_p^{-k})\|_\infty\le 2
\]
for some $|t|\le L_i$, $k$ in the indicated range and
$B_{i,k}^*(t)<\eta$. This set contains zero. Use the minimum
number of these generators needed to express a difference
of lattice points as their distance, truncating at three.
Concatenation gives the triangle inequality, and the unit
coordinate vectors belong to the set. Let the action be
translation and take all base points to be zero, $h_i=1$,
$g_i=x_p$. For a fixed $v'\in\mathcal O_E$ and
$|s_i|\le e^{O(X_i)}$, eventually $|s_i v'|\le L_i$. Thus
\eqref{eq:silentcost} gives displacement at most one for
every allowed rounding and each fixed $k$.

\proofstep{Displacement three}
On the other hand, if $\|m-H_i s_i w(1)\|_\infty\le2$
and $A_i^*(s_i)<\eta$, a representation of $m$ by two generators
would give
\[
 \|s_iF-tR_{x_p^{-k}}F-vR_{x_p^{-l}}F\|_\infty
             \le 6C_{\mathcal W}/H_i ,
\]
where $C_{\mathcal W}$ is the sum of the supremum norms of
the basis functions. This contradicts \eqref{eq:freqsep} for
large $i$. Thus \eqref{eq:audiblecost} gives displacement
three. This proves the metric assertion with $\epsilon=1$.
Apply Proposition~\ref{prop:scorerank}, Theorem~\ref{th:distance}
and Corollary~\ref{cor:compactclose}.
\end{proof}

\subsection{Keeping the displacement after reducing at one prime}\label{sec:r7_keep}
\sectionopening{In this subsection, we show that two estimates \eqref{eq:baseretain} and \eqref{eq:stepretain}, at a fixed initial level and from one level to the next, give the bound \eqref{eq:retained} for the expected decrease of the displacement after reduction at one prime (Lemma~\ref{lem:r7_retained}). We also give sufficient conditions for \eqref{eq:baseretain} (Lemma~\ref{lem:r7_baseretain}). The bound \eqref{eq:retained} is used in the proof of Proposition~\ref{prop:r7_freqsep}.}

One must choose a fixed initial
level $m$ before choosing the prime at which reduction will be made.

Fix an isometry $\gamma$ as in \eqref{eq:firstmove} with
displacement at least $c>0$. Suppose there are random
nonnegative displacements $D_{j,p}(y,\Delta)$ at level $j$,
height $y$ and depth $\Delta>0$ after reduction at $p$.
Write
\[
             E_j(p,y,\Delta)=
                \mathbb E(c-D_{j,p}(y,\Delta))_+ .
\]
The probability spaces can vary.

\begin{lem}\label{lem:r7_retained}
Suppose the following two estimates hold.
\begin{enumerate}
\item For every $\epsilon>0$ and all sufficiently large fixed
$m$, for all sufficiently large primes $p$ depending on $m$,
and for all sufficiently large $y'$ depending on $m,p$,
\begin{equation}\label{eq:baseretain}
 E_m(p,y'+r\ell_p,\Delta)\le\epsilon
        \qquad (r\in\Z_{\ge0},\ \Delta\ge \ell_p e^{y'}).
\end{equation}
\item There is $A$ such that for all sufficiently large $j$
and all sufficiently large primes $p$, with independent
thresholds, $y'\ge j^{1/4}$ and $y'>\ell_p+A$ imply
\begin{equation}\label{eq:stepretain}
 E_{j+1}(p,y'+r\ell_p,\Delta)
   \le E_j(p,y'+r\ell_p,\Delta)+j^{-1}-(j+1)^{-1}
\end{equation}
for the same range of $r,\Delta$.
\end{enumerate}
Then for each $\epsilon>0$, every sufficiently large prime $p$
and every sufficiently large $X$ depending on $p$ we have
\begin{equation}\label{eq:retained}
 E_n(p,\xi,\Delta)\le 2\epsilon,\qquad
 n=\lfloor X^2\rfloor,\quad \xi=X-1/2,\quad \Delta=e^{2\xi/3}.
\end{equation}
\end{lem}

\begin{proof}
Choose $m$ past both thresholds with $1/m\le\epsilon$,
then $p$ past both prime thresholds. Put
$r=\lfloor2\xi/(3\ell_p)\rfloor$ and $y'=\xi-r\ell_p$. Thus
\[
      \xi/3\le y'<\xi/3+\ell_p,\qquad
      \ell_p e^{y'}\le\Delta
\]
for large $X$. Since $n^{1/4}\le\sqrt X$, all conditions hold
for $m\le j<n$ with the same data. Summing proves
\eqref{eq:retained}.
\end{proof}

Using \eqref{eq:baseretain} directly at
$m=n$ would not justify a fixed choice of $p$.

\begin{lem}\label{lem:r7_baseretain}
Let $H\ge0$. Suppose that at height $y'$ an ambient displacement is
at least $c$, and that its reduction at $\Delta'=\ell_p e^{y'}m^{-H}$
is pointwise no larger, with expected decrease at most
$C(e^{y'}/\Delta')^{1/2}$. Suppose also that reduced distances
increase weakly with depth. Suppose that the reductions at heights
$y',y'+r\ell_p$ can be coupled so that the base points are at expected
distance at most $1/m$ at depth $\Delta'$ and the same isometry
acts on both. Then
\[
     E_m(p,y'+r\ell_p,\Delta)
        \le C\sqrt{m^H/\ell_p}+2/m
\]
for $\Delta\ge\ell_p e^{y'}$.
\end{lem}

\begin{proof}
Write $x,x'$ for the coupled points at depth $\Delta'$,
$T$ for the common isometry, and $d_T(x)=d(x,Tx)$.
The triangle inequality gives $|d_T(x)-d_T(x')|\le2d(x,x')$.
Since $\Delta\ge\Delta'$, monotonicity and the Lipschitz
bound for $u\mapsto(c-u)_+$ give
\[
 E_m(p,y'+r\ell_p,\Delta)
 \le \mathbb E(c-d_T(x))_+ + 2\mathbb E d(x,x').
\]
The first term is at most the expected decrease from the
ambient displacement, which is bounded by $C\sqrt{m^H/\ell_p}$.
The second is at most $2/m$.
\end{proof}

Lemma~\ref{lem:r7_baseretain} gives \eqref{eq:baseretain}
in the required order. Likewise, for \eqref{eq:stepretain} it
suffices to couple two successive reductions at the given
height and depth with expected positive decrease of displacement
at most $1/(j(j+1))$. These comparisons concern the reduction
itself and do not follow from the variational bound on the
unreduced space.

\subsection{What is needed of the action on the prime data}\label{sec:r7_action}
\sectionopening{In this subsection, we derive \eqref{eq:freqsep} from the estimates of Subsection~\ref{sec:r7_keep}, with the sizes of the errors and the uniformity required: under estimates for a lattice action on the probability spaces of the reductions, Hypothesis~\ref{hyp:sep} holds (Proposition~\ref{prop:r7_freqsep}).}

Suppose $N\ge2$, $c>0$ and $C\ge1$ are fixed independently of
$U,X_i$. For each $U,X_i$ allow a choice of $e\ge0$ and $W>0$,
and take $a=2^{-N-e}$. Suppose that
\eqref{eq:baseretain}--\eqref{eq:stepretain} hold with this $c$.
For $X=X_i$ use $n,\xi,\Delta$ of \eqref{eq:retained}.
For all sufficiently large $p$ and then all sufficiently large $i$
suppose the following data are available on the probability
space of $D_{n,p}(\xi,\Delta)$.
\begin{enumerate}
\item A metric with a lattice action $T$ by isometries and
base points $P_k$ for $0\le k\le X/(4\ell_p)$, with
$\mathbb E d(P_0,P_k)\le1/n$. For example it suffices that this
hold whenever $\xi-k\ell_p\ge n^{1/4}$ and
\[
                 \Delta\le n^{-H}\ell_p e^{\xi-k\ell_p}
\]
for fixed $H$, since $\xi/3-k\ell_p\ge X/12-1/6$.
\item An event $\Omega$ of probability at least $\sigma>0$
and a linear map $\mathcal L:\mathcal W\to\R^D$, both allowed
to depend on the data, with $\sigma$ independent of $i,p$.
Pointwise on $\Omega$, for $|t|\le L_i$ and each integer vector
$m$ within two in maximum norm of
$2^n\mathcal L(t R_{x_p^{-k}}F)$, require
\[
 d(T(m)P_k,P_k)\le
  C\sum_{j=0}^e(2^{2N+j}\delta)^{1/3}
               +C' B_{i,k}^*(t)+o(1).
\]

\item For each $G\in\mathcal W$ with
$\|G-sF\|_\infty\le\rho a$, $|s|\le L_i$, require on $\Omega$,
for integer $m$ within two of $2^n\mathcal L(G)$,
\[
 D_{n,p}(\xi,\Delta)\le d(T(m)P_0,P_0)+
 C\sum_{j=0}^e(2^{2N+j}2\rho a)^{1/3}
                       + C' A_i^*(s)+o(1).
\]
\end{enumerate}
Choose $\sigma$ before $p$, and $C'$ before $\eta$.
The constant $C'$ may depend on $p,U,X_\bullet,e$. The remainders
are uniform for the indicated vectors and indices as $i\to\infty$.
The second and third estimates are required for the sufficiently
small $\rho$ and $\delta$ chosen below. The linear map may vary with
the point of the probability space. For example, it may consist of
right translation
and conjugation of the argument followed by coordinates. This
preserves the supremum distances of functions, and conjugation
preserves $F$.

The factors $2^{2N+j}$ allow for a block multiplier less than
$2^N$ and a phase at resolution $2^N$ multiplied by $2^j$.
On a prime with $\|s A_q-a\|_{\Z}\le\rho a$, a function $G$
within $\rho a$ of $sF$ has
$\|G(hx_qh^{-1})-a\|_{\Z}\le2\rho a$. An extra error
$O(2^{-n}(1+L_i))$ in the phase before the fixed multipliers
is harmless since $2^{-n}L_i\to0$. Passing from these elementary
phase bounds to displacement bounds with the stated exceptional
masses requires the action estimates above.

\begin{prop}\label{prop:r7_freqsep}
Under the assumptions of this subsection,
Hypothesis~\ref{hyp:sep} holds.
\end{prop}

\begin{proof}
Choose $0<\rho<1/4$ so small that
\[
       C(2^{N+1}\rho)^{1/3}/(1-2^{-1/3})<c/16 .
\]
This bounds the sum with coefficient $C$ in the third estimate
uniformly in $e$. Once $e$ is fixed take $\delta$ so small that
the corresponding second sum is less than $c/16$. Apply
\eqref{eq:retained} with $2\epsilon<c\sigma/8$ and fix
three sufficiently large primes. Choose $\eta$ so that
$C'\eta<c/32$ for each and take the errors smaller than $c/32$.
Suppose \eqref{eq:freqsep} does not hold. Put
$G=tR_{x_p^{-k}}F+vR_{x_p^{-l}}F$ for the corresponding
data. Round the two images under $2^n\mathcal L$ separately to
integer vectors $m_1,m_2$. By linearity $m_1+m_2$ is within
one of $2^n\mathcal L(G)$. On $\Omega$ each of the three error bounds is at most
$c/16+c/32+c/32=c/8$. For $j=k,l$ the displacement of
a lattice element at $P_0$ exceeds its displacement at $P_j$
by at most $2d(P_0,P_j)$. Subadditivity at $P_0$ therefore gives
\[
 D_{n,p}(\xi,\Delta)\le 3c/8+2d(P_0,P_k)+2d(P_0,P_l).
\]
Thus $E_n(p,\xi,\Delta)\ge 5c\sigma/8-4/n$, a contradiction.
\end{proof}

Proposition~\ref{prop:r7_freqsep} leaves open
both the required reductions and their uniform action estimates
for the elements $x_p$ of a general primitive form.

\paperpart{Further tests and obstructions}\label{part:tests}

\section{A progression criterion and a real-zero obstruction in degree three}
\label{sec:cubic}
\sectionopening{In this section, we apply the moment method of Sections~\ref{sec:eight}--\ref{sec:toeplitz} to finite sets of coefficients on the progression $p\equiv1\bmod f$, where $f$ is the conductor of $\psi$. We compute the first four moments of $x_p=|b_p|^2-2$ on this progression without the Ramanujan bound (Lemma~\ref{lem:twistfree}). If the good inverse roots have modulus one, $|b_p|^2$ lies outside few exceptions in the zero set of a monic integral polynomial of degree at most five and equals $4$ on a set of positive upper density, then all inverse roots are roots of unity (Proposition~\ref{prop:five}); if the inverse roots at large good primes are roots of unity, the same holds when the traces lie in one field of degree at most two (Proposition~\ref{prop:quadratic}).\par
For the two cubic fields $K_7\ne K_9$ (Lemma~\ref{lem:r8_cubicfields}) we obtain only an obstruction: if the first four symmetric powers are cuspidal, the mean bound \eqref{eq:cubicnegative} forces a real zero in $(1/2,1)$ of an explicit finite $L$-function (Theorem~\ref{th:cubic}), and Lemma~\ref{lem:r8_zeta} removes the zeta function from the possible functions. Lemma~\ref{lem:twistfree} and its method are used again in Section~\ref{sec:towermom}.}

No assumption on how the classes of primes arise will be used.
Write $\omega$ for the central character of $\pi$ as in
Section~\ref{sec:nine}, and put
\[
             Y_p=|b_p|^2,\qquad x_p=Y_p-2.
\]
In this section $x_p$ is a real number; no compact group is used.

\subsection{Twists of the first four lifts}
\label{sec:r8_twists}
\sectionopening{In this subsection, we compute the normalized means $\langle x^k\rangle_D$, $0\le k\le4$, on the identity class modulo $D$ when the first four symmetric powers are cuspidal, and show that none of them has a nontrivial Dirichlet self-twist (Lemma~\ref{lem:twistfree}). We then deduce Proposition~\ref{prop:five}. The lemma is used again in the proof of Theorem~\ref{th:cubic}, and its method in the proof of Proposition~\ref{prop:stablefour}.}

\begin{lem}\label{lem:twistfree}
Suppose the four lifts $\Pi_i$ for $1\le i\le4$ are cuspidal.
For any fixed modulus $D$, define the normalized mean on the
identity class by
\[
  \langle V\rangle_D=\lim_{u\downarrow0}
      \frac{\varphi(D)}{\log(1/u)}
       \sum_{\substack{p\notin S\\p\equiv1\bmod D}}
                            V_p\,p^{-1-u}
\]
when the limit exists, with $S$ a sufficiently large fixed finite
set. Then
\[
 \langle 1\rangle_D=1,\qquad
 (\langle x\rangle_D,\langle x^2\rangle_D,
     \langle x^3\rangle_D,\langle x^4\rangle_D)=(-1,2,-3,6).
\]
None of the four lifts has a nontrivial Dirichlet self-twist.
\end{lem}
\begin{proof}
\proofstep{Self-twist counts}
The first mean follows by Dirichlet orthogonality and the
Euler logarithms, with \cite[\S2.1, (2.3)]{TZ}.
For each $i$, the corresponding mean of $T_i(x)$ of
Section~\ref{sec:intervalcrit}, with $T_1(x)=x+2$, counts the characters
$\eta\bmod D$ for which $\Pi_i\otimes\eta\simeq\Pi_i$.
Indeed use the Euler logarithms of the incomplete products
\[
           L^S(s,\Pi_i\times(\widetilde\Pi_i\otimes\eta)).
\]
At $s=1$ they have signed pole order one for such a twist and
zero otherwise by \cite[\S2.2, (2.8) and following paragraph]{TZ}.
Both central characters are trivial on positive real scalars.
The local inverse roots at omitted primes have modulus strictly
less than $p$ by the same reference, p.~6. Higher powers at
the other primes contribute $O(1)$ as $u\downarrow0$.

\proofstep{Higher powers}
Indeed $H_p=\max(|\alpha_p|,|\beta_p|)\ge1$ satisfies
$H_p^8\le p^{1-1/13}$ by \cite[(2.4), p.~5]{TZ} applied
to $\Pi_4$ of degree five. Also $H_p^8\ll 1+T_4(x_p)$.
To see this, one eigenvalue has modulus $H_p$ and the
other has modulus $1/H_p$. For $H_p\ge2$ the largest
fourth-power term dominates all others combined, since their
relative sum is at most $\sum_{j\ge1}4^{-j}=1/3$.
Thus by the positive self-product logarithm used for
\eqref{eq:highermean},
\[
 \sum_{p\notin S}\sum_{k\ge2} H_p^{8k}p^{-k}
       \ll \sum_{p\notin S} H_p^8 p^{-1-1/13}<\infty .
\]
This dominates every higher-power sum in the calculation up
to an absolute constant. Orthogonality now gives exactly the
stated normalization, with no division by the size of the
character group left over.

\proofstep{The first three lifts}
At unramified primes the functions $T_1-1$ and $T_2-T_1$
are the traces of $\Pi_2\otimes\omega^{-1}$ and
$\Pi_4\otimes\omega^{-2}$, respectively. These are cuspidal
of degrees three and five. Their means on every identity class
vanish by the standard Euler logarithm and
\cite[\S2.1, (2.3)]{TZ} applied to all the twists.
Thus the first two self-twist counts are one. A self-twist
of $\Pi_3$ has order dividing four by determinants. Any
nontrivial one produces a quadratic self-twist, excluded by
\cite[Thm.~3.3.7(3), p.~185]{KS} since $\Pi_4$ is cuspidal.
So the first three $T_i$ have mean one, giving the first three
moments.

\proofstep{The fourth lift}
A nontrivial self-twist of $\Pi_4$ would have order
five. Take the cyclic extension of degree five cut out by
this character in the corresponding cyclotomic field.
Apply the prime-degree base change theorem of Arthur and
Clozel in \cite[Thm.~26.1(iv), p.~188]{Arthur} to the
unitary cuspidal $\Pi_4$ on $\GL_5$. Its base change is
induced from five conjugates of a unitary cuspidal
representation of $\GL_1$. At every unramified prime outside
a fixed finite set, the lifted parameters are those of
$\Pi_4$ or their fifth powers by (26.7) there, according as
the prime splits or is inert. Hence the parameters of
$\Pi_4$ all have modulus one, forcing $H_p=1$.
Taking $D$ to be the conductor of the twist, the mean of
$T_4$ would be at least five by its five self-twists. But
\[
 \langle T_4\rangle_D
 =\langle x^4+2x^3-x^2-2x+1\rangle_D
 =\langle x^4\rangle_D-5\le 4\langle x^2\rangle_D-5=3
\]
since $|x_p|\le2$. This proves both remaining assertions.
\end{proof}

\begin{prop}\label{prop:five}
Suppose the good inverse roots have modulus one outside a
finite set. Suppose there is a fixed monic $Q_0\in\Z[X]$ of degree at most
five with
$\#\{p\le x:p\equiv1\bmod f,\ Q_0(Y_p)\ne0\}=O(\sqrt x/\log x)$.
If $Y_p=4$ on a set of positive upper Dirichlet density
in that progression, all standard inverse roots at all finite
primes are roots of unity of bounded order.
\end{prop}
\begin{proof}
\proofstep{Reduction to the cuspidal case}
We may assume cuspidality as above. The nonmonomial exceptions
and finite-order induction are covered by Section~\ref{sec:nine},
and the progression condition also excludes infinite-order
induction by the argument there. Indeed use the finite set
of possible real traces to form a polynomial of any finite
degree in the split-prime argument. Its absolute square has
bounded prime sum with weight $p^{-1-u}$ on this progression.

\proofstep{The limiting law}
By Lemma~\ref{lem:twistfree} every integral polynomial in $x_p$
has integral mean on the progression. Divide by $Q_0(X+2)$ and use the remainder
of degree at most four. Errors on the exceptional primes have
mean zero by partial summation. Polynomial interpolation
therefore gives limiting masses on the finite set. It also
gives all integer moments required in Section~\ref{sec:toeplitz},
since $z^j+z^{-j}$ is an integral polynomial in $x=z+z^{-1}$
by the recurrence $V_{j+1}=xV_j-V_{j-1}$, $V_0=2,V_1=x$.
Lift each mass to the two reciprocal roots with equal weights.
The support contains $1$ by hypothesis. The Gram argument of
Theorem~\ref{th:toeplitz} applies to this probability law.
In each case its five displayed masses on the $x$-values
are strictly positive. Hence these exhaust the roots of the
given polynomial, leaving no further zero-density values
to handle. Theorem~\ref{th:nine} applies with the indicated
rational polynomial on this progression.
\end{proof}

\subsection{Small fields and small rational spans}
\label{sec:r8_smallfields}
\sectionopening{In this subsection, we show that if the inverse roots at large good primes are roots of unity and the traces on the progression $p\equiv1\bmod f$ lie in one field of degree at most two over $\Q$, then all inverse roots at all primes are roots of unity of bounded order (Proposition~\ref{prop:quadratic}). The field hypothesis follows from Hypothesis~\ref{hyp:scalar} and a bound on the dimension of rational spans. The proof reduces to Theorem~\ref{th:nine}.}

In the next proposition suppose that at all sufficiently large
good primes the inverse roots are roots of unity. This hypothesis
by itself makes no assertion about the primes dividing the
conductor of the character.

\begin{prop}\label{prop:quadratic}
If the traces $b_p$ on the progression $p\equiv1\bmod f$ lie
eventually in a single field of degree at most two over $\Q$,
all inverse roots at all primes are roots of unity of bounded
order. The field hypothesis follows under
Hypothesis~\ref{hyp:scalar} if on arbitrarily long logarithmic
intervals tending to infinity the $A_q$ remaining after
deleting weight less than $1/C$ have rational span of
dimension at most two.
\end{prop}
\begin{proof}
\proofstep{Degrees of the traces}
On the progression $b_p=\alpha_p+\alpha_p^{-1}$.
For a primitive $n$th root $\zeta$, $n>2$, the degree of
$\zeta+\zeta^{-1}$ is $\varphi(n)/2$. Indeed $\zeta$ is
nonreal and quadratic over the trace. Let
$g$ be its monic minimal polynomial and $h=(X^n-1)/g$,
both integral by Gauss's lemma. For a prime $l\nmid n$,
if $g(\zeta^l)\ne0$ then $g(X)$ divides $h(X^l)$.
Reducing modulo $l$ makes $\bar g$ divide $\bar h^l$,
contradicting separability of $X^n-1$ there. The same holds
for each root of $g$, so the conjugates include all primitive
powers and can include no others.

The condition $\varphi(n)\le6$ gives
\[
      n\in\{1,2,3,4,5,6,7,8,9,10,12,14,18\}.
\]
Indeed a prime factor $l$ has $l-1\le6$, and if $l^a$
divides $n$ then $l^{a-1}(l-1)$ divides $\varphi(n)$.
Multiplying the factors gives this set. In degree at most
two the orders $7,9,14,18$ are excluded. The traces are then
$0,\pm1,\pm2$ with at most one of the following additions:
\[
       \{\pm\sqrt2\},\qquad \{\pm\sqrt3\},\qquad
       \{\pm(1+\sqrt5)/2,\ \pm(1-\sqrt5)/2\}.
\]
These follow by squaring the trace for orders $8,12$ and
dividing $1+\zeta+\cdots+\zeta^4=0$ by $\zeta^2$ for order
five, with sign change for order ten. The three quadratic
fields are different since the quotients of the radicands
are nonsquares. This set has at most nine elements, so
Theorem~\ref{th:nine} applies.

\proofstep{The span condition}
For the span assertion take any finite set of sufficiently
large primes $p$ on the progression. For each $p$ the numbers
$A_{p,j}=2(\alpha_p^j+\alpha_p^{-j})$ are periodic in $j$
and span $\Q(b_p)$ over $\Q$. In fact a period supplies
the constant and the recurrence above gives monic polynomials
of every positive degree before multiplication by two.
Choose a common interval from the assumption long enough
that for each $p$ at least one full period of indices $j$
has $j\ell_p$ in that interval with the entire set
$\mathcal Q(p,j)$ of \eqref{eq:scalar} inside it. This is possible
because the set of $p$ is fixed before choosing the interval.
By \eqref{eq:order} each of these $A_{p,j}$ is in the same
rational span of the remaining $A_q$. Hence the sum of the
finitely many fields as rational vector spaces has dimension
at most two. This is true for every finite set and therefore
for their total span. Any quadratic field occurring equals
that span, and otherwise all traces are rational.
\end{proof}

\subsection{The two cubic fields}
\label{sec:r8_cubicfields}
\sectionopening{In this subsection, we treat traces in the two cubic fields $K_7$ and $K_9$ (Lemma~\ref{lem:r8_cubicfields}). Under the mean bound \eqref{eq:cubicnegative} and cuspidality of all four lifts, the primes $p\equiv1\bmod f$ with $|b_p|^2\in\{0,4\}$ have Dirichlet density zero, and one of the indicated finite $L$-functions has a real zero in $(1/2,1)$ (Theorem~\ref{th:cubic}). By Lemma~\ref{lem:r8_zeta} the zeta function can be removed from the possible functions. The proof uses Lemma~\ref{lem:twistfree} and the integral-residue argument of Theorem~\ref{th:eight}.}

\begin{lem}\label{lem:r8_cubicfields}
A cubic field containing an irrational trace of a pair of
reciprocal roots of unity is $K_r=\Q(\zeta_r+\zeta_r^{-1})$ with $r=7$ or $9$,
and $K_7\ne K_9$.
\end{lem}
\begin{proof}
The first assertion follows from the degree calculation in the
proof of Proposition~\ref{prop:quadratic}: the trace
$\zeta+\zeta^{-1}$ of a primitive $n$th root, if irrational,
has degree $\varphi(n)/2$ and this must divide three. Thus
$\varphi(n)=6$. Each prime $p\mid n$ satisfies $p-1\mid6$,
so only $2,3,7$ occur. If $7\mid n$, its contribution to the
totient exhausts the factor six and $n=7$ or $14$. Otherwise
$9\mid n$ to supply the factor three, giving $n=9$ or $18$.
For these possibilities
$\Q(\zeta_{2r}+\zeta_{2r}^{-1})=\Q(\zeta_r+\zeta_r^{-1})$ for $r=7,9$.
The second assertion does not require integral bases. If
$K_7=K_9$, then $\Q(\zeta_7,\zeta_9)$ would have degree at most $4\cdot3=12$
since each root is quadratic over the common field, whereas
$\zeta_7\zeta_9$ has order $63$ and degree $36$.
\end{proof}

\begin{thm}\label{th:cubic}
Put
\[
 F_7(Y)=Y^3-5Y^2+6Y-1,\qquad F_9(Y)=Y^3-6Y^2+9Y-1,
 \qquad P_r(Y)=(Y-1)F_r(Y).
\]
Let $r=7$ or $9$ and $a^-=\max(0,-a)$. Suppose
\begin{equation}\label{eq:cubicnegative}
 \liminf_{u\downarrow0}
 \frac{\displaystyle\sum_{\substack{p\nmid M\\p\equiv1\bmod f}}
                P_r(Y_p)^-p^{-1/2-u}}{\log(1/u)}<\infty.
\end{equation}
If the four lifts are cuspidal then the primes on this
progression with $Y_p\in\{0,4\}$ have Dirichlet density zero.
Moreover, for some Dirichlet character $\eta$ modulo $f$,
one of the following standard finite $L$-functions has a real
zero strictly between $1/2$ and $1$.
\[
\begin{array}{c|ll}
 r &\multicolumn{2}{c}{\text{possible functions}}\\\hline
 7 & L(s,\eta) & L(s,\Pi_2\otimes\omega^{-1}\eta)\\
 9 & L(s,\eta) & L(s,\Pi_4\otimes\omega^{-2}\eta).
\end{array}
\]
Consequently in the absence of such real zeros the standard
inverse roots at all primes have bounded finite order,
with cyclotomic integrality on the degeneracy spans.
\end{thm}

The hypothesis concerns only the part of a fixed bounded
interval on which $P_r$ is negative. It places no upper bound
on the good traces. For instance, it suffices that
$\#\{p\le x:p\equiv1\bmod f,\ P_r(Y_p)<0\}=O(\sqrt x/\log x)$,
by partial summation as in
Corollary~\ref{cor:eight}.

In particular, suppose that on the progression $p\equiv1\bmod f$ alone
the inverse roots are eventually roots of unity and the
traces belong to $K_r$. By the degree calculation the
possibilities for $Y_p$ there are $0,1,4$ and the three
zeros of $F_r$. Indeed for $x=Y-2$ the polynomials become
$x^3+x^2-2x-1$ and $x^3-3x+1$ respectively. For a primitive
seventh root $z$, pairing opposite terms in
$\sum_{j=-3}^3z^j=0$ gives the first polynomial in $z+z^{-1}$.
For a primitive ninth root use $z^3+z^{-3}=-1$.
Squaring eigenvalues of order $r$ or $2r$ gives primitive
$r$th roots. On the resulting set of values $P_r$ is nonnegative,
so \eqref{eq:cubicnegative} follows.

\begin{proof}
\proofstep{The density assertion}
We have
\begin{equation}\label{eq:cubicvirtual}
 P_7(Y)=T_4(x)-T_1(x),\qquad
 P_9(Y)=T_4(x)-T_3(x),\qquad x=Y-2.
\end{equation}
Assume the four lifts are cuspidal. The mean of $P_r(Y_p)$
on the progression is zero by Lemma~\ref{lem:twistfree}.
By \eqref{eq:cubicnegative} the negative part is summable
with weight $1/p$ there, so the positive part also has mean
zero. At $Y=0$ the value is one and at $Y=4$ it is $21$ or
$9$ respectively. This proves the density assertion.

\proofstep{The quotients $Z_{r,\eta}$}
Let $S$ be a finite set containing infinity, the dyadic prime
and all ramified places in the calculation. Primes at which
$P_r(Y_p)<0$ need not be omitted. Set $C=\Pi_4\otimes\omega^{-2}$ and
$A=\Pi_2\otimes\omega^{-1}$. At primes outside $S$ the
eigenvalues of $C$ are $z^{-2},z^{-1},1,z,z^2$, with
$z=\alpha_p/\beta_p$. The symmetric square of this multiset
has character
\[
               1+\tr C+\sum_{j=-4}^4 z^j
                    =1+\tr C+P_9(Y_p)
\]
by multiplying pairs with repetition. The same identity
holds after raising all five eigenvalues to any power $k$. The character of the
standard self-product of $\pi$ is $1+\tr A$. Thus for
$\eta\bmod f$ we may use the quotients
\begin{align*}
 Z_{7,\eta}(s)&=
 \frac{L^S(s,\Pi_4\times(\widetilde\Pi_4\otimes\eta))}
      {L^S(s,\eta)L^S(s,A\otimes\eta)},\\
 Z_{9,\eta}(s)&=
 \frac{L^S(s,C,\operatorname{Sym}^2\otimes\eta)}
      {L^S(s,\eta)L^S(s,C\otimes\eta)}.
\end{align*}
Their numerators are holomorphic on $1/2<s<1$ by
\cite[Thm.~9.2]{Cogdell} and \cite[Thm.~7.1, p.~49]{Takeda},
respectively. In the second result $C$ is cuspidal on
$\GL_5$ with unitary central character, the twist is unitary
and the specified omitted places are in $S$. Removing further
Euler factors only multiplies by polynomials in $p^{-s}$.
The standard factors deleted from the denominators introduce
no zeros on this interval by \cite[\S2.1, (2.4)]{TZ}
and the elementary local factors for $\eta$.
All these functions are meromorphic also at $1/2$.
For $r=9$ one can equally identify the quotient at every
prime outside $S$ by the second identity of
\eqref{eq:cubicvirtual}, with the numerator and denominator
the twisted self-products of $\Pi_4,\Pi_3$ respectively.
This follows at every power, so the Euler logarithms agree,
and hence the quotients agree by continuation.

\proofstep{The Euler logarithm}
Write $Z_r=\prod_{\eta\bmod f} Z_{r,\eta}$. Put
$Y_{p,k}=|\alpha_p^k+\beta_p^k|^2$. On $\Re s>1$ the
self-product expressions for the quotients and orthogonality
give the Euler logarithm
\begin{equation}\label{eq:cubiclandau}
 \log Z_r(s)=
 \varphi(f)\sum_{\substack{p\notin S,\ k\ge1\\p^k\equiv1\bmod f}}
              \frac{P_r(Y_{p,k})}{k p^{ks}}
                =D_r^+(s)-D_r^-(s).
\end{equation}
Here the series on the right take the positive and negative
parts of the real coefficients. Absolute convergence there
follows from the positive self-product logarithms. At one
$Z_r$ has order zero, since the mean of $P_r$ is zero and
the terms with $k\ge2$ are bounded on approach from the right
as in Lemma~\ref{lem:twistfree}.

Choose a sequence $u\downarrow0$ realizing the finite bound
in \eqref{eq:cubicnegative}. The series $D_r^-$ converges
on $\Re s>1/2$ and along this sequence
$D_r^-(1/2+u)=O(\log(1/u))$. For $k=1$ this is the hypothesis.
For $k\ge2$ the polynomial $P_r$ is bounded below on
$[0,\infty)$ and $Y_{p,k}\ge0$. Use the zeta Euler logarithm
for $k=2$ and absolute convergence at $1/2$ for $k\ge3$.

\proofstep{Convergence of $D_r^+$}
Suppose none of the functions in the table has a real zero on the
open interval. Then $Z_r$ has no real pole there. We claim
that $D_r^+$ converges for all $\Re s>1/2$. Otherwise let
$\sigma_0\in(1/2,1]$ be its abscissa of convergence.
On $\Re s>\sigma_0$ the identity
$Z_r=\exp(D_r^+-D_r^-)$ holds by continuation, so on approach
to $\sigma_0$ from the right the modulus cannot tend to zero,
by nonnegativity of $D_r^+$ and boundedness of $D_r^-$ near
$\sigma_0$. Thus $Z_r$ is regular and nonzero there, and a
local logarithm continues $D_r^+$ to a neighborhood of
$\sigma_0$. This is impossible for a nonnegative Dirichlet
series. Indeed take $\sigma_1>\sigma_0$ sufficiently close
that the Taylor series at $\sigma_1$ converges at a real
$\sigma_2<\sigma_0$. Expanding to the left, differentiating
at $\sigma_1$ and interchanging the nonnegative sums evaluates
that series as the original Dirichlet series at $\sigma_2$.

\proofstep{The integral-residue argument}
Meromorphy at $1/2$ now gives, on our sequence,
\[
 D_r^+(1/2+u)+D_r^-(1/2+u)
       =\log|Z_r(1/2+u)|+2D_r^-(1/2+u)=O(\log(1/u)).
\]
Use the character tuple consisting of all characters modulo
$f$, including $\omega$, with
\[
              A_1(X)=P_r(X^2),\qquad A_g=0\quad(g\ne1).
\]
The coefficients are rational linear combinations of characters
by orthogonality, and the degree is eight. Whenever $p^k\equiv
1\bmod f$, the product $\alpha_p^k\beta_p^k$ is one, so the
power trace is real. Thus for each common unitary twist
$\eta'$ the sum of the absolute values in \eqref{eq:eightlog},
away from $S$ and the ramification of $\eta'$, is bounded by
$(D_r^++D_r^-)/\varphi(f)$ at a real argument. This gives
absolute convergence to the right of $1/2$ and the logarithmic
bound on our sequence for the entire series, including higher
powers. These are precisely the two estimates for which the
rational case of Theorem~\ref{th:eight} used bounded traces.
Starting with its integral-residue argument after
\eqref{eq:ressq} therefore gives $A_1(2)=0$, contradicting
$P_r(4)>0$. In fact, this forces a pole of at least
one $Z_{r,\eta}$ at a real point $\beta\in(1/2,1)$.
In the case $r=9$ the other description of the quotient forces
a simultaneous zero at $\beta$ of
$L^S(s,\Pi_3\times(\widetilde\Pi_3\otimes\eta))$, with the
same $\eta$, since the twisted self-product of $\Pi_4$ is
holomorphic there.

\proofstep{Noncuspidal lifts}
Finally, if the indicated zeros are absent, one lift is
noncuspidal. In the cases of a noncuspidal square or cube the
fourth power is noncuspidal as well by the decompositions in
Section~\ref{sec:eight}. The proof of Theorem~\ref{th:polyhedral}
gives finite order of the nonzero inverse roots, by
Theorem~\ref{th:selftwist} and the primitive comparison in
the monomial case and Theorem~\ref{th:eight} otherwise.
\end{proof}

The real-zero conclusion is only an obstruction. The cited
nonvanishing on the line $\Re s=1$ does not establish the
required zero-free interval. For the trivial character the
zeta factor can be removed from the table by the following
lemma.

\begin{lem}\label{lem:r8_zeta}
The Riemann zeta function has no zero in $0<s<1$. In
particular, in Theorem~\ref{th:cubic} the function $L(s,\eta)$
with $\eta$ trivial has no real zero in $(1/2,1)$.
\end{lem}
\begin{proof}
On $0<s<1$ the alternating series for $(1-2^{1-s})\zeta(s)$
is strictly positive, by pairing consecutive terms. Its
identity there follows by locally uniform convergence on
$\Re s>0$ after pairing, and continuation from $\Re s>1$.
\end{proof}

\section{Passing to the next dyadic level one coordinate at a time}
\label{sec:null}
\sectionopening{In this section, we compare the integers $\mathcal D_N(\Theta+mR\cdot X^+)$ at level $n+1$ with those at level $n$, changing one coordinate $U_l$ of $X^+=X+2^nU+2^{-n-1}V$ at a time. Lemma~\ref{lem:nullfreq} gives sets $S_l$ of measure at least $c_Bn^{-3B}$ on which one vector $\tau$ close to $2^n\mathbf e_l$ satisfies \eqref{eq:nullreadout} for all the relevant primes. Lemma~\ref{lem:digitperm} turns $\tau$ into a permutation of the finite probability space which removes $U_l$ with disagreement probability $O_d(n^{-B})$, and Lemma~\ref{lem:r8_pushdirect} gives the bound \eqref{eq:pushdirect} for more general shifts, used in Section~\ref{sec:separation}.\par
In Subsection~\ref{sec:r8_strip} we show that uniform estimates on height intervals would propagate a lower bound through all levels (Lemmas~\ref{lem:r8_stripend} and~\ref{lem:r8_limit}); this concerns the lower bound \eqref{eq:ranklower} of Section~\ref{sec:ranktest}. These uniform estimates remain hypotheses. The sets $S_l$ and the permutations are used again in Section~\ref{sec:partialdigits}, which weakens the hypotheses.}

Throughout this section
the assumptions are those at the start of Section~\ref{sec:selector}.
In particular $A_q=F(x_q)$ is integral in $E$ and every
embedding has polynomial growth for all sufficiently large $q$.
The argument will not use a bound for the conjugates independent
of $q$.

\subsection{Simultaneous approximation on a set of positive volume}
\label{sec:r8_simapprox}
\sectionopening{In this subsection, we construct, for each coordinate $l$, a set $S_l$ of measure at least $c_Bn^{-3B}$ on which one vector $\tau$ with $\|\tau-2^n\mathbf e_l\|_\infty\le2^nn^{-B}$ makes all the values $r(yx_qy^{-1}h^{-1})\cdot\tau$, $|\ell_q-t|\le L$, exponentially close to integers (Lemma~\ref{lem:nullfreq}). The proof uses Lemma~\ref{lem:fastbox}. The lemma is used in Lemma~\ref{lem:digitperm} and in Section~\ref{sec:partialdigits}.}

Choose a basis $F_l=R_{g_l}F$, $1\le l\le d$, of $\mathcal W$
from the translates themselves. Put
\[
             r(y)=(F_1(y),\ldots,F_d(y)),\qquad y\in K
\]
in this section, so $r(y)\cdot w(h)=F(yh)$. We write
$\pi_K$ for the unitary representation previously
denoted $r$. Thus $F=2\Re\tr\pi_K$ and $\|r(y)\|_\infty\le4$.

\begin{lem}\label{lem:nullfreq}
There exists $C_0\ge4$ such that, for every $C\ge C_0$,
$L>0$, $B>0$ and every sufficiently large $n$, there are
sets $S_l\subset K\times[\sqrt n,\sqrt n+1)$ of measure
at least $c_B n^{-3B}$ for a fixed $c_B>0$, one for each $l$,
with the following
property. At $(h,t)\in S_l$ one may choose $\tau\in\R^d$
satisfying
\begin{align}
 \|\tau-2^n\mathbf e_l\|_\infty&\le 2^n n^{-B},\label{eq:nullvector}\\
 \left\|r(y x_q y^{-1}h^{-1})\cdot\tau\right\|_{\Z}
       &\le e^{-n/C} n^{-B}
      \qquad (|\ell_q-t|\le L,\ y\in K).\label{eq:nullreadout}
\end{align}
The same choice of $\tau$ works for all the indicated primes
and conjugations.
\end{lem}
\begin{proof}
\proofstep{The multiplier $s$}
Use an integral basis $v_j$ of $E$. By inverting the embedding
matrix as in Section~\ref{sec:selector}, the sum of the absolute
coordinates of each $A_q$ for $\ell_q\le\sqrt n+1+L$ in
the indicated range is at most $\exp(O_L(\sqrt n))$.
Take $C_0$ so large that $2K_0/C_0<\log 2$, with $K_0$
as in Lemma~\ref{lem:fastbox} for this basis. With
$D=1$ and accuracy $e^{-2n/C}$ that lemma gives
\[
          2^n\le s\le2^n+\exp(2K_0 n/C),\qquad
          \|s v_j\|_{\Z}\le e^{-2n/C}\quad\text{for all }j.
\]
Hence $\|s A_q\|_{\Z}\le e^{-n/C}n^{-B}$ for all primes in
the stated band, for large $n$.

\proofstep{The sets $S_l$}
Take $S_l$ to be the product of the indicated height interval
and the set of $h$ where
$\|\pi_K(h)-\pi_K(g_l)\|_{\rm Frob}\le c_1 n^{-B}$, using
the Euclidean norm of the real and imaginary entries. Its
measure is $\gg_{c_1} n^{-3B}$. Indeed for a common multiple
$m$ of the character orders, the continuous class function
$|\det(\pi_K)^m-1|^2$ vanishes at all the elements $x_q$ by
the definition of compact realization in Section~\ref{sec:purity}.
Its integral is zero by the distribution assumption, hence
it vanishes everywhere by positivity on open sets. Thus the
image lies on finitely many translates of $\mathrm{SU}(2)$.
The latter consists of the matrices
$\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)$
with $|a|^2+|b|^2=1$. On the unit sphere in $\R^4$ some coordinate
has absolute value at least $1/2$. Fix that coordinate and its
sign. On this part it is a Lipschitz function of the other three,
by the square-root formula. Subdivision of these three coordinates
therefore covers the image by $O_{c_1}(n^{3B})$ sets of diameter
at most $c_1 n^{-B}$. Take one point of the image in each occupied
set. The balls about these points
have equal inverse-image measure, since multiplication by a
unitary matrix is isometric and Haar measure is invariant.
They cover the image. This proves the claimed lower bound.

\proofstep{The vector $\tau$}
As noted in Section~\ref{sec:selector}, coordinates can be recovered
by finitely many fixed point evaluations. Each evaluation
$F(yh)$ is linear in the real and imaginary parts of
$\pi_K(h)$. Therefore $\|w(h)-\mathbf e_l\|_\infty\le
C_1 c_1 n^{-B}$ on $S_l$. Taking $C_1c_1<1/4$, the choice
$\tau=s w(h)$ gives \eqref{eq:nullvector} since the error
in $s/2^n$ is exponentially small.
Finally $r(y x_q y^{-1}h^{-1})\cdot\tau=sA_q$ by conjugacy
invariance. This proves \eqref{eq:nullreadout}.
\end{proof}

\subsection{A permutation at the middle dyadic scale}
\label{sec:r8_middle}
\sectionopening{In this subsection, we show that on $S_l$ a single permutation of the finite probability space, changing only $X$, removes the coordinate $U_l$ from the integers $\mathcal D_N(\Theta+mR\cdot X^+)$ with disagreement probability $O_d(n^{-B})$, for each admissible pair $R,m$ separately (Lemma~\ref{lem:digitperm}). The permutation is independent of the pair. Lemma~\ref{lem:r8_pushdirect} gives the same computation for more general shifts; the bound \eqref{eq:pushdirect} is used in Section~\ref{sec:separation}. Lemma~\ref{lem:digitperm} is used in Subsection~\ref{sec:r8_strip} and Section~\ref{sec:partialdigits}.}

Use the finite product probability space of the coordinates
$X,U,V$ below, adjoining independent phase coordinates by taking
a further product. Let $X\in\R^d$ have independent
coordinates uniform on
\[
                 \{0,2^{-n},\ldots,(2^{2n}-1)2^{-n}\}.
\]
Let $U,V\in\{0,1\}^d$ be random vectors with independent uniform
coordinates, independent of each other and of $X$. Put
$X^+=X+2^n U+2^{-n-1}V$. Fix a coordinate $l$ and put
$U'=U-U_l\mathbf e_l$. For a real number $v$ write
$\mathcal D_N(v)=\lfloor 2^N\{v\}\rfloor$, where
$\{v\}=v-\lfloor v\rfloor$.

\begin{lem}\label{lem:digitperm}
For each $(h,t)\in S_l$ there is a permutation of the finite
probability space fixing all coordinates other than $X$, in
particular $U$ and $V$, and replacing $X$ by
$X'$ such that the following holds. For any vector
$R=r(yx_qy^{-1}h^{-1})$ as in \eqref{eq:nullreadout}, any
integer $m\ge1$ with $2^N m\le e^{n/C}$, and $\Theta$ uniform
on multiples of $2^{-N-n-1}$ modulo one, independent of
$X,U,V$, the two readings
\begin{equation}\label{eq:tworeadings}
       \mathcal D_N(\Theta+m R\cdot X^+),\qquad
       \mathcal D_N(\Theta+m R\cdot(X'+2^n U'))
\end{equation}
differ with probability $O_d(n^{-B})$. Before the permutation
the second reading, with $X$ in place of $X'$, does not depend on
the coordinate $U_l$. The permutation preserves every function of
$U$ and is the same for all vectors $R$ and multipliers $m$.
\end{lem}

\begin{proof}
\proofstep{The permutation}
Choose the vector $\tau$ of Lemma~\ref{lem:nullfreq} and round
$2^n(2^n\mathbf e_l-\tau)$ to an integer vector $v$.
Add $U_l v$ modulo $2^{2n}$ to $2^n X$ coordinatewise, obtaining
$2^n X'$. On each fibre of the other coordinates this is a
translation of the uniform finite group, with inverse given by
subtraction of $U_l v$. On any other realization of the same
joint law the formula still defines a coupling with the same
probabilities. The permutation assertion concerns the coordinate
product, since fibres over equally likely values need not have
the same number of atoms in an arbitrary realization.
The wrap probability is at most
\[
          \sum_j |v_j|2^{-2n}\le d(n^{-B}+2^{-2n}).
\]
Outside that event,
\[
       X^+-(X'+2^n U')=U_l\tau+w,\qquad
                            \|w\|_\infty\le2^{-n}.
\]
Therefore the arguments $a_1,a_2$ of the two readings in
\eqref{eq:tworeadings} satisfy
\[
             2^N\|a_1-a_2\|_{\Z}\le2^N m(e^{-n/C}n^{-B}+4d\,2^{-n})
                \le n^{-B}+4d e^{n/C}2^{-n}.
\]
Here the integer nature of the multiplier matters.

\proofstep{Counting boundary arcs}
Given $X,U,V$, two arguments differing by $u$ modulo
one can give distinct readings only if the first point is on
one of $2^N$ arcs of length $\|u\|_{\Z}$ adjacent to a boundary.
The uniform grid gives conditional probability at most
$2^N\|u\|_{\Z}+2^{-n-1}$. This proves the result. In particular
the undiscretized bound on the arguments outside the wrap
event is uniform, even if there are many vectors $R$. No union
bound over all the vectors $R$ attached to primes is asserted.

The same proof keeps the term $2^{-n-1}V$ in
both readings. It also permits replacing $U$ by
$(U_1,\ldots,U_l,0,\ldots,0)$ and $U'$ by
$(U_1,\ldots,U_{l-1},0,\ldots,0)$. In fact the difference off the wrap
event is then $U_l\tau$ plus just the rounding error.
\end{proof}

For a larger class of shifts the same computation gives the
following pointwise estimate.

\begin{lem}\label{lem:r8_pushdirect}
Add a fixed integer vector $v$
to $2^n X$ modulo $2^{2n}$, where
$\|v-2^n u\|_\infty\le K'$ for $u\in\R^d$. Compared with
the original vector $X$ and an added phase $m a'$, the wrap
probability and the scaled phase difference off the wrap event
are bounded respectively by
\begin{equation}\label{eq:pushdirect}
 d(2^{-n}\|u\|_\infty+2^{-2n}K'),\qquad
 2^N m\left(\|R\cdot u-a'\|_{\Z}+4d\,2^{-n}K'\right).
\end{equation}
\end{lem}
\begin{proof}
This is the computation in the proof of Lemma~\ref{lem:digitperm}.
The proof conditions on any independent coordinates determining
$u,v,a'$.
\end{proof}

For the block multiplier $j<2^N$ and $m=2^k$,
putting $u=j u_0$ and $a'=j a_0$ gives the factor $2^{2N+k}$
in Section~\ref{sec:separation}. Thus the phase scale there is
obtained directly from the finite vectors $X$, $U$ and $V$.

\subsection{A uniform estimate on height intervals}
\label{sec:r8_strip}
\sectionopening{In this subsection, we specify what sort of concentration, together with Lemma~\ref{lem:digitperm}, would propagate a lower bound from one level to all higher levels. If statistics $P_{n,l}$ concentrate uniformly on height intervals \eqref{eq:uniformstrip} and increase by little on the sets $S_l$ \eqref{eq:stripstep}, then $P_{n,d}$ has small integral \eqref{eq:stripend} (Lemma~\ref{lem:r8_stripend}). Lemma~\ref{lem:r8_limit} deduces convergence of the approximations $c_n$ with arbitrary-power accuracy. This is the uniformity needed for \eqref{eq:ranklower} in Section~\ref{sec:ranktest}. For the geometric averages attached to a Maass form these estimates remain hypotheses; Section~\ref{sec:partialdigits} weakens them.}

An estimate for a fixed test function as
the height goes to infinity would have the wrong uniformity.

For each $n$, let $P_{n,l}(h,t)$, $0\le l\le d$, be real
integrable statistics on each strip $K\times[\xi,\xi+1)$, with
$P_{n,0}=0$. One example is the pairing of an optimizer with
a vector determined by $U_1,\ldots,U_l$.
Suppose that for every $J>0$ and large $n$ there are numbers
$a_{n,l}$, independent of $\xi$, such that
\begin{equation}\label{eq:uniformstrip}
 \int_{K\times[\xi,\xi+1)}
           |P_{n,l}-a_{n,l}|\le n^{-J}
            \qquad(\xi\ge n^{1/4}).
\end{equation}
For the sets of Lemma~\ref{lem:nullfreq} suppose also, with
a fixed $A\ge0$, that for each $B>0$ and sufficiently large $n$,
\begin{equation}\label{eq:stripstep}
 P_{n,l}\le P_{n,l-1}+O_B(n^{A-B/3})
                  \quad\text{almost everywhere on }S_l .
\end{equation}
For instance, the latter follows for statistics satisfying
three properties. Replacing $(U_1,\ldots,U_l)$ by
$(U_1,\ldots,U_{l-1},0)$ in every reading
makes the $l$th increment zero. The common permutation of
Lemma~\ref{lem:digitperm} preserves this increment on the
modified readings. Finally the change in the increment is
bounded by $O(n^A)$ times the cube root of the largest
individual disagreement probability under a coupling.
Indeed use the coupling of that lemma keeping the term
$2^{-n-1}V$ on both sides. A bound in
terms of the probability that \emph{some} reading differs would
not give this implication.

\begin{lem}\label{lem:r8_stripend}
Assume \eqref{eq:uniformstrip} and \eqref{eq:stripstep}, and
$P_{n,d}\ge0$. Then for every $J'>0$,
\begin{equation}\label{eq:stripend}
       \int_{K\times[\xi,\xi+1)} P_{n,d}=O_{J'}(n^{-J'})
                      \quad(\xi\ge n^{1/4}).
\end{equation}
\end{lem}
\begin{proof}
Choose $B>3(A+J')$, then
$J>J'+3B$. On the strip with $\xi=\sqrt n$, integrate
the inequality for index $l$ only on $S_l$. Replacing the
two statistics by their centers changes the integrals by at most $2n^{-J}$.
Thus
\[
         a_{n,l}-a_{n,l-1}
           \le O_B(n^{A-B/3})+2c_B^{-1}n^{3B-J}.
\]
Since $|a_{n,0}|\le n^{-J}$, summing and returning to the
original strip proves \eqref{eq:stripend}. The sets $S_l$ may
be disjoint. Their simultaneous intersection is unnecessary.
\end{proof}

\begin{lem}\label{lem:r8_limit}
Assume the hypotheses of Lemma~\ref{lem:r8_stripend}.
Suppose successive approximations $c_n$ to a value of the functional at zero
shifts have square-norm models $Y_n$ on the strip with
$\xi=n^{1/4}$, and
\[
 \int\big|\|Y_m\|^2-c_m\big|=O_J(n^{-J})\quad(m=n,n+1)
\]
for every $J>0$. At each point let $Y_m'$ be a modified
vector, and suppose
\[
 \|Y_{n+1}'\|^2-\|Y_n'\|^2
  =\|Y_{n+1}\|^2-\|Y_n\|^2+2b_n P_{n,d},
 \qquad 0\le b_n\le n^A,\qquad \|Y_m'\|\le n^A ,
\]
and
\[
              \int\big|\|Y_{n+1}'\|-\|Y_n'\|\big|=O_J(n^{-J})
\]
for every $J$. Then $|c_{n+1}-c_n|=O_J(n^{-J})$ for
every $J$, the limit $c=\lim c_n$ exists and $|c-c_n|=O_J(n^{-J})$
for every $J$.
\end{lem}
\begin{proof}
Factor the difference of the squares. By
\eqref{eq:stripend}, $|c_{n+1}-c_n|=O_J(n^{-J})$ for
every $J$, by starting with $J+A$ in the three integral
estimates. Summation from $n$ to infinity proves existence of
a limit and the same arbitrary-power accuracy for it, starting
with $J+2$ in the increment estimate.
\end{proof}

The identity in Lemma~\ref{lem:r8_limit} holds, for example, on adding the same fixed
vector times $b_n$ to each of two Hilbert vectors, if its
inner products with them are $0$ and $P_{n,d}$, respectively.
If these estimates are
uniform in all data admitted at the initial level, the
lower bound at that level transfers to the limit with this error. This is the
uniformity needed for a growing finite family in \eqref{eq:ranklower}.
For the geometric averages attached to a Maass form these
estimates are still hypotheses.

\section{A comparison using only averaged squared norms}
\label{sec:partialdigits}
\sectionopening{In this section, we show that for the lower bound in \eqref{eq:ranklower} the modified norms of Lemma~\ref{lem:r8_limit} can be avoided: only a few signed differences of means of squared norms are needed. This is useful because a uniform estimate for a pairing with an additional vector is a stronger requirement. Proposition~\ref{prop:partialdigits} bounds $|c_{n+1}-c_n|$ by the quantity $D_n$ built from means over the sets $S_l$ of Lemma~\ref{lem:nullfreq}, using \eqref{eq:strongmax} and Lemma~\ref{lem:digitperm}; Lemma~\ref{lem:r8_stripconc} shows that the usual concentration on height intervals suffices.\par
In Subsection~\ref{sec:r8_scalar} we reduce each comparison of means to scalar estimates (Lemma~\ref{lem:r8_meanhinge}), and in Subsection~\ref{sec:r8_addition} we recover the comparison after addition of a common vector (Lemma~\ref{lem:r8_carry}), as needed together with the displacement estimates of Section~\ref{sec:separation}. The hypotheses of this section are not verified for a Maass form.}

\subsection{Partially enlarged vectors}
\label{sec:r8_partial}
\sectionopening{In this subsection, we interpolate between levels $n$ and $n+1$ by the vectors $X_l$, $0\le l\le d$, and prove that $|c_{n+1}-c_n|$ is bounded by the sum $D_n$ of the differences of means of the squared norms over the sets $S_l$, up to $O_B(n^{2A-B/3})$ (Proposition~\ref{prop:partialdigits}). Lemma~\ref{lem:r8_stripconc} deduces convergence of the $c_n$ from concentration on height intervals.}

Use the data of Section~\ref{sec:null}. On a common finite probability space
write
\[
 X_l=X+2^n\sum_{j=1}^l U_j\mathbf e_j+2^{-n-1}V,
                    \qquad 0\le l\le d.
\]
Use the same fine grid of phases as in
Lemma~\ref{lem:digitperm} for all $0\le l\le d$. Use the original
grid with step $2^{-N-n}$ at level $n$, obtained by rounding a
fine phase down to a multiple of $2^{-N-n}$. The vector $X_d$ with the fine grid
is precisely level $n+1$. All the data being compared use the
same function $P$ and the same weights $\lambda_z$. They may depend on $z=(h,t)$.

We use the following metric assumptions for this comparison. Use a
pointed metric space as in Section~\ref{sec:ranktest}. A mark is a
point $m_i$ of norm at most one associated with an individual
reading, where the indices $i$ form a finite measure space with
positive measure $d\lambda_z(i)$ of total mass $b=b(z)\le n^A$.
The vectors $R$ are as in Lemma~\ref{lem:digitperm}, with a fixed
bound on $|\ell_q-t|$, and individual multipliers $m$ satisfying
$2^N m\le e^{n/C}$ there. At the size \eqref{eq:rankbase} it
suffices to choose $C_*\ge C\ge C_0$. If extra multipliers of
size $2^N$ occur, take $C_*>C$ and $I$ sufficiently large for
fixed $N$.

For a family $m=(m_i)$ let the function $g_m$ and point $Y_m$ obey
\eqref{eq:strongmax} with equality at $Y_m$ and
$C(g_m)=\|Y_m\|^2$. Assume $Y_0=0$ for zero marks and
\begin{equation}\label{eq:gainmixed}
 |(g_m-g_{m'})(y)-(g_m-g_{m'})(y')|
       \le d(y,y')\int d(m_i,m'_i)\,d\lambda_z(i).
\end{equation}
The distances of the marks are taken in the same metric,
or a second pointed metric if necessary. Assume a simultaneous
permutation of the probability space leaves $\|Y_m\|$ unchanged, and
that the distance between the marks associated with two readings
on the common space is at most a fixed constant times the cube
root of their probability of disagreement. The latter estimate is
required only for the couplings used below. In particular it
may be replaced by the same power of an upper bound obtained
by adding the wrap probability, scaled phase error and grid
error in the proof of Lemma~\ref{lem:digitperm}.

Write $Q_n$ for the squared norm at level $n$, and $Q_{n,l}$
for that using $X_l$. They are assumed measurable. As before,
the same fixed data are used at adjacent levels, so
$Q_{n,d}=Q_{n+1}$. Use $\langle Q\rangle_S$ for the integral
over $S$ divided by its measure. Let $c_n$ be proposed values,
for example limits of full-strip averages of $Q_n$ at infinity.

\begin{prop}\label{prop:partialdigits}
For $S_l$ of Lemma~\ref{lem:nullfreq} define
\begin{align*}
 D_n={}&|c_n-\langle Q_n\rangle_{S_1}|+
        |\langle Q_{n+1}\rangle_{S_d}-c_{n+1}|\\
      &+\sum_{l=1}^{d-1}
        |\langle Q_{n,l}\rangle_{S_l}-
          \langle Q_{n,l}\rangle_{S_{l+1}}|.
\end{align*}
Then
\begin{equation}\label{eq:partialstep}
        |c_{n+1}-c_n|\le D_n+O_B(n^{2A-B/3}).
\end{equation}
In particular $D_n\ll n^{-1-\delta}$ for some fixed $\delta>0$
and $B\ge3(2A+1+\delta)$ suffices for a limiting value and
an error $O(n^{-\delta})$. If the estimates are uniform for
fixed $N,\kappa$ and all data admitted at the initial level in
\eqref{eq:rankbase}, the lower estimate for that level transfers
to the limit with this error.
\end{prop}
\begin{proof}
\proofstep{Comparison of optimizers}
Apply \eqref{eq:strongmax} for $m$ at $Y_{m'}$ and for $m'$
at $Y_m$ and add. The result is
\[
 d(Y_m,Y_{m'})^2\le(g_m-g_{m'})(Y_m)-(g_m-g_{m'})(Y_{m'}).
\]
Thus \eqref{eq:gainmixed} gives
\[
 d(Y_m,Y_{m'})\le\int d(m_i,m'_i)\,d\lambda_z(i),
               \qquad \|Y_m\|\le b .
\]
The second bound compares with zero marks.

\proofstep{One coordinate at a time}
At $z\in S_l$ use
the common permutation for $(U_1,\ldots,U_l)$ and $(U_1,\ldots,U_{l-1})$
from the proof of Lemma~\ref{lem:digitperm}. It gives
a mark distance $O_B(n^{-B/3})$ for each index $i$. Consequently
\[
              |Q_{n,l}-Q_{n,l-1}|\ll_B n^{2A-B/3}.
\]
At $l=0$, comparison with level $n$ only changes the term $2^{-n-1}V$
and the grid. The scaled phase error is
$O_d(2^{-n}(1+e^{n/C}))$ by $\|r\|_\infty\le4$ and the grid
change is at most one fine step. The same arc count gives this
bound for disagreement, so $|Q_{n,0}-Q_n|$ is exponentially small.

\proofstep{Changes of the averaging set}
Start with $c_n$, take the mean over $S_1$ and perform the
first insertion. Change the averaging set to $S_2$ before
the second insertion, and continue. The total contribution of the
changes of set and the two endpoint comparisons is bounded by
the sum $D_n$. This proves
\eqref{eq:partialstep}. Summing the convergent series proves
the limit assertion. For the uniform statement hold each
initial family fixed through its entire sequence of larger
levels and apply the same series bound. Only then let the
size of the initial family tend to infinity.
\end{proof}

\begin{lem}\label{lem:r8_stripconc}
In the setting of Proposition~\ref{prop:partialdigits}, suppose the
$Q_{n,l}$ and the two endpoints have strip $L^1$ errors
$O(n^{-J})$ about constants, with the endpoint constants
$c_n,c_{n+1}$, on the strip at $\sqrt n$. Then
\[
                 |c_{n+1}-c_n|\ll n^{-(J-18A)/10}.
\]
\end{lem}
\begin{proof}
Since $|S_l|\gg_B n^{-3B}$, each change
of set contributes $O_B(n^{3B-J})$ to $D_n$. Take
$B=3(J+2A)/10$ in \eqref{eq:partialstep}.
\end{proof}

A single $J>18A+10$ suffices for convergence. To obtain
arbitrary-power accuracy take arbitrarily large $J$.
If the endpoint at $n+1$ is controlled only on its own strip
at $\sqrt{n+1}$, intersect all the $S_l$ with that strip.
Their product construction loses at most half their measure.
To identify the limit with one obtained by taking the
height to infinity first, one still needs the specified
endpoint comparison with the values at large height.

\subsection{Scalar estimates for the changes of averaging set}
\label{sec:r8_scalar}
\sectionopening{In this subsection, we reduce each difference $\langle Q\rangle_S-\langle Q\rangle_{S'}$ in Proposition~\ref{prop:partialdigits} to averaged positive parts and means of probability laws (Lemma~\ref{lem:r8_meanhinge}), with explicit quadrature errors, errors for unbounded laws and errors for replacement by a nearby family.}

There is a useful weakening of the concentration hypothesis.
Suppose the squared norm $Q(z)$ is the second moment of a
probability law $\nu_z$ on $\R$, measurably depending on $z$.
For a positive-measure subset $S$ of a strip put
\[
   L_S(t)=\left\langle\int (x-t)_+\,d\nu_z(x)\right\rangle_S,
      \qquad u_S=\left\langle\int x\,d\nu_z(x)\right\rangle_S .
\]
The same notation includes a single reference law for a
proposed value.

\begin{lem}\label{lem:r8_meanhinge}
If the laws are supported on $[-H,H]$,
then for two such averages
\begin{equation}\label{eq:meanhinge}
 \langle Q\rangle_S-\langle Q\rangle_{S'}
   =2\int_{-H}^H(L_S(t)-L_{S'}(t))\,dt-2H(u_S-u_{S'}).
\end{equation}
\end{lem}
\begin{proof}
For $|x|\le H$ one has $2\int_{-H}^H(x-t)_+\,dt=(x+H)^2$.
Integrate against $\nu_z$ and average over $S$ and $S'$.
\end{proof}

Thus for
centered laws an error $\epsilon$ at each threshold gives
$4H\epsilon$ in this comparison. The errors only concern
averages over two specified sets, and it even suffices to
bound their signed integral.

For a finite computation use a uniform subdivision of $[-H,H]$ of
mesh $h$. The trapezoidal sum for $t\mapsto(x-t)_+$ is exact
except in the interval containing $x$, where its error is
$u(h-u)/2\le h^2/8$ for $u$ the distance of $x$ from the left
endpoint. Hence \eqref{eq:meanhinge} has additional error at
most $h^2/2$ after this replacement. For unbounded laws the
same calculation applies with error at most
\[
  H^{-2}
  \left(\left\langle\int |x|^4d\nu_z(x)\right\rangle_S+
        \left\langle\int |x|^4d\nu_z(x)\right\rangle_{S'}\right)
\]
in addition to the quadrature error. In fact the missing term
in the scalar identity is $(|x|-H)_+^2$. In particular with
a polynomial fourth-moment bound, taking $H$ and $1/h$ of
polynomial size permits any prescribed inverse power precision,
provided the scalar comparisons have the corresponding accuracy.
For example, with both fourth moments $O(n^a)$, use
$H=n^{(a+J)/2}$, $h\le n^{-J/2}$ and compare the averaged
positive parts and the means to $O(n^{-J}/H)$ for an
$O(n^{-J})$ error.

A surrogate family $\widehat Y$ suffices in each such comparison
if both families have norms at most $B_0$ and the mean distance
on the set is at most $\eta$. Indeed replacing the actual squared
norm by the surrogate second moment then changes the mean by at most
$2B_0\eta$. If only the actual norms are bounded, replace the
surrogate squared norm by $\min(\|\widehat Y\|^2,B_0^2)$ before
taking means, using that $u\mapsto\min(u^2,B_0^2)$ is
$2B_0$-Lipschitz on $[0,\infty)$. In this case the
scalar estimates must concern laws realizing the truncated
second moments, for example by rescaling each surrogate law
to the smaller norm.

\subsection{Recovering the comparison after addition}
\label{sec:r8_addition}
\sectionopening{In this subsection, we show that after adding a common mark $R$ to all marks, the distance $D$ of the shifted optimizers and the pairing $P=[Y,R]$ are bounded by the difference of the squared norms and the mean mark distance (Lemma~\ref{lem:r8_carry}). Integrated, this gives arbitrary inverse-power decay of $\int D$ and $\int P$ from a signed estimate and a mean error estimate. This is needed in applications which also use the displacement estimates of Section~\ref{sec:separation}.}

We state which properties of the addition operation suffice. Use the metric pairing of
Section~\ref{sec:ranktest}.

\begin{lem}\label{lem:r8_carry}
Suppose
that marks and optimizers lie in a common metric cone with
nonnegative scalar multiplication and commutative addition.
Assume homogeneity of the pairing in each variable and
\[
 \|x+y\|^2=\|x\|^2+2[x,y]+\|y\|^2,\quad
 [w,x+y]\ge[w,x]+[w,y],\quad d(x,x+y)=\|y\|.
\]
No associativity for three distinct summands will be used.
Let $m,m'$ denote the two endpoint families and $X,Y$ their
optimizers. Use one common admissible set and assume the maximum
conditions also after adding one common mark $R$ to each raw
mark. Require \eqref{eq:gainmixed} for both cross-comparisons
$(m,m+R)$ and $(m+R,m'+R)$. Only the raw marks need have norm
at most one. Write $r_0=\|R\|$ and suppose
\begin{align*}
 [X,R]&=0,\qquad [m_i,R]=0,\qquad [m'_i,R]\ge0,\\
 [Y_a,R]&\ge\int[a_i,R]\,d\lambda_z(i),\\
 g_a(0)&=0,\qquad g_a(y)\le [Y_a,y],\qquad
 g_{m'+R}(y)\ge g_{m'}(y)+b[R,y].
\end{align*}
Here $a$ ranges over the families used, the mark conditions
hold almost everywhere, and $m+R$ means $(m_i+R)_i$.
Let
\[
 \epsilon=\int d(m_i+R,m'_i+R)\,d\lambda_z(i),\quad
 D=d(X+bR,Y+bR),\quad P=[Y,R].
\]
Then
\begin{align}
 D^2&\le \|X\|^2-\|Y\|^2+2\epsilon\|Y\|,
                                      \label{eq:carrydist}\\
 P^2&\le r_0 bP,\qquad
 0\le2bP\le \|X\|^2-\|Y\|^2+2b(1+r_0)D .\label{eq:carrypair}
\end{align}
\end{lem}
\begin{proof}
Put $Z=Y_{m+R}$.
The comparison of optimizers gives $d(X,Z)\le br_0$.
Also $[Z,R]\ge br_0^2$ by the hypotheses. Expanding with
the cone identities gives
\[
 d(Z,X+bR)^2\le d(Z,X)^2+b^2r_0^2-2b[Z,R]\le0.
\]
Thus $Z=X+bR$. By \eqref{eq:gainmixed} at $Y,0$,
\[
 [X+bR,Y]\ge g_{m+R}(Y)\ge
           \|Y\|^2+bP-\epsilon\|Y\|.
\]
Using $[X+bR,R]\ge br_0^2$ and superadditivity in the
second argument yields
\[
 [X+bR,Y+bR]\ge\|Y\|^2+bP+b^2r_0^2-\epsilon\|Y\|.
\]
Subtract twice this from the sum of the two squared norms
to obtain \eqref{eq:carrydist}. The assumptions imply
$P\ge0$, and $P\le r_0\|Y\|\le r_0 b$ by the reverse triangle
inequality in the definition of the pairing. Finally
$\|Y+bR\|^2-\|X+bR\|^2=\|Y\|^2-\|X\|^2+2bP$ and both augmented
norms are at most $b(1+r_0)$. This gives \eqref{eq:carrypair}.
\end{proof}

Consequently it suffices, for polynomially bounded $r_0,b$,
to have on a common probability strip for every $J>0$
\[
 \int(\|X\|^2-\|Y\|^2)\le C_J n^{-J},
       \qquad \int\epsilon\le C_J n^{-J}.
\]
These are a signed upper bound and a mean error bound.
Integrating \eqref{eq:carrydist} and using $\|Y\|\le b$
gives arbitrary inverse-power decay of $\int D^2$, hence of
$\int D$. Integrate the second inequality of \eqref{eq:carrypair}
to get the same decay of $\int bP$, and use its first inequality
and Cauchy--Schwarz for $\int P$. This avoids dividing by $b$.
Separate concentration about $c_n,c_{n+1}$ with arbitrarily small
inverse-power errors in $L^1$ suffices if $|c_n-c_{n+1}|$ has
the same decay. Means on two different sets alone do not give
the required signed estimate. The comparison of
the raw marks after addition and the scalar estimates for
the actual prime data remain separate hypotheses.

\section{Translations of a finite box and the sampling estimates}
\label{sec:entropy}
\sectionopening{In this section, we study the three sampling estimates of Section~\ref{sec:samplecriterion}, Hypotheses~\ref{hyp:one}, \ref{hyp:flag} and~\ref{hyp:power}, with Shannon entropy. For small translations, Lemma~\ref{lem:translateentropy} compares the conditional entropies of the values $F_j(c)$ with the entropies of the rounded values $R_{B_j}(Ug)$. For translations of the size of the whole box we use mixed-radix coordinates and independent offsets (Subsection~\ref{sec:longbox}, Lemmas~\ref{lem:r8_coords} and~\ref{lem:higherdigits}, Proposition~\ref{prop:longtrans} and Corollary~\ref{cor:shiftperm}).\par
In Subsection~\ref{sec:r8_variational} we state estimates for a nonnegative quantity $V$ and a superadditive function $P$ which give lower bounds for the mean $S$ of $V$ (Lemmas~\ref{lem:r8_initialS} and~\ref{lem:longS}), and in Subsection~\ref{sec:r8_local} estimates at one interval and at a translate which bound $S$ from above. Theorem~\ref{th:transferest} shows that these estimates imply Hypotheses~\ref{hyp:one}--\ref{hyp:power}, hence a common number field for the good traces by Theorem~\ref{th:sample}. For a general Maass form these estimates are hypotheses. Section~\ref{sec:polyvar} proves several of them for a space of vector polynomials, and Sections~\ref{sec:dettransfer} and~\ref{sec:residue} study \eqref{eq:nearinsert} and \eqref{eq:farinsert}.}

Passing from a translation to a count of primes involves two
problems: comparing readings of the same integer point in different
coordinates, and controlling a variational average of the readings
as a function of the prime. We treat the first by a finite argument,
including shifts of size comparable with the whole box, and give
sufficient inequalities for the second. Their application to a general Maass form is
conditional.

\subsection{Small translations}
\label{sec:r8_small}
\sectionopening{In this subsection, we recall the elementary properties of entropy and prove that a translation $W=J-d_v(U)$ of the box by a small variable $U$ turns the conditional entropy of $F_j(c)$ given $W$ into the entropy of the rounded values $R_{B_j}(Ug)$, up to $(a+D)\log3=o(H)$, at every crossing \eqref{eq:crossprod} (Lemma~\ref{lem:translateentropy}). The lemma is used in Subsections~\ref{sec:longbox}--\ref{sec:r8_local} and in Section~\ref{sec:dettransfer}.}

Use the parameters of \eqref{eq:full}, with $a=\#B_0$. Use natural logarithms and
write $\mathsf h$ for entropy, given by $-\sum p\log p$ on a finite
distribution, with the summand zero at $p=0$. Conditional entropy
is the mean of the entropies on the fibres. Expanding the logarithm
of a joint probability proves
\[
 \mathsf h(A,B\mid C)
 =\mathsf h(A\mid C)+\mathsf h(B\mid A,C).
\]
Concavity of $-p\log p$ shows that extra conditioning can only
decrease the mean and that a variable with at most $m$ values has
entropy at most $\log m$. Also $\mathsf h(A)\ge-\log\max_a\Pr(A=a)$
term by term. These facts apply even to very large finite sets.

Fix a positive integer $D$. Put $M_0=4^n$ and let $J$ be uniform
on $\{0,\ldots,M_0-1\}^D$. For $c,v\in\R^D$ set
\[
 F_j(c)=F_{B_j}(c\cdot J/2^n),\qquad
 d_v(u)=\lfloor 2^nuv+{\tfrac12}\rfloor
\]
with coordinatewise rounding. Assume $c,v$ are bounded and
$\max_i|c_i|$ is bounded below by a positive constant. These
bounds can depend on parameters held fixed as $n\to\infty$.
Think of $c$ as the coefficients at a point and $v$ as a
direction at a translate. The crossing condition for a number $g$ is
\begin{equation}\label{eq:crossprod}
                   |c\cdot v-g|\le 2^{-3n}.
\end{equation}
For instance, on a compact group with a two-dimensional unitary
representation $R$ put $g(z)=\Re\tr R(z)+2\Im\tr R(z)$. Work in
real coordinates on the span of the matrices $R(y)$, using a basis
of such matrices. For the column of coordinates $v(y)$ and the
linear functional $c(z)$ given by
$A\mapsto\Re\tr(R(z)^{-1}A)+2\Im\tr(R(z)^{-1}A)$ one has
$c(z)\cdot v(y)=g(z^{-1}y)$. The value $g(1)=2$ and compactness
give the required uniform bounds, and each coordinate vector is
attained by $v$. This example supplies the linear identity. It
gives no distribution theorem for the elements of the group
attached to the primes.

\begin{lem}\label{lem:translateentropy}
One has $\mathsf h(F_j(c))=H_j+o(H)$. If $U$ is uniform on a
nonempty finite subset of $[-2^{n/2},2^{n/2}]$ and independent of
$J$, put $W=J-d_v(U)\bmod M_0$. Under \eqref{eq:crossprod},
\[
 \left|\mathsf h(F_j(c)\mid W)-
       \mathsf h(R_{B_j}(Ug))\right|\le (a+D)\log 3=o(H),
 \qquad
 \mathsf h(J,U\mid W)=\mathsf h(U).
\]
\end{lem}
\begin{proof}
Condition on all coordinates except one with maximal $|c_i|$
and apply \eqref{eq:full}. This proves the first claim since
$F_j(c)$ takes at most $\exp H_j$ values. The translation of the box
modulo $M_0$ is a permutation, so $W$ is uniform and independent
of $U$. The pair $(W,U)$ determines $J$. Supply the at most $3^D$
possible wrap vectors $k$ in $J=W+M_0 k+d_v(U)$, valid for all
large $n$. For each entry $\lambda_l$ of $B_j$,
\[
 \left|\lambda_l\, c\cdot d_v(U)/2^n-\lambda_l Ug\right|
 \le 2^{n/4}\bigl(2^{-n-1}\textstyle\sum_i|c_i|+2^{-5n/2}\bigr)
 <1/2 .
\]
Thus the difference between the floor for $J$ and the sum of
the floor for $W+M_0 k$ and the rounded integer for $Ug$ is
$-1,0$ or $1$. The assertion persists modulo $b$. Given $W$,
each reading determines the other up to these choices. The chain
rule in both directions proves the bound. Finally $a/H=1/\log b$
tends to zero.
\end{proof}

In particular, at a separating crossing \eqref{eq:sep} the two
conditional entropies for $j,j+1$ are respectively
$H_j-H_{j+1}+o(H)$ and at most $\eta H+o(H)$. At any other crossing
where the count for the relevant tuple is at most $e^{\eta H}$,
the latter upper bound applies to that tuple as well. These are
bounds on the same probability space even for different $c$.

\subsection{Long translations and independent offsets}
\label{sec:longbox}
\sectionopening{In this subsection, we treat translations by elements $u\in U_*$ of Hypothesis~\ref{hyp:flag}, of size comparable with the whole box. We introduce mixed-radix coordinates $D_{rj}$ of $J$ with independent offsets $O_{rj}$ (Lemma~\ref{lem:r8_coords}), show that the coordinates of high index determine $J_j$ up to $L_r$ (Lemma~\ref{lem:higherdigits}), and construct a triangular change of offsets under which the translate $J-d_v(u)$ is almost determined by the remaining coordinates (Proposition~\ref{prop:longtrans}). Corollary~\ref{cor:shiftperm} compares with a translation independent of the point. These results are used in the proof of Lemma~\ref{lem:longS}.}

Use the parameters $n_0,n,t,U_*$ of Hypothesis~\ref{hyp:flag},
with $n\le QH$ for a sufficiently large fixed $Q$. Put
$m=\lfloor(n-n_0)/t\rfloor+2$, and write
\[
 {\cal U}(z)=\sum_{l=0}^{m-1}z_l a_l,\qquad
                  z\in\{0,\ldots,b-1\}^{m}.
\]
Different tuples $z$ may give the same value ${\cal U}(z)$. For any
$0\le x\le2^{n+1}$ we can find a tuple $z$ with
\begin{equation}\label{eq:longmesh}
 |{\cal U}(z)-x|\le 2^{n_0-t}+m2^{t+n_0/2}=o(2^{n_0}).
\end{equation}
Indeed $2^{n_0-t}b^m\ge 2^{n+1}$, so round down in units of
$2^{n_0-t}$ using at most $b^m-1$ units, then expand to base $b$.
The errors in the $m$ weights give the second term. Here
$t=o(n_0)$ and $\log n=o(t)$.

Choose powers of two
\[
 L_0=1,\qquad L_1=2^{n-n_0},\qquad L_2=2^{n+n_0},\qquad
 L_2<L_3<\cdots<L_R=M_0.
\]
For $r<R$ put $b_r=L_{r+1}/L_r$. Require $Q^{10}\le b_r\le Q^{22}$
when $2\le r<R$. This is possible for all sufficiently large $n$.
Divide the $n-n_0$ factors of two in $M_0/L_2=2^{n-n_0}$ into groups of
$\lceil10\log_2 Q\rceil$ and combine any final remainder with
the preceding group. For $0\le r<R$ and $1\le j\le D$ take
independent uniform offsets $O_{rj}\bmod M_0$, independent of
$J$. Use the following coordinates on the enlarged space,
giving each a step as indicated.
\[
 \begin{array}{ll}
 D_{rj}=\lfloor(J_j+O_{rj})/L_r\rfloor\bmod b_r
                                         &\text{at step }2r,\\
 O_{rj}                                  &\text{at step }2r+1 .
 \end{array}
\]
Call a change of coordinates
triangular if it permutes the range of each coordinate by a
permutation depending only on coordinates of strictly higher step.

\begin{lem}\label{lem:r8_coords}
The coordinates $D_{rj}$ and $O_{rj}$ are independent and uniform
on $\Z/b_r\Z$ and $\Z/M_0\Z$, respectively. The same holds for the
coordinates obtained by any triangular change.
\end{lem}
\begin{proof}
Given the offsets and $J_j\bmod L_r$, the coordinate $D_{rj}$ determines
$J_j\bmod L_{r+1}$. Thus there is a bijection from the box times the
offsets onto the product of the ranges of the coordinates. A triangular
change is again a bijection, since the coordinates can be recovered
from the highest step downwards.
\end{proof}

\begin{lem}\label{lem:higherdigits}
For each $r<R$ and $j$ there is an integer $a_{rj}\in[0,M_0)$
depending only on the coordinates $D_{sj}$ and $O_{sj}$ with $s\ge r$,
such that except with probability at most $2/b_r$,
\[
              0\le J_j-a_{rj}< L_r .
\]
Consequently for the tuple $K$ of all coordinates except
the $D_{0j}$ one has $\mathsf h(F_0(c)\mid K)=o(H)$.
\end{lem}
\begin{proof}
Write $u_s=(J_j+O_{sj})\bmod L_s$ and put $u_R=J_j$.
Each $u_s$ is uniform. Given the specified coordinates, choose
the unique compatible entry for which the remainder at $r$ is zero.
Indeed this fixes the entry modulo $L_r$, and the coordinates
$D_{sj}$, $s\ge r$, in increasing order then give it modulo $M_0$.
If $u_s\ge L_r$ for all
$r<s\le R$, subtracting $u_r$ from $J_j$ preserves membership
in the box and every given coordinate. Thus $a_{rj}=J_j-u_r$ in this
case. The excluded probability is at most
$\sum_{s>r} L_r/L_s\le2/b_r$.

Apply the estimate at $r=1$ to all columns. Outside an event of
probability at most $2D/b_1$, replacing $J_j$ by $a_{1j}$ changes
the arguments of the floors by at most
$2^{n_0/4}2^{-n_0}\sum_j|c_j|<1$. The entropy of the indicator of
this event, plus that of the changes or, on the event, of the entire
reading, is at most
$\log2+a\log3+2DH/b_1=o(H)$.
\end{proof}

\begin{prop}\label{prop:longtrans}
Suppose $v_i\ge1/2$ and $|v_j/v_i|\le Q^{-33}$ for $j\ne i$.
There is a triangular change of offsets $O\mapsto O'$ preserving
all coordinates $D_{rj}$, and a choice of $u\in U_*$ depending on
the point, with the following properties. Let $W_i$ be the tuple
of all coordinates of the new system except
$\mathcal D_i=\{D_{ri}:2\le r<R\}$.
Then
\begin{align}
 \mathsf h(J,O\mid W_i)&=\mathsf h(J\mid W_i)
                       =(n-n_0)\log2,\label{eq:hidecost}\\
 \mathsf h(J-d_v(u)\mid W_i)&\ll_D 1+nQ^{-10}.
                    \label{eq:recovercost}
\end{align}
The second estimate is for the ordinary integer difference. At
every crossing \eqref{eq:crossprod} with
$N_0(U_*,g)\le e^{\eta H}$ it follows that
\begin{equation}\label{eq:longquiet}
 \mathsf h(F_0(c)\mid W_i)
             \le (\eta+O_D(Q^{-9})+o(1))H.
\end{equation}
\end{prop}
\begin{proof}
\proofstep{The change of offsets}
For $2\le r<R$ choose $u_r$ deterministically by
\eqref{eq:longmesh} for $x=a_{ri}/(2^nv_i)$, which lies in the
required interval. Set $u_R=0$ and $a_{Ri}=0$. Put
\[
 d^{(r)}=d_v(u_r),\qquad d=d^{(2)},\qquad u=u_2,\qquad
 O'_{rj}=O_{rj}+d^{(\max(2,r+1))}_j\bmod M_0 .
\]
The change at step $2r+1$ uses only original coordinates at
higher steps. Moreover, given $J$ and all the new offsets one can
recover the old offsets from the highest down, since every
coordinate $D_{sj}$ of higher step can be computed as soon as its
own offset is known. The coordinates in $\mathcal D_i$ are
independent of those in $W_i$. Their
entropy is $\log(M_0/L_2)$, proving \eqref{eq:hidecost}.

\proofstep{Coordinates with $j\ne i$}
For $r=0,1$ the coordinates $D_{rj}$ in $W_i$ are exactly those of $J-d$
with offsets $O'$. This recovers $J-d\bmod L_2$. Consider a coordinate
$D_{rj}$ with $r\ge2$ and $j\ne i$. By \eqref{eq:longmesh} we
have $|2^nu_rv_i-a_{ri}|\le L_2/4$ for large $n$, uniformly for
all indices, including $R$. Outside a set of probability at most
$4Q^{-10}$ we can use Lemma~\ref{lem:higherdigits} at both $2$
and $r+1$, the latter bound being automatic at $R$. Consequently
\[
 |d^{(r+1)}_j-d_j|
 \le Q^{-33}(L_{r+1}+2L_2)+1\le 2Q^{-10}L_r .
\]
Here we used $b_r\le Q^{22}$ and $L_2\to\infty$. Hence the
coordinate at $(r,j)$ of $J-d$ with offsets $O'$ can differ from
$D_{rj}$ only on
the exceptional set or if $(J_j+O_{rj})\bmod L_r$ lies within
$2Q^{-10}L_r$ of an endpoint. This last remainder is uniform.
No independence from the exceptional set is necessary. The total
probability of disagreement is at most $12Q^{-10}$ for large $n$.

\proofstep{Entropy of the corrections}
If the disagreement probability is $p$, the entropy of the indicator
of disagreement plus that of the correct coordinate on disagreement
is at most
$-p\log p-(1-p)\log(1-p)+p\log b_r\ll Q^{-10}\log b_r$.
Indeed the first two terms sum to at most $p\log(e/p)$ and
$b_r\ge Q^{10}$. Sum over columns and use
$\sum_{r\ge2}\log b_r=(n-n_0)\log2$, where $r<R$ is understood.
This recovers the transverse differences modulo $M_0$. They have
a bounded number of possible integer lifts since
$|2^nuv_i|\le M_0+L_2/4$ and $|v_j/v_i|\le1$. In column $i$
we have $|J_i-d_i|\le 2L_2$ except with probability $2Q^{-10}$.
Its residue modulo $L_2$ requires only a bounded number of choices
there. Even on the exceptional event it has $O(M_0)$ possible values.
The indicator of the event
and the lift thus contribute $O(1+nQ^{-10})$, proving
\eqref{eq:recovercost}. Finally $|u|\le2^{n+2}$. Add the
rounded reading $R_{B_0}(ug)$, of entropy at most $\eta H$, and use
the same floor comparison as in Lemma~\ref{lem:translateentropy}
with $J-d$ known. The rounding contributes at most $a\log3$.
Since $n\le QH$, this gives \eqref{eq:longquiet}.
\end{proof}

The shift $u$ in the proposition need not be independent of the
point. We now compare with an independent shift, retaining the
entire original integer point in the comparison. For two finite
variables define
\[
 \Delta(Y,Y')=\mathsf h(Y\mid Y')+\mathsf h(Y'\mid Y).
\]

\begin{cor}\label{cor:shiftperm}
Adjoin a uniform independent tuple $Z\in\{0,\ldots,b-1\}^m$ to
$(J,O)$. There is a permutation $\gamma$ of this space fixing $J$
such that
\[
 Y=(W_i,Z),\qquad
 Y'=\big(O,J-d_v({\cal U}(Z))\bmod M_0\big)\circ\gamma
\]
satisfy $\Delta(Y,Y')\ll_D 1+nQ^{-10}+m+t$.
In particular $\Delta(Y,Y')/H\ll_D Q^{-9}+o(1)$.
\end{cor}
\begin{proof}
Take a tuple $z$ with ${\cal U}(z)=u$ for the chosen $u=u_2$,
determined by $(J,O)$. The map
\[
 \gamma(J,O,Z)=(J,O',Z+z\bmod b)
\]
is bijective by the descending inversion above. Addition is
coordinatewise. Given $Y$, we know $O'$ and $Z$. Add $J-d$
as in \eqref{eq:recovercost} and one carry $e_l\in\{0,1\}$
for each coordinate. Then
\[
 {\cal U}(Z+z\bmod b)=u+\sum_l(Z_l-be_l)a_l.
\]
Rounding a sum differs from the sum of roundings by at most one
per coordinate. Thus $\mathsf h(Y'\mid Y)\ll_D 1+nQ^{-10}+m$.
The missing entropy of $Y$ relative to the full space is
$(n-n_0)\log2$. For $Y'$ it is $mt\log2$, since for any fixed
tuple the translation is a permutation modulo $M_0$. Hence
\[
 \mathsf h(Y\mid Y')=\mathsf h(Y'\mid Y)
                           +(mt-n+n_0)\log2
                     \le\mathsf h(Y'\mid Y)+2t\log2.
\]
Finally $m=O(n/t+1)=o(H)$ for fixed $Q$, as required.
\end{proof}

\subsection{A variational comparison}
\label{sec:r8_variational}
\sectionopening{In this subsection, we introduce the nonnegative quantity $V$ attached to systems of intervals, with mean $S$, and the lower estimates \eqref{eq:pairP}--\eqref{eq:offsetP} and \eqref{eq:directionP} for a superadditive function $P$. They give $S\ge H/(8Dn\log2)$ (Lemma~\ref{lem:r8_initialS}) and, for the enlarged box of Subsection~\ref{sec:longbox}, $S\ge c_0H/n_0$ (Lemma~\ref{lem:longS}). Conditional entropy gives an example of such a function (Lemmas~\ref{lem:r8_PA} and~\ref{lem:r8_PAdiff}). These lower bounds are used in the proof of Theorem~\ref{th:transferest}; \eqref{eq:pairP}, \eqref{eq:pairPK} and \eqref{eq:offsetP} are proved for a polynomial model in Section~\ref{sec:polyvar}.}

All constants below are
uniform in the fixed parameters of the three sampling problems,
apart from dependence on the form, its chosen prime set and $D$.
Terms $o(1)$ are uniform over the chosen pairs $(c,v)$ for each choice
of the fixed parameters.

Take an integer $B\ge100$, unrelated to the modulus $b$.
Use finitely many intervals $(\xi_i,\xi_i+\ell)$ of nonnegative
left endpoint with successive endpoints separated by at least
$2\ell$, and positive heights $h_i$. Index the intervals in
increasing order from zero. Require
\[
  0<\ell\le B^{-8},\qquad m_i=h_i\ell\le 2B^{-7},\qquad
                      \sum_i m_i=2B .
\]
Call this system bounded by $q_0$ if
$\max\big(2B+2,\ \#\{i\},\ \ell^{-1},\ \max_i\max(h_i,h_i^{-1},e^{\xi_i})\big)\le q_0$. We use two choices below.

Assign to each interval a tuple $B_j$ or a blank, and a random
threshold, independently uniform among the midpoints of $2B^9$
equal subintervals of $[-B,B]$. The notation permits the reading
and its associated mark to vary within each interval. For every
assignment and threshold vector assume a nonnegative quantity
$V$, zero for all blanks. Thresholds at blank positions have no effect.
With each fixed system of intervals and tuples the same function
$V$ and the same insertion quantities $R_i(j),P_i(j)$ below are
required to work for every
candidate prime and translation. Write $S_j$ for the expectation of $V$ when
all intervals use $B_j$, and put $S=S_0$. In geometric applications
$V$ is a variance.

\paragraph{Lower estimates.}
Use either just the coordinates of $J$, with $K$ their full set,
or the coordinates of Subsection~\ref{sec:longbox}, with $K$ the set
in Lemma~\ref{lem:higherdigits}. A set of indices also
denotes the tuple of the corresponding coordinates. Denote the entropy of coordinate
$l$ by $a(l)$ and the corresponding unit vector by $e_l$. For
each of the two systems in use suppose there is a positively
homogeneous superadditive function $P$ on real coordinate weights
such that
\begin{align}
 |P(x)|&\le \sqrt S\,\|x\|_a,\qquad
             \|x\|_a^2=\sum_l a(l)x_l^2,\label{eq:pairP}\\
 P(\mathbf1_K)&\ge\frac1{\sqrt H}\inf_c
 \left(\mathsf h(F_0(c))-2\sqrt{H\,\mathsf h(F_0(c)\mid K)}\right)
                     -\tfrac14\sqrt H .\label{eq:pairPK}
\end{align}
The infimum uses the chosen coefficient vectors, with the
uniform bounds specified above.

\begin{lem}\label{lem:r8_initialS}
Assume \eqref{eq:pairP} and \eqref{eq:pairPK}. Then for large $n$
one has $P(\mathbf1_K)\ge\frac12\sqrt H$ in both systems of coordinates, and
\begin{equation}\label{eq:initialS}
 S\ge\frac{H}{8Dn\log2}.
\end{equation}
\end{lem}
\begin{proof}
For the original box $P(\mathbf1_K)\ge
\frac12\sqrt H$ by Lemma~\ref{lem:translateentropy}, and
$\|\mathbf1_K\|_a^2=2Dn\log2$. Thus \eqref{eq:pairP} gives
\eqref{eq:initialS}. For the enlarged box the same
lower bound on $P(\mathbf1_K)$ follows by
Lemma~\ref{lem:higherdigits}.
\end{proof}

In the enlarged box assume also that
\begin{equation}\label{eq:offsetP}
 P(x+e_l)\le P(x)\quad
 \text{if }l=O_{rj},\ l'=D_{rj},\ x\ge0,\ x_l=x_{l'}=0.
\end{equation}
The paired coordinate $D_{rj}$ is excluded since it is the only other
coordinate using the offset $O_{rj}$.

One elementary example of the preceding properties
comes from conditional entropy. This example does not address
the estimates over primes below. Fix $A=F_0(c)$. For independent
coordinates denote by $T_E$ the tuple of coordinates with indices in a set $E$. Put
\[
 I(E)=\mathsf h(A)-\mathsf h(A\mid T_E).
\]
For each ordering of the indices use the increments $p_l$ of $I$
along that ordering. For the set $E$ of predecessors the increment
is $a(l)-\mathsf h(T_{\{l\}}\mid T_E,A)$ by the chain rule and
independence. It belongs to $[0,a(l)]$ and increases when $E$
increases. In particular $\sum p_l=\mathsf h(A)$. Set
\[
 P_A(x)=H^{-1/2}\min_{\text{orderings}}\sum_l p_l x_l .
\]

\begin{lem}\label{lem:r8_PA}
The function $P_A$ is positively homogeneous and superadditive,
$P_A(\mathbf1_E)=I(E)/\sqrt H$, and $P_A$ satisfies \eqref{eq:pairP}
with $S=1$, \eqref{eq:pairPK} and \eqref{eq:offsetP}. The same statements hold
for a probability average of these functions, with $I(E)$ averaged
against the same probability measure.
\end{lem}
\begin{proof}
The minimum is attained by a decreasing order of $x_l$. Indeed
placing the larger weight first in an adjacent pair diminishes
its increment, preserving the sum of the two increments and all
other terms. Thus $P_A(\mathbf1_E)=I(E)/\sqrt H$. A minimum of
linear functions is superadditive and positively homogeneous.
Cauchy--Schwarz and $\sum_{a(l)>0}p_l^2/a(l)\le H$ give
\eqref{eq:pairP} with $S=1$, and
$\mathsf h(A\mid K)\le H$ gives \eqref{eq:pairPK}. For
\eqref{eq:offsetP} place the offset before its paired coordinate,
which has weight zero in both evaluations. Its increment is
zero by independence from $A$ and the other preceding coordinates.
Moving it among those coordinates has no effect on any increment.
The same conclusions hold for any probability average of these
functions.
\end{proof}

\paragraph{The arithmetic estimate for long translations.}
Use $\Lambda=4Dn$ and $R_l=\Lambda^{\operatorname{step}(l)}$.
We require the following comparison for the same $S$ and the
enlarged box. The same function $P$ must work simultaneously
for all $i$ at this $n$. Suppose $n\le QH$, the interval system is bounded
by $Q$, and $0<\eta\le1$. Let $E$ be a set of primes satisfying
\begin{equation}\label{eq:longbad}
 \#\{p\in E:p\le x\}\le Qx^{1/4}
                       \quad(1\le x\le Q^{C_0}).
\end{equation}
Here and below $C_0\ge 2$ denotes a sufficiently large fixed
constant. Use the pairs $Y,Y'$ of Corollary~\ref{cor:shiftperm}
in each direction $v$ allowed in Proposition~\ref{prop:longtrans},
uniformly on the chosen bounded sets. Suppose $N_0(U_*,g_p)\le e^{\eta H}$ for $p\notin E$ and
at all crossings with $g=g_p$ for these primes one has
$\mathsf h(F_0(c)\mid W_i)\le \eta H$. Then require
\begin{equation}\label{eq:directionP}
 \frac{P(R)-P(R-\mathbf1_{\mathcal D_i})}{\sqrt H}
 \le C_0\left(\sqrt\eta+\frac BQ+
                       B\sup_v\sqrt{\Delta(Y,Y')/H}\right).
\end{equation}
It suffices to require this for primes up to $Q^{C_0}$.
We take $Q\ge C_0$. All conditions on primes in this section use the same
set $\mathcal P$ as Section~\ref{sec:samplecriterion}.

To see the distinction between this comparison and a statement
about a single reading, note the following.

\begin{lem}\label{lem:r8_PAdiff}
In the enlarged box,
\[
 P_A(R)-P_A(R-\mathbf1_{\mathcal D_i})
                      \le \mathsf h(A\mid W_i)/\sqrt H.
\]
\end{lem}
\begin{proof}
Triangular changes preserve the $\sigma$-algebra generated by the
coordinates of any union of highest
steps, even if only some coordinates of the lowest of these steps are
included. Descending inversion proves this assertion directly.
Consequently both minima may be computed in the changed coordinates,
ordered by decreasing step, with the coordinates of $\mathcal D_i$ last
within each step. The difference sums the increments at the coordinates
of $\mathcal D_i$.
Moving them all to the end can only increase that sum. The resulting
sum is exactly $\mathsf h(A\mid W_i)$ before normalization.
\end{proof}

The comparison \eqref{eq:directionP} requires an estimate for the
function attached to $S$ from estimates at prime crossings only.
Neither its identification with an average of $P_A$ nor the
availability of a suitable crossing for each individual $A$ is
assumed.

\begin{lem}\label{lem:longS}
Assume \eqref{eq:pairP}--\eqref{eq:pairPK},
\eqref{eq:offsetP} and the comparison \eqref{eq:directionP}.
There are constants $\eta_0,c_0>0$ such that for $Q$ sufficiently
large with $B/Q$ sufficiently small, if
\eqref{eq:longbad} holds for
$E=\{p:N_0(U_*,g_p)>e^{\eta_0 H}\}$, then
\[
                            S\ge c_0 H/n_0 .
\]
\end{lem}
\begin{proof}
\proofstep{The sets $\mathcal D_i$}
The comparison applies with $\eta=2\eta_0$ by
\eqref{eq:longquiet} for $Q$ large and then $n$ large. By
Corollary~\ref{cor:shiftperm}, the sum of the $D$ differences in
\eqref{eq:directionP} is at most $\frac18\sqrt H$ on taking
$\eta_0$ and $B/Q$ sufficiently small, $Q$ sufficiently large,
then $n$ large for all the fixed parameters.

\proofstep{The offsets}
For an offset $l$ with paired coordinate $l'$, put $u=1/R_l$ and
$x=uR-e_l-e_{l'}/\Lambda$. By superadditivity and
\eqref{eq:pairP}, $P$ is $\sqrt S$-Lipschitz in $\|\cdot\|_a$.
As $u\le1$, superadditivity and homogeneity give
\begin{align*}
 P(R)-P(R-e_l)&\le P(uR)-P(uR-e_l)\\
 &\le P(x+e_l)-P(x)+2\sqrt{S a(l')}/\Lambda\\
 &\le 2\sqrt{S a(l')}/\Lambda .
\end{align*}
This is the only use of \eqref{eq:offsetP}.

\proofstep{Conclusion}
Let $E_0$ consist
of the coordinates $D_{1j}$, so $\|\mathbf1_{E_0}\|_a^2=
2Dn_0\log2$. Partition $K\setminus E_0$ into single offsets and
the $D$ sets $\mathcal D_i$. For these parts $E_1,\ldots,E_f$,
superadditivity in the identity
\[
 fR=\mathbf1_K-\mathbf1_{E_0}
                    +\sum_{\nu=1}^f (R-\mathbf1_{E_\nu})
\]
yields
\[
 \tfrac12\sqrt H
 \le \sqrt{2Dn_0 S\log2}+\tfrac18\sqrt H+
                  \frac{2\sqrt S}{\Lambda}\sum_{r,j}\sqrt{\log b_r}.
\]
Since $\sqrt k\le k$ for positive integers,
$\sum_{r,j}\sqrt{\log b_r}\le2Dn\sqrt{\log2}$.
Our choice of $\Lambda$ bounds the last term by $\sqrt S$.
No limit of the functions $P$ is required. This proves the claim.
\end{proof}

\subsection{A local criterion and the change of variance}
\label{sec:r8_local}
\sectionopening{In this subsection, we define the local quantities $d(A,A';W)$ and $e(A;W)$ and bound them at the crossings given by the separation condition (Lemma~\ref{lem:r8_turnbounds}). We then state the estimates \eqref{eq:insert} for inserting a tuple at one interval and \eqref{eq:nearinsert}--\eqref{eq:farinsert} at a translate, in two ranges \eqref{eq:regularintervals} and \eqref{eq:powerintervals}, and prove that together with the lower bounds of Subsection~\ref{sec:r8_variational} they imply Hypotheses~\ref{hyp:one}--\ref{hyp:power} (Theorem~\ref{th:transferest}). Section~\ref{sec:polyvar} proves \eqref{eq:insert} for a polynomial model, and Sections~\ref{sec:dettransfer} and~\ref{sec:residue} study \eqref{eq:nearinsert} and \eqref{eq:farinsert}.}

On the box enlarged by the small translation variable $U$,
let $\mathrm{id}$ denote the full tuple of coordinates $(J,U)$. For nested readings
$A=F_j(c)$ and $A'=F_{j+1}(c)$ define
\begin{align}
 d(A,A';W)^2={}&
 \big(\mathsf h(A)-\mathsf h(A')+\mathsf h(\mathrm{id}\mid W)
       -2\mathsf h(A\mid W)\notag\\[-2pt]
 &\hspace{35mm}{}+2\sqrt{\mathsf h(A')\mathsf h(A'\mid W)}\big)/H,
                                                      \label{eq:turn}\\
       e(A;W)^2={}&\mathsf h(A\mid W)/H .\label{eq:quiet}
\end{align}
Take nonnegative square roots. In \eqref{eq:turn} this is
legitimate since $\mathsf h(A\mid W)$ is bounded both by
$\mathsf h(\mathrm{id}\mid W)$ and by
$\mathsf h(A)-\mathsf h(A')+\mathsf h(A'\mid W)$. The latter
inequality uses that $A'$ is a function of $A$.

\begin{lem}\label{lem:r8_turnbounds}
Suppose $\mathsf h(U)=H_j-H_{j+1}$ and the two counts of
\eqref{eq:sep} hold with $\eta=B^{-8}$. Then for large $n$,
at the specified crossing,
\begin{equation}\label{eq:turnbounds}
     d(A,A';W)\le 2B^{-2}.
\end{equation}
At any crossing where the count for
the corresponding tuple is at most $e^{B^{-8}H}$, one has
$e(A;W)\le2B^{-4}$.
\end{lem}
\begin{proof}
The first four terms in the numerator of \eqref{eq:turn} cancel up to $o(H)$
by Lemma~\ref{lem:translateentropy}, and the remaining term is
at most $(2B^{-4}+o(1))H$. The second assertion follows from the
same lemma.
\end{proof}

The square roots in these estimates have the following interpretation.
Suppose points $m(A),n(W)$ in a pointed metric space have squared
norms $\mathsf h(A),\mathsf h(\mathrm{id}\mid W)$ and admit a sum
and a symmetric pairing, with
\[
 \|x+y\|^2=\|x\|^2+\|y\|^2+2[x,y],\qquad
 \operatorname{dist}(x,y)^2=\|x\|^2+\|y\|^2-2[x,y].
\]
Suppose the pairing is superadditive and
\begin{gather*}
 [m(A),m(A')]=\mathsf h(A')\quad(A'\text{ a function of }A),\\
 -\sqrt{\mathsf h(A)\mathsf h(A\mid W)}
       \le [m(A),n(W)]\le-\mathsf h(A\mid W).
\end{gather*}
Then
\[
 \operatorname{dist}(m(A)+n(W),m(A'))/\sqrt H\le d(A,A';W).
\]
Indeed expand both squares and use superadditivity for the pairing
with $m(A')$. If a function $l_A$ is $1$-Lipschitz and vanishes on
$n(W,A)$, and the distance from $n(W,A)$ to $n(W)$ is at most
$\sqrt{\mathsf h(A\mid W)}$, then $|l_A(n(W))|/\sqrt H\le e(A;W)$.
These implications do not assert existence of such a
space for automorphic data.

\paragraph{Insertion at one interval.}
With interval $i$ blank and all other assignments and thresholds
fixed, write $V_i(j)$ for $V$ after inserting $B_j$ and $V_-$
for its value before insertion. Require numbers $R_i(j),P_i(j)$
with
\begin{equation}\label{eq:insert}
 \left|\mathbb E_i V_i(j)-V_--(m_i/B)R_i(j)\right|\le m_i^2,
               \qquad |R_i(j)-P_i(j)|\le C_0/B .
\end{equation}
The expectation uses only the new threshold. For a blank or an
empty tuple take $P_i=R_i=0$. This allows a variance of size
$O(m_i^2)$ from a threshold acting on a constant.
A sufficient condition for the first inequality is a bound $m_i^2$
on the error after subtracting $2m_i$ times the first variation
at each threshold, with $R_i$ equal to $2B$ times the mean first
variation. It follows by averaging.

At step $j$ use the following assignment at the other intervals,
denoting the indices of its tuples by $k_l$.
\begin{itemize}
\item For equally spaced intervals, put $k_l=j$ for $l>i$ and
$k_l=j+1$ for $l<i$.
\item For powers use only $j=0$, put $k_l=0$ for $l<i$ and
leave $l>i$ blank. Compare the insertion with a blank.
\end{itemize}
For the first type, allow one further comparison of an empty tuple
with a blank. It contributes at most $m_i^2$ by \eqref{eq:insert}.

\paragraph{Estimates at a translate.}
Use $w=2B+2$ and translate the $i$-th interval by
$y=r\log p$, with $r=1$ in the equally spaced case. Use any
small translation variable $U$ of entropy $H_j-H_{j+1}$ as in
Lemma~\ref{lem:translateentropy}. For every chosen pair $(c,v)$
write $W=J-d_v(U)\bmod M_0$. Define $\delta$ to be the supremum
of \eqref{eq:turn}'s square root at crossings with $g_{p,r}$.
For $E$ a finite set of primes let $\epsilon_E$ be the supremum
of $e(F_{k_l}(c);W)$ over the other nonblank intervals $l$ and
crossings with $g_q$ where
\begin{equation}\label{eq:otherstrips}
 q\notin E,\qquad
             |\log q-(y+\xi_i-\xi_l)|\le\ell .
\end{equation}
This interval is obtained by subtracting a point of the $l$-th interval
from one of the translated interval. In either supremum one may take
all the bounded coefficients and directions with
\eqref{eq:crossprod}, setting an empty supremum equal to zero.
Enlarging such a set of pairs weakens the corresponding requirement.

For these data require a real number $T_i(y,U)$ attached to the
translate satisfying the following two inequalities, with the same
value used for every admissible $E$,
\begin{align}
 P_i(j)+T_i(y,U)&\le P_i(j+1)+w\delta+\mathcal E,
                                                \label{eq:nearinsert}\\
 T_i(y,U)&\ge-C_0/B\quad\text{if }\epsilon_E\le2B^{-4},
                                                \label{eq:farinsert}
\end{align}
where $P_i(j+1)=0$ for comparison with a blank. The second
inequality is required when $y\ge 24\log q_0$ and
\begin{equation}\label{eq:othercost}
 \max_l h_l\sum_{\substack{q\in E\\\log q\ge y-2\log q_0}}
                  \frac{\log q}{q}\le B^{-1}.
\end{equation}
One may impose the larger threshold $y\ge C_0\log q_0$ as well.

The cardinality bound $\#E\le2e^{y/2}$ suffices for
\eqref{eq:othercost}. Indeed $\log q\le4q^{1/4}$, so the left
side is at most $8q_0^{5/2}e^{-y/4}\le8q_0^{-7/2}\le B^{-1}$
under the stated size conditions.

The required ranges and allowed errors are as follows. Both are
hypotheses on the quantities above. In particular, the second requires a
separate estimate at a \emph{fixed} prime.
\begin{enumerate}
\item For equally spaced intervals of spacing $\rho>0$, take
\begin{equation}\label{eq:regularintervals}
 0\le i<B^8,\quad
 \xi_i=i\rho,\quad \ell=B^{-8}\min(\rho,1),\quad
 h_i=2B/\min(\rho,1).
\end{equation}
For each fixed blank position, assignment of the specified type
and thresholds assume \eqref{eq:nearinsert}--\eqref{eq:farinsert}
when $\log p\ge \max(24,C_0)\log q_0$ outside a set of primes of
total logarithmic weight at most $q_0^{C_0}$. The exception must
work simultaneously for the small translations at that assignment.
Allow
\[
 \mathcal E\le C_0\{w/B^2+B^2(B^2 B^{-8}+m_i)\}
                                      \le 6C_0/B .
\]
\item At a fixed $p$ put $\ell=B^{-8}$ and choose a sufficiently
small constant $\epsilon>0$, with
\[
 \epsilon\le\min\left(\ell,\frac1{2\log p},
         \frac{\ell}{B^3\log p\,(\log p+w)}\right).
\]
Choose $J_*$ so large that $H_*=\sum_{j=1}^{J_*}1/j$ is at
least $2B/(\ell\epsilon)$, possible by grouping successive powers
of two. Take
\begin{equation}\label{eq:powerintervals}
 h_i=\frac{2B}{\ell H_*(i+1)},\qquad
 \xi_i=D_*^{i+1},\qquad 0\le i<J_* .
\end{equation}
Take $D_*\ge2$ sufficiently large. It suffices that the estimates
hold for one such system, all $r\ge r_0$ and all the indicated
assignments and thresholds. Both the system and $r_0$ must be
chosen before the sequence, independently of $n$. Allow
\[
 \mathcal E\le C_0\{w/B^2+B^2(\log p/\ell)(h_i\log p+w\epsilon)\}
                                       \le 4C_0/B .
\]
Indeed $h_i\le\epsilon$. The translated interval can have height
$(1-\epsilon)h_i$, so its height times the number of occupied
intervals is at most $\epsilon$. All $m_i$ satisfy the stated
bounds and sum to $2B$.
\end{enumerate}

For the latter range the order of choices can be arranged as
follows. Suppose at a fixed prime a transfer with
this error is available outside an exceptional set of auxiliary
directions of probability at most
\[
              C_1 q_1^{C_1}\exp(C_1\xi_{i-1}-\xi_i),
                      \qquad \xi_{-1}=1 ,
\]
with $C_1$ fixed and $q_1$ depending only on $B,p,\epsilon,J_*$
and the heights. If the permissible directions have probability
at least $c_1>0$ independently of $D_*$, first take
$D_*>C_1+|\log(C_1q_1^{C_1}/c_1)|+2$. Then the exceptional
probability is less than $c_1$ for every $i$. Only earlier
intervals are occupied when this estimate is used. This calculation
explains why a bound in terms of the largest \emph{preceding}
endpoint is useful. A single exceptional set of primes of bounded
logarithmic weight in the first range gives no such assertion.

\begin{thm}\label{th:transferest}
For the data of Section~\ref{sec:samplecriterion}, assume that for
all sufficiently large $B$ the variance and the quantities above exist,
with \eqref{eq:pairP}, \eqref{eq:pairPK}, \eqref{eq:insert} and
\eqref{eq:nearinsert}--\eqref{eq:farinsert} in the two stated
ranges. Require \eqref{eq:offsetP} and \eqref{eq:directionP} for
the enlarged box in the several-step case only. For each fixed
choice of parameters it is enough that they hold for all large
terms of the sequences in question. Then
Hypotheses~\ref{hyp:one}--\ref{hyp:power} hold. In particular the
good traces in $\mathcal P$ belong to a single number field.
\end{thm}
\begin{proof}
\proofstep{One insertion}
Put $C_2=24+9C_0$. Suppose for a particular assignment and
thresholds there is an admissible translate with
$\delta\le 2B^{-2}$, $\epsilon_E\le2B^{-4}$ and
$\#E\le2e^{y/2}$, in the stated range and outside the exceptions.
Then \eqref{eq:nearinsert}--\eqref{eq:farinsert} and
\eqref{eq:insert} give
\begin{equation}\label{eq:RIbound}
               R_i(j)-R_i(j+1)\le C_2/B.
\end{equation}
Indeed $w\delta\le6/B$, the error term contributes at most $6C_0/B$, the
lower bound $C_0/B$ and the two replacements at most
$2C_0/B$. Use the same argument with $R_i(j+1)=0$ for powers.

\proofstep{An upper bound for $S$}
If \eqref{eq:RIbound} holds at every step, blank position and
threshold, change one homogeneous assignment to the other one
interval at a time. To compute $S_j-S_{j+1}$ insert $B_j$ in
place of $B_{j+1}$ starting at the largest index, so that exactly
the intervals above the current one have already changed. For
powers start with all blanks and proceed from the smallest index.
At each step condition on all other thresholds. Subtracting the
two insertion formulas gives an upper bound
$(m_i/B)(C_2/B)+2m_i^2$ on the expected change. Thus
\[
 S_j-S_{j+1}\le 2C_2/B+8B^{-6},
 \qquad \sum_i m_i^2\le4B^{-6}.
\]
For powers the same right side bounds $S$ directly. The final
empty tuple in the other two cases has $S_L\le4B^{-6}$ by the
empty insertion bound starting with blanks. In all cases
\begin{equation}\label{eq:combupper}
                  S\le (2C_2+12)L/B .
\end{equation}

\proofstep{A lower bound for $S$}
Choose $c_*>0$ no larger than $1/(8D\log2)$ or the constant in
Lemma~\ref{lem:longS}. For the specified $A$ take a fixed integer
$B_*\ge100$ sufficiently large for all the estimates, with
$(2C_2+12)/B_*<c_*/A$. Use $B=B_*L$ and
$\eta\le\min(B_*^{-8},\eta_0)$. For one step and powers,
\eqref{eq:initialS} gives $S\ge c_*/A$.
For the several-step case take $Q=e^{2X}$ and
$\rho=s/B^8$. The system \eqref{eq:regularintervals} is bounded
by
\[
                 q_0=(3B^8/s)^9,
\]
as is seen from $\ell^{-1}=B^{16}/s$, $h_i=2B^9/s$ and
$\xi_i< s\le1$. Thus $q_0\le Q$ and $B/Q$ is arbitrarily small
for large $X$ at fixed $M$. Taking the constant in
Hypothesis~\ref{hyp:flag} at least $2C_0$, its auxiliary
condition at $Y=\log x$ implies \eqref{eq:longbad} for
Lemma~\ref{lem:longS}. The latter gives $S\ge c_*/A$ here also.
All choices of $X$ precede passage to the sequence limit.

\proofstep{The crossings for one and several steps}
Consequently \eqref{eq:combupper} is impossible. Fix $j,i$ and
the other thresholds for which \eqref{eq:RIbound} does not hold. They
may depend on the term of the sequence but are now fixed for
all the primes under consideration.

For one step use $\rho=2s$ and $q_0=\exp(2B^8s)$. This bounds
the system since $s\ge1$. For $l>i$ every prime in
\eqref{eq:otherstrips} has $\log q\le\log p-s$. For $l<i$ the
tuple is empty. Thus the exceptional count in
Hypothesis~\ref{hyp:one} suffices. For several steps, the
intervals \eqref{eq:otherstrips} for $l>i$ lie strictly below
$\log p$, and those for $l<i$ lie in
$(\log p,\log p+s]$, because $0<\ell<\rho$ and
$(B^8-1)\rho+\ell\le s$. These are precisely the sides on
which the bounds on $N_j$ and $N_{j+1}$ are available.
In both cases use the specified uniform distribution on
$U_{pj}$. The cardinalities in the separation condition give its
entropy. For one step the tolerance in \eqref{eq:sep} is
$\eta\le B_*^{-8}=B^{-8}$. For several steps the tolerance
at the chosen prime and the exponent multiplying $H$ in both
neighbouring counts are bounded by
$\eta L^{-8}\le B_*^{-8}L^{-8}=B^{-8}$. By
\eqref{eq:turnbounds} and the smallness estimate in
Lemma~\ref{lem:r8_turnbounds},
every $p\in T$ above the size threshold, outside the exceptional
prime set for the fixed assignment, would give
\eqref{eq:RIbound}. Hence
\[
 \sum_{p\in T}\log p\le
 q_0^{C_0} + q_0^{C_3} C_3\log q_0,\qquad C_3=\max(24,C_0).
\]
This is bounded by $e^{Cs}$ or $(2L/s)^C$, respectively, on
enlarging $C$ depending only on the fixed constants and $A$.
No count of assignments or threshold vectors enters this bound.

\proofstep{Powers}
Finally fix $p$ and take the system \eqref{eq:powerintervals}
for $B=B_*$. It is bounded by some $q_0$ independent of $r,n$.
For $r$ large, $y=r\log p$ exceeds $C_3\log q_0$ and
$y+\max_i \xi_i+\ell\le 2y$. Hence all other crossings are
at $q\le p^{2r}$. The exceptional count $p^{r/2}=e^{y/2}$
suffices. Use the uniform distribution on the separating set
for $g_{p,r}$ and the empty next tuple. Once again the
conditional entropy bounds give \eqref{eq:RIbound}, a
contradiction. This proves the powers estimate and completes
the proof by Theorem~\ref{th:sample}.
\end{proof}

\begin{cor}\label{cor:c5_short}
Under the hypotheses of Theorem~\ref{th:transferest}, there are
constants $K>1$ and $\delta>0$ such that for all sufficiently
large $X$ and every set of primes $E$ with
$\sum_{q\in E}(\log q)/q\le\delta$,
\[
 \operatorname{span}_{\Q}\{g_q:q\in\mathcal P,\ X/K\le q\le X,\
                       q\notin E\}=V
\]
with $V$ as in Theorem~\ref{th:c5_span}. In particular one can
delete any $\lfloor\delta X/(K\log X)\rfloor$ primes in this interval.
\end{cor}
\begin{proof}
Take the fixed value of $A$ from Subsection~\ref{sec:c5_span}
and choose $B=B_*$ as in the proof of Theorem~\ref{th:transferest}.
At a fixed $p\in\mathcal P$ use its system \eqref{eq:powerintervals}.
Put
\[
 K_p=\exp(\max_i\xi_i+\ell),\qquad
 \delta_p=(B\max_i h_i)^{-1}.
\]
For every sufficiently large $r$, the numbers $g_q$ with
$q\in\mathcal P\setminus E$, $p^r/K_p\le q\le K_p p^r$,
span $g_{p,r}$ provided $\sum_{q\in E}(\log q)/q\le\delta_p$.
To see this, restrict $E$ to that interval. If the assertion
failed, Lemma~\ref{lem:c5_span} would supply a separating set
as in \eqref{eq:c5_separate} for $g_{p,r}$, with $\eta=B^{-8}$
and the remaining primes in the interval. Fix $r$ before taking
the sequence. Every crossing in \eqref{eq:otherstrips} lies
in this interval since $|\xi_i-\xi_l|\le\max_i\xi_i$.
The bound on $E$ gives \eqref{eq:othercost} directly.
Thus the proof of \eqref{eq:RIbound} applies to every insertion,
since the cardinality restriction there was used only to ensure
\eqref{eq:othercost}. As in the powers case, summation gives
$S\le(2C_2+12)/B<c_*/A$, contrary to \eqref{eq:initialS}.

Use the same finite basis and recurrence lengths $d_p'$ as in
Theorem~\ref{th:c5_span}, assuming $V\ne0$. For each basis prime set
$R_p=\lfloor\log(X/K_p)/\log p\rfloor$. For
$R_p-d_p'+1\le r\le R_p$ we have
\[
 [p^r/K_p,K_p p^r]\subseteq[X/(K_p^2p^{d_p'}),X].
\]
Take $K=\max_p K_p^2p^{d_p'}$ and $\delta=\min_p\delta_p$ over
these primes. The same backward recurrence gives every basis
element from the indicated interval after deletion. The count
follows from $(\log q)/q\le K(\log X)/X$ there.
\end{proof}

In this reduction the most substantial unresolved estimates are
the comparison \eqref{eq:directionP} for the averaged object,
the transport \eqref{eq:nearinsert} in both its prime and fixed
prime ranges, and the bound \eqref{eq:farinsert} for the same
translate. Their realization requires a common model for
the elements attached to the primes and the variational quantities. In particular,
the example of a compact group at the start of the section
cannot be justified by assuming the finite image one seeks to
prove.

\section{Moments after successive prime-degree extensions}
\label{sec:towermom}
\sectionopening{In this section, we work with primes split in a finite extension and with weights attached to Frobenius classes. We prove that cuspidality of the first four symmetric powers is preserved along towers of cyclic extensions of prime degree, with no finite-order self-twists (Proposition~\ref{prop:stablefour}), and compute the moments of degree at most eight of the traces weighted by functions of Frobenius in a span $\mathcal W(G)$ of induced characters (Theorem~\ref{th:towermom}). The span contains many class indicators (Lemmas~\ref{lem:r8_weights} and~\ref{lem:r8_abelnormal}, and Proposition~\ref{prop:r8_cubicstep} for nonnormal cubic steps).\par
At the spectral threshold this gives criteria for the conclusion of Theorem~\ref{th:polyhedral} (Corollary~\ref{cor:towermom}). In Subsection~\ref{sec:firsttower} a nonzero signed first moment along a tower determines all local factors (Theorem~\ref{th:firsttower}, Corollaries~\ref{cor:splitsigned} and~\ref{cor:solviff}), and in Subsection~\ref{sec:killdet} we remove the central character by a cyclic base change (Theorem~\ref{th:killdet}). Corollary~\ref{cor:solviff} is used in Subsection~\ref{sec:artinprobe}.}

No algebraicity or Ramanujan estimate
for the original traces is assumed. The argument detects a
departure from the first eight moments; agreement with them
leaves an important case open.

\subsection{Preserving cuspidality}
\label{sec:r8_preserve}
\sectionopening{In this subsection, we prove that if the first four symmetric powers of $\pi$ are cuspidal, their base changes along any tower of cyclic extensions of prime degree are cuspidal and have no nontrivial finite-order self-twist (Proposition~\ref{prop:stablefour}). The proof uses prime-degree base change and the means of the traces $T_i$ as in Lemma~\ref{lem:twistfree}, with the bound \eqref{eq:towerhigh} for the higher terms. The proposition is used in Theorems~\ref{th:towermom}, \ref{th:firsttower} and~\ref{th:killdet}, Proposition~\ref{prop:r8_cubicstep} and Corollary~\ref{cor:solviff}.}

Let $F$ be a number field and $\pi$ a unitary cuspidal
representation of $\GL_2(\A_F)$ with finite-order central
character $\omega$. As in Section~\ref{sec:eight} use the untwisted
$\Pi_i=\operatorname{Sym}^i\pi$ for $0\le i\le4$.
In this section a tower means a finite succession of cyclic
extensions of prime degree, including the empty succession.

Ramakrishnan and Wang \cite[proof of Thm.~B(b), author
version p.~24]{RW} already use the preservation of
non-solvable-polyhedral type under solvable base change.
We give a proof directly from prime-degree base change and the
first four self-products.

\begin{prop}\label{prop:stablefour}
If $\Pi_1,\ldots,\Pi_4$ are cuspidal, their successive base
changes to the top of any tower starting at $F$ are cuspidal.
None of the four resulting representations has a nontrivial
finite-order self-twist.
\end{prop}
\begin{proof}
\proofstep{The first noncuspidal step}
Use only the prime-degree statement
\cite[Thm.~26.1 and (26.7), p.~188, and the qualification on
p.~191]{Arthur}. At almost all finite places of an extension,
the new parameters are the old ones raised to the relative
residue degree. In particular the symmetric-power relations
among them persist independently of any comparison at the
ramified places.

Consider the first step at which at least one of the
representations is not cuspidal. Write $E$ for the upper field of
that step, $\ell$ for its degree over the preceding field, and
$A_i$ for the four images. By parts (iii)--(iv) of the theorem
just cited, each $A_i$ is either unitary cuspidal or the sum
of $\ell$ distinct conjugate unitary cuspidal representations
of the same rank. In the latter case $\ell\mid i+1$.

\proofstep{Central characters}
The central character of $A_i$ is the lift by norm of
$\omega^{i(i+1)/2}$, by the unramified determinants and strong
multiplicity one in rank one \cite[Thm.~4.3, p.~34]{Cogdell}.
It has finite order. In the reducible case all constituent
central characters agree on diagonally embedded positive real
scalars by conjugacy. Their product is trivial there, so each
one is trivial there by connectedness. This is the
normalization needed for the analytic results below.

\proofstep{Means of the traces}
At an unramified place $v$ of $E$ outside the finite exceptional
set let $\alpha,\beta$ be the two parameters of $A_1$ and put
\[
 d=\alpha\beta,\qquad b=\alpha+\beta,\qquad
 x=|b|^2-2,\qquad H_v=\max(|\alpha|,|\beta|).
\]
We have $|d|=1$ and $\bar b=d^{-1}b$ by unitarity. With
$U_i=\sum_{j=0}^i\alpha^{i-j}\beta^j$ write $T_i=|U_i|^2$.
As in Section~\ref{sec:intervalcrit},
\begin{equation}\label{eq:towert}
 T_1=x+2,\qquad T_2=(x+1)^2,\qquad
 T_3=(x+2)x^2,\qquad T_4=(x^2+x-1)^2.
\end{equation}
Write $\langle\cdot\rangle_E$ for the limit of sums over
these places with weights $(\Nm v)^{-1-u}/\log(1/u)$ as
$u\downarrow0$. Then
\[
 \langle T_i\rangle_E=
 \begin{cases}1&A_i\text{ cuspidal},\\
               \ell&A_i\text{ reducible}.
 \end{cases}
\]
The mean of $1$ is one by the pole of the Dedekind zeta function.

More generally, the mean of a first trace times the conjugate
of another counts common cuspidal constituents with multiplicity,
including for finite-order twists. Indeed use the logarithm
of each incomplete Rankin--Selberg product as in
Lemma~\ref{lem:twistfree}. Formula (2.6) and the paragraph after
(2.8) of \cite[pp.~5--6]{TZ} give the required first terms,
signed pole orders and strict bounds at the finitely many omitted
places. This also applies to the standard product against the
trivial character. For the terms of order $k\ge2$ use
\cite[(2.4), p.~5]{TZ} on each constituent of $A_4$. Since its
rank is at most five, $H_v^8\le(\Nm v)^{12/13}$. Moreover
$H_v^8\ll 1+T_4$ by dominance of the largest term in $U_4$
for $H_v\ge2$. By \eqref{eq:unimoment}, applied separately to
the constituents, this gives
\begin{equation}\label{eq:towerhigh}
 \sum_v\sum_{k\ge2} \frac{H_v^{8k}}{(\Nm v)^k}
        \ll\sum_v (1+T_4)(\Nm v)^{-1-1/13}<\infty.
\end{equation}
Here we used $H_v^8/\Nm v\le 2^{-1/13}<1$ for the geometric
tail. This majorizes all the required higher terms up to a
constant. In particular no temperedness is used.

\proofstep{The two cases}
Write $\delta$ for the lift of $\omega$ by norm and
$A_i^0=A_i\otimes\delta^{-i/2}$ for even $i$. If $A_4$ is
cuspidal, the identity
\[
 T_2-T_1=x^2+x-1=\lambda_{A_4^0}(v)
\]
gives $\langle T_2\rangle_E=\langle T_1\rangle_E$. The degrees
two and three cannot both be divisible by $\ell$, so both
representations are cuspidal. Now
\[
 T_3-1=(x^2+x-1)(x+1)
            =\lambda_{A_4^0}(v)\overline{\lambda_{A_2^0}(v)}
\]
has mean zero by the distinct ranks. This forces $A_3$ to be
cuspidal as well.

If $A_4$ is reducible, $\ell=5$ and $A_1,A_2,A_3$ are all
cuspidal by their ranks. Thus the means of $x,x^2,x^3$ are
$-1,2,-3$ by \eqref{eq:towert}. But $A_4$ consists of five
unitary characters. Hence $|\alpha^4|=|\beta^4|=1$, so
$|x|\le2$ and
\[
 5=\langle T_4\rangle_E
    =\langle x^4\rangle_E-5
    \le4\langle x^2\rangle_E-5=3 .
\]
Both cases contradict the choice of the step.

\proofstep{Self-twists}
Finally, by taking a power
of a nontrivial finite-order self-twist we would get one of prime
order. Its class field gives a further cyclic step
\cite[Ch.~V, Thms.~3.5--3.6]{CFT} at which some lift is not cuspidal
by \cite[Thm.~26.1(iii)]{Arthur}. This proves the proposition.
\end{proof}

\subsection{Which primes can be selected}
\label{sec:r8_select}
\sectionopening{In this subsection, we define the span $\mathcal W(G)$ of characters induced from one-dimensional characters of subgroups $H$ with a subnormal chain of prime cyclic quotients, and prove that, under the cuspidality of Proposition~\ref{prop:stablefour}, the weighted moments of degree $2j\le8$ of $b_v$ are the Catalan numbers $C_j=1,1,2,5,14$ times group averages, and the moments of odd degree vanish (Theorem~\ref{th:towermom}). Lemma~\ref{lem:r8_weights} gives classes whose indicators lie in $\mathcal W(G)$. The theorem is used in Subsection~\ref{sec:r8_threshold}.}

Let $K/F$ be finite Galois with group $G$. Call $H\subset G$
subnormal if there is a chain from $H$ to $G$ in which every
subgroup is normal in the next. In the theorem we ask that the
successive quotients in such a chain be cyclic of prime order.
This holds for every subnormal subgroup of a solvable group,
since one refines each quotient by a composition series. The
refinement exists by induction, taking a maximal proper normal
subgroup and observing that a finite simple solvable group is
cyclic of prime order. For any such $H$ and a one-dimensional
character $\chi$ of $H$ put
\[
 D_{H,\chi}(g)=\sum_{\substack{aH\in G/H\\a^{-1}ga\in H}}
                     \chi(a^{-1}ga).
\]
This is the induced character, using the same convention as
Theorem~\ref{th:frobclass}. Let $\mathcal W(G)$ denote the
complex span of these functions.

\begin{thm}\label{th:towermom}
Assume the cuspidality in Proposition~\ref{prop:stablefour},
and take $K$ large enough that $\omega$ factors through $G$,
using arithmetic Frobenius. Let $b_v$ be the unramified trace
at $v$ in $F$ and $\sigma_v$ its Frobenius class in $G$.
For $W\in\mathcal W(G)$ and integers $a,b\ge0$ with $a+b\le8$,
\begin{equation}\label{eq:classmom}
 \left\langle W(\sigma_v)b_v^a\overline{b_v}^{\,b}\right\rangle_F
 =
 \begin{cases}
 0,&a+b\text{ odd},\\[2pt]
 \displaystyle\frac{C_j}{|G|}
        \sum_{g\in G}W(g)\omega(g)^{(a-b)/2},&a+b=2j,
 \end{cases}
\end{equation}
where $C_0,C_1,C_2,C_3,C_4=1,1,2,5,14$, respectively.
Omit all ramification and any further fixed finite set.
\end{thm}
\begin{proof}
\proofstep{Reduction to the field $E=K^H$}
It suffices by linearity to use $D_{H,\chi}$. Over $E=K^H$
take the tower given by the specified chain. Write $z_w,d_w$
for the trace and determinant of the lift of $\pi$ at an
unramified place of $E$, and $\delta$ for its central
character. The one-dimensional character $\chi$ gives a
finite-order Hecke character of $E$, also written $\chi$, by
class field theory applied to the quotient by its kernel
\cite[Ch.~V, Thms.~3.5--3.6]{CFT}.

For $w$ of relative degree
one above $v$ we have $z_w=b_v$ and $d_w=\omega(\sigma_v)$.
The places of relative degree one correspond to fixed cosets
of $\sigma_v$ in $G/H$. Indeed the embeddings of $E$ into
$K$ over $F$ are indexed by $aH$, and their reductions at
a prime over $v$ are permuted by Frobenius in orbits of the
relative residue degrees. To see this away from finitely many
places, take an integral primitive generator and omit primes
dividing its discriminant. The resulting distinct roots are
permuted in the cycles of the distinct irreducible residue
factors, which give the primes by
\cite[Thm.~3.41]{Milne}, or directly by reducing the power
basis at those primes. At a fixed coset the Frobenius in $H$
is represented by $a^{-1}\sigma_v a$. Consequently the left
side equals
\[
           \left\langle\chi(w) z_w^a\overline{z_w}^{\,b}
                                     \right\rangle_E .
\]
Indeed the degree $k\ge2$ terms added here are bounded before
division by $\log(1/u)$ by a constant times
\eqref{eq:towerhigh} over $F$, using the power rule for base
change and $|z_w|\le 2H_v^k$. There are at most $[E:F]$ such
places above each $v$.

\proofstep{The moments over $E$}
For $0\le h\le4$, multiplication of the two-variable symmetric
sums gives $z_w U_i=U_{i+1}+d_w U_{i-1}$ for $i\ge1$ and
$z_w U_0=U_1$. Thus
\[
 z_w^h=\sum_{l=0}^{\lfloor h/2\rfloor}
             c_{h,l}\,d_w^l U_{h-2l},\qquad
 (c_{h,l})_l=(1),\ (1),\ (1,1),\ (1,2),\ (1,3,2)
\]
in that order, with $U_i$ now taken at $w$. Set
$r=\lceil(a+b)/2\rceil$, $s=\lfloor(a+b)/2\rfloor$. Since
$\bar z_w=d_w^{-1}z_w$,
\[
 z_w^a\overline{z_w}^{\,b}
           =d_w^{s-b} z_w^r\overline{z_w}^{\,s}.
\]
Expand the last two powers. A pair of distinct ranks has
mean zero by the Rankin--Selberg calculation in the preceding
proof, since all the lifts remain cuspidal. The same is true
for equal ranks with nontrivial relative character by
Proposition~\ref{prop:stablefour}, including the immediate
case $U_0=1$. Thus a contribution requires $r=s=j$, the same
index $l$ on both sides, and $\chi\delta^{j-b}=1$. The
contribution then totals $\sum_l c_{j,l}^2=C_j$.
Finally the group average of $D_{H,\chi}\omega^{j-b}$ is
$|H|^{-1}\sum_{\gamma\in H}\chi(\gamma)\omega(\gamma)^{j-b}$
by summing first over cosets. This is exactly the indicator of
that character condition. This proves \eqref{eq:classmom}.
\end{proof}

The space of admissible weights has the following useful features.

\begin{lem}\label{lem:r8_weights}
Let $G$ be a finite group.
\begin{enumerate}
\item $\mathcal W(G)$ contains all linear characters. It also contains the
indicator of any conjugacy class whose representative $g$ generates
a subgroup with the required chain. In particular the identity class is available
for every solvable group.
\item Every class is available for a finite nilpotent group.
For a general
solvable $G$, every class represented in
a nilpotent normal subgroup is available.
\item A pullback along a surjection of finite groups stays
admissible. Multiplication by a linear character is allowed.
Thus one can impose a specified value of the determinant by
Fourier inversion after adjoining its class field. This applies
even when the original extension does not contain that field.
\end{enumerate}
\end{lem}
\begin{proof}
For (1) expand the point mass of $g$
on $\langle g\rangle$ by finite Fourier inversion and induce.
The value on the class is $|C_G(g)|/|\langle g\rangle|$ and
elsewhere zero. For (2)
write the upper central series as
$1=Z_0\subset\cdots\subset Z_s=G$. The groups $H Z_i$
give a subnormal chain since commutators of $Z_{i+1}$ with
$H$ are in $Z_i$. Each quotient $HZ_{i+1}/HZ_i$ is an
image of $Z_{i+1}/Z_i$, hence abelian. Refine it by cyclic groups
of prime order. If $g$ lies in a nilpotent normal subgroup $N$
of a solvable group $G$, use this construction inside $N$ with
$H=\langle g\rangle$, then append the inverse images of a
composition series of $G/N$. For (3) take inverse images of the chain and pull back the
character. Multiplication by a linear character is allowed by
restricting that character in the formula for $D_{H,\chi}$.
\end{proof}

\subsection{Additional classes from cubic base change}
\label{sec:moreclasses}
\sectionopening{In this subsection, we enlarge the set of classes available in Theorem~\ref{th:towermom}. An abelian normal subgroup $A$ reduces the chain condition to $\langle gA\rangle\subset G/A$ (Lemma~\ref{lem:r8_abelnormal}), and a nonnormal step of index three is allowed by cubic base change on $\GL_2$ (Proposition~\ref{prop:r8_cubicstep}). In particular all classes of $S_4$ are available. Steps with quotient the Klein four group are allowed conditionally on the rank-two quartic base change of the preprint \cite{Wangquartic}. The enlarged span is used in Subsection~\ref{sec:r8_threshold}.}

\begin{lem}\label{lem:r8_abelnormal}
Let $A$ be an abelian normal subgroup of $G$ and $g\in G$. If
$\langle gA\rangle$ in $G/A$ has the requisite chain, the indicator
of the conjugacy class of $g$ lies in $\mathcal W(G)$. In particular
all classes are admissible for abelian-by-nilpotent groups.
\end{lem}
\begin{proof}
Set
$H=A\langle g\rangle$. Then $H'=[g,A]$, where $H'$ is the
commutator subgroup and $[g,A]$ is the image of the homomorphism
$a\mapsto gag^{-1}a^{-1}$. Indeed that image is normal in $H$
and the quotient is abelian. Conjugation by $A$ already gives
the whole coset $gH'$ as the conjugacy class of $g$ in $H$.
Its indicator is a linear combination of the characters of
$H/H'$ by finite Fourier inversion. Inducing gives
\[
       \operatorname{Ind}_H^G\mathbf1_{gH'}
          =\frac{|C_G(g)|}{|C_H(g)|}\mathbf1_{g^G},
\]
by counting the conjugating elements taking a fixed representative
to each member of $gH'$. Thus the class is admissible whenever
$\langle gA\rangle$ in $G/A$ has the requisite chain.
Indeed the inverse image of $\langle gA\rangle$ is exactly $H$,
and inverse images preserve normality at each step and the
successive quotients. For an abelian-by-nilpotent group take
$A$ abelian normal with $G/A$ nilpotent. The upper central
series argument in Lemma~\ref{lem:r8_weights}(2), now applied
in $G/A$ to $\langle gA\rangle$, supplies the chain for every $g$.
\end{proof}

Compare Wong \cite[Thm.~1.3, p.~102]{WongTensor} on tensor
products for this family.

We may further allow a step of index three in the chain without
the normality requirement: the proof of
Theorem~\ref{th:towermom} gives its conclusion for the
enlarged span of induced characters once the following
proposition is proved.

\begin{prop}\label{prop:r8_cubicstep}
Let $F_0$ be a number field carrying a representation as in
Proposition~\ref{prop:stablefour}. For a nonnormal cubic extension
$E_0/F_0$ we can construct a cuspidal representation of rank two
over $E_0$ with the prescribed unramified parameters, all four of
whose symmetric powers are cuspidal.
\end{prop}
\begin{proof}
\proofstep{The cubic lift}
Apply the cubic theorem of Jacquet, Piatetski-Shapiro
and Shalika \cite{JPSS} as stated by Mao and Rallis
\cite[Thm.~1 and the definition preceding it, p.~172]{MR}.
Its base change is automorphic of rank two with central
character pulled back by norm. Outside a finite set, composition
of the inducing characters with local norm raises their
uniformizer values to the relative residue degree. Write $L_0$
for the normal closure, with group $S_3$ over $F_0$, since a
transitive subgroup of $S_3$ other than the regular group of
order three must be $S_3$. The noncuspidal exception in the
cubic theorem is a twist of induction from the quadratic
subfield of $L_0$. Such a twist has a nontrivial quadratic
self-twist, excluded by Proposition~\ref{prop:stablefour}.
In detail the quadratic character is trivial at split primes
and interchanges the two opposite parameters at inert primes, so the
twist agrees almost everywhere and hence globally by
\cite[Thm.~4.3]{Cogdell}. The cubic lift is therefore cuspidal
and unitary since its central character is finite.

\proofstep{Its symmetric powers}
Form its four symmetric powers over $E_0$ using the results of
Section~\ref{sec:eight}, then lift each unitary cuspidal constituent
over the quadratic extension $L_0/E_0$. On the other hand, over
$F_0$ first form the symmetric powers and then lift through the
quadratic subfield to $L_0$ in two cyclic prime steps. Each
result of the second construction is cuspidal by
Proposition~\ref{prop:stablefour}. The parameter multisets agree
at almost all places of $L_0$ because taking symmetric powers
commutes with raising both eigenvalues to a fixed power and
residue degrees multiply. Generalized strong multiplicity one
\cite[Thm.~9.4, p.~75]{Cogdell} identifies the multisets of
cuspidal constituents. Two or more constituents over $E_0$
would still give at least two over $L_0$, which is impossible.
\end{proof}

Iterating Proposition~\ref{prop:r8_cubicstep} and applying
Proposition~\ref{prop:stablefour} at the top gives the required
absence of finite self-twists. In particular, this proof requires
no nonnormal cubic base change for $\GL_5$.

For example, all classes are now available if $G/A$ has a
series
$1=N_0\subset N_1\subset\cdots\subset N_s=G/A$
of subgroups normal in $G/A$ with successive orders of quotients
two or three. Use the chain $\langle gA\rangle N_j$,
deleting repetitions. Each step has index two or three, by
the product formula for the order of a subgroup times a normal
subgroup. Take inverse images in $G$ and apply the preceding
induction argument. This includes $S_4$ with $A$ its normal
Klein four group, since the quotient is $S_3$ with normal
cyclic subgroup of order three.

\paragraph{A further extension using a recent preprint.}
Accept the
rank-two base change for a quartic field $E_0/F_0$ with normal
closure $L_0$ of group $A_4$, as in the preprint of Wang
\cite[\S3, p.~6 and Prop.~3.7, pp.~12--13]{Wangquartic}, which is
not verified here.
One may then allow factors $N_j/N_{j-1}$ isomorphic to the
Klein four group in the preceding series. This additional
statement is independent of the proof for $S_4$.

First, in the quartic case the cited result gives an automorphic
representation with the required parameter restriction. It is
cuspidal under our hypotheses. Otherwise the rank-two
representation would be a constituent induced from two Hecke
characters by the theorem of Langlands recalled in
\cite[Lecture~9, \S8, p.~75]{Cogdell}. Pulling both characters
to $L_0$ by norms would give the unramified parameters of the
cuspidal lift along a cyclic prime tower from $F_0$ to $L_0$,
which is impossible as follows. The moduli of the norm pullbacks
are fixed
real powers of the norm by \cite[Prop.~1.1]{Rohrlich}, with
opposite exponents by the determinant. Nonzero exponents would
force the trace at almost all places $v$ of $L_0$ to have size
at least $(\Nm v)^\epsilon/2$ for some $\epsilon>0$, contradicting
\eqref{eq:unimoment} and the pole of $\zeta_{L_0}$. Thus we can
use unitary induction for the two characters and obtain the
contradiction by generalized strong multiplicity one. The central
character of the lift is the original one pulled back by norm,
again by unramified determinants and multiplicity one, so that
the cuspidal lift is unitary. The symmetric power comparison then works verbatim, since $L_0/E_0$ is cyclic
of degree three and $L_0/F_0$ has a tower of cyclic prime steps.

It remains to see exactly which quartic field enters. In a step
with quotient $V=N_j/N_{j-1}\simeq C_2^2$, reduce modulo
$N_{j-1}$. Write $C$ for the image of $\langle gA\rangle$.
The step is $C\subset CV$. An index less than four is one or
two. At index four $C\cap V=1$, so $CV$ is a semidirect
product. Conjugation by $C$ permutes the three nonzero vectors
of $V$. If there is a fixed one then its line gives two index-two
steps. Otherwise the image is cyclic of order three. The
kernel of this action in $C$ is central, and dividing by it
gives $V\rtimes C_3\simeq A_4$, where the three involutions
are permuted cyclically. The image of $C$ has trivial core in
$A_4$, since the four subgroups of order three are distinct.
By Galois correspondence the closure of the quartic step has
precisely the stated group. This proves the additional assertion.

\subsection{Consequences at the spectral threshold}
\label{sec:r8_threshold}
\sectionopening{In this subsection, we apply Theorem~\ref{th:towermom} to a primitive form $h$ of level $M$ over $F=\Q$ with a weight $W\ge0$ in $\mathcal W(G)$, or in the enlarged span of Subsection~\ref{sec:moreclasses}. If one of the weighted moments of order at most eight differs from the semicircle values, or the values concentrate on few points, or one value has large upper probability, then the conclusion of Theorem~\ref{th:polyhedral} holds (Corollary~\ref{cor:towermom}).}

Let $h$ be primitive of level $M$ as in Section~\ref{sec:old}. Take
$F=\Q$ and let $W\ge0$ be a nonzero function in $\mathcal W(G)$,
supported on elements with a specified determinant $\epsilon$.
The enlarged span in Subsection~\ref{sec:moreclasses} is allowed, with
its additional hypothesis if a quartic step is used.
Use a square root $\nu$ of $\epsilon$ and put $z_p=b_p/\nu$
on that support. This is real by $\bar b_p=b_p/\epsilon$.
For such primes write
\[
 \mathbb E_u f=
   \frac{\sum_p W(\sigma_p) f(p) p^{-1-u}}
        {\sum_p W(\sigma_p) p^{-1-u}} .
\]
The denominator is asymptotic to
$|G|^{-1}\sum_g W(g)\log(1/u)$ by the degree-zero argument
in Theorem~\ref{th:towermom}, independently of cuspidality.
Indeed that argument uses only the degree-one character
logarithms and the summable contributions from higher relative
degrees.

\begin{cor}\label{cor:towermom}
The conclusion on all Hecke eigenvalues in
Theorem~\ref{th:polyhedral} holds if any of the following
conditions holds for one such weight.
\begin{enumerate}
\item Some moment $\mathbb E_u z_p^j$, $0\le j\le8$, does not
tend to the corresponding entry in
\[
                         1,0,1,0,2,0,5,0,14 .
\]
\item Along some sequence $u\downarrow0$ the probability of
$z_p$ lying outside a fixed set of at most four real numbers
tends to zero, and the set is different from the full set of
roots of $X^4-3X^2+1$. The exception for this particular set
can be dropped if $\mathbb E_u[|z_p|^8\mathbf1_{\mathrm{omitted}}]\to0$
on that sequence.
\item For a fixed real $c$, the upper limiting probability
of $z_p=c$ exceeds
\[
            \left(\sum_{j=0}^4 S_j(c)^2\right)^{-1},
\quad S_0(X)=1,\quad S_1(X)=X,\quad
 S_{j+1}(X)=X S_j(X)-S_{j-1}(X).
\]
For $|z_p|=|c|$ one may use the sum over even indices only.
For $c\ge2$ the respective bounds also apply to the rays
$z_p\ge c$ and $z_p\le-c$ separately, and to their union
with the even sum. In particular the upper limits for
$z_p\ge2$, $|z_p|\ge2$ and $z_p=0$ that suffice when exceeded
are $1/55,1/35,1/3$.
\end{enumerate}
\end{cor}

\begin{proof}
\proofstep{The moments}
If any of the four symmetric powers is not cuspidal,
the fourth is not either by the decompositions in
Section~\ref{sec:eight}. In that case apply
Theorem~\ref{th:polyhedral}. Otherwise
\eqref{eq:classmom} gives the asserted moment limits. In
particular, writing $\mathcal L$ for the limiting functional
on polynomials of degree at most eight,
\[
             \mathcal L(S_i S_j)=\mathbf1_{i=j}
                       \quad(0\le i,j\le4),
\]
by substitution, with $S_2=X^2-1$, $S_3=X^3-2X$,
$S_4=X^4-3X^2+1$.

\proofstep{At most four values}
If the probability of a set of at most four values tends to
one on a sequence, the omitted contribution to each moment
of degree $j<8$ tends to zero by H\"older with the bounded
eighth moment. Pass to a subsequence on which the probabilities
of the finitely many individual values converge. The resulting
measure integrates every polynomial of degree at most seven
according to $\mathcal L$. A nonzero polynomial of degree at
most three has strictly positive squared integral by the
orthogonality just proved, so at least four support points are
needed. The monic quartic vanishing on these four points is
orthogonal to every polynomial of degree at most three. This
determines it uniquely as $S_4$, by subtracting $S_4$ and
pairing with the difference. Moreover the omitted terms
must then account for the full limit $1$ of $\mathbb E_u
S_4(z_p)^2$ and hence contribute $1+o(1)$ to the eighth moment.

\proofstep{One value}
Finally integrate the square of $\sum_j S_j(c) S_j(X)$, summing
over all five indices or over just the even ones. Its limiting
integral is $\sum_j S_j(c)^2$. At the specified point, or
pair of points for the even sum, the square is
$(\sum_j S_j(c)^2)^2$. This proves the bounds. At two,
$S_j(2)=j+1$, and the even values at zero are alternately
$1,-1,1$. For $X=t+t^{-1}$ with $t\ge1$ the recurrence
gives $S_j(X)=\sum_{l=0}^j t^{j-2l}$. Pairing opposite
exponents shows that these functions are nonnegative and
increasing in the weak sense on $[2,\infty)$. This
polynomial therefore has at least its endpoint value on the
positive ray. Use $S_j(-X)=(-1)^jS_j(X)$ and the same polynomial
at $-c$ for the negative ray. The even sum works on both.
\end{proof}

For the unweighted bound $1/35$ on the two rays see already
Kim and Shahidi \cite[proof of Thm.~4.1, p.~187]{KS}, who
optimize the coefficients $1,3,5$ of the even polynomial.
For comparison with earlier work on the unconditioned moments,
Kumari, Sali and Walji \cite[Thm.~2.2, p.~4, and \S3]{KSW}
recall the first four even moments at level one and use polynomial
bounds to study small Hecke eigenvalues. Here the weights permit
Frobenius conditions and the moments can also be odd. This
calculation uses no assumption of a limiting distribution beyond
these finitely many moments.

\subsection{A nonzero first moment and all the local factors}
\label{sec:firsttower}
\sectionopening{In this subsection, we show that a nonzero \emph{signed} first moment \eqref{eq:firsttower} along a tower of cyclic extensions of prime degree, twisted by a finite-order character, forces every inverse root at every finite place to satisfy \eqref{eq:firstlocal}, and every archimedean shift to be $0$ or $1$ (Theorem~\ref{th:firsttower}). The proof descends the local factors through each step by the identity \eqref{eq:everyBC}, using Theorems~\ref{th:separate} and~\ref{th:rattraces}. Corollary~\ref{cor:splitsigned} treats primes split completely in a Galois extension, and Corollary~\ref{cor:solviff} shows that a positive limit is equivalent to a two-dimensional Galois representation with finite solvable image. Corollary~\ref{cor:solviff} is used in Subsection~\ref{sec:artinprobe}, and \eqref{eq:BCidentity}--\eqref{eq:everyBC} in Subsection~\ref{sec:killdet}.}

In a different direction, a \emph{signed} average at $s=1$
can suffice. This needs no bound on a discrepancy at $s=1/2$.
It applies only when the average is nonzero, and uses special
weights coming from a tower of extensions. For a different use of
split primes, see Scott's determinant criterion
\cite[Thm.~1.1]{ScottFrob} for the splitting field of $X^3-X-1$.
Scott derives an identity for a finite list of intervals under
Artin holomorphy and obtains nonnegativity of the terms on its
right under the critical-line hypothesis for the Dedekind zeta
function \cite[Thm.~11.1, p.~43]{ScottFrob}. Neither assumption
enters the first moment below.
Retain the notation
of Subsection~\ref{sec:oneaverage} for $F,\pi,\omega,b_v,Q_v$.

\begin{thm}\label{th:firsttower}
Let $E/F$ be given by a tower of cyclic prime-degree extensions,
and $\chi$ a finite-order Hecke character of $E$. Write $f(w/v)$
for a relative residue degree. The limit
\begin{equation}\label{eq:firsttower}
 \lim_{u\downarrow0}
 \frac1{\log(1/u)}
 \sum_v \frac{b_v}{q_v^{1+u}}
           \sum_{\substack{w\mid v\text{ in }E\\ f(w/v)=1}}\chi(w)
\end{equation}
exists and is $0,1$ or $2$. One may omit any fixed finite set
including all ramification. If the limit is nonzero, put
$t=\operatorname{lcm}(\operatorname{ord}\chi,\operatorname{ord}\omega)$.
For each finite $v$ and each inverse root $\alpha$ of $Q_v$,
one has for \emph{every} $w\mid v$ in $E$
\begin{equation}\label{eq:firstlocal}
                           \alpha^{t f(w/v)}=1 .
\end{equation}
In particular the order divides $t\gcd_{w\mid v} f(w/v)$
and divides $t[E:F]$, even at the omitted places.
In that case every shift of the real gamma factors of $\pi$, splitting each
complex gamma into two real gammas, is $0$ or $1$.
\end{thm}

\begin{proof}
\proofstep{Lifting along the tower}
Lift along the tower by \cite[Thm.~26.1, p.~188]{Arthur}.
At the first step where the lift is not cuspidal, the rank is two and the degree
of that step must be two. There are then two conjugate unitary
characters by parts (iii)--(iv). From there on lift the two
characters by composition with the norm. Denote the final lift
by $\pi_E$. Its determinant character is $\omega\circ N_{E/F}$,
using (26.7) of the same theorem and strong multiplicity one for
characters \cite[Thm.~4.3, p.~34]{Cogdell}. The same reasoning
at intermediate fields gives the positive-real normalization at
each step. Indeed at the split into characters the two restrictions
to the positive real scalars coincide by conjugacy and have trivial
product, hence are trivial. Composition with a norm preserves
this property.

\proofstep{The limit}
Take the Euler logarithm of the standard product of
$\pi_E\otimes\chi$ at $1+u$, omitting the specified primes.
Its ratio to $\log(1/u)$ tends to the multiplicity of
$\bar\chi$ in $\pi_E$, by \cite[(2.1)--(2.4), pp.~4--5]{TZ}.
Indeed the product has that pole order at one and no other
zero or pole there. A choice of logarithm continued down the
real interval changes the ratio by $o(1)$. The terms above
$v$ with total relative degree $k\ge2$, counting powers, are
bounded in absolute sum by
\[
                 2[E:F]\sum_v\sum_{k\ge2} q_v^{-7k/10}<\infty .
\]
This uses (26.7) and the bound $q_v^{3/10}$ on the original
parameters. The remaining terms are exactly those in
\eqref{eq:firsttower}. If the limit is positive, the two
characters upstairs must be $\bar\chi$ and
$\chi(\omega\circ N_{E/F})$, both of order dividing $t$.

\proofstep{Descent through one step}
We prove the needed descent of the local factors, so that no
compatibility of base change at ramified places has to be added
to (26.7). Consider one step $L/K$ in the tower. Write $\rho$
for the lower representation and $\rho_L$ for its lift, with
sums of characters allowed. Let $\nu$ run over the characters
of $\operatorname{Gal}(L/K)$, viewed as Hecke characters of $K$.
For any finite-order ray character $\eta$ of $K$ compare
\begin{equation}\label{eq:BCidentity}
 L_L(s,\rho_L\otimes(\eta\circ N_{L/K}))\quad\text{and}\quad
 \prod_\nu L_K(s,\rho\otimes\eta\nu).
\end{equation}
The factors over an unramified prime away from the conductors
agree. At a split prime each factor is repeated $[L:K]$ times.
At an inert prime the characters give all $[L:K]$th roots of
unity on a uniformizer, so multiplication raises each parameter
and the local variable to this power.

\proofstep{Comparison of the completed products}
Complete both sides with their gamma factors. Each satisfies
reflection in $s\mapsto1-\bar s$ up to a nonvanishing exponential
factor and conjugation, by \cite[Thms.~9.1--9.2, p.~74]{Cogdell}
against the trivial character and \cite[\S2.1]{TZ} for dual
parameters. Use the meromorphic completions, without multiplying
by a polynomial to remove poles. In their quotient only finitely
many finite places and the gamma factors remain. Each finite
inverse root has modulus at most the local norm to the power
$3/10$ and every real gamma shift has real part at least
$-3/10$ by \cite[(2.4)]{TZ}. The divisor thus lies strictly
to the left of $1/2$, hence is empty by reflection.

For a fixed rational prime $p$, group all polynomials in $p^{-s}$
on each side. If the quotient of these two polynomials is
nonconstant, it has a zero or pole in $\C^\times$ since both
constant terms are one. Its vertical progression meets each
progression of a different rational prime at most once by
irrationality of the ratio of their logarithms. The gamma
factors have only finitely many imaginary parts of poles. This
contradicts the empty divisor. Thus the grouped polynomials
agree for every $\eta$. Removing the finite factors, the gamma
multisets also agree by the successive subtraction at the end
of Theorem~\ref{th:rattraces}.

\proofstep{Separating the places above $p$}
Fix $p$ and an integer $j\ge1$. Separate the lower places at
the frequency $j\log p$ exactly as in Theorem~\ref{th:separate}.
Indeed put $q_v=p^{d_v}$ for $v\mid p$ in $K$ and take a ray
modulus avoiding $p$ that separates the ideals $v^{j/d_v}$ for
$d_v\mid j$ by Lemma~\ref{lem:ray}. A twist unramified there
substitutes $\eta(v) X$ for $X=q_v^{-s}$ in each polynomial
downstairs. Upstairs its pullback multiplies each parameter
above $v$ by $\eta(v)^{f(w/v)}$, by the local norm on a
uniformizer. This works even when the representations are
ramified, by the local integral calculation in
Theorem~\ref{th:separate} for rank two and the definition for
characters. In the logarithms both sides attached to $v$ at
the given frequency are therefore multiplied by
$\eta(v)^{j/d_v}$. Orthogonality as $\eta$ varies separates
them. Varying $j$ and exponentiating gives
\begin{equation}\label{eq:everyBC}
 \prod_{w\mid v}Q_{\rho_L,w}(X^{f(w/v)})
                  =\prod_\nu Q_{\rho\otimes\nu,v}(X)
\end{equation}
at every finite $v$ of $K$.

\proofstep{Conclusion}
The factor with $\nu=1$ shows that each lower inverse root
$\alpha$ gives an inverse root $\alpha^{f(w/v)}$ at some $w$
above it. In fact it does so at every $w$ over $v$. The
polynomials upstairs are permuted by $\operatorname{Gal}(L/K)$
and agree at conjugate places because the lift is invariant
by \cite[Thm.~26.1(i), p.~188]{Arthur}, or by conjugacy of
the splitting pair, or by the definition of norm pullback
for a sum of characters. This group acts transitively on
the places over $v$. Iterate the assertion along any chain
of places. Residue degrees multiply and at each step divide
the prime degree of the extension, proving \eqref{eq:firstlocal}
and the divisibilities following it. For the gamma
factors take $\eta=1$. The multiset downstairs for the trivial
$\nu$ is contained in the one upstairs. The two finite-order
characters over $E$ give only shifts zero and one, by
\cite[(2.25)--(2.26)]{Rohrlich}. The same therefore holds at
the bottom of the tower.
\end{proof}

\begin{cor}\label{cor:splitsigned}
Suppose $E/\Q$ is Galois, $F\subset E$ and
$\operatorname{Gal}(E/F)$ is solvable. For $B_p$ as in
Subsection~\ref{sec:oneaverage} the limit
\[
 \lim_{u\downarrow0}\frac1{\log(1/u)}
         \sum_{p\ \mathrm{split\ completely\ in}\ E}
                             B_p\,p^{-1-u}
\]
is either zero or $2/[E:F]$. In the second case every nonzero
standard inverse root at $v$ has order dividing $f(w/v)$ for
$w\mid v$ in $E$, even at ramified places.
\end{cor}
\begin{proof}
Use the trivial $\chi$ and a composition series over $F$. The
degree-one $v$ over rational $p$ with a relative degree-one
place above it in $E$ occur exactly when $p$ splits completely
in $E$, outside ramification. Each contributes $[E:F]$ times.
The higher rational degrees contribute $O(1)$ before normalization,
by the estimate $|b_v|\le2q_v^{3/10}$. At the first noncuspidal
step the two characters are conjugate. The conjugating
automorphism of that intermediate field extends to $E$ by
normality over $F$, and the characters pulled back by norms are
still conjugate. Thus if one is trivial both are trivial. Apply
\eqref{eq:everyBC} successively to the two trivial characters,
using the independence of $f(w/v)$ from the choice of $w$.
\end{proof}

\begin{cor}\label{cor:solviff}
For $\pi$ over $F$ as in Theorem~\ref{th:firsttower} the
following are equivalent.
\begin{enumerate}
\item The limit \eqref{eq:firsttower} is positive for some
tower and some finite-order $\chi$.
\item There is a continuous irreducible two-dimensional complex Galois
representation of $F$ with finite solvable image giving the
unramified parameters of $\pi$ outside finitely many places.
\item The limit \eqref{eq:firsttower} is two for some finite
solvable Galois extension $E/F$ and the trivial character.
\end{enumerate}
In the second assertion we evaluate at arithmetic Frobenius.
\end{cor}
\begin{proof}
\proofstep{From (1) to (2): the type of $\pi$}
Assume the first condition. The lift to the top has split into
characters. By Proposition~\ref{prop:stablefour} not all of
the first four powers are cuspidal at the bottom. We use
\cite[pp.~178--180, Thm.~3.3.7 and Prop.~3.3.8,
pp.~185--186]{KS} over the number field $F$.

\proofstep{The monomial case}
In the monomial case there is a Hecke character $\theta$ of
a quadratic extension $J/F$ giving the local parameters by
induction. It is unitary. Indeed its modulus is a fixed real
power of the norm \cite[Prop.~1.1]{Rohrlich}, and the product
of its values at a pair above a split good prime has modulus
one. Such primes exist by \cite[Thm.~8.31]{Milne}. For
$D=t[E:F]$ we have $\theta(w)^D=1$ at all places of $J$
over split primes outside a finite set by \eqref{eq:firstlocal}.
The remaining primes have summable reciprocal norms apart from
finitely many. Thus the Euler logarithm of $L_J(1+u,\theta^D)$
differs from that of $\zeta_J(1+u)$ by $O(1)$, since powers
at least two also have summable weights. This forces
$\theta^D=1$ by \cite[(2.3), pp.~4--5]{TZ}, allowing a purely
imaginary shift to normalize the character. Use class field
theory \cite[Ch.~V, Thms.~3.5--3.6]{CFT} and induce the
resulting finite-order Galois character. The image on the
index-two subgroup is finite abelian, so the full image is
finite solvable.

\proofstep{The tetrahedral and octahedral cases}
In the remaining cases there is a two-dimensional continuous
Weil representation with projective image $A_4$ or $S_4$,
giving the unramified parameters by
\cite[Prop.~3.3.8, p.~186]{KS} and the compatibility of local
$L$-factors \cite[\S\S3.1.6--3.1.8]{Wedhorn}. Its determinant corresponds to a
Hecke character by \cite[(1.1), pp.~3--4]{TateWeil}. It equals
$\omega$ at almost every place and hence everywhere by
\cite[Thm.~4.3, p.~34]{Cogdell}, so its order is finite.
In particular the scalars in the image are finite in number,
since their squares lie in this finite determinant group.
The image is finite and solvable, since $S_4$ has the normal
series with successive groups $1,V_4,A_4,S_4$ and all factors
abelian. A continuous finite-image representation of the global
Weil group factors through a finite Galois quotient. Indeed
its kernel is open of finite index, hence is the inverse
image of the absolute Galois group of a finite extension by
\cite[(1.4.4)--(1.4.5), pp.~6--7]{TateWeil}. Normality gives
a Galois extension. In the convention in which a uniformizer
maps to geometric Frobenius, take the dual to match the
parameters at arithmetic Frobenius.

\proofstep{Irreducibility}
In either case reducibility would exhibit the unramified
parameters of $\pi$ as those of a sum of two finite-order
characters by class field theory. This contradicts strong
multiplicity one \cite[Thm.~9.4, p.~75]{Cogdell}. This proves
the second condition.

\proofstep{From (2) to (3) and (1)}
Given the second condition take $E$ to be the field cut out
by the representation. A composition series gives a tower of
the required kind. At every unramified $w$ of $E$ of relative
degree one away from the exceptions, $b_v=2$ since $v$
splits completely. Summing over such $w$ differs from twice
the Euler logarithm of $\zeta_E(1+u)$ by $O(1)$, again by
summability of the higher degrees and powers. This proves the
third condition, which implies the first.
\end{proof}

In Corollary~\ref{cor:splitsigned}, in the case of a positive
limit, the representation can even be taken to factor through
$\operatorname{Gal}(E/F)$. Indeed its restriction to $E$ has
two eigenvalues one at almost every unramified Frobenius by
the two trivial characters upstairs and (26.7) of
\cite[p.~188]{Arthur}. A finite-order matrix with these
eigenvalues is the identity. Chebotarev
\cite[Thm.~8.31]{Milne} over $E$ now proves the assertion.

\subsection{Removing the character, including the unknown phases}
\label{sec:killdet}
\sectionopening{In this subsection, we lift a primitive form $h$ with character $\psi$ of order $m$ and cuspidal $\operatorname{Sym}^4\pi_h$ to a cuspidal representation $\Pi$ with trivial central character over the totally real cyclic field $E$ cut out by $\psi$, and compute its unramified traces \eqref{eq:killdet} at primes not dividing $M$ and at primes of full character conductor (Theorem~\ref{th:killdet}). Algebraicity of all eigenvalues of $h$ and its degeneracy images is thereby equivalent to algebraicity of these traces. The proof uses Proposition~\ref{prop:stablefour}, the identity \eqref{eq:everyBC}, Proposition~\ref{prop:bad} and Theorem~\ref{th:reduction}.}

We give a reduction involving only spherical traces with
\emph{trivial} central character. In particular the phases at
primes of full character conductor can be treated by the same
unramified question, after a change of the ground field.

\begin{thm}\label{th:killdet}
Let $h$ be primitive at level $M$ with character $\psi$ of
order $m$ and suppose $\operatorname{Sym}^4\pi_h$ is cuspidal.
Let $E$ be the subfield of $\Q(\zeta_M)$ fixed by $\ker\psi$.
It is totally real cyclic of degree $m$. There is a unitary
cuspidal lift $\Pi$ of $\pi_h$ to $\GL_2(\A_E)$ with trivial
central character and two copies of the same sign character
$\operatorname{sgn}^e$ at each real place, in Weil parameter
notation. Here $(-1)^e$ is the reflection sign of $h$.

For $w\mid p$ write $f_p$ for the residue degree in $E/\Q$.
In the following two cases $\Pi_w$ is unramified, and its
Satake trace $a_w$ is given by the following formula, with
$\alpha_p,\beta_p$ the unitary Satake parameters of $\pi_{h,p}$:
\begin{equation}\label{eq:killdet}
 a_w=\begin{cases}
 \alpha_p^{f_p}+\beta_p^{f_p},
        &p\nmid M,\\[2pt]
 b_p^{f_p}+b_p^{-f_p},
        &p\mid M,\quad v_p(\operatorname{cond}\psi)=v_p(M).
 \end{cases}
\end{equation}
In either case $b_p$ is algebraic if and only if $a_w$ is
algebraic. This equivalence also holds for algebraic integrality.
Consequently algebraicity of all eigenvalues of $h$ and its
degeneracy images is equivalent to algebraicity of the
unramified traces in \eqref{eq:killdet}, one $w$ for each $p$ in
the two cases of \eqref{eq:killdet}.
\end{thm}

\begin{proof}
\proofstep{The field $E$}
We keep the unitary convention for $\pi_h$, and write
$\omega$ for its central character. By the comparison in
the proof of Theorem~\ref{th:quintic}, the finite local
polynomials of $\pi_h$ are those of $h$ and its real parameter
is $\operatorname{sgn}^e\oplus\operatorname{sgn}^e$.
This part of that proof used the standard functional equations
alone. At good primes $\omega_p(p)=\psi(p)$, so by class field
theory and strong multiplicity one for characters
$\omega$ corresponds to the faithful character of
$\operatorname{Gal}(E/\Q)$ given by $\psi$ in arithmetic
Frobenius convention. The field is totally real by
$\psi(-1)=1$ (as $-I\in\Gamma_0(M)$ acts trivially in weight zero). Its degree is the order of the image of $\psi$.

\proofstep{The lift $\Pi$}
Choose a tower of cyclic prime-degree steps from $\Q$ to $E$
and lift successively by \cite[Thm.~26.1 and (26.7), p.~188]{Arthur}.
The fourth-power hypothesis implies that $\pi_h$ is
nonmonomial with cuspidal symmetric cube by
\cite[Thm.~3.3.7, pp.~178, 185--186]{KS}. Its adjoint is
therefore cuspidal by \cite[\S2.2, p.~179]{KS}. Undoing
the determinant twists preserves cuspidality, so all four
hypotheses of Proposition~\ref{prop:stablefour} hold. This
ensures cuspidality throughout.
The central character upstairs is $\omega\circ N_{E/\Q}$,
trivial by class field theory. The lift is invariant under
$\operatorname{Gal}(E/\Q)$ by (26.7) at almost all places and
strong multiplicity one \cite[Thm.~4.3, p.~34]{Cogdell}.
In particular the Euler polynomials at all $w$ over a given
$p$ coincide.

\proofstep{All places}
To include ramified places, compare the two standard products
\[
           L_E(s,\Pi),\qquad
           \prod_{j=0}^{m-1} L_\Q(s,\pi_h\otimes\omega^j).
\]
They agree outside finitely many finite factors. Indeed at
unramified $p$ the values $\psi(p)^j$ give the $f_p$th roots
of unity, each repeated $m/f_p$ times, while the parameters
above $p$ are the $f_p$th powers at almost all such primes.
The reflection argument proving \eqref{eq:BCidentity} through
\eqref{eq:everyBC} applies verbatim to these completed
products. Here there is only one prime downstairs above a
given rational prime, so no auxiliary twists are needed.
All factors are unitary cuspidal with finite central characters.
The finite polynomials grouped over $p$ and the gamma
multisets therefore agree everywhere. All the archimedean
characters $\omega_\infty^j$ are trivial. The upstairs shifts,
including those of the dual, are consequently all $e$.
As in the proof of Theorem~\ref{th:quintic}, this forces
two copies of $\operatorname{sgn}^e$ at each real place.

\proofstep{Primes not dividing $M$}
Let $e_p$ be the ramification index and $g_p=m/(e_p f_p)$
the number of primes above $p$. Writing $Q_{\Pi,w}$ for the
local inverse Euler polynomial in the local variable, the
grouped identity is
\[
    Q_{\Pi,w}(X^{f_p})^{g_p}=
              \prod_{j=0}^{m-1}Q_{\pi_h\otimes\omega^j,p}(X),
                       \qquad X=p^{-s}.
\]
For $p\nmid M$ the calculation with roots of unity gives the
first assertion of \eqref{eq:killdet} even at any previously
omitted prime, since both polynomials are normalized at zero.

\proofstep{Primes of full character conductor}
Suppose now the character has full conductor at $p\mid M$.
By Proposition~\ref{prop:bad} and Theorem~\ref{th:reduction}(2) there is one inverse root
$b_p$ of modulus one. The local Weil--Deligne parameter is
\[
                     \mu\oplus(\omega_p\mu^{-1}),\qquad
                     \mu\ \text{unramified},\quad \mu(p)=b_p .
\]
Indeed the inertia-invariant line in the kernel of monodromy
is nonzero, and the determinant is ramified. Inertia acts
semisimply through a finite quotient with two different
characters, so the two isotypic lines are Weil-stable and
the nilpotent operator commuting with inertia is zero. Here we
use the local correspondence with its determinant, twist and
Euler-factor compatibilities \cite[Thm.~1.2.2,
\S\S3.1.6--3.1.8, 3.2.1, 4.1.7--4.1.8]{Wedhorn}.
We use uniformizer values for the Weil normalizations of Euler
factors throughout.

The restriction of $\omega_p$ to units has order $e_p>1$,
and $\omega_p(p)^{e_p}$ has order $f_p$. To see this, apply
local reciprocity to the abelian extension $E_w/\Q_p$ and
the local description of the global map
\cite[Ch.~I, Thm.~1.1, Ch.~V, \S5, pp.~177--180,
Thms.~5.3 and 5.5]{CFT}. Units map into inertia by restriction
to the maximal unramified field. The image is all inertia,
since the quotient by the image of units is generated by a
uniformizer, of order $f_p$ there. Indeed the valuations of
local norms are exactly $f_p\Z$. Multiplication by a local
uniformizer of $E_w$ on the free $\Z_p$-module of integers
has cokernel of size $p^{f_p}$. Its determinant is the norm,
of valuation $f_p$ by elementary divisors, while units act
invertibly. Faithfulness on the cyclic group now gives both orders.
Passing between reciprocity conventions inverts the group
generator and leaves these orders unchanged.

For the two lines twisted by $\omega_p^j$, the first contributes
exactly when $e_p\mid j$ and the second exactly when $e_p\mid j+1$.
Over $0\le j<m$ the respective values are $b_p$ and $b_p^{-1}$
times all $f_p$th roots of unity, each repeated $g_p$ times.
Hence
\[
  Q_{\Pi,w}(X^{f_p})^{g_p}
        =\big((1-b_p^{f_p}X^{f_p})(1-b_p^{-f_p}X^{f_p})\big)^{g_p}.
\]
This proves the second formula. In both cases the degree of
$Q_{\Pi,w}$ is two, so inertia is trivial and monodromy zero
in the parameter, precisely the unramified case.

\proofstep{Algebraicity}
Each of the downstairs parameters in \eqref{eq:killdet} is
a root of
\[
                      Y^{2f_p}-a_wY^{f_p}+1 .
\]
This proves the downward assertions by transitivity of
integrality. In the other direction, at good primes take
the roots of $Y^2-b_pY+\psi(p)$. At full conductor use
$b_p^{-1}=\overline b_p$, which preserves both properties.
This gives the upward assertions. The remaining primitive
primes are covered by Proposition~\ref{prop:bad} and Theorem~\ref{th:reduction}(1), and
Theorem~\ref{th:reduction} gives the claim on degeneracy
images. The integrality equivalence concerns the displayed
local traces only. In particular a descending level character
can give the nonintegral inverse root of modulus $p^{-1/2}$.
\end{proof}

Thus one does not need an algebraicity theorem at ramified
places over every totally real field to deduce algebraicity for $h$ from
Theorem~\ref{th:killdet}. It
suffices to prove unramified algebraicity for these particular
cyclic lifts of threshold forms. The reduction gives no such
algebraicity by itself.

\subsection{Sampling at split primes and recovering the level primes}
\label{sec:c6_split}
\sectionopening{In this subsection, we use Theorem~\ref{th:killdet}
to express the required powers at a level prime by a self-adjoint
operator. Theorem~\ref{th:c6_split} reduces algebraicity to two
estimates on split primes and a separate comparison for powers.
Lemma~\ref{lem:c6_count} explains which prime ideals must enter
that comparison.}

Keep the hypotheses and notation of Theorem~\ref{th:killdet}.
Write $\mathcal T$ for the rational primes in the two cases of
\eqref{eq:killdet}. For $p\in\mathcal T$ and $w\mid p$ let
$u_p,u_p^{-1}$ be the inverse roots at $w$ and put
\[
 y_{p,r}=u_p^r+u_p^{-r},\qquad Y_{p,r}=f_p r\log p \quad(r\ge1).
\]
The trace $y_{p,r}$ is real and independent of $w$. Indeed at good primes
$\psi(p)^{f_p}=1$, so the assertion follows from
Lemma~\ref{lem:r2_realproj}, and at full character conductor it
follows from $|b_p|=1$.

\begin{lem}\label{lem:c6_op}
For $p\mid M$ in $\mathcal T$,
\[
 \big(U_p^{f_p r}+(U_p^*)^{f_p r}\big)h=y_{p,r}h .
\]
For every $p\in\mathcal T$ and $k\ge1$, let $s_{p,k}$ be the
average over $0\le j<m$ of the sums of the $k$th powers of the
inverse roots of $Q_{\pi_h\otimes\omega^j,p}$, counting an empty
sum as zero. Then
\[
 s_{p,k}=
 \begin{cases}
 e_p^{-1}y_{p,k/f_p},&f_p\mid k,\\
 0,&f_p\nmid k,
 \end{cases}
\]
where $e_p$ is the ramification index of $p$ in $E$.
\end{lem}
\begin{proof}
Proposition~\ref{prop:bad} gives $U_p^*=U_p^{-1}$ in the
first assertion. Apply \eqref{eq:killdet}. For the second assertion
take formal negative logarithms in the grouped polynomial identity
in the proof of Theorem~\ref{th:killdet}. The left side becomes
\[
 \frac{m}{e_p f_p}\sum_{r\ge1}\frac{y_{p,r}}r X^{f_pr},
\]
and the right side is $m\sum_{k\ge1}s_{p,k}X^k/k$.
\end{proof}

The single sequence $b_p^r$ at full conductor cannot itself be
the sequence of traces of powers of an invertible two-dimensional
matrix, even eventually. Otherwise the two nonzero eigenvalues
and $b_p$ would give a zero linear combination of distinct
exponential sequences after grouping equal bases. The sum of
the coefficients would be $2-1=1$, whereas consecutive exponents
give an invertible Vandermonde matrix multiplied by an invertible
diagonal matrix. Lemma~\ref{lem:c6_op} provides the two-term
sequence without any algebraicity assumption on the phase.

Fix a cofinite set $\mathcal P$ of primes not dividing $M$.
Use the real samples
\[
 c_q=\mathbf1_{\{\psi(q)=1\}}b_q\qquad(q\in\mathcal P).
\]
By Lemma~\ref{lem:c6_op}, $c_q=s_{q,1}$. For each $p\in\mathcal T$
consider the following condition, denoted by $(*)_p$.
For every fixed $A\ge2$ there is a constant $K\ge1$ such that
for arbitrarily large positive integers $r$ there is $\eta>0$
for which the following is impossible on a sequence
\eqref{eq:full} with $L=1$ and $n\le AH$:
\[
 \begin{gathered}
 U\subset[-2^{n/2},2^{n/2}],\qquad
 N_0(U,y_{p,r})=|U|=e^H,\\
 \#\{q\in\mathcal P:q\le K e^{Y_{p,r}},\
             N_0(U,c_q)>e^{\eta H}\}\le\tfrac12 e^{Y_{p,r}/2}.
 \end{gathered}
\]
Here $p,A,K,r,\eta$ are fixed before taking the sequence.
At a nonsplit prime $q$ the comparison is automatic since $c_q=0$.

\begin{thm}\label{th:c6_split}
Assume Hypotheses~\ref{hyp:one} and~\ref{hyp:flag} with $c_q$
in place of $g_q$. Suppose $(*)_p$ holds for $p\in\mathcal P$
with $\psi(p)=1$. Then all $c_q$ belong to one number field.
If $(*)_p$ also holds for the remaining $p\in\mathcal T$,
every Hecke eigenvalue of $h$ and of its degeneracy images is
algebraic. In this second step, for each $A$ it is enough to have
one exponent $r\ge1$ at each remaining prime.
\end{thm}
\begin{proof}
Use the construction of Section~\ref{sec:samplecriterion} with
$L_0=k(c_q:q\in\mathcal P)$. Lemma~\ref{lem:r2_fg} and
Propositions~\ref{prop:r2_I} and~\ref{prop:r2_II} use only the
real samples and the first two hypotheses. Zero samples cause no
difficulty since they are in every subspace and have rank zero.
As in the proof of Theorem~\ref{th:sample}, if $L_0/k$ has
positive transcendence degree, distinguish a transcendence basis
element $x=c_p$ and let $k'$ be generated by the others over $k$.
Theorem~\ref{th:jumps} and the numerator degree bound put all
$c_q$ outside a sparse set in a finite-dimensional $k'$-space $W$.
Since $x\ne0$, $p$ splits completely and $x=b_p$.

Take $A=4096(1+\dim_{k'} W)$. For the exponents given by
$(*)_p$, the number of sparse exceptions up to $K e^{Y_{p,r}}$
is $O(K^{1/8}e^{Y_{p,r}/8})$, less than
$\tfrac12 e^{Y_{p,r}/2}$ for large $r$. If $y_{p,r}\notin W$,
use Lemmas~\ref{lem:r2_exact} and~\ref{lem:r2_scalar} with
$V_0=k'$, $V_1=0$, auxiliary space $W$ and
$R_0=R=1+\dim_{k'}W$. The exact kernel is zero, and the ranks
of the finitely many samples up to the cutoff outside the
exceptions are zero by construction of $W$. This gives
the forbidden sequence for the specified $\eta$. Consequently
$W$ contains $y_{p,r}$ for infinitely many distinct $r$.
These are monic polynomials in $x$ of degrees $r$, by the
recursion $P_0=2$, $P_1=X$, $P_{r+1}=XP_r-P_{r-1}$.
They are linearly independent over $k'$, a contradiction.
Thus $L_0/k$ is finite for every choice of ultrafilter.
Lemma~\ref{lem:descent} gives algebraicity and finite rational
rank exactly as in Theorem~\ref{th:sample}.

Now let $W_0$ be the rational span of the $c_q$, and use
$A=4096(1+\dim_{\Q}W_0)$. At a remaining $p$ take just one
permitted exponent $r$. If $y_{p,r}\notin W_0$, the nonmembership
argument in Lemma~\ref{lem:c5_span}, with the finite family
$c_q$ for $q\le K e^{Y_{p,r}}$, gives the forbidden sequence
with no exceptions. That argument uses only that the comparison
numbers lie in a fixed number field. Thus $y_{p,r}$ is algebraic,
and $P_r(a_w)=y_{p,r}$ gives algebraicity of $a_w$.
For the split primes already treated $a_w=c_p$.
Apply Theorem~\ref{th:killdet}.
\end{proof}

\begin{lem}\label{lem:c6_count}
A sufficient comparison for $(*)_p$ is the same impossibility
with the exceptional count taken over unramified places $v$ of
$\Pi$ of norm at most $K e^{Y_{p,r}}$, using the traces $a_v$
in place of $c_q$ and allowing $m e^{Y_{p,r}/2}$ exceptions.
Here the impossibility is required for arbitrarily large $r$.
\end{lem}
\begin{proof}
Put $T=e^{Y_{p,r}}$. Outside finitely many rational primes,
the degree-one places lie over completely split primes, with
$m$ places of trace $c_q$ above each. Thus a sequence exhibiting separation
with the rational-prime exceptional bound of $(*)_p$ at such an exponent gives at most
$m\sqrt T/2+O(1)$ exceptional degree-one places. Places of
higher degree in the range lie over rational primes at most
$\sqrt{KT}$. There are at most $m$ above each, so their total
number is $O_{K,m}(\sqrt T/\log T)$ by the elementary prime counting
bound. Indeed for integers $n\ge2$ the product of primes in
$(n,2n]$ divides $\binom{2n}{n}\le4^n$. Summing logarithms over
dyadic intervals gives $\sum_{q\le x}\log q\ll x$, and counting
separately the primes below $\sqrt x$ gives
$\#\{q\le x\}\ll x/\log x$.
Together the two counts are at most $m\sqrt T$ for large $r$.
\end{proof}

The cutoff in Lemma~\ref{lem:c6_count} is a fixed multiple of
$T$. Counting by the same argument up to $T^2$ would give only
$O_m(T/\log T)$ for the higher degrees. The local operator
identity supplies the value to be compared. It gives neither
the fixed-prime comparison $(*)_p$ nor the two estimates on
split primes in Theorem~\ref{th:c6_split}.

\subsection{Weighted crossings above a fixed prime}
\label{sec:c7}
\sectionopening{In this subsection, we give a sufficient local
estimate for $(*)_p$ of Subsection~\ref{sec:c6_split}.
Lemma~\ref{lem:c7_tail} removes all prime powers except first powers
of degree-one places. Proposition~\ref{prop:c7} confines the remaining
comparisons to short intervals strictly above the target norm.}

Write $N v=q^{f_v}$ for the norm of a finite place $v$ of $E$
over $q$. Allow crossings indexed by $(v,k)$ for integers $k\ge1$,
with length $k\log N v$ and weight $k\log(N v)/(N v)^k$.
The same upper estimates apply with the smaller numerator $\log N v$.

\begin{lem}\label{lem:c7_tail}
For $T\ge4$,
\[
 \sum_{\substack{v,k:\ f_vk\ge2\\(N v)^k\ge T}}
                 \frac{k\log N v}{(N v)^k}
       \ll m\,\frac{\log T}{\sqrt T}.
\]
\end{lem}
\begin{proof}
For each $q$ there are at most $m$ choices of $v$ and, given
$v$ and $d=f_vk$, at most one $k$. For $q\le\sqrt T$ put
$D_q=\lceil\log T/\log q\rceil$. Then
\[
 \sum_{d\ge D_q}d(\log q)q^{-d}
 \le (2D_q+2)(\log q)q^{-D_q}\ll(\log T)/T
\]
by summing a geometric series and its derivative. There are at
most $\sqrt T$ such $q$. For $q>\sqrt T$ use the same bound
starting at $2$, obtaining $6(\log q)/q^2$. Summation even over
all integers in this range gives $O((\log T)/\sqrt T)$ by
integral comparison.
\end{proof}

Fix $p\in\mathcal T$ and a place $w\mid p$. Put $P=Nw=p^{f_p}$,
$Y=r\log P$, $T=P^r$. We specify a hypothesis using only the
powers case of Subsection~\ref{sec:r8_local}. Take fixed $D,C_0$
as there, independent of $B,r,n$. For each sufficiently large
integer $B$ take one system \eqref{eq:powerintervals} with $\log P$
in place of $\log p$. Write $h_{\max}=\max_l h_l$ and put
\[
 \mathcal I_r=\bigcup_{l<i}
 [T\exp(\xi_i-\xi_l-\ell),T\exp(\xi_i-\xi_l+\ell)] .
\]
In particular $\mathcal I_r\subset(T,KT]$ for the fixed
$K=\exp(\max_i\xi_i+\ell)$ since $D_*\ge2$.

\begin{hyp}\label{hyp:c7}
For arbitrarily large integers $r$, on each sequence
\eqref{eq:full} with $L=1$, assume for all large terms the
original box bounds \eqref{eq:pairP}, \eqref{eq:pairPK} and
the insertion estimate \eqref{eq:insert} for the powers assignment.
Require \eqref{eq:nearinsert} and \eqref{eq:farinsert} for the
same translate at $Y$, for each insertion, choice of other thresholds
and small translation of entropy $H$, with the powers error bound
using $\log P$. Use $y_{p,r}$ at the target crossing. At the other
crossings use
\[
 |k\log N v-(Y+\xi_i-\xi_l)|\le\ell,\quad l<i,
\]
with the power trace of $\Pi_v$ at unramified places.
Allow a finite exceptional set $\mathcal D$ of pairs, including
any ramified crossings, subject to
\[
 h_{\max}\sum_{(v,k)\in\mathcal D}\frac{k\log N v}{(N v)^k}
 \le B^{-1}.
\]
In \eqref{eq:farinsert} compute $\epsilon_{\mathcal D}$ using
only the remaining crossings. Use the uniform coefficient and
direction bounds of Lemma~\ref{lem:translateentropy}.
\end{hyp}

\begin{prop}\label{prop:c7}
Hypothesis~\ref{hyp:c7} implies $(*)_p$. More precisely, for each
$A\ge2$ there are $B$, $\eta>0$ and $\delta>0$ such that for
the indicated arbitrarily large $r$ the separation in $(*)_p$
is impossible even if the only comparison required is
\[
 \sum_{\substack{q\in\mathcal P\cap\mathcal I_r,\ \psi(q)=1\\
                   N_0(U,c_q)>e^{\eta H}}}\frac{\log q}q
 \le\delta .
\]
If the $c_q$ already lie in a common number field, take
$A=4096(1+\dim_{\Q}\operatorname{span}_{\Q}\{c_q\})$.
Then $y_{p,r}$ lies in the rational span of the split samples
in $\mathcal I_r$ even after deleting any set of weight at most
$\delta$.
\end{prop}
\begin{proof}
Take $C_2=24+9C_0$ and choose $B$ large enough that
$(2C_2+12)/B<1/(8DA\log2)$. Set $\eta=B^{-8}$ and
$\delta=(2mBh_{\max})^{-1}$. For large $r$ all degree-one
first powers in the strips are over primes in $\mathcal P$
unramified in $E$, hence over split primes. Delete the at most
$m$ copies of each exceptional $q$ in the displayed sum, at
a loss of at most $1/(2B)$ after multiplication by $h_{\max}$.
Delete also every pair in the strips with $f_vk\ge2$. By
Lemma~\ref{lem:c7_tail} the additional error is at most $1/(2B)$
for all sufficiently large $r$. Both bounds are independent of
the sequence term. The finite system is fixed before $r$, so
the lower threshold on $Y$ in \eqref{eq:farinsert} also holds.

Fix such an $r$ and suppose separation holds. Use the uniform
distribution on $U$ independently of the box variable. Its
entropy is $H$, its target reading has entropy $H$, and the
next tuple is empty. The remaining crossings all have trace
$c_q$. Lemma~\ref{lem:r8_turnbounds} gives target error at most
$2B^{-2}$ and $\epsilon_{\mathcal D}\le2B^{-4}$. Thus
\eqref{eq:nearinsert}, \eqref{eq:farinsert} and \eqref{eq:insert}
give $R_i(0)\le C_2/B$ as in \eqref{eq:RIbound}. Inserting from
the smallest index and averaging gives
\[
 \frac1{8DA\log2}\le S
 \le\sum_i(m_i C_2/B^2+m_i^2)\le(2C_2+12)/B,
\]
using \eqref{eq:initialS} on the left. This is impossible.
The exceptional count of $(*)_p$ implies the weighted bound
since $(\log q)/q\le(\log T)/T$ on the strips for large $T$.
Finally if the asserted span failed, the nonmembership argument
of Lemma~\ref{lem:c5_span} applied to the undeleted split samples
would give separation with all exceptional weight confined to
the deleted set.
\end{proof}

The summability argument applies only to the other crossings.
In particular it cannot discard the target $(w,r)$ when $f_pr>1$.
Even when $\Pi_w$ is spherical, one still needs a translate at
length $r\log Nw$ giving both inequalities for the prescribed
trace $y_{p,r}$. A theorem allowing a bounded exceptional set
of target places could omit this $w$ for every $r$.
Hypothesis~\ref{hyp:c7} remains open.

\subsection{Frobenius lifts and separation after reduction}
\label{sec:c8}
\sectionopening{In this subsection, we separate the length calculation
for Hypothesis~\ref{hyp:c7} from a condition on the reduction of local
constraints. Lemma~\ref{lem:c8_orbit} identifies the sets on which
the length calculation suffices for separation of orbits.
Proposition~\ref{prop:c8_jets} computes the defect of independence
for two sets of Taylor conditions.}

Let a group $G$ have a homomorphism $\lambda:G\to\R$ to the
additive group. Suppose a subgroup $D$ has
$\lambda(D)=L\Z$, $L>0$. Put $I=D\cap\ker\lambda$ and choose
$\theta\in D$ of length $L$. The intended length is $\log Nw$.
These are abstract hypotheses on a group carrying a length map.
For a local Weil group the corresponding map sends a chosen
Frobenius to $\log Nw$ and kills inertia.

\begin{lem}\label{lem:c8_orbit}
Suppose $A,B\subset G$ lie in the inverse image of the same open
interval of width at most $L$. Then
\[
                AD\cap B=AI\cap B.
\]
In particular disjoint right $I$-invariant sets in this interval
have disjoint images in $G/D$. If $I\ne1$, this can fail for
disjoint sets. For any right $I$-invariant $A$ and $r\ge1$,
$A\theta^r$ is right $I$-invariant and independent of the lift
of $L$. For a representation of $D$ trivial on $I$, the trace
of the $r$th power is likewise independent of this lift.
\end{lem}
\begin{proof}
If $a\in A$ and $ad\in B$ for $d\in D$, then
$|\lambda(d)|<L$, so $d\in I$. The converse inclusion follows
from $I\subset D$. For failure take $\{1\}$ and $\{i\}$ with
$1\ne i\in I$ in a strip about zero. Finally $I$ is normal
in $D$, and any two lifts have the same $r$th power modulo $I$.
This proves both independence statements.
\end{proof}

\begin{cor}\label{cor:c8_quot}
Let $\pi:G\to G'$ be a surjective homomorphism through which
$\lambda$ factors. The following conditions are equivalent:
\begin{enumerate}
\item $\pi(I)=1$.
\item $\pi(D)=\langle\pi(\theta)\rangle$.
\item For every pair of disjoint subsets of $G'$ in a common
open strip of width $L$, their inverse images have disjoint
images in $G/D$.
\end{enumerate}
The largest group quotient satisfying these conditions is the
quotient by the normal subgroup $N$ generated by $I$. A function
on $G$ descends to that quotient precisely when it is invariant
under right multiplication by $gig^{-1}$ for every $g\in G$,
$i\in I$.
\end{cor}
\begin{proof}
Each $d\in D$ is $i\theta^j$ for $j=\lambda(d)/L$ and some
$i\in I$. Conversely the only power of $\pi(\theta)$ of length
zero is the identity. This proves the first equivalence.
If $\pi(I)=1$ the inverse images are right $I$-invariant,
so Lemma~\ref{lem:c8_orbit} applies. Otherwise take the two
singletons $\{1\}$ and $\{\pi(i)\}$ for $i\in I$ with
$\pi(i)\ne1$. Their inverse images both meet $D$.
Finally $N\subseteq\ker\lambda$ by normality of the kernel,
and every quotient killing $I$ kills $N$. The indicated
conjugates generate $N$ and include their own inverses as a
family, proving the last assertion.
\end{proof}

This criterion concerns abstract groups. For a Hausdorff
topological group with continuous length and a Hausdorff
quotient one must kill the closure of $N$, since the kernel is
closed. In particular knowing a function just on $D/I$ does
not show that prescribed readings elsewhere on $G$ descend.

Thus the identity of strips after translation, including a change
of height from $h$ to $h'$, needs only the length:
\[
 h'\mathbf1_{(\xi+rL,\xi+rL+\ell)}(\lambda(z\theta^r))
   =(h'/h)\,h\mathbf1_{(\xi,\xi+\ell)}(\lambda(z))
 \qquad(h>0).
\]
The same holds for a restriction to a subset on translating the
subset as well. Independence of the lift for such restrictions
requires more care. Even if the trace factors through $D/I$,
a partition of the strip used for local conditions may distinguish
points of one $I$-orbit.

Here is a calculation for the polynomial model of
Section~\ref{sec:residue}. Let $\mathcal O$ be a discrete valuation
ring with uniformizer $\varpi$ and valuation $\nu(\varpi)=1$.
Write $R_a=\mathcal O/\varpi^a$ for $a\ge1$. For distinct
$x,y\in\mathcal O$ let $d=\nu(y-x)$ and fix $b,c\ge1$.
In $F=R_a[X]_{<b+c}$ let $K_x,K_y$ be the kernels of the first
$b$ Taylor coefficients at $x$ and the first $c$ at $y$,
respectively, including the constant terms.

\begin{prop}\label{prop:c8_jets}
For module length over $\mathcal O$ one has
\[
 \min(b,c)\min(a,d)
 \le \operatorname{length} F/(K_x+K_y)
 \le \min\{a\min(b,c),bc d\}.
\]
The lower bound is exact for $a\le d$, and the length is $bc d$
for $a\ge(b+c-1)d$. In particular $K_x+K_y=F$ precisely when
the two residues are distinct.
\end{prop}
\begin{proof}
Map $F$ onto $R_a[T]/T^c$ by substituting $y+T$. The kernel is
$K_y$. Elements of $K_x$ are precisely $(X-x)^b g(X)$ with
$\deg g<c$, so the desired quotient is
\[
              R_a[T]/(T^c,(T+y-x)^b).
\]
At depth $s=\min(a,d)$ the two centers agree. For $s>0$
the resulting quotient is $R_s[T]/T^{\min(b,c)}$, of length
$s\min(b,c)$. For $s=0$ the lower bound is immediate.
The upper bound $a\min(b,c)$ follows by using either kernel alone.

Before reduction modulo $\varpi^a$, multiplication by $(T+y-x)^b$
on $\mathcal O[T]/T^c$ has triangular matrix with diagonal
$(y-x)^b$. Its cokernel has length $bc d$. Indeed, projection
onto the constant term modulo $(y-x)^b$ has kernel the analogous
cokernel on $T\mathcal O[T]/T^c$, since a multiple with zero
constant term must have multiplier divisible by $T$. Induction
on $c$ gives the length. Passing to depth $a$ can only decrease
it. In the cokernel both $T^c$ and $(T+y-x)^b$ vanish, so the
binomial expansion of $((T+y-x)-T)^{b+c-1}$ vanishes as well.
Thus $\varpi^{(b+c-1)d}$ already kills this module, proving the
large-depth assertion.
\end{proof}

For example let $\mathcal O=\mathbb F_3[[t]]$ with involution
$t\mapsto-t$. It acts trivially on the residue field but
interchanges $x=t$ and $y=-t$. At depth one and $b=c$ the
two kernels coincide and the defect is $b$, half the length
of $F$. On the other hand, at fixed multiplicities the defect
divided by $a$ tends to zero as $a$ grows. Thus a use of
normalized lengths must control the relative growth of depth and
multiplicity.

For the spherical parameters in Theorem~\ref{th:killdet} inertia
acts trivially on the two-dimensional parameter. This justifies
independence of the trace. The example concerns a separate
action on the points carrying conditions. It does not establish
that a collision occurs for the desired arithmetic model.
To use a quotient by inertia in an argument requiring independent
reductions on disjoint pieces, one must still show that the
pieces descend and that distinct pieces remain independent,
or bound the resulting loss in the insertion inequalities.
Neither assertion follows from the scalar trace computation.

\subsection{A single inertia average at full conductor}
\label{sec:c9}
\sectionopening{In this subsection, we give a sufficient condition
for the descent in Corollary~\ref{cor:c8_quot}. Proposition~\ref{prop:c9}
uses one coefficient averaged over inertia before the cyclic
restriction. It requires no finite image assumption.}

Use the notation $G,D,I,\theta,\lambda,L$ of
Subsection~\ref{sec:c8} before restricting the group. Let
$\chi:G\to\C^\times$ be a character of finite order with
$\chi|_I\ne1$. Write $G_0=\ker\chi$, $I_0=I\cap G_0$,
and let $f$ be the order of $\chi(\theta)$ modulo $\chi(I)$.
Choose $\gamma\in I\theta^f\cap G_0$. Then $D\cap G_0$
has length group $fL\Z$ and kernel of length $I_0$, by writing
each element of $D$ as $i\theta^j$.

Let $\rho$ be a unitary representation of $G$ on a complex
Hilbert space generated by the orbit of a unit vector $v$
under closed linear span. Write the inner product linearly in
the first variable. Suppose
\[
 F(g)=2\langle\rho(g)v,v\rangle,\qquad
 F(xgx^{-1})=F(g),\qquad
 F(g)=\chi(g)\overline{F(g)} .
\]
Write $P_\alpha$ for the orthogonal projection onto the
subspace where $I$ acts by $\alpha$, for $\alpha=1,\chi|_I$,
abbreviating the latter subscript to $\chi$.

\begin{prop}\label{prop:c9}
If
\[
             b=2\langle\rho(\theta)P_1v,v\rangle,\qquad |b|=1 ,
\]
then $\rho(I_0)=1$. In particular all matrix coefficients
descend on $G_0$ through the quotient by the normal subgroup
generated by $I_0$. Moreover
\[
                 F(\gamma^r)=b^{fr}+b^{-fr}\qquad(r\ge1).
\]
\end{prop}
\begin{proof}
First,
\[
 2\langle\rho(\theta)P_\chi v,v\rangle
             =\chi(\theta)\overline b .
\]
For finite $I$, average the identity
$\overline{\chi(i)}F(\theta i)=\chi(\theta)\overline{F(\theta i)}$
over $i\in I$. For general $I$ use common convex combinations
in the two coordinates. Indeed let $I$ act diagonally by
$\rho(i)\oplus\overline{\chi(i)}\rho(i)$ on two copies of the
space. The closed convex hull of the orbit of $(v,v)$ contains
a unique vector of minimum norm. A minimizing sequence is Cauchy
by the parallelogram identity applied to pairs and their midpoints,
and the same identity gives uniqueness. This vector is fixed,
since the action preserves the hull and the norm. Every point of
the hull has the same projection onto the fixed space, by testing
against fixed vectors. Hence the minimum is $(P_1v,P_\chi v)$.
Passing to the limit in the same scalar identity proves the claim.

The two subspaces are orthogonal since the characters differ,
and $\rho(\theta)$ preserves both since $\theta$ normalizes
$I$ and $\chi$ is invariant under conjugation. Consequently
\[
  1/2=|\langle\rho(\theta)P_\alpha v,P_\alpha v\rangle|
                 \le\|P_\alpha v\|^2,\qquad \alpha=1,\chi .
\]
The two squared norms sum to at most one. Both equal $1/2$,
$v=P_1v+P_\chi v$, and equality in Cauchy--Schwarz gives
\[
 \rho(\theta)P_1v=bP_1v,\qquad
 \rho(\theta)P_\chi v=\chi(\theta)\overline b\,P_\chi v .
\]
Writing $\gamma=i\theta^f$ and using
$\chi(i)\chi(\theta)^f=1$ gives the formula for $F(\gamma^r)$.
Also $I_0$ fixes $v$. For $u\in I_0$ and $x\in G$,
\[
 \|\rho(u)\rho(x)v-\rho(x)v\|^2=2-\Re F(x^{-1}ux)=0
\]
by centrality. The orbit spans densely, so $\rho(u)=1$.
\end{proof}

\begin{cor}\label{cor:c9_trans}
Under Proposition~\ref{prop:c9}, let $\mathcal V$ be the real
span on $G_0$ of $z\mapsto F(xzy)$ for $x,y\in G_0$.
The kernel of right translation on $\mathcal V$ is precisely
$\ker(\rho|_{G_0})$. Hence the quotient by this translation
kernel intersected with $\ker\lambda$ preserves both length
and all these readings, and kills $I_0$.
\end{cor}
\begin{proof}
On $G_0$ the symmetry makes $F$ real. If $u$ acts trivially,
then $F(u)=F(1)=2$ by evaluating the untranslated function at
the identity. Thus $\rho(u)v=v$ by the norm identity above,
and centrality on $G$ gives $\rho(u)=1$ on the whole space.
The reverse inclusion follows from multiplication of matrices
or operators. Finally $\lambda(I_0)=0$.
\end{proof}

For example, for a homomorphism $R:G\to\mathrm U(2)$ of
determinant $\chi$, take left multiplication on the complex
span of its matrices with inner product
$\langle A,B\rangle=\tr(AB^*)/2$ and $v=1_2$. This realizes
$F=\tr R$ with the stated symmetries, since the sum of two
unit eigenvalues equals their product times the conjugate sum.
Here $P_1v$ is the orthogonal projection onto the $I$-fixed
vectors of $R$, viewed as a matrix. Indeed the minimum-norm
convex combination argument applied to the orbit of $1_2$
in the full matrix space projects each column onto that fixed
space, and its limit lies in the span of the matrices of $R$.
Thus $b$ is the trace on that fixed space. In this case
$\dim_\R\mathcal V\le8$ since the readings are real linear
functionals of the four complex matrix entries. The argument
uses centrality on the group under consideration. A trace
defined on a subgroup and extended by zero need not be central
on the ambient group.

For the local parameter $\mu\oplus\omega_p\mu^{-1}$ of
Theorem~\ref{th:killdet}, with $\theta$ corresponding to $p$,
the trace on the inertia-fixed line is exactly $b_p$.
The proposition explains which identity would suffice on a
\emph{common} group with $L=\log p$, $\chi|_D=\omega_p$ and
$f=f_p$. If the readings are all coefficients of this representation
or functions of its matrices, the quotient killing $I_0$
preserves them. The identity for the local parameter by itself
does not identify the projection of a vector in such a global
model.

Indeed take $G=D=\Z\times\{1,-1\}^2$ with
$\lambda(n,s,t)=nL$, $\chi(n,s,t)=s$ and $\theta=(1,1,1)$.
For $|b|=1$ the matrices
\[
             t\,\operatorname{diag}(b^n,s\,b^{-n})
\]
define a unitary representation of determinant $\chi$.
With $v=(1,1)/\sqrt2$ the orbit spans and $F$ is the trace,
with both stated symmetries. Its values on all $\theta^r$
are $b^r+b^{-r}$. Yet $(0,1,-1)\in I_0$ acts by minus the
identity and $P_1=0$. Thus even all powers of one lift together
with the determinant do not replace the average. Constructing
the common model with this average, and obtaining the transport
estimates of Hypothesis~\ref{hyp:c7}, remain separate problems.

\subsection{Recovering the inertia average at one boundary frequency}
\label{sec:c10}
\sectionopening{In this subsection, we prove a local comparison
criterion for Proposition~\ref{prop:c9}. Theorem~\ref{th:c10}
uses radial limits along one arithmetic progression. It allows
unitary operators on spaces of arbitrary dimension and requires
no algebraicity of the eigenvalues.}

Keep the group and coefficient hypotheses preceding
Proposition~\ref{prop:c9}, without assuming its projected moment.
Fix a full-conductor prime $p$ as in \eqref{eq:killdet}, take
$L=\log p$ and put $b=b_p$, so $|b|=1$. The logarithmic
derivative of the inverse Euler polynomial $1-bp^{-s}$ is
$(\log p)\sum_{k\ge1} b^k p^{-ks}$ for $\Re s>0$.

\begin{lem}\label{lem:c10_abel}
Let $U$ be unitary on a complex Hilbert space, $u$ a vector,
$q>1$ and $t$ real. Denote by $E_U(z)$ the orthogonal projection
onto the $z$-eigenspace, zero if that space is zero. Then
\[
 \lim_{\sigma\downarrow0}\sigma(\log q)
   \sum_{k\ge1}\langle U^k u,u\rangle q^{-k(\sigma+it)}
       =\|E_U(q^{it})u\|^2 .
\]
\end{lem}
\begin{proof}
Put $V=q^{-it}U$ and $x=q^{-\sigma}$. The operators
$(1-x)\sum_{k\ge1}x^k V^k$ have norm at most $x$ and act by
$x$ on the fixed space. On $(1-V)h$ their norms are at most
$2(1-x)\|h\|$ by telescoping. The orthogonal complement of
the range of $1-V$ is the kernel of $1-V^*$, precisely the
fixed space. Approximation on the closure of the range proves
strong convergence to the fixed-space projection. Finally
$\sigma\log q/(1-x)\to1$.
\end{proof}

Let $S$ be a finite set of rational primes containing $p$.
For each $q\in S$ allow a unitary $V_q$ and vector $u_q$,
taking $V_p=\rho(\theta)$ and $u_p=P_1v$. Let $A_q$ be finite multisets of
nonzero complex numbers with $A_p=\{b\}$. Consider
\begin{equation}\label{eq:c10_difference}
 J(s)=\sum_{q\in S}(\log q)\left(
 \sum_{\alpha\in A_q}\frac{\alpha q^{-s}}{1-\alpha q^{-s}}
 -2\sum_{k\ge1}\langle V_q^k u_q,u_q\rangle q^{-ks}\right).
\end{equation}
This is meromorphic for $\Re s>0$, by local uniform convergence
of the unitary series. No bound on $|\alpha|$ is needed there
for the rational terms. At $p$ the second series uses precisely
the projected readings since $P_1$ commutes with $\rho(\theta)$.

\begin{thm}\label{th:c10}
Choose $t_0$ with $p^{it_0}=b$ and put
$t_j=t_0+2\pi j/\log p$ for positive integers $j$.
Suppose that for infinitely many $j$
\begin{equation}\label{eq:c10_radial}
              \lim_{\sigma\downarrow0}\sigma J(\sigma+it_j)=0 .
\end{equation}
Then $2\langle\rho(\theta)P_1v,v\rangle=b$.
In particular Proposition~\ref{prop:c9} and
Corollary~\ref{cor:c9_trans} apply.
\end{thm}
\begin{proof}
Each rational summand including $\log q$ contributes one to
the radial limit if $\alpha=q^{it_j}$, and zero otherwise.
For $q\ne p$ the numbers $q^{it_j}$ are distinct, since a
repetition would give $q^{j-j'}=p^a$ for some integer $a$.
Thus the other rational terms contribute only at finitely
many indices. Moreover, distinct eigenspaces of a unitary are
orthogonal, so
\[
 \sum_{j\ge1}\|E_{V_q}(q^{it_j})u_q\|^2\le\|u_q\|^2
                 \qquad(q\ne p).
\]
By Lemma~\ref{lem:c10_abel} their contributions tend to zero
as $j\to\infty$ after taking each radial limit. At $p$ the
radial limit is always
$1-2\|E_{V_p}(b)P_1v\|^2$. Hence the squared norm is $1/2$.

Apply the simultaneous convex averaging argument of
Proposition~\ref{prop:c9} at the identity in place of $\theta$.
It gives $\|P_\chi v\|^2=\|P_1v\|^2$. Orthogonality then yields
$\|P_1v\|^2\le1/2$. Equality is forced, and $P_1v$ itself
lies in the $b$-eigenspace. This proves the assertion.
\end{proof}

For example, suppose two inverse Euler products have equal
logarithmic derivative coefficients outside $S$, with absolute
convergence sufficiently far right, and their difference of
logarithmic derivatives there is \eqref{eq:c10_difference}
by the displayed local formulas. If the difference continues
meromorphically through the imaginary axis with no poles at
all sufficiently high $it_j$, then \eqref{eq:c10_radial} follows
by uniqueness of continuation. The same holds with an added
term holomorphic at those points. Meromorphy alone would allow
a pole at every $it_j$. Cofinite agreement alone leaves the
entire finite sum undetermined. In particular this argument
still requires analytic information about the auxiliary
readings and their realization on a common group.

\subsection{Reflection and the exceptional Euler factors}
\label{sec:c11}
\sectionopening{In this subsection, we derive the boundary condition
\eqref{eq:c10_radial} from reflection when the correction at the
target phase vanishes. Theorem~\ref{th:c11} determines every
corrected power sum. Corollary~\ref{cor:c11} shows exactly which
correction can prevent recovery of the projected moment.}

Keep the data of Subsection~\ref{sec:c10} and suppose
$|\alpha|<\sqrt q$ for $\alpha\in A_q$. This strict bound
holds for the standard factors used in Theorem~\ref{th:separate}
by the estimate in its proof. Allow finitely many additional
factors
\[
 C(s)=\prod_{q\in S}\prod_{0<|z|\le1}(1-zq^{-s})^{e(q,z)}
\]
where the integers $e(q,z)$ have finite support and equal bases
are combined. The sign convention is that $C$ multiplies the
auxiliary product in the numerator of the ratio to the automorphic
product. Thus the finite logarithmic derivative of this ratio,
after cancellation outside $S$, is $J+C'/C$ with $J$ as in
\eqref{eq:c10_difference}.

\begin{thm}\label{th:c11}
Suppose a nonzero meromorphic function $R$ on $\C$ satisfies
\[
 R(s)=\eta\,\overline{R(1-\bar s)},\qquad |\eta|=1,
\]
and on a right half-plane
\[
 \frac{R'}R=J+\frac{C'}C+\frac{H'}H,\qquad
 H(s)=Q^s P(s)\prod_\mu\GR(s+\mu)^{n_\mu}.
\]
Here $Q>0$, $P$ is a nonzero rational function and the product
is finite with complex shifts and integer exponents. Then for
every $q\in S$ and $k\ge1$,
\begin{equation}\label{eq:c11_corrected}
  2\langle V_q^k u_q,u_q\rangle
       =\sum_{\alpha\in A_q}\alpha^k+\sum_z e(q,z)z^k .
\end{equation}
\end{thm}
\begin{proof}
Put $D=R'/R$ and $B=J+C'/C$. By the strict bound and finiteness
of $S$, $B$ has an absolutely and uniformly convergent expansion
on $\Re s\ge1/2-\epsilon$ for some $\epsilon>0$,
\[
 B(s)=\sum_{q\in S}\sum_{k\ge1}
               (\log q)d_{q,k}q^{-ks},
\]
where $d_{q,k}$ is the
right side of \eqref{eq:c11_corrected} minus the left.
Indeed the unitary coefficients are bounded by $\|u_q\|^2$,
and the other terms are geometric series. The expansion remains
absolutely uniformly convergent after differentiation, decreasing
$\epsilon$ if necessary. Meromorphic uniqueness gives
$D=B+H'/H$ throughout this half-plane's interior.

Reflection gives $D(s)=-\overline{D(1-\bar s)}$, hence
$D'(1/2+it)$ is real wherever regular. For large $t$ it is
regular and $(H'/H)'(1/2+it)\to0$. Indeed the rational term
has this property and the conductor term disappears. For the
gamma terms the reciprocal gamma product of
Section~\ref{sec:frobclass} gives
\[
 (\GR'/\GR)'(s+\mu)=\sum_{n\ge0}(s+\mu+2n)^{-2}.
\]
The tail is dominated by a constant times $\sum_{n\ge N}n^{-2}$
for sufficiently large fixed $N$, and every term tends to zero.

It follows that $B'(1/2+it)-\overline{B'(1/2+it)}\to0$.
Multiply by $\exp(it k_0\log q_0)$ for fixed $q_0\in S$ and
$k_0\ge1$, and average over $T\le t\le2T$. Every nonconstant
exponential has mean tending to zero by direct integration.
The conjugate series has only positive frequencies before
multiplication, while in the first series unique factorization
leaves just one constant term. Uniform convergence therefore gives
\[
             -k_0(\log q_0)^2d_{q_0,k_0}q_0^{-k_0/2}=0 .
\]
This proves the assertion without information about zeros of
the individual completed functions.
\end{proof}

\begin{cor}\label{cor:c11}
Under Theorem~\ref{th:c11}, $e(p,b)$ is either $0$ or $-1$.
Condition \eqref{eq:c10_radial} holds for infinitely many $j$
if and only if $e(p,b)=0$. In that case the projected moment
equals $b$. In the other case it cannot equal $b$.
\end{cor}
\begin{proof}
By \eqref{eq:c11_corrected}, $J=-C'/C$ first far to the right
and hence on $\Re s>0$ by meromorphic continuation.
At the points $it_j$ of Theorem~\ref{th:c10} the radial
limit for $J$ is therefore $-e(p,b)$ outside finitely many
$j$, since each other prime contributes at most once per base.
On the other hand the computation in that theorem gives
\[
           2\|E_{V_p}(b)P_1v\|^2=1+e(p,b).
\]
The left side belongs to $[0,1]$ by the same orthogonality
argument. Integrality proves the alternatives. If the moment
equals $b$, equality in Cauchy--Schwarz as in
Proposition~\ref{prop:c9} forces the left side to be one.
The converse follows from Theorem~\ref{th:c10}.
\end{proof}

The second alternative occurs for the abstract comparison.
Use the last example in Subsection~\ref{sec:c9}, so $P_1v=0$,
take $S=\{p\}$, $A_p=\{b\}$ and $C(s)=(1-bp^{-s})^{-1}$.
Then $J+C'/C=0$ and one can take $R=H=1$. Thus even exact
reflection permits the missing local term to be supplied entirely
by the correction. To apply the criterion to a form one must
identify the auxiliary factors relative to the inertia projections
and exclude this cancellation. No such identification is assumed
to follow from the good-prime data.

\subsection{Local factors of the actual restriction}
\label{sec:c12}
\sectionopening{In this subsection, we show that a unit inverse
root detects a vector fixed by the full kernel of the local length
map. Theorem~\ref{th:c12} rules out the cancellation of
Corollary~\ref{cor:c11} under a compatibility condition on the
local characters.}

Let $W$ be a group with a surjection $\deg:W\to\Z$, kernel
$I_W$ and an element $\Phi$ of degree one. On $W\times\mathrm{SU}(2)$
take length $(\deg w)\log q$ for a prime $q$. Put
$K=I_W\times\mathrm{SU}(2)$. We allow a local prescription by
a finite signed sum of characters. Specifically, for a unitary
representation $R$ of finite dimension, continuous on the compact
factor, assume
\begin{equation}\label{eq:c12_char}
 \tr R(w,u)=\sum_j a_j\tr B_j(w)\,s_{n_j}(u),\qquad
 s_n(u)=\sum_{l=0}^n z^{n-2l}
\end{equation}
where $z,z^{-1}$ are the eigenvalues of $u$, $a_j\in\Z$,
$n_j\ge0$ are integers and the $B_j$ are finite-dimensional
unitary representations of $W$. Use the local factor
\begin{equation}\label{eq:c12_factor}
 L_q(X)=\prod_j
 \det\left(1-Xq^{-n_j/2}B_j(\Phi)\mid B_j^{I_W}\right)^{-a_j},
 \qquad X=q^{-s},
\end{equation}
writing $B_j^{I_W}$ for the fixed subspace. Its signed inverse
roots count a term $(1-\alpha X)^{-a}$ with multiplicity $a$.

\begin{lem}\label{lem:c12_unit}
The signed inverse roots of modulus one in \eqref{eq:c12_factor}
are exactly the eigenvalues of $R(\Phi,1)$ on $R^K$, with
ordinary multiplicities. If $R$ is trivial on $\mathrm{SU}(2)$,
the whole factor is $\det(1-XR(\Phi,1)\mid R^K)^{-1}$.
\end{lem}
\begin{proof}
Identify $\mathrm{SU}(2)$ with the unit sphere in $\C^2$ by
the first column $(a,b)$, the second being $(-\bar b,\bar a)$.
Normalized surface measure is left invariant since left
multiplication acts unitarily on this column. If $\Re a=\cos t$,
$0\le t\le\pi$, the eigenvalues are $e^{\pm it}$ by the trace.
Writing the sphere as $(\cos t,\sin t\,\omega)$ with
$\omega\in S^2$, the two angular lengths scale by $\sin t$
and the meridian has unit speed. Thus the density of $t$ is
$(2/\pi)\sin^2t$. Since
$s_n(u)\sin t=\sin((n+1)t)$, integration gives
\[
                 \int s_n(u)s_m(u)\,du=\mathbf1_{n=m}
\]
by the cosine difference formula. Averaging the operators
$R(1,u)$ gives the projection onto the fixed space. The image
is fixed by left invariance, fixed vectors are unchanged and
their orthogonal complement is preserved.

Integrate \eqref{eq:c12_char} against $s_0=1$ and substitute
$w=\Phi^k i$, $i\in I_W$. Average over $i$ by common convex
combinations tending to the invariant projections. Such
combinations exist by the minimum-norm argument of
Proposition~\ref{prop:c9} on the direct sum of the matrix spaces
with left multiplication, starting from the tuple of identity
matrices. The two group actions commute, so the product of
their orthogonal projections projects onto their joint fixed
space. This gives
\[
 \tr(R(\Phi,1)^k\mid R^K)
     =\sum_{j:n_j=0}a_j\tr(B_j(\Phi)^k\mid B_j^{I_W})
                   \qquad(k\ge1).
\]
These are exactly the power sums of the two claimed multisets,
since $n_j>0$ gives modulus $q^{-n_j/2}<1$. Equality of all
positive power sums determines signed multiplicities by the
Vandermonde determinant on the distinct nonzero bases.
If $R$ is trivial on the compact factor, integration against
each $s_n$ with $n>0$ instead gives zero on the left. The same
averaging and Vandermonde argument cancels the terms of each
such degree.
\end{proof}

\begin{lem}\label{lem:c12_two}
In dimension two a prescription \eqref{eq:c12_char} always
exists and all prescriptions give the same factor. If
$\mathrm{SU}(2)$ acts nontrivially, the character has the form
$\beta(w)s_1(u)$ for a unitary character $\beta$ of $W$.
\end{lem}
\begin{proof}
Uniqueness follows by applying the integration and projection
calculation of Lemma~\ref{lem:c12_unit} to the difference of two
prescriptions against each $s_n$. All resulting signed power
sums vanish. For trivial action use $n=0$ and the restriction to
$W$. Otherwise the action of $\mathrm{SU}(2)$ is irreducible.
Indeed each element is conjugate to a diagonal element
$\operatorname{diag}(z,z^{-1})$ by a unitary eigenbasis
adjusted to determinant one, and each such diagonal element is
the commutator of $\operatorname{diag}(u,u^{-1})$, $u^2=z$,
with $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Thus every one-dimensional character is trivial, so an invariant
line and its orthogonal complement would give trivial action.
Each operator from $W$ is scalar since any eigenspace is invariant
under the compact factor. The scalars give $\beta$.

On the diagonal circle the commuting unitary matrices admit
a common eigenbasis, by diagonalizing any nonscalar member if
one exists. The determinant is trivial by the commutator argument,
so the characters are $z^k,z^{-k}$ for some integer $k\ge1$
after reordering. Indeed the continuous argument near the identity
of a circle character, chosen to vanish at zero angle, is locally
additive by continuity. It is linear by rational subdivision
and continuity, hence gives the character on the whole circle
by taking small roots. Periodicity makes the slope integral,
and slope zero is excluded by conjugacy.

For clarity, averaging conjugation by this representation on
the space of two by two matrices projects onto the scalars,
again by the eigenspace argument. Its trace is one. The trace
of individual conjugation is the squared modulus of the trace
of the unitary matrix, by using matrix units in an eigenbasis.
Consequently
\[
 1=\frac2\pi\int_0^\pi 4\cos^2(kt)\sin^2 t\,dt .
\]
For $k>1$ the right side is two by cosine orthogonality.
Hence $k=1$, giving the asserted character and its prescription.
\end{proof}

\begin{thm}\label{th:c12}
Let $h$ be primitive as in Lemma~\ref{lem:fe}. Suppose there
is a group $G$ with a unitary representation $R:G\to\mathrm U(2)$
and local homomorphisms $j_q:W_q\times\mathrm{SU}(2)\to G$
as above, with the following properties.
\begin{enumerate}
\item At every prime the local prescription
\eqref{eq:c12_char}--\eqref{eq:c12_factor} uses the character
of $R\circ j_q$. The local factors agree with those of $h$
outside a finite set.
\item The product of these factors, completed by a positive
conductor to the power $s$, a nonzero rational function and
finitely many real gamma factors with fixed shifts and integral
exponents, continues meromorphically and satisfies the reflection
of Theorem~\ref{th:c11}. The product formula holds sufficiently
far to the right.
\end{enumerate}
Then at each prime $p$ of full character conductor the space
fixed by $j_p(K)$ has dimension one and the degree-one action
there is $b_p$. On restricting to $\ker\det R$, the representation
kills $j_p(K)\cap\ker\det R$. In particular, for the projected
trace of this local model the net correction at $(p,b_p)$ is zero.
\end{thm}
\begin{proof}
Divide the completed product by $\Lambda_h$ of
Lemma~\ref{lem:fe}. The quotient has the required reflection.
Its finite logarithmic derivative is a finite sum because
the common factors cancel on a right half-plane. In the proof
of Theorem~\ref{th:c11} take $d_{q,k}$ to be the automorphic
power sum minus the signed power sum of \eqref{eq:c12_factor}.
The proof applies since the signed power sums are bounded
at each exceptional prime and the automorphic roots satisfy the
same strict bound. Thus every $d_{q,k}=0$. Equivalently the
normalized rational local factors coincide, by their formal
logarithms at zero.

At $p$ the automorphic factor is $(1-b_p X)^{-1}$ with
$|b_p|=1$ by Proposition~\ref{prop:bad} and
Lemma~\ref{lem:heckecoeff}. Lemma~\ref{lem:c12_unit} gives
the fixed line and its eigenvalue. The action of $K$ on
the orthogonal complement is its determinant character, proving
the kernel assertion. By Lemma~\ref{lem:c12_two} and its proof, the fixed line
also forces trivial action of $\mathrm{SU}(2)$.
The second assertion of Lemma~\ref{lem:c12_unit} identifies
the entire factor with the projected determinant. This leaves
no correction.
\end{proof}

The theorem requires no prior identification of the determinant
with the level character for the fixed-line conclusion. To use
the prescribed cyclic field of Theorem~\ref{th:killdet} one
must still identify the determinant restriction and the local
length maps. Above all, an arbitrary local character giving a
functional equation cannot replace the restriction in
\eqref{eq:c12_char}. The construction of this common group,
its representation for $h$ and the compatible completion is
not proved here.
\subsection{The determinant and the cyclic length index}
\label{sec:c13}
\sectionopening{In this subsection, we recover the two local
indices of the cyclic restriction from reflected equations for
powers of the determinant (Theorem~\ref{th:c13}). We distinguish
this calculation from identification of a character on individual
inertia elements (Lemma~\ref{lem:c13_twist}).}

Keep the hypotheses of Theorem~\ref{th:c12}. Write
$\delta=\det R$ and let $\psi$ be the level character of $h$,
of order $m$. Use $K_q$ for $I_{W_q}\times\mathrm{SU}(2)$
and $\Phi_q$ for a degree-one element with trivial compact
component. For a unitary character $\nu$ of $G$ use the factor
\[
 D_q(\nu,X)=
 \begin{cases}
 (1-\nu(j_q(\Phi_q))X)^{-1},&\nu(j_q(K_q))=1,\\
 1,&\text{otherwise}.
 \end{cases}
\]
Here and below a trivial subgroup is denoted by $1$. This is
\eqref{eq:c12_factor} for a line, since every character of
$\mathrm{SU}(2)$ is trivial by Lemma~\ref{lem:c12_two} and its
proof. Say the character has a reflected product if
$\prod_q D_q(\nu,q^{-s})$ has a completion of the form in
Theorem~\ref{th:c12}(2).

For each $q$ let $\psi_q^{\rm u}$ denote the component of
$\psi$ on $(\Z/q^{v_q(M)}\Z)^\times$ in the Chinese remainder
decomposition, trivial for $q\nmid M$. Put
\[
 e_q=\operatorname{ord}(\psi_q^{\rm u}),\qquad
 c(q)=\prod_{\substack{l\mid M\\ l\ne q,\ l\ {\rm prime}}}
                                \psi_l^{\rm u}(q).
\]
Thus $c(q)$ is defined even when the Dirichlet value at $q$
is zero. In the uniformizer convention of Theorem~\ref{th:killdet},
$\omega_q(q)=c(q)$. Indeed the local unit characters are
$(\psi_l^{\rm u})^{-1}$, and the product of the idele class
character on the positive rational number $q$ is one. The
infinite component on that number is trivial. Consequently
the ramification index and residue degree in the cyclic field
cut out by $\psi$ are $e_q$ and
$f_q=\operatorname{ord}(c(q)^{e_q})$, by the reciprocity
calculation in Theorem~\ref{th:killdet}.

\begin{thm}\label{th:c13}
Suppose $\delta^j$ has a reflected product for $j=1,m$ and
for the additional exponents given at each $q\mid M$ by
\[
              e_q,\qquad e_q/l\quad(l\text{ prime},\ l\mid e_q).
\]
Then for every $q$,
\[
 \delta(j_q(K_q))=\mu_{e_q},\qquad
 \delta(j_q(\Phi_q))^{e_q}=c(q)^{e_q},
\]
where $\mu_e$ is the group of $e$th roots of unity.
The subgroup of $W_q\times\mathrm{SU}(2)$ mapping into
$\ker\delta$ has degree image $f_q\Z$. At a full-conductor
prime $p$ its elements of degree $f_pr$ have trace $y_{p,r}$
under $R\circ j_p$ for every $r\ge1$.
\end{thm}
\begin{proof}
Outside finitely many primes the automorphic inverse roots
have product $\psi(q)$ of modulus one. They are both of
modulus one since the auxiliary factors have roots of modulus
at most one. Lemma~\ref{lem:c12_unit} therefore gives a
two-dimensional fixed space, and $\delta(j_q(\Phi_q))=\psi(q)$
there. Thus the product for $\delta^j$ agrees cofinitely
with that of the primitive Dirichlet character inducing $\psi^j$.

Lemma~\ref{lem:r3_dirichlet} applies also for arbitrary conductor
$D$. The only change needed in its proof concerns the Fourier
sum at a nonunit $a$. Choose a prime $l\mid(a,D)$.
Primitivity gives a unit $u$ modulo $D$ congruent to one
modulo $D/l$ on which the character is nontrivial, since the
reduction map on units is surjective by the Chinese remainder
theorem. Multiplication by $u$ fixes $a$ modulo $D$ and
multiplies the Fourier sum by a nontrivial scalar, proving
vanishing. The remaining Gaussian and Mellin calculations
are unchanged.

Divide the two completions. The finite difference has only
finitely many primes and all nonzero inverse roots have
modulus one. The vertical argument of Theorem~\ref{th:c11}
therefore equates the local factors everywhere. For the primitive
character inducing $\psi^j$ the local factor is $1$ if
$e_q\nmid j$, and otherwise is $(1-c(q)^jX)^{-1}$, since
precisely in the latter case the $q$-component disappears
from the conductor. In particular $j=e_q$ gives containment
of the inertia image in $\mu_{e_q}$ and the stated equality
of powers. Every proper subgroup would have order dividing
$e_q/l$ for some prime $l\mid e_q$, contradicting the factor
at that exponent. For $e_q=1$ the first test alone suffices.

In degree $d$ the determinant values are exactly the coset
$\delta(j_q(\Phi_q))^d\mu_{e_q}$. It contains one precisely
when $c(q)^{de_q}=1$. Finally at full conductor the fixed
line of Theorem~\ref{th:c12} is preserved by the local group
by normality of $K_p$. On it the action is $b_p^d$, and for
determinant one the other eigenvalue is $b_p^{-d}$. Taking
$d=f_pr$ gives the formula.
\end{proof}

\begin{lem}\label{lem:c13_twist}
Let $\nu$ be a unitary character on the same group whose
factors agree cofinitely with those of the trivial character.
A reflected product for $\nu$ forces $\nu\circ j_q=1$ for every
$q$. If, whenever $\nu\ne1$, the product itself is holomorphic
at $s=1$, then $\nu=1$ on $G$.
\end{lem}
\begin{proof}
Comparison with the completed zeta function by the preceding
vertical argument gives the factor $(1-X)^{-1}$ everywhere.
Thus $\nu$ kills both the local kernel and a degree-one lift.
The product is $\zeta(s)$, with a pole at one by
Lemma~\ref{lem:r3_dirichlet} and its proof.
\end{proof}

A sufficient condition for the holomorphy clause is that
the completed product be entire with multiplier
\[
   [s(s-1)]^{\dim \nu^G}Q^s
   \prod_j\GR(s+\mu_j),\qquad \Re\mu_j\ge0 .
\]
For a nontrivial character the exponent is zero, and at one the
remaining factors are finite and nonzero by the reciprocal gamma
product. In particular only the pole-removal exponent matters
here, with no condition on the location of zeros.

Apply the lemma first to $\nu=\delta^m$. With the holomorphy
condition this gives $\delta^m=1$ globally. The order of $\delta$
is then exactly $m$. Indeed, for every unit class modulo $M$ choose a
positive representative avoiding the finitely many exceptional
primes by prescribing residue one at those not dividing $M$.
Factoring this representative shows that the good values
$\psi(q)$ generate $\mu_m$.

It follows in this case that the quotient $G/\ker\delta$
is identified by $\delta$ with $\mu_m$. The faithful character
induced by $\psi$ identifies the Galois group of the cyclic field
in Theorem~\ref{th:killdet} with the same group. These two
identifications match the specified good degree-one elements
with their Frobenius classes in the convention giving value
$\psi(q)$. They also match the inertia subgroups, by their
orders, and the degree-one cosets modulo inertia, by equality
of the $e_q$th powers. Thus the length indices and the
determinant-one power traces needed at full conductor require
no choice of a pointwise identification of the two inertia maps.

The power tests alone do not distinguish different faithful
characters of the same cyclic inertia quotient. For example
on $\Z\times\mu_3$ the characters $(d,z)\mapsto z$ and
$(d,z)\mapsto z^{-1}$ have identical factors for every power
when degree is projection onto $\Z$. If a character $\omega$
on $G$ realizing the prescribed local characters is available,
use instead $\nu=\delta\omega^{-1}$ in
Lemma~\ref{lem:c13_twist}. The cofinite agreement follows from
the determinant calculation. A reflected product for this one
twist identifies the characters on every local image, and the
holomorphy condition identifies them on $G$. Existence of the
reference character and these analytic hypotheses on the common
group are additional assumptions.

\subsection{Restriction and extension by zero at a level prime}
\label{sec:c14}
\sectionopening{In this subsection, we compare the determinant
kernel with the ambient group. Proposition~\ref{prop:c14}
computes the local averages and tests descent of the trace.
Theorem~\ref{th:c14} gives a corresponding obstruction on split
prime samples under explicit hypotheses on pole orders.}

Keep the hypotheses of Theorem~\ref{th:c13} and assume
$\delta(G)=\mu_m$. Fix a prime $p$ of full character conductor,
put $H=\ker\delta$, $I=j_p(K_p)$, $\theta=j_p(\Phi_p)$
and write $e=e_p>1$, $f=f_p$. By Theorems~\ref{th:c12}
and~\ref{th:c13}, in a basis adapted to the fixed line,
\[
 R(i)=\operatorname{diag}(1,\delta(i)),\qquad
 R(\theta)=\operatorname{diag}(b_p,\delta(\theta)b_p^{-1})
                  \quad(i\in I),\qquad \delta(I)=\mu_e .
\]
Consider the function
\[
   F(x)=\mathbf1_H(x)\tr R(x)
       =\frac1m\sum_{j=0}^{m-1}\tr\big((R\otimes\delta^j)(x)\big).
\]
The identity follows by summing a geometric progression. Thus
$F$ is central and real, since on $H$ the two unitary eigenvalues
are reciprocal. At all sufficiently large primes its values at
the chosen degree-one lifts are the $c_q$ of
Subsection~\ref{sec:c6_split}.

\begin{prop}\label{prop:c14}
For $\zeta\in\mu_e$ choose $i_\zeta\in I$ with
$\delta(i_\zeta)=\zeta$. Then
\[
 \frac1e\sum_{\zeta\in\mu_e} F(i_\zeta\theta^k)=
 \begin{cases}
 e^{-1}y_{p,k/f},& f\mid k,\\
 0,& f\nmid k
 \end{cases}
 \qquad(k\ge1).
\]
The kernel of right translation on the span of the two-sided
translates of $F$ in $G$ is $\ker R$. In particular $F$ cannot
factor through a quotient of $G$ killing $I$. On $H$, the trace
does factor through a quotient killing $I\cap H$.
If $R$ is irreducible on $G$, no function factoring through a
group quotient of $G$ killing $I$ can even agree with $\tr R$
on $H$.
\end{prop}
\begin{proof}
The only possible nonzero summand occurs at
$\zeta=\delta(\theta)^{-k}$, present precisely when $f\mid k$.
At that summand the matrix has eigenvalues $b_p^k,b_p^{-k}$.
This gives the formula, independently of the choices. For
$k=fr$ one can also choose a single $\gamma\in I\theta^f\cap H$
and obtain $F(\gamma^r)=y_{p,r}$ for every $r$.
The average is the normalized sum of the local power traces of
the determinant twists on their inertia-fixed spaces. Indeed
averaging each twisted matrix over $\mu_e$ keeps precisely
the diagonal entries with trivial inertia character.

If right translation by $u$ acts trivially, then $F(u)=F(1)=2$.
Hence $u\in H$ and both unitary eigenvalues are one, giving
$R(u)=1$. Conversely $\ker R$ is normal and contained in $H$,
so every translate is invariant under it. This kernel contains
$I\cap H$ but misses every $i_\zeta$ with $\zeta\ne1$.
For the final assertion suppose the quotient kills $I$.
It kills every commutator $xix^{-1}i^{-1}$ with $i\in I$,
$x\in G$. These commutators lie in $H$, so agreement there
would force each of their traces to be two. Thus $R(i)$
would commute with all $R(x)$. For $\delta(i)\ne1$ its two
distinct eigenlines would be invariant under $G$, a
contradiction.
\end{proof}

The following theorem uses primes only and requires no density
assumption on all conjugacy classes. Let $S$ be a finite
set of rational primes containing the exceptions to the sample
identity above and all primes outside $\mathcal P$. Write
$x_q=j_q(\Phi_q)$ for $q\notin S$. For a finite-dimensional
unitary representation $B$ of $G$ put
\[
 L^S(B,s)=\prod_{q\notin S}\det(1-q^{-s}B(x_q))^{-1}
                         \qquad(\Re s>1).
\]
The pole condition for $B$ means that
$(s-1)^{\dim B^G}L^S(B,s)$ extends holomorphically to a
neighborhood of $s=1$ and is nonzero at $s=1$.

\begin{thm}\label{th:c14}
Suppose $R$ is irreducible on $G$, write $R_j=R\otimes\delta^j$,
and let $P=\sum_l a_l\tr B_l$ be a finite complex combination
of traces of unitary representations trivial on $I$. Assume
the pole condition for $R_j\otimes\overline{R_k}$ and
$R_j\otimes\overline{B_l}$ for all $0\le j,k<m$ and all $l$.
Then
\[
 \liminf_{s\downarrow1}
 \frac{\sum_{q\notin S,\ \psi(q)=1}
            |b_q-P(x_q)|^2q^{-s}}{\log(1/(s-1))}
 \ \ge\ \frac{\#\{0\le j<m:R_j\simeq R\}}m\ \ge\ \frac1m .
\]
\end{thm}
\begin{proof}
For each tested $B$ the prime mean of $\tr B(x_q)$, with
the weights and denominator displayed above but over all
$q\notin S$, tends to $\dim B^G$. Indeed in the Euler logarithm
the higher powers are bounded in absolute sum by
$2\dim B\sum_q q^{-2}$ for real $s>1$. The pole condition
gives the stated leading term of the logarithm, since the
remaining nonvanishing analytic factor has a bounded logarithm
near one. Branches on the real interval differ by a constant.

For $B=R_j\otimes\overline{B_l}$ the invariant dimension is
the dimension of the space of intertwiners $B_l\to R_j$, by
identifying the conjugate space with the dual using unitarity.
A nonzero intertwiner would be onto by irreducibility.
This would make $R_j$ trivial on $I$, impossible because the
two eigenvalues $\zeta^j,\zeta^{j+1}$ differ for $\zeta\ne1$.
Thus the mean of $F\overline P$ vanishes. For the pairs
$R_j,R_k$ the dimension is one if they are isomorphic and
zero otherwise, by the kernel and image argument and subtraction
of an eigenvalue for endomorphisms. Each difference $j-k$
modulo $m$ occurs $m$ times. Expanding $|F|^2$ therefore gives
mean $\#\{j:R_j\simeq R\}/m$. Both $|F|^2$ and $F\overline P$
vanish off the split primes. Expanding the square there and
discarding the nonnegative $|P|^2$ gives the bound.
\end{proof}

Thus taking all determinant twists supplies the desired averaged
number without making the ambient translation representation
unramified. The obstruction concerns quotients killing $I$ on
the ambient group. It leaves open a direct construction over
$H$ with local inertia $I\cap H$, or a comparison allowing
ramification. In particular the average formula alone does
not give Hypothesis~\ref{hyp:c7}.

\subsection{Selecting the determinant-one lifts in a crossing}
\label{sec:c15}
\sectionopening{In this subsection, we restrict a local comparison
to part of a length level. Under explicit assumptions on the
comparison, Lemma~\ref{lem:c15_mass} determines the limiting
mass of each determinant class. Proposition~\ref{prop:c15}
then gives the depth available for translates supported on the
determinant kernel.}

Use the groups and maps of Subsection~\ref{sec:c14}. Assume a
continuous length homomorphism $\lambda:G\to\R$ with compact
levels on a Hausdorff topological group, continuous $R$, and a
closed local subgroup $D=j_p(W_p\times\mathrm{SU}(2))$ on
which length is degree times $L=\log p$. Thus $I=D\cap\ker\lambda$.
Write $I_0=I\cap H$. For $k\in\Z$ put
\[
 D_k=I\theta^k,\qquad
 D_{k,a}=\{u\in D_k:\delta(u)=a\},\qquad
 a\in\delta(\theta)^k\mu_e .
\]
These nonempty compact sets are cosets of $I_0$, and
$D_{k,a}D_{l,b}=D_{k+l,ab}$ by normality in $D$.

Let $\kappa$ be a positive measure supported on $D$, giving
each $D_k$, $k>0$, the same finite mass $M_*>0$, with
$\kappa(D_{k,a})>0$. Assume also
$\kappa(S^{-1})=e^{-kL}\kappa(S)$ for measurable $S\subset D_k$,
$k>0$. We make explicit two local comparison assumptions.
For nonnegative functions $B,C$ on $G$ let
$B\preceq_d C$ mean that the constraints for $C$ imply those
for $B$ after reduction to depth $d>0$. We use only transitivity
at the same depth and the following properties.
\begin{enumerate}
\item For a compact $S\subset D$ not containing the identity
with positive finite mass, and $a>0$, one has
\begin{equation}\label{eq:c15_comp}
 B(z)+a e^{-\lambda(z)}\le C(zu)
 \quad(B(z)>0,\ u\in S)
 \quad\Longrightarrow\quad B\preceq_{a\kappa(S)} C .
\end{equation}
\item For each $D_{k,a}$ with $k>0$, write $U$ for this set.
Take open neighborhoods $O$ shrinking to the identity and
$\epsilon\downarrow0$. For $c>0$ fixed, if
$\epsilon\mathbf1_O\preceq_1 c\mathbf1_{OU}$ for all sufficiently
small $O,\epsilon$, then $1\le c\kappa(U)$.
\end{enumerate}
Only assume the first property for the functions used below,
including indicators multiplied by constants. The second is
a normalization at a shrinking test set. Neither is deduced
from the local representation alone.

\begin{lem}\label{lem:c15_mass}
Put $\beta=\min_a\kappa(D_{1,a})/M_*$. For every $k\ge2$ and
every allowed $a$,
\[
 \frac1{e+p^{1-k}/\beta}\le
 \frac{\kappa(D_{k,a})}{M_*}
 \le 1-\frac{e-1}{e+p^{1-k}/\beta}.
\]
In particular these masses tend to $M_*/e$ uniformly in $a$.
\end{lem}
\begin{proof}
For positive $k,l$ put $S=D_{k,a}$ and $T=D_{l,b}$.
We claim
\[
 \frac1{\kappa(ST)}
       \le \frac1{\kappa(S)}+\frac{p^{-k}}{\kappa(T)} .
\]
Take $c$ strictly larger than the right side and choose
$h>1/\kappa(S)$ with $h+p^{-k}/\kappa(T)<c$. Then
\[
 \epsilon\mathbf1_O\preceq_1 h\mathbf1_{OS}
                         \preceq_1 c\mathbf1_{OST}
\]
for all sufficiently small $O,\epsilon$. Indeed the first
comparison uses \eqref{eq:c15_comp} with $a$ there equal to
$1/\kappa(S)$, and the second uses $1/\kappa(T)$.
On $O$ the exponential tends uniformly to one and on $OS$
to $p^{-k}$. The second assumption and transitivity now give
$1\le c\kappa(ST)$, proving the claim by decreasing $c$.

For a prescribed $D_{k,a}$ choose the heaviest class in degree
$k-1$, of mass at least $M_*/e$, and multiply by the unique
degree-one class giving $a$. The claim proves the lower
bound. Subtract the other $e-1$ lower bounds from the total
to obtain the upper bound.
\end{proof}

\begin{prop}\label{prop:c15}
Take $\gamma\in D_{f,1}$, $r\ge1$, $Y=frL$ and
$A\subset H$ right invariant under $I_0$, with
$\xi<\lambda(z)<\xi+\ell$ on $A$, $0<\ell\le fL$.
Disjoint such sets in this strip have disjoint images in $G/D$.
For $h>h'>0$,
\[
 h'\mathbf1_{A\gamma^r}\preceq_{d_r} h\mathbf1_A,\qquad
 d_r=(h-h')\exp(\xi)\,\kappa(D_{fr,1}).
\]
The ratio $d_r/((h-h')\exp(\xi)M_*)$ tends to $1/e$.
\end{prop}
\begin{proof}
Two points in $H$ in the same right $D$-orbit differ by an
element of $D\cap H$. Its length is in $fL\Z$ by
Theorem~\ref{th:c13}, hence zero within the strip. The points
therefore differ by $I_0$. For the comparison use
$S=D_{fr,1}^{-1}$, so $(A\gamma^r)S=A$. In
\eqref{eq:c15_comp} take $a=(h-h')\exp(\xi+Y)$.
On $A\gamma^r$ we have $\lambda(z)>\xi+Y$, and the inversion
rule gives exactly the stated depth. Apply
Lemma~\ref{lem:c15_mass} for the limit.
\end{proof}

In particular, sets defined within $H$ by the length and the
matrix $R(z)$ satisfy the required invariance since $R(I_0)=1$.
Suppose the ambient strip measure is invariant under translations
of length zero, the length strip has mass $\ell$ and
$\delta(\ker\lambda)=\mu_m$. Its part in $H$ has mass $\ell/m$
by translating between the $m$ cosets. Heights $mh,mh'$ restore
the original masses. If $M_*=L d$ for a local weight $d$, the
limiting depth with these heights divided by
$(h-h')\exp(\xi) fL d$ is $m/(ef)$, the number of places above
$p$ in the cyclic field. This concerns depth only. Rescaling
the height also changes the small-height requirements in the
insertion estimates.

For varying local data the constant $\beta$ need not be uniform.
Nevertheless if the data are indexed by a probability space
and $\beta$ is measurable and positive almost everywhere,
the bound $\kappa(D_{fr,1})\ge M_*/(2e)$ holds outside a
set of probability tending to zero. Indeed for $fr\ge2$ it
suffices to exclude $\{\beta<p^{1-fr}/e\}$, by continuity of
probability from above. This still leaves the comparison
assumptions themselves, independence of the reduced constraints
for disjoint orbit sets, and the passage to the two insertion
inequalities of Hypothesis~\ref{hyp:c7} to be proved.

\subsection{Independence after reduction and comparison of flags}
\label{sec:c16}
\sectionopening{In this subsection, we use a local length formula
to test independence for successive unions of cells. We then
prove the intersection estimate for a translated flag with
explicit errors for dependent constraints and reduction of sums
(Theorem~\ref{th:c16}).}

Take a finite partition of $A$ in Proposition~\ref{prop:c15}
into right $I_0$-invariant cells $A_1,\ldots,A_n$.
Their translates $B_i=A_i\gamma^r$ are also right
$I_0$-invariant since $\gamma$ normalizes $I_0$. In particular
$B_i$ and $B_{<i}=\bigcup_{j<i}B_j$ have disjoint images
in $G/D$.

Use subspaces of a finite-dimensional vector space, with
normalized dimension $\rho$ and codimension $c=1-\rho$.
The arguments also work for submodules of a finite-length
module with length divided by total length. In either case
\[
 c(X\cap Y)=c(X)+c(Y)-c(X+Y)
\]
by the exact sequence with middle term $X\oplus Y$ and
last map $(x,y)\mapsto x+y$. Write $\bar X$ for reduction
to a second such lattice. Assume that it preserves inclusions
and normalized ranks. It need not preserve sums or intersections.

Let $K_i,K'_i$ denote the kernels of the constraints on $A_i,B_i$
at their respective heights. For $J\subseteq\{1,\ldots,n\}$
write $K_J=\bigcap_{i\in J}K_i$ and similarly for $K'_J$.
Assume
\[
 c(K_J)=\sum_{i\in J}a_i,\qquad
 c(K'_J)=\sum_{i\in J}b_i,\qquad
 b_i=(1-\epsilon)a_i,\quad 0\le\epsilon<1,\qquad
 a=\sum_i a_i>0 .
\]
Write $K,K'$ for the full intersections and $b=\sum_i b_i$.
The following is a sufficient local length hypothesis. For
each $i>1$ assume a nonnegative integrable function $T_i$ on
$[0,\infty)$ right continuous at zero, a constant $w>0$,
a positive measure $\mu$ on $G$ and nonnegative functions
$P_i,Q_i$ vanishing outside $B_{<i},B_i$, respectively, such that
\begin{align}
 w c(\overline{K'_{<i}}+\overline{K'_i})&\le T_i(0),
 \label{eq:c16_zero}\\
 \int_0^\infty T_i(t)\,dt
 &=\int_D\int_G e^{\lambda(x)}P_i(x)Q_i(xu)
                         \,d\mu(x)\,d\kappa(u).
 \label{eq:c16_length}
\end{align}
Here $K'_{<i}$ is the kernel on the preceding union. The bar
on this kernel means reduction \emph{after} intersection.

\begin{lem}\label{lem:c16_ind}
Under \eqref{eq:c16_zero}--\eqref{eq:c16_length},
\[
  \Delta=b-c\left(\bigcap_i\overline{K'_i}\right)=0 .
\]
More generally, without those assumptions,
\[
 0\le\Delta\le\sum_{i>1}
                 c(\overline{K'_{<i}}+\overline{K'_i}).
\]
\end{lem}
\begin{proof}
Successive application of the codimension identity expresses
$\Delta$ as the sum of
$c((\bigcap_{j<i}\overline{K'_j})+\overline{K'_i})$ for $i>1$.
Monotonicity gives the bound since
$\overline{K'_{<i}}\subseteq\bigcap_{j<i}\overline{K'_j}$.
Disjointness in $G/D$ makes each integrand in
\eqref{eq:c16_length} zero. A positive value at zero would
give a positive integral by right continuity. Thus every term
in the upper bound vanishes.
\end{proof}

\begin{thm}\label{th:c16}
Suppose $\overline{K_i}\subseteq\overline{K'_i}$ for every $i$.
At a fixed threshold of a flag take subspaces $N_i$ and put
\[
 Y=\bigcap_i(N_i+K_i),\qquad Y'=\bigcap_i(N_i+K'_i).
\]
For subspaces $X,U$ put
\[
 d(X,U)=\rho(\overline{X+U})-\rho(\bar X+\bar U)\ge0.
\]
Then for any $V$, the normalized intersection ranks
\[
 r=\frac{\rho((V+K)\cap Y)-\rho(K)}a,\qquad
 r'=\frac{\rho(\overline{V+K'}\cap\overline{Y'})-\rho(K')}b
\]
satisfy
\begin{equation}\label{eq:c16_bound}
 r-r'\le\epsilon(1-r')+
 \frac{d(V,K)+\sum_i d(N_i,K_i)+2\Delta}{a}.
\end{equation}
When $\bar K\subseteq\overline{K'}$ is given separately,
$2\Delta$ can be replaced by $\Delta$.
If $\Delta=0$ and all $d(N_i,K_i)=0$, then
$\bar K\subseteq\overline{K'}$, $\bar Y\subseteq\overline{Y'}$
and only $d(V,K)$ remains in the numerator.
\end{thm}
\begin{proof}
For any $X\subseteq X^+$ the dimension loss of replacing
$X^+$ by $X$ in an intersection is at most
$\rho(X^+)-\rho(X)$, by injecting the difference quotient
into $X^+/X$. For several replacements we sum these bounds.

For any $L_i\supseteq\overline{K'_i}$,
$\sum_i c(L_i)-c(\bigcap_i L_i)\le\Delta$ by the same
successive sum formula as in Lemma~\ref{lem:c16_ind}.
Take $L_i=\overline{N_i+K'_i}$. Since reduction preserves rank,
\[
 0\le \rho\Big(\bigcap_i L_i\Big)-\rho(\overline{Y'})
     =c(Y')-c\Big(\bigcap_i L_i\Big)\le\Delta .
\]
Also $\bar Y\subseteq\bigcap_i\overline{N_i+K_i}$.
Replacing the latter subspaces by $\overline{N_i}+\overline{K_i}$
reduces the rank by at most $\sum_i d(N_i,K_i)$, and each replacement lies
in $L_i$. Intersecting further with $\overline{Y'}$ therefore
reduces the rank by at most $\Delta$ more.

Likewise $\bar K\subseteq\bigcap_i\overline{K'_i}$, which
contains $\overline{K'}$ with rank difference $\Delta$.
Replacing $\overline{V+K}$ first by $\bar V+\bar K$ and
then intersecting with $\overline{V+K'}$ reduces the rank by at most
$d(V,K)+\Delta$, since adding $\bar V$ cannot increase
the rank difference for nested spaces. If
$\bar K\subseteq\overline{K'}$, this last intersection changes
nothing. Apply both estimates
to $\overline{(V+K)\cap Y}$, using preservation of rank.
We obtain
\[
  1-a+ar\le1-b+br'+d(V,K)+\sum_i d(N_i,K_i)+2\Delta .
\]
Substitution of $b=(1-\epsilon)a$ proves
\eqref{eq:c16_bound}. Vanishing rank differences give the asserted inclusions
by equality of ranks for nested spaces.
\end{proof}

In particular the proof uses no independence of the reduced
source kernels. The term $d(N_i,K_i)$ vanishes if the
intersection of $N_i$ with $K_i$ has the same rank before and
after reducing the two spaces separately, by the dimension
identity. If the constraints in Proposition~\ref{prop:c15}
are represented by these kernels, its comparison supplies
the individual inclusions at a common depth. Applying
Theorem~\ref{th:c16} at each threshold then compares the
flags. For application one must still establish
\eqref{eq:c16_zero}--\eqref{eq:c16_length} for the chosen
functions, control the reduction of the sums and bound
$d(V,K)$ for the varying subspaces of the insertion argument.
Disjointness of the orbits alone provides no such rank law.

\begin{cor}\label{cor:c16_poly}
Let $\mathcal O$ be a discrete valuation ring with uniformizer
$\varpi$ and fraction field $E$. In $E[X]_{<d}^s$ impose at
cell $i$ divisibility of all components by a monic polynomial
$P_i\in\mathcal O[X]$ for $K_i$ and by $Q_i$ of the same kind
for $K'_i$. Suppose the $P_i$ are pairwise coprime over $E$,
$\sum_i\deg P_i\le d$ is positive, and
$\deg Q_i=(1-\epsilon)\deg P_i$. Assume the $Q_i$ are pairwise
coprime modulo $\varpi$ and $Q_i$ divides $P_i$ modulo
$\varpi^t$ for an integer $t\ge1$. Take $N_i$ to consist of
polynomials with coefficients in any fixed subspace of $E^s$
depending on $i$. Reducing saturated lattices modulo $\varpi^t$,
we have
\[
                    r-r'\le\epsilon(1-r')+d(V,K)/a .
\]
\end{cor}
\begin{proof}
The lattice of a subspace is its intersection with
$\mathcal O[X]_{<d}^s$. It has full rank in that subspace by
clearing denominators and is a direct summand. Indeed for a
nonzero subspace scale one nonzero vector to have a unit
coordinate and all coordinates integral. Split off its span
by that coordinate and induct on the remaining coordinates.
Thus reduction preserves normalized ranks.

Monic division shows that the reduced kernels are exactly the
multiples of the corresponding reduced polynomials with the
degree cutoff. This proves the individual inclusions.
Coprimality of the $Q_i$ modulo $\varpi$ implies coprimality
over $E$: a Bezout identity modulo $\varpi$ makes multiplication
by one polynomial invertible modulo the other over $\mathcal O$,
since the matrix in the monomial basis has unit determinant.
The same holds modulo $\varpi^t$. Over $E$ each intersection
therefore imposes divisibility by the product in its family,
and its normalized codimension is the sum of degrees divided
by $d$. Over $\mathcal O/\varpi^t$ this product rule still
holds for the $Q_i$, since comaximal ideals intersect in their
product. Monic division again gives $\Delta=0$.
For each $N_i$ separately an integral change of basis of
$\mathcal O^s$ makes its coefficient space coordinate by the
splitting argument. Divisibility of all components is unchanged.
In those coordinates $N_i+K_i$ imposes divisibility only
on the complementary components, so reduction commutes with
this sum. Apply Theorem~\ref{th:c16}.
\end{proof}

For products of linear factors the coprimality assumption
on the target allows arbitrary coincidences of residues within
each cell. It excludes collisions between different cells.
The corollary does not assert that the arithmetic orbit
partition admits such a realization.

\subsection{Reduction along a flag by finitely many tests}
\label{sec:c17}
\sectionopening{In this subsection, we estimate the varying term of
Theorem~\ref{th:c16}. A finite grid gives a simultaneous bound.
For an integrated comparison one can instead average the errors of
the tests. We specify the hypothesis needed for a restricted strip.}

Continue with normalized ranks as above. Write
\[
 E(X,U)=\rho(X+U)-\rho(U),\qquad
 D(X,U)=E(X,U)+E(U,X).
\]
Thus $E(X,U)=\rho(X)-\rho(X\cap U)$, and
$E(X,U)-E(\bar X,\bar U)=d(X,U)$. We use
\[
 E(X,U)\le E(X,Y)+E(Y,U),\qquad
 E(X,U\cap Y)\le E(X,U)+E(X,Y).
\]
For the first inequality enlarge $X+U$ by $Y$ and observe that
adding $X$ to $Y+U$ increases the rank by at most $E(X,Y)$. For the second,
map $X$ into the direct sum of the quotients by $U$ and $Y$.
Intersecting both arguments with a common subspace can only
decrease $E$, by the injection of the corresponding quotients.

Fix $w,x,y>0$, $0<\theta\le1$, $B=(1+\theta)x\le w$.
Let $K,C,T$ have codimensions $a,x/w-a,B/w$, respectively,
where $a>0$ and $c(K\cap C)=x/w$. Think of $C$ as imposing
the complementary constraints and $T$ as imposing a prime multiple.
For $-w<t\le0$ assume
\begin{equation}\label{eq:c17_share}
 E(V_t,K)=aF(t),\qquad E(V_t,C)\le(x/w-a)F(t)
\end{equation}
with $F:\mathbb R\to[0,1]$ nonincreasing.
Put $I_k=\{t\in(-w,0]:ky<w+t\le(k+1)y\}$,
$0\le k<\lceil w/y\rceil$. Assume fixed spaces $X_k,Z_k$ with
\begin{equation}\label{eq:c17_grid}
 D(X_k,Z_k)\le\eta,\qquad
 Z_k\subseteq V_t,\qquad w E(Z_k,T)\ge B F(t+y+B)
 \quad(t\in I_k).
\end{equation}

\begin{lem}\label{lem:c17_grid}
Here is a sufficient two-prime rank formula for
\eqref{eq:c17_grid}. Let $P,S$ satisfy $D(P,S)\le\eta$.
For $u=(k+1)y$ let $Q_u$ be an auxiliary constraint and
$T_0$ the whole space, $T_B=T$. Suppose
$P\cap Q_u\subseteq V_t$ for $w+t\le u$ in the indicated
threshold range. Suppose also that for $b=0,B$ and
$u+b\le w+s$,
\[
 w\rho(V_s\cap P\cap Q_u\cap T_b)=H(s)+(w+s-u-b)F(s)
\]
with the same $H$ and with $V_s$ defined also at the shifted
thresholds. Then one can take $Z_k=P\cap Q_u$, $X_k=S\cap Q_u$.
\end{lem}
\begin{proof}
Intersection contracts $D$. For $s=t+y+B$ one has
$u+B\le w+s$. Subtraction gives $w E(V_s\cap Z_k,T)=BF(s)$,
which suffices by monotonicity in the first argument.
\end{proof}

\begin{thm}\label{th:c17}
Under \eqref{eq:c17_share} and \eqref{eq:c17_grid}, put
$J=\bar K\cap\bar C$ and $\delta=d(K,C)+E(\bar T,J)$.
For every reduction and every $t\in I_k$,
\begin{align}
 w d(V_t,K)
 &\le x\{F(t)-F(t+y+B)\}+\theta x\{1-F(t+y+B)\}
 \notag\\
 &\hspace{14mm}+w\{\eta+d(X_k,T)+\delta\}.
 \label{eq:c17_bound}
\end{align}
Suppose reductions vary over a probability space, all quantities
integrated below are measurable, and $\mathbb E d(X_k,T)\le R/L$
for every $k$, with $L>0$. If $\eta=\theta x/w$ and $\delta=0$
almost surely, outside a single set of probability at most
$\lceil w/y\rceil R/(L\eta)$ one has simultaneously
\[
 w d(V_t,K)\le x\{F(t)-F(t+y+B)+3\theta\}
 \qquad(-w<t\le0).
\]
Without the latter two restrictions,
\begin{equation}\label{eq:c17_avg}
 \mathbb E\frac1w\int_{-w}^0\frac{d(V_t,K)}a\,dt
 \le\frac{x}{wa}\left(\frac{y+B}w+\theta\right)
       +\frac{\eta+R/L+\mathbb E\delta}{a}.
\end{equation}
\end{thm}
\begin{proof}
The rank identity gives $c(J)=x/w-d(K,C)$ and hence
$E(J,\bar T)=c(\bar T)-c(J)+E(\bar T,J)=\theta x/w+\delta$.
By the two inequalities for $E$,
\[
 E(\bar V_t,\bar T)
 \le E(\bar V_t,\bar K)+E(\bar V_t,\bar C)+E(J,\bar T)
 \le (x/w)F(t)-d(V_t,K)+\theta x/w+\delta .
\]
In the other direction,
\begin{align*}
 (B/w)F(t+y+B)&\le E(Z_k,X_k)+E(X_k,T)\\
 &\le E(Z_k,X_k)+d(X_k,T)+E(\bar X_k,\bar V_t)
                                    +E(\bar V_t,\bar T).
\end{align*}
Here $E(\bar X_k,\bar V_t)\le E(X_k,V_t)\le E(X_k,Z_k)$.
The two directed errors therefore sum to at most $\eta$ together.
Combining gives \eqref{eq:c17_bound}. Exclude the union of
the events $d(X_k,T)>\eta$, each of probability at most
$R/(L\eta)$ by integration on that event. For the average,
the errors have weights $|I_k|/w$ summing to one.
The integral of $F(t)-F(t+y+B)$ is at most $y+B$ by translation
and $0\le F\le1$. This proves \eqref{eq:c17_avg}.
\end{proof}

For instance, under the last case of Theorem~\ref{th:c16}
at every threshold, the expected average of $(r-r')_+$ is
at most $\epsilon$ plus the right side of \eqref{eq:c17_avg},
since $0\le r'\le1$. This use of the estimate needs no union
bound over the grid.

\begin{lem}\label{lem:c17_det}
For rational subspaces $X,U$ of $\mathbb Q^n$ choose integral
bases over $\mathbb Q$ and let $H_X,H_U$ denote the products
of their Euclidean lengths. For saturated reduction modulo $p^j$,
$j\ge1$, one has
\[
             nj\log p\,d(X,U)\le\log(H_XH_U).
\]
\end{lem}
\begin{proof}
Select a maximal independent family of columns from the two
bases and a nonzero square minor $m$ of their full column rank
$q$ (use $m=1$ for $q=0$). Orthogonalizing the projected
columns gives $|m|\le H_XH_U$, since unused columns have
length at least one. Over the localization at $p$, move an
entry of smallest valuation to the upper left and clear its
row and column by integral operations. Repeating on the
remaining square gives diagonal valuations $e_i$ summing
to $v_p(m)$. Modulo $p^j$ the projected image has length
$\sum_i(j-e_i)_+\ge jq-v_p(m)$. It is contained in the
projection of $\bar X+\bar U$. The saturated lattice of $X+U$
is a direct summand of rank $q$ by the same elimination
(saturation removes all powers of $p$), so its reduction has
length $jq$. Divide the difference by $nj$ and use
$v_p(m)\log p\le\log|m|$.
\end{proof}

\paragraph{The height required in the comparison.}
For a strip of height $h$ and width $\log p$ take $x=h\log p$,
$y=x$. If the selected part has width $\ell$ and occupies
a fraction $\alpha$ of the fibres with uniform mass, then
$wa=\alpha h\ell$. Thus $x/(wa)=\log p/(\alpha\ell)$.
A depth parameter $L=\theta x e^\xi$ at left endpoint $\xi$
requires a bound $\mathbb E d(X_k,T)\le R/(\theta x e^\xi)$
in this normalization. The determinant estimate supplies such
a bound in the rational model if $j\log p\ge L$ and
$\log(H_{X_k}H_T)\le nR$. For the arithmetic application one
must justify the bound in the actual model, as well as
the two-prime ranks and shares. Even an inclusion
$\bar T\subseteq\overline{K\cap C}$ removes only the second
term of $\delta$. If the complementary constraints have
coinciding reductions, $d(K,C)$ can persist. Separation
within the selected part alone does not control it. Replacing
$x$ by $\alpha h\log p$ to cancel the factor $1/\alpha$
would require a new prime-multiple comparison at that smaller mass.

\subsection{The complementary constraints at a ramified prime}
\label{sec:c18}
\sectionopening{In this subsection, we bound the loss in
Theorem~\ref{th:c17} from below under a comparison at length
zero. We then give a change of the selected set which removes
that loss under the length hypothesis of Lemma~\ref{lem:c16_ind}.
The change preserves the prescribed translation on the selected
cells but changes their interaction with other marks.}

Use the notation of Subsection~\ref{sec:c15}. In a strip
$U=\{\xi<\lambda<\xi+L\}$, $L=\log p$, let $A\subset H\cap U$
be measurable, right $I_0$-invariant and of positive measure.
Assume right $I$-invariance of the measure $\mu$, $\mu(U)=L$,
and $hL<w$. Write $K(B,b)$ for the kernel of $b\mathbf1_B$,
with codimension $b\mu(B)/w$ for $B\subset U$ and $0\le b\le h$.
Assume monotonicity (larger functions give smaller kernels)
and intersection for unions at the same height. At depth $d>0$
assume reduction preserves inclusions and rank, and realizes
$\preceq_d$ by reverse inclusion of reduced kernels.

\begin{prop}\label{prop:c18}
Take $K=K(A,h)$, $C=K(U\setminus A,h)$ and $a=c(K)$.
Suppose there is a compact $S\subset I\setminus I_0$ with
$0<\kappa(S)<\infty$ and \eqref{eq:c15_comp} holds for this
$S$ and the functions below. Then at depth $d$,
\[
 \frac{d(K,C)}a\ \ge\
 \left(1-\frac{d}{h e^\xi\kappa(S)}\right)_+ .
\]
In particular at $d=\theta hL e^\xi d_0$ with $d_0>0$ fixed,
the left side tends to one as $\theta\downarrow0$.
\end{prop}
\begin{proof}
We have $c(K\cap C)=c(K)+c(C)$, hence $K+C$ is the whole
space and $d(K,C)=c(\bar K+\bar C)\le a$. It suffices to treat
$b=h-d e^{-\xi}/\kappa(S)>0$. For $z\in A$ and $u\in S$,
$zu\in U\setminus A$ since $\delta(u)\ne1$, and
$b+(d/\kappa(S))e^{-\lambda(z)}\le h$. Thus
$b\mathbf1_A\preceq_d h\mathbf1_{U\setminus A}$.
Both $\bar C$ and $\bar K$ lie in $\overline{K(A,b)}$,
of codimension $ba/h$. This proves the estimate.
\end{proof}

One can avoid a mass assumption at length zero if comparisons
through an auxiliary strip are available. Choose distinct
determinants $u,v$ in $\delta(\theta)\mu_e$, put $P=D_{1,u}$,
$Q=D_{1,v}$ and suppose \eqref{eq:c15_comp} applies to both
steps below, with transitivity at depth $d$. Then
\[
 \frac{d(K,C)}a\ge
 \left(1-\frac{d e^{-\xi}}h
             \left(\frac1{\kappa(P)}+\frac1{\kappa(Q)}\right)\right)_+ .
\]
Indeed take $b$ equal to $h$ times the expression in parentheses
when positive and $b'=b+d e^{-\xi}/\kappa(P)$. We have
\[
 b\mathbf1_A\preceq_d b'\mathbf1_{AP}
              \preceq_d h\mathbf1_{U\setminus A}.
\]
For the first step use $P$ and parameter $d/\kappa(P)$.
For the second use $Q^{-1}$ and parameter $pd/\kappa(Q)$,
since on $AP$ the length exceeds $\xi+L$ and
$APQ^{-1}\subset U\setminus A$ by its determinant $uv^{-1}$.
Here $\kappa(Q^{-1})=\kappa(Q)/p$. The same codimension
argument proves the claim.

The lower bound concerns a term in an upper estimate. It does
not give a lower bound on $d(V_t,K)$.

\begin{thm}\label{th:c18}
Put $A^*=AI$, $K^*=K(A^*,h/e)$ and
$C^*=K(U\setminus A^*,h/e)$. Assume
\eqref{eq:c16_zero}--\eqref{eq:c16_length} for this pair
as successive constraints, with functions supported in the
indicated sets. Then
\[
 c(K^*)=a,\qquad d(K^*,C^*)=0,\qquad
 w c(K^*\cap C^*)=hL/e .
\]
There is a well-defined map $\pi:HI\to H/I_0$ given by
$\pi(zi)=zI_0$ for $z\in H$, $i\in I$, where $H/I_0$ denotes
a space of right orbits. It intertwines right translation by
$\gamma^r$ on both spaces for $\gamma\in D_{f,1}$. For each
right $I_0$-invariant $A_i\subseteq A$ and $0<h'<h$, assuming
\eqref{eq:c15_comp} for the displayed comparison, one has
\[
 \frac{h'}e\mathbf1_{(A_iI)\gamma^r}
    \preceq_{(h-h')e^\xi M_*/e}
 \frac he\mathbf1_{A_iI}.
\]
\end{thm}
\begin{proof}
If $zi=z'i'$ then $z^{-1}z'=i(i')^{-1}\in I_0$.
Thus $\pi$ is well defined and $A^*$ is the disjoint union
of the $e$ translates $Ai_\zeta$ from Subsection~\ref{sec:c14}.
Consequently $\mu(A^*)=e\mu(A)$, giving both codimension
formulas. Two points of $U$ on the same right $D$-orbit
differ by an element of $I$, since their length difference
is a multiple of $L$ of absolute value less than $L$.
Hence $A^*$ and its complement in $U$ have disjoint images
in $G/D$. The proof of Lemma~\ref{lem:c16_ind} gives
$c(\overline{K^*}+\overline{C^*})=0$, proving the assertion
about reduction.

Since $\gamma$ normalizes $I$ and $I_0$ and belongs to $H$,
$zi\gamma^r=z\gamma^r(\gamma^{-r}i\gamma^r)$ proves the
intertwining. Put $Y=frL$. Multiplication by $D_{fr}^{-1}$
takes $(A_iI)\gamma^r$ onto $A_iI$. On the translated set
the length exceeds $\xi+Y$. Apply \eqref{eq:c15_comp} with
parameter $(h-h')e^{\xi+Y}/e$ and use
$\kappa(D_{fr}^{-1})=e^{-Y}M_*$.
\end{proof}

Thus the full strip for Theorem~\ref{th:c17} now has height
$h/e$ and mass $hL/e$. An auxiliary multiple at this mass
scale still needs its inclusion at the chosen depth.
A mark $M$ on $A$ constant on right $I_0$-orbits extends
to $M^*(zi)=M(z)$ on $A^*$. In particular the matrix mark
$R(z)$ has this property. For any bounded measurable scalar
test $g$ and bounded scalar mark with measurable extension,
\[
 \frac he\int_{A^*} M^*(x)g(x)\,d\mu(x)
 =h\int_A M(z)\left(\frac1e\sum_{\zeta\in\mu_e}
                                  g(zi_\zeta)\right)d\mu(z)
\]
by the disjoint decomposition. With $g=\mathbf1_H$ the
average is $1/e$, whereas a right $I$-invariant test is
unchanged. Therefore preservation of the target translation
does not by itself justify the other pairings in
Hypothesis~\ref{hyp:c7}.

\subsection{Other prime shifts after adjoining inertia translates}
\label{sec:c19}
\sectionopening{In this subsection, we compute the scalar in
\eqref{eq:crossprod} for the extension of the matrix mark in
Theorem~\ref{th:c18}. We compare the extra determinant classes
with the weighted exception allowance of Hypothesis~\ref{hyp:c7}.}

Retain the basis of Subsection~\ref{sec:c14}. For $x\in HI$
write $\widehat R(x)=R(z)$ if $x=zi$ with $z\in H$, $i\in I$.
This is well defined since $R(I_0)=1$. For $a\in\mu_e$ write
$D(a)=\operatorname{diag}(1,a)$. Then
$\widehat R(x)=R(x)D(\delta(x))^{-1}\in\mathrm{SU}(2)$.

\begin{prop}\label{prop:c19}
For $x\in HI$, $g\in G$, a second mark at $xg$ is possible
only if $d=\delta(g)\in\mu_e$. In this case the scalar for
the two matrix marks is independent of $x$ and equals
\begin{equation}\label{eq:c19}
 \tr(\widehat R(x)^{-1}\widehat R(xg))
 =\tr(R(g)D(d)^{-1})=2\Re R(g)_{11}.
\end{equation}
It equals $\tr R(g)$ when $d=1$. For $d\ne1$ it is not
determined in general by $d$ and $\tr R(g)$.
\end{prop}
\begin{proof}
We have $HI=\delta^{-1}(\mu_e)$. With $a=\delta(x)$ the
relative matrix is $D(a)R(g)D(ad)^{-1}$, conjugate to
$R(g)D(d)^{-1}$ by $D(a)$. The latter has determinant one
and is unitary, so its diagonal entries are conjugate.
Its trace is real, as required for the real functional
following \eqref{eq:crossprod}.

More precisely, let $\lambda_1,\lambda_2$ be the eigenvalues
of $R(g)$. On its entire unitary conjugacy class the values
in \eqref{eq:c19} fill the closed interval with endpoints
$2\Re\lambda_1,2\Re\lambda_2$. Indeed the first diagonal entry
in an orthonormal eigenbasis calculation is
$t\lambda_1+(1-t)\lambda_2$ with $t$ the squared modulus of
the first coordinate of a unit vector, and every $0\le t\le1$
occurs. A unitary matrix has such a basis since the orthogonal
complement of a unit eigenvector is invariant. If the endpoints
coincide then the eigenvalues coincide or are conjugates,
the latter implying $d=1$. For example $D(d)$ and
$\operatorname{diag}(d,1)$ give $2$ and $2\Re d$.
This example concerns unitary matrices. It does not assert
that all conjugates occur as prime shifts in the given group.
\end{proof}

In fact if $R$ is irreducible the scalar is nonconstant
even on the $G$-conjugacy class of $i_d$ for $1\ne d\in\mu_e$.
Some $R(u)$ moves the first coordinate line, since otherwise
that line is invariant. The first diagonal entry of
$R(ui_du^{-1})$ is then $t+(1-t)d$ with
$t=|R(u)_{11}|^2<1$, giving a strictly smaller real part.
At the target $\gamma^r$ the determinant is one, and at
a good split prime the original trace is likewise unchanged.
For a good prime with $\psi(q)\in\mu_e\setminus\{1\}$, the
sample $c_q$ is zero, whereas \eqref{eq:c19} need not vanish.

\begin{lem}\label{lem:c19}
Fix $m,e$ as above and a system \eqref{eq:powerintervals}
with $B$ sufficiently large. For the last insertion $i=J_*-1$
put
$\mathcal Q_r=\{q\in\mathcal P:\psi(q)\in\mu_e\setminus\{1\},\
\min_{0\le l<i}|\log q-Y-\xi_i+\xi_l|\le\ell\}$.
Then
\[
 \lim_{r\to\infty} h_{\max}\sum_{q\in\mathcal Q_r}
                         \frac{\log q}q
 =\frac{4B(e-1)}m\,\frac{J_*-1}{H_*}> B^{-1}.
\]
\end{lem}
\begin{proof}
The cyclic extension $E/\Q$ cut out by $\psi$ has group
$\mu_m$. Away from finitely many primes the condition selects
$e-1$ singleton Frobenius classes, unchanged as a set under
inversion. By \cite[Thm.~8.31, p.~149]{Milne} their union
has natural density $\nu=(e-1)/m$ among primes.
By \cite[Thm.~1, p.~3]{Trudgian},
$\sum_{q\le X}\log q\sim X$ over rational primes. This implies
$\pi(X)\sim X/\log X$ by bounding the contribution of primes
up to $X/(\log X)^2$ by $X/\log X$ and using
$\log q\sim\log X$ uniformly above that cutoff. The same
argument with the density gives the restricted sum
$\Theta(X)=\nu X+o(X)$. For fixed $0<a<b$ partial summation
now gives
\[
 \frac{\Theta(bT)}{bT}-\frac{\Theta(aT)}{aT}
       +\int_{aT}^{bT}\frac{\Theta(s)}{s^2}\,ds
 =\nu\log(b/a)+o(1)
\]
for the restricted weight on $(aT,bT]$. Inclusion of the
lower endpoint contributes $o(1)$. The $i$ intervals are disjoint
since consecutive $\xi_l$ differ by at least two. Each has
$\log(b/a)=2\ell$, and $T=\exp Y$ tends to infinity after
the system is fixed. Multiply by $h_{\max}=2B/(\ell H_*)$.
Finally $J_*\ge2$ and $H_*\le J_*$ give the strict inequality
for large $B$.
\end{proof}

Consequently a comparison in the ambient group counting every
such rational first power once at weight $(\log q)/q$ cannot
discard the whole extra family within the bound in
Hypothesis~\ref{hyp:c7}. These are not degree-one primes of
$E$. The calculation does not enlarge the exceptional set in
that hypothesis. It identifies the extra control needed to
derive it by this extension of the marks. In particular, a
class average alone does not bound the supremum in the
definition of $\epsilon_E$ preceding \eqref{eq:nearinsert}.

\subsection{Separate coordinates and comparisons on unions}
\label{sec:c20}
\sectionopening{In this subsection, we separate the determinant
classes in the scalar pairing. We prove an analogue of
Theorem~\ref{th:c16} which permits coincident reductions within
each inertia orbit. The proof uses a common coefficient basis
only within a group of cells and requires comparisons for their
unions before reduction.}

On $HI$ take one copy of the real span of the matrices
$\widehat R(x)$ for each $a\in\mu_e$. Place the vector
$\widehat R(x)$ in summand $\delta(x)$ with zero entries
elsewhere. At $x$ use the functional
$A\mapsto\Re\tr(\widehat R(x)^{-1}A)$ on that summand,
extended by zero on the others. Write $v(x)$ and $c(x)$
for their coordinates in fixed dual bases. They are bounded
by compactness of $\mathrm{SU}(2)$ and finiteness of the sum,
and $c(x)\cdot v(x)=2$ bounds the maximum absolute coefficient
away from zero. For $x,xg\in HI$ we have
\begin{equation}\label{eq:c20}
 c(x)\cdot v(xg)=\mathbf1_{\{\delta(g)=1\}}\tr R(g)
\end{equation}
by Proposition~\ref{prop:c19}. Thus the additional determinant
classes in Lemma~\ref{lem:c19} give zero. For $g\in D_{fr,1}$
one has $g\in\gamma^r I_0$, so $R(g)=R(\gamma^r)$ and
\eqref{eq:c20} gives the target trace. On the rest of $D_{fr}$
it gives zero as well. We must therefore restrict the target
comparison to the determinant-one part.

Partition $A$ of Subsection~\ref{sec:c18} into finitely many
right $I_0$-invariant sets $A_j$. Use blocks indexed by $j$,
with cells $A_{ja}=A_j i_a$ for $a\in\mu_e$. The translated
cells are $B_{ja}=A_{ja}\gamma^r$. These are disjoint within
each family, since distinct determinants separate the translates
by $i_a$. The blocks $B_j=\bigcup_a B_{ja}$ have pairwise
disjoint images in $G/D$: they are right $I$-invariant within
a common strip of width $L$, as in Theorem~\ref{th:c18}.
Individual cells in the same block can have identical orbit images.

\begin{lem}\label{lem:c20}
For any union $U$ of the source cells, at heights $s>s'>0$,
assuming \eqref{eq:c15_comp} for these functions, we have
\[
 s'\mathbf1_{U\gamma^r}\preceq_{d_r}s\mathbf1_U,\qquad
 d_r=(s-s')e^\xi\kappa(D_{fr,1}).
\]
In particular the depth is independent of the union.
\end{lem}
\begin{proof}
Every cell is right $I_0$-invariant by normality of $I_0$
in $D$. Hence $(U\gamma^r)D_{fr,1}^{-1}=U$, which is the
only orbit identity used for the comparison in
Proposition~\ref{prop:c15}. Apply \eqref{eq:c15_comp} with
parameter $(s-s')\exp(\xi+frL)$ and use the inversion rule.
\end{proof}

For the next result retain the rank assumptions of
Theorem~\ref{th:c16}, indexing its cells by $(j,a)$.
Write $K(S),K'(S)$ for the intersections over an index
set $S$, with empty intersection the whole space. Use
$K_j,K'_j$ for the intersections over block $j$,
and $Y_j,Y'_j$ for the corresponding intersections of
$N_{ja}+K_{ja}$ and $N_{ja}+K'_{ja}$. As before $a$ in
the rank denominator denotes the total source codimension,
distinct from a cell index.

\begin{thm}\label{th:c20}
Suppose
\[
 \overline{K(S)}\subseteq\overline{K'(S)}
\]
for the entire family and for every subset of each block.
Suppose also that the target block kernels are independent
after reduction, that is,
$c(\bigcap_j\overline{K'_j})=\sum_j c(K'_j)$.
Assume that within each block the ambient space is a direct
sum of copies of a space $W$, all the cell kernels are direct
sums of the same scalar kernel in each copy for that cell,
and each $N_{ja}$ is a sum of coordinate copies.
Assume reduction respects this decomposition on direct sums
of scalar subspaces and their inclusions can be read componentwise.
The decomposition may depend on the block. Then
\begin{equation}\label{eq:c20_bound}
 r-r'\le\epsilon(1-r')+d(V,K)/a .
\end{equation}
\end{thm}
\begin{proof}
For a fixed block $j$ and a coordinate $u$ take $S_u$ to be
the cells of the block whose $N_{ja}$ omits that coordinate.
The component of $Y_j$ at $u$ is exactly the component of
$K(S_u)$ there, since every other summand condition is void
in this coordinate. The same holds for $Y'_j$ and $K'(S_u)$.
Applying the subset inclusions gives
$\overline{Y_j}\subseteq\overline{Y'_j}$ without interchanging
reduction and intersection.

The map from the reduced ambient module to
the sum of its quotients by $\overline{K'_j}$ is onto: the
length of its image equals the length of the target by block
independence. Passing to the further quotients by
$\overline{Y'_j}$ gives
$c(\bigcap_j\overline{Y'_j})=\sum_j c(Y'_j)\ge c(Y')$
by subadditivity. Since $\overline{Y'}$ is contained in the
intersection, they coincide. Therefore
\[
 \bar Y\subseteq\bigcap_j\overline{Y_j}
 \subseteq\bigcap_j\overline{Y'_j}=\overline{Y'}.
\]
The full inclusion gives
$\bar V+\bar K\subseteq\overline{V+K'}$. Inside
$\overline{(V+K)\cap Y}$ imposing membership in $\bar V+\bar K$
reduces the rank by at most $d(V,K)$ by the quotient dimension formula.
The remainder lies in $\overline{V+K'}\cap\overline{Y'}$,
so $1-a+ar\le1-b+br'+d(V,K)$. Substitute $b=(1-\epsilon)a$.
\end{proof}

Lemma~\ref{lem:c20} supplies the subset inclusions if the
intersections realize the kernels of unions at the two heights.
Lemma~\ref{lem:c16_ind} supplies block independence under its
length assumptions applied to the $B_j$. For $s=h/e$ and
$s'=h'/e$ the depth here is
$(h-h')e^\xi\kappa(D_{fr,1})/e$, asymptotically $1/e$ times
the depth of Theorem~\ref{th:c18}. The full source set is
still $AI$, so the complementary independence argument in
that theorem is unchanged at any depth admitting the length law.

One sufficient coefficient construction over a discrete valuation
ring uses a tensor product of free lattices indexed by $\mu_e$.
For each $j$ let $N_{ja}$ impose a subspace on factor $a$
alone, leaving all other factors unrestricted, with a separate
scalar space carrying the kernels. The saturated lattice in
each such subspace is a direct summand by elimination as in
Corollary~\ref{cor:c16_poly}. Choose an adapted integral basis
in each factor and take their tensor products. This gives the
required common basis for the block. Reduction of a direct sum
is componentwise since intersection with the ambient lattice
and reduction modulo a uniformizer power both act componentwise
in these bases. The scalar direct sum in \eqref{eq:c20} alone
does not imply this tensor description of the threshold spaces.
In particular one must still realize the entropy flags and the
translated directions with the stated compatibility, establish
the estimates at the reduced depth and prove the far
comparison of Hypothesis~\ref{hyp:c7}.

\subsection{Translation entropy in separate determinant coordinates}
\label{sec:c21}
\sectionopening{In this subsection, we compute the entropy change
of separating the coordinates in \eqref{eq:c20}. We also show
that the sign construction of Subsection~\ref{sec:r8_signs},
in the original box coordinates, can give the wrong distance
for the target comparison even with the correct entropy bound.}

Use the powers case $L=1$ of \eqref{eq:full}. Take independent
uniform boxes $J_a$ indexed by $a\in\mu_e$, each with its own
copy of the coordinates in Subsection~\ref{sec:r8_small}.
Take independent copies $U_a$ of the small translation variable
of entropy $H$, independent of all boxes. Write $A_a$ for the
reading $F_0(c_a)$ on $J_a$ and put
\[
 W_a^0=J_a-d_{v_a}(U_a)\pmod {M_0},\qquad
 W_a=(W_a^0,(J_b,U_b)_{b\ne a}),\qquad
 X=((J_b,U_b))_{b\in\mu_e}.
\]

\begin{lem}\label{lem:c21}
For each $a$,
\[
 \mathsf h(X\mid W_a)=H,\qquad
 \mathsf h(A_b\mid W_a)=
 \begin{cases}
 \mathsf h(A_a\mid W_a^0)& b=a,\\
 0& b\ne a .
 \end{cases}
\]
The same identities hold with one shared $U$, with
$X=((J_b)_b,U)$ and $W_a=(W_a^0,(J_b)_{b\ne a})$,
using $U$ in $W_a^0$. By contrast, conditioning on
$(W_b^0)_b$ in the independent construction leaves entropy
$eH$ in $X$.
\end{lem}
\begin{proof}
For fixed randomizer the translation is a permutation. Thus
$W_a^0$ is independent of its randomizer and together they
recover the active box and randomizer. All other revealed
variables are independent of this pair. This proves both
single-index statements. In the final case all $e$ independent
randomizers remain unknown and suffice for recovery.
\end{proof}

The identities are for separate observations indexed by $a$.
In particular, comparing with a blank in \eqref{eq:turn}
contributes $H$ for the conditional entropy of the full state.
With $e$ independent randomizers one must reveal the inactive
ones in this calculation.

Order the individual coordinates of the boxes first, without
subdividing them into digits, and the randomizers last. Apply
the sign construction of Subsection~\ref{sec:r8_signs}, including
all $W_a$. Since the inactive variables are revealed,
$S_{W_a}^c$ is supported on the active box and its randomizer.
The randomizer interval is included because its conditional
entropy after the boxes are known can still be positive. In the independent construction the
coefficient space with its sign basis is therefore a tensor
product over $a$, with both $G_{A_a}$ and $N_{W_a}$ acting
only on the corresponding factor. Here $S_{A_a}$ is supported
on the active box by independence. Every threshold space of
these diagonal flags is coordinate in an integral basis, as
required for the coefficient part of Theorem~\ref{th:c20}.
With a shared randomizer the common sign basis still works,
though the randomizer interval can be shared.

\begin{prop}\label{prop:c21}
Suppose at a target crossing $\mathsf h(A_a\mid W_a)=H-o(H)$
and $|g|$ is bounded independently of $n$, with the hypotheses
of Lemma~\ref{lem:translateentropy} on the active block.
For either construction, for all sufficiently large $n$,
\[
 S_{A_a}\cap S_{W_a}^c=\varnothing,\qquad
 \|G_{A_a}+N_{W_a}\|^2=2+o(1),
 \qquad d(A_a,\varnothing;W_a)^2=o(1).
\]
The empty reading here is constant.
\end{prop}
\begin{proof}
First, $\mathsf h(R_{B_0}(Ug))=H-o(H)$ by
Lemma~\ref{lem:translateentropy}, using $U$ for the active
randomizer. On $[-2^{n/2},2^{n/2}]$ the rounded integer for
each $\lambda_i$ changes at most $1+2^{1+n/2}|g\lambda_i|$
times. The union of the change points cuts the interval into
intervals of constancy and singleton endpoints, so even before
reduction modulo $b$ there are $O(1+\#B_0\,2^{3n/4})$ possible
tuples. Since $\#B_0\le n/\log b$, we obtain
\[
 H\le \tfrac34 n\log 2+o(n),\qquad 2H<\log M_0
\]
for large $n$.

For a box coordinate $X_i$ of entropy $\log M_0$ write
$q_i=\mathsf h(X_i\mid W_a,X_1,\ldots,X_{i-1})$.
By the chain rule $q_i\le\mathsf h(X\mid W_a)=H$.
In its interval $S_{W_a}$ occupies the initial segment of
length $\log M_0-q_i$, strictly longer than $H$.
But $S_{A_a}$ occupies an initial segment of length at most
$\mathsf h(A_a)\le H$, and occupies no randomizer intervals.
This proves disjointness. The sign sums on the two sets are
independent and centered. Their normalized variances are
$\mathsf h(A_a)/H=1+o(1)$ and
$\mathsf h(X\mid W_a)/H=1$. This gives the norm identity.
Finally \eqref{eq:turn} gives
\[
 d(A_a,\varnothing;W_a)^2
 =\big(\mathsf h(A_a)+H-2\mathsf h(A_a\mid W_a)\big)/H=o(1).
\]
\end{proof}

Thus a common integral basis and the entropy identities do
not suffice for the small distance used in
Subsection~\ref{sec:r8_free}. The argument uses the long
individual intervals of the original box. It does not rule
out subdivision into short coordinates, or a different
realization of the translated flags.

\subsection{Digit order and reflection of a reading}
\label{sec:c22}
\sectionopening{In this subsection, we test the sign construction
after subdividing the coordinates. A prefix bound handles
successive exposure of whole coordinates. A reflection argument
for a pair of readings works even when the digits are interleaved.}

Work on a single active box as in Subsection~\ref{sec:c21},
with $W=J-d_v(U)\bmod M_0$. In the presence of independent
offsets include them also in $W$, and keep the randomizer $U$
last in the list of independent coordinates. Write $X$ for the
whole state and $P$ for any initial tuple of the coordinates
in the chosen order. Use the sets $S_A,S_W$ of
Subsection~\ref{sec:r8_signs} and let $|S|$ denote length.
The observation $W$ leaves entropy $H$ in $X$.

\begin{lem}\label{lem:c22}
For $A=F_0(c)$,
\[
 |S_A\cap S_W^c|
 \le \mathsf h(A)-\mathsf h(A\mid P)+H-\mathsf h(P\mid W).
\]
If $\mathsf h(A\mid W)=H-o(H)$, $P$ determines $J_i$ with $|v_i|$ bounded below by a
positive constant, and $J_j$ for some $j\ne i$ with
$|c_j|$ bounded below by a positive constant is uniform
independently of $(P,(J_k)_{k\ne j})$, the right side is
$o(H)$.
\end{lem}
\begin{proof}
On the prefix intervals use the length of $S_A$ there, and
on the remaining intervals use the length of $S_W^c$ there.
The chain rule gives the displayed bound. Conditional on the
prefix and the other box coordinates, \eqref{eq:full} gives
maximum atom at most $\exp(-H+o(H))$ for $A$. Hence
$\mathsf h(A\mid P)\ge H-o(H)$.

Given $W,P$, the rounded displacement of coordinate $i$ is
known modulo $4^n$. Its absolute value is at most
$2^{3n/2}|v_i|+1$, so for large $n$ it is known exactly.
The possible $U$ lie in an interval of length at most
$2^{-n}/|v_i|$. Thus every other rounded displacement has
only a bounded number of possibilities since $v$ is bounded
and the dimension fixed. In particular $\mathsf h(J\mid W,P)=O(1)$.
At a target with $\mathsf h(A\mid W)=H-o(H)$ we conclude
\[
 \mathsf h(P\mid W)\ge\mathsf h(A\mid W)-\mathsf h(A\mid W,P)
                    \ge H-o(H).
\]
This proves the second assertion for such a target.
\end{proof}

For example the prefix test applies when all offsets come
first and all digits of coordinate $i$ precede those of $j$,
by Lemma~\ref{lem:r8_coords}. Ordering the retained digits
of every coordinate before every lowest digit need not allow
this prefix. The following test does not require it.

\begin{prop}\label{prop:c22}
Take a common sign construction for the original coordinates
or for the mixed-radix coordinates of Subsection~\ref{sec:longbox}
in any fixed order, with any powers of two
$1=L_0<\cdots<L_R=M_0$ and the digit and offset definitions
there, including the case with no offsets. Put
$A=F_0(c)$ and $A'=F_0(c')$ where $c'_j=\pm c_j$ independently
in each coordinate. Then
\begin{equation}\label{eq:c22}
 |S_A\mathbin{\triangle}S_{A'}|\le 2\#B_0\log 2 .
\end{equation}
Consequently, if $\mathsf h(A\mid W)=H-o(H)$ and
$\mathsf h(A'\mid W)\le\eta H+o(H)$, then
\[
 \|G_A+N_W\|^2\ge 2-2\eta-o(1).
\]
\end{prop}
\begin{proof}
For a reversed sign reflect $J_j$ to $M_0-1-J_j$ and negate
all its offsets modulo $M_0$. This is a permutation on each
independent coordinate separately: the residue of
$J_j+O_{rj}$ becomes its complement relative to $M_0-1$,
so $D_{rj}$ becomes $b_r-1-D_{rj}$. The same formula holds
without offsets. Leave all other coordinates unchanged.
Let $\widetilde A$ be $A$ evaluated after the permutations.
The state has unchanged distribution and any prefix is carried
to itself up to relabeling. Every increment defining
$S_{\widetilde A}$ therefore equals the increment for $S_A$.

The real argument for $\widetilde A$ differs from that for
$A'$ by the constant
$(M_0-1)2^{-n}\sum_{j\ \mathrm{reflected}} c_j$.
Adding a constant before taking a floor changes the result
by one of two consecutive integers, also after reduction
modulo $b$. Thus either reading given the other has entropy
at most $\#B_0\log 2$. The joint reading refines both, so
its set contains both sets by monotonicity of the increments.
Subtracting their lengths from twice the joint length gives
\eqref{eq:c22}. We can add the joint reading to the finite
family without changing any existing initial segment.

Likewise $S_{A'}\cup S_W\subseteq S_{(A',W)}$, giving
$|S_{A'}\cap S_W^c|\le\mathsf h(A'\mid W)$. As
$\#B_0\log 2=o(H)$, we obtain
$|S_A\cap S_W^c|\le\eta H+o(H)$. Finally independence of
the signs gives
\[
 \|G_A+N_W\|^2
 =\frac{\mathsf h(A)+H-2|S_A\cap S_W^c|}{H}.
\]
Use $\mathsf h(A)\ge\mathsf h(A\mid W)$.
\end{proof}

For a concrete test take two coordinates and
$c=(1,1)$, $c'=(1,-1)$, $v=(g/2,g/2)$. Then $c\cdot v=g$
and $c'\cdot v=0$. For any bounded target $g$ admitting
the separation set of \eqref{eq:sep} in the powers case,
take $U$ uniform on that set. Lemma~\ref{lem:translateentropy}
gives the two conditional entropy estimates with $\eta=0$,
since the rounded target is injective on the set and the
other rounded reading is constant. Thus no digit order gives
small distance for this example. This tests a method intended
to work for arbitrary bounded coefficients. It does not show
that a given arithmetic family must contain a reflected pair.

\subsection{Ordering the readings and a rank test for several targets}
\label{sec:c23}
\sectionopening{In this subsection, we replace the digit order
by a list beginning with the target readings. We quantify the
loss from earlier readings. For a sufficiently long list with
all earlier crossings controlled, an entropy bound already
precludes separation. We also give an exact field criterion
for such a list without an entropy hypothesis.}

Work in the powers case with $K$ the whole box $J$. Take
readings $A_1,\ldots,A_k$ of $J$ of entropy at most $H$,
and observations $W_i$ of $X=(J,U)$ satisfying
$\mathsf h(X\mid W_i)=H$. Use the ordered list
\[
                  A_1,\ldots,A_k,J,U .
\]
For an entry $Z$ with preceding tuple $P$ assign an interval
of length $\mathsf h(Z\mid P)$, omitting zero lengths.
For any function $F$ of $X$ use the initial segment of length
\[
             \mathsf h(Z\mid P)-\mathsf h(Z\mid P,F).
\]
Let $S_F$ be the union of these segments. These lengths are
nonnegative, increase under refinement of $F$, and sum to
$\mathsf h(F)$ by the chain rule, since the list determines
$X$ and consists of functions of $X$. The entries need not
be independent. Cut at the finitely many endpoints in use
and apply the independent signs of Subsection~\ref{sec:r8_signs},
writing $G_F=Z(S_F)/\sqrt H$ and
$N_W=-Z(S_W^c)/\sqrt H$ with the sign sum notation there.

\begin{prop}\label{prop:c23}
Put $P_i=(A_1,\ldots,A_{i-1})$ and
$u_i=\mathsf h(A_i\mid W_i,P_i)$. Then
\begin{align}
 \|G_{A_i}+N_{W_i}\|^2
 &\le\big(\mathsf h(A_i)+H-2u_i\big)/H,
 \label{eq:c23_near}\\
 \left|\tr_{(G_F)_{\ge t}}N_{W_i}\right|
 &\le \sqrt{\mathsf h(F\mid W_i)/H}.
 \label{eq:c23_far}
\end{align}
Moreover the conditions on coordinate flags in
Proposition~\ref{prop:r8_lowerP} hold for the original full
$K$ and readings of $J$ of entropy at most $H$.
\end{prop}
\begin{proof}
The entire interval assigned to entry $A_i$ belongs to
$S_{A_i}$. Its final segment outside $S_{W_i}$ has length
$u_i$. Expanding the squared sign sum gives
\eqref{eq:c23_near}. For \eqref{eq:c23_far} the signs
outside $S_F$ have mean zero on the threshold event.
The remaining sum uses length at most $\mathsf h(F\mid W_i)$
because $S_F\cup S_{W_i}\subseteq S_{(F,W_i)}$.
Apply Cauchy--Schwarz with normalized counting measure.

The intervals through $J$ have total length $\mathsf h(J)$,
and contain $S_F$ for every reading of $J$. Repartition this
union into lengths $a(l)$ of the original box coordinates,
cutting the sign pieces further before assigning the signs.
Use their respective sign sums for $Q_l$. They are centered
and orthogonal with squared norms $a(l)$. Set $L_F=Q_K$.
The conditional entropy given $K$ is zero and the difference
$L_F-\sqrt H G_F$ has mean zero independently of $G_F$.
This proves \eqref{eq:markjoin} and \eqref{eq:markcond}.
The fourth moment bound follows by the same expansion as in
Subsection~\ref{sec:r8_signs}. The repartition asserts no
compatibility with the offset permutations of the enlarged box.
\end{proof}

For a single target the first bound is precisely the squared
bound \eqref{eq:turn} with the next reading empty. For several
targets assume
\[
 \mathsf h(A_i\mid W_i)\ge(1-\sigma)H,\qquad
 \mathsf h(A_l\mid W_i)\le\eta H \quad(l<i).
\]
The chain rule gives $u_i\ge(1-\sigma-(i-1)\eta)H$.
Thus \eqref{eq:c23_near} is at most $2\sigma+2(i-1)\eta$.
There is also a necessary bound independent of the flags:
\begin{equation}\label{eq:c23_pack}
 \left(k(1-\sigma)-\frac{k(k-1)}2\eta\right)H
 \le \sum_i u_i\le \sum_i\mathsf h(A_i\mid P_i)
 \le \mathsf h(J)=2Dn\log 2 .
\end{equation}
In particular fix $n\le AH$ and an integer $k>2DA\log 2$.
For sufficiently small $\sigma,\eta$ these inequalities
are inconsistent. In a realization by \eqref{eq:crossprod}
with a common separating $U$, Lemma~\ref{lem:translateentropy}
gives $\sigma=o(1)$ at the targets and permits
$\eta=\eta_0+o(1)$ if the earlier rounded counts are at
most $\exp(\eta_0 H)$. This application requires one common
box and every indicated earlier crossing, not just separate
realizations of pairs.

\begin{thm}\label{th:c23}
Let $K_0$ be a subfield of $\R$. Take $k$ pairs
$c_i,v_i\in\R^D$ with
\[
 c_l\cdot v_i\in K_0\quad(l<i).
\]
At most $2D$ diagonal values $c_i\cdot v_i$ lie outside $K_0$.
In particular, a common diagonal $y$ belongs to $K_0$ if
$k>2D$. The latter assertion still holds if the vectors vary
in a bounded set along a sequence, the diagonal tends to $y$
and all entries strictly above it approach a fixed finite
subset of $K_0$ in distance.
\end{thm}
\begin{proof}
At most $D$ indices increase the span of the $c_i$ when read
from the beginning, and at most $D$ increase the span of the
$v_i$ when read from the end. At every other index $i$ form
\[
 M=(c_l\cdot v_j)_{l<i,\ j>i},\qquad
 b=(c_l\cdot v_i)_{l<i},\qquad
 z=(c_i\cdot v_j)_{j>i}.
\]
All entries are in $K_0$, with $z$ a row. Write
$v_i=\sum_{j>i}t_jv_j$, so $Mt=b$ is solvable over $\R$.
Row elimination over $K_0$ gives a solution $t_0$ over $K_0$:
no inconsistent row can occur and one can set free variables
to zero. Then $v_i-\sum_{j>i}(t_0)_jv_j$ is orthogonal to all
earlier $c_l$ and hence to $c_i$. Thus $c_i\cdot v_i=zt_0$
belongs to $K_0$. The limiting assertion follows by taking a
convergent subsequence of the finite tuple of bounded vectors
and using closedness of the finite set.
\end{proof}

The threshold is sharp for unrestricted real vectors.
For $y\notin K_0$ take two pairs per standard coordinate $e_j$,
in order $(e_j,ye_j)$ and $(ye_j,e_j)$. Above the diagonal
the entries are zero or one and all $2D$ diagonal entries
are $y$.

Consequently, once the split samples lie in a number field,
it would suffice for a given $p$ to realize $2D+1$ such pairs
with common diagonal $y_{p,r}$ for one fixed $r\ge1$ and
upper entries among finitely many split samples. Indeed the
field generated by those samples is a number field and
$u_p$ then satisfies $X^{2r}-y_{p,r}X^r+1=0$.
The crossing estimates of Hypothesis~\ref{hyp:c7} do not
supply such a simultaneous list. The criterion does not prove
its existence or the arithmetic estimates for the new flags.

\subsection{Exact shifts and the role of continuity}
\label{sec:c24}
\sectionopening{In this subsection, we test Theorem~\ref{th:c23}
on the lengths of the crossings in Hypothesis~\ref{hyp:c7}.
Exact shifts admit an integer grading. On whole intervals we
prove a rigidity result for continuous scalar changes of the
vectors, and show why it is not uniform in the frequency.}

Fix $T=p^{f_pr}$ as in Subsection~\ref{sec:c7}. At a vertex
of length $s$ pair the source at $s$ with its target at
$s+\log T$. An edge from $s$ to $t$ represents a further
crossing if
\begin{equation}\label{eq:c24_edge}
 t-s=\log(Q/T),\qquad Q=q^j,\quad q\ne p,\quad j\ge1 .
\end{equation}
This is an equality for points, as distinct from the condition
for two intervals to admit such points. We omit powers above
$p$ here, as is permitted for the other crossings for large
$r$ by Lemma~\ref{lem:c7_tail}.

\begin{prop}\label{prop:c24}
In each connected component of the underlying undirected graph
there is an integer function $n(s)$ increasing by one along
every directed edge. In particular there is no triple with
all three earlier-to-later crossings. More quantitatively,
if $T<Q_{ij}\le KT$ for $1\le i<j\le3$ and $K\ge1$, the
three equalities \eqref{eq:c24_edge} cannot all hold even
with absolute errors strictly less than $1/(3K^2T^2)$.
\end{prop}
\begin{proof}
Choose a base vertex $s_0$. Products along paths show that
$\exp(s-s_0)$ is rational and its $p$-adic valuation is
divisible by $f_pr$. Put
\[
 n(s)=-\frac{\operatorname{ord}_p(\exp(s-s_0))}{f_pr}.
\]
This depends only on $s$ and has the required increments.
For the quantitative claim $Q_{12}Q_{23}$ and $TQ_{13}$
are different positive integers by divisibility at $p$.
The absolute difference of their logarithms is at least
$1/(K^2T^2)$ by integrating $1/x$ between them, while
the three errors sum in absolute value to less than this.
\end{proof}

There is a further difficulty with using only finitely many
points. Given vectors $c_s,v_s$ as in Theorem~\ref{th:c23},
for any real $\lambda>0$ replace them by
\[
       \lambda^{n(s)}c_s,\qquad \lambda^{1-n(s)}v_s .
\]
All edge products $c_s\cdot v_t$ are unchanged while all
diagonal products are multiplied by $\lambda$. For a finite
graph the factors can be taken uniformly as close to one as
desired. Thus even the full collection of edge products on
that graph cannot force a nonzero common diagonal to belong
to a specified number field by rank alone. This operation
need not preserve other constraints on the vectors.

We next impose all the shifts on intervals. Write
$I_i=(\xi_i,\xi_i+\ell)$ as in \eqref{eq:powerintervals}.
Consider continuous functions $z_i:I_i\to\{z\in\C:|z|=1\}$
and a constant $\omega$ of modulus one. The scalar changes
$c_s\mapsto z_i(s)c_s$, $v_s\mapsto\omega z_i(s)^{-1}v_s$
on $I_i$ preserve edge factors for the complex bilinear
pairing if
\begin{equation}\label{eq:c24_phase}
 z_i(s+\log(q/T))=\omega z_l(s)
 \quad(s\in I_l,\ s+\log(q/T)\in I_i).
\end{equation}
We impose this equation on the edges themselves, including
those where the original product might vanish.

\begin{thm}\label{th:c24}
Fix sufficiently large $B$ and the system of intervals.
For all sufficiently large $r$, even after deleting a set
of split primes of total weight $\sum_q(\log q)/q$ at most
$1/(Bh_{\max})$, if \eqref{eq:c24_phase} holds for all
remaining split primes $q\in\mathcal P$, $q\ne p$, and
all $l<i$, then $\omega=1$.
\end{thm}
\begin{proof}
For each pair take the central interval
\[
 |\log(q/T)-(\xi_i-\xi_l)|<\ell/20 .
\]
Its weight in split primes tends to $\ell/(10m)$ by the
proof of Lemma~\ref{lem:c19} with the identity class alone.
There are finitely many intervals before $r$ tends to infinity.
They are disjoint: differences with fixed larger index are
spaced by at least two, and the smallest difference at index
$i$ is at least $\xi_{i-1}$, whereas differences at earlier
indices are at most $\xi_{i-1}-\xi_0$. Each individual weight
tends uniformly to zero. Thus leaving fewer than three primes
in an interval requires deleting weight at least $\ell/(20m)$ for large $r$.
At most
\[
      \frac{20m}{Bh_{\max}\ell}=\frac{10mH_*}{B^2}
\]
intervals can become deficient. Group the indices into disjoint
consecutive triples, leaving at most two indices unused.
Since $H_*\le J_*$ and $J_*$ tends to infinity with $B$,
some triple has all three intervals nondeficient.

For any such pair put $f_j(u)=z_j(\xi_j+u)$ on $(0,\ell)$.
Choose three distinct surviving primes and write their offsets
from the central log difference as $d_1,d_2,d_3$. We have
$f_i(u+d_j)=\omega f_l(u)$ whenever both arguments are in
$(0,\ell)$. Consequently $a=|d_2-d_1|$ and $b=|d_3-d_1|$
are periods of $f_l$ on $(\ell/5,4\ell/5)$ in the sense
that equalities hold when both endpoints lie there. Indeed
one can evaluate the two equations at a common argument
of $f_i$, which is still in $(0,\ell)$. Both periods are
less than $\ell/10$ and $a/b$ is irrational by unique
factorization of the three primes.

To see constancy, extend the restriction to a closed segment
of length $a$ inside this interval periodically to $\R$.
The endpoint values agree and the extension agrees with
$f_l$ throughout the interval by steps of size $a$. It has
period $b$ globally, since the interval where one can compare
points $b$ apart contains a full period of length $a$.
The integer combinations of $a,b$ include arbitrarily small
positive numbers by placing the residues of $0,b,\ldots,Nb$
modulo $a$ into $N$ equal bins. Multiples of these small
periods approximate every real translation. Continuity gives
constancy. Evaluating with $u=\ell/2-d_1$ now yields
$f_i(\ell/2)=\omega f_l(\ell/2)$. The three relations on
the chosen triple imply $\omega^2=\omega$, as required.
\end{proof}

\begin{prop}\label{prop:c24_approx}
For any finite set of primes $q\ne p$, any unit $\omega$
and any $\tau>0$, one can take $z_i(s)=\exp(its)$ with
the same real $t$ on every interval so that all the equations
\eqref{eq:c24_phase} have absolute error less than $\tau$.
\end{prop}
\begin{proof}
Write $\alpha_q=\log(q/T)$. No nonzero integer combination
of the $\alpha_q$ vanishes, by taking the valuation at each
$q$ after exponentiating. For a trigonometric polynomial on
the product of the circles, its mean along
$(\exp(it\alpha_q))_q$ for $0\le t\le R$ therefore tends to
its constant coefficient as $R\to\infty$, by direct integration
of each exponential. This coefficient is also its mean for
independent uniform angles.

For $0<\tau<1$ apply this to powers of
\[
             P((z_q)_q)=\prod_q\frac{1+\Re(\bar\omega z_q)}2
\]
where each factor is divided by two. If any $|z_q-\omega|\ge\tau$
then $P\le 1-\tau^2/4$. But on a product of arcs of positive
measure around $(\omega)_q$ we have $P>1-\tau^2/8$.
For a sufficiently large integer $k$ the mean of $P^k$
therefore exceeds $(1-\tau^2/4)^k$. Some point on the
indicated trajectory has all distances less than $\tau$.
This suffices also for larger tolerances by decreasing $\tau$.
\end{proof}

The exact interval conclusion therefore requires care in
a limit of varying functions. It excludes a continuous scalar
change with a fixed nontrivial multiplier on every indicated
edge. It supplies neither a simultaneous list for
Theorem~\ref{th:c23} nor a comparison of general matrix marks.

\subsection{Algebraicity for continuous matrix products on intervals}
\label{sec:c25}
\sectionopening{In this subsection, we prove an algebraicity
criterion for exact products on three intervals. Four shifts
on one pair of intervals suffice to control the dependence on
length. We distinguish knowledge of product matrices from
knowledge of their traces.}

\begin{lem}\label{lem:c25}
Let $F:(0,\ell)\to\mathrm{GL}_d(\C)$ be continuous. Take
four distinct primes $q_0,q_1,q_2,q_3$, with $q_0$ the
smallest, and put $a_j=\log(q_j/q_0)<\ell/10$ for $1\le j\le3$.
Suppose there are invertible matrices $M_j$ with algebraic
entries such that on $J=(\ell/5,4\ell/5)$
\[
 F(u+a_j)=M_jF(u)\qquad(u,u+a_j\in J).
\]
Then $F(v)F(u)^{-1}$ has algebraic entries whenever $u,v\in J$
and $\exp(v-u)$ is algebraic. If $F$ is unitary, it is constant
on $J$.
\end{lem}
\begin{proof}
Evaluating in both orders shows the $M_j$ commute, since $J$
has length greater than any $a_j+a_k$. Extend $F|_J$ to the
line by the first equation: translating a point of $J$ by
$n a_1$ multiplies its value on the left by $M_1^n$.
Overlaps agree by iteration within $J$, giving a continuous
extension. The other equations hold globally, by translating
both arguments by the same multiple of $a_1$ into $J$ and
using commutativity. This is possible since $|J|-a_j>a_1$.

The group generated by the $a_j$ is dense as in the proof of
Theorem~\ref{th:c24}. For each translation $t$ in this group
$F(u+t)F(u)^{-1}$ is independent of $u$, hence the same is
true for every real $t$ by continuity. Denote this matrix by
$P(t)$, so $P(t+s)=P(t)P(s)$. For small $b>0$ the integral
$C=\int_0^b P(s)\,ds$ is invertible since $C/b\to1$ in
matrix notation. As $P(t)C=\int_t^{t+b}P(s)\,ds$, the function
$P$ is differentiable. With $B=P'(0)$ one has $P'(t)=P(t)B$,
so differentiation of $P(t)\exp(-tB)$ gives $P(t)=\exp(tB)$.

For each eigenvalue $\beta$ of $B$, the numbers
$\exp(a_j\beta)$ are eigenvalues of $M_j$ and are algebraic.
The three $a_j$ are rationally independent by unique
factorization. If $\beta\notin\Q$, the six exponentials theorem
\cite[Cor.~1, slide~12]{WaldSix} applied to $(1,\beta)$ and
$(a_1,a_2,a_3)$ contradicts algebraicity of all six numbers,
since $\exp(a_j)=q_j/q_0$. Thus $\beta\in\Q$.

It remains to exclude nontrivial Jordan blocks. Decompose
$\C^d$ into the generalized eigenspaces of $B$. Indeed the
product of $(B-\beta I)^d$ over distinct eigenvalues is zero
by triangularizing over $\C$ (successively choose an eigenline
and pass to the quotient), and the relatively prime factors
give the decomposition by Bezout identities. The projection
$E_\beta$ onto each summand has algebraic entries: the same
summands are the generalized eigenspaces of $M_1$, since
$\exp(a_1\beta)$ are distinct for distinct real $\beta$ and
the exponential of a nilpotent matrix differs from the identity
by a nilpotent matrix. Thus the projections are polynomials
in $M_1$ over the algebraic numbers, obtained by taking residue
one modulo $(X-\exp(a_1\beta))^d$ and zero modulo the other
such powers.

Set $N_\beta=(B-\beta I)E_\beta$. For $j=1,2$ the matrix
$U_j=(\exp(-a_j\beta)M_j-I)E_\beta$ has algebraic entries
and equals $\exp(a_jN_\beta)-I$. Hence
\[
 a_jN_\beta=\sum_{k=1}^{d-1}(-1)^{k+1}U_j^k/k
\]
by the inverse power series truncated modulo degree $d$.
A nonzero entry of $N_\beta$ would make $a_2/a_1$ algebraic.
This ratio is irrational, whereas
$(q_1/q_0)^{a_2/a_1}=q_2/q_0$ using the real logarithm,
contrary to the Gelfond--Schneider theorem
\cite[slide~31]{WaldGS}. Thus every $N_\beta$ vanishes.
Now $P(t)=\sum_\beta \exp(t\beta)E_\beta$ is algebraic
entrywise if $\exp(t)$ is algebraic, since all exponents
$\beta$ are rational. In the unitary case the eigenvalues
of $M_1$ have modulus one, forcing every $\beta=0$.
\end{proof}

\begin{thm}\label{th:c25}
Take three intervals with left endpoints $\xi_1,\xi_2,\xi_3$
as in Theorem~\ref{th:c24}, using coordinates in $(0,\ell)$
relative to each endpoint. Write
$d_{ij}(q)=\log(q/T)-\xi_j+\xi_i$. On pair $(1,2)$ take
four distinct primes, and on each of $(1,3),(2,3)$ take one.
Require $|d_{ij}(q)|<\ell/20$ in each case.
Suppose $C_i,V_i:(0,\ell)\to\mathrm{GL}_d(\C)$ are continuous
and each indicated prime gives a constant matrix $A_{ij}(q)$
with algebraic entries satisfying
\[
 C_i(u)V_j(u+d_{ij}(q))=A_{ij}(q)
\]
whenever both arguments are in $(0,\ell)$. Then
$C_2(\ell/2)V_2(\ell/2)$ has algebraic entries.
\end{thm}
\begin{proof}
Order the four primes as in Lemma~\ref{lem:c25}. Matching
the argument of $V_2$ gives
\[
 C_1(u+a_j)=A_{12}(q_0)A_{12}(q_j)^{-1}C_1(u)
\]
on the required overlap, since the offsets are less than
$\ell/20$ in absolute value. Take $d_{12}$ from $q_0$, use
the chosen primes for the other two offsets and suppress
the prime arguments. Put $u_2=\ell/2$,
$u_1=u_2-d_{12}$, $u_3=u_2+d_{23}$ and $v_1=u_3-d_{13}$.
Both $u_1,v_1$ lie in $J$ and
\[
 \exp(v_1-u_1)=\exp(d_{12}+d_{23}-d_{13})
              =q_0 q_{23}/(Tq_{13})\in\Q .
\]
Here $q_{ij}$ denotes the selected prime. By the lemma the
middle ratio in
\[
 C_2(u_2)V_2(u_2)
  =A_{23}A_{13}^{-1}
     \big(C_1(v_1)C_1(u_1)^{-1}\big)A_{12}
\]
has algebraic entries. This proves the claim.
\end{proof}

The interval argument in Theorem~\ref{th:c24} works unchanged
with four survivors instead of three, since the weight of
any three primes tends uniformly to zero. In particular in
the scalar case a constant diagonal $y=C_i(u)V_i(u)$ is
algebraic if the indicated scalar products are constant and
algebraic. If $y=0$ this is immediate, and otherwise none of
the scalar factors or products can vanish.

\paragraph{Why traces alone require another argument.}
For three intervals take constant matrices in $\mathrm{SU}(2)$.
Set $C_1=V_2=I$, $V_3=\operatorname{diag}(i,-i)$, and choose
\[
 Y=\begin{pmatrix}x+i/2& b\\-b&x-i/2\end{pmatrix},
 \qquad b=\sqrt{3/4-x^2},\qquad |x|<1/2 .
\]
Take $C_2=V_1=Y$ and $C_3=YV_3^{-1}$. All diagonal products
equal $Y$. The three earlier-to-later traces are $2,0,-1$
in the order $(1,2),(1,3),(2,3)$, yet the target trace $2x$
can be transcendental. Even the zero trace can be avoided:
replace $V_3$ by $\operatorname{diag}(e^{i\pi/3},e^{-i\pi/3})$
and in $Y$ replace $1/2$ in the imaginary part by
$(x+1)/\sqrt3$, taking $b=\sqrt{1-x^2-(x+1)^2/3}$ for
$|x|<1/4$. The traces become $2,1,-1$ and $C_3$ is again
defined by $YV_3^{-1}$. Thus the full product hypothesis
cannot be inferred from these trace data. The arithmetic
comparison in Hypothesis~\ref{hyp:c7} only prescribes traces.

\subsection{A common rotation and the compact part of a shift}
\label{sec:c26}
\sectionopening{In this subsection, we give a trace criterion
for a common rotation on several intervals. We then separate
the length from the compact component of a group element and
determine when the rotation can occur.}

Take nine intervals as in Subsection~\ref{sec:c25}. For $t\in\R$
write $D_\tau(t)=\operatorname{diag}(\exp(i\tau t),\exp(-i\tau t))$,
where $\tau$ is real. Consider the special model
\[
 C_l(s)=A_lD_\tau(-s),\qquad V_j(t)=D_\tau(t)B_j,
 \qquad A_l,B_j\in\mathrm{SU}(2)
\]
in absolute length coordinates. Assume $\tr(A_jB_j)=y$ for
every $j$. For $l<j$ the measured traces are
\begin{equation}\label{eq:c26}
 \tr(C_l(s)V_j(s+\log(q/T)))
 =2\Re\big(z_{lj}\exp(i\tau\log(q/T))\big),
 \qquad z_{lj}=(B_jA_l)_{11}.
\end{equation}
Indeed trace is cyclic and the two diagonal entries of a
special unitary matrix of size two are conjugates.

\begin{prop}\label{prop:c26}
Suppose each pair $l<j$ has four distinct primes with algebraic
traces in \eqref{eq:c26}. If one $|z_{lj}|$ is nonzero and
algebraic, then $\tau=0$ and $y$ belongs to the field generated
by the measured traces. If all $z_{lj}=0$, then $y=0$.
In particular algebraic moduli throughout suffice.
\end{prop}
\begin{proof}
For the pair with nonzero algebraic modulus, divide the trace
by $|z_{lj}|$. The result is $w_q+w_q^{-1}$ with
$w_q=(z_{lj}/|z_{lj}|)\exp(i\tau\log(q/T))$. Thus $w_q$ is
algebraic by its monic quadratic. Taking ratios against the
first prime gives three algebraic numbers
$\exp(i\tau\log(q_j/q_0))$. The same six exponentials argument
as in Lemma~\ref{lem:c25} gives $i\tau\in\Q$, hence $\tau=0$.

Write an element of $\mathrm{SU}(2)$ as
$\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)$
with $|a|^2+|b|^2=1$. The trace of the product of two such
matrices is $2\Re(aa'-b\bar b')$, a real bilinear form on
four coordinates. Thus the array $\tr(A_lB_j)$ is an array
of dot products in dimension four. When $\tau=0$ apply
Theorem~\ref{th:c23} with $9>2\cdot4$. When all $z_{lj}=0$
the entries above the diagonal vanish even at shift zero.
If $y\ne0$ this triangular array has rank nine, impossible.
\end{proof}

The choice of nine intervals is compatible with the deletion
bound of Theorem~\ref{th:c24}. Group the indices into disjoint
sets of nine. For large $B$ the number of groups exceeds
$10mH_*/B^2$, the upper bound on the number of deficient
intervals, still valid for fewer than four survivors. At least
one group therefore works for all its pairs. This counts
available primes only. A trace with unknown modulus gives
the sum of a complex number and its conjugate, but the
quadratic argument also uses their product $|z_{lj}|^2$.

\paragraph{The group variable.}
Let $\lambda:G\to\R$ be a continuous homomorphism with compact
kernel $K$ and a continuous central section
$\iota:\R\to G$ which is a homomorphism. Set
$\phi(g)=\iota(-\lambda(g))g$. Then
\[
          g=\iota(\lambda(g))\phi(g),\qquad \phi(g)\in K .
\]
Centrality makes $\phi$ a homomorphism, giving an isomorphism
of topological groups $G\simeq\R\times K$ with inverse
$(s,k)\mapsto\iota(s)k$. Thus a prime element $\theta_q$ of
length $\log q$ sends $(s,k)$ by right multiplication to
$(s+\log q,k\phi(\theta_q))$. On $H=\ker\delta$ the same
description uses $K\cap H$ since a continuous character
$\delta$ of finite order is trivial on the connected real
subgroup.

\begin{prop}\label{prop:c26_phase}
Let $R:G\to\mathrm U(2)$ be a continuous representation with finite determinant
image. If $R$ is irreducible, $R(\iota(t))=I$ for all $t$.
Otherwise, if this action is nontrivial, $R$ is diagonal in
a fixed unitary basis, with $R(\iota(t))=D_\tau(t)$ for
some $\tau\ne0$. In this latter case take $k$ distinct primes
$q$ at which $\tr R(\theta_q)$ is algebraic. Write
$\alpha_q=R(\phi(\theta_q))_{11}$. Then the subgroup
\[
 \left\{(n_q)_q\in\Z^k:
                  \prod_q\alpha_q^{n_q}\text{ is algebraic}\right\}
\]
has rank at most two.
\end{prop}
\begin{proof}
If all real translations act by scalars their squares equal
one by the determinant condition and connectedness, hence
the scalars are one. Otherwise one such unitary matrix has
distinct eigenvalues. Every $R(g)$ preserves its two orthogonal
eigenlines by centrality. The first diagonal character of
$\R$ has the form $\exp(i\tau t)$: the integration argument
for $P(t)$ in Lemma~\ref{lem:c25} gives an exponential and
unit modulus makes the exponent purely imaginary. The second
character is its inverse.

Each first eigenvalue $\alpha_q\exp(i\tau\log q)$ is algebraic,
since trace and determinant are algebraic. Three rationally
independent integer relations of the displayed kind would
therefore give three rationally independent real numbers
$x_j=\sum_q n_{jq}\log q$ with both $\exp(x_j)$ and
$\exp(i\tau x_j)$ algebraic. Independence follows by clearing
denominators and using unique factorization. The six exponentials
theorem again contradicts $\tau\ne0$.
\end{proof}

In particular an irreducible representation in this setting
recovers the entire prime matrix from the compact component.
Restricting the length does not identify those components.
Even at the level of group data, take $G=\R\times\mathrm{SU}(2)$
and projection onto the second factor. This representation
is irreducible since the diagonal subgroup and the matrix
interchanging the coordinate lines with a sign have no common
invariant line. At each length one may choose a diagonal
element of any prescribed trace in $[-2,2]$ independently.
This example imposes no arithmetic laws. It explains why
replacing compact translations by a common rotation in
\eqref{eq:c26} needs a separate justification.

\subsection{Trace concentration on finite quotients}
\label{sec:c27}
\sectionopening{In this subsection, we distinguish finiteness of
a quotient from finiteness of the compact image. We give a test
using concentration on intervals which may vary with the element of the finite
quotient. The estimate is uniform in the order of the quotient.}

Use $G=\R\times K$ as in Subsection~\ref{sec:c26}.
For an open subgroup $U$ of $G$, the real factor lies in $U$
by connectedness, and $U\cap K$ has finite index by the
finite subcover property for the cover by open cosets.
The action on the left cosets of $U$ has kernel
$N=\bigcap_{g\in G}gUg^{-1}$, an open normal subgroup since
there are only finitely many distinct stabilizers. In particular
\[
 G/(N\cap K)\simeq\R\times (K/(N\cap K)),\qquad
                   [K:N\cap K]=[G:N].
\]
The compact part on the right is finite. A statement about
primes of trivial compact component in this quotient therefore
tests membership in $N$. It need not test triviality in $K$.
For instance every open subgroup contains the identity component.

Let $R:K\to\mathrm U(2)$ be a continuous representation, let $\pi:K\to F$
be a continuous surjective homomorphism to a finite discrete group, and write
$\mu$ for invariant probability measure. Put
$Y(x)=|\tr R(x)|^2$. Projective image means image modulo scalar
matrices. We shall use the same definitions for the compact
determinant kernel by taking it in place of $K$.

\begin{prop}\label{prop:c27}
If the projective image is infinite, for every collection of
finite unions of closed intervals $E_f\subseteq[0,4]$ of total
length at most $\delta$ \emph{per quotient value}, one has
\begin{equation}\label{eq:c27}
 \mu\{x:Y(x)\in E_{\pi(x)}\}
                    \le \tfrac12+2\sqrt\delta .
\end{equation}
The constant $1/2$ cannot be decreased as $\delta\downarrow0$.
\end{prop}
\begin{proof}
The projective image of $\ker\pi$ is infinite, since its index
in the full image is finite. In the compact matrix group
$R(\ker\pi)$ take a convergent sequence of projectively
distinct matrices and multiply by the inverse of its limit.
Discarding a possible scalar term gives nonscalar matrices
tending to $I$. Diagonalize these by unitary matrices $U_n$,
passing to a subsequence with $U_n\to U$. After removing a
scalar the diagonal form is
$\diag(e^{it_n},e^{-it_n})$ with $0<|t_n|\to0$.
For each real $t$ take integers $k_n$ with $k_nt_n\to t$.
A subsequence of the removed scalar powers converges as well.
Thus in the basis $U$, for every $t$, the group $R(\ker\pi)$
contains a scalar multiple of $D(t)=\diag(e^{it},e^{-it})$.

Write $M=R(x)$ in this basis and $a(x)=|M_{11}|=|M_{22}|$.
Right translation by the corresponding kernel element preserves
the quotient value and measure. Consequently the probability on the
left of \eqref{eq:c27} equals the integral over $x$ of the
probability for uniform $t$ modulo $2\pi$ that
$|\tr(MD(t))|^2\in E_{\pi(x)}$. Indeed for each $t$ the
inner integral over $x$ is the original probability, and the
integrand with $D(t)$ is measurable without choosing the
kernel elements measurably.

The set $S=\{x:a(x)<1/2\}$ has measure at most $1/2$.
If it is nonempty fix $z\in S$. For $x\in S$, matrix
multiplication and unitarity give
\[
 a(zx)\ge\sqrt{1-a(z)^2}\sqrt{1-a(x)^2}-a(z)a(x)>1/2 .
\]
Thus $S$ and $zS$ are disjoint. Outside $S$, the variable
$|\tr(MD(t))|^2$ has the law of $4a(x)^2\cos^2 t$ by adjusting
the phase of $t$. The density of $\cos^2 t$ on $(0,1)$ is
$1/(\pi\sqrt{u(1-u)})$ by substitution on each quadrant.
The inverse dilation by $4a(x)^2\ge1$ gives a set of length
at most $\delta$. On the left half of $(0,1)$ the density
is bounded by $\sqrt2/(\pi\sqrt u)$ and on the right by its
reflection. For a set of length $b$ the integral of $u^{-1/2}$
is at most $2\sqrt b$, by moving the part outside $(0,b)$
into its gaps. Adding the two bounds gives at most
$4\sqrt\delta/\pi\le2\sqrt\delta$. This proves \eqref{eq:c27}.
For sharpness take the diagonal circle of $\mathrm{SU}(2)$
together with its coset by
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
The second coset has measure $1/2$ and trace zero.
\end{proof}

\begin{cor}\label{cor:c27}
Suppose the primitive form and compact parameter satisfy
the hypotheses \eqref{eq:projlaw} and \eqref{eq:projerr} of
Theorem~\ref{th:projatom}, including bounded good traces.
For each $f\in F$ suppose in addition that
\[
 W_{X,1}\big(\mathbf1_{\pi(x_p)=f} P(Y(x_p))\big)
 \longrightarrow
 \int_{\pi(x)=f} P(Y(x))\,d\mu(x)
\]
for every polynomial $P$. For averages over all fibres take the trivial quotient. Fix $\delta\ge0$ and a positive
integer $m$. For each $X,f$ choose at most $m$ closed intervals
in $[0,4]$ of total length at most $\delta$, with union
$E_{X,f}$. If
\[
 \limsup_{X\to\infty}
 W_{X,1}\big(\mathbf1_{|b_p|^2\in E_{X,\pi(x_p)}}\big)
                              >\tfrac12+2\sqrt\delta ,
\]
then all inverse roots of the good local polynomials are roots
of unity of bounded order and the cyclotomic integrality
conclusion of Theorem~\ref{th:projatom} holds.
\end{cor}
\begin{proof}
Pass to a sequence attaining the upper limit. After merging
overlaps and passing to a subsequence, the number of intervals
for each quotient value is fixed and all endpoints converge. Their
limiting unions $E_f$ still have length at most $\delta$.
By the first estimate in the proof of Theorem~\ref{th:projatom},
the weighted mean of $\big||b_p|^2-Y(x_p)\big|$ tends to
zero, using boundedness. For any fixed $\epsilon>0$ the
weight where this difference exceeds $\epsilon$ therefore
tends to zero. Else membership implies that $Y(x_p)$ lies
within $2\epsilon$ of the limiting union for large $X$.

Majorize the latter event for each quotient value by the continuous
function equal to one within $2\epsilon$, decreasing linearly
in the distance to zero at $3\epsilon$ and zero beyond
(use zero for the empty union). The moment hypothesis applies
to these functions: on scaling to $[0,1]$ a Lipschitz function
$g$ is approximated by the polynomial $\mathbb E g(Z/n)$ for
$Z$ binomial with parameters $n,u$, with uniform error at
most $\operatorname{Lip}(g)/(2\sqrt n)$ by the variance bound.
The total weights tend to one. Letting $\epsilon$ decrease to
zero thus bounds the upper limit by the left side of
\eqref{eq:c27}. The projective image must be finite.
The projective identity class has positive measure and gives
$Y=4$. Apply Theorem~\ref{th:projatom}.
\end{proof}

This test permits moving centers, including centers converging
to zero, without a fixed height bound. The number of intervals
per quotient value and the finite quotient are fixed before taking the
prime limit. In particular the existence of arbitrarily many
finite quotients does not by itself give the concentration
hypothesis or uniform convergence of the prime averages.

\subsection{A single mixed moment with a finite quotient}
\label{sec:c28}
\sectionopening{In this subsection, we replace the concentration
test of Corollary~\ref{cor:c27} by one mixed moment. We first
treat the signed trace on the determinant kernel. The centered
squared trace uses the action on traceless matrices and does
not require a choice of phase.}

Let $K$ be a compact group with invariant probability measure
and let $\pi:K\to F$ be a continuous surjective homomorphism onto a finite
group. Write $N=\ker\pi$. For a continuous unitary
representation $S$ of positive finite dimension let
$\chi_S=\tr S$. Use normalized invariant measure on $N$,
obtained by restricting and multiplying by $|F|$.

\begin{lem}\label{lem:c28}
For $x\in K$ the average of $\chi_S$ on $xN$ equals
$\tr(S(x)P_N)$, where $P_N$ projects orthogonally onto the
$N$-fixed vectors. If $S$ is irreducible, a single nonzero
such average forces $S$ to factor through $\pi$. The same
conclusion holds without irreducibility for a representation
into $\mathrm{SU}(2)$.
\end{lem}
\begin{proof}
The average of $S(n)$ over $N$ fixes each invariant vector
and has invariant range by translation. It annihilates their
orthogonal complement, since that complement is preserved by
each $S(n)$. This gives the formula. A nonzero average forces
a nonzero fixed space, stable under $K$ by normality. In the
irreducible case this is the whole space. In the special
unitary case any element fixing a unit vector acts on its
orthogonal line by its determinant, hence trivially.
\end{proof}

This applies directly on the compact determinant kernel in
Subsection~\ref{sec:c26} for a signed trace. The signed
average cannot be read from an absolute value comparison.
For that comparison we use Proposition~\ref{prop:c28}.

\begin{prop}\label{prop:c28}
Let $R:K\to\mathrm U(2)$ be a continuous representation and put $Y=|\tr R|^2$.
Suppose
\begin{equation}\label{eq:c28_norm}
                      \int_K (Y-1)^2=1.
\end{equation}
Then either every coset of $N$ has average $Y$ equal to one,
or $R$ modulo scalars factors through $\pi$. In the latter
case $Y$ is constant on each coset and is four on $N$.
\end{prop}
\begin{proof}
Let $S$ act by conjugation on the complex space $V$ of
traceless two-by-two matrices with the Hilbert--Schmidt
inner product. Its character is $Y-1$ by removing the scalar
line from the matrix space. Averaging conjugation by $S(x)$
on $\operatorname{End}(V)$ projects onto the commuting
endomorphisms by the averaging argument of Lemma~\ref{lem:c28}
applied to the whole group. The trace of the projection is
$\int_K|\chi_S|^2=1$. Thus only scalar endomorphisms commute,
and $S$ is irreducible, since otherwise projection onto a
proper nonzero invariant subspace would also commute.
A nonzero coset average of $Y-1$ therefore makes $S$ trivial
on $N$. A matrix commuting with every traceless matrix is
scalar, as one sees by testing a diagonal matrix with distinct
entries and the two off-diagonal matrix units. This proves
the assertion, since scalar multiples of modulus one preserve
absolute traces.
\end{proof}

\begin{thm}\label{th:c28}
Make the assumptions of Theorem~\ref{th:projatom} up to and
including \eqref{eq:projlaw} and \eqref{eq:projerr}, writing
$K,R$ for its group and representation. Suppose for some
function $L:F\to\C$ we have the single joint limit
\begin{equation}\label{eq:c28_mixed}
 W_{X,1}\big(L(\pi(x_p))(|b_p|^2-1)\big)
 \ \longrightarrow\ \int_K L(\pi(x))(Y(x)-1)\,d\mu(x)\ne0 .
\end{equation}
Then the Hecke eigenvalues of the primitive form and its
degeneracy lifts are cyclotomic integers. In the nonmonomial
case the projective parameter factors through $\pi$.
\end{thm}
\begin{proof}
The monomial assertion follows from the quadratic self-twist
case of Theorem~\ref{th:polyhedral}. In the nonmonomial case
we prove \eqref{eq:c28_norm} before assuming any finiteness.
Use \eqref{eq:highermean} at $i=2$, $l=1$, where
$T_2(|b_p|^2-2)=(|b_p|^2-1)^2$. As in the nonmonomial
calculation of Theorem~\ref{th:projatom}, this needs only
cuspidality of the second symmetric power. Bounded good traces
and unit determinant modulus bound the inverse roots uniformly
at large primes, so the terms with $k\ge2$ there are dominated
after summation over $k$ by a constant times $\ell_p/p^2$.
Each fixed prime contributes a vanishing tail by the local
bound used in that calculation. Consequently
$W_{X,1}((|b_p|^2-1)^2)\to1$.
The weighted mean of $\big||b_p|^2-Y(x_p)\big|$ tends to zero
by \eqref{eq:projerr} as in Corollary~\ref{cor:c27}.
The variables are bounded, so \eqref{eq:projlaw} gives
\eqref{eq:c28_norm}.

Decomposing the integral in \eqref{eq:c28_mixed} over the
cosets gives a nonzero coset average of $Y-1$. Apply
Proposition~\ref{prop:c28}. There is now an atom at four of
mass at least $1/|F|$, and Theorem~\ref{th:projatom} applies.
\end{proof}

The group in this argument can be enlarged if the quotient value is
given separately. For example, suppose the prime elements lift
to a compact group mapping onto $K$ and onto $F$. Pull back
$R$ to that group, using its invariant probability measure.
The pushforward to $K$ is invariant by surjectivity and hence
is its invariant probability measure (integrate a continuous
function of $xy$ against the two probabilities in either order).
The marginal moments are unchanged. The mixed limit must
still hold for the lifted elements. In particular, counting
primes in each fibre gives only the averages of the quotient value
alone. If the quotient value is independent of $Y$ in the limiting
law and $\int_K Y=1$, the mixed integral is zero.

In contrast to Proposition~\ref{prop:matrix}, this criterion
does not assume a profinite approximation to the signed
trace. It assumes the compact comparison and a nonzero
joint moment. Neither the existence of a quotient nor a
correlation with a character of an unspecified compact group
establishes \eqref{eq:c28_mixed}.

\subsection{Approximation by algebraic numbers of unrestricted degree}
\label{sec:c29}
\sectionopening{In this subsection, we give another sufficient
condition for a nonzero atom in Theorem~\ref{th:projatom}.
The data consist of two averages over algebraic approximations
to local parameters. We allow the degrees to grow and do not
assume that the given traces are algebraic.}

For a nonzero algebraic number $u$ of degree $d$ write
$A\prod_{j=1}^d(X-u_j)$ for its primitive irreducible
polynomial over $\Z$, with $A>0$. Put
\[
 h(u)=\frac{\log A+\sum_j\log^+|u_j|}{d},\qquad
 M(u)=\frac1d\sum_j |2+u_j+u_j^{-1}|,
 \qquad \log^+ t=\max(0,\log t).
\]
The expression arises from the ratio of the two inverse roots,
since $|b_p|^2=2+\alpha_p/\beta_p+\beta_p/\alpha_p$
at good primes. The approximations below need not equal this
ratio.

\begin{lem}\label{lem:c29}
For $d\ge2$ one has
\[
 M(u)\ge 2-4h(u)-
 2\sqrt{\frac{2h(u)+(1+\log d)/d}{1-1/d}} .
\]
\end{lem}
\begin{proof}
Set $r_j=\min(|u_j|,|u_j|^{-1})$ and
$z_j=r_ju_j/|u_j|$. For $i\ne j$,
\[
 \frac{|u_i-u_j|}{\max(1,|u_i|)\max(1,|u_j|)}
                   \le |1-z_i\bar z_j|.
\]
When the moduli are on opposite sides of one this is equality.
On the same side the left side equals $|z_i-z_j|$, and the
difference of the squared sides is
$(1-|z_i|^2)(1-|z_j|^2)$ in favor of the right side.
The nonzero integer discriminant has absolute value
$A^{2d-2}\prod_{i<j}|u_i-u_j|^2$. For example its integrality
follows by taking the resultant determinant of the polynomial
and its derivative and dividing by $A$ up to sign: the leading
column is divisible by $A$, and evaluation at the roots gives
the displayed product. Hence
\[
 \sum_{i\ne j}\log|1-z_i\bar z_j|\ge-2d(d-1)h(u).
\]
For $0<s<1$, $|1-sw|^2-s|1-w|^2=(1-s)(1-s|w|^2)\ge0$
when $|w|\le1$. The diagonal logarithms at radius $s$ are
at least $\log(1-s)$. Thus the absolutely convergent logarithm
series gives
\begin{align*}
 s\left|\sum_j z_j\right|^2
 &\le\sum_{k\ge1}\frac{s^k}k\left|\sum_j z_j^k\right|^2
 =-\sum_{i,j}\log|1-s z_i\bar z_j|\\
 &\le2d(d-1)h(u)-\tfrac12d(d-1)\log s-d\log(1-s).
\end{align*}
Set $s=1-1/d$ and use $-\log s\le1/(d-1)$.
Finally, with $\theta_j=\arg u_j$,
\[
 |2+u_j+u_j^{-1}|=|1+u_j|^2/|u_j|
 \ge 2+2\Re z_j-2(1-r_j).
\]
Since $1-r_j\le|\log|u_j||$, their sum is at most $2dh(u)$:
the sum of the negative parts of the logarithms is at most
$\log A+\sum_j\log^+|u_j|$ by the nonzero integral constant
term. Averaging proves the claim.
\end{proof}

\begin{thm}\label{th:c29}
Under the compact comparison assumptions of Theorem~\ref{th:c28}
before \eqref{eq:c28_mixed}, take an unbounded sequence of
intervals $X$ and subsets of their good primes of $W_{X,1}$
weight bounded below by a positive constant. Write $\mathbb E_X$
for the restricted weights normalized to probability. Suppose
$|b_p|^2\ge c>0$ on the subsets and nonzero algebraic numbers
$u_{X,p}$ satisfy, writing $u=u_{X,p}$,
\[
 \mathbb E_X\big|\,|b_p|^2-(2+u+u^{-1})\big|\longrightarrow0,
 \qquad \limsup_X\mathbb E_X h(u)\le h_0,\qquad
 \limsup_X\mathbb E_X M(u)<2-4h_0-2\sqrt{2h_0}.
\]
Then the conclusion of Theorem~\ref{th:projatom} holds.
\end{thm}
\begin{proof}
If the degrees tend to infinity in probability, restrict to
$d\ge D\ge2$. Lemma~\ref{lem:c29} and Cauchy--Schwarz give
\[
 \liminf_X\mathbb E_X M(u)
 \ge 2-4h_0-2\sqrt{\frac{2h_0+(1+\log D)/D}{1-1/D}},
\]
since $M$ is nonnegative on the discarded set and
$(1+\log d)/d$ decreases. Sending $D$ to infinity contradicts
the strict inequality. Thus on a subsequence some bounded
degrees have positive lower weight. The bounded mean height
allows us to retain positive lower weight with $h(u)$ bounded
as well, by Markov's inequality. Only finitely many $u$ remain:
every coefficient of their primitive polynomial has modulus
at most $2^d\exp(dh(u))$ by expansion.

Pass to a further subsequence with one fixed $u$ of positive
lower weight. The mean approximation and the lower bound on
$|b_p|^2$ imply that $y=2+u+u^{-1}$ is real and at least $c$.
For every fixed neighborhood of $y$, the full interval weight
of $|b_p|^2$ in that neighborhood has a common positive lower
limit along this subsequence, by Markov's inequality. By
\eqref{eq:projerr} the same holds for $Y(x_p)$, using first
a smaller neighborhood. Hence $y\in[0,4]$, and
\eqref{eq:projlaw} gives an atom at $y$: apply the continuous
majorants of Corollary~\ref{cor:c27} and shrink the neighborhood.
Theorem~\ref{th:projatom} now applies.
\end{proof}

For instance $h_0=1/16$ and $\limsup_X\mathbb E_X M(u)\le1$
suffice. The strict gap in the conjugate average is substantive.
The primitive $n$th roots $\exp(2\pi i/n)$ for prime $n$ have
height zero and $M=2-2/(n-1)$, since all nonidentity $n$th
roots are conjugate (apply Eisenstein at $n$ after translating
the cyclotomic polynomial by one). Their powers with exponent
prime to $n$ can approximate any desired point of the circle.
Thus small height alone gives no comparable restriction on the
chosen complex value. We have no proof of the required two
averages for the arithmetic parameters.

\subsection{A finite set of split primes for the field argument}
\label{sec:c30}
\sectionopening{In this subsection, we separate finite generation
from the removal of transcendence in Theorem~\ref{th:c6_split}.
A uniform cutoff reduces the latter step to a fixed finite set
of split primes. Each requires only a sequence of individual
power comparisons with a growing allowance for $n/H$.}

Use the samples $c_q=\mathbf1_{\{\psi(q)=1\}}b_q$ on
$\mathcal P$ of Subsection~\ref{sec:c6_split}. Assume
Hypothesis~\ref{hyp:one} for these samples. Fix its constant
$C$ at $A=4096$ and set
\[
 \mathcal B=\{q\in\mathcal P:\ \psi(q)=1,\quad
                               \log q\le\exp C\}.
\]
The cutoff concerns the generating primes only. Other primes
are still used for comparisons.

\begin{lem}\label{lem:c30}
For every auxiliary field $k$ of Subsection~\ref{sec:r2_aux}
one has
\[
 k(c_q:q\in\mathcal P)=k(c_q:q\in\mathcal B).
\]
If all the $c_q$ for $q\in\mathcal B$ are algebraic, then
already under Hypothesis~\ref{hyp:one} alone
\begin{equation}\label{eq:c30_field}
 \Q(c_q:q\in\mathcal P)=\Q(c_q:q\in\mathcal B).
\end{equation}
\end{lem}
\begin{proof}
In Lemma~\ref{lem:linone} at $R=1$ the upper bound is precisely
the one from Hypothesis~\ref{hyp:one} at $4096$, independently
of the ultrafilter and of the intermediate field. Take
$k'=k(c_q:q\in\mathcal B)$. If $p$ is the least prime in
$\mathcal P$ with $c_p\notin k'$, then $\ell_p>\exp C$,
since nonsplit samples are zero. At $s=1$ all samples with
$\ell_q\le\ell_p-1$ belong to $k'$. Taking $V=U_p=k'$
as in Lemma~\ref{lem:r2_fg} gives $\ell_p\le\exp C$,
a contradiction.

Now let $E=\Q(c_q:q\in\mathcal B)$ be a number field.
The first equality puts every $c_p$ in the finite extension
$kE$ of $k$ for every choice of ultrafilter.
If $c_p$ were transcendental, Lemma~\ref{lem:descent} could
keep this particular $c_p$ transcendental over $k$. Thus all
$c_p$ are algebraic. A rational basis of $E$ spans $kE$
over $k$: its $k$-span is a finite-dimensional subalgebra of
a field, and multiplication by any nonzero element is injective
and hence surjective there. If $c_p\notin E$, adjoining it to
the basis gives a rationally independent algebraic family
which is dependent over $k$, again contradicting
Lemma~\ref{lem:descent}.
\end{proof}

\begin{thm}\label{th:c30}
Assume also Hypothesis~\ref{hyp:flag} for the $c_q$.
For each $p\in\mathcal B$ suppose there are sequences of
positive integers $r_j\to\infty$, real $A_j\to\infty$,
cutoffs $X_j\ge2$, tolerances $\eta_j>0$ and bounds on the
exceptional terms $E_j\ge0$ such that
\begin{equation}\label{eq:c30_budget}
                        E_j/X_j^{1/8}\longrightarrow\infty .
\end{equation}
For each fixed $j$ suppose the following is impossible
along a sequence \eqref{eq:full} with $L=1$, $n\le A_jH$:
\[
 \begin{gathered}
 U\subset[-2^{n/2},2^{n/2}],\qquad
 N_0(U,y_{p,r_j})=|U|=e^H,\\
 \#\{q\in\mathcal P:q\le X_j,\ N_0(U,c_q)>e^{\eta_jH}\}
                                                       \le E_j .
 \end{gathered}
\]
Then \eqref{eq:c30_field} holds and its common field is a
number field.
\end{thm}
\begin{proof}
If $x=c_p$ for some $p\in\mathcal B$ is transcendental,
choose $k$ preserving its transcendence by
Lemma~\ref{lem:descent}. By Lemma~\ref{lem:c30} we can
extend $\{x\}$ to a transcendence basis of the sample field
over $k$ using just the other generators in $\mathcal B$:
successively adjoin a generator if it remains transcendental
over those already taken. Let $k'$ be generated over $k$ by
the basis elements other than $x$.

Use the denominator argument of Theorem~\ref{th:c6_split}
through Theorem~\ref{th:jumps}, before any power comparisons.
Its ingredients are finite generation, Propositions~\ref{prop:r2_I}
and~\ref{prop:r2_II} and the numerator degree bound there.
It gives a finite-dimensional $k'$-space $W$ and a constant
$D$ such that at most $DX^{1/8}$ samples up to $X$ lie
outside $W$ for every $X\ge2$. Both are fixed before $j$.
For all sufficiently large $j$ we have
\[
 A_j\ge4096(1+\dim_{k'}W),\qquad E_j\ge D X_j^{1/8}.
\]
If $y_{p,r_j}\notin W$, use the zero-kernel construction of
Lemmas~\ref{lem:r2_exact} and~\ref{lem:r2_scalar} with
$V_0=k'$, $V_1=0$, auxiliary space $W$ and
$R_0=R=1+\dim_{k'}W$. For each of the finitely many $c_q$
in $W$ below this cutoff the multiplication rank modulo $W$
is zero, so the construction works for the fixed tolerance
$\eta_j$. It gives the forbidden sequence. Hence
$y_{p,r_j}\in W$ for all large $j$.
But these are monic polynomials of degrees $r_j$ in $x$ by
the split recurrence in Theorem~\ref{th:c6_split}.
A subsequence of strictly increasing degrees gives linearly
independent elements over $k'$, a contradiction. Apply
Lemma~\ref{lem:c30}.
\end{proof}

For example, writing $T_j=p^{r_j}$, the choices
$X_j=T_j^2$ and $E_j=T_j^{1/2}$ leave a factor $T_j^{1/4}$
in \eqref{eq:c30_budget}. For $X_j=K_jT_j$ and
$E_j=T_j^\gamma$ it suffices that
$K_j=o(T_j^{8\gamma-1})$. In particular $(*)_p$ for each
$p\in\mathcal B$ suffices: at $A_j=j+2$ fix its $K_j$
first and then take an allowed $r_j$ large enough that
$T_j^3/K_j\ge j^8$, with $\gamma=1/2$ and a constant
factor $1/2$ in the bound. The construction takes the box
limit separately for each fixed $j$.

This reduction does not bound $C$ numerically. It does not
remove the initial sampling estimates, and it concerns only
the split sample field. To pass from that field to the
remaining primes of $\mathcal T$ the last part of
Theorem~\ref{th:c6_split} still needs a comparison there.

\subsection{A rate for prime averages from a one-sided inequality}
\label{sec:c31}
\sectionopening{In this subsection, we give a sufficient energy
estimate for a uniform rate on Lipschitz tests. We recover the
lower bound by averaging a positive test in the length variable.
This avoids assuming a separate prime number theorem with a
power saving. The one-sided inequality itself has a strong
consequence for the zeros of the zeta function.}

Let $G=\R\times K$ with $K$ a compact subgroup of $\mathrm U(m)$.
Use the sum of the ordinary distance and the Euclidean matrix
distance, which is invariant under multiplication on either
side. Write $\lambda$ for length and $dx$ for Lebesgue measure
times invariant probability measure. At each rational prime
$q$ take a probability measure $\nu_q$ on $\lambda=\log q$.
Set
\[
 m(F)=\int_G F(x)\,dx,\qquad m_1(F)=\int_G e^{\lambda(x)}F(x)\,dx,
 \qquad
 P_z(F)=\sum_q\frac{\log q}{q}\int F(yz^{-1})\,d\nu_q(y).
\]
Write $X=\lambda(z)$. All functions below are supported on
bounded length intervals.

\begin{hyp}\label{hyp:c31}
For each fixed $b\ge1$ and all sufficiently large $X$, assume
that nonnegative Lipschitz functions $\phi,\alpha$ supported
respectively in $|\lambda|\le1$ and $|\lambda-X|\le b$ satisfy
\begin{align}
 \sum_{|\log q-X|\le b}\log q
 \iint e^{\lambda(x)}\phi(x)\alpha(xy)\,dx\,d\nu_q(y)
 \le{}&m(\phi)m_1(\alpha)+m_1(\phi)m(\alpha)
 \notag\\[-2pt]
 &+\mathcal E(\phi)+\mathcal E(\alpha).
 \label{eq:c31_cross}
\end{align}
For either function $f$, with corresponding center $\xi=0$
or $X$, assume that $0\le f\le h$ and Lipschitz constant at
most $hN$, $h>0$, $N\ge1$, imply
\begin{equation}\label{eq:c31_energy}
 0\le\mathcal E(f)\le C_b h^2 e^\xi
             \operatorname{vol}\{f\ne0\}\log(2+N).
\end{equation}
\end{hyp}

\begin{thm}\label{th:c31}
Assume Hypothesis~\ref{hyp:c31}. Put $d=1+2m^2$.
For every $0<c<1/(d+2)$ and $b\ge1$ we have
\begin{equation}\label{eq:c31_rate}
 |P_z(g)-m(g)|\ll_{b,c,K} Q e^{-cX}
\end{equation}
for real $Q$-Lipschitz $g$ supported on $|\lambda|\le b$,
uniformly in $z$ with $X\ge0$. Constants may also depend
on the bounds in the hypothesis.
\end{thm}
\begin{proof}
\proofstep{A localized test}
Write $V(r)$ for the volume of the open ball of radius $r$
about the identity. For $0<r<1/2$,
\[
 V(r)\ll_d V(r/2),\qquad V(r/2)\gg_{d,K}r^d .
\]
Indeed the metric is within a factor $\sqrt2$ of the ambient
Euclidean metric in dimension $d$. Partition an enclosing cube
of side $2r$ into cubes of side at most $r/(4\sqrt d)$ and
choose a point in each nonempty intersection with the ball.
Balls of radius $r/2$ about these points cover it. The same
construction on $[-1,1]\times K$ uses $O_{d,K}(r^{-d})$
points, proving the lower bound by translation invariance.

Take $0\le F\le1$ of Lipschitz constant at most one supported
in $|\lambda|\le b$. Put
\[
 \phi(x)=h(1-\operatorname{dist}(x,1)/r)_+,\qquad
 \alpha(u)=e^{X-\lambda(u)}F(uz^{-1}).
\]
We have $m(\phi)\ge hV(r/2)/2$ and $m_1(\phi)\le e^r m(\phi)$.
Also $m_1(\alpha)=e^Xm(F)$, and $\alpha$ is bounded and
Lipschitz with constants depending only on $b$, since the
exponential multiplier can be capped at $e^b$.
Thus $m(\alpha)\ll_b1$ and the two energies are bounded by
$O_b(h^2 V(r)\log(2+1/r))$ and $O_b(e^X)$.
For $\lambda(y)=\log q$ the integrand on the left of
\eqref{eq:c31_cross} is
$e^X\phi(x)F(xyz^{-1})/q$.
On the support of $\phi$ the last factor is at least
$F(yz^{-1})-r$. Dividing by $e^Xm(\phi)$ gives
\[
 P_z(F)\le m(F)+r W_b(X)+O_b\left(e^{-X}
       +he^{-X}\log(2+1/r)+\frac1{hV(r/2)}\right),
\]
where $W_b(X)=\sum_{|\log q-X|\le b}(\log q)/q\ll_b 1+X$
by counting all integers. Choose $h=e^{X/2}V(r/2)^{-1/2}$
and $r=e^{-X/(d+2)}$. We obtain the one-sided bound
\begin{equation}\label{eq:c31_upper}
 P_z(F)-m(F)\ll_b (1+X)e^{-X/(d+2)} .
\end{equation}
This argument is for large $X$. Increasing the constant covers
bounded $X\ge0$ by the same elementary count.

\proofstep{The missing mass}
Take $f(u)=(1-|u|)_+$ on the line and apply
\eqref{eq:c31_upper} to $f\circ\lambda$. For
$c<c_1<1/(d+2)$ choose $C$ so that
\[
 D(X)=1-\sum_q\frac{\log q}{q} f(\log q-X)+Ce^{-c_1X}
 \ge0\qquad (X\ge0).
\]
We claim $\int_0^\infty e^{cX}D(X)\,dX<\infty$.
For $\Re s>0$ its Laplace transform equals
\begin{equation}\label{eq:c31_lap}
 \frac1s+\frac C{s+c_1}
 -\left(\int_{-1}^1 f(u)e^{su}\,du\right)
       \sum_q(\log q)q^{-1-s}+E(s),
\end{equation}
where $E$ is entire: extending each translated bump to
negative $X$ adds only bounded intervals for $q<e$.
All exchanges are absolutely convergent. For $\Re s>0$
the prime series is
\[
 -\frac{\zeta'}{\zeta}(1+s)
 -\sum_q\sum_{j\ge2}(\log q)q^{-j(1+s)}
\]
by logarithmic differentiation of the absolutely convergent
Euler product. The double sum is holomorphic for $\Re s>-1/2$
by local uniform absolute convergence. The formula
\[
 \zeta(w)=\frac{w}{w-1}
    -w\int_1^\infty (t-\lfloor t\rfloor)t^{-w-1}\,dt
\]
follows by integrating the counting function for $\Re w>1$
and continues it to $\Re w>0$. For $0<w<1$ both terms
are nonpositive and the first is negative. Hence
\eqref{eq:c31_lap} is holomorphic near the real interval
$[-c,1]$, with the pole at zero canceled by $\int f=1$.

The continued transform gives convergence here since
$D\ge0$. If the real abscissa of convergence
$\sigma$ were in $[-c,0]$, choose a disc of analyticity about
$\sigma$ of radius $\epsilon>0$. At $s_0=\sigma+\epsilon/4$
the Taylor coefficients in the variable $s_0-s$ are
$\int_0^\infty X^j e^{-s_0 X}D(X)\,dX/j!$, by differentiation
inside the convergence region and uniqueness of continuation
along the real axis. Evaluating at $s_0-s=\epsilon/2$ and
summing by monotone convergence gives convergence to the left
of $\sigma$, a contradiction. This proves the claim.

\proofstep{Signed tests}
Put $B=b+1$ and $M(u)=\int_{-B}^B f(u-t)\,dt$. This function
equals one on $[-b,b]$, vanishes outside $[-b-2,b+2]$ and
is Lipschitz. For $X>B$,
\[
 m(M\circ\lambda)-P_z(M\circ\lambda)
 =\int_{-B}^B (D(X+t)-Ce^{-c_1(X+t)})\,dt
 \ll_{b,c} e^{-cX}
\]
as an upper bound, by the exponential integral just proved.
For $Q=1$ we have $|g|\le2b+1$ by comparison with a point
outside its support at the same compact coordinate. Apply
\eqref{eq:c31_upper} after constant rescaling to both
$(2b+1)M\circ\lambda\pm g$. Subtracting the majorant with
the preceding bound proves \eqref{eq:c31_rate}. Scaling gives
the assertion for $Q>0$, and $Q=0$ forces $g=0$.
\end{proof}

\begin{cor}\label{cor:c31}
Hypothesis~\ref{hyp:c31} implies that $\zeta(w)$ has no zero
with $\Re w>1-1/(d+2)$.
\end{cor}
\begin{proof}
Apply \eqref{eq:c31_rate} to the triangular bump. The integral
of $1-\sum_q(\log q)f(\log q-X)/q$ against $e^{-sX}$ is
holomorphic for $\Re s>-1/(d+2)$. Its expression is
\eqref{eq:c31_lap} without $C/(s+c_1)$. The bump transform
$2(\cosh s-1)/s^2$ vanishes only at nonzero integral multiples
of $2\pi i$ in this region. Replace $f(u)$ by $f(u/a)/a$
for $1<a<2$ if necessary, choosing $a$ to avoid a zero at
the given point. The changed endpoint correction remains
entire. A zero of $\zeta(1+s)$ would give an uncanceled pole
of the logarithmic derivative, which is impossible.
\end{proof}

For a test of Lipschitz constant $Q^A$ and desired error
$Q^{-B}$, \eqref{eq:c31_rate} suffices once
$e^X\ge C Q^{(A+B)/c}$ for a suitable constant $C$.
This accounts for a polynomial separation of scales for
Lipschitz tests.

\begin{cor}\label{cor:c31_cells}
Assume Hypothesis~\ref{hyp:c31}. For $0<\rho\le1$ partition
$[-b,b]\times K$ by cutting each real and imaginary matrix
coordinate into half-open intervals of width $\rho$.
The grid origins can be chosen independently of $X,z$ so that
for every $0<c<1/(d+2)$,
\[
 \sum_{\text{cells }A}|P_z(\mathbf1_A)-m(\mathbf1_A)|
 \ll_{b,c,K} (\rho^{-1}e^{-cX})^{1/3}.
\]
\end{cor}
\begin{proof}
Choose the origins uniformly modulo $\rho$. For
$\eta_j=2^{-j}\rho$, $j\ge1$, let $L_j$ be the probability
on $K$ of a matrix within $\eta_j$ in some coordinate of a cut.
For each matrix the probability over origins of this event
is at most $2(d-1)2^{-j}$ by a union bound. Thus
$\mathbb E\sum_{j\ge1}2^{j/2}L_j\ll_d1$. Fix origins for which
this sum is at most twice its expectation. By rounding up to
a dyadic scale the corresponding exceptional probability at
any $0<\eta\le\rho/2$ is $O_d((\eta/\rho)^{1/2})$.

Let $g$ have arbitrary values in $[-1,1]$ constant on each cell
and vanish outside the slab. The upper and lower envelopes
\[
 g^+(x)=\sup_{w\in G}(g(w)-2\operatorname{dist}(w,x)/\eta),
 \qquad g^-=-(-g)^+
\]
bound $g$ on either side, are $2/\eta$-Lipschitz and vanish
outside $|\lambda|\le b+1$. Points farther than $\eta$ cannot
improve the value at $w=x$. Hence the envelopes agree with $g$
except within $\eta$ of a slab endpoint or above the exceptional
matrices in the enlarged slab. Their integrals differ by
$O_{b,d}((\eta/\rho)^{1/2})$. Positivity and
\eqref{eq:c31_rate} now give
\[
 |P_z(g)-m(g)|\ll_{b,c,K}(\eta/\rho)^{1/2}+e^{-cX}/\eta .
\]
Choose the cell values to be the signs of the discrepancies
and take $\eta=\rho(e^{-cX}/\rho)^{2/3}$ if this is at most
$\rho/2$. Otherwise the asserted bound follows from the
uniformly bounded mass on the slab, obtained by applying
\eqref{eq:c31_rate} to a fixed Lipschitz majorant.
\end{proof}

In particular, at width $\rho=Q^{-A}$ with $A,B>0$, $Q\ge1$,
a total error $O(Q^{-B})$ follows for $e^X\ge Q^{(A+3B)/c}$.
This choice of cuts uses the freedom to shift the grid.
Neither
\eqref{eq:c31_cross} nor its arithmetic realization follows
from the compact representation alone.

\subsection{The height difference for two disjoint tests}
\label{sec:c32}
\sectionopening{In this subsection, we reduce the crossing
inequality \eqref{eq:c31_cross} to a lower bound for a local
rank loss and an upper bound for its integral. We prove the
upper bound for rational subspaces and give a sufficient
approximation criterion. The missing arithmetic ingredient is the
simultaneous realization of these bounds for the prime measures.}

Fix $\phi,\alpha,X,b$ as in Hypothesis~\ref{hyp:c31} with
$X>3b+1$. Write $S=\{q:|\log q-X|\le b\}$, with $q$ prime,
and put
\[
 I(y)=\int_G e^{\lambda(x)}\phi(x)\alpha(xy)\,dx,\qquad
 \beta=\phi+\alpha=\max(\phi,\alpha).
\]
For $\lambda(y)=\log q$, $q\in S$, a point in the support of
$\phi$ can meet the support of $\alpha$ by translation by
$y^k$, $k\in\mathbb Z$, only for $k=1$. Indeed, for $k\le0$
the new length is at most one and for $k\ge2$ it is at least
$2(X-b)-1>X+b$.

\begin{prop}\label{prop:c32}
Take $w>m(\beta)$. Suppose that $U,V$ belong to a lattice
with modular rank $r$ and nonnegative height $H$. Associate
$U,V,U\wedge V$ respectively to $\phi,\alpha,\beta$ and
denote them by $U_f$. Assume
\begin{align}
 r(U_f)&=1-m(f)/w,\notag\\
 wH(U_f)&=(w-m(f))m_1(f)+\mathcal E(f)
 \label{eq:c32_ht}
\end{align}
where $\mathcal E(\beta)\ge0$. Let $(\Omega,\mu)$ be a
measure space with disjoint measurable sets $\Omega_q$ for
$q\in S$. On $\Omega_q$ let $o_q$ be measurable, positive
and finite, and suppose $y_q$ sends $o_q\,d\mu$ there to
$\nu_q$. At depth $a>0$ write $R_v(a)$ for the rank of the
join of the two reductions at $v$. Assume a nonnegative
measurable $\ell$ satisfies
\begin{align}
 a(1-R_v(a))&\le\ell(v)\quad\text{for all }a>0
                 \text{ at almost every }v,\notag\\
 \int_\Omega\ell\,d\mu
 &\le H(U)+H(V)-H(U\wedge V)-H(U\vee V).
 \label{eq:c32_loss}
\end{align}
For almost every $v\in\Omega_q$ suppose that
\begin{equation}\label{eq:c32_local}
 \limsup_{a\to\infty}wa(1-R_v(a))
 \ge o_q(v)\log q\,I(y_q(v)).
\end{equation}
Then \eqref{eq:c31_cross} holds. In the height formula it
suffices to have upper bounds for the two individual heights
and a lower bound for the height of the meet.
\end{prop}
\begin{proof}
Modularity gives $r(U\vee V)=1$ since $m(\beta)=m(\phi)+m(\alpha)$.
At each relevant place the loss per unit of $o_q\,d\mu$ is
bounded by $\ell(v)/o_q(v)$. Thus
\[
 \sum_{q\in S}\log q\int I\,d\nu_q
 \le w\sum_{q\in S}\int_{\Omega_q}
        \frac{\ell(v)}{o_q(v)}o_q(v)\,d\mu(v)
 \le w\int_\Omega\ell\,d\mu .
\]
There is no need to choose a measurable depth. Substitute
\eqref{eq:c32_loss} and \eqref{eq:c32_ht}, using additivity of
$m_1$ on the sum. The resulting upper bound is
\[
 m(\phi)m_1(\alpha)+m(\alpha)m_1(\phi)
 +\mathcal E(\phi)+\mathcal E(\alpha)
 -\mathcal E(\beta)-wH(U\vee V).
\]
Dropping the last two terms proves the assertion.
\end{proof}

A sufficient condition for \eqref{eq:c32_loss} uses a nonnegative
measurable function $T_v(t)$ of place and depth. Let $F$ be
the sum of the two integral subobjects before saturation and
$F^{\rm sat}$ the integral subobject of their generic join.
Suppose the height $h$ on integral subobjects satisfies
\[
 h(F)=H(U)+H(V)-H(U\wedge V),\qquad
 h(F^{\rm sat})=H(U\vee V).
\]
Assume the local rank formula
$aR_v(a)=\int_0^a(1-T_v(t))\,dt$ at almost every place for
all $a>0$. The full generic rank is one, so the local
length of $F$ is $\ell(v)=\int_0^\infty T_v(t)\,dt$ in this
description. Assume it is integrable and the corresponding
length for $F^{\rm sat}$ is zero. If height minus integrated
local length does not increase upon saturation, then
\[
 a(1-R_v(a))=\int_0^a T_v(t)\,dt\le\ell(v),\qquad
 h(F^{\rm sat})\le h(F)-\int_\Omega\ell\,d\mu .
\]
These are precisely the required bounds. Nonnegativity
of the remaining height alone suffices if one only needs
the final crossing inequality, since one may then discard
the join height throughout.

To compare the local condition with an excess calculation,
suppose reduction preserves individual ranks and local rank is
modular. Then the excess of the first reduction over its
intersection with the second, multiplied by $a$, is
$E_v(a)=a(R_v(a)-r(V))$. Consequently
\[
 a\,m(\alpha)-w E_v(a)=wa(1-R_v(a)).
\]
An eventual identity of the left side with
$o_q(v)\log q\, I(y_q(v))$ suffices for \eqref{eq:c32_local}.
In particular the order multiplies the logarithm exactly once.

\begin{lem}\label{lem:c32}
Let $U,V$ be rational subspaces spanning $\Q^n$, with
$r(U)=\dim(U)/n$. For a subspace $T$ let $L_T=T\cap\mathbb Z^n$
and let $H(T)$ be $1/n$ times the logarithm of the Euclidean
covolume of $L_T$ in its span, with covolume one in dimension
zero. Put
\[
 R_q(k)=\frac{\log|\operatorname{im}(L_U+L_V
                 \longrightarrow(\mathbb Z/q^k\mathbb Z)^n)|}
                    {nk\log q}\qquad(k\ge1).
\]
For every finite set of primes $S$,
\begin{equation}\label{eq:c32_lat}
 \sum_{q\in S}\sup_{k\ge1}k\log q\,(1-R_q(k))
 \le H(U)+H(V)-H(U\cap V).
\end{equation}
\end{lem}
\begin{proof}
Set $L=L_U+L_V$ and $D=[\mathbb Z^n:L]$. The quotient
$\mathbb Z^n/(L+q^k\mathbb Z^n)$ has order dividing both
$D$ and $q^{kn}$. Its logarithm divided by $n$ is exactly
$k\log q\,(1-R_q(k))$. Summing therefore contributes at most
$(\log D)/n$.

Take a basis $B$ of $L_{U\cap V}$ and extend it separately to
bases $(B,C)$ and $(B,F)$ of $L_U$ and $L_V$. These extensions
exist because the two quotients embed in free abelian groups
after clearing denominators of rational projections with kernel
$U\cap V$. Subgroups of $\mathbb Z^n$ are free by induction,
lifting a generator of the image in the first coordinate and
adjoining a basis of the kernel. Thus $(B,C,F)$ is a basis of
$L$ by spanning and dimension. Orthogonally project $C,F$
off $B$. The volume of their combined projected list is at most
the product of their projected volumes, since in computing the
second volume by successive orthogonal projections, removing
the first list as well can only shorten each vector. Hence
\[
 D\,\operatorname{covol}(L_{U\cap V})
 \le\operatorname{covol}(L_U)\operatorname{covol}(L_V).
\]
Here the determinant of a full lattice basis gives its index
by partitioning a fundamental domain into unit cubes up to
translation. Taking logarithms finishes the proof.
\end{proof}

In particular one can test \eqref{eq:c31_cross} without a
space of limiting places. For each fixed pair of tests suppose
there are rational pairs $U_j,V_j$ as in Lemma~\ref{lem:c32},
possibly in varying dimensions, and positive $w_j$ such that
\[
 \liminf_j w_j\sup_{k\ge1}k\log q\,(1-R_{q,j}(k))
 \ge \log q\int I\,d\nu_q\qquad(q\in S).
\]
Suppose also that for the three corresponding spaces the
quantities
\[
 w_j H(U_{f,j})-(w_j-m(f))m_1(f)
\]
have upper limits at most $\mathcal E(f)$ for $\phi,\alpha$
and lower limit at least zero for $\beta$. Multiplying
\eqref{eq:c32_lat} by $w_j$ and using the finite sum of lower
limits gives \eqref{eq:c31_cross} by the same cancellation.
This criterion requires only the averaged local lower bounds.
No approximation of the arithmetic data by such pairs has
been established here.

\subsection{A local inclusion sufficient for the prime estimate}
\label{sec:c33}
\sectionopening{In this subsection, we integrate a family of
local inclusions in depth. We recover \eqref{eq:c32_local}
under an additivity condition. For the prime estimate we can
dispense with additivity by estimating the error on the
particular tests of Theorem~\ref{th:c31}.}

Fix a place $v\in\Omega_q$ as in Proposition~\ref{prop:c32}.
Write $y=y_q(v)$, $\gamma=o_q(v)\log q$ and assume
$\lambda(y)=\log q$. For $0\le B\le\alpha$ continuous, suppose
there are nonnegative measurable functions $T_B$ of depth,
monotone in $B$ in the sense that $B\le C$ implies
$T_B(t)\le T_C(t)$ for all $t>0$. Require
\begin{equation}\label{eq:c33_depth}
 \int_0^a T_\alpha(t)\,dt=wa(1-R_v(a))\qquad(a>0).
\end{equation}
This is the normalization in which the tail is multiplied by
$w$ relative to the unit-rank convention in the preceding
subsection. Equivalently, put $e_B(t)=(m(B)-T_B(t))/w$.
For $B=\alpha$ the integrated excess $\int_0^a e_\alpha(t)\,dt$
is precisely $E_v(a)$ from the preceding subsection by
\eqref{eq:c33_depth}. The rank of the reduced join then
satisfies
\[
 R_v(a)=r(V)+\frac1a\int_0^a e_\alpha(t)\,dt .
\]
The average over depths matters here.

Assume the following implication for every such $B$ and $s>0$,
at the same place.
\begin{equation}\label{eq:c33_inc}
 \begin{split}
 &B(xy)+s e^{-\lambda(x)}\le\phi(x)
       \quad\text{whenever } B(xy)>0\\
 &\hspace{25mm}\Longrightarrow\quad
 T_B(t)=m(B)\quad(0<t<\gamma s).
 \end{split}
\end{equation}
The premise is quantified over all $x$. Geometrically the excess vanishes
throughout the indicated interval. For the normalization,
if a condition at $u=xy$ instead uses
$B(u)+h e^{-\lambda(u)}\le\phi(uy^{-1})$ and depth
$h\gamma/q$, one takes $h=qs$ since
$e^{\lambda(u)}=q e^{\lambda(x)}$.

\begin{prop}\label{prop:c33}
Under these assumptions write $L(B)=\int_0^\infty T_B(t)\,dt$.
Then
\begin{equation}\label{eq:c33_lower}
 L(B)\ge\gamma\int_G e^{\lambda(x)} B(xy)
                       (\phi(x)-B(xy))_+\,dx .
\end{equation}
If $L(\alpha)\ge n L(\alpha/n)$ for arbitrarily large
integers $n$, then \eqref{eq:c32_local} holds.
\end{prop}
\begin{proof}
For fixed $t>0$ put $D(x)=e^{\lambda(x)}(\phi(x)-B(xy))$.
For integers $j\ge1$ use the continuous minorant
\[
 B_j(xy)=B(xy)\min\{1,(j(D(x)-t/\gamma)-1)_+\}.
\]
Where it is positive the premise of \eqref{eq:c33_inc}
holds with $s=t/\gamma+1/j$. Hence $T_B(t)\ge m(B_j)$.
Right invariance of $dx$ and monotone convergence give
\[
 T_B(t)\ge\int_G B(xy)\mathbf1_{\{t<\gamma D(x)\}}\,dx .
\]
Integration in $t$ proves \eqref{eq:c33_lower} by Tonelli's
theorem. Apply this with $B=\alpha/n$ and multiply by $n$.
Along an increasing sequence as in the statement, the
integral on the right after multiplication tends to
$\gamma I(y)$ by monotone convergence. Equation
\eqref{eq:c33_depth} gives the conclusion.
\end{proof}

\begin{cor}\label{cor:c33}
The conclusions of Theorem~\ref{th:c31} and
Corollaries~\ref{cor:c31} and~\ref{cor:c31_cells} still hold
if \eqref{eq:c31_cross} is replaced by the following assumptions
for the localized pairs $\phi,\alpha$ in that theorem.
Assume the data of Proposition~\ref{prop:c32} through
\eqref{eq:c32_loss}, and \eqref{eq:c33_depth} and
\eqref{eq:c33_inc} with the nonnegativity and monotonicity
above at almost every place in each $\Omega_q$. Retain
\eqref{eq:c31_energy} for these pairs. No comparison of
$L(\alpha)$ with $nL(\alpha/n)$ is needed.
\end{cor}
\begin{proof}
Use \eqref{eq:c33_lower} with $B=\alpha$. Since
$w\ell(v)\ge L(\alpha)$, the proof of
Proposition~\ref{prop:c32} goes through with $I(y)$ replaced by
the integral in \eqref{eq:c33_lower}. Its deficit from $I(y)$
is bounded by
\[
 \int_{\{\phi>0\}} e^{\lambda(x)}\alpha(xy)^2\,dx
 \le e^{r+2b} V(r),
\]
because $\alpha\le e^b$. Thus after division by $e^X m(\phi)$
the extra error in the upper estimate for $P_z(F)$ is at most
\[
 \frac{e^{r+2b}V(r)}{e^X m(\phi)}
       \sum_{|\log q-X|\le b}\log q
 \ll_b \frac{1+X}{h}.
\]
Here we counted all integers up to $e^{X+b}$ and used
$m(\phi)\ge h V(r/2)/2$ and the volume doubling bound.
The chosen height $h=e^{X/2}V(r/2)^{-1/2}$ gives
$1/h\ll e^{-X/2}$ since $V(r)\le2r$. This preserves
\eqref{eq:c31_upper}, from which all three conclusions follow.
\end{proof}

The reduction uses simultaneous control for the minorants
at a fixed place, since $B_j$ depends on the local translation.
An exceptional set allowed to depend arbitrarily on the
minorant would require a separate approximation argument.
The local inclusion and the global height and energy bounds
for the arithmetic model remain to be proved.

\subsection{Small tests at the identity and a quadratic bound}
\label{sec:c34}
\sectionopening{In this subsection, we derive the local
inclusion from a comparison of two successive products.
We also show that the prime estimate survives a square-root
loss in the inclusion. This permits a weaker vanishing
condition on the function measuring the obstruction to a
product.}

Keep $v,q,y,\gamma$ fixed as in Subsection~\ref{sec:c33}.
Use nonnegative compactly supported Lipschitz functions on
$G$ as tests. Let $\ell(H,a,b)$ be a symmetric function of
the last two arguments for nonnegative arguments, zero when
$ab=0$. For tests $P,B,C$ write $\mathcal F(P;B,C)$ if
\[
 \ell(P(uz),B(u),e^{-\lambda(u)}C(z))=0
                  \quad\text{for all }u,z\in G.
\]
Write $A^*(z)=e^{-\lambda(z)}A(z^{-1})$. We use the following
two assumptions at the place $v$.

\begin{enumerate}
\item For each test $C$ supported away from the identity there
are tests $A_j$ of positive mass with supports shrinking to the
identity and $\|A_j\|_\infty\to0$. There are nonincreasing
measurable functions $D_j:(0,\infty)\to[0,m(A_j)]$ such that
\begin{equation}\label{eq:c34_atom}
 \limsup_j\frac{1}{m(A_j)}\int_0^\infty D_j(t)\,dt
 \ge \frac{\gamma}{q}\,C(y^{-1}).
\end{equation}
\item For this same sequence, whenever $0\le B\le\alpha$
and $M$ are tests satisfying
$\mathcal F(M;B,A_j^*)$ and $\mathcal F(\phi;M,C)$,
we have
\begin{equation}\label{eq:c34_product}
 D_j(t)\big(m(B)-T_B(t)\big)=0
                    \quad\text{for almost every }t>0.
\end{equation}
Here $0\le T_B\le m(B)$, and $T_B$ is nonincreasing in
depth and monotone in $B$ as in
Subsection~\ref{sec:c33}.
\end{enumerate}

For example, \eqref{eq:c34_atom} follows if the normalized
integral converges to $\int C\,d\kappa$ for a positive measure
on $G$ with mass at least $\gamma/q$ at $y^{-1}$. Indeed, if
the image of $\kappa$ by inversion is $e^{-\lambda}\kappa$
and $\kappa(\{y\})=\gamma$, evaluation at $\{y\}$ gives
exactly the stated inverse mass. Only a lower estimate is
used. For \eqref{eq:c34_product}, the two vanishing conditions
are the ones obtained from the expression
$\ell(P(\sigma),B(\sigma\theta),e^{-\lambda(\sigma)}
C^*(\theta))$ by taking $\sigma=uz$ and $\theta=z^{-1}$.
In particular $(A_j^*)^*=A_j$.

\begin{prop}\label{prop:c34}
Suppose the two assumptions hold. Consider either of the
following sufficient conditions for $\ell(H,a,b)=0$:
\begin{align}
 &a+b\le H, \label{eq:c34_sum}\\
 &b<H,\qquad K_0 a H\le(H-b)^2
                 \quad\text{for a fixed }K_0\ge1. \label{eq:c34_quad}
\end{align}
Use the corresponding function
$J(H,a)=H-a$ or $J(H,a)=H-\sqrt{K_0aH}$. For $s>0$,
if
\begin{equation}\label{eq:c34_premise}
 e^{\lambda(x)}J(\phi(x),B(xy))\ge s
                       \qquad\text{whenever } B(xy)>0,
\end{equation}
then $T_B(t)=m(B)$ for $0<t<\gamma s$.
\end{prop}
\begin{proof}
The zero test is immediate. Fix $0<t<\gamma s$ and
$t/\gamma<s'<s$. On the compact support of $B$ the premise
extends by continuity with $x=uy^{-1}$. It implies
\[
 J(\phi(uy^{-1}),B(u))>q s'e^{-\lambda(u)} .
\]
The strict inequality persists for $u$ in a compact
neighborhood of the support, $z$ near $y^{-1}$ in place of
$y^{-1}$, and $B(u)+\epsilon$ in place of $B(u)$ for some
$\epsilon>0$, by compactness. Take $M=B+\epsilon\chi$,
where $0\le\chi\le1$ is one on the support of $B$ and
supported in that neighborhood. Take $C$ supported in the
indicated neighborhood of $y^{-1}$ away from the identity,
with maximum $qs'$ at $y^{-1}$. Both cutoffs may be formed
from truncated linear functions of distance. Then
$\mathcal F(\phi;M,C)$ holds by the chosen vanishing
condition, using the zero cases outside the supports.

For large $j$ we also have $\mathcal F(M;B,A_j^*)$. Indeed
$M(uz)-B(u)\ge\epsilon/2$ on the support of $B$ when $z$ is
sufficiently near the identity. The factor
$e^{-\lambda(u)}A_j^*(z)$ tends uniformly to zero there.
In the quadratic case interchange the last two arguments
and use boundedness of $M$ to obtain
$K_0 e^{-\lambda(u)}A_j^*(z) M(uz)\le(\epsilon/2)^2$.
By \eqref{eq:c34_atom}, for some such $j$ the integral of
$D_j$ exceeds $t m(A_j)$. Thus $D_j$ is positive at some
depth greater than $t$, hence on an interval containing $t$
in its interior. Equation~\eqref{eq:c34_product} gives
$T_B=m(B)$ almost everywhere on that interval. Monotonicity
and the upper bound give the equality at $t$.
\end{proof}

\begin{cor}\label{cor:c34}
Under \eqref{eq:c34_sum} the proposition gives
\eqref{eq:c33_inc} for Lipschitz minorants. Under
\eqref{eq:c34_quad} the conclusions of Corollary~\ref{cor:c33}
still hold for $m\ge1$ if the preceding two assumptions
replace \eqref{eq:c33_inc}, with $K_0$ uniform over the tests
and places.
\end{cor}
\begin{proof}
In Proposition~\ref{prop:c33} take $B=\alpha$ and replace
$D(x)$ by $e^{\lambda(x)}J(\phi(x),\alpha(xy))$.
The cutoffs there are continuous. To use only Lipschitz
minorants, approximate each cutoff function $B_j$ from
below by
\[
 u\longmapsto\inf_{z\in G}(B_j(z)+n\operatorname{dist}(u,z)).
\]
These are nonnegative $n$-Lipschitz, supported in the same
compact set, and increase to $B_j$ by uniform continuity.
The premise is preserved under decreasing the function.
Passing to the limit in their masses and integrating in depth
therefore gives
\[
 L(\alpha)\ge\gamma\int_G e^{\lambda(x)}
        \alpha(xy)J(\phi(x),\alpha(xy))_+\,dx .
\]
For the quadratic condition the deficit from $I(y)$ inside
this estimate, before multiplication by $\gamma$, is at most
\[
 \sqrt{K_0}\int_{\{\phi>0\}} e^{\lambda(x)}
                  \alpha(xy)^{3/2}\sqrt{\phi(x)}\,dx
 \ll_{b,K_0} V(r)\sqrt h .
\]
The calculation in Corollary~\ref{cor:c33} now gives an error
$O_{b,K_0}((1+X)/\sqrt h)$, hence $O_{b,K_0}((1+X)e^{-X/4})$.
Since $d=1+2m^2\ge3$, this preserves \eqref{eq:c31_upper}.
\end{proof}

The quadratic condition is homogeneous. If $\ell$ is
homogeneous of degree two, it suffices that
$\ell(1,a,b)=0$ for $0\le b<1$ and $K_0a\le(1-b)^2$,
by division by $H>0$. For a more explicit criterion, suppose that there are
$\kappa_0,M_0>0$ and a function $\Delta$ on $[0,\infty)$
such that $\ell(1,a,b)=0$ whenever some $D,\theta>0$ satisfy
\[
 \Delta(u)\le Du\quad(u\ge0),\qquad
 3D/\theta+\theta M_0 a<\kappa_0(1-b).
\]
If a fixed $D$ bounds the growth as indicated, take
$\theta=6D/(\kappa_0(1-b))$. The first summand then uses
half the available bound, and the second uses at most a
quarter for $K_0\ge24D M_0/\kappa_0^2$ and
$K_0 a\le(1-b)^2$. This proves the quadratic condition
under the stated criterion.

These arguments establish neither
that bound in the arithmetic model nor the two assumptions
on its depth functions. In particular the inverse mass and
the product identity have to be justified independently of
the prime estimate.

\subsection{From averaged excess to a power bound}
\label{sec:c35}
\sectionopening{In this subsection, we isolate the estimates
needed for the quadratic condition in \eqref{eq:c34_quad}.
We allow a general positive Hölder exponent and compute
the resulting range of rates. The passage from rank estimates
to a vanishing integral is conditional on a uniform bound
for finite approximations.}

\begin{lem}\label{lem:c35_drift}
Let $0<\beta\le1$, and let $J,U$ be nonnegative finite
measurable functions on a measure space with
$0<\int J<\infty$ and $U>0$ almost everywhere on $\{J>0\}$.
Suppose for each $r>0$ there is a nonnegative measurable
$e_r(v,t)$ nondecreasing in $t>0$ such that
\[
 \int\!\int_0^{rJ(v)}e_r(v,t)\,dt\,d\mu(v)\le C r^{1+\beta}.
\]
Let $\delta(h)$ be a nonnegative function satisfying
$\delta(h)\le 2e_r(v,U(v)h)$ almost everywhere on $\{J>0\}$
for every $r,h>0$. Then $\delta(h)\ll h^\beta$.
The same conclusion holds for any nonnegative $\Delta(h)$
bounded by a fixed finite sum of $\delta(h/c_i)$, $c_i>0$.
\end{lem}
\begin{proof}
Choose $k\ge1$ so that $E=\{0<U\le kJ\}$ has
$M=\int_E J\,d\mu>0$ by monotone convergence.
For $r=2kh$ the interval from $khJ(v)$ to $2khJ(v)$ on
$E$ lies above $U(v)h$. Consequently
$khM\delta(h)/2\le C(2kh)^{1+\beta}$. Division and summation
prove both claims. In particular at $\beta=1$ the bound is
$8Ckh/M$. The factor two in the hypothesis suffices, for
example, when $\delta(h)\le d_h(A,B)+d_0(B,A)$ and the
chosen excess equals $d_h(A,B)$ with $d_0$ symmetric and
$d_0\le d_h$.
\end{proof}

Here is a precise sufficient integral estimate. On the real
line let
\[
 \mathcal I_\ell(P,F,Q)=\int_{\R^2}
 e^u\ell(P(u),e^{-u}F(v),Q(u+v))\,du\,dv.
\]
Assume $\ell$ is continuous, nonnegative, homogeneous of
degree two, symmetric in its last two arguments, nondecreasing
in each of them, and zero if either vanishes. Assume also
$\ell(0,a,b)=ab$. Let $P_t$ be nonnegative continuous
compactly supported functions, for $t_0\le t\le t_0+\rho_0$,
where $\rho_0>0$. Write $m_0=P_{t_0}(0)>0$ and suppose
\[
 P_{t_0+\rho}(0)\ge m_0-H_0\rho\qquad(0\le\rho\le\rho_0)
\]
for $H_0>0$. For instance this holds if the values at zero
are $\int_0^{H_0}(s(u)-t)_+\,du$, since the integrand drops
by at most $\rho$.

\begin{hyp}\label{hyp:c35}
Whenever $0<\rho\le\rho_0$, $b,\epsilon,D\ge0$, $\theta>0$
satisfy
\[
 \Delta(u)\le\epsilon+Du\quad(u\ge0),\qquad
 \xi=\rho-3(\epsilon+D/\theta)-\theta b>0,
\]
there is a nonnegative continuous compactly supported $F$
with $F(0)=b$ such that for every $\eta>0$ and all sufficiently
large integers $n$ some index $k$ satisfies
\begin{equation}\label{eq:c35_cost}
 \mathcal I_\ell(P_{t_0},F,P_{t_0+\rho})-\eta
 \le E_{n,k}\le C_1(d_n+e^{-n\xi/2}),
 \qquad d_n\ge0,\qquad d_n\longrightarrow0 .
\end{equation}
The constant $C_1$ and sequence $(d_n)$ are fixed before
choosing $\eta,n,k$.
\end{hyp}

\begin{prop}\label{prop:c35_box}
Under Hypothesis~\ref{hyp:c35}, if
$0\le\Delta(u)\le L u^\beta$ for $u\ge0$, $0<\beta\le1$,
there is $K_1\ge1$ such that with $\nu=\beta/(1+\beta)$
\begin{equation}\label{eq:c35_power}
 0\le z<1,\qquad K_1 a^\nu\le 1-z,\qquad a\ge0
       \quad\Longrightarrow\quad \ell(1,a,z)=0 .
\end{equation}
The conclusion passes to another function of the same type
if the two integrals agree for all nonnegative bounded
measurable compactly supported $P,F,Q$.
\end{prop}
\begin{proof}
First \eqref{eq:c35_cost} gives a zero integral by letting
$n$ tend to infinity and then $\eta$ decrease to zero.
Nonnegativity and continuity force the integrand to vanish
at $(0,0)$, so $\ell(m_0,b,P_{t_0+\rho}(0))=0$.

Take $L\ge1$ by enlargement. Fix
$0<\kappa\le\min(\rho_0,m_0/H_0)$, put $\rho=\kappa(1-z)$
and set
\[
 \tau=(\rho/(12L))^{1/\beta},\quad
 \epsilon=L\tau^\beta,\quad D=L\tau^{\beta-1},\quad
 \theta=1/\tau,\quad b=m_0 a.
\]
The affine majorant follows by separating $u\le\tau$ and
$u>\tau$. Now $3(\epsilon+D/\theta)=\rho/2$. If
$m_0 a\le\rho\tau/4$, then $\xi\ge\rho/4$.
This constraint follows from \eqref{eq:c35_power}'s
inequalities for $K_1$ large enough, since
$\rho\tau=\kappa^{1/\nu}(1-z)^{1/\nu}(12L)^{-1/\beta}$.
As $P_{t_0+\rho}(0)\ge m_0 z$, monotonicity and homogeneity
give the desired zero.

Finally take $P=\mathbf1_{[-r,r]}$,
$F=a\mathbf1_{[-r,r]}$, $Q=z\mathbf1_{[-2r,2r]}$.
Subtract the integral with $P=0$. Outside the square
$[-r,r]^2$ the difference vanishes. Inside it the difference
of integrands is $e^u\ell(1,e^{-u}a,z)-az$.
Division by $4r^2$ and passage to $r\downarrow0$ recovers
$\ell(1,a,z)-az$, proving the transfer.
\end{proof}

\begin{cor}\label{cor:c35_rate}
In the setting of Corollary~\ref{cor:c34}, replace the
quadratic condition by \eqref{eq:c35_power} with homogeneity
and uniform constants. Require the hypotheses for the
localized pairs with the choices of $r,h$ below. Then
\eqref{eq:c31_rate} holds for
\[
 0<c<\min\left\{\frac1{d+2},\frac{\beta}{1+2\beta}\right\}.
\]
In particular $\beta\ge1/d$ retains the entire original range.
\end{cor}
\begin{proof}
Use $J(H,a)=H-K_1H^{1-\nu}a^\nu$ in
Proposition~\ref{prop:c34}. For the second product, $J(H,a)>b$
gives \eqref{eq:c35_power} after division by $H$. For the
first, interchange the two arguments as before. The gap
$M(uz)-B(u)\ge\epsilon/2$ dominates
$K_1 M(uz)^{1-\nu}(e^{-\lambda(u)}A_j^*(z))^\nu$
uniformly for large $j$. The same depth integration now
bounds the deficit by
\[
 K_1\int_{\{\phi>0\}}e^{\lambda(x)}
          \alpha(xy)^{1+\nu}\phi(x)^{1-\nu}\,dx
 \ll V(r)h^{1-\nu}.
\]
Hence the additional error is $O((1+X)h^{-\nu})$.
Choose $c'$ strictly between $c$ and the displayed upper
endpoint and put $r=e^{-c'X}$, $h=e^{(1-c')X}$.
The three terms $rW_b(X)$, $he^{-X}\log(2+1/r)$ and
$1/(hV(r/2))$ in Theorem~\ref{th:c31} are together
$O((1+X)e^{-c'X})$ since $1-(d+1)c'>c'$.
The new term satisfies the same bound since
$\nu(1-c')>c'$. The missing mass and signed test arguments
apply with $c'$ as the upper exponent.
\end{proof}

At $\beta=1$ the power condition is \eqref{eq:c34_quad}
after scaling, with $K_0=K_1^2$. The local excess comparison
in Lemma~\ref{lem:c35_drift}, the approximation estimate
\eqref{eq:c35_cost}, and equality of the integrals for the
base and the cover require separate arithmetic proofs.

\subsection{An exponential estimate for simultaneous substitutions}
\label{sec:c36}
\sectionopening{In this subsection, we prove the upper estimate
in \eqref{eq:c35_cost} under explicit local length and section
hypotheses. We first bound the loss by a sum indexed by subsets
of the positions. This avoids a separate estimate for every
generator of a space of sections.}

At a fixed place write $l_t(F)$ for a nonnegative length of
a subobject $F$ at depth $t\ge0$, increasing under inclusion,
measurable in $t$, and zero at $t=0$. Write $+$ for join.
Assume submodularity, so that
\[
 R_t(F,G)=l_t(F+G)-l_t(G)
\]
is increasing in $F$ and decreasing in $G$. Fix $n$ positions
and two choices $B_i,Y_i$ of a constraint at position $i$.
For a subobject $F$ independent of that position, write
$B_i F,Y_i F$ for imposing the respective constraint. Assume
these operations decrease the object, preserve finite sums
and commute at distinct positions. Independence here means
that the position is unused. Sums of objects independent of
$i$ remain independent of $i$, as do constraints at other
positions. The operation at $i$ preserves independence of
every other unused position.

For each $i$ assume there is a finite positive measure
$\mu_i$ on $[0,\infty)$ such that for $F,G$ independent of $i$,
\begin{equation}\label{eq:c36_one}
 R_t(B_i F,Y_i F+G)\le
 \int R_{(t-u)_+}(F,G)\,d\mu_i(u).
\end{equation}
Lemma~\ref{lem:c36_dvr} proves it in a tensor product model.
For a set $S$ of
positions use $B_S,Y_S$ for successive constraints, with
the empty product acting as the identity.

\begin{lem}\label{lem:c36_words}
Let $N$ be independent of all positions and assume
$R_t(F,N)\le Qt$ for every $F$, with $Q\ge0$.
Take any finite list $(S_j,G_j)$ with $G_j$ independent of
every position in $S_j$. Suppose $V\supseteq N$ and
\[
 V\supseteq Y_{S_j\setminus T}G_j
 \quad(T\subseteq S_j,\ |T|\le d)
\]
for an integer $d$. Put $X=\sum_j B_{S_j}G_j$.
For $\tau>0$ let $c_i=\int e^{-\tau u}\,d\mu_i(u)$. Then
\begin{equation}\label{eq:c36_words}
 R_t(X,V)\le Qt e^{\tau t}
 \sum_{\substack{T\subseteq\{1,\ldots,n\}\\|T|>d}}
        \prod_{i\in T}c_i
 \le Qt\exp\left(\tau t-d+3\sum_i c_i\right).
\end{equation}
\end{lem}
\begin{proof}
For $d<0$ the empty subset suffices, and for $n=0$, $d\ge0$
we have $X\subseteq V$. Otherwise fix a position $i$.
For the terms using $i$, delete $i$ and sum the resulting
terms to form $X_1$. Form $X_2$ from all terms by replacing
$B_i$ by $Y_i$ wherever it occurs. Define $V_1$ as the sum
of $N$ and all objects required by the containment hypothesis
for the shortened list defining $X_1$, with bound $d-1$.
Then $V_1\subseteq V$, by counting $i$ among the deletions.
Both $X_1,V_1$ are independent of $i$. For $X_2$ the same
$V$ works with bound $d$, absorbing $Y_i$ into $G_j$ when
present. Since $Y_i X_1\subseteq X_2$ and
$X\subseteq B_i X_1+X_2$, telescoping gives
\[
 R_t(X,V)\le R_t(X_2,V)+R_t(B_i X_1,Y_i X_1+V_1).
\]
Apply induction to the first term and \eqref{eq:c36_one}
followed by induction to the second. In the integral
$(t-u)_+e^{\tau(t-u)_+}\le t e^{\tau t}e^{-\tau u}$.
The two sums now count subsets omitting and containing $i$,
respectively. Finally bound the sum by
$e^{-d}\prod_i(1+e c_i)\le\exp(-d+3\sum_i c_i)$.
\end{proof}

\begin{lem}\label{lem:c36_dvr}
The local estimate \eqref{eq:c36_one} holds in the following
tensor product model. Take finite free modules over the power
series ring $R=k[[\pi]]$ over a field $k$. At integer depth
$t$ use the dimension over $k$ of the image modulo $\pi^t$
divided by a positive normalization. Interpolate linearly
between consecutive depths. At a position with free factor
$W$ of rank $p$, an independent submodule is $W\otimes F$
with $F$ in the remaining factors. Divide lengths in the
remaining factors by a normalization $M$ and in the full
product by $pM$. A constraint replaces $W$ by a direct
summand $B$ or $Y$. Use the measure putting mass $1/p$ at
each finite elementary divisor exponent of the image of
$B$ in $W/Y$, counted with multiplicity.
\end{lem}
\begin{proof}
Reduction preserves sums and sends intersections into the
intersection of the images, giving submodularity by the
dimension formula. Split off $Y$ in $W$. In computing the
increment of $B\otimes F$ over
$Y\otimes F+W\otimes G$, its component in $Y\otimes F$
can be discarded. In the complementary coordinates diagonalize
the image of $B$. Indeed choose a nonzero entry of least
order in a matrix of generators. It divides every entry,
so row and column operations clear its column and row, and a
unit makes the pivot a power of $\pi$. Repetition gives the
claimed diagonal description. The increment in a coordinate
of exponent $u$ is that of $\pi^u F$ over $G$. Replacing $G$
by $\pi^u G\subseteq G$ only increases this increment.
Multiplication by $\pi^u$ now identifies it with the increment
of $F$ over $G$ at depth $(t-u)_+$, before normalization.
Summing and dividing by $pM$ gives \eqref{eq:c36_one}, since
the normalized length of $W\otimes F$ equals that of $F$.
Interpolation works because the shifts $u$ are integers.
\end{proof}

\begin{prop}\label{prop:c36_uniform}
Fix the parameters of Hypothesis~\ref{hyp:c35}.
Suppose for each $n\ge1$ and index $k$ the preceding length
setup is given at almost every place $v$ with a common
measure $d\omega(v)$ on places. Use the following assumptions.
\begin{enumerate}
\item Let $a(v)\ge0$ be integrable and $a(v)\le bU(v)$,
where $U$ is nonnegative and finite. Where $a(v)>0$, suppose
for each $i$ and $x\ge0$ that
\[
 \mu_i([0,x])\le\epsilon+\xi/6+Dn x/U(v).
\]
\item Let $X,V,N$ satisfy Lemma~\ref{lem:c36_words} with
$d=\lceil\rho n\rceil$, $Q\le Q_0$ uniformly.
Assume $l_{a(v)}(V)-l_{a(v)}(N)\le d_n a(v)$,
where $d_n\ge0$ tends to zero independently of $k$.
\item Assume the section comparison
\[
 E_{n,k}\le\int\big(l_{a(v)}(X+N)-l_{a(v)}(N)\big)\,d\omega(v)
\]
with measurable integrand.
\end{enumerate}
Then the upper bound in \eqref{eq:c35_cost} holds uniformly
in $k$.
\end{prop}
\begin{proof}
For $a(v)>0$ put $\tau=\theta n/U(v)$. Tonelli gives
\[
 c_i=\int_0^\infty \tau e^{-\tau x}\mu_i([0,x])\,dx
 \le\epsilon+\xi/6+D/\theta .
\]
Consequently $\tau a(v)-d+3\sum_i c_i\le -n\xi/2$.
The increment in the section comparison is bounded by
$R_{a(v)}(X,V)+d_n a(v)$ since $N\subseteq V$.
By \eqref{eq:c36_words} this is at most
$(Q_0 e^{-n\xi/2}+d_n)a(v)$, also at zero depth. Integrate.
\end{proof}

For example, if generators are indexed by pairs of disjoint
sets $I,S$ with $|I|+|S|\ge j+d$, the constraints on $S$
may be substituted simultaneously whenever $V$ contains all
resulting terms of total size at least $j$. Indeed deleting
at most $d$ positions leaves that many. This counting step
does not justify the arithmetic identification of the
generators, the uniform rank comparison with $V$, or the
lower approximation in \eqref{eq:c35_cost}. The tensor
product example proves the local estimate only for the
specified modules.

\subsection{Comparing sections at different widths}
\label{sec:c37}
\sectionopening{In this subsection, we give sufficient conditions
for the lower approximation in \eqref{eq:c35_cost} and the
section comparison of Proposition~\ref{prop:c36_uniform}.
The width may depend on the chosen approximation. We keep
track of any loss on reduction of the generators.}

Use an additive rank $r$ on spaces with sums and intersections,
so $r(A+B)+r(A\cap B)=r(A)+r(B)$, and write
$e(A,B)=r(A+B)-r(B)$. At each width $k$ let $N_k$ be a fixed
space. Suppose each space $A$ has an integral representative
$\widehat A$ at almost every place $v$, increasing with $A$.
Use the submodular lengths of Subsection~\ref{sec:c36}
at depth $a(v)$ and abbreviate them to $l_v$. Assume
$l_v(\widehat A)=a(v)r(A)$ with $0\le M=\int a\,d\omega<\infty$.
All the integrated lengths below are assumed measurable
and integrable. Define
\[
 P_k(A)=\int\big(l_v(\widehat A+\widehat N_k)
                      -l_v(\widehat N_k)\big)\,d\omega(v).
\]
Then
\begin{equation}\label{eq:c37_change}
 P_k(A)\le P_k(B)+M e(A,B).
\end{equation}
Indeed, enlarge $A$ to $A+B$ and use the decreasing increment
property with base $\widehat B+\widehat N_k$ instead of
$\widehat B$. The increment is bounded by
$l_v(\widehat{A+B})-l_v(\widehat B)=a(v)e(A,B)$.

\begin{prop}\label{prop:c37_lower}
Suppose the integral on the left in \eqref{eq:c35_cost}
before subtraction of $\eta$ is
$I=\sup_j P_j(K_j)<\infty$. Let $i_{jk}$ for $j\le k$
be rank-preserving embeddings preserving sums, and assume
\begin{equation}\label{eq:c37_embed}
 P_j(A)\le P_k(i_{jk}A).
\end{equation}
For approximation $n$ let $S_{n,k}\subseteq W_{n,k}$ be
spaces of sections such that
\begin{align}
 i_{jk}W_{n,j}&\subseteq W_{n,k},\notag\\
 \lim_{n\to\infty}e(K_j,W_{n,j})&=0\quad\text{for each }j,
 &\lim_{k\to\infty} e(W_{n,k},S_{n,k})&=0\quad\text{for each }n .
 \label{eq:c37_order}
\end{align}
Then for every $\eta>0$, all sufficiently large $n$ and
all sufficiently large $k$ depending on $n$,
\[
 I-\eta\le P_k(S_{n,k}).
\]
\end{prop}
\begin{proof}
Choose $j$ with $P_j(K_j)>I-\eta/3$. By
\eqref{eq:c37_change} at width $j$, \eqref{eq:c37_embed}
and monotonicity at width $k\ge j$,
\[
 P_j(K_j)\le P_k(W_{n,k})+M e(K_j,W_{n,j})
 \le P_k(S_{n,k})+M\big(e(K_j,W_{n,j})
                            +e(W_{n,k},S_{n,k})\big).
\]
Make the first error less than $\eta/3$ by increasing $n$,
then the second by increasing $k$. This also works when
$M=0$. There is no requirement of uniform convergence in $n$
for the second limit.
\end{proof}

A sufficient condition for the last limit in
\eqref{eq:c37_order} is as follows. For fixed $n$ let
$0\to A\to B\to C\to0$ be an exact sequence with additive
rank and height. Assume the section spaces at width $k$
form a sequence exact at the first two terms, with last space
$W_{n,k}=\Gamma_k(C)$ and image $S_{n,k}$ there. Write
\[
 r(\Gamma_k(T))=k r(T)-H(T)+h_k(T)
                     \qquad(T=A,B,C).
\]
Subtracting the rank of the image gives
\[
 e(W_{n,k},S_{n,k})=h_k(C)-h_k(B)+h_k(A).
\]
It suffices that these three remainders tend to zero.
Alternatively $h_k(C)\le h_k(B)$ and $h_k(A)\to0$ suffice.

\begin{lem}\label{lem:c37_image}
At fixed $n,k$ let $F_v$ be an integral image of generators
contained in $\widehat S_{n,k}$ and also contained in the
object $X$ of Proposition~\ref{prop:c36_uniform}. If
$l_v(F_v)\ge a(v)(r(S_{n,k})-\delta_v)$ with $\delta_v\ge0$,
then
\begin{equation}\label{eq:c37_image}
 P_k(S_{n,k})\le\int\big(l_v(X+\widehat N_k)
           -l_v(\widehat N_k)\big)\,d\omega(v)
              +\int a(v)\delta_v\,d\omega(v).
\end{equation}
\end{lem}
\begin{proof}
The increment from $F_v+\widehat N_k$ to
$\widehat S_{n,k}+\widehat N_k$ is bounded by
$l_v(\widehat S_{n,k})-l_v(F_v)$ by submodularity.
Enlarge $F_v$ to $X$ in the remaining term and integrate.
\end{proof}

For the model of Lemma~\ref{lem:c36_dvr} take spaces over
$k_0((\pi))$, where $k_0$ denotes the residue field, and
intersect them with the ambient free module over $k_0[[\pi]]$.
Normalize dimensions by the same divisor at each width.
These intersections are direct summands since they are
saturated. Indeed a free ambient module has the ascending
chain condition on submodules by induction on its rank,
projecting to a principal ideal in one coordinate and using
the kernel for the other coordinates. Thus diagonalization
as in Lemma~\ref{lem:c36_dvr} applies, and saturation forces
every nonzero diagonal entry to be a unit. This gives the asserted length formula.
The normalized dimension of the reduction of $F_v$ modulo
$\pi$ is a lower bound for $l_v(F_v)/a(v)$ at every positive
depth, since every unit pivot contributes the full depth.
Thus one may take $\delta_v$ to be the normalized rank loss
modulo $\pi$.

For coordinate inclusions $i_{jk}$ suppose the $N_k$ are
defined over $k_0$ and $i_{jk}^{-1}N_k=N_j$. The map between
the ambient quotients by these constant spaces is injective
over $k_0$ and has a linear left inverse there, by extending
a basis. It remains split injective modulo every $\pi^t$
for integer $t>0$. The image of $\widehat A$ in the first
quotient modulo $\pi^t$ therefore injects into the image of
$\widehat{i_{jk}A}$ in the second. Taking dimensions,
interpolating and integrating proves \eqref{eq:c37_embed}.
The inverse image condition alone on generic spaces would
not ensure this. For instance the line spanned by $(1,\pi)$
intersects the first coordinate line trivially over the
fraction field but their reductions coincide.

Finally, take $E_{n,k}=P_k(S_{n,k})$. Under the first two
conditions of Proposition~\ref{prop:c36_uniform} with
$N=\widehat N_k$, its proof bounds the first integral in
\eqref{eq:c37_image} by $M(d_n+Q_0 e^{-n\xi/2})$.
Even if $\int a\delta_v\,d\omega$ tends to zero only as
$k\to\infty$ for each fixed $n$, we may choose $k$ after
$n$ to make this error at most $1/n$ while retaining the
lower bound. Replacing $d_n$ by $d_n+1/n$ now gives
\eqref{eq:c35_cost}. This reduction leaves the identification
of the integral with the supremum, the section limits and
the local length comparisons to be verified for the intended
arithmetic spaces.

\subsection{Recovering the integral on the line}
\label{sec:c38}
\sectionopening{In this subsection, we recover the integral
used in Proposition~\ref{prop:c37_lower} from properties of a
functional of three tests. On the line it suffices to
subdivide intervals of equal length. We also give a local
criterion for the vanishing used in Proposition~\ref{prop:c35_box}.}

Let $\Lambda(P,F,Q)$ be a real functional on nonnegative
bounded measurable tests of compact support on $\R$. Put
$T_s f(x)=f(x-s)$. Assume the following properties.
\begin{enumerate}
\item $\Lambda(0,F,Q)=\|F\|_1\|Q\|_1$, and changing $P$ to
$P'$ changes the value by at most $\|F\|_1\|P-P'\|_1$.
Both $\Lambda$ and $\|F\|_1\|Q\|_1-\Lambda$ are nonnegative
and increasing in each of $F,Q$.
\item In each of the last two variables $\Lambda$ is additive
on functions with disjoint nonzero sets.
\item If $P\le P'$ on the closure of
$\{w-v:F(v)Q(w)>0\}$, then
$\Lambda(P',F,Q)\le\Lambda(P,F,Q)$.
\item For every real $s$,
\begin{align*}
 \Lambda(P,T_sF,T_sQ)&=\Lambda(P,F,Q),\\
 \Lambda(T_sP,e^s T_{-s}F,Q)&=e^s\Lambda(P,F,Q).
\end{align*}
\end{enumerate}
The first property implies insensitivity to null sets in every
argument. Indeed for ordered last arguments the difference
is bounded by the difference of the products of norms, and
one may compare unordered arguments through the pointwise
minimum.

\begin{prop}\label{prop:c38}
Write $I_h=[0,h)$ for $h>0$. For $c,a,b\ge0$ set
\[
 L_h(c,a,b)=h^{-2}\Lambda(c\mathbf1_{[-h,h]},
                    a\mathbf1_{I_h},b\mathbf1_{I_h}).
\]
There exists a continuous function $\ell(c,a,b)$ such that
\begin{equation}\label{eq:c38_rate}
 |L_h(c,a,b)-\ell(c,a,b)|\le 2ab(e^h-1).
\end{equation}
Moreover $\Lambda(P,F,Q)=\mathcal I_\ell(P,F,Q)$ with the
normalization of Subsection~\ref{sec:c35}.
\end{prop}
\begin{proof}
We have $0\le L_h\le ab$. Its Lipschitz constants in $c,a,b$
separately are bounded by $2a,b,a$, respectively, by the first
property. For two intervals of length $h$ with left endpoints
$v,w$, put $u=w-v$. If $P$ is constant $c$ on $[u-h,u+h]$,
then
\begin{equation}\label{eq:c38_rectangle}
 h^{-2}\Lambda(P,a\mathbf1_{v+I_h},b\mathbf1_{w+I_h})
       =e^u L_h(c,e^{-u}a,b).
\end{equation}
Indeed, restrict $P$ to that interval by the third property,
shift both side intervals by $-w$, then use the second
translation identity with $s=u$.

Partition $I_h$ into $m$ equal intervals and apply
\eqref{eq:c38_rectangle} to all $m^2$ pairs. By disjoint
additivity $L_h$ is the average of the resulting expressions
with $h$ on the right replaced by $h/m$. Each differs from
$L_{h/m}(c,a,b)$ by at most $2ab|e^u-1|$, by variation in
the second argument and the size bound. Thus
\[
 |L_h-L_{h/m}|\le2ab(e^h-1).
\]
For commensurable positive lengths $h,k$ use a common
subdivision to obtain
$|L_h-L_k|\le2ab(e^h+e^k-2)$. This holds for arbitrary
positive lengths by continuity in the lengths, since the
indicators vary continuously in $L^1$. The Cauchy criterion
gives the limit and \eqref{eq:c38_rate}. The separate
Lipschitz estimates pass to the limit, giving continuity.

For continuous tests, take grid intervals of width $h$ in
each of the last two variables. Replace $F,Q$ by their values
at left endpoints, with $L^1$ errors tending to zero. On each
pair, replace $P$ on $[u-h,u+h]$ by $P(u)$. The normalized
error is at most $2a\omega_P(h)$ where $\omega_P$ denotes the
modulus of continuity and $a=F(v)$. This follows by changing
only that interval and applying the first property. It is
enough to sum over pairs in a fixed bounded square containing
the two supports in its coordinate projections with room to
spare. By \eqref{eq:c38_rate} and \eqref{eq:c38_rectangle}
the resulting sum converges to
\[
 \iint_{\R^2}e^{w-v}\ell(P(w-v),e^{v-w}F(v),Q(w))\,dv\,dw
   =\mathcal I_\ell(P,F,Q).
\]
Indeed the two normalized errors tend uniformly to zero on
the square, and the limiting integrand is continuous.

For general tests the integral is bounded by $\|F\|_1\|Q\|_1$
and has the same variation bounds in $F,Q$ as $\Lambda$,
by the separate estimates for $\ell$. Variation in $P$ introduces an error of
at most $2\|F\|_1\|P-P'\|_1$ after the substitution $u=w-v$.
Nonnegative continuous tests of compact support approximate
the given functions in $L^1$. To see this, round the values
down on a fine mesh, cover each bounded level set of positive
value by countably many bounded open intervals of total length
within an arbitrary error of its measure, and truncate to a
finite union with small omitted length. Replace the finitely
many interval indicators of the disjoint components by linear
ramps at the endpoints. These approximations prove the formula.
\end{proof}

For the local vanishing argument alone, let $P,F,Q$ be
continuous at zero with $\Lambda(P,F,Q)=0$. Put $c=P(0)$,
$a=F(0)$, $b=Q(0)$. For every $\delta>0$ and all small $h$,
monotonicity in the last two arguments followed by local
comparison in the first gives
\[
 0\le h^2 L_h(c+\delta,(a-\delta)_+,(b-\delta)_+)
 \le \Lambda(P,F,Q)=0.
\]
Hence $\ell(c,a,b)=0$. In particular, in the proof of
Proposition~\ref{prop:c35_box} one may bound the section
supremum directly for the bump tests and take this local
limit. Equality of the normalized interval values along a
sequence $h\downarrow0$ also suffices to transfer the limiting
function between two such functionals. The argument concerns
the base line and tests pulled back from it. It does not
establish the four properties for the arithmetic supremum,
or symmetry in the last two scalar arguments.

\subsection{Separating two restrictions on sections}
\label{sec:c39}
\sectionopening{In this subsection, we reduce locality in the
first argument and disjoint additivity in the third argument
of Subsection~\ref{sec:c38} to the same rank estimate.
It suffices to control the average dimension missing from
the sum of two reduced spaces.}

Use the length and rank conventions of
Subsection~\ref{sec:c37}. Write $P_k(A;N)$ for $P_k(A)$
with reference space $N$. At a place $v$ suppose reduction
$A\mapsto\overline A$ is order preserving and preserves rank.
Assume
\begin{equation}\label{eq:c39_res}
 l_v(\widehat A+\widehat B)
          \ge a(v)r(\overline A+\overline B).
\end{equation}
In the power series model this follows from the unit pivots
of a matrix of generators of the sum as in Lemma~\ref{lem:c37_image}.
In particular no equality between reduction of a sum and
the sum of the reductions is required.

\begin{lem}\label{lem:c39_split}
For spaces $S,N,G$ at width $k$ put
\[
 d_v=r(S)-r\big(\overline{S\cap N}+\overline{S\cap G}\big).
\]
Assuming measurability, we have
\begin{equation}\label{eq:c39_split}
 0\le P_k(S;N)-P_k(S\cap G;N)\le\int a(v)d_v\,d\omega(v).
\end{equation}
\end{lem}
\begin{proof}
The left inequality follows by inclusion. At $v$ set
$U=\widehat{S\cap N}+\widehat{S\cap G}$. It lies in
$\widehat S$ and also in $\widehat N+\widehat{S\cap G}$.
By submodularity the increment of adjoining $\widehat S$
to the latter sum is at most $l_v(\widehat S)-l_v(U)$.
Use \eqref{eq:c39_res} and integrate.
\end{proof}

Here is a sufficient rank calculation before passage to the
image of the generators. Let $D$ be a generator space with
two subspaces $D_1,D_2$. Suppose a linear map on reductions
sends $\overline D$ onto $\overline S$ and sends the two
reduced subspaces into $\overline{S\cap N}$ and
$\overline{S\cap G}$, respectively. Assume rank obeys
rank-nullity for this map. If
\begin{align*}
 r(D)-r(D_1)&\le u,\qquad r(D)-r(D_2)\le w,\\
 r(D)-r(\overline D_1\cap\overline D_2)&\ge u+w-\epsilon_v,
\end{align*}
then $d_v\le\epsilon_v$. Indeed, the rank missing from
$\overline D_1+\overline D_2$ in $\overline D$ is the sum
of the first two codimensions minus the third, by modularity.
Passing to a quotient cannot increase it by rank-nullity.
If the map misses rank $\zeta_v$ in $\overline S$, the same
argument gives $d_v\le\epsilon_v+\zeta_v$.
The intersection in this calculation must be taken after
reduction. For example the lines spanned by $(1,0)$ and
$(1,\pi)$ in the power series model have zero generic
intersection and identical reductions.

Fix $F$ and hence the weight $a(v)$. Suppose
\[
 \Lambda(P,F,Q)=\sup_k P_k(K_k(P);N_k(Q))<\infty
\]
and that the terms converge to the supremum. For example,
this follows from \eqref{eq:c37_embed} and
$i_{jk}K_j(P)\subseteq K_k(P)$ by monotonicity. For given
$P,Q$ and an additional restriction $G_k$, suppose there are
approximating spaces $S_{n,k}$ with the following property.
For every $\delta>0$ one can fix $n$ so that for all
sufficiently large $k$,
\begin{align}
 \Lambda(P,F,Q)&\le P_k(S_{n,k};N_k(Q))+\delta,\notag\\
 e(S_{n,k},K_k(P))&\le\delta,\qquad
 \int a(v)d_v\,d\omega(v)\le\delta ,
 \label{eq:c39_approx}
\end{align}
where the defect uses $S_{n,k},N_k(Q),G_k$.
The first inequality is supplied by
Proposition~\ref{prop:c37_lower} under its hypotheses.
For the second it is enough that $S_{n,k}\subseteq W_{n,k}$
and $e(W_{n,k},K_k(P))$ tend to zero uniformly in $k$.
This controls the opposite direction from the first limit
in \eqref{eq:c37_order}. For the last inequality one may
first fix $n$ and then use the preceding rank calculation
with integrated error tending to zero as $k$ increases.

It follows that
\begin{equation}\label{eq:c39_limit}
 \lim_{k\to\infty} P_k(K_k(P)\cap G_k;N_k(Q))=\Lambda(P,F,Q).
\end{equation}
Indeed $e(S\cap G,K\cap G)\le e(S,K)$ by the injection
of $(S\cap G)/(S\cap G\cap K)$ into $S/(S\cap K)$, or
directly by modularity. Thus \eqref{eq:c39_split} and
\eqref{eq:c37_change} bound $\Lambda(P,F,Q)$ by the term
on the left of \eqref{eq:c39_limit} plus $(2+M)\delta$,
where $M=\int a\,d\omega$. Inclusion gives the reverse bound
without error.

\begin{prop}\label{prop:c39}
Assume $K_k$ reverses order and takes pointwise maxima to
intersections.
\begin{enumerate}
\item If \eqref{eq:c39_approx} holds with $G_k=K_k(R)$
whenever $R(w-v)=0$ for $F(v)Q(w)>0$, then the third
property of Subsection~\ref{sec:c38} holds.
\item Let $Q,Q'$ have disjoint nonzero sets. Write
$N=N_k(Q)$, $N'=N_k(Q')$ and assume
$N_k(Q+Q')=N\cap N'$. Suppose the integral representatives
of $N,N'$ preserve their sum and intersection, and that
\eqref{eq:c39_approx} holds with $G_k=N'$. Then
$\Lambda(P,F,Q+Q')=\Lambda(P,F,Q)+\Lambda(P,F,Q')$.
\end{enumerate}
\end{prop}
\begin{proof}
For the first assertion \eqref{eq:c39_limit} says adjoining
$R$ by pointwise maximum leaves the value unchanged.
If $P\le P'$ on the closed difference set, take $R$ equal
to $P$ outside it and zero inside. Now $\max(P',R)\ge P$,
so order reversal gives $\Lambda(P',F,Q)\le\Lambda(P,F,Q)$.

For the second assertion, at each width one has
\begin{align*}
 P_k(A;N')+P_k(A\cap N';N)
 &\le P_k(A;N\cap N')\\
 &\le P_k(A;N')+P_k(A;N).
\end{align*}
For the upper bound apply submodularity to
$\widehat A+\widehat N$ and $\widehat A+\widehat N'$.
Their intersection contains $\widehat A+\widehat{N\cap N'}$,
and their sum contains $\widehat{N+N'}$. Cancel the reference
lengths by modularity of rank. For the lower bound first
adjoin $\widehat{A\cap N'}$ to $\widehat{N\cap N'}$, then
adjoin $\widehat A$. Increasing the respective bases of
these two increments to $\widehat N$ and $\widehat N'$
can only decrease them. Integrate, put $A=K_k(P)$ and
pass to the limit using \eqref{eq:c39_limit}.
\end{proof}

Thus the remaining arithmetic issue here is simultaneous
control of the two restrictions after reduction, including
the upper approximation in \eqref{eq:c39_approx}. Generic
codimensions alone cannot supply that control.

\subsection{The width shift for a restriction of given degree}
\label{sec:c40}
\sectionopening{In this subsection, we calculate the three
codimensions used in Subsection~\ref{sec:c39} when the
generators come from a saturated object. We separate the
height and product assumptions from the compatibility of
the reductions.}

For an object $F$ of rank $r(F)$ and height $H(F)$ write
\[
 b_F(x)=\sup_{D\subseteq F}\{x r(D)-H(D)\},\qquad
 h_F(x)=b_F(x)-x r(F)+H(F).
\]
Assume finite values, monotone nonnegative ranks and a zero
subobject of height zero. The function $h_F$ is nonnegative
by taking $D=F$ and nonincreasing since each affine function
in the supremum after subtraction has nonpositive slope.
Assume the rank of the section space $\Gamma_k(F)$ is $b_F(k)$.

\begin{prop}\label{prop:c40_shift}
Fix a restriction of degree $d\ge0$ and approximating objects
$I_j$ of ranks $p_j\to1$ with $H(I_j)\to d$ and
$b_{I_j}(d)\to0$. Write $r=r(F)$. Suppose that imposing the
approximating restriction gives an object $F_j\subseteq F$
containing $I_j\otimes F$, and that
\begin{align}
 H(F_j)&=H(I_j\otimes F)=rH(I_j)+p_j H(F),\notag\\
 b_{F_j}(x)&=b_{I_j\otimes F}(x),\notag\\
 b_{I_j\otimes F}(x)&\le r b_{I_j}(d)+p_j b_F(x-d).
 \label{eq:c40_product}
\end{align}
For each $D\subseteq F$ suppose $I_j\otimes D$ is a subobject
of $I_j\otimes F$ of rank $p_j r(D)$ and height
$r(D)H(I_j)+p_j H(D)$. If the codimension $C_k(d)$ of the
restricted sections in $\Gamma_k(F)$ is the limit of
$b_F(k)-b_{F_j}(k)$, then
\begin{equation}\label{eq:c40_shift}
 C_k(d)=b_F(k)-b_F(k-d)=rd+h_F(k)-h_F(k-d).
\end{equation}
In particular $rd-h_F(k-d)\le C_k(d)\le rd$.
\end{prop}
\begin{proof}
The upper limit of $b_{F_j}(k)$ is at most $b_F(k-d)$
by \eqref{eq:c40_product}. For each fixed $D$ the lower
limit is at least
\[
 \lim_j\{kp_j r(D)-r(D)H(I_j)-p_j H(D)\}
        =(k-d)r(D)-H(D).
\]
Taking the supremum after this limit proves equality. The
two bounds follow from the properties of $h_F$.
\end{proof}

Three sufficient conditions for these hypotheses follow.
First, if $A\subseteq B$ have equal rank and height, assume
ranks are modular and heights satisfy
$H(A\cap D)+H(A+D)\le H(A)+H(D)$ for $D\subseteq B$.
Suppose also that height decreases under inclusion at equal
rank. Then $r(A\cap D)=r(D)$ and $H(A+D)\ge H(B)=H(A)$,
so $H(A\cap D)\le H(D)$. This proves $b_B=b_A$ by taking
suprema. It applies to the inclusion of the product in
$F_j$ when both ranks are $p_j r$.

Second, the height equality has a simple sufficient local
description. Suppose $H(T)=H_*(T)+\iint t_T(v,u)\,du\,d\omega(v)$
with nonnegative integrable tails on $u>0$, and
\[
 H_*(F_j)=r H_*(I_j)+p_j H_*(F),\qquad
 p_j r-t_{F_j}=(p_j-t_{I_j})(r-t_F).
\]
For $F$ saturated in the sense $t_F=0$, this gives
$t_{F_j}=r t_{I_j}$ and hence $H(F_j)=r H(I_j)+p_j H(F)$.
This description also controls $b_{I_j}(d)$. Let $a(v)\ge0$
have integral $d$ and put
\[
 L_a(T)=\int\!\int_0^{a(v)}(r(T)-t_T(v,u))\,du\,d\omega(v).
\]
Suppose $0\le t_T\le r(T)$, $H_*(T)\ge0$, $L_a$ is
increasing under inclusion, and $L_a(I_j)\to0$.
For $T\subseteq I_j$ one then has
\[
 d r(T)-H(T)\le L_a(T)\le L_a(I_j),
\]
since the omitted part of the tail is nonnegative. Taking
the supremum proves $b_{I_j}(d)\to0$. Also
$H(I_j)\to d$ follows if $p_j\to1$ and the nonnegative
quantity $H(I_j)-p_j d+L_a(I_j)$ tends to zero.

Third, the upper bound in \eqref{eq:c40_product} follows if
$b_T(x)=\int(x-u)_+\,d\sigma_T(u)$ for positive measures
of mass $r(T)$ and the measure of the product is the
convolution of the factor measures. Indeed
$(x-u-v)_+\le(d-u)_++(x-d-v)_+$. The measure and product
laws are assumptions in this calculation.

\begin{cor}\label{cor:c40_joint}
Consider the generator calculation of
Subsection~\ref{sec:c39}. Suppose the individual restrictions
have codimensions at most $rd_1,rd_2$ in $D$. At each relevant
place suppose one can identify $\overline D$ with the
reduction of $\Gamma_k(F)$, where $r(F)=r$. Suppose the
reductions of $D_1,D_2$ are contained in the reductions of
the spaces satisfying the respective restrictions, and
the intersection of the latter reductions is the reduction
of the jointly restricted space. Assume ranks are preserved
and that Proposition~\ref{prop:c40_shift} applies to this
joint restriction with $d=d_1+d_2$. Then
\[
 r(D)-r(\overline D_1\cap\overline D_2)
       \ge r(d_1+d_2)-h_F(k-d_1-d_2).
\]
If the individual codimensions also equal
\eqref{eq:c40_shift} for the same $b_F$, the missing rank
in $\overline D_1+\overline D_2$ is bounded by
\[
 h_F(k)-h_F(k-d_1)-h_F(k-d_2)+h_F(k-d_1-d_2).
\]
\end{cor}
\begin{proof}
The assumed intersection contains
$\overline D_1\cap\overline D_2$, so its codimension gives
a lower bound. Apply \eqref{eq:c40_shift}. For the second
claim subtract the joint codimension from the sum of the two
individual ones by modularity. The linear terms cancel.
\end{proof}

In particular if $h_F(x)\to0$ uniformly in the realizations
at the relevant places and $d_1+d_2$ is fixed, the integrated
error in \eqref{eq:c39_split} tends to zero for surjective
generator maps as in the calculation following that equation.
It suffices that the remainders tend to zero after integration
against $a(v)\,d\omega(v)$. For the intersection condition,
in the power series model it suffices that the section space
and the two restriction spaces are all defined over the
residue field in one basis, with joint restriction given by
intersection. Indeed one may extend a basis of their common
intersection separately to bases of the two restricted
subspaces and then complete the combined list to a basis of
the section space. These relations persist under extension
of scalars and reduction. Establishing such compatibility
for a common realization of the arithmetic restrictions,
and verifying the product laws and section limits there,
remain separate requirements.

\subsection{A common translation for reduction}
\label{sec:c41}
\sectionopening{In this subsection, we show how equality on a
family of generators controls all the restrictions used at a
place. We also bound the additional rank loss if the equalities
hold only approximately.}

Use the excess $e$ from Subsection~\ref{sec:c37} and the rank
distance $d(A,B)=e(A,B)+e(B,A)$. Assume that rank separates
nested spaces and satisfies modularity and rank-nullity. For
a fixed place let $R$ denote a rank-preserving, order-preserving
reduction on spaces of each arity. For the allowed linear
maps $f$ assume
\[
 f(RA)\subseteq R(fA),\qquad R(f^{-1}B)\subseteq f^{-1}(RB).
\]
Here and below $f$ on reduced spaces denotes the corresponding
reduced map. Assume reduction commutes with coordinate
permutations. On a class of constant spaces, closed under
the indicated operations, suppose reduction commutes with
images, inverse images and intersections. For example,
over the power series ring of Lemma~\ref{lem:c36_dvr}
these identities hold for spaces and maps defined over
the residue field, by row reduction there.

Let $Y$ be a rank-preserving realization in the constant
spaces. Suppose it commutes with intersections, the allowed
images and inverse images, and coordinate permutations.
Assume it fixes the constants in its domain. Set
$L(A)=R(Y(A))$.

\begin{lem}\label{lem:c41_agree}
If $R$ and $L$ agree on a family of generators, they agree
on the class generated by these and the constants under
the preceding operations and limits in rank distance.
More precisely, on a finite expression the error
$\delta(A)=e(RA,L(A))$ is at most the sum of the errors
at its generator occurrences.
\end{lem}
\begin{proof}
For equal ranks either direction of excess gives half the
distance. For an intersection, $R(A\cap B)\subseteq RA\cap RB$,
whereas $L(A\cap B)=L(A)\cap L(B)$. Hence
\[
 \delta(A\cap B)\le e(RA,L(A))+e(RB,L(B)),
\]
since the quotient of $RA\cap RB$ by its intersection with
$L(A)\cap L(B)$ injects into the direct sum of the two
individual quotients. Equivalently this follows by applying
modularity twice. For an image reverse the direction of excess to obtain
\[
 \delta(fA)=e(fL(A),R(fA))\le e(fL(A),f(RA))\le\delta(A).
\]
For an inverse image use
$e(f^{-1}U,f^{-1}V)\le e(U,V)$, since the induced map on
the corresponding quotients is injective. Permutations
preserve the error. This proves the sum bound by induction.
Finally every rank-preserving order-preserving map contracts
rank distance, since the intersection of the images contains
the image of the intersection. Thus the agreement set is
closed.
\end{proof}

For the translation application take generators $A(z)$
indexed by $z\in G$, and rank-preserving translations
$\tau_s A(z)=A(zs)$ fixing constants and commuting with the
operations above. Assume a realization $Y_0$ as above and
one $s$ at the given place such that
\begin{equation}\label{eq:c41_pure}
 RA(z)=R(Y_0(A(zs)))\qquad(z\in G).
\end{equation}
The lemma applies to $Y=Y_0\circ\tau_s$ on a common domain
stable under the translations. If $A$ is injective this $s$
is unique. Indeed $R$ preserves distances on constants by
the intersection identity, and $Y_0$ preserves distances
by the same argument. Take $z=1$ to compare two candidates.
For continuous generators on $\R\times K$, equality for a
countable dense set of $z$ suffices by continuity. Thus if
the same measurable choice $s(v)$ works almost everywhere
for each such $z$, one can remove a single null set.

\begin{prop}\label{prop:c41_rank}
Let $D$ be a generator space, $S=fD$, and $D_i=D\cap U_i$
for $i=1,2$. Let $D^*,U_i^*$ be constant comparison spaces
of the respective ranks with $r(fD^*)=r(S)$. Write
\[
 \delta_D=e(RD,RD^*),\qquad \delta_i=e(RU_i,RU_i^*).
\]
Suppose $r(D_i)\ge r(D)-u_i$ and
\[
 r(D^*\cap U_1^*\cap U_2^*)\le r(D)-u_1-u_2+\epsilon .
\]
If $fD_1\subseteq S\cap N$ and $fD_2\subseteq S\cap G_1$,
the defect of Lemma~\ref{lem:c39_split} for $S,N,G_1$ is
at most
\begin{equation}\label{eq:c41_rank}
 \epsilon+2\delta_D+\delta_1+\delta_2 .
\end{equation}
\end{prop}
\begin{proof}
The intersection $RD_1\cap RD_2$ is contained in
$RD\cap RU_1\cap RU_2$. Comparing these three factors with
their constant counterparts as in Lemma~\ref{lem:c41_agree}
bounds the rank of the intersection by
$r(D)-u_1-u_2+\epsilon+\delta_D+\delta_1+\delta_2$.
Modularity gives the bound
$\epsilon+\delta_D+\delta_1+\delta_2$ for the rank missing
from $RD_1+RD_2$ in $RD$. Also $f(RD)\subseteq RS$ and
\[
 r(RS)-r(f(RD))=r(f(RD^*))-r(f(RD))
 \le e(f(RD^*),f(RD))\le\delta_D .
\]
The first equality uses compatibility on constants.
The image of $RD_1+RD_2$ lies in
$R(S\cap N)+R(S\cap G_1)$. Rank-nullity gives
\eqref{eq:c41_rank}.
\end{proof}

In the exact case take $D^*=Y(D)$ and $U_i^*=Y(U_i)$.
It suffices even to know directly that $RU_i=RU_i^*$.
Then the joint codimension estimate on the constant spaces
from Corollary~\ref{cor:c40_joint} suffices. In particular
one need not assert that reduction commutes with arbitrary
intersections of moving spaces.

For locality, suppose the weight at $v$ is
$a(v)=U(v)F(s(v))$ with $U(v)\ge0$, and the additional
function $B$ satisfies $B(wz^{-1})=0$ whenever $F(z)Q(w)>0$.
At a place of positive weight the two functions
$Q(w)$ and $B(ws(v)^{-1})$ have disjoint nonzero sets.
Their maximum therefore has integral $\int Q+\int B$ by
right invariance. This is the joint degree needed in the
preceding calculation if translation identifies the second
restriction with this shifted function. The existence of the
realization, the support of the weight on places satisfying
\eqref{eq:c41_pure}, and the identification of its translated
sections with the prescribed restrictions are still arithmetic
hypotheses.

\subsection{Normalizing the measure on translations}
\label{sec:c42}
\sectionopening{In this subsection, we derive the weight
$a(v)$ used in Subsection~\ref{sec:c41} from a family of
depth functions. We recover the measure for a varying center
from countably many fixed centers. A growth estimate then
determines the sign and size of the exponential factor.}

Keep $G=\R\times K$, the invariant distance and product
measure $dx$ of Subsection~\ref{sec:c31}. Consider a family
of realizations indexed by $y$ on a measure space
$(\Omega,\omega)$. For each $y$ let $E_y$ be a measurable
set of places admitting the common translation
$s_y(v)$ of \eqref{eq:c41_pure}, chosen measurably there.
Assume $\omega(E_y)>0$ for at least one $y$.
For $v\in E_y$, $z\in G$ and $t\ge0$ let $T_y(v,z,t)$
be a jointly measurable function, nonincreasing and right
continuous in $t$. Fix $t_0<\lambda_0$ and assume
\[
 T_y(v,s_y(v),0)>\lambda_0,\qquad
 \lim_{t\to\infty} T_y(v,z,t)\le t_0 .
\]
The center $z$ here indexes the translate by $z^{-1}$.
For $l>t_0$ define
\[
 q_y(v,z,l)=\inf\{t\ge0:T_y(v,z,t)\le l\},\qquad
 p_y(v)=q_y(v,s_y(v),\lambda_0).
\]
These are measurable since
$\{q_y(v,z,l)>t\}=\{T_y(v,z,t)>l\}$. In particular $0<p_y(v)<\infty$ on $E_y$.
Extend $p_y$ by zero outside $E_y$.

\begin{prop}\label{prop:c42_mass}
Suppose the functions $T_y$ are uniformly equicontinuous in
$z$ over $y,v,t$ and for every $z$ satisfy
\begin{equation}\label{eq:c42_height}
 \int_{E_y}\!\int_0^\infty (T_y(v,z,t)-t_0)_+\,dt\,d\omega(v)
                \le C e^{-\lambda(z)}.
\end{equation}
For each $z$ in one countable dense set, and rational
$l>\lambda_0$, assume that the measures
\[
 B\longmapsto\int_{E_y\cap s_y^{-1}(B)}
                         q_y(v,z,l)\,d\omega(v)
\]
are independent of $y$. Then the image $m$ of
$p_y\,d\omega$ under $s_y$ is also independent of $y$,
nonzero, and for some fixed $\delta>0$ satisfies
\begin{equation}\label{eq:c42_ball}
 m(B(z,\delta))\ll e^{-\lambda(z)}\qquad(z\in G).
\end{equation}
\end{prop}
\begin{proof}
Choose rationals $l_n\downarrow\lambda_0$ strictly above
$\lambda_0$. For each $n$ choose a Borel map $z_n(x)$ to
the dense set by taking its first point within distance
$\delta_n$ of $x$, where $\delta_n\downarrow0$ is small
enough that the change in $T_y$ is less than
$(l_n-\lambda_0)/2$. Then
\[
 0\le q_y(v,z_n(s_y(v)),l_n)\le p_y(v).
\]
Indeed at depth $p_y(v)$ the original value is at most
$\lambda_0$. At every fixed depth strictly below $p_y(v)$
it is strictly greater, so the approximants converge to
$p_y(v)$. On the inverse image of any Borel set their
integrals are independent of $y$ by summing over the
countable partition into values of $z_n$. Fatou's lemma
and the upper bound show that these integrals converge to
the required mass, even when infinite.

For the ball bound, choose $l$ strictly between $t_0$ and
$\lambda_0$. For $s_y(v)\in B(z,\delta)$ with $\delta$
small enough, $T_y(v,z,t)>l$ throughout $0\le t<p_y(v)$.
Thus \eqref{eq:c42_height} bounds $(l-t_0)m(B(z,\delta))$.
Compact sets admit finite covers by such balls. Positivity
on a set of positive measure gives $m\ne0$.
\end{proof}

\begin{prop}\label{prop:c42_haar}
Suppose in addition that each $\tau\in G$ admits a pair
of realizations $y,y'$ with $E_{y'}=E_y$ up to null sets,
and, almost everywhere there,
\[
 s_{y'}(v)=s_y(v)\tau^{-1},\qquad
 p_{y'}(v)=g_\tau p_y(v)
\]
for a constant $g_\tau>0$. Then $g_\tau=e^{\lambda(\tau)}$.
There is a constant $c_0>0$ common to all realizations such
that for every nonnegative Borel function $F$,
\begin{equation}\label{eq:c42_norm}
 \int_{E_y} c_0 p_y(v)e^{\lambda(s_y(v))}
                       F(s_y(v))\,d\omega(v)=\int_G F(x)\,dx .
\end{equation}
\end{prop}
\begin{proof}
For any Borel set $B$, the common image gives
$m(B)=g_\tau m(B\tau)$. Choose $z$ with
$0<m(B(z,\delta))<\infty$, possible by a countable cover.
Right invariance of distance and iteration give
\[
 m(B(z,\delta))=g_\tau^n m(B(z\tau^n,\delta))
 \ll e^{-\lambda(z)}(g_\tau e^{-\lambda(\tau)})^n .
\]
Thus $g_\tau\ge e^{\lambda(\tau)}$. Applying the set
identity twice gives $g_{\tau^{-1}}g_\tau=1$, proving
equality. It follows that $d\mu(x)=e^{\lambda(x)}dm(x)$
is right invariant, since the factor gained under right
translation is exactly canceled by the change in $m$.

Integrate $f(xy)g(x)$ against
$d\mu(x)\,dy$ for nonnegative bounded Borel functions of
compact support. Integration first in $y$ gives
$(\int f\,dx)(\int g\,d\mu)$. Changing $x$ to $xy$ first
gives $(\int f\,d\mu)(\int g\,dx)$ since $dy$ is also
invariant under inversion and left translation. Taking $g$
to be the indicator of a compact slab of positive $\mu$-mass
shows that $\mu$ is a positive constant multiple of $dx$.
Its reciprocal gives $c_0$, and monotone convergence gives
\eqref{eq:c42_norm}.
\end{proof}

A sufficient condition for the scalar relation is that for
each $\tau$ the function of $b\ge0$ given by
$T_{y'}(v,s_{y'}(v),p_y(v)b)$ be independent of $v$ on a
common set of full measure in $E_y$. Its first depth at or
below $\lambda_0$ is $p_{y'}(v)/p_y(v)$. It suffices to
impose this condition at rational $b$ by right continuity.
For a fixed $\tau$ the resulting normalized weights
$c_0p_y(v)e^{\lambda(s_y(v))}$ agree almost everywhere for
the two realizations. The exceptional set may depend on
$\tau$. Formula~\eqref{eq:c42_norm} gives the required
degree for the weight supported on the places of common
translation. The hypotheses on fixed-center masses, the
height estimate, and covariance of the local depths still
require an arithmetic construction.

\subsection{Recovering the fixed-center masses}
\label{sec:c43}
\sectionopening{In this subsection, we reduce the Borel
measure hypothesis of Proposition~\ref{prop:c42_mass} to
countably many scalar integrals. Only finite minima are
needed. In particular, the exceptional realizations can be
discarded before a Borel set is specified.}

For each realization $y$ suppose that
\[
 d_y(v,u,w)=
 \operatorname{dist}\bigl(RA(u),R(Y_0(A(w)))\bigr)
\]
in the notation of \eqref{eq:c41_pure} is measurable in $v$
and continuous in $(u,w)$. Suppose the solutions $s$ of
$d_y(v,u,us)=0$ for all $u\in G$ are unique when they exist.
Take $E_y$ to be the entire locus of existence up to null
sets, with $s_y$ the solution there. For each fixed center
and rational level from Proposition~\ref{prop:c42_mass}
let $D_y$ be a nonnegative integrable extension of the
corresponding $q_y$ to $\Omega$. Its values outside $E_y$
need not vanish.

Fix a dense sequence $(u_i)_{i\ge1}$ in $G$ and numbers
$r_n\downarrow0$ with $0<r_n<\gamma$ for some $\gamma>0$.
Let $\mathcal C$ consist of nonempty finite unions of
closed balls with centers in a fixed countable dense set
and positive rational radii. These sets are compact.
Choose a dense sequence $(s_{C,j})_{j\ge1}$ in each
$C\in\mathcal C$. Suppose that for $1\le i\le n$ there
are nonnegative measurable functions $N_{y,C,n,i,j}$ with
\begin{equation}\label{eq:c43_test}
 N_{y,C,n,i,j}(v)>0
 \quad\Longleftrightarrow\quad
 d_y(v,u_i,u_i s_{C,j})<r_n
\end{equation}
almost everywhere. Write $\alpha=(C,n,i,j)$.

\begin{prop}\label{prop:c43}
Suppose for each $D$, each finite nonempty list $L$ of
these indices and each positive integer $k$ that
\begin{equation}\label{eq:c43_min}
 \int_\Omega \min\bigl(D_y(v),\,k\min_{\alpha\in L}
                   N_{y,\alpha}(v)\bigr)\,d\omega(v)
\end{equation}
is independent of $y$. Then the measures in
Proposition~\ref{prop:c42_mass} for all the specified
fixed centers and levels are independent of $y$.
The same conclusion holds on one common generic set if
each scalar equality to a prescribed constant holds on
a generic set of its own, provided generic sets form a
proper filter closed under countable intersections.
\end{prop}
\begin{proof}
There are only countably many hypotheses to impose at
once. For fixed $y$ we may likewise discard a single null
set of places for all tests. By monotone convergence as
$k\to\infty$, \eqref{eq:c43_min} gives the $D_y\,d\omega$
mass of every finite nonempty intersection of the events
in \eqref{eq:c43_test}. Inclusion-exclusion gives the
masses of finite unions of such intersections.

Fix $C$ and set
\[
 H_{y,n}=\bigcup_{j\ge1}\bigcap_{i=1}^n
 \{v:d_y(v,u_i,u_i s_{C,j})<r_n\}.
\]
The masses of $H_{y,n}$ are common by increasing the
finite bound on $j$. The events decrease with $n$.
Their intersection agrees up to null sets with
$E_y\cap s_y^{-1}(C)$. Indeed a solution in $C$ gives a
relatively open neighborhood of successful candidates for
each finite test, hence a successful sequence element.
Conversely, choose a successful candidate for each $n$.
A subsequence converges in $C$ to some $s$. For each
fixed $i$, continuity and $r_n\to0$ give
$d_y(v,u_i,u_i s)=0$. Density and continuity give the
same equality for every $u$, and uniqueness identifies
$s$. Finiteness of the integral of $D_y$ now gives the
common mass on $C$ by continuity from above.

Every nonempty open set is an increasing union of members
of $\mathcal C$, by enumerating the closed balls contained
in it. Thus the finite image measures agree on open sets,
including $G$. To see directly that they agree on Borel
sets, for any pair take their sum $\sigma$. The sets
approximable in $\sigma$-measure by open sets include
closed sets by shrinking open neighborhoods. They are
closed under complements by approximating the complement
of an open approximant by an open set, and under countable
unions by first truncating the union and then adding the
finite errors. Thus every Borel set has such approximants,
which proves the assertion.
\end{proof}

The strict inequality in \eqref{eq:c43_test} has a useful
quantile interpretation. Suppose the two objects compared
have rank $a$ and distance equal to the rank of their join
minus that of their intersection. By the rank identity
their join has rank $a+d_y/2$. If its tail at zero is one
minus this rank, take the first depth at which the tail
is at most $1-a-r_n/2$ as $N_{y,\alpha}$. Right continuity
and monotonicity give exactly \eqref{eq:c43_test}, including
zero depth at equality. A limiting tail at most
$1-a-\gamma/2$ ensures finite depth. This calculation
explains the factor $1/2$ and leaves the common integrals
\eqref{eq:c43_min} to be proved. Equality of the separate
integrals of $D_y$ and the individual tests would not
suffice. On two atoms of equal mass one can take $D_y$
to indicate the first atom and a test to indicate either
atom, changing the integral of their minimum.

\subsection{Computing the common integrals from ranks of sections}
\label{sec:c44}
\sectionopening{In this subsection, we give a criterion for
\eqref{eq:c43_min} using only the ranks of sections of
approximating objects. We take the limit in the section
degree first. No uniform rate in the approximation index
or in the realization is needed.}

Use the proper filter of Subsection~\ref{sec:c43}, closed
under countable intersections. We state the numerical
hypotheses on the auxiliary objects explicitly. Each object
$F$ over $y$ has normalized rank $r(F)\in[0,1]$, height
$h(F)$ and, for a nonnegative integrable function $J$ on
the places, an error $L(J,F)\ge0$. Write $M(J)=\int J\,d\omega$.
Suppose
\begin{equation}\label{eq:c44_lower}
 h(F)\ge r(F)M(J)-L(J,F).
\end{equation}
For example, if the local law at $v$ on $[0,\infty)$ has
mass $r(F)$, one can take $L$ to be the integrated mean
of $(J(v)-e)_+$ against these laws, without dividing by
their mass, provided $h(F)$ dominates the integrated first
moment of $e$. Indeed $e+(J(v)-e)_+\ge J(v)$.
Call a sequence $F_n$ an approximation to $J$ if
\[
 r(F_n)\longrightarrow1,\qquad L(J,F_n)\longrightarrow0,
 \qquad h(F_n)\longrightarrow M(J).
\]

Assume the following operations on families of objects
over the realizations. They must give families for which
the section hypothesis below is available.
\begin{enumerate}
\item For $F,H$ let $U=F\vee H$ and $V=F\wedge H$. Assume
\[
 \begin{split}
 r(U)+r(V)&=r(F)+r(H),\\
 h(U)+h(V)&\le h(F)+h(H),\\
 \max\{L(\min(J,J'),U),L(\max(J,J'),V)\}
 &\le L(J,F)+L(J',H).
 \end{split}
\]
\item After taking separate copies if necessary, preserving
the individual data and target functions, assume a product
$P$ is available with
\[
 \begin{split}
 r(P)&=r(F)r(H),\\
 h(P)&=r(H)h(F)+r(F)h(H),\\
 L(J+J',P)&\le L(J,F)+L(J',H).
 \end{split}
\]
Only products of copies of a single family and their
successive products are needed here.
\end{enumerate}
For each family $F_y$ used in the calculation let $b_y(j)$
be the rank of its sections of degree $j$, for positive
integers $j$. Assume for generic $y$ that
\begin{equation}\label{eq:c44_sections}
 b_y(j)=j r(F_y)-h(F_y)+o_y(1)\qquad(j\to\infty).
\end{equation}
For each fixed $j$ suppose $b_y(j)$ has a common value for
generic $y$. It suffices that these ranks are limits as
$m\to\infty$ of ranks of images under rank-preserving
embeddings at $y$ of objects $B_{j,m}$ independent of $y$.
Indeed for each $m$ those image ranks are then fixed, and
one can intersect the countably many generic sets before
passing to the limit.

\begin{prop}\label{prop:c44}
Under these hypotheses, suppose the individual functions
$D_y,N_{y,\alpha}$ in Subsection~\ref{sec:c43} are
nonnegative integrable and each has an approximation by
families as above for generic $y$. Then \eqref{eq:c43_min}
is constant on one generic set for all the specified tests.
In particular the fixed-center measures agree there.
\end{prop}
\begin{proof}
For one family intersect the generic sets for the section
ranks and \eqref{eq:c44_sections}. Denote the common ranks
by $b(j)$. For any $y$ in the intersection,
\[
 r(F_y)=\lim_{j\to\infty}\frac{b(j)}j,\qquad
 h(F_y)=\lim_{j\to\infty}\bigl(jr(F_y)-b(j)\bigr).
\]
Thus both numbers are common. The second limit uses the
exact slope obtained from the first, since multiplying a
slope error by $j$ need not give a vanishing error.

Fix $y$ where the hypotheses hold and take approximations
$F_n,H_n$ to $J,J'$. The product identities immediately
give an approximation to $J+J'$. For the join and meet,
the two ranks tend to one since each is at most one and
their sum tends to two. Both errors tend to zero. By
\eqref{eq:c44_lower} the lower limits of the two heights
are at least $M(\min(J,J'))$ and $M(\max(J,J'))$,
respectively. Their sum has upper limit at most
$M(J)+M(J')$, exactly the sum of these lower bounds.
Subtracting each lower bound from this upper bound proves
convergence of the other height. In particular the join
approximates the minimum.

For each $k$ first form $k$ copies of each test by repeated
products, then take joins of the resulting objects and
the approximant to $D_y$. The height of the resulting
family at each fixed $n$ is common by the section argument.
Its limit is \eqref{eq:c43_min}. There are only countably
many families, indices and section degrees involved, so a
single generic set works throughout. Apply
Proposition~\ref{prop:c43}.
\end{proof}

This criterion avoids taking section kernels of limiting
functions. It still requires the individual quantile
approximations, including convergence of their heights,
and the section and operation laws for the finite objects.
In particular, pointwise convergence of local tails alone
does not establish the required height convergence.
\subsection{Approximation at a discontinuous quantile}
\label{sec:c45}
\sectionopening{In this subsection, we prove the convergence
required in Proposition~\ref{prop:c44} from finite sorting
identities. A small upward shift of the threshold removes
the contribution of a plateau at the specified level.
Subtracting the limiting tail before integration is essential
when the set of places has infinite measure.}

Fix a realization and one object $I$ with
$c=1-r(I)$. Let $T(v,a)$ be a measurable tail with values
in $[c,1]$, nonincreasing and right continuous in $a\ge0$
with limit $c$. Suppose
\[
 h(I)=d+\int_\Omega\int_0^\infty(T(v,a)-c)\,da\,d\omega(v)
 <\infty,\qquad d\ge0.
\]
Here $d$ is the part of the height not measured by the
finite local lengths. For $t>c$ put
$J(v)=\inf\{a\ge0:T(v,a)\le t\}$. Then $J$ is measurable
and $(t-c)M(J)\le h(I)-d$, by integration over $a<J(v)$.

For $0\le p\le1$ put $B_{m,k}(p)=\Pr\{\operatorname{Bin}(m,p)\ge k\}$,
the probability of at least $k$ successes in $m$ independent
trials of success probability $p$. Thus $B_{m,k}(p)=0$ for
$k>m$. Set
\[
 j_m=\lfloor m(t+m^{-1/3})\rfloor,\qquad
 b_m(p)=B_{m,j_m+1}(p),\qquad
 A_m(p)=m B_{m-1,j_m}(p)\qquad(m\ge1).
\]
Assume that sorting $m$ separate copies gives a family
$F_m$ with
\begin{equation}\label{eq:c45_sort}
 1-r(F_m)=b_m(c),\quad T_m(v,a)=b_m(T(v,a)),\quad
 0\le d_m\le A_m(c)d .
\end{equation}
The sorting index in the complementary convention is
$\max(0,m-j_m)$, since more than $j_m$ failures means
fewer than $m-j_m$ successes. Assume the same height
decomposition for $F_m$ with $T_m,b_m(c),d_m$ replacing
$T,c,d$, and the local error formula
\[
 L(J,F_m)=\int_\Omega\int_0^{J(v)}(1-T_m(v,a))\,da\,d\omega(v).
\]
This formula follows in the local law model of
Subsection~\ref{sec:c44} when $T_m$ is $b_m(c)$ plus
the mass of $(a,\infty)$ in the finite law. Indeed
$(J-e)_+=|\{a\in[0,J):e\le a\}|$.

\begin{prop}\label{prop:c45}
Under these hypotheses $F_m$ approximates $J$ in the sense
of Subsection~\ref{sec:c44}. For $c<t<1$ one has
\begin{equation}\label{eq:c45_bound}
 0\le h(F_m)-r(F_m)M(J)+L(J,F_m)
       \le A_m(t)h(I),\qquad
 A_m(t)\le m\exp(-m^{1/3}/2)
\end{equation}
for all sufficiently large $m$.
\end{prop}
\begin{proof}
If $t\ge1$, $J=0$, $j_m\ge m$ and all three quantities
in \eqref{eq:c45_sort} vanish. Assume $c<t<1$.
Differentiating the binomial sum and canceling successive
terms gives, for $j_m<m$,
\[
 b_m'(p)=m\binom{m-1}{j_m}p^{j_m}(1-p)^{m-1-j_m}
             \le A_m(p).
\]
For $j_m\ge m$ both sides are zero. By coupling the trials
with common independent uniform variables, $A_m$ is
nondecreasing. Thus for $c\le p\le t$,
\[
 0\le b_m(p)-b_m(c)\le A_m(t)(p-c),\qquad
 b_m(c)\le c A_m(t),
\]
the last bound following by integration from zero.
On $a\ge J(v)$ we have $T(v,a)\le t$. Splitting the height
integral at $J(v)$, the middle expression of
\eqref{eq:c45_bound} equals exactly
\[
 d_m+\int_\Omega\int_{J(v)}^\infty
              (b_m(T(v,a))-b_m(c))\,da\,d\omega(v).
\]
The preceding comparison and \eqref{eq:c45_sort} prove the
first estimate.

For a Bernoulli variable $X$ of mean $t$, the function
$\log\mathbb E e^{s(X-t)}$ vanishes to first order at zero
and has second derivative $u(1-u)\le1/4$, where
$u=te^s/(1-t+te^s)$. Hence it is at most $s^2/8$.
For a sum of $m-1$ independent copies the probability of
exceeding or attaining its mean plus $x>0$ is therefore
at most $\exp(-sx+(m-1)s^2/8)$ for $s>0$, by integration
of the exponential over that event. Take $s=4x/(m-1)$.
Since $j_m-(m-1)t\ge m^{2/3}-1$, we may use
$x=m^{2/3}/2$ for all large $m$. This proves the second
estimate and $r(F_m)\to1$.

For fixed $p>t$, $b_m(p)\to1$. Indeed eventually
$j_m/m<(p+t)/2$, and the probability that the sample
mean is at most this midpoint is at most
$4p(1-p)/(m(p-t)^2)$ by its variance. Thus for
$a<J(v)$ we have $T_m(v,a)\to1$. Dominated convergence
first on this interval and then on $\Omega$ with
majorant $J(v)$ for the inner integral
gives $L(J,F_m)\to0$. Now \eqref{eq:c45_bound} gives
$h(F_m)\to M(J)$.
\end{proof}

For instance, on a single place of mass one take $c=d=0$
and $T=1/2$ on $[0,1)$, zero thereafter. At $t=1/2$ the
quantile is zero. With the unshifted index $\lfloor mt\rfloor$
the local contribution would be $1/2$ for every odd $m$
by symmetry. This is why convergence below the quantile
alone would leave a gap.

For $D_y$ take the tail of the fixed-center object on all
places at threshold $t=l$, requiring that it extend the
given tail on $E_y$ and have limiting value at most $t_0$.
For the tests take the join described after
Proposition~\ref{prop:c43} at threshold $1-a-r_n/2$.
The prescribed bound $1-a-\gamma/2$ is strictly smaller.
Thus both uses have the strict gap needed above, provided
the stated limiting bounds hold. The finite sorting laws
\eqref{eq:c45_sort}, compatibility with the section families
and the height decompositions remain hypotheses.

\subsection{Finite sorting and the derivative of the binomial tail}
\label{sec:c46}
\sectionopening{In this subsection, we derive
\eqref{eq:c45_sort} from laws involving a single new copy
at a time. In fact the hidden part of the height is given
by a binomial point probability. This gives the derivative
of the very polynomial that transforms the local tails.}

Work in a bounded modular lattice with the height decomposition
of Subsection~\ref{sec:c45} for every object $H$. Write
$c_H=1-r(H)$, $T_H$ for the tail, $d_H$ for the hidden part,
and
\[
 \ell_H(v,a)=\int_0^a(1-T_H(v,x))\,dx .
\]
Assume the following laws.
\begin{enumerate}
\item Height is modular:
$h(H\vee H')+h(H\wedge H')=h(H)+h(H')$ for all objects
$H,H'$. For each $v,a$ the function $\ell$ is nondecreasing
in the lattice order and submodular:
$\ell_{H\vee H'}+\ell_{H\wedge H'}\le\ell_H+\ell_{H'}$. The top and bottom
have respective constant tails and coranks $0,1$ and both
have zero hidden part.
\item Let $X$ be a new copy of $I$, with data $T,c,d$.
For each $H$ obtained from earlier copies by joins and
meets, including the top and bottom, assume
\begin{equation}\label{eq:c46_pair}
 \begin{split}
 T_{H\vee X}&=T_HT,\qquad d_{H\vee X}=c\,d_H+c_H d,\\
 \ell_{H\vee X}+\ell_{H\wedge X}&=\ell_H+\ell_X .
 \end{split}
\end{equation}
These are the separation hypotheses. They concern the
new copy relative to the entire preceding construction.
Pairwise identities only between the original copies
would not justify the induction.
\end{enumerate}
Tail and length identities may be imposed off a common null
set of places, for all depths there.

Starting with $S_{0,k}=\bot$ for $k>0$ and $S_{m,0}=\top$,
put, with $X$ the next copy,
\[
 S_{m+1,k}=S_{m,k}\vee(S_{m,k-1}\wedge X)\qquad(k\ge1).
\]
For each $m$ the terms decrease in $k$ by induction and monotonicity of
both operations, and $S_{m,k}=\bot$ for $k>m$.
Put $P_{m,k}(s)=1-B_{m,k}(1-s)$.

\begin{prop}\label{prop:c46}
For every $m,k\ge0$,
\[
 T_{S_{m,k}}=P_{m,k}(T),\qquad
 c_{S_{m,k}}=P_{m,k}(c),\qquad
 d_{S_{m,k}}=P_{m,k}'(c)d .
\]
In particular $F_m=S_{m,\max(0,m-j_m)}$ satisfies
\eqref{eq:c45_sort}.
\end{prop}
\begin{proof}
Fix $F\le G$ in the preceding sequence and put
$U=F\vee(G\wedge X)$. Modularity gives
$U=G\wedge(F\vee X)$ and $G\vee(F\vee X)=G\vee X$.
Submodularity on $G,F\vee X$ gives the upper bound in
\[
 \ell_U=\ell_G+\ell_{F\vee X}-\ell_{G\vee X}.
\]
For the reverse bound apply submodularity to $U,X$.
Their join is $F\vee X$ and their meet contains
$G\wedge X$. Consequently
\[
 \ell_U\ge\ell_{F\vee X}+\ell_{G\wedge X}-\ell_X
          =\ell_{F\vee X}+\ell_G-\ell_{G\vee X}
\]
by \eqref{eq:c46_pair}. Taking right derivatives in $a$
is legitimate by right continuity of the tails. Thus
\[
 T_U=T_G+T_{F\vee X}-T_{G\vee X}
     =T T_F+(1-T)T_G .
\]
Passing to the limit in depth gives the same relation
with $T$ replaced by $c$ and each tail by its corank.
Subtract this limiting identity from the preceding tail
identity before integrating. The finite local contributions
therefore satisfy the same additive identity as the heights
on $U,G,F\vee X,G\vee X$. Subtraction gives
\[
 d_U=d_G+d_{F\vee X}-d_{G\vee X}
     =c\,d_F+(1-c)d_G+(c_F-c_G)d .
\]

Conditioning on the last trial gives for $k\ge1$
\[
 P_{m+1,k}(s)=sP_{m,k}(s)+(1-s)P_{m,k-1}(s).
\]
With $F=S_{m,k}$ and $G=S_{m,k-1}$ this proves the first
two formulas inductively. Differentiating the polynomial
recursion gives precisely the last recursion for $d_U$
after evaluation at $c$ and multiplication by $d$.
The initial polynomials are constant with the prescribed
values and zero derivatives. This proves all three formulas
without dividing by $d$ or excluding endpoint values of $c$.

For the specified index, counting failures gives
$P_{m,\max(0,m-j_m)}(s)=b_m(s)$, also when $j_m\ge m$
since both sides then vanish. Hence for $m\ge1$,
\[
 d_{F_m}=m\,\Pr\{\operatorname{Bin}(m-1,c)=j_m\}\,d
           \le A_m(c)d ,
\]
by the derivative calculation in Proposition~\ref{prop:c45}.
\end{proof}

The binomial trials here compute polynomials. Existence of
copies obeying \eqref{eq:c46_pair} in the arithmetic
construction still requires proof.

\subsection{The separation laws for two objects}
\label{sec:c47}
\sectionopening{In this subsection, we reduce the three
identities in \eqref{eq:c46_pair} to evaluations of length
functions and a height calculation. The integral for the
minimum of two auxiliary depths must be exact. The
corresponding individual integrals may have a deficit.}

Use the notation of Subsection~\ref{sec:c46} for $H,X$.
Take the bottom object to have rank and height zero.
If either object is bottom, \eqref{eq:c46_pair} follows
immediately from the lattice identities and the bottom
tail $1$. For the remaining pairs write $r=r(H)>0$,
$s=r(X)>0$, $u=1-r$, $w=1-s$.

Use auxiliary
length data $x,y$ attached to $H,X$ respectively. Denote
the nonnegative finite length of a datum $z$ by $C(z)$.
Write $K_A(z)$ for the length obtained by testing an
object $A$ against $z$. On the linear span of the test
functions used below assume a well-defined linear map
$\mathcal D$ to functions of $(v,a)$ for $a\ge0$, with
$\mathcal D C=1$ and $\mathcal D K_A=T_A$. Thus equal
functions of $z$ give equal local functions. We require
the following evaluations, with $\wedge,\vee$ between
auxiliary data denoting their own operations.
\begin{enumerate}
\item For $A=H,X,H\wedge X$ the respective data are
$x,y,x\vee y$, the respective ranks are $r,s,rs$, and
\[
 K_A(z)=c_A C(z)+r(A) C(x_A\wedge z),\qquad
 h(A)=b_A+r(A) C(x_A),
\]
where $x_A$ is the indicated datum. Assume
$b_{H\wedge X}=s b_H+r b_X$ and
$C(x\vee y)+C(x\wedge y)=C(x)+C(y)$.
\item The composite test satisfies
\begin{equation}\label{eq:c47_cut}
 K_{H\vee X}(z)=w K_H(z)+s K_H(y\wedge z).
\end{equation}
We use associativity of the auxiliary meet in this formula.
\item Write $f,g$ for the local functions assigned by
$\mathcal D$ to $C(x\wedge\cdot),C(y\wedge\cdot)$.
Assume they are tails of probability laws on $[0,\infty]$.
Under the product of these two laws at $v$, let $E,E'$
be the two coordinates. Suppose the local functions
assigned to $C((x\wedge y)\wedge\cdot)$ and
$C((x\vee y)\wedge\cdot)$ are the tails of
$\min(E,E')$ and $\max(E,E')$, respectively, and
\begin{equation}\label{eq:c47_min}
 C(x\wedge y)=\int_\Omega
       \mathbb E_v[\min(E,E')]\,d\omega(v).
\end{equation}
Assume measurability of these families of laws.
\end{enumerate}
All identities involving local functions are understood
for every nonnegative depth off a common null set.

\begin{prop}\label{prop:c47}
These hypotheses and modularity of height imply
\eqref{eq:c46_pair}.
\end{prop}
\begin{proof}
Since $\{\min(E,E')>a\}=\{E>a\}\cap\{E'>a\}$ and
$\{\max(E,E')\le a\}=\{E\le a\}\cap\{E'\le a\}$, the
tails of $\min(E,E')$ and $\max(E,E')$ are $fg$ and
$f+g-fg$, even at atoms. Applying $\mathcal D$ gives
\[
 T_H=u+rf,\qquad T_X=w+sg,\qquad
 T_{H\wedge X}=1-rs+rs(f+g-fg).
\]
Expanding the right side of \eqref{eq:c47_cut} before
applying $\mathcal D$ gives
\[
 T_{H\vee X}=w(u+rf)+s(ug+rfg)=T_H T_X .
\]
In particular $T_{H\vee X}+T_{H\wedge X}=T_H+T_X$.
Integration of the complementary tails up to $a$ proves
the length identity.

By modularity and the height formulas,
\[
 \begin{split}
 h(H\vee X)
 &=h(H)+h(X)-s b_H-r b_X-rs C(x\vee y)\\
 &=w h(H)+u h(X)+rs C(x\wedge y).
 \end{split}
\]
For any object $A$ let $V_A=h(A)-d_A$ be its integrated
finite length. Taking limits in the product of tails gives
$c_{H\vee X}=uw$. The identity
\[
 T_H T_X-uw=w(T_H-u)+u(T_X-w)+rsfg
\]
has only nonnegative summands on the right. Integrating
and writing the minimum as the integral of its strict tail
indicator gives, by \eqref{eq:c47_min},
\[
 V_{H\vee X}=wV_H+uV_X+rs C(x\wedge y).
\]
Subtracting gives $d_{H\vee X}=w d_H+u d_X$, as required.
\end{proof}

More precisely, if \eqref{eq:c47_min} is omitted, the
extra term in $d_{H\vee X}$ is
\[
 rs\left(C(x\wedge y)-
   \int_\Omega\int_0^\infty f(v,a)g(v,a)\,da\,d\omega(v)\right).
\]
The integral is finite since $0\le fg\le f$ and $r>0$.
Thus an upper bound on the integral by the length would
give a lower bound on the hidden part, whereas the sorting
argument needs an upper bound. Establishing the product
law evaluations and this exact integral independently of
the sorting argument remains essential.

\subsection{From levels to the exact minimum integral}
\label{sec:c48}
\sectionopening{In this subsection, we prove
\eqref{eq:c47_min} and the corresponding formulas with
a test from a one-variable averaging identity. The two
level parameters must be integrated independently, while
the place is the same for both parameters.}

For the auxiliary data of Subsection~\ref{sec:c47}, suppose
the two operations are associative and commutative, with
$C(x\vee y)+C(x\wedge y)=C(x)+C(y)$. No idempotence is
needed. Suppose a distinguished class of data, called
ideals here, is closed under these operations and has
measurable orders $o_J(v)\in[0,\infty]$ satisfying
\[
 o_{J\wedge K}=\min(o_J,o_K),\qquad
 o_{J\vee K}=\max(o_J,o_K),\qquad C(J)=\int o_J\,d\omega .
\]
For each $x$ suppose there are ideals $J_x(t)$,
$0<t\le1$, whose orders decrease weakly in $t$ at every
place. The averaging hypothesis is that for each $y$
the following integral exists and gives
\begin{equation}\label{eq:c48_average}
 C(y\wedge x)=\int_0^1 C(y\wedge J_x(t))\,dt .
\end{equation}
Call a finite real function $\Phi$ of the data affine
here if $t\mapsto\Phi(J_x(t))$ is integrable on $(0,1]$ and
$\int_0^1\Phi(J_x(t))\,dt=\Phi(x)$ for every $x$. Such functions form a vector
space containing the constants.

Set
\[
 e_x(v,t)=\sup_{q\in\mathbb Q,\ t<q<1}o_{J_x(q)}(v)
 \quad(0<t<1)
\]
and let $\nu_{x,v}$ be its law for uniform $t$ in $(0,1)$.
The supremum is jointly measurable by countability, so
these laws form a measurable probability kernel.
For $0<s<t<1$ we have
\begin{equation}\label{eq:c48_squeeze}
 e_x(v,t)\le o_{J_x(t)}(v)\le e_x(v,s).
\end{equation}

\begin{lem}\label{lem:c48}
Let $\Phi$ be nonnegative and affine, and let $g(v,a)$
be nonnegative, jointly measurable and nondecreasing in
$a\in[0,\infty]$. If $\Phi(J)=\int g(v,o_J(v))\,d\omega(v)$
for every ideal, then
\[
 \Phi(x)=\int_\Omega\int g(v,a)\,d\nu_{x,v}(a)\,d\omega(v).
\]
\end{lem}
\begin{proof}
Put $B(t)=\int g(v,e_x(v,t))\,d\omega(v)$. By
\eqref{eq:c48_squeeze},
$B(t)\le\Phi(J_x(t))\le B(s)$ for $s<t$.
Thus $B$ is finite and nonincreasing, and the middle
quantity equals $B(t)$ at every continuity point of $B$.
The exceptional set is countable since the open intervals
between distinct one-sided limits are disjoint and each
contains a rational. Integrate in $t$ and use affinity.

For the interchange of integrals one need not assume that
the whole place space is $\sigma$-finite. The union over
rational $q\in(0,1)$ of the sets where $g(v,o_{J_x(q)}(v))$
is positive is $\sigma$-finite, by taking the subsets where
each function exceeds $1/n$ and using $\Phi(J_x(q))<\infty$.
Outside this union $g(v,e_x(v,t))=0$ for every $t$, by
comparison with a rational $q<t$. Tonelli's theorem on
the union gives the stated formula.
\end{proof}

\begin{prop}\label{prop:c48}
For the laws $\nu_{x,v},\nu_{y,v}$ the identity
\eqref{eq:c47_min} holds. For every ideal $Z$ one also has
\begin{equation}\label{eq:c48_test}
 C((x\star y)\wedge Z)
 =\int_\Omega\mathbb E_v\min\{E\star E',o_Z(v)\}\,d\omega(v),
\end{equation}
where $\star$ means meet on data and minimum on depths,
or join on data and maximum on depths. The expectation
uses the product law at $v$.
\end{prop}
\begin{proof}
If $\Psi(x,y)$ is nonnegative and separately affine and
$\Psi(J,K)=\int g(v,o_J(v),o_K(v))\,d\omega(v)$ for
a nonnegative measurable $g$ increasing weakly in each
depth, apply Lemma~\ref{lem:c48} first with $J$ fixed
to obtain the formula for $\Psi(J,y)$. Then apply it in
the first variable with function
\[
 (v,a)\longmapsto\int g(v,a,b)\,d\nu_{y,v}(b).
\]
This is nondecreasing in $a$ and measurable by the kernel
property, or directly by integration in the uniform
parameter. The resulting iterated integral is the product
expectation at each place.

For $\Psi(x,y)=C(x\wedge y)$, separate affinity is
\eqref{eq:c48_average} and the formula on ideals uses
the minimum. This proves \eqref{eq:c47_min}. For the
tested meet use associativity. For the tested join use
\[
 C((x\vee y)\wedge Z)=C(Z\wedge x)
       +C((Z\vee x)\wedge y)-C(x\wedge y),
\]
obtained by expanding $C(Z\vee(x\vee y))$ in both orders.
This proves affinity in $y$ and symmetry gives the other
variable. The order identities on ideals give exactly the
two integrands of \eqref{eq:c48_test}.
\end{proof}

In particular the right side of \eqref{eq:c48_test} is
the integral over places of the primitive of the proposed
tail up to $o_Z(v)$, by integration of indicators. The
same assertion for a single datum follows from
Lemma~\ref{lem:c48} applied to $C(x\wedge Z)$. Hence if
these ideal tests determine the local functions among a
class containing the proposed tails and the functions
assigned by $\mathcal D$, the product law evaluations of
Subsection~\ref{sec:c47} follow. This last determination
requires both that the assigned functions reproduce the
tests and that their values be unique in that class.
The untested minimum integral itself uses neither
uniqueness nor the sorting laws.

\subsection{Averaging over maximizing levels}
\label{sec:c49}
\sectionopening{In this subsection, we prove
\eqref{eq:c48_average} under explicit algebraic and
closedness hypotheses. A one-sided estimate on each
interval gives the integral by summation. The limit at
zero requires no bound on the lengths of the maximizing
ideals there.}

Write $[x,y]=C(x\wedge y)$ for the data of
Subsection~\ref{sec:c48}. Retain its commutativity,
associativity and length identity for joins. Assume that
$0\le[x,y]\le\min(C(x),C(y))$, that there is a zero of
length zero, and that addition is commutative and associative
with additive length. Suppose subtraction is an operation
satisfying
\begin{equation}\label{eq:c49_sub}
 C(q-x)=C(q)-[q,x],\qquad
 [q-x,y]=[q,x+y]-[q,x].
\end{equation}
In particular subtraction need not be a group operation.
Assume also
\begin{equation}\label{eq:c49_super}
 [q,x]+[q,y]-[q,x\wedge y]\le [q,x\vee y]\le [q,x+y].
\end{equation}
Use ideals characterized by $[J,J]=C(J)$. On ideals
$J\le K$ means $[J,K]=C(J)$, and we assume this implies
$K=J+D$ for an ideal $D$, with orders nondecreasing
under this relation. Equalities between ideal representatives
here need only hold in length and against all bracket tests.
For an ideal $D$ assume
\[
 C((x-D)\vee(y-D))=C((x\vee y)-D).
\]
Finally assume $\{(C(z),[x,z]):z\text{ a datum}\}$ is
closed in $\R^2$ for each $x$.

\begin{prop}\label{prop:c49}
For $t>0$ maximize $[x,z]-tC(z)$ and among maximizers
choose one of least length. Such choices exist, are ideals
$J_t$, decrease weakly with $t$, and satisfy
\eqref{eq:c48_average} with $J_x(t)=J_t$.
\end{prop}
\begin{proof}
The objective is zero at zero. The pairs on which it
is nonnegative form a closed subset of
$[0,C(x)/t]\times[0,C(x)]$. Compactness gives both
extrema. By \eqref{eq:c49_super} and the length identity
for joins, replacing two copies of a maximizer $z$ by
$z\wedge z,z\vee z$ cannot decrease the sum of their
objectives. Hence both maximize. Minimality of $C(z)$
forces $[z,z]=C(z)$.

Write $L_t=C(J_t)$, $f_t=[x,J_t]$ and $g_t=[y,J_t]$.
For $0<s<t$, compare $J_s$ with $J_s\vee J_t$ at $s$
and $J_t$ with $J_s\wedge J_t$ at $t$. Adding the
inequalities and using \eqref{eq:c49_super} gives
$(t-s)(L_t-[J_s,J_t])\le0$. Thus $J_t\le J_s$.
Write $J_s=J_t+D$, so $C(D)=L_s-L_t$ and
$g_s-g_t=[y-J_t,D]\ge0$. In particular $g$ is measurable
and bounded by $C(y)$. Comparing $J_t$ with $J_t+z$
also yields
\begin{equation}\label{eq:c49_norm}
 [x-J_t,z]\le t C(z).
\end{equation}

We need a bound on the effect of removing $D$ from two
objects $X,Y$ when $[X,z]\le t C(z)$ for every $z$.
Write $A=[X,D]$, $B=[Y,D]$ and
$\Delta=[X,Y]-[X-D,Y-D]$. Expanding the length of
$(X-D)\vee(Y-D)$ in the two ways allowed above gives
$\Delta=A+B-[D,X\vee Y]$. Consequently
\begin{equation}\label{eq:c49_layer}
 tB-(tC(D)-A)\le\Delta\le tB .
\end{equation}
Indeed the first inequality of \eqref{eq:c49_super}
gives $\Delta\le[D,X\wedge Y]=[X,D\wedge Y]\le tB$.
The second gives
$[D,X\vee Y]-B\le[D-Y,X]\le t(C(D)-B)$.

Put $H_t=[x-J_t,y-J_t]$. Apply \eqref{eq:c49_layer}
with $X=x-J_t$, $Y=y-J_t$, using \eqref{eq:c49_norm}.
Here $\Delta=H_t-H_s$ since
$[q-J_t-D,z]=[q,J_t+D+z]-[q,J_t+D]=[q-J_s,z]$.
For equality only against bracket tests, the middle
difference can equivalently be written
$[q,z]+[q-z,J_t+D]-[q,J_t+D]$ by \eqref{eq:c49_sub}.
Also $A=f_s-f_t\ge s(L_s-L_t)$ by maximality at $s$,
and $B=g_s-g_t$. Setting $R(t)=H_t+t g_t$ gives
\[
 (t-s)g_s-(t-s)(L_s-L_t)
 \le R(t)-R(s)\le (t-s)g_s .
\]
On a partition of $[a,b]$ with $a>0$ the total error
from the left endpoint sum is at most the mesh times
$L_a-L_b$. Taking finer partitions proves
$R(b)-R(a)=\int_a^b g_t\,dt$ by monotonicity of $g$.

Finally $0\le H_a\le a(C(y)-g_a)$ by
\eqref{eq:c49_norm}, so $0\le R(a)\le aC(y)$.
For $b>1$ maximality against zero gives $L_b=0$,
hence $g_b=0$ and $H_b=[x,y]$ by the formula for
$\Delta$ with $D=J_b$. Letting $a\downarrow0$ proves
the assertion.
\end{proof}

This proof obtains the level average before using any
local probability laws. The length identities, existence
of the ideal differences, and closedness of the numerical
range still require proof in the intended realization.

\subsection{Closed ranges and ideal differences in the limit}
\label{sec:c50}
\sectionopening{In this subsection, we construct a space
with the closedness property of Proposition~\ref{prop:c49}.
An ideal in this space may have representatives that are
only approximately ideals. We therefore pass quantitative
inequalities to the limit before taking ideal differences.}

Start with data as in Subsection~\ref{sec:c49}, assuming
the algebraic laws through \eqref{eq:c49_super} but no
closedness or ideal hypotheses. Let zero be the additive
identity. Write $\delta(x,y)=C(x-y)=C(x)-[x,y]$, which
need not vanish on the diagonal. Assume
\begin{equation}\label{eq:c50_laws}
 \begin{split}
 \delta(x+y,x'+y')&\le\delta(x,x')+\delta(y,y'),\\
 \delta(x-y,x'-y')&\le\delta(x+y',x'+y),\\
 |C((x-z)\vee(y-z))-C((x\vee y)-z)|&\le\delta(z,z).
 \end{split}
\end{equation}

Fix a free ultrafilter $\mathcal U$ on the positive
integers as in Subsection~\ref{sec:r2_aux}. Take all
sequences $(x_n)$ such that $C(x_n)$ is bounded on some
member of $\mathcal U$, with coordinatewise operations
and length $\lim_{\mathcal U} C(x_n)$. We do not identify
different sequences at this stage. The limit exists since
on a member of $\mathcal U$ the values are in a compact
interval. Indeed repeated bisection selects nested closed
intervals whose inverse images belong to $\mathcal U$.
Their common point is the limit and disjoint neighborhoods
show uniqueness. Finite intersections give the ordinary
rules for continuous functions of finitely many such limits.

\begin{prop}\label{prop:c50}
The sequence space preserves the stated algebraic laws,
including \eqref{eq:c50_laws}, and contains the initial
data as constant sequences. For every sequence of tests
$q_i$ in the new space the range
\[
 \{(C(z),[q_1,z],[q_2,z],\ldots):z\text{ in the new space}\}
\]
is closed for coordinatewise convergence. Its ideals admit
the differences required in Proposition~\ref{prop:c49}
up to equality in length and against all bracket tests.
\end{prop}
\begin{proof}
Lengths of a meet and a difference are at most the length
of the first argument. Lengths of a sum and a join are at
most the sum of the lengths. Thus each operation is defined
on the indicated space. Identities of objects hold in
every coordinate and the real equalities and weak
inequalities pass to the limit. In particular the last
inequality of \eqref{eq:c50_laws} gives the required
identity whenever $z$ is an ideal in the new space.

Let $(a,b_1,b_2,\ldots)$ be in the closure. For each $k$
choose $z^{(k)}$ approximating $a,b_1,\ldots,b_k$ within
$1/(2k)$ in the corresponding coordinates. Let $A_k$ be
the set of indices $n$ where
\[
 |C(z^{(k)}_n)-a|<1/k,\qquad
 |[q_{i,n},z^{(k)}_n]-b_i|<1/k\quad(1\le i\le k).
\]
Each $A_k$ belongs to $\mathcal U$. Let $k(n)$ be the
largest $k\le n$ with $n\in A_k$, taking zero if there is
none. For every $K$, $k(n)\ge K$ on
$A_K\cap\{n\ge K\}$. Hence $z_n=z^{(k(n))}_n$ when
$k(n)>0$, and zero otherwise, gives a sequence of finite
limiting length $a$ realizing each $b_i$. This argument
uses only finite intersections. Repeating a single test
gives precisely the closed subset of $\R^2$ needed above.

For the ideal assertion note first that
\[
 [p,q]+[q,r]\le[q,p\wedge r]+[q,p\vee r]
                    \le [p,r]+C(q)
\]
by \eqref{eq:c49_super}. This is the triangle inequality
for $\delta$. Mutual vanishing of $\delta$ therefore
implies equality against every bracket test, by comparing
$\delta(z,p)$ and $\delta(z,q)$, and equality of lengths
follows from symmetry of the bracket.

An ideal $J$ satisfies $\delta(J,J)=0$. The first two
inequalities of \eqref{eq:c50_laws} imply that sums and
differences of ideals are ideals. For $J\le K$ put
$D=K-J$. Then $C(D)=C(K)-C(J)$. By
\eqref{eq:c49_sub},
\[
 \delta(K,J+D)=C(K)-[K,J]-[K-J,D]=C(D)-[D,D]=0 .
\]
As $C(J+D)=C(K)$ the reverse discrepancy vanishes too.
This proves the asserted representative identity.
\end{proof}

Consequently the maximizing levels and the numerical
integral formula of Proposition~\ref{prop:c49} are available
in this space from the initial length laws alone. Indeed
the argument there for decreasing levels gives the bracket
relation $J_t\le J_s$ for $s<t$ before using any orders
at places. The representation by measurable orders in
Subsection~\ref{sec:c48} is a further requirement.

\subsection{The ordered cone of ideals}
\label{sec:c51}
\sectionopening{In this subsection, we pass from the
sequence space to ideals modulo equality of their length
tests. We prove completeness directly from the closed
range for countably many tests. This avoids presupposing
an integral representation of the length.}

In the setting of Proposition~\ref{prop:c50} write
$x\preceq y$ if $\delta(x,y)=0$. This relation is
transitive by the triangle inequality, but we use it as
a reflexive relation only on ideals. Identify ideals
$J,K$ if $J\preceq K$ and $K\preceq J$. Equivalently
they give the same brackets against every datum, since
one can test against $J$ and $K$ themselves. Write $D$
for the resulting set and $\le$ for the induced order.

\begin{prop}\label{prop:c51}
The ordered set $D$ is a lattice with least element zero.
It is a commutative monoid under addition, with
\begin{equation}\label{eq:c51_order}
 J\le K\ \Longleftrightarrow\ K=J+E\text{ for some }E\in D,
 \qquad
 J+K\le J+E\ \Longleftrightarrow\ K\le E .
\end{equation}
Addition by a fixed element preserves meets and joins.
The length $C$ is additive and strictly increasing on
comparable distinct elements. The metric
\[
 d(J,K)=\delta(J,K)+\delta(K,J)
       =C(J)+C(K)-2C(J\wedge K)
\]
is complete. In particular, every decreasing sequence has
an infimum with length equal to the limit of its lengths.
\end{prop}
\begin{proof}
Transitivity gives a well-defined partial order on the
quotient. Zero is least since its length is zero. Length
is well defined by Proposition~\ref{prop:c50}. If $J\le K$,
then $C(J)=[J,K]\le C(K)$, with equality forcing $K\le J$.

For arbitrary data $q,x,y$,
$[q,x\wedge y]\le\min([q,x],[q,y])$ by associativity
and the bracket bound. For ideals $J,K$ put
$M=J\wedge K$, $P=J\vee K$ before passage to the quotient.
By \eqref{eq:c49_super} with $q=J$,
\[
 C(J)+[J,K]\le[J,M]+[J,P]\le[J,K]+C(J).
\]
Hence $M\preceq J\preceq P$, and likewise with $K$.
If $q\preceq J,K$ then $2C(q)\le[q,M]+[q,P]$ forces
$q\preceq M$. If $J,K\preceq q$ then
$C(J)+C(K)\le[q,M]+[q,P]\le C(M)+C(P)=C(J)+C(K)$,
so $P\preceq q$. Applying these implications to $M$
and $P$ respectively shows that they are ideals. Their
universal properties now give the asserted meet and join
independently of the representatives.

The first inequality of \eqref{eq:c50_laws} ensures that
addition respects the equivalence and order. Additivity
of length descends immediately. The first equivalence
in \eqref{eq:c51_order} follows from the difference
construction of Proposition~\ref{prop:c50} and $0\le E$.
For cancellation, \eqref{eq:c49_sub} gives
\[
 \delta(x-J,z)=\delta(x,J+z).
\]
Thus $(J+K)-J\preceq K$, and these ideals have equal
length since $J\le J+K$. They represent the same element.
Consequently $J+K\le J+E$ implies $K\le E$. Translation
by $J$ is therefore an order isomorphism onto the interval
of elements above $J$. Both meet and join of two elements
in that interval stay in it, proving preservation.

The metric assertions other than completeness follow
from symmetry of the bracket, the triangle inequality
for $\delta$ and the definition of the quotient. Let
$(J_n)$ be Cauchy. Then $C(J_n)$ converges to some $a$
since $|C(J_n)-C(J_m)|\le d(J_n,J_m)$. For every fixed
$i$, $[J_i,J_n]$ converges to some $b_i$ by the triangle
inequality applied to $\delta(J_i,J_n)$. Choose
representatives and use Proposition~\ref{prop:c50} to
find a datum $z$ with $C(z)=a$ and $[J_i,z]=b_i$ for all
$i$. Since
\[
 0\le C(J_i)-b_i=\lim_{n\to\infty}\delta(J_i,J_n)
       \longrightarrow0\qquad(i\to\infty),
\]
we have $b_i\to a$. Thus
$\delta(z,z)\le a-b_i+C(J_i)-b_i\to0$, so $z$ is an
ideal and the same upper bound equals $d(z,J_i)$.
This proves completeness.

For decreasing $J_n$ the lengths decrease to a nonnegative
limit and $d(J_n,J_m)=C(J_n)-C(J_m)$ for $m\ge n$.
The metric limit is the greatest lower bound since
$\delta$ is continuous in both arguments by its triangle
inequality, so each order inequality passes to the limit.
\end{proof}

This supplies the order and completeness properties for
a representation of the cone by nonnegative functions.
One must still construct a measure and orders preserving
addition, meet and join and integrating to $C$. The cone
argument does not assume multiplication of ideals by
arbitrary positive real numbers.

\subsection{Supports and restriction of ideals}
\label{sec:c52}
\sectionopening{In this subsection, we construct a space of
places from the ordered cone and restrict each ideal to
sets having the Baire property. Taking lengths gives a
finite measure for each ideal. At this stage there is no
choice of a common reference measure.}

Let $D$ be as in Proposition~\ref{prop:c51}. We first
derive two consequences of its order properties. If
$E\le J+K$ and $E\wedge J=0$, then
\begin{equation}\label{eq:c52_disjoint}
 E\le(K+E)\wedge(K+J)=K+(E\wedge J)=K .
\end{equation}
Also every subset bounded above has a supremum. Indeed
choose upper bounds with lengths approaching the infimum
of all such lengths, and replace them by successive finite
meets. Their infimum is still an upper bound, and its
length realizes the infimum by Proposition~\ref{prop:c51}.
Meeting it with any other upper bound cannot decrease
its length, so it is the least upper bound.

Let $V$ consist of maximal nonempty families of elements
of $D$ closed under finite nonempty meets and omitting
zero. Write $S(J)=\{v\in V:J\in v\}$. Any nonempty
family whose finite nonempty meets are nonzero extends
to such a point, by first adjoining finite meets and then
using Zorn's lemma, since unions of chains preserve the
conditions. In particular $S(J)$ is nonempty exactly when
$J\ne0$. Maximality gives
\[
 J\in v\quad\Longleftrightarrow\quad
 E\wedge J\ne0\quad\text{for every }E\in v.
\]
Thus the families are upward closed and
\begin{equation}\label{eq:c52_supp}
 S(J\wedge K)=S(J)\cap S(K),\qquad
 S(J+K)=S(J)\cup S(K).
\end{equation}
For the second equality, if $J+K\in v$ but $J\notin v$,
take $E\in v$ with $E\wedge J=0$. Then
$E\wedge(J+K)\in v$ is at most $K$ by
\eqref{eq:c52_disjoint}. The other inclusion follows
from upward closure.

These supports form a basis for a Hausdorff topology.
Indeed each complement is a union of supports disjoint
from the given one, and different families differ on a
basic set. The space is Baire, meaning that any countable
intersection of dense open sets is dense. Starting with a
nonempty basic set, intersect successively with the dense
open sets and choose nonempty basic subsets at each step.
One can take their defining ideals decreasing by meeting
with the preceding ideal. They have a common point by
the extension argument above, even if their infimum is
zero.

\begin{prop}\label{prop:c52}
The closure of every open set in $V$ is open. For every
set $A$ differing from an open set by a meagre set and
every $J\in D$ there is a unique decomposition
\[
 J=J_A+J_{V\setminus A},\qquad
 S(J_A)\setminus A,\quad S(J_{V\setminus A})\cap A
 \quad\text{meagre}.
\]
On the $\sigma$-algebra of these sets,
$\mu_J(A)=C(J_A)$ is a finite measure of total mass $C(J)$.
Moreover $\mu_{J+K}=\mu_J+\mu_K$ and $\mu_J(A)=0$ exactly
when $A\cap S(J)$ is meagre.
\end{prop}
\begin{proof}
Here meagre means a countable union of nowhere dense sets.
The stated sets form a $\sigma$-algebra since countable
unions preserve the property and the complement of an
open set differs from its interior by a nowhere dense set.

For open $U$ let $P$ be the supremum of the family
$\mathcal F=\{E\le J:S(E)\subset U\}$ and write $J=P+Q$.
Whenever $S(B)$ meets an open set $W$, there exists
$0<F\le B$ with $S(F)\subset W$, by taking a basic
neighborhood and meeting its ideal with $B$.
If $S(P)$ met the exterior of $\overline U$, choose
such an $F\le P$ there and write $P=F+M$. Every
$E\in\mathcal F$ has $E\wedge F=0$ and hence $E\le M$
by \eqref{eq:c52_disjoint}. This contradicts $M<P$.
If $S(Q)$ met $U$, choose $0<F\le Q$ supported in $U$.
For each $E\in\mathcal F$ we have $F+E\in\mathcal F$.
Taking $E=0$ gives $F\le P$, so write $P=F+M$.
Cancellation now gives $E\le M$ for every such $E$,
again impossible. Therefore
\[
 S(P)\subset\overline U,\qquad S(Q)\cap\overline U=\varnothing,
\]
where the second assertion uses openness of $S(Q)$.
Each point of $\overline U$ belongs to some $S(J)$ and
hence to the corresponding $S(P)$, proving openness of
$\overline U$.

If $A$ differs from $U$ by a meagre set, this splitting
works for $A$ since $\overline U\setminus U$ is nowhere
dense. In any such splitting $J_A$ is the greatest
$E\le J$ with $S(E)\setminus A$ meagre. Indeed
$S(E)\cap S(J_{V\setminus A})$ is then open and meagre,
hence empty by the Baire property. Apply
\eqref{eq:c52_disjoint}. This proves uniqueness and shows
that $J_A=0$ exactly when $S(J)\cap A$ is meagre. Adding
two decompositions and using \eqref{eq:c52_supp} proves
$(J+K)_A=J_A+K_A$.

For disjoint $A,B$, split $J$ first over $A$ and then
split its remainder over $B$. The second piece is $J_B$
by uniqueness, since the first piece is supported outside
$B$ up to a meagre set. Thus $J_{A\cup B}=J_A+J_B$.
For pairwise disjoint $A_i$ let $A=\bigcup_{i\ge1} A_i$.
After removing the first $n$ pieces from $J_A$ the
remainders $J_{A\setminus\bigcup_{i\le n} A_i}$ decrease.
The support of their infimum lies in every remaining
set up to a meagre set, so it is meagre, hence empty.
The infimum is zero and the lengths of the remainders
tend to zero by Proposition~\ref{prop:c51}. This proves
countable additivity. The total mass and null set claims
follow from $J_V=J$ and strict increase of $C$.
\end{proof}

\subsection{A common measure and continuous orders}
\label{sec:c53}
\sectionopening{In this subsection, we construct the
measurable orders required in Subsection~\ref{sec:c48}.
Comparing integer multiples of two ideals gives the
rational level sets of a density directly. The reference
measure can have uncountably many disjoint pieces.}

Keep the space $V$, its $\sigma$-algebra of sets with the
Baire property and the measures of Proposition~\ref{prop:c52}.

\begin{prop}\label{prop:c53}
There exists a semifinite measure $\omega$ on $V$ whose
null sets are exactly the meagre sets. Its restriction to
each $S(J)$ is $\sigma$-finite. Every measurable function
to $[0,\infty]$ agrees almost everywhere with a unique
continuous function for the order topology. There are
continuous orders $o_J:V\to[0,\infty]$ satisfying
\begin{equation}\label{eq:c53_ord}
 \mu_J(A)=\int_A o_J\,d\omega,\quad
 o_{J+K}=o_J+o_K,\quad o_{J\wedge K}=\min(o_J,o_K),\quad
 o_{J\vee K}=\max(o_J,o_K).
\end{equation}
The last three identities hold everywhere. Moreover
$o_{J_A}=\mathbf 1_A o_J$ almost everywhere, with the
right side taken to be zero off $A$.
\end{prop}
\begin{proof}
By Zorn's lemma take a maximal family $\mathcal E$ of
nonzero ideals with pairwise disjoint supports, using
unions of chains. The union of their supports is dense,
since any nonempty open set contains a nonempty support.
Put $\omega=\sum_{E\in\mathcal E}\mu_E$, taking suprema
of finite subsums. This is countably additive since in a
double sum of nonnegative terms either order of summation
gives the supremum of all finite subsums. On $S(E)$ it
equals $\mu_E$. Every positive set thus contains a subset
of positive finite measure by intersection with one such
support. Every meagre set is null. Conversely a nonmeagre
measurable set agrees modulo a meagre set with a nonempty
open set. This open set meets some $S(E)$ in a nonempty
open set, hence in a nonmeagre set. Proposition~\ref{prop:c52}
then gives positive $\mu_E$-mass. In particular
\[
 \mu_J(A)=0\quad\Longleftrightarrow\quad
 \omega(A\cap S(J))=0 .
\]
Only countably many $S(E)$ meet $S(J)$, since each that
does has positive $\mu_J$-mass and they are disjoint.
These cover $S(J)$ except for a subset of the nowhere
dense complement of their full family union. This proves
the asserted $\sigma$-finiteness.

For a measurable $f:V\to[0,\infty]$, replace $\{f<q\}$
for each positive rational $q$ by the closure $U_q$ of
an open representative modulo meagre sets. Such a closure
is open by Proposition~\ref{prop:c52} and changes the set
only by a meagre set. The $U_q$ increase with $q$ since
any violation would give a nonempty open null set. Then
\[
 \widetilde f(v)=\inf\{q:v\in U_q\},\qquad
 \inf\varnothing=\infty
\]
agrees with $f$ outside a countable union of null sets.
Its strict sublevel sets at finite $a$ are the unions of
$U_q$ for $q<a$, and its strict superlevel sets are the
unions of $V\setminus U_q$ for $q>a$. This proves
continuity, and uniqueness follows because every nonempty
open set has positive measure.

Fix $J$ and work on one piece $W=S(E)$. For a nonnegative
rational $q=m/n$ with $n>0$, choose one representation and
write
\[
 M=nJ\wedge mE,\qquad nJ=M+P,\qquad mE=M+Q.
\]
Translation of meets and cancellation give $P\wedge Q=0$.
Put $B_q=W\cap S(P)$. As measures on $W$,
$n\mu_J-m\mu_E=\mu_P-\mu_Q$. Hence on every measurable
subset of $B_q$ we have $\mu_J\ge q\mu_E$, and on every
measurable subset of $W\setminus B_q$ we have
$\mu_J\le q\mu_E$. For $r>q$, $B_r\setminus B_q$ must
therefore be $\mu_E$-null. Being open in $W$, it is empty.
Let $f_E(v)=\sup(\{q:v\in B_q\}\cup\{0\})$ on $W$.
For every rational $q\ge0$, $\{f_E>q\}\subset B_q$ and
$\{f_E<q\}\subset W\setminus B_q$.

The density formula needs no assumption on the values on
the boundaries of these cuts. Let $k\ge0$ and $N>0$ be
integers. Every measurable $A'\subset\{k/N\le f_E<(k+1)/N\}$
satisfies $(k/N)\mu_E(A')\le\mu_J(A')\le((k+1)/N)\mu_E(A')$,
by approaching the lower endpoint from below when $k>0$. Summing over the finitely
many intervals below any positive integer $R$ gives
\[
 \left|\mu_J(A)-\int_A f_E\,d\mu_E\right|
 \le \mu_E(W)/N\qquad(A\subset W\cap\{f_E<R\}
                        \text{ measurable}).
\]
Let $N\to\infty$. The set $\{f_E=\infty\}$ is
$\mu_E$-null by the lower bounds and finiteness of $\mu_J$,
hence also $\mu_J$-null. Letting $R\to\infty$ proves the
formula on $W$.

Use these functions on the countably many pieces meeting
$S(J)$, setting the function equal to zero elsewhere.
This gives a measurable density of $\mu_J$ relative to
$\omega$ since the uncovered part of $S(J)$ is null.
Take its continuous representative as $o_J$. It vanishes
off $S(J)$ since that complement is open and the density
vanishes there almost everywhere. Two integrable densities
of the same measure agree almost everywhere by integration
on the sets where one exceeds the other. Thus additivity
of the measures gives pointwise additivity of the orders
by continuity. In particular they preserve inequalities.

Finally write $J=M+P$, $K=M+Q$ with $M=J\wedge K$.
Again $P\wedge Q=0$, so at each point one of their
orders vanishes. Also $P\vee Q=P+Q$, since the left
side is at most the right and their lengths agree by
the length identity for joins. Translating by $M$ proves
the minimum and maximum formulas, including at infinity.
Splitting $J$ over $A$ and using the support inclusions
modulo meagre sets gives the restriction formula.
\end{proof}

Taking $A=V$ in \eqref{eq:c53_ord} gives $\int o_J\,d\omega=C(J)$.
Thus the ideal order hypotheses for the level calculation
follow from the length laws of Subsection~\ref{sec:c50}.
This construction does not yet identify the local tails
of the original objects with the densities of their tests.

\subsection{Determination of densities by ideal tests}
\label{sec:c54}
\sectionopening{In this subsection, we prove that ideal
tests determine the local functions used in
Subsection~\ref{sec:c47}. At places where the test depths
are discrete, the integrals determine only averages on
successive intervals. We prove the additional constancy
property needed to recover the functions themselves.}

Use the measure and continuous orders of
Proposition~\ref{prop:c53}. For a bounded jointly measurable
real function $\sigma(v,a)$ on $V\times[0,\infty)$ put
\[
 P_\sigma(v,b)=\int_0^b \sigma(v,a)\,da,\qquad
 I_\sigma(J)=\int_V P_\sigma(v,o_J(v))\,d\omega(v).
\]
At infinite order set the integrand of the second integral
to zero, a change on a null set for each fixed $J$.
The absolute integral is bounded by $\|\sigma\|_\infty C(J)$,
using a pointwise bound. Call $\sigma$ admissible if it
is right continuous in depth, its primitive is continuous
in $v$ at every fixed finite depth, and there is a countable
family of ideals $\mathcal A$ with the following property.
If $u>0$ and $o_J(v)\in u\mathbb Z_{\ge0}$ for all
$J\in\mathcal A$, then $\sigma(v,\cdot)$ is constant on
every $[nu,(n+1)u)$, $n\ge0$.
Finite linear combinations are admissible by taking unions
of the families.

\begin{prop}\label{prop:c54}
If $\sigma$ is admissible and $I_\sigma(J+K)\ge I_\sigma(J)$
for all ideals $J,K$, then $\sigma(v,a)\ge0$ everywhere.
In particular two admissible functions giving identical
ideal tests agree everywhere.
\end{prop}
\begin{proof}
Write $P=P_\sigma$. Apply the hypothesis to $J_A,K_A$
for every measurable $A$. By restriction of orders this
gives
\[
 \int_A\bigl(P(v,o_J(v)+o_K(v))-P(v,o_J(v))\bigr)
                                      \,d\omega(v)\ge0 .
\]
The integrable difference is therefore nonnegative almost
everywhere for each pair.

Fix a nonempty open set $U$ and choose $L\ne0$ with
$S(L)\subset U$. Adjoin $L$ to $\mathcal A$ and close
under finite sums including zero. For any two such sums
$B,D$ also include the remainder $R$ in
$B=(B\wedge D)+R$. This still gives only countably many
ideals. Outside one null set their orders are finite and
the preceding inequality of integrands holds for every
pair in this list. Choose such a $v$ in $U$ with
$o_L(v)>0$, possible since $\int_U o_L\,d\omega=C(L)>0$.

Let $G_v$ be the additive subgroup of $\R$ generated by
the original family of orders and $o_L(v)$. Every
nonnegative member is the difference of orders of two
sums as above, hence is the order of the corresponding
remainder by \eqref{eq:c53_ord}. Thus $P(v,\cdot)$ is
nondecreasing on the nonnegative part of $G_v$, by using
as increment the difference of any two ordered members.
If this group has arbitrarily small positive elements,
their multiples approximate every nonnegative number.
Continuity in depth then gives monotonicity everywhere.
Otherwise the infimum $u$ of its positive elements is
positive and attained, since two distinct elements in
$[u,2u)$ would differ by less than $u$. Division with
remainder gives $G_v=u\mathbb Z$. Admissibility makes
$P(v,\cdot)$ linear between successive multiples of $u$,
so again it is nondecreasing everywhere.

We have found such a place in every nonempty open set.
By continuity in $v$ of the primitive at each fixed depth,
all inequalities $P(v,b)\le P(v,b')$ for $0\le b\le b'$
hold everywhere. Right differentiation now proves the
claim, including at zero. For identical tests apply this
argument to both signs of the difference.
\end{proof}

\begin{prop}\label{prop:c54_laws}
Under the length assumptions of Subsection~\ref{sec:c50},
the functions of $z$ given by $C(z)$ and $C(x\wedge z)$
admit a well-defined linear assignment $\mathcal D$ on
their span, sending them to $1$ and the strict tail of
$\nu_{x,v}$ respectively. The assignments for the tested
meet and join in Proposition~\ref{prop:c48} are the strict
tails of the minimum and maximum under the product law.
\end{prop}
\begin{proof}
Use the rational levels $J_x(q)$ from
Subsection~\ref{sec:c48} as the countable family, taking
the union for two data. If their orders lie on the grid
$u\mathbb Z_{\ge0}$, the supremum defining $e_x(v,t)$
lies on that grid or is infinite. The same holds for
the minimum and maximum of two such depths. Their strict
tails are consequently constant on the required half-open
intervals. They are bounded, jointly measurable by
integration of indicators, and right continuous by
continuity of probability under increasing unions.

For continuity of the primitive at depth $b<\infty$,
write it as the expectation of the depth truncated at
$b$. For a single datum this is the integral over $0<t<1$
of $\min(b,e_x(v,t))$. Divide the interval into $N$ equal
parts. At the interior endpoints use the values
$\min(b,o_{J_x(i/N)}(v))$, using $b$ at zero and zero
at one. By \eqref{eq:c48_squeeze} the left and right
endpoint sums bound the integral above and below and
differ by $b/N$. Each sum is continuous in $v$.
For two independent parameters use the corresponding
rectangular sums, taking the minimum or maximum of the
two truncated values. They bound the integral by
monotonicity and differ by at most $2b/N$, since the
change is bounded by the sum of the two coordinate
changes. Thus all the primitives are uniform limits of
continuous functions.

The constant $1$ represents $C$ on ideals by
\eqref{eq:c53_ord}. Lemma~\ref{lem:c48} and
Proposition~\ref{prop:c48} give the asserted tests for
the remaining functions. Every linear relation among the
functions of $z$ holds in particular on ideals, so
Proposition~\ref{prop:c54} forces the same relation
among the proposed densities. This proves well-definedness
and the two product formulas.
\end{proof}

The argument also identifies any independently constructed
admissible tail giving those same tests. For the original
objects their test formulas and admissibility still
require proof. Without a grid condition, even a single
place with only integer depths cannot distinguish the
constant $1/2$ from the indicator of the first half of
each unit interval by integrals up to integer endpoints.

\subsection{Normalization of the test for a single object}
\label{sec:c55}
\sectionopening{In this subsection, we compute the
coefficient of the finite local law and the mass at
infinity for objects of ambient rank one. The height
calculation keeps track of the part invisible to the
integrated finite tails.}

Use the length assumptions of Subsection~\ref{sec:c50}.
In this subsection a finite datum means a datum before
the sequence construction. Suppose it can be represented
by a pair $z=(Y,X)$ with $Y\le X$ of the same saturation,
of rank $p>0$, and
\[
 C(z)=\frac{h(Y)-h(X)}p .
\]
Here saturation means enlargement to a specified object
containing the given one and having the same rank.
For an object $F$ of rank $0<r\le1$, write $S$ for its
saturation, $b=h(S)\ge0$, and $x=(F,S)$ for its datum.
Assume each test admits a representative separate from
$F,S$ with the following laws. Products are denoted by
juxtaposition, and $h$ is modular as in
Subsection~\ref{sec:c46}. We require
\[
 XF\le S,\quad YS=Y\wedge S,\qquad
 h(YS)=r h(Y)+p b,\quad h(XS)=r h(X)+p b,
\]
and the pair representing $x\wedge z$ is
$(XF\vee YS,XS)$ with common rank $pr$. Suppose the test
and its value at rank zero are prescribed by
\[
 K_F(z)=\frac{h(XF\vee Y)-h(X)}p,\qquad K_{\bot}(z)=C(z),
\]
where the first formula applies for positive rank and
the only object of rank zero is bottom, of height zero.

\begin{prop}\label{prop:c55}
Under these laws the test is independent of the permitted
representative. With $c=1-r$ it satisfies
\begin{equation}\label{eq:c55_cut}
 K_F(z)=c C(z)+r[x,z],\qquad h(F)=b+rC(x).
\end{equation}
The same formulas hold at rank zero with $b=0$, $x=0$.
On the sequence space use the constant sequence for $x$.
The density of the extended test is the strict tail $T_F$
of the probability law
\begin{equation}\label{eq:c55_law}
 c\,\delta_\infty+r\,\nu_{x,v}.
\end{equation}
Its limiting tail is $c$ almost everywhere. Furthermore
\begin{equation}\label{eq:c55_visible}
 \int_V\int_0^\infty(T_F(v,a)-c)\,da\,d\omega(v)
       =r\sup_{J\in D}[x,J]\le r C(x).
\end{equation}
Thus the hidden part of the height is at least $b$.
\end{prop}
\begin{proof}
The meets of $XF$ with $Y$ and $YS$ are equal because
$XF\le S$. By modularity,
\[
 h(XF\vee Y)-h(XF\vee YS)=h(Y)-h(YS).
\]
Subtract $h(X)$ and insert $h(XS)$ on the right to obtain
\[
 h(XF\vee Y)-h(X)
 =pr[x,z]+(1-r)(h(Y)-h(X)).
\]
Dividing by $p$ proves the first formula. The second is
the length definition for $x$. The rank zero case follows
from the conventions.

For a sequence $z=(z_n)$ in the new space,
$0\le K_F(z_n)\le C(z_n)$, so the ultrafilter limit
exists and equals the right side of \eqref{eq:c55_cut}
at $z$. More generally every linear identity between
finite tests of this form extends by taking the limit
coordinatewise. The same applies to a fixed substitution
$z\mapsto y\wedge z$ with finite $y$, since this operation
is coordinatewise and $[x,y\wedge z]=[x\wedge y,z]$.
Proposition~\ref{prop:c54_laws} therefore gives the stated
density, including the constant contribution $c$.
This constructs the law from the test. Any independently
specified admissible tail giving the same ideal tests
agrees with it by Proposition~\ref{prop:c54}.

For the height assertion let $e$ have law $\nu_{x,v}$.
The single-datum integral formula following
Proposition~\ref{prop:c48} gives
\[
 [x,J]=\int_V\mathbb E_v\min(e,o_J(v))\,d\omega(v)
           \le C(x).
\]
Take $J_n=J_x(1/(n+1))$. Their orders increase, and
for every $0<t<1$ they eventually dominate $e_x(v,t)$
by monotonicity and \eqref{eq:c48_squeeze}. Therefore
$\min(e_x(v,t),o_{J_n}(v))$ increases to $e_x(v,t)$.
Monotone convergence first in $t$ and then in $v$ gives
\[
 \lim_n[x,J_n]=\int_V\mathbb E_v e\,d\omega(v)
             =\sup_{J\in D}[x,J],
\]
since every truncated expectation is at most the full one.
In particular the latter expectation is finite almost
everywhere, so the auxiliary law gives no mass to infinity
there. Integration of its strict tail now gives
\eqref{eq:c55_visible}. Subtraction from $h(F)$ yields
\[
 d_F=b+r\bigl(C(x)-\sup_{J\in D}[x,J]\bigr).
\]
\end{proof}

For $a\ge0$ and $F$ as above, the local error integrand
$\int_0^a(1-T_F(v,t))\,dt$ is the expectation of
$(a-e)_+$ under \eqref{eq:c55_law}, with value zero at
$e=\infty$. For any nonnegative integrable $J(v)$,
\[
 rJ(v)\le\int_0^{J(v)}(1-T_F(v,t))\,dt
             +\int_0^\infty(T_F(v,t)-c)\,dt .
\]
This follows by adding the two integrands up to $J(v)$.
Integration proves \eqref{eq:c44_lower} for this error.
All assertions about the limiting tail are almost
everywhere assertions for each object. Countable families
can use a common set of full measure. The existence of
the pair model and its product and height laws remains
a hypothesis.

\subsection{Composition of two tests on separate factors}
\label{sec:c56}
\sectionopening{In this subsection, we prove the composite
test formula \eqref{eq:c47_cut} by computing three pairs
of objects. The computation takes place before the passage
to sequences. In particular it does not use independence
of the local depths as an assumption about the objects.}

Retain the hypotheses of Subsection~\ref{sec:c55}. For
two objects $H,X$ on separate factors write $R,S$ for
their saturations, $r,s$ for their ranks and
$x=(H,R)$, $y=(X,S)$ when the ranks are positive.
We assume the following.

\begin{enumerate}
\item Every finite test $z=(B,A)$ can be represented on
a third factor separate from the first two, with
$B\le A$ of common saturation and rank $p>0$.
Separation is preserved on taking saturations and on
combining objects within a group of factors disjoint
from the other group. Products on separate factors are
associative and commutative, lie below each factor and
distribute over joins in the other group. Multiplication
by a saturated object on a separate factor is intersection
with that object. Ranks multiply and heights of products
satisfy the rule of Subsection~\ref{sec:c55}.
The saturation map preserves order and meets, fixes
saturated objects and takes values above its argument.
\item Pairs with the same upper member and a lower member
enlarged within that interval are permitted. For two
pairs $(B,A),(D,E)$ on separate factors the rules are
\begin{equation}\label{eq:c56_pairs}
 \begin{split}
 (B,A)\wedge(D,E)&=(BE\vee AD,AE),\\
 (B,A)\vee(D,E)&=(BE\wedge AD,AE).
 \end{split}
\end{equation}
These pairs are assumed valid representatives, with
the indicated operations on data. In particular the
common rank of either resulting pair is the product of
the two upper ranks.
\end{enumerate}

\begin{prop}\label{prop:c56}
For $s>0$ and every test in the sequence space,
\begin{equation}\label{eq:c56_composite}
 K_{H\vee X}(z)=(1-s)K_H(z)+s K_H(y\wedge z).
\end{equation}
With tails defined by \eqref{eq:c55_law} and hidden
parts defined by subtracting the integrated finite lengths,
the three identities of \eqref{eq:c46_pair} hold for
$H,X$, also when either is bottom.
\end{prop}
\begin{proof}
First suppose $r,s>0$. For a finite representative
$z=(B,A)$ put $z'=(AH\vee B,A)$. It is permitted since
$B\le AH\vee B\le A$. The definition of the test gives
\[
 C(z')=K_H(z),\qquad
 K_X(z')=\frac{h(AX\vee AH\vee B)-h(A)}p=K_{H\vee X}(z).
\]
In the second identity the modified pair uses only the
first and third factors, so the test against $X$ is
legitimate. By \eqref{eq:c56_pairs},
\[
 y\wedge z=(AX\vee BS,AS),\qquad
 y\wedge z'=(AX\vee ASH\vee BS,AS).
\]
Consequently
\[
 C(y\wedge z')=
 \frac{h(AX\vee ASH\vee BS)-h(AS)}{ps}
 =K_H(y\wedge z).
\]
Here the test against $H$ uses only the second and third
factors in its argument. Applying \eqref{eq:c55_cut}
to $K_X(z')$ proves \eqref{eq:c56_composite} on finite
data. Its two sides depend only on $z$ and the original
objects. Thus we need no canonical choice of $z'$.
Proposition~\ref{prop:c55} extends the equality to
sequences, since $y$ is a fixed finite datum.

The saturation of $H\wedge X$ is $R\wedge S=RS$.
Its rank is $rs$ and its height as a saturated object is
$s h(R)+r h(S)$. Moreover
\[
 x\vee y=(HS\wedge RX,RS)
         =((H\wedge S)\wedge(R\wedge X),RS)
         =(H\wedge X,RS).
\]
Thus the first two hypotheses of
Proposition~\ref{prop:c47} hold by \eqref{eq:c55_cut}
and \eqref{eq:c56_composite}. For the third,
Proposition~\ref{prop:c48} gives \eqref{eq:c47_min}
and Proposition~\ref{prop:c54_laws} gives the product
tail evaluations. The test span used there contains
every test here by \eqref{eq:c55_cut}, including the
substitution $z\mapsto y\wedge z$ by associativity.
Proposition~\ref{prop:c47} now gives \eqref{eq:c46_pair}.
For $H=\bot$, \eqref{eq:c56_composite} reduces to
\eqref{eq:c55_cut} for $X$. If either object is bottom,
its tail is $1$, its truncated length and hidden part
are zero, and the separation identities follow directly.
\end{proof}

The factors $p$ and $ps$ in this proof come from different
upper members. Using $p$ in the last quotient would give
an extra factor $s$ in the comparison. What remains at
the finite level is to realize the separate representatives
and justify the product and length laws. For sorting one
also needs the monotonicity and submodularity of truncated
lengths in Subsection~\ref{sec:c46}.

\subsection{Truncated lengths from finite height comparisons}
\label{sec:c57}
\sectionopening{In this subsection, we compare two tests
at ordered depths. A single application of modularity
gives both the monotonicity and the submodularity needed
for sorting. It also bounds the sum of the two errors
for a join and a meet.}

Retain the finite laws of Subsection~\ref{sec:c56}.
Assume that height is nonincreasing under enlargement
at fixed saturation, that products on separate factors
are order preserving and that the product with bottom
is bottom. For any two objects $F,H$, allow tests
$z=(B,A)$ and $w=(D,E)$ on mutually separate factors
also separate from the group containing $F,H$. Suppose
that $z+w$ is represented by $(BD,AE)$ and the product
height rule holds for the enlarged pairs as well.
Write $U=F\vee H$, $M=F\wedge H$ and use
$\ell_F(v,a)=\int_0^a(1-T_F(v,t))\,dt$ as before.

\begin{prop}\label{prop:c57}
At every place and all $0\le a\le b$ we have
\begin{equation}\label{eq:c57_mixed}
 \ell_U(v,a)+\ell_M(v,b)\le\ell_F(v,a)+\ell_H(v,b).
\end{equation}
In particular the truncated lengths are submodular at
each depth, and $F\le H$ implies $T_F\ge T_H$ and
$\ell_F\le\ell_H$. For the integrated errors of
Subsection~\ref{sec:c55},
\begin{equation}\label{eq:c57_errors}
 L(\min(J,J'),U)+L(\max(J,J'),M)
                 \le L(J,F)+L(J',H)
\end{equation}
for all nonnegative integrable $J,J'$.
\end{prop}
\begin{proof}
Let $p,q$ be the upper ranks of $z,w$. Put
\[
 P_G=AEG\vee BE,\qquad Q_G=AEG\vee BD
\]
for each $G$ in the group containing $F,H$. Then
\[
 pq K_G(z)=h(P_G)-h(AE),\qquad
 pq K_G(z+w)=h(Q_G)-h(AE).
\]
Indeed $P_G=E(AG\vee B)$ and $AG\vee B$ has the same
saturation and rank as $A$ since it lies between $B$
and $A$. The two terms $p h(E)$ cancel in the product
height difference, leaving $q(h(AG\vee B)-h(A))$.
The second assertion is the test definition, and both
formulas include bottom.

Since $BD\le BE$, distributivity over joins gives
$P_F\vee Q_H=P_U$. Also $Q_M\le P_F\wedge Q_H$.
All the objects compared here lie between $BD$ and $AE$
and hence have the same saturation. Modularity and the
height comparison give
\[
 h(P_F)+h(Q_H)=h(P_U)+h(P_F\wedge Q_H)
                         \le h(P_U)+h(Q_M).
\]
It follows that
\begin{equation}\label{eq:c57_test}
 K_F(z)+K_H(z+w)\le K_U(z)+K_M(z+w).
\end{equation}
This inequality passes to sequences by
Proposition~\ref{prop:c55} and coordinatewise addition.

Take $F\le H$. Then \eqref{eq:c57_test} says precisely
that $K_F-K_H$ has nonnegative increments. On ideals it
is represented by $T_F-T_H$, by
Propositions~\ref{prop:c54_laws} and~\ref{prop:c55}.
Proposition~\ref{prop:c54} gives $T_F\ge T_H$, so
$\ell_F\le\ell_H$.

For arbitrary $F,H$ take $w=0$ in \eqref{eq:c57_test}.
The admissible function $\sigma=T_U+T_M-T_F-T_H$
therefore has nonnegative ideal tests. We require only
$P_\sigma(v,a)\ge0$, since the tests themselves give no
increment comparison in this case. To see this, apply
the test inequality to each restriction $J_A$.
It gives $P_\sigma(v,o_J(v))\ge0$ almost everywhere for
each $J$. As in Proposition~\ref{prop:c54}, in each
nonempty open set choose a place where these inequalities
hold simultaneously for the countable family of sums
and remainders there, with a nonzero finite generator.
Thus the primitive is nonnegative at all nonnegative
members of the generated group. Continuity gives the
result for a dense group, and linear interpolation between
successive grid points gives it for a discrete group.
Continuity in the place now proves it everywhere.
This is exactly \eqref{eq:c57_mixed} at $a=b$.

Finally $M\le H$ gives
\[
 \ell_M(v,b)-\ell_M(v,a)\le\ell_H(v,b)-\ell_H(v,a)
\]
by the tail comparison already proved. Add this to the
equal-depth inequality at $a$ to get
\eqref{eq:c57_mixed}. Apply it with the smaller and
larger of $J(v),J'(v)$, interchanging $F,H$ where needed,
and integrate. The functions are integrable since each
truncated length is bounded by its depth.
\end{proof}

Thus the local length comparisons used in
Proposition~\ref{prop:c46} and the join and meet error
estimate of Proposition~\ref{prop:c44} follow without
assuming the sorting formulas. The estimate for the
product and the existence of the finite model still
require separate arguments.

\subsection{The local law and error bound for a product}
\label{sec:c58}
\sectionopening{In this subsection, we derive the product
estimate of Subsection~\ref{sec:c44}. The two depths are
sampled independently at the same place. Keeping the
rank factors gives a stronger estimate when either rank
is small.}

Use the length assumptions of Subsection~\ref{sec:c50}
and the pair model of Subsection~\ref{sec:c55} in ambient
rank one. Write $\lambda_{F,v}$ for \eqref{eq:c55_law}.
Take $F,H$ on separate factors with ranks $r,s$.
Suppose $P=FH$ has rank $rs$ and height
$s h(F)+r h(H)$, with bottom absorbing. For positive ranks
assume that the saturations $R,S$ of $F,H$ give saturation
$RS$ of $P$ and that addition of the two data
$x=(F,R)$ and $y=(H,S)$ is represented by $(FH,RS)$.

\begin{prop}\label{prop:c58}
At every place $\lambda_{P,v}$ is the convolution of
$\lambda_{F,v}$ and $\lambda_{H,v}$ under addition with
infinity absorbing. For finite $a,b\ge0$,
\begin{equation}\label{eq:c58_loss}
 \ell_P(v,a+b)\le s\ell_F(v,a)+r\ell_H(v,b).
\end{equation}
Consequently for nonnegative integrable targets,
\[
 L(J+J',P)\le sL(J,F)+rL(J',H)\le L(J,F)+L(J',H).
\]
The hidden heights satisfy $d_P=s d_F+r d_H$.
\end{prop}
\begin{proof}
First take any two auxiliary data $x,y$ and an ideal $Z$.
The function $[Z,x+y]$ is separately affine in the sense
of Subsection~\ref{sec:c48}. Indeed \eqref{eq:c49_sub}
writes it as $[Z,x]+[Z-x,y]$, affine in $y$ by
\eqref{eq:c48_average}, and addition is commutative.
On ideals the required integrand by \eqref{eq:c53_ord}
is $\min(u+w,o_Z(v))$ at depths $u,w$. It is measurable,
nonnegative and nondecreasing in each depth. Applying
Lemma~\ref{lem:c48} in the two variables successively
as in Proposition~\ref{prop:c48} gives
\[
 [Z,x+y]=\int_V\mathbb E_v\min(X+Y,o_Z(v))\,d\omega(v),
 \qquad (X,Y)\sim\nu_{x,v}\otimes\nu_{y,v}.
\]
By integration of indicators this is the ideal test of
the strict tail of $X+Y$. The set where $o_Z$ is infinite
is null for this fixed test.

The tail is admissible. It is jointly
measurable by integration in the two uniform parameters
and right continuous by continuity of probability from
below. Use the union of the two rational level families
as in Proposition~\ref{prop:c54_laws}. When all their
orders are on the specified grid, each sampled depth
lies on that grid or is infinite, hence so does the sum.
For a finite cutoff $B$ the primitive is the expectation of
\[
 \min(B,X+Y)=\min(B,\min(B,X)+\min(B,Y)).
\]
On each uniform parameter interval of length $1/N$,
bound the truncated depth by its truncated endpoint
orders using \eqref{eq:c48_squeeze}, with outer values
$B$ at zero and zero at one. The integral of the gap
is $B/N$ by telescoping. The displayed function of the
two truncated depths is increasing and changes by at
most the sum of their changes in absolute value.
Thus the two rectangular sums are continuous in $v$
and bound the primitive with gap at most $2B/N$.
This proves continuity of the primitive.

By Proposition~\ref{prop:c54_laws} the tail of
$\nu_{x+y,v}$ gives the same tests. Proposition~\ref{prop:c54}
identifies the tails everywhere. They determine the laws,
since their complements give the distribution functions
at finite depths and their limits give the atoms at infinity.

Now take the two data of the statement when $rs>0$.
In the convolution of \eqref{eq:c55_law} for the two
objects, all terms involving a prescribed atom at infinity
contribute $(1-rs)\delta_\infty$ together. The remaining
term is $rs$ times the law of $X+Y$, giving precisely
$\lambda_{P,v}$. This term too may charge infinity at
exceptional places. Since a depth of infinity contributes
zero to the loss, we obtain
\[
 \ell_P(v,a+b)=rs\,\mathbb E_v(a+b-X-Y)_+
 \le rs\,\mathbb E_v\big((a-X)_++(b-Y)_+\big).
\]
Here the first positive part is zero if either depth is
infinite. The last expression equals the right side of
\eqref{eq:c58_loss}. Substitution of $J(v),J'(v)$ and
integration give the stated error bound.

Finally $h(F)-d_F=r\int_V\mathbb E_v X\,d\omega(v)$
by the proof of Proposition~\ref{prop:c55}, and likewise
for $H$ and $P$ with $Y$ and $X+Y$. These expectations
are finite almost everywhere. Additivity of the integral
and the assumed height formula give the hidden height
identity. If either rank vanishes, the product is bottom,
its law is $\delta_\infty$ and its loss and hidden height
are zero. The formulas then follow directly.
\end{proof}

This argument requires the indicated product on separate
factors. It does not construct copies preserving the
individual data or prove the section formula
\eqref{eq:c44_sections}.

\subsection{Derivation of the length laws from pairs}
\label{sec:c59}
\sectionopening{In this subsection, we derive the finite
length identities and the three estimates used in the
sequence construction. The two occurrences of a datum
in a difference must use separate copies, even when the
two data coincide.}

We assume the following. Objects of a given saturation form a lattice of common
rank $p>0$ with modular, order reversing height $h$
(weak inequalities are intended). Write $H=h/p$ on
this lattice. Products on separate factors are associative,
commutative and unital, with multiplicative ranks, product
saturations and additive $H$. Multiplication by an object
on a separate factor preserves both meets and joins.
The unit has rank one. A datum is a pair $(A,U)$ with
$A\le U$ of the same saturation, up to simultaneous
transport by a group preserving these structures.
Assume that any finite list admits mutually separate
representatives, that expressions on disjoint groups of
factors remain separate, and that two separate lists
representing the same ordered list of data are related
by one simultaneous transport. The unit is fixed and
may be used on the empty set of factors.

For $x=(A,U)$ and $y=(B,V)$ on separate factors put
$P=AV$, $Q=UB$, $D=UV$. Define
\[
\begin{array}{lll}
 C(x)=H(A)-H(U), & x+y=(AB,D), & x-y=(P\wedge Q,Q),\\
 0=(1,1), & x\wedge y=(P\vee Q,D), &
 x\vee y=(P\wedge Q,D).
\end{array}
\]
Here $1$ denotes the unit. All right sides are valid
by preservation of order and saturation. Simultaneous
transport gives independence of representatives.

\begin{prop}\label{prop:c59}
These data satisfy the finite algebraic assumptions of
Subsection~\ref{sec:c49} through \eqref{eq:c49_super}
and all of \eqref{eq:c50_laws}. Also $[q-x,y]\le[q,y]$.
\end{prop}
\begin{proof}
Addition is commutative and associative with identity
zero and additive length. Both operations $\wedge,\vee$
are commutative. For a third pair $(E,W)$ the two
parenthesizations of the meet have upper entry $UVW$
and lower entry the join of $AVW,UBW,UVE$.
For the join replace this last join by a meet. This
proves associativity. In these computations multiplying
both entries of a pair by the same separate object
preserves its length by additivity of $H$. We use this
only for numerical comparisons, without identifying the
two pairs.

For objects of equal saturation write
\[
 D_0(P,Q)=H(P\wedge Q)-H(Q)=H(P)-H(P\vee Q)\ge0 .
\]
The equality is modularity. Thus
$[x,y]=H(P\vee Q)-H(D)$ lies between zero and both
$C(x),C(y)$. Modularity gives the length identity
for meet and join, and
\[
 \delta(x,y)=C(x-y)=D_0(P,Q)=C(x)-[x,y].
\]
We shall use the contraction
\begin{equation}\label{eq:c59_contract}
 D_0(P\wedge R,Q\wedge R)\le D_0(P,Q).
\end{equation}
Indeed the left side equals
$H(P\wedge Q)-H((P\wedge Q)\vee(Q\wedge R))$
by modularity, and the join lies below $Q$.

For the second identity of \eqref{eq:c49_sub} relabel
the first two data $q=(A,U), x=(B,V)$ and take
$y=(E,W)$ separate from both. Then
\[
\begin{aligned}
 [q,x+y]-[q,x]
 &=H(PW\vee QE)-H(PW\vee QW)\\
 &=H(QE)-H(QW)-H(PW\wedge QE)+H(PW\wedge QW)\\
 &=H((PW\wedge QW)\vee QE)-H(QW)=[q-x,y].
\end{aligned}
\]
The last step uses $QE\le QW$ and modularity.
Now use $ABW\le PW\wedge QW$.
Replacing $PW\wedge QW$ by $ABW$ in the last line
can only increase the result. The resulting difference
is $[q,y]$ by cancelling the common factor $B$.

For \eqref{eq:c49_super} return to the original $x,y$
and put $q=(E,W)$. Write $R=DE$, $S=PW$, $T=QW$.
After adding $H(DW)$ the four brackets against
$x,y,x\wedge y,x\vee y$ respectively become the heights
$H$ of
\[
 R\vee S,\quad R\vee T,\quad R\vee S\vee T,\quad
 R\vee(S\wedge T).
\]
The meet of the first two objects contains the last.
Modularity and order reversal give the first inequality.
The second follows from $ABW\le S\wedge T$.
No distributive law for the lattice is needed.

For \eqref{eq:c50_laws} use four separate
pairs $x=(A,U),x'=(A',U'),y=(B,V),y'=(B',V')$.
Set $I=AU'$, $I'=UA'$, $K=BV'$, $K'=VB'$.
Then
\[
 \delta(x+y,x'+y')=D_0(IK,I'K')
 \le D_0(I,I')+D_0(K,K'),
\]
since $(I\wedge I')(K\wedge K')\le IK\wedge I'K'$
and $H$ is additive on products. This is the first
estimate. For the second use instead
$P=AV,Q=UB,P'=A'V',Q'=U'B'$. Expanding the two
differences gives
\[
\begin{aligned}
 \delta(x-y,x'-y')
 &=D_0(PQ'\wedge QQ',QP'\wedge QQ')\\
 &\le D_0(PQ',QP')=\delta(x+y',x'+y)
\end{aligned}
\]
by \eqref{eq:c59_contract}.

Finally use $x,y$ and two further separate pairs
$z=(E,W),z'=(E',W')$. The upper entry of
$(x-z)\vee(y-z')$ is $UVEE'$. Multiply both entries
of $(x\vee y)-z$ by $E'$ to give the same upper entry.
Writing $M=AVWE'\wedge UVEE'$, the two lower entries
in this order are
\[
 M\wedge UB\,EW',\qquad M\wedge UB\,WE'.
\]
Indeed the first is the meet of
$(AW\wedge UE)VE'$ and $UE(BW'\wedge VE')$.
The second is $((AV\wedge UB)W\wedge UVE)E'$.
For any two objects of equal saturation
$H(I)-H(K)\le D_0(I,K)$ by order reversal.
Apply this in both directions to the displayed lower
entries, contract the common meet with $M$ by
\eqref{eq:c59_contract}, and cancel the factor $UB$.
The absolute length difference is therefore at most
$\max(\delta(z,z'),\delta(z',z))$. Taking $z'=z$ as
data gives the third estimate with separate copies.
\end{proof}

The simultaneous transport assumption here concerns
whole lists of separate pairs. Its realization and the
product and height laws still require a construction of
the finite objects. The proof of the length estimates
uses neither local orders nor their distributions.

\subsection{Simultaneous transport on separate supports}
\label{sec:c60}
\sectionopening{In this subsection, we prove the
representative assertions used in Subsection~\ref{sec:c59}
for an action of all permutations of an uncountable set.
A representative may have many supports. The main point
is to shrink the supports before combining the individual
permutations.}

Let $\Omega$ be uncountable. Suppose its full permutation
group acts on the objects, preserving the structures of
Subsection~\ref{sec:c59}, with the unit fixed. A support of
$F$ is a countable subset of $\Omega$ whose pointwise
stabilizer fixes $F$. Assume every object has a support.
Tuples carry the componentwise action. A countable tuple
has a support by taking the union of supports of its
entries. Call a list separate if its members admit
simultaneously disjoint supports.

\begin{prop}\label{prop:c60}
Every countable list of orbits admits a separate list
of representatives avoiding any prescribed countable
set of sites in their supports. Any two separate lists
representing the same ordered list of orbits are related
by a single permutation. For finite lists it suffices
that every two members are separate. Equivariant
expressions formed within disjoint groups of a separate
list remain separate.
\end{prop}
\begin{proof}
Any injection from a countable subset of $\Omega$ into
$\Omega$ extends to a permutation. Indeed take a countably
infinite set outside the domain and image, and adjoin it
to their union. Within this enlarged countable set the
unused domain and unused image are both countably infinite.
Match them by a bijection and fix the exterior. Thus one
can move the supports of arbitrary representatives one
at a time to disjoint sets, avoiding the prescribed set
and the previously chosen supports. Here a permutation
$g$ carries a support $S$ of $F$ to a support $gS$ of
$gF$ by conjugation. Also two permutations agreeing on
$S$ act equally on $F$, since their quotient in the
appropriate order fixes $S$ pointwise.

We claim that two supports $S,T$ of one object have
intersection a support. Suppose $g$ fixes $S\cap T$
pointwise. Choose a permutation $h$ fixing $S$ pointwise
and carrying $T\setminus S$ outside $S\cup gS$, by the
extension just proved. Then $hF=F$, so $hT$ supports $F$.
There is a permutation $k$ agreeing with $g$ on $S$ and
fixing $h(T\setminus S)$ pointwise, since the two
prescriptions have disjoint domains and disjoint images.
It fixes the rest of $hT$ as well, since that rest is
$S\cap T$. Hence $gF=kF=F$, proving the claim.
For a finite list of pairwise separate members, choose
disjoint supports for each pair and intersect the finitely
many choices for each member. This gives simultaneously
disjoint supports. A singleton needs only its given support.

Now let $F_i$ and $G_i=g_i F_i$ be two separate lists.
Take mutually disjoint supports $S_i$ for the first list
and mutually disjoint supports $T_i$ for the second.
By the claim,
\[
 A_i=S_i\cap g_i^{-1}T_i
\]
supports $F_i$. The restrictions $g_i|_{A_i}$ combine
to an injection on a countable set, since their images
lie in the disjoint sets $T_i$. Its extension $g$ sends
every $F_i$ to $G_i$. If both lists of supports avoid
a common countable set, one may prescribe the identity
there as well. Finally an equivariant expression is
supported on the union of the supports of its arguments because
every permutation fixing the arguments fixes the value.
This proves the last assertion.
\end{proof}

For pairs, if each entry of one pair is separate from
each entry of another, intersect the two choices of
support for each entry and then take the union within
each pair. The resulting pair supports are disjoint.
Thus the binary operations in Subsection~\ref{sec:c59}
can be evaluated with just these cross conditions.
No countable intersection of supports was used. Indeed,
for an infinite countable subset $S$ of $\Omega$, consider
its class modulo finite symmetric difference with the
natural permutation action. Removing any finite subset
from $S$ leaves a support of this class, but their empty
intersection is not a support since a permutation can
move $S$ off itself.

This argument separates the choice of copies from the
invariance of numerical quantities. To apply it to
sections one must still show that the relevant maps and
ranks respect the permutation action.

\section{An interpolation calculation for the variance}
\label{sec:polyvar}
\sectionopening{In this section, we prove several of the estimates of Section~\ref{sec:entropy} for a space of vector polynomials with linear conditions at finitely many points. We introduce flags and their pairings (Lemma~\ref{lem:flagcalc}), attach to the conditions a degree flag $F_\infty$ whose law has mean \eqref{eq:polymean} (Lemma~\ref{lem:r8_degree}) and evaluation flags $Y$, $J$ at a blank interval (Lemma~\ref{lem:r8_Jflag}), and compute the first variation of the variance exactly (Proposition~\ref{prop:varfinite}). This gives \eqref{eq:insert} (Lemma~\ref{lem:r8_insert}).\par
A lower bound at infinity (Lemma~\ref{lem:inftest}) gives \eqref{eq:pairP}, \eqref{eq:pairPK} and \eqref{eq:offsetP} under conditions on marks (Proposition~\ref{prop:r8_lowerP} and Lemma~\ref{lem:r8_offsetP}), which a construction by random signs satisfies (Proposition~\ref{prop:r8_signs}). Finally we compare evaluation flags at generic rational points (Lemmas~\ref{lem:r8_generic} and~\ref{lem:r8_freeT}). The construction is used again in Sections~\ref{sec:dettransfer}, \ref{sec:bitobstruction} and~\ref{sec:residue}, and \eqref{eq:evalhilb} also in Section~\ref{sec:jetpowers}.}

All these estimates use a common space of vector
polynomials. For a threshold
at an interval we impose linear conditions on evaluations.
The first variation of the variance is a pairing on the
space of possible evaluations at that interval. An exact
quadratic term appears if one keeps the simultaneous degree
constraint on all the evaluations. Releasing that constraint
gives an error still within the bound allowed in \eqref{eq:insert}.
The release is useful for comparisons after reduction at a prime.

The calculation is over an arbitrary infinite field. It supplies
no arithmetic relation between different evaluation points.
We specify separately the additional conditions on the flags
used for \eqref{eq:pairPK} and \eqref{eq:offsetP}.

\subsection{Flags and normalized traces}
\label{sec:r8_flags}
\sectionopening{In this subsection, we define flags on a finite-dimensional space, their laws, traces \eqref{eq:laysub} on subspaces, sums and pairings, and prove that the pairing is superadditive and Lipschitz (Lemma~\ref{lem:flagcalc}), via the formula \eqref{eq:flagmin}. Lemma~\ref{lem:flagcalc} is used throughout this section and in Section~\ref{sec:dettransfer}.}

On a vector space $W$ of finite positive dimension $d$ write
$r(U)=\dim U/d$. A flag $F$ assigns a decreasing subspace
$F_{\ge s}$ to each real $s$, obtained by giving real weights
to the vectors of a basis and taking the span of those of
weight at least $s$. Write $F_{>s}$ for the span with strict
inequality. The law of $F$ gives mass
$r(F_{\ge s})-r(F_{>s})$ to $s$. Let $\bar F$ and $\|F\|^2$
denote its first and second moments. For $U\subset W$ put
\[
 \tr_U F=\sum_s s\{r(U\cap F_{\ge s})-r(U\cap F_{>s})\}.
\]
Thus $\tr_W F=\bar F$. This trace on $U$ still has denominator
$d$. If the weights lie in $[a,b]$, it equals
\begin{equation}\label{eq:laysub}
 \tr_U F=a r(U)+\int_a^b r(U\cap F_{\ge s})\,ds .
\end{equation}
An increasing function in the weak sense acts on a flag by
applying it to the weights in any splitting basis. Constant
shifts, in particular $F-\bar F$, use this convention.

Two flags $F,G$ always admit a common splitting basis.
Indeed, in each $F_{\ge s}/F_{>s}$ take a basis adapted
to the images of $F_{\ge s}\cap G_{\ge t}$ as $t$ varies.
Lift the basis vectors in their respective intersections.
Induction through the $F$-levels shows that every intersection
is spanned by precisely the chosen vectors of weights at least
$s,t$. Thus the joint mass assigned to $(s,t)$ is the mixed
difference of $r(F_{\ge s}\cap G_{\ge t})$, independent of
choices. Write $[F,G]$ for the average of the products of
the two weights and $d_2(F,G)^2$ for the average of the
squared differences. Add flags by adding weights in this basis.
The sum is independent of choices since
\[
 (F+G)_{\ge u}=\sum_{s+t\ge u} F_{\ge s}\cap G_{\ge t},
\]
where $s,t$ range over the two finite spectra. No common basis
for three flags is presumed.

\begin{lem}\label{lem:flagcalc}
For three flags one has
\[
 [Z,F+G]\ge[Z,F]+[Z,G],\qquad
 |[Z,F]-[Z,G]|\le\|Z\|d_2(F,G).
\]
Also $|[Z,F]|\le\|Z\|\|F\|$ and
$\|F+G\|^2=\|F\|^2+\|G\|^2+2[F,G]$.
\end{lem}
\begin{proof}
The last two statements follow in a common basis for two flags.
Fix such a basis for $F,G$ and let $W_I$ be the span of the
vectors in a subset $I$. The set function $a(I)=\tr_{W_I} Z$
satisfies
\[
 a(I)+a(J)\le a(I\cup J)+a(I\cap J).
\]
This follows from \eqref{eq:laysub} since the sum of the two
intersections with a fixed subspace is contained in its
intersection with $W_{I\cup J}$.

For any ordering let $p_l$
be the increments of $a$ as the basis vectors are inserted.
For the flag $L(x)$ with basis weights $x_l$ we have
\begin{equation}\label{eq:flagmin}
                    [Z,L(x)]=\min_{\rm orders}\sum_l p_l x_l.
\end{equation}
Indeed a decreasing ordering of $x_l$ computes the left side
by summing the trace over its levels. It minimizes the right
side by adjacent transpositions, since the increment of a fixed vector
can only increase when its predecessor set grows. For each order
the $d p_l$ form a permutation of the weights of $Z$. At each
insertion the dimension increase in intersection with $Z_{\ge t}$
is one up to some threshold and zero above it, by taking the
image of that intersection in the one-dimensional successive
quotient. Summing the increases gives the assertion with
multiplicities. Thus every linear form in \eqref{eq:flagmin} has
norm $\|Z\|$ for the root mean square norm on $x$. The minimum
has that Lipschitz bound and is superadditive. Apply this to
the two weight vectors for $F,G$.
\end{proof}

\subsection{The degree filtration}
\label{sec:r8_degree}
\sectionopening{In this subsection, we attach to linear conditions $U_z$ at finitely many sites the module $\mathcal R$ of vector polynomials, compute its dimension function \eqref{eq:evalhilb} and the mean \eqref{eq:polymean} of the degree flag $F_\infty$ (Lemma~\ref{lem:r8_degree}), and describe the evaluation flags $Y$ and $J$ on a blank interval (Lemma~\ref{lem:r8_Jflag}). These are used in Subsections~\ref{sec:r8_firstvar}--\ref{sec:r8_free}; \eqref{eq:evalhilb} is used again in Sections~\ref{sec:residue} and~\ref{sec:jetpowers}.}

Use the masses $m_i$ of Section~\ref{sec:entropy}. They are rational
in \eqref{eq:regularintervals} and \eqref{eq:powerintervals}.
Fix a common denominator $N$ and choose $m_iN$ distinct field
elements for interval $i$, disjoint across intervals. Give each
site $z$ a subspace $U_z\subset W$, using $W$ for blanks. Put
\[
 \mathcal R=\{f\in W[T]: f(z)\in U_z\text{ at every site }z\},
 \qquad D(k)=\dim\mathcal R_{\le k}.
\]
Here the subscript is a degree bound. For $k<0$ the space is
zero. For $k\ge0$, let $\mathcal H_k$ consist of the coefficients
of $T^k$ in $\mathcal R_{\le k}$. These spaces increase by
multiplication by $T$. If $a$ sites have nontrivial conditions,
then $\mathcal H_a=W$ by multiplication by the monic polynomial
of degree $a$ vanishing at those sites.

Take a basis $v_1,\ldots,v_d$ adapted to this chain and let
$\delta_l$ be the least $k$ with $v_l\in\mathcal H_k$.
Give $v_l$ weight $-\delta_l/N$ to obtain a flag $F_\infty$. Its
levels at $-k/N$ are $\mathcal H_k$. Write $M=\bar F_\infty$
and let $V$ be the variance of its law.

\begin{lem}\label{lem:r8_degree}
With this notation,
\begin{equation}\label{eq:evalhilb}
          D(k)=\sum_{l=1}^d (k+1-\delta_l)_+ ,
\end{equation}
and
\begin{equation}\label{eq:polymean}
                M=-\frac1N\sum_z (1-r(U_z)).
\end{equation}
In particular the law of $F_\infty$ is intrinsic, lies in $[-2B,0]$ and is
concentrated at zero when all sites are blank.
\end{lem}
\begin{proof}
Choose
$f_l\in\mathcal R$ of degree $\delta_l$ and leading coefficient
$v_l$. Subtracting multiples of $T^{k-\delta_l} f_l$ to remove
the highest coefficient proves by induction that the $f_l$
generate the module. In any nonzero linear combination with
polynomial coefficients the degree equals the largest degree
of the nonzero terms because their leading vectors are
independent. This proves \eqref{eq:evalhilb}. Comparing
\eqref{eq:evalhilb} at large $k$ with the independent
conditions obtained by scalar Lagrange interpolation gives
\[
 \sum_l\delta_l=\sum_z(d-\dim U_z),\qquad
 M=-\frac{\sum_l\delta_l}{dN}.
\]
This proves \eqref{eq:polymean}. The increments of $D(k)$ determine
the multiplicities of the $\delta_l$, and $0\le\delta_l\le a\le2BN$.
If every site is blank then $a=0$.
\end{proof}

We fix the polynomials $f_l$ of the proof. At an unconstrained site $y$ the $f_l(y)$ form a basis, since
evaluation is onto by multiplying constants by the polynomial
vanishing at the constrained sites. The flag $F_y$ with weights
$-\delta_l/N$ on this basis has the same law as $F_\infty$,
and its subspace at $-k/N$ is the evaluation of
$\mathcal R_{\le k}$. For a blank interval with $L=mN$ sites
$y$, define two flags on $W^L$ by
\[
 Y=\bigoplus_y F_y,\qquad
 J_{\ge-k/N}=\{(f(y))_y:f\in\mathcal R_{\le k}\}.
\]
For $J$ use only weights on the indicated grid.

\begin{lem}\label{lem:r8_Jflag}
For every
$s$ we have $J_{\ge s}\subset Y_{\ge s}$. The law of $J$ is
the uniform distribution, with repetitions, on
\begin{equation}\label{eq:simweights}
        -(\delta_l+j)/N,\qquad 1\le l\le d,\quad 0\le j<L.
\end{equation}
In particular $\bar Y=M$,
$\bar J=M-\lambda$ with $\lambda=(L-1)/(2N)$.
\end{lem}
\begin{proof}
The inclusion holds since the level of each $F_y$ at $-k/N$ is the
evaluation of $\mathcal R_{\le k}$.
The kernel of simultaneous evaluation consists exactly
of the multiples of $\prod_y(T-y)$ by elements of $\mathcal R$,
since division preserves membership at all other sites. Hence
the image dimension is $D(k)-D(k-L)$, which gives
\eqref{eq:simweights}. Since $F_y$ has the law of $F_\infty$, $\bar Y=M$.
\end{proof}

One can also obtain $Y$ by taking the span of scalar multiples
of the constrained polynomials before evaluating. In the space
of polynomials of degree $<wN$, $w=2B+2$, take the span
\[
 \mathcal V_k=\sum_{\delta_l\le k}
             \{p f_l:\deg p<wN-\delta_l\}.
\]
It is generated by products of an element of
$\mathcal R_{\le k}$ and a scalar polynomial whose product
satisfies the degree bound, by the leading coefficient argument.
Its image on the blank interval is $Y_{\ge-k/N}$. The
inclusion follows by evaluation, and the reverse inclusion
follows by interpolating the $L$ scalar values separately for
each $l$, since $\delta_l+L\le2BN$.

\subsection{Exact first variation}
\label{sec:r8_firstvar}
\sectionopening{In this subsection, we compute the change of the variance $V$ when conditions $U$ are imposed at a blank interval, exactly in terms of the flag $J$ and up to $m^2$ in terms of $Y$ (Proposition~\ref{prop:varfinite}), and deduce \eqref{eq:insert} for the choice \eqref{eq:inschoice} (Lemma~\ref{lem:r8_insert}). The choice \eqref{eq:inschoice} is used again in Subsection~\ref{sec:r8_free} and Section~\ref{sec:dettransfer}.}

For a subspace $U$ in an evaluation space of dimension $dL$
use normalized rank and traces in that dimension. Write
$X(Z,U)=\tr_U Z-r(U)\bar Z$.

\begin{prop}\label{prop:varfinite}
Impose conditions at the blank interval given by
$U=\bigoplus_y U_y$ and put $c=1-r(U)$. Denote the resulting
variance by $V'$. Then
\begin{align}
 V'-V &=2m X(J,U)+m^2c(1-c),\label{eq:jetexact}\\
 \big|V'-V-2m X(Y,U)\big|&\le m^2.\label{eq:jetrelax}
\end{align}
\end{prop}
\begin{proof}
\proofstep{The exact formula}
The mean after insertion is $M'=M-mc$ by \eqref{eq:polymean}.
For the new dimension function $D'$ the difference $D(k)-D'(k)$
is the rank of simultaneous evaluation modulo $U$. In the
quotient by $U$, let $\eta$ assign to each weight of $J$ the
corresponding dimension increment of the images of its levels
divided by $dL$. This is a positive measure of mass $c$ with
\[
 \int x\,d\eta(x)=\bar J-\tr_U J=c(M-\lambda)-X(J,U).
\]
All weights of the three flags lie in $[-2B,0]$.
Thus summing $D(k)-D'(k)$ over $0\le k<wN$ and dividing by
$dN^2$ gives
\[
            m\int (w+x)\,d\eta(x)
             =m\{c(w+M-\lambda)-X(J,U)\}.
\]
Indeed an atom at $-j/N$ occurs for exactly $wN-j$ choices
of $k$. On the other hand, by \eqref{eq:evalhilb},
\[
 \frac1{dN^2}\sum_{k=0}^{wN-1} D(k)
      =\frac12\left(V+(w+M)^2+\frac{w+M}{N}\right).
\]
Subtract the analogous expression with primes and equate the
two answers. Since $2\lambda+1/N=m$, this proves
\eqref{eq:jetexact}.

\proofstep{Replacing $J$ by $Y$}
By inclusion of the two flags and \eqref{eq:laysub},
$0\le\tr_U Y-\tr_U J\le\lambda$. For the upper bound use that
the difference of ranks after intersection with $U$ is at
most that before intersection, then integrate. Hence
\[
            -c\lambda\le X(J,U)-X(Y,U)\le(1-c)\lambda.
\]
Using $2\lambda\le m$ in \eqref{eq:jetexact} gives the bounds
$-m^2 c^2$ and $m^2(1-c^2)$ for the signed discrepancy in
\eqref{eq:jetrelax}.
\end{proof}

For inserting the tuple $B_j$ put a centered flag $G_y$ at each
site of interval $i$, take $G=\bigoplus_y G_y$, and set
$U=G_{\ge t}$ for the single threshold $t$ of that interval.
Take
\begin{equation}\label{eq:inschoice}
 P_i(j)=[Y,G],\qquad R_i(j)=2B\,\mathbb E_t X(Y,G_{\ge t}).
\end{equation}
Define
\[
 g_B(x)=-B+B^{-8}\#\{t:t\le x\},
\]
counting the $2B^9$ possible midpoints.

\begin{lem}\label{lem:r8_insert}
Suppose the fourth moment of $G$ is at most four. Then in a common basis
$R_i(j)=[Y-M,g_B(G)]$, one has $|P_i(j)-R_i(j)|\le 1/B$, and the
choice \eqref{eq:inschoice} satisfies \eqref{eq:insert}.
\end{lem}
\begin{proof}
In a common basis of $Y$ and $G$, write $y,x$ for the respective
weights of a uniformly chosen basis vector. Then
$X(Y,G_{\ge t})=\mathbb E((y-M)\mathbf1_{x\ge t})$.
Averaging over the $2B^9$ thresholds and using
$\mathbb E(y-M)=0$ gives $R_i(j)=\mathbb E((y-M)g_B(x))$.
Since $G$ is centered, $P_i(j)=\mathbb E((y-M)x)$.
Now $|y-M|\le2B$ and
\[
 |x-g_B(x)|\le B^{-8}+(|x|-B)_+
                   \le B^{-8}+|x|^4/B^3,
\]
so $|P_i(j)-R_i(j)|\le2B(B^{-8}+4/B^3)\le 1/B$ for $B\ge100$.
Averaging \eqref{eq:jetrelax} proves \eqref{eq:insert}. Zero
weights give $P_i=R_i=0$.
\end{proof}

There is no independence assumption
on the collection of flags at different sites. It is essential
for this calculation that the threshold is averaged with the
old conditions fixed.

\subsection{A lower bound at infinity}
\label{sec:r8_infinity}
\sectionopening{In this subsection, we prove the lower bound \eqref{eq:inftest} for the pairing of the degree flag $F_\infty$ with any centered flag (Lemma~\ref{lem:inftest}). Under the conditions \eqref{eq:markjoin}--\eqref{eq:markcond} on marks it gives the lower estimates \eqref{eq:pairP} and \eqref{eq:pairPK} of Section~\ref{sec:entropy} for $P(x)=\mathbb E[F_\infty,Q(x)]$ (Proposition~\ref{prop:r8_lowerP}), and under \eqref{eq:oppositeassump} also \eqref{eq:offsetP} (Lemma~\ref{lem:r8_offsetP}). Lemma~\ref{lem:inftest} is used again in Subsection~\ref{sec:r8_free} and Sections~\ref{sec:dettransfer} and~\ref{sec:residue}.}

\begin{lem}\label{lem:inftest}
For any centered flag $Q$ on $W$ one has
\begin{equation}\label{eq:inftest}
           [F_\infty,Q]\ge\frac1N\sum_z\tr_{U_z}Q.
\end{equation}
\end{lem}
\begin{proof}
Apply the degree construction to a fixed subspace $A\subset W$
with conditions $A\cap U_z$. Every leading coefficient belongs
to $\mathcal H_k\cap A$ at the corresponding level. Integrate
this inclusion by \eqref{eq:laysub} and use
\eqref{eq:polymean} in $A$, multiplying by $r(A)$ to normalize.
This gives
\[
 \tr_A F_\infty\ge
         \frac1N\sum_z (r(A\cap U_z)-r(A)),
\]
also true if $A=0$. For $A=W$ equality holds. Apply this to
$A=Q_{\ge t}$, integrate over an interval containing its
weights and include the lower endpoint times the equality at
$W$. This gives \eqref{eq:inftest} since $\bar Q=0$.
\end{proof}

We state sufficient local conditions for the remaining lower
estimates. Return to the coordinates of Section~\ref{sec:entropy}, with
indices $l$, entropies $a(l)$ and the set $K$. Suppose
there are centered coordinate flags $Q_l$ in a common basis
with $[Q_l,Q_{l'}]=a(l)\mathbf1_{l=l'}$. Let $Q(x)$ have
weights in this basis given by the linear combination with
coefficients $x_l$ and put $Q_K=Q(\mathbf1_K)$. At all sites
write $A_z=F_0(c_z)$ for the reading attached to the chosen
coefficient vector. Suppose the corresponding centered flag
$G_z$ has
\[
 \|G_z\|^2=\mathsf h(A_z)/H\le1,\qquad
                 \int x^4\,d\operatorname{law}(G_z)\le4.
\]
Require at each site a flag $L_z$ such that
\begin{align}
 d_2(Q_K,L_z)&\le\sqrt{\mathsf h(A_z\mid K)},\label{eq:markjoin}\\
 [L_z,g_B(G_z)]&=\sqrt H\,[G_z,g_B(G_z)] .\label{eq:markcond}
\end{align}
For example, the latter identity follows if the mean weight of
$L_z$ on the joint law conditional on a weight $s$ of $G_z$
is $\sqrt H\,s$. Only the displayed scalar identity is used.

Let $F_\infty$ depend on all thresholds with the initial tuple
at each interval. As in Section~\ref{sec:entropy} put $S=\mathbb E V$
and define
\[
                       P(x)=\mathbb E[F_\infty,Q(x)] .
\]

\begin{prop}\label{prop:r8_lowerP}
Under the preceding conditions,
\eqref{eq:pairP} and \eqref{eq:pairPK} hold and $P$ is
positively homogeneous and superadditive.
\end{prop}
\begin{proof}
The
structural properties follow from \eqref{eq:flagmin}, and
\eqref{eq:pairP} follows by centering $F_\infty$ and using
$\mathbb E\sqrt V\le\sqrt S$. For the lower bound take
expectations of \eqref{eq:inftest}. The right side becomes
\[
                 \frac1{2BN}\sum_z[Q_K,g_B(G_z)] .
\]
The term $-B$ drops out by centering. We have
$\|g_B(G_z)\|\le1+B^{-8}$ by clipping and rounding, and
\[
 [G_z,g_B(G_z)]\ge\|G_z\|^2-B^{-8}-4/B^2
\]
by the fourth moment and Cauchy--Schwarz. Therefore
Lemma~\ref{lem:flagcalc} and
\eqref{eq:markjoin}--\eqref{eq:markcond} bound each summand
from below by
\[
 \frac{\mathsf h(A_z)}{\sqrt H}
 -2\sqrt{\mathsf h(A_z\mid K)}
 -\sqrt H(B^{-8}+4/B^2).
\]
This proves \eqref{eq:pairPK} since there are $2BN$ sites.
\end{proof}

In particular no bound on $\|Q_K\|/\sqrt H$ is needed when
clipping.

\begin{lem}\label{lem:r8_offsetP}
For an offset $l$ paired with the coordinate $l'$ suppose there is a
centered flag $Z$ such that
\begin{equation}\label{eq:oppositeassump}
 Q_l+Z=0,\qquad [Z,Q_j]\ge0\ (j\ne l,l'),\qquad
                [Z,g_B(G_z)]\ge0\quad\text{at each site}.
\end{equation}
Here zero means the flag with only zero weights.
Then \eqref{eq:offsetP} follows as well.
\end{lem}
\begin{proof}
The same
expectation of \eqref{eq:inftest} gives
$\mathbb E[F_\infty,Z]\ge0$. Put $U=Q(x)$ and
$T=Q(x+e_l)$ for $x$ as in \eqref{eq:offsetP}. In the
coordinate basis $T=U+Q_l$ and $[U,Q_l]=0$. Thus
$[Z,U]\ge0$ by Lemma~\ref{lem:flagcalc}, while
$[Z,T]\le-[Q_l,T]=-a(l)$ by pairing $Q_l+Z=0$ with $T$.
It follows that
\[
 \|T+Z\|^2\le\|U\|^2,\qquad [T+Z,U]\ge\|U\|^2,
\]
since $\|Z\|^2=a(l)$ by opposition. Hence $d_2(T+Z,U)=0$,
so $T+Z=U$ by their common splitting basis.
Superadditivity against $F_\infty$ and expectation now give
$P(x)\ge P(x+e_l)$.
\end{proof}

All these arguments pass to limits of finite models with
vanishing errors for a fixed finite set of estimates. More
precisely, for fixed box, $B$ and intervals one may pass to
a subsequence on which all variances and the quantities $R_i(j)$,
$P_i(j)$ converge
since their numbers are finite and they are bounded. For
$P$ take a diagonal subsequence on rational weights and use
the uniform Lipschitz bound from \eqref{eq:pairP} and
superadditivity to extend to real weights. For fixed weights
the inequalities are closed under limits. This statement
concerns only the inequalities just proved. Comparisons over
primes will require joint choices for all the estimates in use.

\subsection{A simultaneous construction for the lower estimates}
\label{sec:r8_signs}
\sectionopening{In this subsection, we construct flags from independent random signs on pieces of intervals of lengths $a(i)$ which satisfy \eqref{eq:markjoin}, \eqref{eq:markcond} and \eqref{eq:oppositeassump} for any finite family of readings (Proposition~\ref{prop:r8_signs}). We also prove a one-sided estimate for an auxiliary variable (Lemma~\ref{lem:r8_onesided}) and give an example showing that the construction can miss a full increment at a translation. The construction by signs is discussed further in Sections~\ref{sec:dettransfer} and~\ref{sec:bitobstruction}.}

The construction below also shows a difficulty with
extending it to transport. Order the independent coordinates $X_i$ of the box
so that $K$ is an initial segment, placing all offsets first
in the enlarged box. For each reading $A$ put
\[
 p_i(A)=a(i)-\mathsf h(X_i\mid A,X_1,\ldots,X_{i-1}).
\]
These numbers lie in $[0,a(i)]$, sum to $\mathsf h(A)$ by
the chain rule and increase in the weak sense upon refinement
of $A$. Their sum over $K$ is
$\mathsf h(A)-\mathsf h(A\mid K)$. In the enlarged box the
readings of $J$ give zero increments at offsets by independence.

Choose disjoint half-open intervals $I_i$ of lengths $a(i)$.
Write $S_A$ for the union of their initial segments of lengths
$p_i(A)$. Cut the intervals at every such endpoint and assign
to each resulting piece $D$ an independent uniform sign
$\epsilon_D$. On the rational vector space with basis indexed
by all sign vectors $(\epsilon_D)_D$, define the flag $Z(S)$ for a union $S$ of
pieces by the diagonal weights
\[
                       \sum_{D\subset S}\sqrt{|D|}\,\epsilon_D .
\]
All pairings in this basis are expectations of products. The
variance of $Z(S)$ is $|S|$, and its fourth moment is
$3|S|^2-2\sum_{D\subset S}|D|^2$ by expanding. Take
\[
 Q_i=Z(I_i),\quad
 G_A=Z(S_A)/\sqrt H,\quad
 L_A=Z\left(S_A\cup\bigcup_{i\in K} I_i\right).
\]

\begin{prop}\label{prop:r8_signs}
Suppose $\mathsf h(A)\le H$ for every reading $A$ of the family.
Then the flags $G_A$ have the required norms and fourth moment
bounds, \eqref{eq:markjoin} holds with equality, \eqref{eq:markcond}
holds for every scalar function of $G_A$ in place of $g_B(G_A)$, and
for an offset $i$ the flag with
weights the negatives of those of $Q_i$ satisfies
\eqref{eq:oppositeassump}.
\end{prop}
\begin{proof}
The norms and the fourth moment bounds follow from the formulas
for the variance and the fourth moment of $Z(S)$. Equation
\eqref{eq:markjoin} holds with equality since the squared
distance is the length outside the retained coordinates.
The extra weights in $L_A$ beyond $Z(S_A)$ have zero mean
independently of $G_A$. This proves \eqref{eq:markcond} for
every scalar function of $G_A$. For an offset the flag with
weights the negatives of those of $Q_i$ meets
\eqref{eq:oppositeassump} by independence.
\end{proof}

If both coordinate
systems are needed for the same marks, assign each original
coordinate $J_j$ the sum of the flags of its coordinates $D_{rj}$.
Their variances add to $\log M_0$. For the original full
set of coordinates, the sum over all the $D_{rj}$ contains every $S_A$, so the
same proof works with zero conditional entropy.

Append independent
randomizers last and include an auxiliary variable $W_0$ and its
joint readings $(A,W_0)$ in the construction. Put
$N_{W_0}=-Z(S_{W_0}^c)/\sqrt H$ in the given basis, with
complement in the full system of intervals.

\begin{lem}\label{lem:r8_onesided}
With this notation,
\[
 \big|\tr_{(G_A)_{\ge t}}N_{W_0}\big|
       \le\sqrt{\mathsf h(A\mid W_0)/H}.
\]
\end{lem}
\begin{proof}
The signs off $S_A$ contribute zero and
$S_A\cup S_{W_0}\subset S_{(A,W_0)}$. Thus the intersection
of $S_A$ with $S_{W_0}^c$ has length at most
$\mathsf h(A,W_0)-\mathsf h(W_0)$. Apply Cauchy--Schwarz.
\end{proof}

There need not be a matching reverse bound for the length.
For three independent variables uniform on $\{0,1\}$, ordered as $J_1,J_2,U$,
take $W_0=(J_1+U,J_2+U)$ modulo two and $A=J_2$.
Then $\mathsf h(A\mid W_0)=\log 2$ whereas $S_A\subset S_{W_0}$,
since after $J_1$ is known, $W_0$ determines $J_2$. Thus the
construction can miss a full increment at a translation.

\subsection{A comparison at a free evaluation point}
\label{sec:r8_free}
\sectionopening{In this subsection, we show that for a fixed finite family of flags the pairing with the evaluation flag $F_{y'}$ at all but finitely many rational points $y'$ is at most that at a blank site $y$ (Lemma~\ref{lem:r8_generic}), and deduce for the averaged pairing $T$ at such points an inequality of the form \eqref{eq:nearinsert} and a lower bound related to \eqref{eq:farinsert} (Lemma~\ref{lem:r8_freeT}). The choice of the points does not identify these pairings with the estimates at a translate in Section~\ref{sec:entropy}.}

Lemma~\ref{lem:inftest} holds with $F_y$ in place of $F_\infty$
for any blank site $y$, by using evaluation at $y$ for both
modules in the proof. The restricted module has the same
degree law at $y$ as at infinity.

\begin{lem}\label{lem:r8_generic}
Work over $\Q$ and keep all old conditions fixed. For any
blank $y$, any flag $Z$ and all but finitely many
rational $y'$,
\begin{equation}\label{eq:genericnear}
                       [F_{y'},Z]\le [F_y,Z] .
\end{equation}
\end{lem}
\begin{proof}
A matrix of the columns $f_l(T)$ with $\delta_l\le k$
together with a basis of $Z_{\ge t}$ has rank at least its
rank at $y$ outside the zero set of one nonzero minor if
that rank is positive. Only finitely many choices of levels
are needed. Outside the union and the occupied sites, the
ranks of the two individual spaces agree with their ranks
at $y$. The intersections therefore have no larger dimension.
Integrating twice as in \eqref{eq:laysub} proves
\eqref{eq:genericnear}, since the marginal terms are unchanged.
\end{proof}

In particular $y'$ can be taken of the form $y+p^k a$ for
any preassigned prime $p$ and depth $k\ge1$, with $a$ an
integer. This argument works for a finite family of flags fixed
before choosing the point.

Suppose for each blank $y$ of interval $i$ one has centered
marks $G_{j,y},G_{j+1,y}$ and a centered flag $Z_y$ with
$d_2(G_{j,y}+Z_y,G_{j+1,y})\le\delta$, allowing a zero mark
for $j+1$. Choose $y'$ as above and form
\[
               T=\frac1L\sum_y[F_{y'},Z_y] .
\]

\begin{lem}\label{lem:r8_freeT}
One has
$P_i(j)+T\le P_i(j+1)+w\delta$ and
$T\ge \frac1{NL}\sum_{y,z}\tr_{U_z} Z_y$.
\end{lem}
\begin{proof}
Using \eqref{eq:inschoice} and Lemma~\ref{lem:flagcalc} gives
\begin{align*}
 P_i(j)+T
  &\le\frac1L\sum_y [F_y,G_{j,y}+Z_y]
    \le P_i(j+1)+w\delta ,\\
 T&\ge \frac1{NL}\sum_{y,z}\tr_{U_z} Z_y .
\end{align*}
The second inequality follows from the evaluation form of
Lemma~\ref{lem:inftest} stated before Lemma~\ref{lem:r8_generic}.
\end{proof}

For instance a lower bound $-B^{-2}$
for the mean of these traces over the $2BNL$ pairs would be
enough for \eqref{eq:farinsert} with constant two.

That last condition concerns all pairs. The arithmetic condition
\eqref{eq:otherstrips} concerns only certain crossings.
There is no justification for replacing its restricted mean by
the mean over all pairs. Choosing rational points by avoidance
of minors proves the displayed inequalities without identifying
the flags $Z_y$ or the new evaluation pairings with the
estimates at a translate in Section~\ref{sec:entropy}.

\section{Polynomial moments and the sampling hypotheses}
\label{sec:artificial}

\sectionopening{In this section, we show that estimates for fixed polynomial
moments do not imply the sampling hypotheses of
Subsection~\ref{sec:r2_hyps}. Proposition~\ref{prop:perturb} gives a
perturbation of size at most $e^{-p}$ at every prime $p$ for which
all three hypotheses fail. We make no assertion of automorphy
for the perturbed parameters.}

\begin{prop}\label{prop:perturb}
Start with any two unit complex numbers at each prime whose
product $d_p$ lies in a fixed finite group of roots of unity.
There is another such system with the same products and with
each parameter changed by at most $\exp(-p)$. On every cofinite
prime set its traces fail to be algebraic at infinitely many
primes, and all three Hypotheses~\ref{hyp:one}--\ref{hyp:power}
fail. Here $g_{p,r}$ is computed from the new parameters by
\eqref{eq:realproj}.

On $p\ge x$ every fixed polynomial moment of the parameters
and their conjugates changes by $O(e^{-x})$ under \emph{any}
probability weights on those primes.
\end{prop}
\begin{proof}
Choose an infinite set $\mathcal S$ of primes with
$\#\{p\in\mathcal S:p\le x\}\le x^{1/4}$ for $x\ge1$, for
instance by taking its $j$-th member greater than $j^4$.
For a square root $\nu_p$ of $d_p$ the two parameters are
$\nu_p e^{\pm i\theta_p}$. The projected trace is
\[
          2(\Re\nu_p+2\Im\nu_p)\cos\theta_p .
\]
The algebraic multiplier is nonzero by the argument of Lemma~\ref{lem:r2_realproj}.
Thus in every open interval of angles there are choices
giving a rational projected trace, and choices giving a
transcendental one. Choose the former outside $\mathcal S$
and the latter on $\mathcal S$, within the indicated error
in the parameters. Write $g_q$ for the resulting projections.

For $p\in\mathcal S$ every $g_{p,r}$, $r\ge1$, is transcendental.
Indeed $2\cos(r\theta_p)$ is a monic integer polynomial of
degree $r$ in $2\cos\theta_p$, by the power recursion, and the
corresponding multiplier for $\nu_p^r$ is again algebraic
and nonzero. The moment estimate follows by telescoping each
monomial, since all absolute values are one.

It remains to show that the sampling estimates fail.
Fix any finite collection of the rational $g_q$, let $D$
be a common positive denominator, and let $g$ be one of the
irrational projected traces. Put
\[
 b=2^t,\quad m=b^t,\qquad
 B_0=(1,b,\ldots,b^{t-1}),\quad B_1=\varnothing,\quad
 H=\log m,\qquad n=4t^2\ \text{or}\ 8t^2 .
\]
The tuple satisfies \eqref{eq:full}. Indeed $F_{B_0}$ is periodic
of period $b$. For $0\le k<m$ it is constant on
$[kb/m,(k+1)b/m)$, where its coordinates are the successive
coefficients of the base-$b$ expansion of $k$ in decreasing
order of powers, including initial zeros. The mesh $h$ of the
progression in that condition satisfies
$2^{-9n/8}\le h\le 2^{-7n/8}$, in either direction. Each
value occurs at most
\[
       (4^n h/b+2)(b/(mh)+1)=(1+o(1))4^n/m
\]
times, uniformly in the initial point. The bounds on the entries of $B_0$ and the growth conditions on $H,t,n$ follow directly.

For arbitrarily large $t$ there is a set $U$ of $m$ multiples
of $Db$ in $[0,2^{n/2}]$ with
\begin{equation}\label{eq:badmesh}
        N_0(U,g)=m,\qquad N_0(U,g_q)=1
                   \quad\text{for all the chosen rational values}.
\end{equation}
To construct $U$, take reduced approximations $a/h_0$ to $Dg$ with
unbounded denominators and error at most $h_0^{-2}$. Such
approximations follow by putting the $Q+1$ fractional parts
of $jDg$, $0\le j\le Q$, in $Q$ equal intervals, subtracting
and reducing, and letting $Q$ grow. Denominators must become
unbounded by irrationality. The fractional parts of $jDg$
for $0\le j<h_0$ are within circular distance $1/h_0$ of a
permutation of the regular grid of mesh $1/h_0$. Take
$t=\lfloor\sqrt{\log_2(h_0/32)}\rfloor$, so that
$32m\le h_0<32m\,2^{2t+1}$. Each interval
\[
              [k/m,(k+1/4)/m],\qquad 0\le k<m ,
\]
contains such a fractional part, by approximating its midpoint.
Select one $j$ for each $k$ and take the corresponding $Dbj$
as $U$. The upper bound on $h_0$ ensures $Dbh_0\le 2^{n/2}$
for large $t$ with $D$ fixed.

For $u=Dbj$ the coordinates of $R_{B_0}(ug)$ are the residues of
$\lfloor b^l jDg+1/2\rfloor$ for $1\le l\le t$.
Writing the fractional part as $(k+\epsilon)/m$,
$0\le\epsilon\le1/4$, the last residue gives $k\bmod b$.
For $l=t-a$ with $a\ge1$ the carry in rounding is one
exactly when $k\bmod b^a\ge b^a/2$, since $b$ is even.
After subtracting this known carry one obtains the next coefficient
of $k$ in base $b$. Thus the $m$ vectors $R_{B_0}(ug)$ are distinct. At the rational
values all residues vanish, proving \eqref{eq:badmesh}.

Fix a cofinite prime set. For Hypothesis~\ref{hyp:one} take
$A=6$, $n=4t^2$, $s=1$, $L=1$ and $T=\{p\}$ for an arbitrarily
large $p\in\mathcal S$ in the set. Use $g=g_p$ and include all
the rational values at $q\le p$. The exceptions number at
most $\sqrt p$ and \eqref{eq:sep} holds for every positive
tolerance. Thus $\log p$ would be bounded by $e^C$ independently
of $p$, a contradiction.

In Hypothesis~\ref{hyp:power} fix any
such $p$ and any $r\ge1$, take $g=g_{p,r}$ and include the
rational values for $q\le p^{2r}$. There are at most $p^{r/2}$
exceptions by the count for $\mathcal S$. This proves the
contradiction for the power traces as well.

Finally take $A=6$, $M=L=s=1$, $X=\log p$,
$T=\{p\}$ and $n=8t^2$, $n_0=4t^2$ for Hypothesis~\ref{hyp:flag}. Given the proposed $C$, include all rational values for
$q\le\exp(CX)$ and take $g=g_p$. Choose each $a_l$ by rounding
$2^{n_0+lt-t}$ to the nearest multiple of $Db$. The error
is at most $Db\le2^{n_0/2}$ for large $t$. Thus every rational
value under consideration has $N_0(U_*,g_q)=1$ and the number of
possible exceptions up to $e^Y$ is at most $e^{Y/4}$. In
the two conditions for $(p,0)$ only $q<p$ can cause exceptions
since $B_1=\varnothing$. Their number is at most
$\sqrt p$. We have $4t^2\le6H$ and $8t^2\le e^{2X}H$ for
the chosen large $p$. The asserted bound would give
$\log p\le2^C$, again impossible. All finite collections,
denominators and target primes here are fixed before taking
their respective sequences $t\to\infty$.
\end{proof}

\section{A determinant criterion for the translated lower bound}
\label{sec:dettransfer}

\sectionopening{In this section, we give sufficient conditions for
\eqref{eq:farinsert} in Section~\ref{sec:entropy}. Lemmas~\ref{lem:detmeet}
and~\ref{lem:r9_integral} reduce the inequality to simultaneous
congruences and height bounds, and Lemma~\ref{lem:scalarcal} estimates
the sums over primes. Proposition~\ref{prop:freecong} solves the
congruences when we can choose the flag freely. We then study the
requirement that the same flag serve in \eqref{eq:nearinsert}
and \eqref{eq:farinsert} (Lemmas~\ref{lem:r9_opt}--\ref{lem:r9_cond}).
The simultaneous estimates for this choice remain hypotheses.}

\subsection{A rank inequality with height bounds}\label{sec:r9_rank}
\sectionopening{In this subsection, we compare the absolute value of an integral
determinant with its divisibility by powers of $q\in\mathcal T$.
Lemma~\ref{lem:detmeet} gives the inequality we integrate in
Subsection~\ref{sec:r9_integral}. The height $h(U)$ also occurs in
Section~\ref{sec:residue}.}

In $\Q^d$ use $c(U)=1-r(U)$ for the normalized codimension of
a subspace. Define $h(U)$ to be the logarithm of the Euclidean
volume of a fundamental parallelepiped of $U\cap\Z^d$ in $U$,
and set $h(0)=0$. We recall two elementary facts. The lattice
has a basis extendible to a basis of $\Z^d$. For a nonzero
$U$, clear denominators of a nonzero vector in it and divide
by the gcd of the entries. The Euclidean algorithm gives an element of
$\GL_d(\Z)$ taking this primitive vector to the first unit vector. Split off that coordinate and induct on $d$.
Also $h(U)\ge0$, since a full column matrix of a lattice
basis has an integral nonzero maximal minor, and the squared
volume is the sum of the squares of these minors by expansion
of the Gram determinant.

Let $F$ be a flag with weights $x_i\in[-w,0]$ split by
integral columns $v_1,\ldots,v_d$ independent over $\Q$.
Fix $\Xi>0$ and a finite set $\mathcal T$ of primes. For each
$q\in\mathcal T$ take a weight $\gamma_q\ge0$, a nonnegative
integer $a_q$ and a rational subspace $N_q$. Assume
\begin{equation}\label{eq:detmeet}
       v_i\in (N_q\cap\Z^d)+q^{a_q}\Z^d
                   \qquad(1\le i\le d,\ q\in\mathcal T).
\end{equation}
A weaker condition will be given below. Write $\|\cdot\|_2$
for ordinary Euclidean length. For each rational subspace $U$
set
\[
 \mathcal C(U)=
 \frac{h(U)+\sum_i(\log\|v_i\|_2+\Xi x_i)_+}{d\Xi}
   +\sum_{q\in\mathcal T}\left(\gamma_q-
                  \frac{a_q\log q}{\Xi}\right)_+.
\]

\begin{lem}\label{lem:detmeet}
With these data,
\begin{equation}\label{eq:detbound}
 \sum_{q\in\mathcal T}\gamma_q\,c(N_q+U)
             \le \tr_U F-\bar F+\mathcal C(U).
\end{equation}
\end{lem}
\begin{proof}
Begin with a lattice basis of $U\cap\Z^d$. Complete it to a
rational basis by inserting $v_i$ in decreasing order of $x_i$,
skipping those already in the span. Write $I$ for the inserted
indices. Their weights are exactly the successive increments
in the quotient by $U$, with multiplicity. Thus
\[
               -\sum_{i\in I}x_i=d(\tr_U F-\bar F).
\]
Let $D$ be the determinant of the resulting integral matrix.
It is nonzero, and successive orthogonal projections give
\[
 \log|D|\le h(U)+\sum_{i\in I}\log\|v_i\|_2
      \le d\Xi(\tr_U F-\bar F)+h(U)
                    +\sum_i(\log\|v_i\|_2+\Xi x_i)_+.
\]
On the other hand every column is in
$((U+N_q)\cap\Z^d)+q^{a_q}\Z^d$. In an integral basis adapted
to $U+N_q$, the last $d c(U+N_q)$ entries of each column
are divisible by $q^{a_q}$. This basis change has determinant $\pm1$. Hence
$\log|D|\ge d\sum_q a_q\log q\ c(U+N_q)$. Divide by $d\Xi$
and use $0\le c(U+N_q)\le1$ and
\[
 \gamma_q\le \frac{a_q\log q}{\Xi}
          +\left(\gamma_q-\frac{a_q\log q}{\Xi}\right)_+ .
\]
\end{proof}

For example, in the polynomial calculation take rational
constraints, clear denominators in the basis polynomials $f_i$
once, and use $v_i=f_i(u)$ at a positive integer $u>1$ outside
the constrained sites. For $F=F_u$ take $\Xi=N\log u$.
The sum of the positive parts in the numerator of $\mathcal C$
is at most the sum over $i$ of the logarithms of the sums of the
Euclidean lengths of the coefficient vectors of $f_i$, since
$x_i=-\delta_i/N$. For an integral site $z$ with
$u\equiv z\bmod q^{a_q}$ one may take $N_q=U_z$. With a
condition of multiplicity $k$, meaning that the first $k$
coefficients of $f(z+T)$ lie in $U_z$, congruence of the
arguments modulo $q^a$ yields \eqref{eq:detmeet} at depth
$ka$ by the binomial formula. This example gives only the local
implication. Making $u$ large without increasing the
depths can make the last term of $\mathcal C$ large.

Partial failures of \eqref{eq:detmeet} are allowed
as follows. For each prime let $I_q$ be the set of
indices for which the condition fails. In the preceding
determinant, each product in the expansion uses the last
$d c(U+N_q)$ coordinates in distinct columns. At most $|I_q|$
of these columns can be exceptional, giving divisibility by
$q^{a_q(d c(U+N_q)-|I_q|)_+}$. Thus \eqref{eq:detbound}
still holds on adding
\[
       \sum_q \frac{|I_q|}d
                \min\left(\gamma_q,\frac{a_q\log q}{\Xi}\right)
\]
to $\mathcal C(U)$. Indeed one may replace $a_q\log q/\Xi$
by $\min(\gamma_q,a_q\log q/\Xi)$ in the lower bound for
$\log|D|/(d\Xi)$.

\subsection{Integration over the levels of a flag}\label{sec:r9_integral}
\sectionopening{In this subsection, we integrate \eqref{eq:detbound} over the levels
of $Z$ (Lemma~\ref{lem:r9_integral}) and deduce \eqref{eq:farinsert}
under \eqref{eq:detcal}--\eqref{eq:detsilent}. We use the integral
inequality again in Proposition~\ref{prop:freecong}.}

\begin{lem}\label{lem:r9_integral}
With the notation of Lemma~\ref{lem:detmeet}, let $Z$ be a centered flag
such that
its levels are rational subspaces. Its weights may be real. Suppose its fourth moment is at most four. Let $Z_b$
have the weights truncated to $[-b,b]$, for $b>0$. Write
$\Gamma=\sum_q\gamma_q$ and let $C_*$ be the average of
$\mathcal C(Z_{\ge t})$ over $-b<t<b$, with the correction
above if needed. Then
\begin{align}
 [F,Z]\ \ge\ &
  \sum_q\gamma_q\tr_{N_q}Z
       +b\left(\bar F+\sum_q\gamma_q c(N_q)\right)
             \notag\\
 &\hspace{7mm}{}-2b C_*-\frac{4(w+2\Gamma)}{b^3}.
                                         \label{eq:detintegrated}
\end{align}
\end{lem}
\begin{proof}
In a splitting basis for $Z$ and $N_q$ (the latter
viewed as a two-level flag) one has
\[
 \int_{-b}^b c(N_q+Z_{\ge t})\,dt
                  =b c(N_q)-\bar Z_b+\tr_{N_q} Z_b .
\]
In a splitting basis for $F,Z$ one has
\[
 \int_{-b}^b(\tr_{Z_{\ge t}}F-\bar F)\,dt=[F,Z_b]-b\bar F.
\]
Integrate \eqref{eq:detbound} and use that the mean absolute
change of weight on truncating is at most $4/b^3$, since
$(|x|-b)_+\le |x|^4/b^3$. The pairing
with $F$ changes by at most $4w/b^3$ and each of the two terms
in $Z_b$ on the prime side by at most $4/b^3$. This proves
\eqref{eq:detintegrated}.
\end{proof}

In particular \eqref{eq:farinsert} follows for $T_i(y,U)=[F,Z]$
with $w=2B+2$, $b=B^2$ under the following conditions,
\begin{align}
 \Gamma&\le 5B,\qquad C_*\le B^{-4},
       \qquad \sum_q\gamma_q c(N_q)\ge-\bar F-B^{-4},
                                                  \label{eq:detcal}\\
 \sum_{q\in E}\gamma_q&\le B^{-1},\qquad
       \tr_{N_q}Z\ge-2B^{-4}\quad(q\in\mathcal T\setminus E).
                                                  \label{eq:detsilent}
\end{align}
Assume also $\|Z\|\le1$. The trace at every omitted prime
is bounded in absolute value by one by Cauchy--Schwarz. Thus
the right side of \eqref{eq:detintegrated} is at least
\[
       -B^{-1}-10B^{-3}-3B^{-2}-4(12B+2)B^{-6}
                  \ge -2/B .
\]
All bounds may be used after averaging over finitely many
realizations with common $w,\gamma_q$ and $b$. For example the
last inequality of \eqref{eq:detsilent} is needed only after
summing with the weights over the nonexceptional primes, and
the estimate for $-\bar F$ need only hold on average. It is
important that $T_i(y,U)$ be the same average as in
\eqref{eq:nearinsert}. The construction in
\S\ref{sec:polyvar} for one family of random variables proves
the trace bound for a subspace associated with $A$ when $\sqrt{\mathsf h(A\mid W_0)/H}\le2B^{-4}$.
It does not prove the simultaneous congruences or the near
comparison with these same flags.

\subsection{Sums of the prime weights}\label{sec:r9_primes}
\sectionopening{In this subsection, we prove the estimates for $\Gamma$ and $\bar F$
in \eqref{eq:detcal} under \eqref{eq:detprofile} in the three ranges of
Theorem~\ref{th:transferest} (Lemma~\ref{lem:scalarcal}). We also compute
the codimensions for the signs of Proposition~\ref{prop:r8_signs}.}

For a translation at interval $i$ write $\mathcal I$ for the other
occupied intervals, including only indices carrying a tuple.
Put
\[
 u_l=y+\xi_i-\xi_l,\quad
 \mathcal T_l=\{q\in\mathcal P:|\log q-u_l|<\ell\},
 \qquad
 \gamma_q=h_l\frac{\log q}{q}\quad(q\in\mathcal T_l).
\]
The sets are disjoint by the spacing. Let $\mathcal T$ be
their union. For $q\in\mathcal T$ the lower bound
$\log q\ge y-2\log q_0$ holds by boundedness of the system,
so \eqref{eq:othercost} gives the first part of
\eqref{eq:detsilent}. Write $\tau_l(q)=(1-|\log q-u_l|/\ell)_+$.

\begin{lem}\label{lem:scalarcal}
Suppose that $0\le\rho_l\le1$, possibly varying with the
term of the sampling sequence, and
\begin{equation}\label{eq:detprofile}
 -\bar F=\sum_{l\in\mathcal I}m_l\rho_l+o(1),\qquad
 c(N_q)=\tau_l(q)\rho_l+o(1)\quad(q\in\mathcal T_l).
\end{equation}
The same hypotheses on means under an auxiliary probability
average suffice. Then $\Gamma\le5B$ and
$|\bar F+\sum_q\gamma_q c(N_q)|\le B^{-4}$ for sufficiently
large terms, in the following ranges used in
Theorem~\ref{th:transferest}.
\begin{enumerate}
\item For the one-step system take $y\ge24\log q_0$ with
$q_0=\exp(2B^8s)$, increasing the constant $24$ if necessary.
\item For the several-step system take $y\ge X/8$, with $X$
sufficiently large at fixed $M,B_*$.
\item For the fixed prime system take $r\ge r_0$ with $r_0$
large enough in terms of the fixed interval parameters and
the prime set, independently of the sequence.
\end{enumerate}
In the averaged case the second conclusion is the corresponding
bound on the absolute value of the mean.
\end{lem}

\begin{proof}
For $\theta(x)=\sum_{q\le x}\log q$ over all primes use
Trudgian \cite[Thm.~1, p.~3]{Trudgian}, which bounds
$|\theta(x)-x|/x$ by a constant times $v^{1/2}e^{-v}$
for $x\ge149$ with $v=\sqrt{\log x/6.455}$. Consequently
for $u-1\le a\le b\le u+1$ and any fixed $A>0$,
\[
 \sum_{a<\log q\le b}\frac{\log q}{q}
       = b-a+O_A(u^{-A}).
\]
Indeed partial summation gives endpoint terms $\theta(x)/x$
and the integral of $\theta(x)/x^2$ between the two endpoints,
so the relative error is integrated over a log interval of
length at most two. Changing endpoint conventions contributes $O(ue^{-u})$.
For large $u$ the fixed omitted primes are absent. Integrating
the indicator of the interval of radius $t\ell$ in $0<t<1$ then gives
\[
 \sum_{q\in\mathcal T_l}\frac{\log q}{q}=2\ell+O_A(u_l^{-A}),
 \qquad
 \sum_{q\in\mathcal T_l}\frac{\log q}{q}\tau_l(q)
                   =\ell+O_A(u_l^{-A}).
\]
Thus $\Gamma\le4B$ up to an error of order
$(2B/\ell)(\min_l u_l)^{-A}$ since $\sum h_l\le2B/\ell$.
Up to the same error, the weighted sum of the main terms in
\eqref{eq:detprofile} is $\sum_l m_l\rho_l$. The conclusion
is immediate if $\mathcal I$ is empty.

For the first system $\ell=B^{-8}$ and
$u_l\ge y-\log q_0\gg B^8$, so $A=4$ suffices for large
$B$. For the second,
\[
 \ell^{-1}=B^{16}/s\le B_*^{16}X^{17M},\qquad
 B\le B_*X^M,\qquad u_l\ge X/8-1.
\]
Use $A=27M+1$. For the third the number of intervals, all
heights, $B$ and $\ell$ are fixed before $r$, so the error
is as small as desired with the stated choice of $r_0$.
In particular the prime sum errors can all be taken below
$\tfrac12 B^{-4}$. Only now take the sampling limit with
the interval system and translate fixed. This absorbs the
$o(1)$ terms, uniformly for the finitely many primes in each
translation.
\end{proof}

We give sufficient conditions for \eqref{eq:detprofile}. Suppose at the old sites of interval
$l$ the codimensions are $\rho_l+o(1)$ uniformly. Then
\eqref{eq:polymean} gives the first relation when $F$ is an
evaluation flag as above. Suppose also that after translation
the positions are uniform in the interval of length
$\ell$ starting at $y+\xi_i$, and at $q$ one uses the old
condition when subtracting $\log q$ places the position inside
the $l$-th interval, and the full space otherwise. The
fraction with the former condition is exactly $\tau_l(q)$ by
intersection of two intervals. This proves the second assertion
on average if this rule is realized with the same old
codimension estimate. Uniform finite grids with size tending
to infinity have the same conclusion by counting the two
endpoints. The rule specifies a desired distribution of ranks,
without asserting its compatibility with \eqref{eq:detmeet}.

For the signs in \S\ref{sec:polyvar} one can obtain the
old codimension estimate by subdividing the pieces before
assigning signs. We include the case when the ratio of
entropies tends to zero. For a fixed site let $X=\sum_i b_i e_i$
be its normalized weight, with independent uniform signs $e_i$,
$\sum b_i^2=v\le1$ and $\max_i|b_i|\le\beta$. In the construction
one can make $\beta$ as small as desired at all sites by a
common subdivision. For a function $f$ with bounded third
derivative, replace the signs one at a time by independent
standard normal variables. Taylor's formula at the sum of the
other terms gives
\[
 |\mathbb E f(X)-\mathbb E f(\sqrt v\,G)|
          \ll \|f'''\|_\infty\sum_i|b_i|^3
          \le \|f'''\|_\infty O(\beta)
\]
for $G$ standard normal. The constant and first two nonconstant
terms cancel because the zeroth, first and second moments agree.
The third absolute moments are finite by integration against
the normal density. Orthogonal invariance of the joint density,
which depends only on the sum of squares, gives the law of
the final weighted sum. The case $v=0$ is immediate.

At any of the fixed nonzero midpoints $t$ in
\S\ref{sec:entropy}, sandwich the indicator of $(-\infty,t)$
between smooth transitions across $[t-\epsilon,t]$ and
$[t,t+\epsilon]$, where $0<\epsilon<|t|/2$. For instance
integrate a constant multiple of $s^4(1-s)^4$ on $[0,1]$
to obtain an increasing transition of height one and rescale
its complement. The third derivatives are $O(\epsilon^{-3})$.
The normal densities of variance $0<v\le1$ are bounded
uniformly in this neighborhood, since
$v^{-1/2}\exp(-t^2/(8v))$ is bounded there as a function of
$v$. The point mass for $v=0$ misses the interval. Taking
$\epsilon=\beta^{1/4}$ for small $\beta$ proves convergence
of the codimension to $\Pr(\sqrt v\,G<t)$ uniformly in $v$.
This last probability is continuous on $[0,1]$ including zero.
For an old mark from the tuple $B_{k_l}$,
Lemma~\ref{lem:translateentropy} gives $v=H_{k_l}/H+o(1)$.
Thus $\rho_l=\Pr(\sqrt{H_{k_l}/H}\,G<t_l)$ works with the
actual threshold $t_l$ even when the ratios have no limit.
This calculation uses no comparison of the angular distribution
of the parameters at primes with a continuous measure.

\subsection{A lattice flag satisfying the congruences}\label{sec:r9_lattice}
\sectionopening{In this subsection, we use successive minima to solve \eqref{eq:detmeet}
with $\mathcal C(U)=o(1)$ for any fixed finite family of subspaces
(Proposition~\ref{prop:freecong}). Here we choose $F$ independently of
\eqref{eq:nearinsert}. Subsection~\ref{sec:r9_opt} gives another proof of
the lower bound for a freely chosen flag.}

\begin{prop}\label{prop:freecong}
Fix $d,\mathcal T,\gamma_q,N_q$ as above. For arbitrarily
large $\Xi$ there is a rational-subspace flag $F_\Xi$ satisfying
\eqref{eq:detmeet}, with weights in $[-\Gamma-o(1),0]$, such that
\[
 \bar F_\Xi=-\sum_q\gamma_q c(N_q)+o(1),\qquad
                     \mathcal C(U)=o(1)
\]
simultaneously for any fixed finite family of rational subspaces
$U$. For any fixed centered rational-subspace flag $Z$,
\begin{equation}\label{eq:freecong}
         \liminf_{\Xi\to\infty}[F_\Xi,Z]
                         \ge\sum_q\gamma_q\tr_{N_q}Z .
\end{equation}
\end{prop}
\begin{proof}
Set $a_q=\lceil\Xi\gamma_q/\log q\rceil$ and
$P=\prod_q q^{a_q}$. Consider the full integral lattice
\[
 \Lambda=\bigcap_{q\in\mathcal T}
                   \big((N_q\cap\Z^d)+q^{a_q}\Z^d\big).
\]
Its index is $I=\prod_q q^{a_q d c(N_q)}$. Indeed in a
basis adapted to each $N_q$ its local index is the indicated
prime power, and the Chinese remainder theorem makes the
different prime conditions independent.

Choose successively a shortest vector of $\Lambda$ outside
the real span of the preceding choices. Write these vectors
as $v_i$ and their Euclidean lengths as $\lambda_i$. The
lengths are nondecreasing, at least one and at most $P$
since $\Lambda$ contains $P\Z^d$. We claim
\[
                         I\le\prod_i\lambda_i\le d^{d/2} I .
\]
The first inequality is the determinant bound on the lattice
spanned by the $v_i$. For the other, in an orthonormal basis
adapted to the successive real spans consider the open ellipsoid
with semiaxes $\lambda_i$. It contains no nonzero lattice
vector. Indeed if the last nonzero coordinate is $j$, membership
in the ellipsoid gives length strictly smaller than $\lambda_j$.
Therefore the translates by $\Lambda$ of the ellipsoid with
semiaxes $\lambda_i/2$ have disjoint interiors. Its volume is
at most $I$, by cutting it up in a fundamental parallelepiped
and its translates. It contains the open box of side lengths
$\lambda_i/\sqrt d$, proving the claim.

Take $x_i=-\log\lambda_i/\Xi$. Then the two asserted
asymptotics follow since $\log P=\Xi\Gamma+O(1)$ and
$\log I=d\Xi\sum_q\gamma_q c(N_q)+O(1)$ for fixed data.
Use \eqref{eq:detintegrated} with $w=\Gamma+1$ for large
$\Xi$ and any fixed $b$ containing the spectrum of $Z$ in
$[-b,b]$. In its proof no truncation error occurs in this
case, so no fourth moment assumption is needed. The term
$\mathcal C(U)$ tends to zero uniformly on the finitely many levels of $Z$,
giving \eqref{eq:freecong}.
\end{proof}

\subsection{Maximizing a weighted sum of traces minus the squared norm}\label{sec:r9_opt}
\sectionopening{In this subsection, we prove that the maximum defining $V(g)$ is
attained at a unique centered flag and compute the change on adding
a weighted mean of traces (Lemma~\ref{lem:r9_opt}). We use
\eqref{eq:optflag} in Subsection~\ref{sec:r9_mean} and
Section~\ref{sec:residue}.}

For a finite collection $N_i$ with nonnegative weights
$\gamma_i$ of sum $\Gamma$, write
\[
       g(Z)=\sum_i\gamma_i\tr_{N_i}Z,\qquad
       V(g)=\max_{\bar Z=0}\{2g(Z)-\|Z\|^2\}.
\]
Here all flags are on a fixed vector space over an arbitrary field.

\begin{lem}\label{lem:r9_opt}
There is a unique centered maximizer $F$. For every centered $Z$,
\[
 [F,Z]\ge g(Z),\qquad g(F)=V(g)=\|F\|^2,\qquad
 2g(Z)-\|Z\|^2\le V(g)-d_2(Z,F)^2 .
\]
We have $\sqrt{V(g)}\le\Gamma/2$. Subtracting
$\sum_i\gamma_i c(N_i)$ from the weights of $F$ places them in
$[-\Gamma,0]$. If $h$ is a probability average of subspace traces,
then \eqref{eq:optadd} holds for $g'=g+mh$ and $m\ge0$.
\end{lem}
\begin{proof} There are only finitely many possible
tuples of ranks of a complete flag and its intersections with
the $N_i$. For each attainable tuple the decreasing weights
of the flag vary in a closed cone, and $g$ is linear in the
weights. On this cone the centered objective tends to
$-\infty$ as the norm tends to infinity. Every flag can be
refined to a complete flag with repeated weights.

For two flags and any subspace $N$ one has
$\tr_N Z=[Z,\mathbf1_N]$, where $\mathbf1_N$ gives weight
one on $N$ and zero on the quotient. By
Lemma~\ref{lem:flagcalc} this functional is superadditive.
Thus if $F$ is a maximizer, the variation $F+tZ$ for
$t>0$, $\bar Z=0$, gives
\[
 0\ge 2t(g(Z)-[F,Z])-t^2\|Z\|^2.
\]
Let $t$ decrease to zero, and optimize separately along the
ray through $F$. This proves
\begin{equation}\label{eq:optflag}
 [F,Z]\ge g(Z)\quad(\bar Z=0),\qquad
          g(F)=V(g)=\|F\|^2 .
\end{equation}
Consequently $2g(Z)-\|Z\|^2\le V(g)-d_2(Z,F)^2$ for centered
$Z$, proving uniqueness. Also $\sqrt{V(g)}\le\Gamma/2$
since the centered indicator of $N_i$ has squared norm
$r(N_i)c(N_i)\le1/4$. Shifting $F$ by
$-\sum_i\gamma_i c(N_i)$ gives the mean in
Proposition~\ref{prop:freecong} and preserves the lower bound
for centered flags.

In a basis adapted to $F$ with decreasing weights, the linear
form $g$ on that cone has coefficients $a_j/d$ with
$0\le a_j\le\Gamma$, since each intersection dimension jumps
by zero or one. Write $\bar a=d^{-1}\sum_j a_j=\sum_i\gamma_i
r(N_i)$. Variation of the constant value on each maximal
block of equal weights, followed by subtraction of the mean,
is permitted in either direction for small changes. It gives
the common weight on that block as the block average of
$a_j-\bar a$. Subtracting $\Gamma-\bar a$ proves the claim.

If $g$ is changed to $g'=g+m h$ where $h$ is a probability
average of subspace traces, then
\begin{equation}\label{eq:optadd}
      0\le V(g')-V(g)-2m h(F)\le m^2/4\qquad (m\ge0).
\end{equation}
Evaluation at $F$ gives the left inequality. For a centered competitor
$Z$, apply the strong upper bound just proved and
$|h(Z)-h(F)|\le d_2(Z,F)/2$ by
Lemma~\ref{lem:flagcalc} with centered indicator flags.
Maximizing $m d_2-d_2^2$ proves the right inequality.
\end{proof}

Thus with $g$ the sum of the site traces with weights $1/N$
in \S\ref{sec:polyvar}, we obtain another choice of variance $V(g)$.
Inequality \eqref{eq:optflag} gives \eqref{eq:inftest} for
its own optimizer. Formula \eqref{eq:optadd} gives the
insertion estimate with that same optimizer in every summand
of $Y$ in \eqref{eq:inschoice}. Indeed $h$ averages the
traces at the inserted sites, $\bar F=0$ and its weights
have absolute value at most $2B$. The earlier truncation bound
therefore applies. This construction applies to finite
probability weights directly, without a common denominator.
We do not identify its optimizer with the polynomial
evaluation flag or the lattice flag.

\subsection{A mean-square comparison of the maximizing flags}\label{sec:r9_mean}
\sectionopening{In this subsection, we bound the mean square distance between the
original and translated maximizers by $D$ (Lemma~\ref{lem:r9_mean}).
This gives sufficient conditions for \eqref{eq:nearinsert} and
\eqref{eq:farinsert}. We examine $D$ in Subsection~\ref{sec:r9_cond}.}

Let $g$ be the weighted sum of traces before an insertion and
$F$ its centered maximizer. For an auxiliary random choice $v$ let
$g_v$ be the corresponding sum for the translated conditions, with
centered maximizer $F_v$. Finite averages suffice. Define
\[
 D=\mathbb E_v V(g_v)-V(g)-2(\mathbb E_v g_v(F)-g(F)).
\]
\begin{lem}\label{lem:r9_mean}
With this notation,
\begin{equation}\label{eq:excessvar}
                 0\le\mathbb E_v d_2(F,F_v)^2\le D .
\end{equation}
For centered translated flags $Z_v$ of norm at most one,
\begin{equation}\label{eq:onevariance}
       \mathbb E_v [F,Z_v]\ge
                        \mathbb E_v g_v(Z_v)-\sqrt D
\end{equation}
\end{lem}
\begin{proof}
Lemma~\ref{lem:r9_opt} gives
$d_2(F,F_v)^2\le V(g_v)-2g_v(F)+\|F\|^2$.
Average and use \eqref{eq:optflag} to obtain \eqref{eq:excessvar}.
By Lemma~\ref{lem:flagcalc} and \eqref{eq:optflag},
\[
 [F,Z_v]\ge [F_v,Z_v]-d_2(F,F_v)\ge g_v(Z_v)-d_2(F,F_v).
\]
Average again and apply Cauchy--Schwarz.
\end{proof}

If the marginal old conditions in $g_v$ have
the distribution used for $g$ with the same weights, the
correction $\mathbb E_v g_v(F)-g(F)$ vanishes by linearity.

To apply this, let $v$ also specify the old evaluation site
with the prescribed marginal distribution on interval $i$.
Suppose the centered marks there satisfy
$d_2(G_{j,v}+Z_v,G_{j+1,v})\le\delta$. By
Lemma~\ref{lem:flagcalc} and $\|F\|\le B$,
\[
            P_i(j)+\mathbb E_v[F,Z_v]\le P_i(j+1)+B\delta .
\]
Here $P_i$ is defined using the maximizer of Lemma~\ref{lem:r9_opt}. Thus
$D\le B^{-2}$ and $\mathbb E_v g_v(Z_v)\ge-2/B$ suffice
for the two insertion comparisons, using
$T_i(y,U)=\mathbb E_v[F,Z_v]$ and enlarging $C_0$ to at
least three. The second estimate follows from
\eqref{eq:detsilent} on average with $\Gamma\le5B$ for the
weighted sums of traces at primes. This reduction needs the bound for $D$ for
the same translation and the same choice of marks. It does
not follow from the distribution of individual ranks.
Nor does \eqref{eq:freecong} by itself identify the flag
needed for the near comparison. These are separate issues
from choosing subspaces with the prescribed marginal distribution of ranks.

\subsection{The contribution of conditionally independent subspaces}\label{sec:r9_cond}
\sectionopening{In this subsection, we bound the part of $D$ in
Subsection~\ref{sec:r9_mean} due to independent choices at the primes
by $\sum_q\gamma_q^2$ (Lemma~\ref{lem:r9_cond}). A four-dimensional
example shows why the rank and trace estimates alone do not control
the remaining term.}

Retain $Z_v$ and any other required fixed data in a
conditioning variable $s$. Given $s$, draw the subspaces $N_q$
independently with the same conditional marginal laws as before.
Write $f$ for the resulting random sum of traces and put
$f_s=\mathbb E(f\mid s)$. For any such random sum $u$ let
\[
 {\cal D}(u)=\mathbb E V(u)-V(g)-2(\mathbb E u(F)-g(F)).
\]
\begin{lem}\label{lem:r9_cond}
Under the preceding conditional independence assumption,
\begin{equation}\label{eq:condscore}
 {\cal D}(f_s)\le{\cal D}(f)
        \le{\cal D}(f_s)+\sum_q\gamma_q^2 .
\end{equation}
\end{lem}
\begin{proof}
Evaluating at the conditional maximizer gives the first inequality.
For the second take successive conditional expectations of $f$
given $s$ and the first $j$ subspaces in a fixed ordering. If the
current expectation is $u$, with maximizer $F_u$, its change $h$
on conditioning also on $N_q$ is $\gamma_q$ times the difference between
its subspace trace and the conditional average of that trace.
On centered flags its Lipschitz constant is at most $\gamma_q$,
since centered indicator flags have norms at most $1/2$.
The proof of \eqref{eq:optadd} now gives
\[
 V(u+h)\le V(u)+2h(F_u)+\gamma_q^2 .
\]
The conditional expectation of the middle term is zero.
Sum the inequalities and use $\mathbb E f=\mathbb E f_s$.
This proves \eqref{eq:condscore}.
\end{proof}

The expectations of the traces against $Z_v$ are unchanged.
The new subspaces need
not satisfy any additional geometric requirement involving
several primes jointly.

In the systems of Lemma~\ref{lem:scalarcal} the last sum
is at most $5B\,\max_q\gamma_q$. Since
$\log q\ge y-2\log q_0$ and $h_l\le q_0$, we have
$\max_q\gamma_q\le4q_0^{5/2}e^{-3y/4}$ by
$\log q\le4 q^{1/4}$. In particular the independent
contribution is $o(B^{-2})$ for growing $B$ and
$y\ge24\log q_0$, and can be made as small as desired for
fixed $B,q_0$ by increasing $y$.

The conditional contribution in \eqref{eq:condscore} cannot
be bounded from the marginal ranks and small traces alone.
For example, in a four-dimensional space take
$A=\langle e_1,e_2\rangle$, $C=\langle e_1,e_3\rangle$,
and $U_A,U_C$ their centered indicator flags. They have
squared norms $1/4$ and pairing zero. Choose $s=A,C$ with
equal probabilities, and write $s'$ for the other choice.
Independently given $s$, take $N_q=s$ with probability
$\tau_q\in[0,1]$, and the whole space otherwise. Put
$Z_s=-2U_{s'}$ in the coordinate basis. All the traces
$\tr_{N_q}Z_s$ vanish. Also a local mark $-Z_s$ followed
by a zero mark gives zero distance in the comparison at the original site.

Let $M=\sum_q\gamma_q\tau_q$ and take the mean
$g=\mathbb E f_s$. Its maximizer is
$F=M(U_A+U_C)/2$ and that of $f_s$ is $M U_s$. Indeed for
a sum of centered indicator flags in a common basis the
pairing with their weighted sum dominates the corresponding
sum of traces on centered flags by superadditivity, with equality
at the weighted sum itself. This characterizes
the maximizer by completing the square. Thus
\[
          [F,Z_s]=-M/4,\qquad {\cal D}(f_s)=M^2/8 .
\]
Here $\tau_q$ can even be the triangular overlaps of
Lemma~\ref{lem:scalarcal}. An arithmetic comparison must therefore
also account for the joint distribution of the prime conditions
and the translated flags.

\section{An obstruction to exact finite flag symmetry}
\label{sec:bitobstruction}

\sectionopening{In this section, we show that in characteristic zero
the flags corresponding to three coordinates coincide under the
symmetries of Proposition~\ref{prop:fano}. Lemma~\ref{lem:r9_basis}
explains when the common basis is automatic. Proposition~\ref{prop:approxgate}
bounds the distances when the symmetries hold approximately.
Section~\ref{sec:crossfinite} considers a related question.}

The construction by signs in Section~\ref{sec:polyvar} uses an
ordering of the coordinates. One might try to realize every change
of coordinates over $\mathbf F_2$ by a linear map preserving the
filtration for each group of equally weighted coordinates.
The obstruction already occurs for three coordinates.

\begin{prop}\label{prop:fano}
Let $W$ be a nonzero finite-dimensional space over a field
of characteristic zero. In a fixed basis give it three tuples
of real weights, with flag $Q(x)$ obtained by the linear
combination of the tuples with coefficients $x\in\R^3$.
Suppose there is a representation $\rho$ of
$G=\GL_3(\mathbf F_2)$ on $W$ with the following properties.
\begin{enumerate}
\item The flags for $x=\pm(1,1,1)$ are preserved by all of $G$.
\item The flags for $x=\pm e_i$ are carried by coordinate
permutations to the corresponding permuted flags.
\item The subgroup acting by $\GL_2(\mathbf F_2)$ on the two
coordinates other than $i$, with no mixing into or from $i$,
preserves both flags for $x=\pm e_i$.
\end{enumerate}
Then the three tuples are equal entry by entry. In particular
one cannot have $[Q(e_i),Q(e_j)]=\mathbf1_{i=j}$.
\end{prop}
\begin{proof}
Let $D_i$ denote the diagonal operator with the $i$-th tuple
as diagonal. To interpret real weights over an arbitrary
characteristic-zero field $k$ we work in
$\operatorname{End}_k(W)\otimes_{\Q}\R$, with a scalar
weight multiplying the corresponding diagonal projector in
this tensor product. Preserving the flags of both signs
preserves the exact weight spaces, by intersection of their
levels. Thus $D=(D_1+D_2+D_3)/3$ is invariant under conjugation
by $\rho(G)$, the $D_i$ are permuted under coordinate
permutations and $D_1$ is invariant under the block subgroup
on coordinates two and three.

Write $V=\mathbf F_2^3$. For $u\in V$, $\alpha\in V^*$ with
$\alpha(u)=1$, define
\[
 f(u,\alpha)=\rho(g)(D_1-D)\rho(g)^{-1},
 \qquad (u,\alpha)=(g e_1,e_1^*g^{-1}).
\]
Here conjugation acts on the first tensor factor. Such a $g$
is obtained by completing $u$ by a basis of $\ker\alpha$.
The stabilizer of the pair is exactly the indicated block
subgroup, so the formula is well defined. The sum of the
three values of $f$ on any basis paired with its dual is zero,
by conjugating the identity $\sum_i(D_i-D)=0$.

On the 28 pairs join $(u,\alpha)$ and $(v,\beta)$ if
$\alpha(v)=\beta(u)=0$. Write $P$ for the adjacency matrix.
There are three choices of nonzero $v$ in $\ker\alpha$ and
two choices of $\beta$ with $\beta(u)=0,\beta(v)=1$.
Each such adjacent pair completes uniquely to a basis paired
with its dual, since the third vector is the nonzero vector
of $\ker\alpha\cap\ker\beta$ and its functional is determined.
The six neighbors therefore split into three pairs, yielding
$Pf=-3f$.

We show that $-3$ is not an eigenvalue over $\R$. On
constants $P$ acts by six. For a mean-zero function $a(u)$ of
just the first argument,
\[
 (Pa)(u,\alpha)=2\sum_{0\ne v\in\ker\alpha}a(v),\qquad
                 (P^2a)(u,\alpha)=8a(u).
\]
Indeed among the nonzero functionals killing $u$ exactly
three kill $u$ itself and exactly one kills a specified other
nonzero $v$. The calculation for functions of $\alpha$ is
dual. The span of the one-argument functions is invariant,
and so is its orthogonal complement by symmetry. On that
complement the sums over $u$ for fixed $\alpha$ and over
$\alpha$ for fixed $u$ vanish.
Extend the function by zero to $V\times V^*$. In the product
\[
       \tfrac14(1+(-1)^{\alpha(v)})(1+(-1)^{\beta(u)})
\]
for the adjacency entries, only the product of the two signs
then contributes. The full matrix with entries
$(-1)^{\alpha(v)+\beta(u)}$ has mutually orthogonal columns of
squared length $64$, by summing the nontrivial signs in pairs. Extension by zero and restriction have norm at most
one, so the norm of $P$ on this complement is at most two.
This excludes $-3$ on the entire space.

Applying the invertible real matrix $P+3I$ to the
vector-valued equation now gives $f=0$. Thus $D_1=D_2=D_3$,
as desired, since the coordinate projectors are independent.
\end{proof}

\begin{lem}\label{lem:r9_basis}
Suppose
$x\mapsto Q(x)$ is additive for the flag sum,
$Q(0)=0$, and $[Q(x),Q(y)]=x\cdot y$ for $x,y\in\R^3$.
Then the $Q(x)$ admit a common splitting basis in which their
weights depend linearly on $x$ as in Proposition~\ref{prop:fano}.
\end{lem}
\begin{proof}
Each pair
$Q(e_i),Q(-e_i)$ gives a canonical direct sum decomposition
into opposite weight spaces by splitting the pair. The
spaces are canonical because the two weights on each vector of
a common splitting basis sum to zero. For a fixed pair write $A=Q(e_i)$, $A'=Q(-e_i)$.
For any subspace $U$,
\[
 \tr_U A+\tr_U A'
  =-\sum_j (s_{j+1}-s_j)
          \big(r(U)-r(U\cap W_{\le j})-r(U\cap W_{>j})\big),
\]
where $s_1<\cdots<s_k$ are the distinct weights of $A$,
$j$ runs from one to $k-1$, and the split is at $s_j$.
This follows by \eqref{eq:laysub}. Each term in parentheses
is nonnegative, and vanishes precisely when $U$ splits along
that cut. For $L=Q(\pm e_l)$ the sum $[L,A]+[L,A']$ is zero.
Integrating the displayed identity over the levels of $L$
therefore shows that every such level splits along every cut.
The level equal to the whole space and the zero subspace have
this property directly, and each proper nonzero filtration
subspace occurs on an interval of positive length.
Thus each coordinate projector preserves every level of both
signs for every other coordinate, hence preserves each of
their weight spaces. All projectors commute, so taking their
simultaneous decomposition gives a common basis. Nonnegative
scalar multiples of an axis give the corresponding scaled
flag, since the pairing formula gives squared distance zero
from that scaling. Additivity now yields the asserted diagonal
description for all weights.
\end{proof}

The obstruction concerns an exact finite action. It leaves open
the questions for limiting rank spaces, restricted changes of
coordinates and approximations in which the errors depend on the
number of distinct weights.

\subsection{Approximate symmetry with a bounded number of weights}\label{sec:r9_approx}
\sectionopening{In this subsection, we prove a quantitative form of
Proposition~\ref{prop:fano}. The bound in Proposition~\ref{prop:approxgate}
depends on the number of weights, except when the action is unitary
for an inner product making the splitting basis orthogonal.}

\begin{prop}\label{prop:approxgate}
Keep the common basis and the representation in
Proposition~\ref{prop:fano}. Suppose each tuple has at most
$L$ distinct weights and each of the required flag identities
holds up to $d_2$-distance $\epsilon$, for both signs. Put
$C_L=3L\,6^{3L/2}$. Then
\[
             d_2(Q(e_i),Q(e_j))\le28 L C_L\,\epsilon .
\]
If the space is complex and the action is unitary for an inner
product making the splitting basis orthogonal, there is also
the bound $7\sqrt{56}\,\epsilon/(\sqrt2-1)$, independent of $L$.
\end{prop}
\begin{proof}
An operator with real coefficients on projectors over a field
$k$ of characteristic zero can be viewed as a $k$-linear map
$W\to W\otimes_{\Q}\R$. Use its $k$-rank divided by $d$. This
rank is subadditive and does not increase under multiplication
by a real scalar on the tensor factor. Write $T=D_1+D_2+D_3$.

First suppose the operator equalities required for conjugating
$D_i$ by the block and permutation subgroups, and for
conjugating $T$ by the whole group, hold up to normalized
rank $\lambda$. Then
\begin{equation}\label{eq:approxop}
                  \operatorname{rank}(D_i-D_j)/d\le196\lambda .
\end{equation}
For each of the 28 pairs $a$ choose a presentation
$a=(g e_i,e_i^*g^{-1})$ and assign $F_a=\rho(g)D_i\rho(g)^{-1}$.
Use the identity presentation at the three coordinate pairs.
Alternative presentations differ by a coordinate permutation
and a stabilizer in the block subgroup. Their assignments
therefore differ by normalized rank at most $2\lambda$.
On every unordered basis paired with its dual, the sum of the assignments differs from $T$ by
rank at most $7\lambda$ in this normalization. There are
28 such bases since each pair occurs in three. Their incidence
matrix $B$ with the pairs as columns satisfies
$B^{\mathsf t}B=3I+P$ by the unique completion argument and
is invertible by Proposition~\ref{prop:fano}. Since $B$
takes the constant vector to three times itself, $D_i-D_j$
is a linear combination of the 28 residuals obtained by
subtracting $T$ from the sum for each basis. This proves
\eqref{eq:approxop}.

We now pass from the two flag estimates to operator estimates
without assuming a positive minimum spacing of the weights.
Fix $\eta>0$. Regard the distinct weights of each of the
three tuples as separate real variables, at most $3L$ in all.
Require equality whenever two of the original values differ
by at most $\eta$. Also require equality of any two sums of
three values, one from each tuple, that differ by at most
$\eta$. These homogeneous linear equations can be imposed
exactly by changing every original value by at most $C_L\eta$.
Indeed choose a maximal independent family of equations and
a nonsingular square minor of the same rank, leaving the remaining
variables fixed. The
determinant of the minor is a nonzero integer and the cofactors
have size at most $6^{3L/2}$ by Hadamard's inequality,
since each equation has coefficient vector of length at most $\sqrt6$.
Each original residual has size at most $\eta$, so the
adjugate formula gives the claim.

In the ordered union of the original coordinate values split
into clusters at gaps larger than $\eta$. The corrected value
is constant on each cluster, by the consecutive equalities.
The same holds for the ordered triple sums. Thus each corrected
operator can be expressed using the scalar value on the first
cluster and a linear combination of projectors at the large
gaps. Use the same combinations on both sides of each
comparison, even if the corrected values have changed order.
For each such cut the image of the projector is an upper
level of the original flag and the kernel is an upper level
of the opposite flag. The difference of two corresponding
projectors vanishes both on the common image and on the
common kernel. Its normalized rank is at most half the sum
of the normalized symmetric dimension differences of the
images and of the kernels, by adding their intersection
dimensions. For either sign, the sum of the symmetric
differences over the cuts, divided by $d$, is at most
$\epsilon^2/\eta^2$. Indeed in a splitting basis for the two
flags, a pair of weights on opposite sides of $k$ large gaps
has squared difference at least $k\eta^2$. This proves the
operator hypotheses for the corrected tuples with
$\lambda=\epsilon^2/\eta^2$. The corrected triple sums are
still exactly the sums of the three corrected tuples.

For a uniform basis index write $X_i$ for its original weight
in tuple $i$. Applying \eqref{eq:approxop} to the corrected
tuples proves
\[
               \Pr(|X_i-X_j|>2C_L\eta)
                         \le196\epsilon^2/\eta^2 .
\]
For a nonzero possible difference of magnitude $u$ let
$\eta$ increase to $u/(2C_L)$ from below. The contribution
of this magnitude to the mean square difference is at most
$784 C_L^2\epsilon^2$. There are at most $L^2$ magnitudes,
giving the first assertion.

Under the additional unitary hypothesis use ordinary
self-adjoint weight operators in the common orthogonal basis.
Their Hilbert--Schmidt distance divided by $\sqrt d$ is
at most $d_2$ for the corresponding flags. Indeed for
orthogonal projections $P_U,P_V$,
$\tr(P_U P_V)\ge\dim(U\cap V)$ by starting an orthonormal
basis of $U$ with one of the intersection. Integrating over
levels gives normalized operator trace of the product at
least the flag pairing, since the marginal terms agree.
Expanding squared differences proves the bound. The same
is true for the conjugated operators by unitarity. Thus
the difference between the sum for each basis and $T$ has
normalized Hilbert--Schmidt norm at
most $7\epsilon$. The spectral calculation in
Proposition~\ref{prop:fano} gives $B^{\mathsf t}B\ge
(3-2\sqrt2)I$, as the only possible negative eigenvalues
of $P$ are bounded below by $-2\sqrt2$. Applying the inverse
and taking the difference of two coordinate entries gives a bound of
$\sqrt2/(\sqrt2-1)$ times the joint norm of the 28 residuals.
In the original common basis this gives the second assertion.
\end{proof}

In particular a sequence of ordinary vector spaces with
asymptotically orthonormal coordinate flags and vanishing
symmetry errors must have unbounded numbers of weights.
An inner product obtained by averaging over the group alone
need not make the splitting basis orthogonal. Also no bound
on operator rank errors follows uniformly from threshold
errors as the number of weights grows. For example, on the
grid of weights $1/N,2/N,\ldots,1$ with $N$ even, interchange
each adjacent pair. Each cut changes by normalized dimension
at most $2/N$ and the $d_2$ distance is $1/N$, while the
difference of the two diagonal operators has full rank.

\section{Polynomial conditions in residue classes}
\label{sec:residue}
\sectionopening{In this section, we compare polynomial conditions on consecutive integers with the conditions on each residue class. Proposition~\ref{prop:splitres} bounds the error in dimension, and Theorem~\ref{th:resflags} gives the corresponding bound for evaluation flags.}

Impose conditions of
multiplicity $m$ at consecutive integers. After reduction
modulo a high power of $p$, one can split the calculation into
residue classes with a small rank error. Two different errors
arise. The interaction between different classes has small
rank by Taylor expansion. Passing from characteristic zero to
a residue ring can introduce extra solutions, for which we
use a determinant estimate. The comparison also holds for
the evaluation flags at unmarked points. We give constants
to exhibit the dependence on $p$ and on the multiplicity.

\subsection{The spaces and their reductions}
\label{sec:r9_reduction}
\sectionopening{In this subsection, we define the polynomial spaces and bound the increase in intersection dimension on reduction modulo prime powers (Lemma~\ref{lem:r9_excess}).}

Take $X=\{0,\ldots,n-1\}$ with $n\ge2$, and subspaces
$U_z\subset W=\Q^d$ for $z\in X$. For $Y\subset X$ nonempty
let $I_Y=\{z\in Y:U_z=W\}$. Let $\mathcal R_Y$ be the module
of $W$-valued polynomials $f$ such that the coefficients of
$T^j$ for $0\le j<m$ in $f(z+T)$ lie in $U_z$ for every $z\in Y$.
Put
\[
 b_Y=|I_Y|,\qquad
 D_Y(\alpha,l)=\dim_\Q(\mathcal R_Y)_{<\alpha|Y|-l b_Y}
                 \qquad(0\le\alpha,l\le m).
\]
Here $\alpha,l$ are integers. A nonpositive strict degree
bound gives the zero space. Use
$h$ for the lattice height of \S\ref{sec:dettransfer}, and
take $m$ a positive integer satisfying
\begin{equation}\label{eq:resmark}
                    \sum_{z\in X}h(U_z)\le mnd.
\end{equation}
For fixed data such a multiplicity can be taken arbitrarily
large.

For an integral lattice in a rational subspace always use the
saturated lattice, namely the intersection with the full
integral lattice. Write $\bar A$ for the reduction of this
lattice modulo $p^H$, $H\ge1$, when $A$ is a rational
subspace. In a finite free module over $\Z/p^H\Z$ put
\[
     \lambda(L)=\frac{\log|L|}{H\log p},\qquad
     \partial(L,L')=\lambda(L+L')-\lambda(L\cap L').
\]
In particular $\lambda(\bar A)=\dim A$ by an adapted integral
basis. Length is additive on short exact sequences by counting
fibers. The difference $\lambda(L)-\lambda(L\cap L')$ is the
length of the image of $L$ modulo $L'$. It can only decrease
when the two modules are intersected with a third or under a
linear map, by inclusion or passage to an image. It satisfies
the triangle inequality since
\[
 \lambda(L)-\lambda(L\cap L'')
 \le\lambda(L)-\lambda(L\cap L')
        +\lambda(L\cap L')-\lambda(L\cap L'\cap L'').
\]
Adding the reverse inequalities gives all these properties
for $\partial$.

For two rational subspaces $A,B$ in the same ambient space
define their excess after reduction by
\[
 e_{p,H}(A,B)=\lambda(\bar A\cap\bar B)-\dim(A\cap B)\ge0.
\]
\begin{lem}\label{lem:r9_excess}
For any finite collection of distinct primes with one depth
$H_p$ at each,
\begin{equation}\label{eq:latticeexcess}
     \sum_p H_p\log p\ e_{p,H_p}(A,B)\le h(A)+h(B).
\end{equation}
\end{lem}
\begin{proof}
Write $\Lambda_C$ for the saturated lattice of $C$ and set
$J=A\cap B$, $V=A+B$. A basis of $\Lambda_J$ extends in
$\Lambda_A$ and $\Lambda_B$, by the same primitive vector
argument as before. Together these bases, taking the common
part only once, give a basis of $\Lambda_A+\Lambda_B$.
Orthogonally project the remaining two blocks off $J$. The
volume of the combined system of vectors is at most the
product of their separate volumes by successive orthogonal
projections. Thus
\[
 \log[\Lambda_V:\Lambda_A+\Lambda_B]
                    \le h(A)+h(B)-h(J)-h(V).
\]
By length additivity $H\log p$ times the excess is the log
of the order of
$\Lambda_V/(\Lambda_A+\Lambda_B+p^H\Lambda_V)$.
This order divides the indicated index and is a power of
$p$. Multiplying over distinct primes proves
\eqref{eq:latticeexcess}.
\end{proof}

\subsection{An integral matrix for the degree constraint}
\label{sec:r9_matrix}
\sectionopening{In this subsection, we express the degree constraint by principal parts. The resulting integral matrix gives the height estimates \eqref{eq:resheight} used in Proposition~\ref{prop:splitres}.}

Fix $0\le\alpha\le m$ and a nonzero rational number $\rho$.
Use coordinates $(z,k)$ for $z\in Y$, $0\le k<m$, each
coordinate in $W$. Define a subspace $A_Y$ as the graph
over the coordinates with $k<\alpha$, as follows. For arbitrary
$v_{z,j}\in W$, $j<\alpha$, form
\[
      R(T)=\sum_{z\in Y}\sum_{j<\alpha}
                      v_{z,j}\left(\frac{\rho}{T-z}\right)^{\alpha-j}.
\]
In the coordinate $(z,k)$ put the coefficient of $S^k$ in
$S^\alpha R(z+\rho S)$. The first $\alpha$ coefficients at each
point are the original $v_{z,j}$. For $k\ge\alpha$ the
contribution from $v_{z',j}$, $z'\ne z$, has coefficient
\begin{equation}\label{eq:cauchyrows}
 (-1)^{k-\alpha}\binom{k-j-1}{k-\alpha}
                       \left(\frac{\rho}{z-z'}\right)^{k-j}.
\end{equation}
This follows by expanding the negative integer power using
the geometric series or by induction on the exponent.
Let $B_Y(l)$ impose membership in $U_z$ on every coefficient at $z$,
and vanishing of the coefficients $k<l$ at points of $I_Y$. Then
\begin{equation}\label{eq:resdim}
                      \dim(A_Y\cap B_Y(l))=D_Y(\alpha,l).
\end{equation}
Indeed multiplying $R$ by $\prod_{z\in Y}(T-z)^\alpha$
produces every polynomial of degree $<\alpha|Y|$ once, by
injectivity from the principal parts and equality of dimensions.
At each center its Taylor expansion is obtained from these coefficients
by an invertible scalar series and rescaling of the variable.
Vanishing at unmarked points permits division by
$\prod_{z\in I_Y}(T-z)^l$, preserving the marked conditions.
The resulting polynomials give precisely the space defining
$D_Y$. This proves the identity also if $\alpha=0$.

Take $L(u)=\operatorname{lcm}(1,\ldots,u)$ for integer $u\ge1$.
We use $\log L(u)\le3u\log2$. In fact
\[
 L(u)\mid L(\lceil u/2\rceil)\binom{u}{\lfloor u/2\rfloor}.
\]
For each prime, at most one more power is needed on the left.
When needed, the prime power in $(\lceil u/2\rceil,u]$
contributes one to the binomial valuation by counting its
multiples in the three factorials. All other contributions
are nonnegative. Induct using $\lceil u/2\rceil\le2u/3$
for $u\ge2$.

For the full set take $\rho=L(n)$. Each entry in
\eqref{eq:cauchyrows} is integral. The columns obtained from
the unit basis at $k<\alpha$ form a saturated lattice basis,
since this part of the matrix is the identity. Each column
has length at most $\sqrt{mn}(2L(n))^m$, since in $W$ it
involves just one basis coordinate. Therefore
\begin{equation}\label{eq:resheight}
       h(A_X)\le4mn\,(mnd),\qquad h(B_X(l))\le m\,(mnd).
\end{equation}
Indeed the log of the column bound is at most
$\tfrac12 mn +m(1+3n)\log2\le4mn$, and there are at most
$mnd$ columns. The second bound follows from
\eqref{eq:resmark} by taking products of lattices.

\subsection{Splitting off residue classes}
\label{sec:r9_split}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:splitres} by separating the contribution of poles in other residue classes from the error in Lemma~\ref{lem:r9_excess}.}

Fix $P=p^a\le n$ with $a\ge1$, put $s=n/P$, and partition
$X$ into its $P$ nonempty residue classes $Y$ modulo $P$.
Use the depth
\[
               H=\lceil\epsilon m s\rceil,\qquad
                  0<\epsilon\le1 .
\]
Write $A^\oplus=\bigoplus_Y A_Y$ with the same $\rho=L(n)$,
and $B=B_X(l)=\bigoplus_Y B_Y(l)$. Put
\[
 E_p(\alpha,l)=\frac{e_{p,H}(A_X,B)}{mnd},\quad
 E'_p(\alpha,l)=\frac{e_{p,H}(A^\oplus,B)}{mnd},\qquad
 \Delta_p(\alpha,l)=
       \frac{\sum_Y D_Y(\alpha,l)-D_X(\alpha,l)}{mnd}.
\]

\begin{prop}\label{prop:splitres}
For any finite collection of distinct $p$ with one such power
$P=P_p$ chosen at each, and all fixed $\alpha,l$ as above,
\begin{align}
 \sum_p\frac{\log p}{P_p}\, E_p(\alpha,l)&\le 5/\epsilon,
                       \label{eq:defectsum}\\
 E'_p(\alpha,l)&\le \frac5{\epsilon\log p},
                       \label{eq:defectlocal}\\
 |\Delta_p(\alpha,l)-E_p(\alpha,l)+E'_p(\alpha,l)|
          &\le \epsilon/2 .\label{eq:resdrop}
\end{align}
\end{prop}
\begin{proof}
For \eqref{eq:defectsum} use \eqref{eq:latticeexcess},
\eqref{eq:resheight} and $H\ge\epsilon mn/P_p$.
For \eqref{eq:defectlocal} replace $\rho$ in each class by
$\rho'=P L(\lfloor s\rfloor)$. These two radii have the same
$p$-adic valuation, since
\[
 \lfloor\log_p n\rfloor
             =a+\lfloor\log_p\lfloor n/P\rfloor\rfloor .
\]
The substitution multiplies coefficient $k$ by $(\rho'/\rho)^k$,
up to a compensating reparametrization of the independent variables,
as seen in \eqref{eq:cauchyrows}. Such multiplication by
$p$-adic units preserves the reduced length of the intersection
with $B$. Explicitly, one can first take lattices over the
rationals with denominator prime to $p$. This does not change
the reductions since denominators are units. The scaling
is then invertible and preserves the coefficient constraints. The
rational intersection dimension also stays unchanged.

Two distinct points in a class differ by $Pj$ with
$0<|j|\le\lfloor s\rfloor$. The new graph is integral and
the new column bound is $\sqrt{2ms}(2L(\lfloor s\rfloor))^m$
since each class has at most $2s$ points. Its log is at most
$4ms$. Therefore the height of the new direct sum is at most
$4ms\,(mnd)$. Apply \eqref{eq:latticeexcess} at $p$ alone,
with the same $B$ and $H\ge\epsilon ms$, to prove
\eqref{eq:defectlocal}.

We compare the two graphs modulo $p^H$ using the original
radius. Their difference as maps out of the first $\alpha$
coordinates at all points consists only of terms from points
in different classes. For a fixed residue class $Y$, take a
center $z_0\in Y$. For $z'\notin Y$ expand
\[
 \left(\frac{\rho}{T-z'}\right)^{\alpha-j}=
 \sum_{u\ge0}(-1)^u\binom{\alpha-j+u-1}{u}
     \frac{\rho^{\alpha-j}(T-z_0)^u}
          {(z_0-z')^{\alpha-j+u}}\quad(j<\alpha).
\]
After substituting $T=z+\rho S$, $z\in Y$, every coefficient
of the $u$-th term has valuation at least $u$. Indeed the
valuation of $z_0-z'$ is at most $a-1$, while both $z-z_0$
and $\rho$ have valuation at least $a$. Hence the terms
with $u\ge H$ vanish modulo $p^H$. This use of the expansion
is justified by the geometric series modulo $p^H$, since the
expansion variable has all coefficients divisible by $p$.

For this class all the remaining contributions consequently
come from polynomials of degree $<H$ in $(T-z_0)/P$ with
$p$-integral coefficients in $W$. In fact replacing
$(T-z_0)^u$ by $P^u$ times this new monomial shows that the
$u$-th coefficient has valuation at least $u+1$, because
$\alpha-j\ge1$. Evaluating and multiplying by $S^\alpha$
uses a single linear map for the entire class.
The module of possible coefficient tuples has length at most
\[
           \frac dH\sum_{u=0}^{H-1}(H-u-1)=d(H-1)/2.
\]
Thus the image of the difference over all classes has length
at most $(H-1)Pd/2$. Two graphs on the same domain intersect
over the kernel of the difference. After intersecting both
with $\bar B$ each directional excess is still at most
$(H-1)Pd/2$ by contraction. In particular the lengths of
the two intersections differ by at most this amount.
By \eqref{eq:resdim} and the definitions this gives
\eqref{eq:resdrop}, since $(H-1)P/(mn)\le\epsilon$.
\end{proof}

For example,
\[
       -\epsilon/2-\frac5{\epsilon\log p}
         \le\Delta_p(\alpha,l)\le \epsilon/2+E_p(\alpha,l).
\]
The first inequality is pointwise, the second useful after
summing with $\log p/P_p$. One cannot take several powers
of the same prime in \eqref{eq:defectsum} by counting the
same determinant index repeatedly.

\subsection{Recovering the evaluation flags}
\label{sec:r9_flags}
\sectionopening{In this subsection, we pass from dimensions to evaluation flags by projecting onto successive groups of Taylor coefficients. Theorem~\ref{th:resflags} gives the comparison averaged over the degrees.}

For $z\in I_Y$ and integer $i$ put
\[
         F_{Y,z}(i)=\{f(z): f\in(\mathcal R_Y)_{\le i|Y|}\}.
\]
This is zero for $i<0$, and is all of $W$ for
$i\ge m(1-b_Y/|Y|)$, by multiplying constants by the product
of the $m$-th powers of the marked linear factors. For a
point $z$ let $Y_z$ be its residue class. Choose positive
integers $g,k$ with $m=gk$. For a quantity $A(\alpha,l)$
write $\langle A\rangle$ for its mean over $0\le\alpha<m$
and $l=0,k,\ldots,gk$. We use $k$ consecutive coefficients
to pass from the dimension calculation to the spaces themselves.

\begin{thm}\label{th:resflags}
Suppose
\[
 \left|\frac{b_Y}{|Y|}-\frac{b_X}{n}\right|\le\frac1g
                                     \qquad\text{for every class }Y.
\]
With the depth of Proposition~\ref{prop:splitres} one has
\begin{align}
 &\frac{1}{mnd}\sum_{z\in I_X}\sum_{i=0}^{m-1}
       \partial\left(\overline{F_{X,z}(i)},
                          \overline{F_{Y_z,z}(i)}\right)
                                                \notag\\
 &\hspace{15mm}\le\frac{12}g+\epsilon+
                 2(g+1)\langle E_p+E'_p\rangle .
                                              \label{eq:resflags}
\end{align}
In the last term one can use either
\eqref{eq:defectsum}--\eqref{eq:defectlocal}, or
\[
           \langle E_p+E'_p\rangle
      \le\langle\Delta_p\rangle+\epsilon/2+\frac{10}{\epsilon\log p}.
\]
\end{thm}

\begin{proof}
For $l=0,k,\ldots,(g-1)k$ let $\Pi_l$ project to the coefficients
$l,\ldots,l+k-1$ at all unmarked points. Put
\[
    J_l(A)=\Pi_l(A\cap B_X(l)),\qquad
    T_l(A)=\Pi_l(\bar A\cap\overline{B_X(l)}).
\]
These are respectively a rational subspace and a submodule
over the residue ring. In the following formulas the dependence
on $\alpha$ is implicit. For $A=A_X$ or $A^\oplus$ put
$e_l=e_{p,H}(A,B_X(l))$. We claim
\begin{equation}\label{eq:distprojection}
              \partial(\overline{J_l(A)},T_l(A))\le e_l+e_{l+k}.
\end{equation}
Indeed the kernel of projection on the reduced intersection
is $\bar A\cap\overline{B_X(l+k)}$, because the extra
conditions here are just zero coordinates. Thus $T_l(A)$
has length $\dim J_l(A)+e_l-e_{l+k}$. The image under
$\Pi_l$ of the reduction of the rational intersection lies
in both spaces on the left of \eqref{eq:distprojection}.
Its length is at least $\dim J_l(A)-e_{l+k}$ by the same
kernel bound. Subtract twice this lower bound from the sum
of lengths to prove the claim. This holds even if the
projection of an integral lattice is not saturated.

For fixed $\alpha$ put
$D_l=\partial(T_l(A_X),T_l(A^\oplus))/(mnd)$.
Then $\sum_l D_l\le\epsilon$ over $l=0,k,\ldots,(g-1)k$.
Indeed start with the two reduced intersections at $l=0$
and their intersection with each other. Filter each by
requiring the first $l$ coordinates at every unmarked point to
vanish. At each step the image of the common part under
$\Pi_l$ lies in both images. Its length is the length drop
of the common part from $l$ to $l+k$, and likewise the
individual image lengths are the individual drops. Summing
the resulting distance bounds telescopes, leaving at most
the initial distance since the terminal distance is
nonnegative. The initial distance is at most $(H-1)Pd$
by the comparison of graphs, proving the assertion.
Consequently
\begin{align}
 \frac{\partial(\overline{J_l(A_X)},\overline{J_l(A^\oplus)})}{mnd}
 &\le D_l+(E_p+E'_p)(\alpha,l)
                     +(E_p+E'_p)(\alpha,l+k).
                                              \label{eq:windowres}
\end{align}

For the comparison before reduction work with either the full
set or a single class, denoting it by $Y$. Write $n'=|Y|$,
$D=\alpha n'-l b_Y$. The projected rational space for this
set consists of the $k$-term Taylor expansions of the
polynomials in $(\mathcal R_Y)_{<D}$ at the unmarked points,
with each expansion multiplied by a fixed scalar unit in the
truncated series ring and with variable rescaled by $\rho$.
This follows from the divisions in \eqref{eq:resdim}.
The two triangular changes preserve products of $k$ copies
of any one subspace at each point.

Here are upper and lower inclusions for this space. Its
coordinates at an unmarked $z$ lie in the evaluation of
$(\mathcal R_Y)_{<D+kn'}$ at $z$. Indeed let
$P_0(T)=\prod_{a\in Y\setminus I_Y}(T-a)$ and write
$f^{[j]}(T)$ for the coefficient of $S^j$ in $f(T+S)$.
For $0\le j<k$, $P_0^j f^{[j]}$ belongs to the module
since taking the Taylor derivative loses at most $j$
orders of vanishing modulo each marked subspace. Its degree
is $<D+kn'$ and $P_0(z)\ne0$. This proves the upper
inclusion.

Conversely the space contains the product, over all unmarked
points, of $k$ copies of the evaluations of
$(\mathcal R_Y)_{<D-kn'}$ there. To treat a single point
$z$ and a value $f(z)$ from this smaller space use the polynomial
\[
        P_0(T)^{k-1}\sum_{j=0}^{k-1}(z-T)^j f^{[j]}(T).
\]
It belongs to the module by the same vanishing argument.
Modulo $(T-z)^k$ the sum is constant $f(z)$ by Taylor's
identity at $T$. Multiply by a scalar polynomial of degree
$<k b_Y$ whose expansion at $z$ is the desired monomial
times $P_0^{1-k}$ modulo $(T-z)^k$, and whose first $k$
coefficients at all other unmarked points vanish. This polynomial
exists by the Chinese remainder theorem for the coprime
powers of the linear factors, taking a remainder of degree
less than their total degree. The final degree is $<D$,
since the added degree is at most
$(k-1)(n'-b_Y)+k b_Y-1\le kn'$. Taking sums proves the
lower inclusion. Both inclusions are trivial for empty
products or a zero domain as applicable.

Set $\alpha=i+\lceil l b_X/n\rceil$ for $0\le i<m$.
When $\alpha<m$ the hypothesis gives
$i-k\le D/n'\le i+1+k$. Hence both the full projected space
and the direct sum of the class projections lie between their
respective products of
\[
                    F_{Y,z}(i-2k-1)^k
          \quad\text{and}\quad F_{Y,z}(i+2k+1)^k ,
\]
using the full $Y=X$ or $Y=Y_z$ as appropriate. If
$\alpha\ge m$ use the whole target for both projections.
The same inclusions hold since $i+2k+1\ge m(1-b_Y/n')$,
and the distance between the two projections is zero.

Reduction preserves these inclusions and the rational
dimensions of all their endpoints. For each $l$, replacing
one projected space by its product at $i$ therefore changes
the distance, summed over $i$, by at most
\[
        k(4k+2)nd .
\]
Indeed the distance is at most the difference of the lengths
of the outer products. For each $z$ the sum of rank differences
of a monotone chain shifted by $4k+2$ is at most $(4k+2)d$
by telescoping. Now sum the triangle inequality over $i,l$.
For each $l$ the selected $\alpha<m$ are distinct, so the
bounds on the right of \eqref{eq:windowres} can be summed
over all $0\le\alpha<m$. In the sum of the $D_l$ terms
group by $\alpha$ first, giving at most $m\epsilon$ in
total. On the left each target comparison
occurs $gk=m$ times counting copies. Dividing by $m^2nd$
gives \eqref{eq:resflags}, since
$2(4k+2)/m\le12/g$. The alternative last bound follows
from \eqref{eq:resdrop} and \eqref{eq:defectlocal}.
\end{proof}

In particular, for fixed $g,\epsilon$ and a prescribed power
at each prime, $\langle E_p\rangle>\delta>0$ can occur only
on a set of total weight $\sum\log p/P_p\le5/(\epsilon\delta)$.
The estimate for $\langle E'_p\rangle$ is small for large
$p$ at fixed $\epsilon$. It does not become small merely
by increasing the exponent of a fixed $p$. Also the
weights here are $\log p/P_p$, whereas the exceptional-prime
estimate for \eqref{eq:nearinsert} requires $\log p$ for
the equally spaced intervals. Thus these finite comparisons
supply neither that exceptional-prime estimate nor the
fixed-prime assertion. They isolate the effects of the
arithmetic positions, the height and the distribution of
unmarked points.

\subsection{Approximating the values by rational spaces of small total height}
\label{sec:resheightvalues}
\sectionopening{In this subsection, we replace each evaluation space by a space between two consecutive members of the flag (Theorem~\ref{th:reslow}). Corollary~\ref{cor:reslift} then compares distances before and after reduction.}

All heights in this subsection are unnormalized. Put
$\partial_0(A,B)=\dim(A+B)-\dim(A\cap B)$.

\begin{thm}\label{th:reslow}
Under \eqref{eq:resmark} there are rational spaces $G_{z,i}$
for $z\in I_X$ and $0\le i<m$ such that
\begin{align}
     F_{X,z}(i)&\subset G_{z,i}\subset F_{X,z}(i+1),
                              \label{eq:lowbetween}\\
   \sum_{z\in I_X}\sum_{i=0}^{m-1} h(G_{z,i})
                  &\le 5m^2 n^2 d. \label{eq:ressumlow}
\end{align}
In particular at each $z$ the sum over $i$ of the normalized
differences $\partial_0(G_{z,i},F_{X,z}(i))/d$ is at most one.
\end{thm}
\begin{proof}
For a rational space $V$ in a coordinate space and a coordinate
projection $\pi$ one has
\[
               h(V\cap\ker\pi)+h(\pi V)\le h(V).
\]
Indeed extend a basis of the saturated kernel lattice to one
of $\Lambda_V$. The remaining vectors project to a basis
of $\pi\Lambda_V$, a sublattice of full rank in
$\Lambda_{\pi V}$. After orthogonally removing the kernel
component their volume can only decrease under the coordinate
projection. Multiplying by the volume of the kernel basis
and taking logs proves the claim. Every height is nonnegative
since a nonzero maximal minor of an integral basis matrix
has absolute value at least one.

Order the $b=b_X$ unmarked sites, with indices $0\le r<b$.
At each fixed $\alpha=0,\ldots,m$ take $V=A_X\cap B_X(0)$
and successively project to one unmarked block of $d$
coordinates, continuing each time with the kernel. Use the
order of increasing Taylor degree $l=0,\ldots,m-1$, and
within each degree the order of the sites. At the block of
index $r$ corresponding to $z$, put $j=lb+r$. The image is
exactly
\[
            \{f(z):f\in(\mathcal R_X)_{<\alpha n-j}\}.
\]
Indeed the previously imposed zeroes account for exactly
$j$ scalar linear factors with multiplicity in the numerator
polynomial in \eqref{eq:resdim}. Dividing by them changes
no marked condition. The first remaining Taylor coefficient
at $z$ is then a nonzero scalar times the value at $z$, by
the same invertible power series calculation. The reverse
construction multiplies by those factors.

For each $l,r,i$ select $\alpha=i+\lfloor j/n\rfloor+1$.
When $\alpha\le m$, use this projected image for $G_{z,i}$
at that $l$. Its degree limit $\alpha n-j-1$ lies between
$in$ and $(i+1)n-1$. When $\alpha>m$, set $G_{z,i}=W$.
Indeed $i\ge m-\lfloor j/n\rfloor\ge m(1-b/n)$ since
$j<mb$, so $F_{X,z}(i)=W$. This proves \eqref{eq:lowbetween}
for each $l$.

For fixed $l,r$ the selected $\alpha$ are distinct as $i$
varies. Thus summing the projection inequality in kernel
order, then over $\alpha=1,\ldots,m$, bounds the total
height for all $l$ by
\[
   \sum_{\alpha=1}^{m} h(A_X\cap B_X(0))
          \le \sum_{\alpha=1}^{m}\big(h(A_X)+h(B_X(0))\big)
          \le 5m^3n^2d .
\]
Here $A_X$ depends on $\alpha$ and we used
\eqref{eq:resheight} and the volume inequality in the proof
of \eqref{eq:latticeexcess}. Choose a single $l$ with total
at most the average. The rank assertion follows by telescoping.
\end{proof}

\begin{cor}\label{cor:reslift}
Compare two configurations satisfying \eqref{eq:resmark}
with the same $m,n,d$, on a common subset $I$ of their unmarked
sites. For a nonempty finite set of primes choose depths
$H_p\ge1$ and put $D=\sum_p H_p\log p$. Let $D_0$ be
the sum of $\partial_0(F_{X,z}(i),F'_{X,z}(i))$ over
$z\in I$, $0\le i<m$, divided by $mnd$. Define $D_p$ in
the same way using the reduced distance $\partial$ at
depth $H_p$. Then
\begin{equation}\label{eq:reslift}
          D_0\le \frac1D\sum_p H_p\log p\,D_p
                            +\frac{4|I|}{mn}+\frac{20mn}{D}.
\end{equation}
\end{cor}
\begin{proof}
Replacing each flag by the spaces in Theorem~\ref{th:reslow}
changes the distance by at most $2|I|/(mn)$ in each characteristic, since
reduction is contractive. For any pair of rational spaces
$A,B$, the difference of the two distances is exactly
$2 e_{p,H_p}(A,B)$. Apply \eqref{eq:latticeexcess} to
the replacements and sum \eqref{eq:ressumlow} for both
configurations.
\end{proof}

\subsection{A Wronskian bound in characteristic zero}
\label{sec:wr}
\sectionopening{In this subsection, we use a Wronskian to compare the evaluation flag with the optimizing flag (Theorem~\ref{th:wr}) and deduce Corollary~\ref{cor:wrres} for residue classes.}

At fixed dimension there is a different way to compare the
evaluation flags. It requires no height estimates and no
exclusion of primes. In return one must compare the actual
subspaces used at the sites. We prove a uniform quantitative
statement that also identifies the large-multiplicity limit
of the polynomial variance.

Take any $n$ distinct points $X$ in a characteristic-zero field,
and give each point $z$ a subspace $U_z$ of a fixed $d$-dimensional
space and a positive integral multiplicity $m_z$. Define
$\mathcal R_X$ as before with these multiplicities. Set
$M=\sum_z m_z$, and on centered flags put
\[
       g(Z)=\sum_z\frac{m_z}{M}\tr_{U_z}Z,\qquad
       c=\sum_z\frac{m_z}{M}(1-r(U_z)).
\]
Denote the centered optimizer of \eqref{eq:optflag} by $F$
and put $L=F-c$. At any point $y$ outside the marked support
let $L_y$ be the evaluation flag of $\mathcal R_X$ with
weights $-\delta_i/M$ in the notation of \S\ref{sec:polyvar}.
We include the leading coefficient flag $L_\infty$ as a
possible $L_y$. The basis construction of
\eqref{eq:evalhilb} applies unchanged, since multiplication
by $T$ preserves all the conditions and the product
$\prod_z(T-z)^{m_z}$ annihilates them. Independence of the
constraints at large degree follows by the Chinese remainder
theorem. Consequently $\bar L_y=-c$, and both $L_y$ and $L$
have weights in $[-1,0]$.

\begin{thm}\label{th:wr}
Put
\[
 \delta=\frac1M\max_{1\le e\le d}
            \left(\frac{n\lfloor e^2/4\rfloor}{e}-(e-1)\right)_+ .
\]
For every real $s$ one has
\begin{equation}\label{eq:wrcontain}
        L_{\ge s+\delta}\subset (L_y)_{\ge s}
                                 \subset L_{\ge s-\delta}.
\end{equation}
In particular
\begin{align}
 \int_{\R}\frac{\partial_0((L_y)_{\ge s},L_{\ge s})}{d}\,ds
       &\le \delta,\label{eq:wrint}\\
 d_2(L_y,L)^2&\le
             \operatorname{Var}(L_y)-V(g)\le \delta ,
                                                   \label{eq:wrvar}
\end{align}
where $\partial_0(A,B)=\dim(A+B)-\dim(A\cap B)$ and
$\operatorname{Var}$ is the variance of the flag law.
One also has $d_2(L_y,L)\le\delta$.
\end{thm}
\begin{proof}
For a constant subspace $U$ set
\[
             b(U)=-\frac1{Md}\sum_z m_z
                  \big(\dim U-\dim(U\cap U_z)\big).
\]
Equation \eqref{eq:optflag} applied to the centered
indicator of $U$ gives $\tr_U L\ge b(U)$.
There is equality at every level $U=L_{\ge t}$.
Indeed $\tr_U L-b(U)$ is the nonnegative difference between
the two sides of \eqref{eq:optflag} for that indicator. Integrating
over the weights of $L$ gives $[F,F]-g(F)=0$, since
integrating the centered indicators gives the flag $F$ in
its coordinate basis and the trace formula
\eqref{eq:laysub} applies to each $U_z$. Each nontrivial
level occurs on an interval of positive length. The zero
and full subspaces give equality directly.

Fix $t$ and write $A=L_{\ge t}$. For $V\supsetneq A$ put
$e=\dim(V/A)$. The quotient weights are strictly below $t$.
Thus
\[
 b(V)-b(A)\le\tr_V L-\tr_A L<t e/d.
\]
Denote by $R_z$ the image of $U_z$ in the quotient by $A$.
The image of $V\cap U_z$ is $(V/A)\cap R_z$ since $V$
contains $A$. Hence, with
$r_z=e-\dim((V/A)\cap R_z)$, the last inequality says
\begin{equation}\label{eq:wrquot}
                        \sum_z m_z r_z>-Mt e .
\end{equation}

For $f\in\mathcal R_X$ with nonzero image modulo $A$ take
$V$ to be the sum of $A$ and the span of the coefficients
of $f$. In a basis of $V/A$ the image of $f$ has $e$
linearly independent scalar coordinate polynomials, since
any linear relation would annihilate the span of the
coefficients. Write $D=\deg f$. Their Wronskian, with
derivative orders $0,\ldots,e-1$, is nonzero and has degree
at most $e(D-e+1)$. Indeed change the coordinate polynomials by
an invertible constant matrix to have distinct degrees $d_i$.
The leading term of the determinant has coefficient equal
to the product of the leading coefficients times the
determinant of the falling factorials of $d_i$ of orders
$0,\ldots,e-1$. This last determinant is the Vandermonde
product, nonzero in characteristic zero, since the falling
factorials are monic of their respective degrees. The degree
is $\sum_i d_i-e(e-1)/2$, at most $eD-e(e-1)$ because
the $d_i$ are distinct and at most $D$.

At $z$ at least $r_z$ independent coordinate combinations
vanish to order at least $m_z$, by using functionals
annihilating $(V/A)\cap R_z$. Choose a new basis of coordinate
polynomials with distinct vanishing orders $a_1<\cdots<a_e$
by elimination on the coefficients in ascending order.
Exactly the combinations of basis vectors of orders at least
$m_z$ vanish to that order. Thus $a_i\ge i-1$ for all $i$,
and $a_{e-r_z+j}\ge m_z+j-1$ for $1\le j\le r_z$. The
Wronskian changes by a nonzero constant factor, and its order
at $z$ is at least
\[
 \sum_i a_i-e(e-1)/2
      \ \ge r_z(m_z-e+r_z)_+
      \ \ge m_zr_z-\lfloor e^2/4\rfloor .
\]
Counting its zeros and using \eqref{eq:wrquot} gives
\[
  e(D-e+1)\ge \sum_z m_zr_z-n\lfloor e^2/4\rfloor
                 > -Mt e-n\lfloor e^2/4\rfloor .
\]
Taking $t=s-\delta$ shows that any such $f$ has $D>-Ms$.
Thus every polynomial of degree at most $-Ms$ in the module
has all its coefficients in $A$. Evaluation, or extraction
of the leading coefficients, gives the right inclusion of
\eqref{eq:wrcontain}.

For the other inclusion take the annihilator $U_z^\circ$ in
the dual space at each originally nonblank site and the full
dual space at every unmarked site. Call the resulting module
$\mathcal R'$. Write
\[
     G(T)=\prod_{U_z\ne W}(T-z)^{m_z},\qquad \beta=\deg G/M .
\]
Let $B$ have as columns the polynomial basis of $\mathcal R_X$
in \eqref{eq:evalhilb}, with degrees $\delta_i$ and independent
leading coefficients. Then $C=G B^{-\mathsf t}$ is a basis
matrix of $\mathcal R'$ over the polynomial ring. In fact
pairing any original and dual sections gives a polynomial
divisible by $G$, as one sees from the Taylor coefficients of
orders below $m_z$ at each nonblank $z$. Thus any polynomial
basis matrix $C_0$ constructed as before for $\mathcal R'$
has $B^{\mathsf t}C_0/G$ polynomial. The degrees of
$\det B,\det C_0$ sum to $d\deg G$, since the determinant
degrees equal the sums of the column degrees and the two
codimensions at each original nonblank site add to $d$.
Hence the determinant of the pairing matrix is a nonzero
constant and the matrix has polynomial inverse, proving
the claim. At infinity factor $T^{\delta_i}$ out of the
$i$th column of $B$. The remaining matrix tends to the
invertible leading coefficient matrix, so the columns of
$C$ have degrees $\deg G-\delta_i$ and dual leading
coefficients. At a finite evaluation point $y$ the columns
are likewise dual up to the common scalar $G(y)\ne0$.

For a flag $Z$ write $Z^\vee$ for the flag with negated
weights in the dual basis of a splitting. This is intrinsic
since its upper levels are annihilators of strict upper levels.
The dual evaluation flag is therefore $L_y^\vee-\beta$.
For centered $Z$ one has
$\tr_{U_z^\circ} Z^\vee=\tr_{U_z} Z$ by choosing a basis
adapted to $U_z$ and $Z$. The unmarked terms on both sides
are zero. Duality preserves the centered norm, so uniqueness
of the optimum and the identity $c'=\beta-c$ for the dual
mean codimension give the shifted optimizer $L^\vee-\beta$.
Applying the proved inclusion to the dual configuration
and using dual bases gives $v_i-u_i\le\delta$ in any common
splitting of $L_y,L$ with respective weights $u_i,v_i$.
Together with $u_i-v_i\le\delta$ this proves the left
inclusion and $d_2(L_y,L)\le\delta$. Integrating the
disagreement of two threshold indicators gives exactly this
mean, proving \eqref{eq:wrint}. Also
\[
 \operatorname{Var}(L_y)-V(g)
       =d^{-1}\sum_i (u_i-v_i)(u_i+v_i+1)\le\delta
\]
since $|u_i+v_i+1|\le1$. Finally, the proof of
Lemma~\ref{lem:inftest} works with the weights $m_z/M$ and
the same multiplicities, by the independent congruences at
large degree. Thus $[L_y,F]\ge g(F)=V(g)$, giving the lower
bound in \eqref{eq:wrvar} by expansion of the squared distance.
\end{proof}

For equal multiplicities we may use $\delta\le d/(4m)$.
It is independent of $n$, the field of characteristic zero,
the locations of all the points and the subspaces themselves.
In particular one may take $m$ as large as needed after fixing
$d$. The ratio $d/m$ cannot be discarded when the dimension
has already been sent to infinity at fixed multiplicity.

\begin{cor}\label{cor:wrres}
In the rational situation of Theorem~\ref{th:resflags} let
$\nu_Y$ be the empirical probability distribution of the
actual subspaces $U_z$ for $z\in Y$, including $W$ at the
unmarked points. Put
\[
              \eta_Y=\sum_U|\nu_Y(U)-\nu_X(U)|
\]
over the finite union of their supports. Then the left side
of \eqref{eq:resflags} is bounded, at any depth and prime, by
\begin{equation}\label{eq:wrres}
        \frac{d/2+1}{m}
              +\frac12\sum_Y\frac{|Y|}{n}\eta_Y .
\end{equation}
No condition on the fraction of unmarked points is needed.
\end{cor}
\begin{proof}
Consider two probability distributions $\nu,\nu'$ with
functions $b,b'$ as above, shifted optimizers $L,L'$ and
$\eta=\sum_U|\nu(U)-\nu'(U)|$. We claim
\[
                   L_{\ge t}\subset L'_{\ge t-\eta/2}.
\]
Write $A,B$ for the two sides and suppose
$e=\dim A-\dim(A\cap B)>0$. The function $b$ is
supermodular, since the sum of two intersections with a
fixed subspace is contained in the intersection with their
sum, and dimension itself is modular. Also the change in
$\dim V-\dim(V\cap U)$ from $V=B$ to $V=A+B$ is in $[0,e]$
for each $U$. Thus by the equal total masses, the equality
at levels and strict inequality on a quotient proved above,
\[
 \begin{aligned}
 te/d&\le b(A)-b(A\cap B)\le b(A+B)-b(B)\\
     &\le b'(A+B)-b'(B)+\eta e/(2d)<te/d .
 \end{aligned}
\]
Here the first inequality uses $\tr_{A\cap B}L\ge b(A\cap B)$
and all weights on $A$ being at least $t$. This contradiction
proves the claim, which also holds with roles exchanged.
Consequently the shifted optimizer weights in a common basis
differ pointwise by at most $\eta/2$.

At a given unmarked point concatenate the two inclusions of
\eqref{eq:wrcontain} with this comparison, once in each
direction. The two evaluation flags differ pointwise in
a common splitting by at most $d/(2m)+\eta_Y/2$, which
also bounds the integrated normalized distance.

Passing to the grid $-i/m$ for $0\le i<m$ adds at most
$1/m$. In a common basis for the two evaluation flags each
disagreement interval contains at most its length times $m$
plus one grid points. Finally reduction cannot increase this
distance since it preserves the two individual dimensions
as lengths and the reduced intersection contains the
reduction of the intersection. Sum over the unmarked points
and use $b_Y\le |Y|$. This gives \eqref{eq:wrres}.
\end{proof}

\paragraph{Why equal unmarked fractions do not suffice.}
Fix any prime $p$ and $P=p^a$. Take $n=2sP$ with $s$ a
positive integer, $2p\mid m$ and $d=2$. Leave the first
half of the sites unmarked. On the second half use
$\Q e_1$ if $z\bmod p<u=\lfloor p/2\rfloor$ and $\Q e_2$
otherwise. All heights are zero and every class has unmarked
fraction $1/2$. In the full module each coordinate is
divisible by the product of the $m$-th powers of the factors
at sites requiring the other coordinate. Thus the thresholds
in the index $i$ at which $e_1,e_2$ enter the evaluation
space are $m(p-u)/(2p),mu/(2p)$ respectively. In each
class the marked line enters at zero and the other direction
at $m/2$. Summing the disagreements gives the left side of
\eqref{eq:resflags} exactly
\[
     \frac{u}{4p}\frac{p-u}p+
     \frac{p-u}{4p}\frac u p
            =\frac{u(p-u)}{2p^2}\ge\frac19 .
\]
Indeed the two types of classes have $nu/(2p)$ and
$n(p-u)/(2p)$ unmarked points and the lines stay distinct
after every reduction. This persists as $a$ grows, despite
exact agreement of the rank distributions.

\subsection{Constant conditions on consecutive sites}
\label{sec:casoratian}
\sectionopening{In this subsection, we replace derivatives by finite differences. Proposition~\ref{prop:casoratian} and Corollary~\ref{cor:stepres} give estimates that remain useful at fixed multiplicity.}

\begin{prop}\label{prop:casoratian}
Use $X=\{0,\ldots,n-1\}$ and equal multiplicities $m$, and
suppose the subspace is constant on each of $J$ consecutive
blocks partitioning $X$. In Theorem~\ref{th:wr} one can take
\[
              \delta=\frac d4\min(1/m,J/n).
\]
More generally, if the subspace depends on the block and on
$z\bmod R$ for an integer $R\ge1$, one may replace $J/n$ by
$RJ/n$ in this formula.
\end{prop}
\begin{proof}
Use $R=1$ in the first case. In the proof of
Theorem~\ref{th:wr} replace the Wronskian by the determinant
of the coordinate polynomials at
$T,T+R,\ldots,T+(e-1)R$. It is again nonzero of degree
at most $e(D-e+1)$. In fact a triangular change of basis replaces the
successive shifts by the successive forward differences.
After choosing coordinate polynomials of distinct degrees
$d_i$, the leading coefficient calculation is the same as
before with the additional nonzero factor $R^{e(e-1)/2}$.
Split the blocks into at most $RJ$ chains of step $R$,
one per nonempty residue in each block. Consider one chain
of length $a$ with common $r_z=r$ in \eqref{eq:wrquot}.
For a progression of $e$ consecutive points of step $R$ containing
$j$ points of this chain, the corresponding $j$ vectors, taken
at its initial point, lie modulo the $m$th power of the
local parameter in a fixed subspace of dimension $e-r$.
For each such vector write $v=v_0+v_1$, where $v_0$ has
polynomial coefficients in the fixed subspace and $v_1$ vanishes
to order $m$. Expand the determinant by multilinearity. At least $(j-e+r)_+$
terms of the second kind are needed for a nonzero determinant.
These requirements add over the chains meeting a single
progression because the sets of positions are disjoint.

Sum over all integer starts, including starts before the
first site. With $b=e-r$, each progression contributes
$(j-b)_+$ units for this chain. This counts runs of $b+1$
consecutive chain points wholly in the progression. There are
$(a-b)_+$ such runs, each in exactly $e-b=r$ progressions
of step $R$. Thus the total order contributed is at least
$mr(a-e+r)_+\ge mra-m\lfloor e^2/4\rfloor$. Starts are
distinct field elements in characteristic zero. Summing over
the chains and using \eqref{eq:wrquot} gives
\[
          e(D-e+1)>-mn t e-mRJ\lfloor e^2/4\rfloor .
\]
The same proof applies to the dual marks, which remain
constant on these chains. This proves \eqref{eq:wrcontain}
with $\delta=dRJ/(4n)$ and the other conclusions as before.
\end{proof}

\begin{cor}\label{cor:stepres}
Let the $J$ blocks be as above and assume $\gcd(P,R)=1$ for
$P=p^a\le n$. Replace the index $i$ in
both flags on the left of \eqref{eq:resflags} by
$i+\theta$ for $0\le\theta<1$, taking the floor of the
resulting degree bound. At every positive depth the mean
of the resulting expression over $\theta$ is bounded by
\begin{equation}\label{eq:stepround}
                       \frac{(3d/8+1)RJP}n .
\end{equation}
For the unshifted grid the same bound holds with an additional
$1/m$. In particular at fixed $d,R,J$ the mean tends to zero
as $n/P\to\infty$, uniformly in $m$, the positions of the
cuts and the subspaces used. This includes fixed small primes.
\end{cor}
\begin{proof}
In the progression $Y$ use the affine variable in which
its sites are consecutive integers. Substituting an invertible
affine function preserves all the Taylor vanishing conditions
and the degree. Thus the same proposition applies on $Y$,
with at most $J$ blocks and period $R$.
For each block and residue modulo $R$, the number of its
members in $Y$ differs from $1/P$ times the number in $X$
by at most one. This follows by stepping through the residue
in increments of $R$, which runs through all residues modulo $P$
once per cycle. Writing $n_Y=|Y|$, we obtain
\[
                    \eta_Y\le\frac{RJ+1}{n_Y}
\]
by summing the count errors before merging equal subspaces
and allowing one further unit for $|n_Y-n/P|\le1$.

The two evaluation errors in the proof of
Corollary~\ref{cor:wrres} now contribute at most
$dRJ(1/n+1/n_Y)/4$. After averaging with weights $n_Y/n$
over the $P$ classes this is at most $3dRJP/(8n)$ since
$P\ge2$. The distance between optimizers is at most
$\eta_Y/2$, with weighted mean at most $RJP/n$.
Averaging the shifted grid
is precisely integration over the weight interval $[-1,0]$,
which proves the stated bound. For a fixed grid the possible
additional error bound is $1/m$ by the earlier argument.
\end{proof}

The term for rounding cannot in general be discarded.
Take $d=m=1$, $P=2$, and $U_z=W$ at every site except
$U_0=0$. The full constant polynomials obeying the constraints
are zero, but on the odd class every constant is allowed.
At $i=0$ the unshifted discrepancy is therefore at least
$1/2$ for even $n$, although there are only two blocks.

\subsection{A limit with no bound on dimension}
\label{sec:reslimit}
\sectionopening{In this subsection, we prove Theorem~\ref{th:reslimit} by comparing two grids at an auxiliary prime. The dimension may tend to infinity before the grid size.}

There is another order of limits in which the preceding
Wronskian argument gives no uniform conclusion. We show how
a comparison at a large auxiliary prime resolves the question
for conditions constant on intervals. In particular the
bounds on the residue comparisons of \S\ref{sec:residue}
can be used after a limit in the dimension.

Fix $m=gk$ and a partition of $[0,1)$ into $J$ half-open
intervals. For each positive integer $j$ assign a rational
subspace of $\Q^{d_j}$ to each interval, of height at most
$m d_j$. On $X=\{0,\ldots,n-1\}$ use at $z$ the subspace
assigned to $z/n$. The dimensions $d_j$ can be arbitrary.
For simplicity keep the set of intervals assigned the whole
space fixed, possible on a subsequence. Put
\[
 C_j(n)=\left\langle \frac{D_X(\alpha,l)}{mn d_j}\right\rangle
\]
with the same averaging as in Theorem~\ref{th:resflags}.
By taking a diagonal subsequence assume that
$C(n)=\lim_j C_j(n)$ exists for every $n\ge2$, since every
term is in $[0,1]$.

\begin{thm}\label{th:reslimit}
The function $C(n)$ has a limit as $n\to\infty$.
For any sequence of prime powers $P=p^a\le n$ with
$n/P\to\infty$ and $\log p\ge20g^4$, and any fixed
$g^{-2}\le h\le1$, write $R_j(n,P,h)$ for the left side
of \eqref{eq:resflags} at depth
$H=\lceil h m n/P\rceil$. Then
\begin{equation}\label{eq:reslim}
        \limsup_{n\to\infty}\limsup_{j\to\infty}R_j(n,P,h)
                                    \le 16/g+h .
\end{equation}
\end{thm}
\begin{proof}
In the calculation using $H-1$ for the length of
the Taylor coefficients, no assumption $\epsilon m\ge1$
is necessary. Indeed $H-1\le\epsilon ms$ for all
$\epsilon>0$, and only $H\ge\epsilon ms$ was used when
dividing by $H$. Also $e_{p,H}(A,B)$ is nonincreasing in $H$.
By the proof of \eqref{eq:latticeexcess} it is the average
over $0\le t<H$ of the dimensions over $\mathbf F_p$ of
$p^t D/p^{t+1}D$, for
$D=\Lambda_{A+B}/(\Lambda_A+\Lambda_B)$. Multiplication by
$p$ maps each successive space onto the next, proving this
assertion.

For $s=n/P$ let $C_j^\oplus(n,P)$ denote the analogous
average with $\sum_Y D_Y$ in place of $D_X$. For any
integer $b\ge2$ we have
\begin{equation}\label{eq:rescontinuity}
 |C_j^\oplus(n,P)-C_j(b)|
       \le 4(J+1)(|s-b|+3)/s .
\end{equation}
To see this, put the class with initial element $u$,
$0\le u<P$, in its consecutive integer coordinate $v$ by
$z=u+Pv$. Its site positions for assigning subspaces are
$(v+u/P)/s$. Match these indices with those of the $b$-point
system, which uses $v/b$. There are at most $|s-b|+1$
unmatched indices. At a given partition cut $\xi$ the
indices on different sides lie between $\xi s-u/P$ and
$\xi b$, with at most $|s-b|+2$ possibilities. Thus at most
$E=(J+1)(|s-b|+3)$ indices differ, including omissions.
Under the same degree bound changing these indices changes the dimension by at
most $m d_j E$, by first imposing the common
conditions and then the extra conditions on each side.
Changing the degree bound changes the dimension by at most $2m d_j E$, since
the site and unmarked counts each differ by at most $E$.
This proves the comparison with the unnormalized dimension
of the $b$-point system for each class. Divide by $msd_j$,
average over the classes and account for $|s-b|/s$ from
the normalization to obtain \eqref{eq:rescontinuity}.

For fixed $b$ choose a prime $p=p(n)$ with $n/p\to b$.
Indeed for every fixed $\eta>0$ there is a prime between
$x$ and $(1+\eta)x$ for large $x$, by the estimate for
$\theta$ in Lemma~\ref{lem:scalarcal}. Use the least prime
at least $n/b$. From \eqref{eq:resdrop} and
\eqref{eq:defectlocal}, with $P=p$, for any fixed
$\epsilon\in(0,1]$ we have
\[
 C_j(n)\le C_j^\oplus(n,p)
                 +\epsilon/2+\frac5{\epsilon\log p}.
\]
Use \eqref{eq:rescontinuity}, let $j$ and then $n$ tend to
infinity and finally let $\epsilon\downarrow0$. The result is
\[
          \limsup_n C(n)\le C(b)+12(J+1)/b .
\]
Letting $b$ run through a subsequence giving the lower
limit proves convergence.

Now allow the powers in the theorem and take $b=\lfloor s\rfloor$.
Equation \eqref{eq:rescontinuity} and convergence show that
\[
             \lim_{n\to\infty}\limsup_j
                     |\langle\Delta_p\rangle|=0 .
\]
The unmarked fractions in the residue classes differ from the
full fraction by $O(J/s)$, since in each consecutive block
the count in a class differs from the block size divided by
$P$ by at most one. Therefore Theorem~\ref{th:resflags}
applies for large $n$. At depth $\lceil g^{-2}ms\rceil$,
\[
 \langle E_p+E'_p\rangle
       \le\langle\Delta_p\rangle+\frac{1}{2g^2}
                                     +\frac{10g^2}{\log p}
       \le\langle\Delta_p\rangle+\frac1{g^2}.
\]
This bound still holds at the specified larger depth by
monotonicity. In \eqref{eq:resflags} at that depth use
$\epsilon=h$ for the difference of the graphs. Taking the
indicated upper limits gives
$12/g+h+2(g+1)/g^2\le16/g+h$.
\end{proof}

The proof does not require convergence of the marked
subspaces or a bound for their dimensions, but fixes the
number of partition intervals before $n$ tends to infinity.
It gives the same result for a single configuration repeated
in $j$. For an individual fixed small prime the lower bound
on $\log p$ prevents taking $g$ arbitrarily large here.
The comparison of \S\ref{sec:casoratian} has no such
restriction, but its dependence on the dimension is explicit.
\subsection{Uniform comparison for rational periodic data}
\label{sec:unifres}
\sectionopening{In this subsection, we bound the difference between the polynomial and variational quantities uniformly in the dimension (Theorem~\ref{th:unifres}). Corollary~\ref{cor:unifres} treats the evaluation flags.}

We remove the order of limits and obtain bounds for
every prime power coprime to the period, under a height
hypothesis. The proof uses two prime comparisons, one of them
on a much larger copy of the same configuration. On the large
copy a dimension-dependent estimate is allowed, since the copy
can be enlarged arbitrarily after the dimension has been fixed.

Fix integers $J,R,m,d\ge1$. Partition $[0,1)$ into $J$
half-open intervals and assign to each interval and each
residue modulo $R$ a rational subspace of $\Q^d$.
A grid of length $n$ uses the interval containing $z/n$
and the residue $a+\sigma z\bmod R$, for $0\le z<n$,
where $\sigma$ is a unit modulo $R$. Let $\nu$
assign the length of each interval divided by $R$ to each
of its $R$ entries, merging equal subspaces. Denote its
shifted optimizer by $L_\nu$, defined as in \S\ref{sec:wr}
with these probabilities as weights. For $x\in[0,1]$ write
\[
  A_X(x)=\frac1d\sum_i\left(x-\frac{\delta_i}{mn}\right)_+ ,
    \qquad A_\nu(x)=\frac1d\sum_i(x+v_i)_+ ,
\]
where $v_i$ are the weights of $L_\nu$. Thus $A_X$ is the
piecewise linear interpolation of the normalized dimension
of the polynomial sections with strict degree bound $mnx$,
by \eqref{eq:evalhilb}. The weights $-\delta_i/(mn)$ are
those of $L_y$ at every evaluation point outside the
support, including infinity. We allow very large heights
and use only the empirical average. Set
\begin{equation}\label{eq:unifheight}
   h_X=\max\left(1,\frac{\sum_{z\in X}h(U_z)}{mnd}\right),
                       \qquad w=n/h_X .
\end{equation}
For $u>1$ put
\[
     B(u)=\sqrt{\frac{\varphi(R)}{\log u}}+
             \frac{J}{\log u}+\frac{RJ}{u^{1/3}},
      \qquad \varphi(R)=|(\Z/R\Z)^\times|.
\]

\begin{thm}\label{th:unifres}
If $w\ge2$, the grids just described satisfy
\begin{align}
 \sup_{0\le x\le1}|A_X(x)-A_\nu(x)|&\ll B(w),
                                           \label{eq:unifA}\\
                   d_2(L_y,L_\nu)&\ll\sqrt{B(w)} .
                                           \label{eq:unifL}
\end{align}
The constants are absolute. In particular there is no
dependence on the dimension, the multiplicity, the entries,
the endpoints of the partition or the evaluation point.
\end{thm}

\begin{proof}
Write $\mu$ for the empirical distribution on $X$,
counting each site with mass $1/n$. Its sum of absolute
mass differences from $\nu$ is at most $2RJ/n$. Indeed each
interval contains its length times $n$ sites up to an error
of one, and within it each residue occurs with error at most
one from its share of this count.
By the proof of Corollary~\ref{cor:wrres},
$L_\mu,L_\nu$ differ pointwise by at most $RJ/n$ in a
common basis. We have $A_X(x)\ge A_\mu(x)$ exactly. To see
this at integer $mnx$ use polynomials with coefficients
in the fixed subspace $U=(L_\mu)_{\ge -x}$. Each site
imposes at most $m(\dim U-\dim(U\cap U_z))$ linear
conditions. The normalized section dimension is therefore
at least
\[
       xr(U)+b_\mu(U)=xr(U)+\tr_U L_\mu=A_\mu(x)
\]
by equality at optimizer levels. Between grid points
use linear interpolation and convexity of $A_\mu$.
This proves the required lower bound.

\smallskip\noindent
\emph{Degree cutoffs at an arbitrary real parameter.}
For fixed $x$ let $c=\lfloor mx\rfloor$ and set
$\alpha_z=c+1$ on the first $\lfloor n(mx-c)\rfloor$
sites and $\alpha_z=c$ elsewhere. Thus $0\le\alpha_z\le m$
and $\sum_z\alpha_z=\lfloor mnx\rfloor$. Use $l=0$
in the integral matrix, replacing the order at each pole
$z'$ by $\alpha_{z'}$ and the multiplier at the evaluation
point $z$ by $S^{\alpha_z}$. Clear denominators with
$\prod_z(T-z)^{\alpha_z}$. The coordinates $j<\alpha_{z'}$
still form an identity. For a coefficient $k\ge\alpha_z$
and $z'\ne z$ the new entry is
\[
      (-1)^{k-\alpha_z}
       \binom{e-1}{k-\alpha_z}
           \left(\frac{\rho}{z-z'}\right)^e,\qquad
           e=\alpha_{z'}-j+k-\alpha_z .
\]
Here $1\le e\le m$ because the orders differ by at most one.
Consequently both height bounds used in
Proposition~\ref{prop:splitres} still hold. To change
radius multiply each coordinate $(z,k)$ by
$(\rho'/\rho)^{k-\alpha_z}$, reparametrizing the independent
coordinates by the same scaling. This yields the displayed entries
at the new radius and preserves the subspace constraints
over the rationals localized at $p$. In the Taylor estimate
at the center of a residue class all principal parts still
have pole order at least one. They are evaluated with the
new multipliers by a single linear map for that class, so
the length bound $(H-1)Pd/2$ is unchanged.

The heights enter as follows.
The second bound in \eqref{eq:resheight} becomes
$h(B_X(0))\le m h_X(mnd)$. In \eqref{eq:defectsum}
the numerator $5$ of the bound can therefore be replaced
by $4+h_X/n$, and in \eqref{eq:defectlocal} by $4+h_X/s$.
Here the local height calculation is for the entire direct
sum, so no height bound on individual residue classes is
needed.

Let $P$ be a positive power of $p$, $P\le n$, $s=n/P$,
and write $A_X^\oplus(x)=\sum_Y(|Y|/n)A_Y(x)$ for the
sum over classes. In a class $Y$, $\sum_{z\in Y}\alpha_z$
differs from $mx|Y|$ by at most two. Indeed the number of
sites in the first segment belonging to this class differs
from $n(mx-c)/P$ by at most one, since it is a floor or
ceiling of $\lfloor n(mx-c)\rfloor/P$. Allow another unit
for $\big||Y|-s\big|$. By the Lipschitz bound one for the
functions $A$, Proposition~\ref{prop:splitres} with these
orders now gives, for $0<\epsilon\le1$ and $s\ge h_X$,
\begin{equation}\label{eq:unifsand}
 \begin{split}
 -\frac{\epsilon}2-\frac{5}{\epsilon\log p}-\frac{3}{ms}
     &\le A_X^\oplus(x)-A_X(x)\\
     &\le\frac{\epsilon}2+E_p+\frac{3}{ms},\qquad
 \sum_p\frac{\log p}{P_p}E_p\le\frac{5}{\epsilon}.
 \end{split}
\end{equation}
Here $E_p$ denotes the global excess for the indicated
variable orders. The orders are chosen before the prime,
as required for the last inequality. The sum bound requires only $n\ge h_X$.
The upper bound for $A_X^\oplus(x)-A_X(x)$ also holds without
$s\ge h_X$, since $E'_p\ge0$ in \eqref{eq:resdrop}.
Only the lower bound uses the estimate for $E'_p$.

\smallskip\noindent
\emph{Matching grids.}
By changing the names of the entries in each interval
we may assume $a=0$, $\sigma=1$ on the original grid.
Write $A^\tau(b)$ for $A$ at length $b$ with slope $\tau$
and phase zero, suppressing the fixed $x$. For any grid of
length $n$ and slope $\sigma$, and any $P$ coprime to $R$,
we claim that for every integer $b\ge2$,
\begin{equation}\label{eq:unifmatch}
     |A_X^\oplus-A^{\sigma P}(b)|
                   \ll J\,\frac{|s-b|+R}{s} .
\end{equation}
In the class $z=u+Pv$ with $0\le u<P$ the interval rule
is applied to $(v+u/P)/s$ and the residue rule to
$a+\sigma u+\sigma Pv$. Translate the index $v$ by an
integer $0\le t<R$ with $\sigma Pt\equiv a+\sigma u\bmod R$
and match $v$ with $w=v+t$ in the $b$-grid. Translation and
invertible affine rescaling preserve degree and all Taylor
conditions. The residues now coincide. There are at
most $|s-b|+1+2R$ unmatched sites. At a cut $\xi$, different
interval decisions can only occur for $v$ between
$\xi s-u/P$ and $\xi b-t$, at most $|s-b|+R+2$ indices.
Thus at most $O(J(|s-b|+R))$ site conditions change.
Each change affects a section dimension by at most $md$
by omitting that site's conditions first. The two degree
cutoffs $\lfloor mx|Y|\rfloor$ and $\lfloor mxb\rfloor$
differ by at most $m(|s-b|+1)+1$, each unit contributing at most
$d$ in dimension. After the interpolation errors of at most
$d$ per grid this bounds
$\big||Y|A_Y-bA^{\sigma P}(b)\big|$ by $O(J(|s-b|+R))$.
Average over the $P$ classes, divide by $s$ and use
$0\le A^{\sigma P}(b)\le1$ to obtain \eqref{eq:unifmatch}.

\smallskip\noindent
\emph{Two prime comparisons.}
The assertion is trivial with an absolute constant unless
$w$ is sufficiently large, $\varphi(R)<\log w$ and
$R<w^{1/3}$. With the actual $n,m,d$, the entries, the
partition and $x$ now fixed, take $N$ arbitrarily large.
On $N$ sites make one copy of the pattern for each of the
$\varphi(R)$ slopes $\tau$, with phase zero. Since the entries are
fixed, their finitely many heights have a finite maximum.
For all sufficiently large $N$ the empirical $h_X$ of
each such copy is at most $N$. Consider primes
$q$ in
\[
                 (N/n)w^{1/3}\le q\le (N/n)w^{2/3}.
\]
For sufficiently large $N$ these are all coprime to $R$,
and $\sum_q(\log q)/q\ge(\log w)/4$. Indeed the prime
estimate for $\theta$ used in Lemma~\ref{lem:scalarcal}
and partial summation give $(\log w)/3+o(1)$ for fixed $n$.
Summing the last bound of \eqref{eq:unifsand} over all copies,
some single $q$ has
\[
        E_q^\tau\le\frac{20\varphi(R)}{\epsilon\log w}
                            \quad\text{for all }\tau .
\]
Set $b=\lfloor N/q\rfloor$, so
$n/w^{2/3}-1\le b\le n/w^{1/3}$. Now choose a prime
\[
                    n/b\le p\le(1+1/\log w)n/b .
\]
This is possible uniformly for all large $w$, since
$n/b\ge w^{1/3}$ and the error in the same estimate for
$\theta(u)$ is $O(u/(\log u)^2)$. Hence $p>R$ and
$|n/p-b|\le b/\log w$. Moreover $n/p\ge h_X=n/w$
for sufficiently large $w$, by the lower bound on $b$.
In particular the local excess estimate in \eqref{eq:unifsand}
can be applied on the original grid. On the copy we use
only the global excess estimate.

Take the copy with $\tau=pq^{-1}\bmod R$. The split of the
original grid at $p$ and of this copy at $q$ compare to
the very same grid $A^p(b)$ by \eqref{eq:unifmatch}.
Using first the lower bound and then the upper bound of
\eqref{eq:unifsand} gives
\[
 \begin{aligned}
 A_X
 &\le A^p(b)+\frac{\epsilon}2+\frac{15}{\epsilon\log w}
            +O\left(\frac{J}{\log w}+\frac{RJ}{w^{1/3}}\right)\\
 &\le A^\tau(N)+\epsilon
            +\frac{15+20\varphi(R)}{\epsilon\log w}
            +O\left(\frac{J}{\log w}+\frac{RJ}{w^{1/3}}\right).
 \end{aligned}
\]
Proposition~\ref{prop:casoratian} and the empirical
distribution estimate at the start of the proof show that
\[
                    |A^\tau(N)-A_\nu|\le(d/4+1)RJ/N .
\]
This is where we use the dimension, now fixed. Send $N$ to
infinity and take $\epsilon=\sqrt{\varphi(R)/\log w}$.
This proves \eqref{eq:unifA}, with constants independent of
$x$ even though the prime $q$ could depend on it.

Finally $2\int_0^1(x+t)_+\,dx=(1+t)^2$ for $-1\le t\le0$.
The means of $L_y,L_\mu$ are equal. By \eqref{eq:wrvar},
\[
  d_2(L_y,L_\mu)^2\le\operatorname{Var}(L_y)
          -\operatorname{Var}(L_\mu)
       =2\int_0^1(A_X(x)-A_\mu(x))\,dx\ll B(w).
\]
The estimate on $L_\mu,L_\nu$ now proves \eqref{eq:unifL}.
\end{proof}

\begin{cor}\label{cor:unifres}
Assume $h(U)\le md$ for every entry of the rule of
Theorem~\ref{th:unifres}. Partition
$X$ into residue classes modulo any positive integer $P$
coprime to $R$ with $s=n/P\ge2$. The left side of
\eqref{eq:resflags} is
\begin{equation}\label{eq:unifres}
                   \le 1/m+O(\sqrt{B(s)}),
\end{equation}
in characteristic zero with $\partial_0$ and after reduction
at any prime and any depth. The mean on the shifted grid of
Corollary~\ref{cor:stepres} omits $1/m$.
\end{cor}
\begin{proof}
For a class $Y$ with initial element $u$ and length $n_Y$
use $v=(z-u)/P$. Move each partition cut $\xi$ to
$(s\xi-u/P)/n_Y$, truncated to $[0,1]$. This gives exactly
the class rule at $v/n_Y$, with slope $\sigma P$ and phase
$a+\sigma u$. If an extreme cut moves into the interval,
use $0$ or $1$ for that endpoint instead. Indeed the
first and last actual sites always have positions in $[0,1)$.
Empty intervals may be dropped. Each internal cut moves by
at most $2/n_Y$, giving a change of at most $4J/n_Y$ in
the sum of absolute mass differences. The shifted optimizers
are therefore at distance at most $2J/n_Y$ by the proof
of Corollary~\ref{cor:wrres}. Use \eqref{eq:unifL} on
both grids and the triangle inequality. Since
$n_Y\ge\lfloor s\rfloor\ge2$, $B(n_Y)\ll B(s)$ and
$B(n)\le B(s)$. Hence the two evaluation flags are at
$d_2$-distance $O(\sqrt{B(s)})$ at every common unmarked
point, by affine invariance. The integrated normalized
rank difference is the mean absolute weight difference in
a common basis and is bounded by this distance. The grid
and reduction assertions follow as in Corollary~\ref{cor:wrres}.
\end{proof}

\subsection{Taylor blocks and a restriction on rational realizations}
\label{sec:jetcollapse}
\sectionopening{In this subsection, we compare simultaneous Taylor evaluations on two grids (Theorem~\ref{th:jetcollapse}) and deduce the restriction \eqref{eq:noseparate} on joint rational approximation.}

It is important to allow a growing number of Taylor
coefficients at the evaluation point. This number may even
grow faster than every fixed function of the number of sites.
For two rules that merely permute the residues by units,
we show that such growth still gives no positive asymptotic
separation in the rational model at small height.

Fix one array of entries as in \S\ref{sec:unifres}. Form
two grids of length $n$ with possibly different phases and
unit slopes, using that same array on the same vector space.
Allow the array, the partition points and the dimension to
vary with $n$. For integers $m,t\ge1$ use multiplicity
$M=mt$ in all the conditions, and evaluate at a point $y$
outside the two marked supports. For $0\le i<m$ put
\[
 \mathcal E_i=\left\{
  \big(f^{[0]}(y),\ldots,f^{[t-1]}(y)\big):
      f\in\mathcal R_X,\quad\deg f<(in+1)t
                           \right\}\subset(\Q^d)^t .
\]
Here $f^{[j]}(T)$ is the coefficient of $S^j$ in $f(T+S)$.
Use primes for the second grid. Let $w,w'$ be the respective
parameters in \eqref{eq:unifheight} with $M$ in place of $m$.

\begin{thm}\label{th:jetcollapse}
For $w_0=\min(w,w')\ge2$ one has
\begin{equation}\label{eq:jetcollapse}
   \frac1{mtd}\sum_{i=0}^{m-1}\partial_0(\mathcal E_i,\mathcal E_i')
                  \le\frac3m+O\left(\sqrt{B(w_0)}\right).
\end{equation}
In particular for fixed $J,R$, along any sequence with
$n,m\to\infty$ and a positive lower bound on the left,
some one of the two grids has
\[
           \frac1n\sum_z h(U_z)\gg mtnd
\]
for every sufficiently large term. The implied constant
here can depend on $J,R$ and the lower bound.
\end{thm}
\begin{proof}
Write $Z_i$ for the direct product of $t$ copies of the
ordinary evaluation space at $y$ of sections of degree
$\le int$. We claim that
\[
           \dim Z_i\le\dim\mathcal E_i,\qquad
                         \mathcal E_i\subset Z_{i+1}.
\]
For the first inequality take polynomial lifts of a basis
of the ordinary evaluation space and multiply each by
$(T-y)^j$, $0\le j<t$. The resulting jets are independent
by the triangular form of the Taylor coefficients, and the
degree bound is satisfied. For the second let
$G(T)=\prod_{U_z\ne\Q^d}(T-z)$. For every section $f$
used in the definition of $\mathcal E_i$,
$G(T)^j f^{[j]}(T)$ still satisfies the conditions of
multiplicity $M$, since taking the derivative loses at
most $j$ orders of vanishing modulo each marked subspace.
Its degree is at most
\[
          (in+1)t-1+(t-1)(n-1)\le(i+1)nt.
\]
Since $G(y)\ne0$, this proves the second assertion.

Consequently, by computing twice the dimension of the sum
minus the two dimensions,
\[
 \partial_0(\mathcal E_i,\mathcal E'_i)
  \le\partial_0(Z_{i+1},Z'_{i+1})
       +\dim Z_{i+1}-\dim Z_i+\dim Z'_{i+1}-\dim Z'_i .
\]
The increments contribute at most $2/m$ after summation and
normalization. For the first term observe that
$Z_{i+1}$ uses the level $-(i+1)/m$ of the evaluation flag
with multiplicity $M$. By \eqref{eq:unifL} both evaluation
flags are within $O(\sqrt{B(w_0)})$ of the same $L_\nu$
in $d_2$. The integrated normalized rank difference has
the same bound, and the grid adds at most $1/m$ as in
Corollary~\ref{cor:wrres}. This proves \eqref{eq:jetcollapse}.
The last assertion follows because $B(u)\to0$ at fixed
$J,R$, so $w_0$ must remain bounded.
\end{proof}

\begin{lem}\label{lem:prodapprox}
Let $W\subset(\Q^d)^t$ be a rational space and let $\mathcal G$
be the finite group of signed permutations of the $t$
blocks. Put
\[
    e=\mathbb E_{\gamma\in\mathcal G}
      \frac{\partial_0(W,\gamma W)}{td},\qquad
                   \eta=\frac{h(W)}{t^2d}.
\]
For every $\lambda>0$ there exists a rational $U\subset\Q^d$
with
\begin{equation}\label{eq:prodapprox}
      \frac{\partial_0(W,U^t)}{td}
           +\lambda\frac{h(U)}{td}\le e+\lambda\eta .
\end{equation}
\end{lem}
\begin{proof}
Over all rational subspaces $V$ minimize
\[
    \mathbb E_{\gamma\in\mathcal G}
         \frac{\partial_0(V,\gamma W)}{td}
                    +\lambda\frac{h(V)}{t^2d}.
\]
A bound on this expression bounds the height. In each
dimension the integral exterior product of a saturated
basis has Euclidean norm $\exp h(V)$, by the Gram determinant
formula. There are only finitely many possibilities under
such a bound and the exterior product determines the
subspace, since wedging with it tests membership. Thus
the minimum is attained. The expression is submodular in
$V$, by the volume inequality of \eqref{eq:latticeexcess}
for height and supermodularity of $\dim(V\cap A)$ for
each fixed $A$. The sum and intersection of two minimizers
are therefore minimizers. A minimizer of largest dimension
contains every minimizer, hence is invariant under the
whole group, which preserves the expression. Projecting
onto a single block is half the difference between the
identity and a sign change. Such an invariant space must
therefore be a direct product, with the same factor $U$
in every position by permutation symmetry. Its height is
$t h(U)$. Comparing with $V=W$ proves \eqref{eq:prodapprox}.
\end{proof}

We apply this to limits of rank distances.
Instead of $U_z^t$ one may assign to each entry a rational
subspace $W_z\subset(\Q^d)^t$. For every $z$ and
$0\le r<m$ require
\[
  \big(f^{[rt]}(z),\ldots,f^{[rt+t-1]}(z)\big)\in W_z .
\]
Use the same degree bound and jet images as in
Theorem~\ref{th:jetcollapse}. Retain the full space at
unmarked sites. Suppose that for each fixed grid pair and
fixed $m$ the desired mean distance is a limit of such
distances, using the same assignment on both grids within
each approximation. Allow the dimensions and block lengths
to change. Assume that for every entry the errors $e$
of Lemma~\ref{lem:prodapprox} tend to zero and $\eta\le C$
for a fixed $C$. For a full entry simply keep the full
space. For the others take $\lambda\downarrow0$ so slowly
that $e/\lambda\to0$ for all entries. The products in
\eqref{eq:prodapprox} then have $h(U)\le(C+1)td$ and
normalized rank errors tending to zero.

Under replacement, one linear inverse
image of a subspace changes by at most its rank error,
as seen by projecting modulo the common intersection.
Taking intersections adds at most the sum of the errors,
and evaluation as a linear image is contractive. Thus for
each of the two configurations the normalized jet error is
bounded by $mn$ times the largest normalized entry error.
This vanishes for fixed $m,n$. The approximating products
satisfy Theorem~\ref{th:jetcollapse} with $w_0=n$ whenever
$m\ge C+1$. Consequently the limiting mean distance is
at most
\begin{equation}\label{eq:noseparate}
                   \frac3m+O_{J,R}((\log n)^{-1/4}).
\end{equation}
A joint approximation is needed, since a
distance involves ranks of sums of the two jet images,
which the separate ranks do not determine.

\paragraph{An application to functions on the rational adeles.}
Write $\widehat{\Z}=\prod_p\Z_p$. Let $\Psi$ be a finite-valued
measurable function on $[-1,1]\times\widehat{\Z}$ which
depends on the second coordinate only modulo some fixed $R$.
Suppose that, for Lebesgue measure times Haar probability,
\[
 \operatorname{meas}\mathcal N_\rho=O(\rho)\quad(\rho\downarrow0),\qquad
 \mathcal N_\rho=\{(x,\xi):\exists x'\in[-1,1],\ |x'-x|\le\rho,\
        \Psi(x',\xi)\ne\Psi(x,\xi)\}.
\]
For each residue the function of the real variable has only
finitely many points of failure of local constancy. Indeed,
for any $k$ distinct such points take $\rho$ sufficiently
small that their $\rho$-neighborhoods are disjoint. Each
neighborhood within $[-1,1]$ has length at least $\rho$
and lies in $\mathcal N_{2\rho}$, since arbitrarily
near its center there are two different values. The residue
has mass $1/R$, so $k\rho/R\ll2\rho$. This bounds $k$.
The function is constant between the resulting finitely
many cuts, by connectedness, and may take additional values
at the cuts themselves.

Use a center $(v,\xi)$ with $1/2<|v|\le1$ and suppose that
$\Psi(x,\cdot)$ is the whole space whenever $|x|>1/2$. For an integer
$q\ge1$ and a fixed $u\in\widehat{\Z}^{\times}$, compare the
rules at the points
\[
     (v+j/q,\xi+j),\qquad (v+j/q,\xi+uj),
                 \qquad j\in\Z,\quad |v+j/q|\le1 .
\]
The sites are consecutive, their number is $2q+O(1)$,
and the evaluation point $j=0$ is unmarked in both. Split the
sites at the finitely many cuts over all residues and put
any site exactly on a cut into a singleton block. This uses
a bounded number of blocks uniformly in $q,v,\xi$. After
translating the site origin the two assignments are exactly
of the form considered above, with slopes $1,u\bmod R$.
Each block corresponds to a half-open interval on the
normalized grid.

It follows that a fixed function admitting the joint rational
approximations just described cannot give a positive lower
bound independent of $m$ for the mean distance on all
sufficiently long grids, even along multiples of a prescribed
integer. First choose an allowed $m$ large, then let $q$
tend to infinity in \eqref{eq:noseparate}. This also rules
out such a bound averaged over centers, by the same uniform
estimate, with zero contribution assigned when the center
is outside the reading region $1/2<|v|\le1$. This restriction
does not apply automatically to a lattice with a real-valued
dimension and an abstract height. One would have to relate
its height to ordinary covolumes and approximate the two
jet images in one rational model. No such passage is assumed
in the arithmetic reductions of this paper.

\section{A finite tensor obstruction}
\label{sec:crossfinite}
\sectionopening{In this section, we deduce Theorem~\ref{th:crossbound} from the modular approximation theorem of \cite{ATG}. The obstruction of Corollary~\ref{cor:crossarray} and the integral separation in Proposition~\ref{prop:crossdual} are conditional on this result.}

There is a separate finite problem underlying one construction
of the symmetries considered in \S\ref{sec:bitobstruction}. It asks
whether two equalities on opposite pairs of indices can be
built from shorter shared indices. We use OpenAI's preprint \cite[Thms.~5.8 and~8.1, pp.~16 and~27]{ATG}
without independently verifying its proofs. This gives a bound in terms
of the dimension of the generating space. It will be important
to allow arbitrary rational combinations after approximation.

\subsection{The crossing and its approximations}
\label{sec:r9_crossing}
\sectionopening{In this subsection, we define the tensor $T$ and relate rational spans of integral approximations to rounding of real multiples of $T$ (Lemma~\ref{lem:r9_round}).}

Put $n=2^k$, $k\ge1$, and $[n]=\{1,\ldots,n\}$. Place four
factors $A,B,C,D$ in this cyclic order at the vertices of a
unit square. Consider the integral array
\[
           T_{abcd}=\mathbf1_{a=c}\mathbf1_{b=d}
                              \qquad(a,b,c,d\in[n]).
\]
A shared index of size $q$ between two vertices gives the
tensor $\sum_{i=1}^q e_i\otimes e_i$ at those vertices,
with the other factors trivial. Its weight is the Euclidean
distance between the vertices times $\log_2 q$. In a product
of such tensors group together the factors at each vertex
and add the weights. A restriction applies four separate linear
maps, one at each vertex. In particular $T$ is the product
of two diagonal shared indices, of total weight $2\sqrt2 k$.

Given a finite family $\mathcal F$ of integral arrays put
\[
 \mathcal L_\epsilon(\mathcal F)=
 \operatorname{span}_{\Q}\{V\in\Z^{[n]^4}:
        \exists f\in\operatorname{span}_{\R}\mathcal F,\
                        \|V-f\|_\infty\le\epsilon\}.
\]
In particular the coefficients in the spans are unrestricted.
\begin{lem}\label{lem:r9_round}
For an integral tensor $T$, membership in $\mathcal L_\epsilon(\mathcal F)$ implies that for every
real $\mu$ there exist $V\in\Z^{[n]^4}$ and
$f\in\operatorname{span}_{\R}\mathcal F$ such that
\begin{equation}\label{eq:roundcross}
                 \|\mu T-V-f\|_\infty\le n^4\epsilon .
\end{equation}
Conversely, if \eqref{eq:roundcross} holds with right side $\eta>0$
for all $\mu$, then $T\in\mathcal L_{3\eta}(\mathcal F)$.
\end{lem}
\begin{proof}
Choose a basis of at most $n^4$ integral generators,
expand $\mu T$ in it and subtract the integer parts of the
coefficients times the generators. Approximate each remaining
generator by its real approximation. The discarded integer
combination gives $V$, and the sum of the errors is at most
$n^4\epsilon$ since the fractional parts lie in $[0,1)$.

For the converse use $\mu=2^{-j}$
with integral terms $V_j$, choosing $V_0=T$ and $V_J=0$ for
$J$ so large that $2^{-J}\|T\|_\infty\le\eta$.
Each $V_j-2V_{j+1}$ is a generator at tolerance $3\eta$.
Multiply by $2^j$ and sum for $0\le j<J$ to obtain $V_0=T$.
\end{proof}

\subsection{The modular approximation estimate for the square}
\label{sec:r9_tensor}
\sectionopening{In this subsection, we specialize the modular approximation estimate to a square and prove Theorem~\ref{th:crossbound}.}

We use the following normalization in
\cite[Thm.~1.1, pp.~2--3, (3.2), p.~9, Thms.~5.8 and~8.1,
pp.~16 and~27]{ATG}. On the plane use the pointwise supremum
$P$ of the ordinary logarithmic spectral functionals over
$\C$ with a binary shared index valued at its Euclidean
length. The value of a product of shared indices is its
weight. A restriction cannot increase it. At the four vertices,
\begin{equation}\label{eq:atgsum}
                  P\left(\sum_{j=1}^r F_j\right)
                       \le\max_j P(F_j)+2\log_2 r .
\end{equation}
Indeed, for each functional, exponentiating base two after
dividing by the half-perimeter, here $2$, gives an additive
function on direct sums. The sum is obtained from a direct
sum by sending each of its blocks at each vertex to the
common target factor. Take the supremum after this bound.
Scalars can be included in a single vertex map.

For integers $b\ge0$, $q\ge1$, write
$T=Z+G+L$ with $Z\in2^{-b}\Z$ and $G\in2^q\Z$ entrywise.
Set
\[
 \alpha=\log_2(1+3\|L\|_2/n),\quad
        \beta=\frac{b}{b+q},\qquad \omega=1-\alpha-\beta .
\]
Here $\|\cdot\|_2$ denotes the unnormalized Euclidean norm
of the entries and $\|T\|_2=n$. For $\omega>0$ Theorem~8.1
of \cite{ATG} gives
\begin{equation}\label{eq:atgsq}
       \omega(2\sqrt2 k-P(Z))\le2H(\omega,\alpha,\beta)
\end{equation}
with $H$ the base-two entropy, taking $0\log_2 0=0$.
Indeed Theorem~5.8 there provides the required modular
spectral plane. The two index supports are the diagonals,
both of size two with index sets of size $n$. In the error
bound of Theorem~8.1 take the center of the square as
auxiliary point. The two distances from that center to
each pair of endpoints add to the length of its diagonal.
Thus the geometric excess $\chi$ in that theorem is zero.
The coefficient of the entropy is the half-perimeter $2$.
This verifies \eqref{eq:atgsq} at radix two with field $\C$.
We use the quoted theorems as external results, in particular
the dimension induction in \cite[pp.~34--74]{ATG}.

We will use \eqref{eq:atgsq} with $q=1$, $b=ak$ for a
fixed positive integer $a$. If
$\alpha\le1/(2(ak+1))$, then
\begin{equation}\label{eq:atgsharp}
                      P(Z)\ge2\sqrt2 k-O_a(\log(k+1)).
\end{equation}
Indeed $\omega\ge1/(2(ak+1))$. The entropy is at most
the binary entropy of $1/(ak+1)$ plus $1/(ak+1)$ by
grouping the first two outcomes. It is
$O_a(\log(k+1)/k)$ since $-(1-u)\log(1-u)\le u$
for natural logarithms.

\begin{thm}\label{th:crossbound}
Fix $H_0,\delta\ge0$ and $C>1+\delta/2$. Suppose
$\|F\|_\infty\le n^{H_0}$ for every $F\in\mathcal F$
and the rational span of $\mathcal F$ has dimension
$r\le n^\delta$. Suppose each member is a restriction of
a product of shared indices of weight at most $W$.
If $T\in\mathcal L_{n^{-C}}(\mathcal F)$, then
\[
               W+2\log_2 r\ge2\sqrt2 k-O(\log(k+1))
\]
for sufficiently large $k$, with constants depending only
on $H_0,\delta,C$.
\end{thm}
\begin{proof}
The case $r=0$ is impossible. Choose a basis of $r$ original
arrays and extend it by integral generators to a basis
$V_1,\ldots,V_s$ of $\mathcal L_{n^{-C}}(\mathcal F)$.
Write $V_i=P_i+E_i$ with $P_i$ in the real span of the
original arrays, $\|E_i\|_\infty\le n^{-C}$, taking $E_i=0$
on the first $r$. The rational and real ranks agree by
minors. We claim $s=O(r)$. Choose a fixed integer $M>1$
so large that
\[
                 C(M-1)>H_0+M\delta/2 .
\]
If $s\ge Mr$, restrict the first $Mr$ columns to a nonzero
square minor. Its determinant is a nonzero integer. In this
minor subtract the real combinations $P_i$ of the first $r$
columns for all $i>r$. Bounding the volume of the columns
by the product of their lengths gives
\[
      1\le(Mr)^{Mr/2}n^{H_0r-C(M-1)r}
          \le\left(M^{M/2}n^{M\delta/2+H_0-C(M-1)}\right)^r ,
\]
impossible for large $k$.

Expand $\tfrac12T=\sum_i\lambda_i V_i$. Independently
round each $\lambda_i$ to a neighboring integer $J_i$,
choosing the upper value with probability the fractional
part. Thus $\mathbb E(\lambda_i-J_i)=0$ and its variance
is at most $1/4$. Put
\[
    G=2\sum_i J_iV_i,\quad
    Z_0=2\sum_i(\lambda_i-J_i)P_i,\quad
    L_0=2\sum_i(\lambda_i-J_i)E_i.
\]
Then $T=G+Z_0+L_0$, with $G$ even integral. By independence
\[
               \mathbb E\|L_0\|_2^2
                   \le\sum_i\|E_i\|_2^2\le s n^{4-2C}.
\]
Choose a rounding no worse than this mean. Then
$\|L_0\|_2/n\ll n^{1+\delta/2-C}$.

Write $Z_0$ as a real combination of the $r$ original
basis arrays and round those coefficients to multiples
of $2^{-ak}$, with a fixed integer $a>H_0+\delta+1$.
The result $Z$ has entries in $2^{-ak}\Z$, with
$\|Z-Z_0\|_2/n\le n^{1+\delta+H_0-a}$. Thus for $L=T-G-Z$
both contributions to the relative error decay exponentially
in $k$. Apply \eqref{eq:atgsharp} and then \eqref{eq:atgsum}
to obtain the assertion. There is no restriction on the
sizes of the unrounded coefficients.
\end{proof}

\subsection{A square with small index sets on its diagonals}
\label{sec:r9_square}
\sectionopening{In this subsection, we apply Theorem~\ref{th:crossbound} to the contraction \eqref{eq:crossarray} and obtain Corollary~\ref{cor:crossarray}.}

Consider integral arrays
\begin{equation}\label{eq:crossarray}
       F_{abcd}=\sum_{i,j,l,h,p,q}
         A_{ahip} B_{bijq} C_{cjlp} D_{dlhq},
\end{equation}
with all four factors taking values in $\{0,1\}$. For
some $\theta\in[0,1]$, the index sets for $i,l$ each have
size at most $n^{\theta+\delta}$, those for $j,h$ each have
size at most $n^{1-\theta+\delta}$, and those for $p,q$ each
have size at most $n^\delta$. Different arrays may have
different $\theta$.

\begin{cor}\label{cor:crossarray}
Fix $0<\delta<(\sqrt2-1)/(3+\sqrt2)$ and
$C>1+\delta/2$. At all sufficiently large $k$, for every
family $\mathcal F$ of at most $n^\delta$ such arrays,
\[
                T\notin\mathcal L_{n^{-C}}(\mathcal F).
\]
\end{cor}
\begin{proof}
The entries are bounded by $n^{2+6\delta}$. The four
factor arrays are precisely the four linear maps on the
products of the incident index spaces, by expanding a
product of six shared indices. Ignore any zero array.
The four sides contribute at most $(2+4\delta)k$ and
the diagonals at most $2\sqrt2\delta k$. Thus
\[
       W+2\log_2 r\le \big(2+(6+2\sqrt2)\delta\big)k
\]
with this upper bound on the weight, contradicting
Theorem~\ref{th:crossbound} since the coefficient is
strictly below $2\sqrt2$.
\end{proof}

\subsection{Separation by an integral linear form}
\label{sec:r9_dual}
\sectionopening{In this subsection, we construct an integral linear form that vanishes on the given family and is odd on $T$ (Proposition~\ref{prop:crossdual}).}

There is also an integral linear form with small coefficients
that detects the crossing modulo two. It distinguishes the
absence of an exact representation from an obstruction
stable under rounding.

\begin{prop}\label{prop:crossdual}
For the families and range of $\delta$ in
Corollary~\ref{cor:crossarray}, for every sufficiently large
$k$ there is $h\in\Z^{[n]^4}$ such that
\[
      \|h\|_\infty\le1000kn,\qquad
       \langle h,F\rangle=0\ (F\in\mathcal F),\qquad
       \langle h,T\rangle\equiv1\pmod 2 .
\]
Here $\langle h,F\rangle=\sum_{a,b,c,d}h_{abcd}F_{abcd}$.
\end{prop}
\begin{proof}
Suppose there were no such linear form. Set $M=1000kn$,
$c=\cos(\pi/M)$, $a_j=\sin(\pi j/M)$ for $1\le j<M$
and $a_j=0$ otherwise. Put
\[
                 K(t)=\left|\sum_j a_j\ee(jt)\right|^2 .
\]
The Fourier coefficients of $K$ are nonnegative. The same
holds for $(\cos(2\pi t)-c)K(t)$, since
$(a_{j-1}+a_{j+1})/2-ca_j\ge0$ for every integer $j$ by
the sine addition rule on the support and nonnegativity
elsewhere. Multiply the modified polynomial in the first
factor by the complex conjugate of the original sum to get
the asserted Fourier coefficients. With $D=n^4$ the
polynomial on the $D$-torus
\[
  \left(\sum_{i=1}^D(\cos(2\pi t_i)-c)+D(1-c)\right)
                        \prod_{i=1}^D K(t_i)
\]
therefore has nonnegative Fourier coefficients. Its constant
coefficient is positive from the $D(1-c)$ term, and all
frequencies have supremum norm at most $M$.

Substitute $t=T/2-\sum_{F\in\mathcal F}x_F F$ and integrate
over independent $x_F$ uniform on $[0,1]$. Precisely the
frequencies annihilating all the integral arrays survive,
by integration of integer characters. Their signs from
$T/2$ are all positive by our supposition. The integral
is therefore positive. Some choice of $x_F$ gives
\[
      \sum_i(1-\cos(2\pi t_i))<2D(1-c)\le D\pi^2/M^2 .
\]
Since $1-\cos(2\pi t)\ge8\,\mathrm{dist}(t,\Z)^2$ by
concavity of sine on $[0,\pi/2]$, choosing nearest integers
gives an even integral $G$ such that
\[
            \left\|T-G-2\sum_F x_F F\right\|_2<3n^2/M.
\]
Round the coefficients $2x_F$ to multiples of $2^{-6k}$,
obtaining $Z$. The change in Euclidean norm is at most
$n^{2+\delta+2+6\delta-6}=n^{-2+7\delta}$. Hence
$\|T-G-Z\|_2/n\le1/(200k)$ for all large $k$.
This implies $\alpha\le1/(2(6k+1))$ since
$\log_2(1+x)\le x/\log 2$. Applying \eqref{eq:atgsharp}
with $a=6$ contradicts the same upper bound as in
Corollary~\ref{cor:crossarray}.
\end{proof}

For instance, this linear form alone excludes membership at
tolerance $n^{-6}$, since $n^{-6}\sum_i |h_i|\le1000k/n<1$
for large $k$. Every integral generator would pair with $h$
to give an integer of absolute value less than one.
The finer estimate in Corollary~\ref{cor:crossarray}
uses random rounding and the minor bound instead. These
results supply a finite obstruction. Passing from such an
obstruction to the arithmetic spaces needed for the
automorphic comparisons is an additional problem.

\paperpart{Rank estimates and projections}\label{part:ranks}

\section{Jet conditions at all multiplicities in positive characteristic}
\label{sec:jetpowers}

\sectionopening{In this section, we compare the ranks of jet conditions
at different multiplicities. Theorem~\ref{th:jetpowers} reduces a
uniform bound to finitely many multiplicities by Frobenius descent.
We apply it to tensor powers in Proposition~\ref{prop:jetexample}
and to reduction modulo primes in Theorem~\ref{th:alljettransfer}.
For a fixed family of rational subspaces the congruences
\eqref{eq:rowagreement} restrict these ranks
(Proposition~\ref{prop:fixedrow}). The proof uses a characterization
of projective sequences by rational maps in
Subsections~\ref{sec:projective}--\ref{sec:logdef}.}

At a point $z_i$ we require the first $t$ coefficients of the expansion
of a vector polynomial in powers of $T-z_i$ to belong to one and the
same subspace $U_i$. We work over $\mathbb F_p$ in the descent so that
Frobenius fixes all the subspaces.

For related phenomena in rank two, Teixeira
\cite[Thm.~III, pp.~4 and~\href{https://arxiv.org/pdf/1008.0583v1\#page=21}{21}]{Teixeira} obtains the bound
$(n-2)/q$ for local maxima of certain normalized syzygy
gaps at reduced points with denominator $q>1$ a power of
$p$, for $n$ pairwise coprime linear forms. Our estimate
concerns the whole degree distribution of a module with
arbitrary fixed subspaces at distinct points. We give the
proof directly.

\subsection{Degree gaps and descent}\label{sec:r10_descent}
\sectionopening{In this subsection, we bound the partial sums of the degrees of
a polynomial basis at the gaps in the degree sequence and deduce
uniform estimates for $H_t$ and $d_d(t)/t$ (Theorem~\ref{th:jetpowers}).
We use these estimates in Subsections~\ref{sec:jetexample}
and~\ref{sec:alljettransfer}.}

Let $z_1,\ldots,z_n$ be distinct in $k=\mathbb F_p$, $n\ge2$,
and let $U_i\subset k^d$ be arbitrary subspaces. Choose
surjections $C_i:k^d\to k^{r_i}$ with kernels $U_i$.
For integral $t\ge0$ put
\[
  M_t=\{f\in k[T]^d:C_i f\equiv0
              \pmod{(T-z_i)^t}\text{ for all }i\},\qquad
  V(T)=\prod_i(T-z_i),\qquad R=\sum_i r_i .
\]
The argument of \eqref{eq:evalhilb} works over this field.
Indeed $V^t k[T]^d\subset M_t$, so the leading coefficient
spaces eventually equal $k^d$. Write $f_1,\ldots,f_d$ for
a polynomial basis with independent leading vectors, ordered
by degrees
\[
         d_1(t)\le\cdots\le d_d(t),\qquad
         D_j(t)=\sum_{\ell=1}^j d_\ell(t),\quad D_0(t)=0 .
\]
The Chinese remainder theorem gives $D_d(t)=Rt$. For real
$x$ and $t\ge1$ write
\[
  H_t(x)=\sum_\ell(x-d_\ell(t)/t)_+
       =\max_{0\le j\le d}\{jx-D_j(t)/t\}.
\]
Thus for $w=tx$ a nonnegative integer, $t H_t(x)$ is the
kernel dimension of the simultaneous conditions on polynomials
of degree strictly less than $w$.

\begin{thm}\label{th:jetpowers}
Fix an integer $A\ge1$. Put $\gamma=(n-2)/A$. For every
$t\ge1$ the following assertions hold.
\begin{enumerate}
\item At every $j$ with $d_{j+1}(t)-d_j(t)>\gamma t$ we have
\begin{equation}\label{eq:jetprefix}
           D_j(t)/t\ \ge\ \min_{1\le a\le A}D_j(a)/a .
\end{equation}
This inequality holds also at $j=0,d$.
\item For every real $x$,
\begin{equation}\label{eq:jetuniform}
    H_t(x)\le\max_{1\le a\le A} H_a(x)
                            +\tfrac\gamma2\lfloor d^2/4\rfloor.
\end{equation}
Writing $B=\max_{1\le a\le A}d_d(a)/a$, one has
\begin{equation}\label{eq:jetmax}
            d_d(t)/t\le B+\tfrac12(d-1)\gamma .
\end{equation}
\item For every power $q$ of $p$, $d_j(qt)=q d_j(t)$
for all $j$. Thus each of the values $H_a(x)$ in \eqref{eq:jetuniform}
recurs at arbitrarily large multiplicities.
\end{enumerate}
\end{thm}

\begin{proof}
First, a degree observation. If $L\subset k[T]^d$ is a
free submodule of rank $j$, write $\deg L$ for the largest
degree of the maximal minors of a basis matrix. A change of
basis multiplies the exterior product by a nonzero constant.
For $L\subset M_t$ we have
\begin{equation}\label{eq:jetmin}
              \deg L\ge D_j(t).
\end{equation}
Indeed expand the exterior product in the wedges of the
$f_\ell$. Their leading vectors are independent in the exterior
power, so terms of largest degree cannot cancel. Equality is
attained for the submodule generated by the first $j$ basis
elements. A submodule of $k[T]^d$ is free by projecting
onto one coordinate, lifting a generator of the image ideal
if nonzero and applying induction to the kernel. Also if
$L'\subset L$ has finite codimension
then $\deg L'=\deg L+\dim_k(L/L')$. In a basis of $L$ the
same projection procedure gives a triangular basis matrix
for $L'$. The degrees of the diagonal entries add both to
the degree of its determinant and to the codimension, by
successive polynomial division.

For part 3 raise each column of a reduced basis of $M_t$
to the $q$th power entrywise. The columns belong to $M_{qt}$,
because all $C_i$ have entries in the prime field. The
independent leading vectors remain independent and the degrees
add to $qRt$. Thus the inclusion is an equality by the
codimension formula. This proves part 3.

We prove \eqref{eq:jetprefix}. The endpoints are immediate.
Fix an interior $j$ as there and abbreviate $d_i(t)$ by $d_i$.
Let $S$ be the span of the first $j$ columns over $k(T)$.
Take $q$ the smallest power of $p$, including $1$, at least
$t/A$. We claim that $S$ has a basis over $k(T)$ with entries
in $k(T^q)$.

Write $\partial_T^{[a]} f$ for the coefficient of $Z^a$ in
$f(T+Z)$, using a formal series for rational functions.
The product rule is convolution of coefficients. Expanding
$f(T+Z+W)$ gives
\[
  \partial_T^{[a]}\partial_T^{[b]}
                  =\binom{a+b}{a}\partial_T^{[a+b]}.
\]
If some derivative of order below $q$ does not preserve $S$,
let $u$ be the least such order. It is a power of $p$.
Indeed if $u=p^e v$ with $p\nmid v$ and $v>1$, the coefficient
of $X^{p^e}$ in $(1+X)^u=(1+X^{p^e})^v$ is nonzero in $k$,
so the order $u$ derivative is a multiple of a composition of
two lower ones. Thus $u<t/A$. By the product rule some
$f_i$ with $i\le j$ has $\partial_T^{[u]}f_i\notin S$.
We have
\[
           V^u\partial_T^{[u]}f_i=\sum_{\ell=1}^d h_\ell f_\ell,
                         \qquad h_\ell\in k[T],
\]
since the derivative lowers each order of vanishing by at
most $u$ and hence the left side lies in $M_t$.

To estimate the coefficients for $\ell>j$ at infinity,
write $x=1/T$ and $g_i=x^{d_i}f_i(1/x)$, using this definition
for all columns. The matrix with columns $g_i$ is invertible
over $k[[x]]$ by independence of the leading vectors.
In the following congruences, equality modulo $S$ permits
discarding the first $j$ columns. The product rule gives
$\partial_T^{[u]}f_i\equiv T^{d_i}\partial_T^{[u]}g_i$
modulo $S$, regarding $g_i$ as a function of $1/T$.
The change of variable $T\mapsto T+Z$ replaces $x$ by
$x-x^2 Z+x^3 Z^2-\cdots$. Consequently the order $a$
derivative in $T$ is $(-x^2)^a$ times the order $a$
derivative in $x$ plus a combination of lower ones. The
triangular change is invertible over $k(T)$. All orders below
$u$ in either coordinate preserve $S$, and therefore
\[
          \partial_T^{[u]} f_i
             \equiv T^{d_i}(-x^2)^u\partial_x^{[u]}g_i
                                               \pmod S .
\]
The last derivative is regular at $x=0$. Applying the inverse
matrix and multiplying by $V^u$, of pole order $nu$, shows
that $h_\ell T^{d_\ell}$ has pole order at most
$d_i+(n-2)u$ for $\ell>j$. As this is strictly smaller than
$d_{j+1}$, the corresponding $h_\ell$ are all zero. This
contradiction proves stability under every order below $q$.

Choose $j$ coordinates inducing an isomorphism $S\to k(T)^j$,
and take the basis matrix of $S$ projecting to the identity.
Each column of each derivative of order $1,\ldots,q-1$ belongs
to $S$ and projects to zero, hence is zero. Each entry belongs to $k(T^q)$. Indeed any rational
function is uniquely $\sum_{b<q}T^b h_b(T^q)$ with $b\ge0$,
by making the denominator a $q$th power and separating
exponents. The derivative of the largest index $b$ with
$h_b\ne0$ equals $h_b(T^q)$ for $b<q$. This proves the claim.

Write the matrix as $B_0(T^q)$ and $S_0$ for the rational
span of $B_0(T)$. Put $L_0=S_0\cap k[T]^d$ and write $B(T)$
for a polynomial basis matrix of $L_0$. Then $B(T^q)$ is
a polynomial basis matrix for $S\cap k[T]^d$. In fact, by
the same separation of exponents, a polynomial vector
$\sum_{b<q}T^b v_b(T^q)$ is in $S$ exactly when all $v_b$
belong to $S_0$. This follows from defining equations
for $S_0$ after substitution of $T^q$ for $T$.

We compute the degree of $S\cap M_y$ for integral $y\ge0$.
At $z_i$, diagonalize the matrix $C_i B(T)$ over
$k[[T-z_i]]$ by changes of bases in the source and target.
At each step, move a nonzero entry of least order to the first
diagonal position and divide by its unit. Since it divides all
entries, we can make the other entries with either index one
zero and continue on the smaller matrix. Let
$c_{i,l}$ be the orders of the resulting nonzero entries.
After substitution of $T^q$, the corresponding orders
are $q c_{i,l}$, since $T^q-z_i=(T-z_i)^q$. Hence
\begin{equation}\label{eq:jetdegree}
       \deg(S\cap M_y)
       =q\deg L_0+\sum_{i,l}(y-q c_{i,l})_+ .
\end{equation}
Indeed the degree of the initial lattice is multiplied by
$q$ on substitution. Each diagonal entry adds the indicated
number of independent coefficient conditions. They can be
counted separately by reducing the changes of basis modulo
$(T-z_i)^y$ and using the Chinese remainder theorem for the
coefficient vectors of $B(T^q)$.

The right side is affine on each interval $[aq,(a+1)q]$
and at $aq$ equals $q\deg(S_0\cap M_a)$ by the same formula
without substitution. By \eqref{eq:jetmin}, for $0\le a\le A$
this is at least $aq\min_{1\le b\le A}D_j(b)/b$, including
$a=0$ by nonnegativity. Interpolate to $t\le Aq$.
Since $S\cap M_t$ has exactly the first $j$ columns as a
basis, this is \eqref{eq:jetprefix}.

Finally place breaks at the endpoints and all indices of
\eqref{eq:jetprefix}. For consecutive breaks $a,b$ and
$a<j<b$ the sequence $F_j=jx-D_j(t)/t$ has second differences
at least $-\gamma$. Therefore
$F_j-\gamma(j-a)(b-j)/2$ is convex on this interval and
is bounded above by its larger endpoint value. At each
endpoint use \eqref{eq:jetprefix}. This gives
\eqref{eq:jetuniform}. If $a$ is the last break before $d$,
then
\[
       \frac{D_d(t)-D_a(t)}{t}\le(d-a)B .
\]
The successive normalized degrees in this last block have
gaps at most $\gamma$. The largest differs from their average
by at most $(d-a-1)\gamma/2$. This proves \eqref{eq:jetmax}.
\end{proof}

Two refinements are useful. A common kernel can be removed
before applying the estimates. Indeed the module splits off
a free summand of degree zero of dimension $\dim\bigcap_i U_i$
by a constant complement, so it suffices to work in dimension
at most $\sum_i r_i$. Also for the same $q$ chosen in the
proof one can use the polygon of the two adjacent multiplicities
$\lfloor t/q\rfloor,\lceil t/q\rceil$ in place of a minimum
over the full range in \eqref{eq:jetprefix}. At multiplicity
zero use $D_j(0)=0$ before interpolation. In particular if
$p>t$ one can work with $q=p$ and multiplicity one alone, with
the degree gap threshold $n-2$, since the only power of $p$ strictly below $p$ is $1$.

\subsection{A simultaneous example for tensor powers}
\label{sec:jetexample}
\sectionopening{In this subsection, we apply Theorem~\ref{th:jetpowers} to powers of
the covector $(1,z^m)$. Proposition~\ref{prop:jetexample} gives
surjectivity simultaneously for all multiplicities. We also compare
the ranks for $t=2$ and $t$ a power of $p$, and return to
\eqref{eq:jetmap} in Subsection~\ref{sec:fixedrow}.}

Let $k=\mathbb F_p$ and fix integers $n\ge2$, $h\ge2$.
Set $b=\lceil n/h\rceil$. Take $m\ge b$ prime to $p$.
Consider the covectors
\[
             C(z)=(1,z^m,z^{2m},\ldots,z^{(h-1)m}).
\]
These covectors also describe the conditions on the tensor space
$(k^2)^{\otimes(h-1)}$ obtained from the single covector
$(1,z^m)^{\otimes(h-1)}$. Group tensor coordinates by the
number of second basis vectors, adding their coefficients.
The resulting map to $k^h$ is onto, even in small characteristic
since one can choose a single tensor in each group.

\begin{prop}\label{prop:jetexample}
Choose $z_1,\ldots,z_n$ independently uniformly in $k$.
For any integer $A\ge1$, except on a set of probability at most
\begin{equation}\label{eq:jetprob}
          \frac np\sum_{a=1}^A a\big((h-1)m+ab\big),
\end{equation}
the nodes are distinct and the map
\[
 f\longmapsto\big(C(z_i)f(T)\bmod (T-z_i)^t\big)_{i=1}^n
\]
on $h$-component polynomials of degree strictly below $w$
is onto the direct sum of the $n$ residue spaces, simultaneously
for every integer $t\ge1$ and integer
\[
                  w\ge t\left(b+\frac{(h-1)(n-2)}{2A}\right).
\]
The same assertion holds with the tensor covectors.
\end{prop}

\begin{proof}
For $1\le a\le A$ first take $t=a$ and $w=ab$. The equations
are indexed by $i$ and $0\le l<a$. For component $j$
starting at zero and monomial $T^e$ the entry is zero if
$e<l$ and otherwise
$\binom el z_i^{jm+e-l}$. In particular one differentiates
the monomial alone, keeping $C(z_i)$ fixed.

Over an algebraic closure choose $h$ distinct nonzero values
$v_j$. Assign the $n$ nodes to $h$ groups of at most $b$ nodes
each, and in group $j$ choose distinct $m$th roots of $v_j$.
There are $m$ choices since $p\nmid m$. The resulting $h$
possible covectors form a Vandermonde basis, so a constant change
of coordinates reduces the problem to separate scalar
interpolations, each with at most $ab$ conditions. These are
onto by the Chinese remainder theorem and division by the
product of the corresponding powers. Hence some maximal minor
is a nonzero polynomial of degree at most
$na((h-1)m+ab)$ in the $n$ nodes. The vanishing probability
of a nonzero polynomial of total degree $D$ is at most $D/p$.
Indeed for degree $e$ in the last variable its leading
coefficient vanishes with probability at most $(D-e)/p$
by induction, and otherwise at most $e$ choices remain.
A union bound proves \eqref{eq:jetprob}. Repeated nodes
already prevent surjectivity at $a=1$.

For distinct nodes the rank at $t=a$ and degree bound $w$
is $\sum_{\ell=1}^h\min(w,d_\ell(a))$ by the kernel formula.
The full rank is $na=\sum_\ell d_\ell(a)$, so these surjectivity statements
give $d_h(a)\le ab$ for all $a\le A$. Now
\eqref{eq:jetmax} applies. The same rank formula at $t$
proves the assertion.
\end{proof}

\paragraph{Choice of scale.}
This gives a lower rank estimate of the required size
in the model, as follows. Fix $D,\eta>0$ and
$0<\delta<s<\min(D,1)$ with $\delta<\eta$. Set
\[
 k_0=\lfloor D/\delta\rfloor,\qquad h=k_0+1,\qquad
 N=\lceil n/(k_0\delta)\rceil,\qquad m=\lfloor\delta N\rfloor .
\]
For all sufficiently large $n$ we have $m\ge\lceil n/h\rceil$
and $D-\eta<n/N\le D$. Choose the fixed integer
$A>(h-1)k_0\delta/(2(s-\delta))$. Then for all sufficiently
large $n$ the width $w=\lfloor sNt\rfloor$ suffices for
all $t\ge1$. Indeed $b/N\to k_0\delta/h<\delta$ and
$(n-2)/N\to k_0\delta$, so $sNt$ exceeds the lower bound
on $w$ by at least one for large $n$. Take $p$ to infinity after fixing
$n$. The probability in \eqref{eq:jetprob} tends to zero.

More explicitly take $\mathcal W$ to be the vector
polynomials of degree below $Nt$ with $2^{k_0}$ tensor
coordinates, and $\mathcal P$ the subspace of degree below
$w$. Let $A_i\subset\mathcal W$ be the kernel of the $i$th
tensor jet condition. Its codimension is $t$, by using the
first coordinate. Equivalently it is the sum of the space
of vectors vanishing to order $t$ at the node and the
space of polynomials with coefficients in the kernel of the
tensor covector. This follows by Taylor expansion. The latter
kernel in the tensor space is itself the sum obtained by
inserting the kernel of $(1,z_i^m)$ in one factor at a time,
as is seen in a basis adapted to this line. Consider
\begin{equation}\label{eq:jetmap}
 \mathcal P\oplus\bigoplus_i A_i\longrightarrow\mathcal W^n,
                  \qquad (v,(v_i))\longmapsto(v+v_i)_i .
\end{equation}
Its rank equals $\sum_i\dim A_i$ plus the rank of the
simultaneous jet map, by quotienting by $\bigoplus_i A_i$.
Consequently for all sufficiently large $n$ and then
sufficiently large $p$ one has
\[
        \mathbb E\left[
          \frac{\operatorname{rank}\eqref{eq:jetmap}}{\dim\mathcal W}
                    \right]\ge n\left(1-\frac1{N2^{k_0}}\right)
                     +\frac{D-\eta}{2^{k_0}} .
\]
Indeed on the good event the second summand before taking
expectations is $n/(N2^{k_0})$, and it is nonnegative otherwise.
The estimate permits choosing $t$ even after seeing the nodes.

\paragraph{A failure of the corresponding upper estimate.}
Write $\mathcal R(t,w)$ for the simultaneous jet rank
alone for integral $w$, using the same covectors but allowing arbitrary sample
sizes without the restriction $m\ge\lceil n/h\rceil$.
At $t$ a power
of $p$, for distinct nodes and $w\ge mt$,
\begin{equation}\label{eq:jetfrobr}
              \mathcal R(t,w)=\min(nt,w+(h-1)mt).
\end{equation}
In fact $T^t\equiv z_i$ modulo $(T-z_i)^t$ in the prime
field. Hence one may replace $z_i^{jm}$ by $T^{jmt}$.
The monomial intervals of the resulting polynomial sum
cover all degrees below $w+(h-1)mt$, and scalar interpolation
gives the formula.

For $t=2$ with $p$ odd, $p\nmid m$, distinct nonzero nodes
and $w\ge2m$, the rank is $2n$ whenever
\[
                         n\le(h-1)m+w-2m .
\]
Indeed multiply the first derivative equation at each node by
$z_i$. For every exponent $m\le e<(h-1)m+w-m$ there are two
adjacent choices of $j$ for which $0\le e-jm<w$. This follows
by covering the interval by consecutive overlaps of the
monomial intervals. Their two columns on node $i$ are
$z_i^e(1,e-jm)$ for those choices of $j$. They yield separately
the two coordinate directions with coefficient $z_i^e$ since
the difference of the second entries after division by $z_i^e$
is a unit. The consecutive powers give a Vandermonde system
in each direction.

For example fix $h=9$, $N=16m$, $\delta=1/16$, $D=1/2$,
$s=7/32$ and $A=13$. At $n_0=8m$ nodes we have
$m\ge\lceil n_0/h\rceil$ and
$\lceil n_0/h\rceil+8(n_0-2)/26<7m/2$ for large $m$.
Thus the preceding proposition applies with
$w=\lfloor sNt\rfloor$ for large $m$ and then large $p$.
Increase the sample to $n=12m$ with the covectors and $N$ fixed.
At $t=2$ we have $w=7m$ and, for $p>12m$ and distinct
nonzero nodes, the rank is $24m$, while the right side of
\eqref{eq:jetfrobr} is $23m$.

Thus even simultaneous surjectivity below a threshold
does not establish the upper estimate beyond that threshold.
We have not identified these fixed polynomial covectors
with the arithmetic covectors at neighboring lattice points. Such an
identification would in particular have to respect all relations
involving a change of the lattice basis.

\subsection{Reduction modulo primes of sampled rational subspaces}
\label{sec:rowtransfer}
\sectionopening{In this subsection, we bound the decrease in rank on reducing a
family of rational subspaces modulo the prime used to sample the
indices (Proposition~\ref{prop:rowtransfer}). We use the same
sampling in Theorem~\ref{th:alljettransfer}.}

We use the saturated lattices and heights of Section~\ref{sec:dettransfer}.

\begin{prop}\label{prop:rowtransfer}
Fix integers $2\le Y<Y'$, $n,d\ge1$ and rational subspaces
$P,A_z\subset\Q^d$ for $0\le z<Y'$. They may depend on
$Y,Y'$, but are chosen before the prime. Put
\[
        C=\frac{h(P)+n\max_z h(A_z)}d+\frac12\log(n+1).
\]
For $\mathbf z=(z_1,\ldots,z_n)$ let $r_{\mathbf z}$ be
the rank of $P\to\bigoplus_i\Q^d/A_{z_i}$ and
$r_{p,\mathbf z}$ the analogous rank after reduction modulo
$p$. Then
\begin{equation}\label{eq:rowtransfer}
  0\le\sum_{Y\le p<Y'}\frac{\log p}p
     \mathbb E_{\mathbf z\in\{0,\ldots,p-1\}^n}
       \frac{r_{\mathbf z}-r_{p,\mathbf z}}{d}
       \le\frac{(1+n)C}{Y},
\end{equation}
where sampling is uniform with replacement and $p$ runs
over primes.
\end{prop}

\begin{proof}
For a fixed tuple put $X=P\oplus\bigoplus_i A_{z_i}$
and use the integral linear map
\[
 F:(\Q^d)^{n+1}\longrightarrow(\Q^d)^n,\qquad
           F(v,(w_i))=(v+w_i)_i .
\]
As in \eqref{eq:jetmap}, the rank on $X$ is
$r_{\mathbf z}+\sum_i\dim A_{z_i}$. The same identity holds
after reduction, with unchanged dimensions of the $A_{z_i}$.
Let $I_{\mathbf z}$ denote the index of the image of the
saturated lattice of $X$ in the saturated lattice of $F(X)$.
The rank drop is nonnegative and contributes at least its
size to the valuation of this index. Indeed the two lattices
have the same rank and the target is a direct summand of
the integral ambient lattice. In a basis for that target
the determinant of a basis of the image has absolute value
$I_{\mathbf z}$. If the rank drops by $r$, choose a basis of the target
modulo $p$ in which the last $r$ coordinates vanish on the image.
Lift the change of basis to a matrix invertible at $p$.
Expansion of the determinant gives $p^r\mid I_{\mathbf z}$.

We claim $\log I_{\mathbf z}\le dC$. Extend a basis of the
saturated kernel lattice in $X$ to a lattice basis of $X$.
Projecting the extra vectors orthogonally off the kernel
gives volume
$\exp(h(X)-h(X\cap\ker F))\le\exp h(X)$, by factoring
the full volume. Those vectors map to a basis of the image
lattice. The volume expansion under $F$ in any dimension
is at most $(n+1)^{d/2}$. In fact
$FF^{\mathsf t}=(I_n+\mathbf1\mathbf1^{\mathsf t})\otimes I_d$
has $d$ eigenvalues $n+1$ and the rest one, so the product
of any number of singular values has that bound. The assertion
about volumes follows by diagonalizing in orthonormal bases
and taking exterior powers. Finally the saturated target
lattice has volume at least one and
$h(X)=h(P)+\sum_i h(A_{z_i})$. This proves the claim.

Interchange the tuple and prime sums in \eqref{eq:rowtransfer}.
For a tuple with $j=\max(Y,1+\max_i z_i)$, every contributing
prime has $p\ge j$, so its total contribution over all primes
is at most $j^{-n-1}(\log I_{\mathbf z})/d$. There are $Y^n$
tuples with $j=Y$ and at most $n j^{n-1}$ with any given
$j>Y$. Thus the bound is
$C(Y^{-1}+n\sum_{j>Y}j^{-2})\le(1+n)C/Y$.
\end{proof}

The estimate extends to a depth $u_p>0$. In local
integral bases diagonalize the inclusion of the two lattices
in the proof at $p$ by the least-valuation pivot procedure.
Replace the rank drop by
$\sum_i\min(1,a_i/u_p)$, where $a_i$ are the valuations of
the diagonal entries. This is the original drop for $u_p=1$,
and for integral $u_p$ it is the decrease in normalized length
modulo $p^{u_p}$, by counting each diagonal image. Since each
$a_i$ is a nonnegative integer, the new summand is at most
$\mathbf1_{a_i>0}$. Thus the same estimate
\eqref{eq:rowtransfer} holds for every positive depth.
In particular for bounded $n$ a logarithmic bound on $C$ in
$Y$ suffices. The proof keeps the dependence on the sampled
residues inside the determinant and does not require uniform
smallness at each prime. It gives no estimate if the
subspaces are allowed to depend arbitrarily on the prime
itself.

\subsection{A uniform bound for the decrease in rank}
\label{sec:alljettransfer}
\sectionopening{In this subsection, we combine the determinant estimate of
Subsection~\ref{sec:rowtransfer} with the descent of
Theorem~\ref{th:jetpowers} to bound the decrease of the infimum
of the normalized ranks, uniformly in the degree bound
(Theorem~\ref{th:alljettransfer}).}

Allow the rational subspace
$U_z\subset\Q^d$ to be any function of an integer
$0\le z<2Y$, fixed before the prime, and suppose
$h(U_z)\le H$. Choose $p\in(Y,2Y)$ and sample $n\ge2$ nodes
as in Proposition~\ref{prop:rowtransfer}. On a tuple of distinct
nodes consider the jet systems for its $U_{z_i}$, first over
$\Q$ and then for their reductions over $\mathbb F_p$.
For $K=\Q,\mathbb F_p$ put
\[
        F_K(x)=\frac1d\sup_{t\ge1} H_t^K(x),
\]
using the notation of Theorem~\ref{th:jetpowers}. Equivalently,
$x-F_K(x)$ for $x\ge0$ is the infimum of the ranks of
the jet maps divided by $td$ at degree cutoff $tx$, with
linear interpolation between integral cutoffs. At a fixed
finite $t$, the knots of $H_t^K$ are all on this grid.
Define
\[
    E_p(\mathbf z)=\sup_{x\in\R}
          \big(F_{\mathbb F_p}(x)-F_\Q(x)\big)
\]
on distinct tuples, setting $E_p=0$ on the omitted tuples.

\begin{thm}\label{th:alljettransfer}
For every integer $A\ge1$ one has $F_{\mathbb F_p}\ge F_\Q$
on distinct tuples and
\begin{align}
 \sum_{Y<p<2Y}\frac{\log p}p\,\mathbb E E_p
 &\le \frac{(n-2)\lfloor d^2/4\rfloor\log 2}{Ad}
       +\frac{A n(1+n)}Y
          \left(\frac Hd+\frac12\log(An)+An\log(4Y)\right).
                                        \label{eq:alljettransfer}
\end{align}
In particular for fixed $n,d$ and $H=O(\log Y)$ the left
side is $O((\log Y/Y)^{1/3})$.
\end{thm}

\begin{proof}
Let $C_z$ be the matrix of linear forms given by a basis
of $U_z^\perp\cap\Z^d$. These forms remain independent modulo every prime
by saturation. They have common kernel the reduction of
$U_z$ by inclusion and dimension. Their exterior product
has Euclidean norm $\exp h(U_z)$. Indeed a basis wedge of
a saturated lattice is primitive as it extends to a basis
of the ambient lattice. The map on exterior powers sending
a wedge of coordinate vectors to the signed wedge on the
complement preserves length and takes a basis wedge of
$U_z$ to the line of basis wedges of $U_z^\perp$. This
last assertion follows by pairing with complementary
wedges via the determinant in an orthonormal basis adapted
to $U_z$. The two primitive integer vectors on this line
agree up to sign.

Fix $1\le a\le A$. For a distinct integer tuple use the
integral matrix of the jet map at $t=a$, degree strictly
below $an$, ordered by increasing monomial degree in the
source. Its blocks of equations are
\[
  \left(\binom el z_i^{e-l}\right)_{0\le e<an}\otimes C_{z_i},
                     \qquad 1\le i\le n,\quad 0\le l<a ,
\]
where entries with $e<l$ are zero. The map is surjective
over $\Q$ by interpolation. Take columns in order, retaining
each that increases the rank over $\Q$.
Let $D_{a,\mathbf z}$ be the nonzero determinant of the
retained columns, or one when the target is zero. The
retained columns among the first $j$ form a rational basis of
the span of those $j$ columns. If reduction lowers the rank of
the first $j$ columns by $r$, it lowers the rank of the full
retained square matrix by at least $r$, since each further
column increases rank by at most one.

Consequently
$p^r\mid D_{a,\mathbf z}$. This works simultaneously for
every cutoff. At and beyond $an$ both ranks are full on
tuples distinct modulo $p$. Interpolation therefore gives
\[
    0\le H_a^{\mathbb F_p}(x)-H_a^\Q(x)
                  \le \frac{v_p(D_{a,\mathbf z})}{a}
                     \qquad(x\in\R).
\]
The sign for every other multiplicity follows from the
same argument and gives the claimed sign for the suprema.

The first tensor factor in each block has norm
at most $\sqrt{an}(4Y)^{an}$ by the binomial theorem.
Before projection to the retained columns, the volume of
the $r_i$ covectors in a block equals the norm of that factor
raised to the power $r_i$ times $\exp h(U_{z_i})$.
Projection cannot increase it. Multiplying the block bounds,
since orthogonal projection off the preceding covectors can only decrease volume,
gives
\[
  \frac{\log|D_{a,\mathbf z}|}{ad}
     \le n\left(\frac Hd+\frac12\log(An)+An\log(4Y)\right).
\]
Apply \eqref{eq:jetuniform} on the residue side. Subtract
$F_\Q(x)$, bounding it from below by the supremum over
$1\le a\le A$ at that same $x$. Dividing the finite defects
by $d$ and using the sum as an upper bound for the maximum
yields
\[
   E_p(\mathbf z)\le
      \frac{(n-2)\lfloor d^2/4\rfloor}{2Ad}
       +\sum_{a=1}^A\frac{v_p(D_{a,\mathbf z})}{ad}.
\]
For the first term use
$\sum_{Y<p<2Y}(\log p)/p\le2\log 2$.
Indeed the primes $Y<p<2Y$ divide $\binom{2Y}Y\le4^Y$.

For the remaining terms interchange prime and tuple sums
as in \eqref{eq:rowtransfer}, omitting tuples with repeated
entries throughout. Each $a$ contributes at most the displayed
bound for $\log|D_{a,\mathbf z}|/(ad)$ times $(1+n)/Y$.
This proves \eqref{eq:alljettransfer}. Take
$A=\lfloor(Y/\log Y)^{1/3}\rfloor$ for the stated rate.
\end{proof}

The probability of repeated nodes is at most $\binom n2/p$.
The estimate compares the worst normalized ranks on the two
sides. Over $\mathbb F_p$ the supremum defining $F_K$ is
unchanged on restricting to arbitrarily large multiplicities
by Theorem~\ref{th:jetpowers}(3). Over $\Q$ even a single
small multiplicity can affect the answer. For example take
$n\ge4$ distinct nodes with covectors $(1,z_i)$ in two variables.
At $t=1$ there is a degree-one relation $(-T,1)$. At $x=2$
this gives $H_1^\Q(2)\ge1$. For large $t$ there is no
nonzero solution of degree $<2t$ if $n\ge5$. Indeed for
a vector with proportional components all but at most one
node force order $t$ on its common scalar polynomial. For
independent components $f,g$ the nonzero polynomial $f'g-fg'$
has degree at most $4t-3$ and at each node has order at least
$t-1$ by replacing $f$ with $f+z_i g$. This is impossible
for large $t$. Thus an assertion replacing both suprema
by limits at large multiplicity would require additional
conditions even in fixed dimension.

For fixed distinct integer nodes and fixed rational $U_i$
there is an individual bound without prime averaging,
\[
    \sup_x|F_{\mathbb F_p}(x)-F_\Q(x)|
                          =O\big((\log p)^{-1/2}\big).
\]
For sufficiently large $p$ the nodes remain distinct modulo
$p$. The same determinant calculation with the actual fixed
sizes gives $\log|D_{a,\mathbf z}|\le C a^2$ for all $a$
with fixed $C>0$, using absolute values for negative nodes.
Take $A=\lfloor\sqrt{(\log p)/(2C)}\rfloor$. All the selected
determinants through $A$ are prime to $p$, leaving only
the gap error. Both bounds retain a dimension
dependence. In particular they do not justify sending the
dimension to infinity before the prime.

\subsection{Projective congruences and rational maps}
\label{sec:projective}
\sectionopening{In this subsection, we prove that projective points of sufficiently
small height satisfying \eqref{eq:projective} are values of a single
rational map (Theorem~\ref{th:projective}). We use the construction
of the auxiliary polynomial again in Theorem~\ref{th:meanprojective}
and apply the exact result in Proposition~\ref{prop:fixedrow}.}

We begin with exact congruences and then allow errors of vanishing mean.

For integer-valued affine coordinates and all
primes the underlying congruence is the condition for a
primary pseudo-polynomial, as in Delaygue and Rivoal
\cite[p.~1]{DR}. For that scalar integer-valued problem
Shen \cite[Thm.~1.1, p.~1]{Shen} states a polynomiality
theorem for exponential growth rate strictly below $e$. We give our argument independently, including
the passage from an algebraic relation to a single rational
map.

For $v$ in rational projective space write $h(v)$ for the
logarithm of the largest absolute coordinate of a primitive
integral representative. Such a representative is unique
up to sign and can be reduced at every prime. Let $S$ be
a set of primes and write $\vartheta_S(x)=\sum_{p\le x,\,
p\in S}\log p$.

\begin{thm}\label{th:projective}
Suppose $v_0,v_1,\ldots\in\mathbb P^{r-1}(\Q)$ and
\begin{equation}\label{eq:projective}
 v_{n+p}=v_n\ \text{in }\mathbb P^{r-1}(\mathbb F_p)
                          \qquad(n\ge0,\ p\in S).
\end{equation}
Assume either of the following.
\begin{enumerate}
\item $\vartheta_S(x)\ge\kappa x$ for all large $x$, with
$\kappa>0$, and $h(v_n)=o(n)$.
\item $\vartheta_S(x)\ge\kappa x^\beta$ for all large $x$,
with $\kappa>0$, and $h(v_n)=O(1+n^\alpha)$, where
$0\le\alpha<1$ and $(1+\alpha)/2<\beta\le1$.
\end{enumerate}
Then there are integral polynomials $P_1,\ldots,P_r$ with
no common nonconstant factor over $\Q$ such that
\[
                      v_n=[P_1(n):\cdots:P_r(n)]
                                      \qquad(n\ge0).
\]
If $D$ is the maximum degree of the nonzero polynomials,
$h(v_n)=D\log n+O(1)$ for $n\ge1$.
\end{thm}

Both hypotheses allow all sufficiently large primes.
In fact for large $x$, $\vartheta_{\rm all}(x)\ge x/2$.
For $m=\lfloor x/2\rfloor$ we have
$\binom{2m}m\ge4^m/(2m+1)$, while the exponent of $p$ in
this integer is at most $\lfloor\log(2m)/\log p\rfloor$ by
counting multiples of powers of $p$ in the factorials.
The extra contribution of prime powers of order at least
two to the logarithm is at most $\sqrt{x}\log x$. We also
use $\vartheta_{\rm all}(x)\le4x$ for $x\ge1$, by bounding
the contribution of primes in $(2^{i-1},2^i]$ by
$2^i\log 2$ using the central binomial coefficient and
rounding up to the next power of two.

\begin{proof}
The case $r=1$ is immediate. Choose primitive integral
representatives $v_n=(v_{n,1},\ldots,v_{n,r})$.
We first construct for any two different coordinates
$y_n,z_n$ a nonzero polynomial $Q(X,Y,Z)$ over $\Q$,
homogeneous of positive degree in $Y,Z$, such that
\begin{equation}\label{eq:projectivepoly}
                             Q(n,y_n,z_n)=0\quad(n\ge0).
\end{equation}
Set $\beta=1$ in case 1. For a large integer $N$ use the
$L=(a+1)(b+1)$ monomials
\[
           \binom Xj\,Y^i Z^{b-i},\qquad
                   0\le j\le a,\quad 0\le i\le b .
\]
They are independent over $\Q$ by the distinct powers and
the degrees of the binomial polynomials. We choose $a,b$
with $L\ge4N$, $L=O(N)$, $4a\le\kappa N^\beta/4$ and
the following evaluation bound. For $R=\max(n,N)$ every
displayed monomial at $(n,y_n,z_n)$ has absolute value at
most $\exp(\kappa R^\beta/4)$.

In case 1 choose $0<c<1/2$ with $4c\le\kappa/4$ and
$c\log(e/c)<\kappa/8$. Take $a=\lfloor cN\rfloor$,
$b=\lceil4/c\rceil$. For $j\le cR$, the binomial logarithm
when nonzero is at most $cR\log(e/c)$, by
$\binom Rj\le(eR/j)^j$ for $j>0$. This follows by taking the
$j$th term of $(1+j/R)^R\le e^j$. The height contribution
is at most $b\max_{u\le R}h(v_u)=o(R)$. In case 2 take
$u=(1+\alpha)/2$, $a=\lfloor N^u\rfloor$,
$b=\lceil4N^{1-u}\rceil$. Now the two logarithms are
$O(R^u\log(2R))$ and $O(R^{1-u+\alpha})$, both $o(R^\beta)$.
These choices give all the asserted inequalities.

Take linear combinations with coefficients in
$\{0,\ldots,\lfloor\exp(\kappa N^\beta/8)\rfloor\}$.
The logarithm of their number is at least
$\kappa N^{1+\beta}/2$. Their evaluations at $0,\ldots,N-1$
are integers. The logarithm of the number of possible tuples
of values is at most
\[
 N\log(1+2L\exp(3\kappa N^\beta/8))
             =(3\kappa/8+o(1))N^{1+\beta}.
\]
Subtract two combinations with the same values. This gives
a nonzero $Q$ vanishing at the first $N$ integers with coefficients
bounded by $\exp(\kappa N^\beta/8)$ in the indicated basis.

Induct on $n\ge N$. For every $p\in S$ with $a<p\le n$
the integer $Q(n,y_n,z_n)$ is divisible by $p$. Indeed
the binomial polynomials have denominators prime to $p$,
and the full primitive vectors at $n,n-p$ are proportional
modulo $p$ by a nonzero scalar. Homogeneity transfers the
zero at $n-p$, even when both chosen coordinates reduce to
zero. The product of these primes has logarithm at least
$\kappa n^\beta-4a\ge3\kappa n^\beta/4$, while the absolute
value of the integer is at most
$L\exp(3\kappa n^\beta/8)$. For large $N$ it must vanish.
This proves \eqref{eq:projectivepoly} for every $n\ge0$.

We next show that if $B(X,Y)\in\Z[X,Y]$ is irreducible over
$\Q(X)$ as a polynomial of degree $b\ge2$ in $Y$, the set
of positive integers $n$ for which $B(n,Y)$ has a rational
root has upper density zero. With $A(X)$ its leading
coefficient, replace $B$ by $A^{b-1}B(X,Y/A)$, now monic
and integral over $\Z[X]$, still irreducible over $\Q(X)$.
We may omit the finitely many roots of $A$. A rational root
of the original specialization now gives an integer root of
the new one by clearing denominators in a monic equation.

For all sufficiently large real $x$ the specialized roots
are simple by separability and a polynomial Bezout identity
with the derivative in $Y$. The real roots therefore give
finitely many smooth branches $y(x)$ on a half-line. To see
global continuation, the implicit function theorem gives
local branches and their strict order cannot change. Roots
are bounded on compact intervals by one plus the largest
absolute coefficient of the monic polynomial, by the geometric
sum estimate. Thus a branch at any finite endpoint has a
limiting root along a subsequence and continues there by
simplicity. The same root bound gives $y(x)=O(x^D)$ for
some integer $D\ge0$.

Every positive derivative of a branch is rational in $x,y$
over $\Q$, by implicit differentiation. Its denominator can
be taken to be a power of the partial derivative in $Y$.
If the numerator is not a multiple of the irreducible
polynomial over $\Q(X)$, the same Bezout argument shows that
the derivative is nonzero for all large $x$. Otherwise it
vanishes identically there. Fix an integer $m>D$. Thus
$y^{(m)}$ is eventually monotone, by the alternatives for
$y^{(m+1)}$, and tends to zero. Indeed any other limit,
including an infinite limit, would give a derivative of fixed
sign bounded away from zero, contradicting $O(x^D)$ after
$m$ integrations.

Fix an integer $L_0\ge m$. If $y$ takes integer values at
$m+1$ distinct integers in a sufficiently late interval of
length $L_0$, its divided difference of order $m$ there is
zero. In fact this is the top coefficient of the interpolating
polynomial, with denominator dividing the product of the
positive pairwise differences by the Vandermonde determinant.
The product is at most $L_0^{m(m+1)/2}$, whereas repeated
Rolle applied to the interpolation error gives the coefficient
as $y^{(m)}(\xi)/m!$ for some interior $\xi$. This rules out
such a tuple when $y^{(m)}$ is eventually nonzero. If it
vanishes identically, the branch is a polynomial of degree
below $m$ and $m$ integer values would give rational
coefficients by interpolation, contrary to irreducibility.
Thus the upper density for each branch is at most $m/L_0$.
Letting $L_0$ increase proves the assertion.

Use each coordinate $z$ in turn as a denominator. Off the
zero set of $z_n$, each other coordinate ratio $y_n/z_n$
is a root of $Q(n,Y,1)$ by \eqref{eq:projectivepoly}.
The polynomial $Q(X,Y,1)$ is nonzero by homogeneity. Factor
it over $\Q(X)$ and clear denominators. Apart from finitely
many specializations and a set of upper density zero by the
preceding paragraph, only the linear factors can contribute.
If there are no such factors, this chart is absent away from
the exceptional set. As there are finitely many ratios and
charts, $v_n$ belongs outside one set of upper density zero
to a finite family of rational maps evaluated at $n$. Clear
denominators in each map and remove the polynomial gcd, so
each is defined at every integer.

If none of the maps is globally correct, choose for each
map $P$ an integer $n_P\ge0$ at which it differs from $v_{n_P}$.
Choose distinct primes $p_P\in S$ preserving each discrepancy.
Only the finitely many prime divisors of a fixed nonzero
$2\times2$ minor need be avoided for each map. The progression
$n\equiv n_P\pmod{p_P}$ simultaneously has positive density
by the Chinese remainder theorem. By \eqref{eq:projective},
every map fails on every positive member of this progression,
a contradiction. This proves the existence of a single map.

Finally a polynomial Bezout identity with denominators cleared
shows that the gcd of the integral values $P_j(n)$ divides a
fixed nonzero integer. Their maximum absolute value is between
positive constant multiples of $n^D$ for sufficiently large
$n$. This gives the asserted height formula.
\end{proof}

\subsection{Congruences with a vanishing mean error}
\label{sec:meanprojective}
\sectionopening{In this subsection, we replace \eqref{eq:projective} by the mean
estimate \eqref{eq:projectiveerrors}. A sieve estimate
(Lemma~\ref{lem:primehits}) bounds the contribution of exceptional
predecessors. Theorem~\ref{th:meanprojective} gives finitely many
rational maps, which we reduce to one in
Subsection~\ref{sec:r10_single}.}

\begin{lem}\label{lem:primehits}
For any $X\ge3$, $E\subset\{0,\ldots,\lfloor X\rfloor\}$
and $\tau>0$, write $e=|E|/X$. The number of $n\in[0,X]\cap\Z$
for which
\[
                \sum_{p\le n,\ n-p\in E}\log p\ge\tau X
\]
is at most
\[
                   C\tau^{-2}X\left(e^{3/2}+
                                              e\frac{\log X}X\right)
\]
with an absolute $C$.
\end{lem}

\begin{proof}
We include an elementary upper-bound sieve. For $1\le h\le X$
put $W(h)=\prod_{p\mid 2h}(1+2/p)$. We need
\begin{equation}\label{eq:pairupper}
 \sum_{\substack{1\le a\le X\\ a,\,a+h\ \mathrm{prime}}}
                \log a\log(a+h)\ll X W(h).
\end{equation}
Take $z=X^{1/10}$. Use the set $\mathcal D$ of squarefree
positive $d\le z$ coprime to $2h$. On squarefree integers
coprime to $2h$ define
\[
 g(d)=\prod_{p\mid d}(2/p),\qquad
 R(d)=\prod_{p\mid d}(p/2-1),\qquad
 G=\sum_{d\in\mathcal D}1/R(d).
\]
The number of $a\in[1,X]\cap\Z$ with $d\mid a(a+h)$ equals
$Xg(d)+O(2^{\omega(d)})$, since exactly two residue classes
at each prime are permitted, where $\omega(d)$ counts
distinct prime divisors. Put
\[
    \lambda_d g(d)=\sum_{\substack{r\in\mathcal D\\d\mid r}}
        \mu(r/d)\frac{\mu(r)}{G R(r)} ,
\]
where $\mu$ is the M\"obius function. We have
$\lambda_1=1$, $|\lambda_d|\le1/g(d)\le d$ and
$\sum_{r\mid d,\ d\in\mathcal D}\lambda_d g(d)=
\mu(r)/(G R(r))$ for $r\in\mathcal D$ by summing over
intermediate divisors.

If both primes exceed $z$, the square of
$\sum_{d\in\mathcal D,\ d\mid a(a+h)}\lambda_d$ is one.
Sum the square over all $a$. The main term divided by $X$ is
\[
 \sum_{d,e\in\mathcal D}\lambda_d\lambda_e g([d,e])
 =\sum_{r\in\mathcal D}R(r)
           \left(\sum_{\substack{d\in\mathcal D\\r\mid d}}
                        \lambda_d g(d)\right)^2
 =1/G .
\]
Here $[d,e]$ is the least common multiple, and we expanded
$1/g(\gcd(d,e))=\sum_{r\mid d,\ r\mid e}R(r)$. The error
is $O(z^6)$, since there are at most $z^2$ pairs with
$|\lambda_d\lambda_e|\le z^2$ and $2^{\omega([d,e])}\le z^2$.

To bound $G$ below, write each integer as a product of the
primes of exponent one and the remaining factor, whose
positive prime exponents are at least two. With $\tau_0$ the
number of positive divisors, this gives
\[
 \left(\sum_{j\le\sqrt z}\frac1j\right)^2
 \le\sum_{j\le z}\frac{\tau_0(j)}j
 \le W(h)G\prod_p\left(1+\sum_{a\ge2}(a+1)p^{-a}\right).
\]
Indeed the squarefree part coprime to $2h$ contributes at
most $G$, since $2/p\le1/R(p)$, and the remaining primes
of exponent one contribute at most $W(h)$. The product converges
since the inner sum is $O(p^{-2})$. Hence the count is
$O(X W(h)/(\log X)^2+z^6+z)$. The last term allows for
small primes. Multiplication by $(\log(2X))^2$ proves
\eqref{eq:pairupper}.

Also $\sum_{h\le X} W(h)^2\ll X$, by expanding
$W(h)^2\le4\prod_{p\mid h}(1+4/p+4/p^2)$ and counting
multiples of each squarefree divisor. The resulting bound
is $4X\prod_p(1+4/p^2+4/p^3)$.

Finally expand the square of the sum in the lemma over
$0\le n\le X$. Each diagonal term indexed by a predecessor
in $E$ contributes $O(X\log X)$ by
$\vartheta_{\rm all}(X)\le4X$. Each ordered pair of distinct
predecessors $a,b\in E$ contributes $O(XW(|a-b|))$ by
\eqref{eq:pairupper}. For fixed $a$, the sum of these $W$'s
over $b$ is $O(\sqrt{X|E|})$ by Cauchy--Schwarz. Dividing
the resulting second moment by $\tau^2 X^2$ proves the lemma.
\end{proof}

\begin{thm}\label{th:meanprojective}
Suppose $\vartheta_S(x)\ge\kappa x$ for all large $x$,
$\kappa>0$, and $h(v_n)=o(n)$. In place of
\eqref{eq:projective} assume
\begin{equation}\label{eq:projectiveerrors}
   \sum_{1\le n\le X}
        \ \sum_{\substack{p\le n,\ p\in S\\
                          v_n\ne v_{n-p}\bmod p}}\log p
                         =o(X^2).
\end{equation}
There is a fixed finite family of rational maps of the form in
Theorem~\ref{th:projective} such that $v_n$ agrees with a
member of this family at $n$ for all $n$ outside a set of
density zero.
\end{thm}

\begin{proof}
For a coordinate pair use case 1 of the auxiliary polynomial
construction, choosing $N$ large. Let $E$ be the set of all
$n$ where the resulting $Q$ fails to vanish. This set is
empty below $N$. If $n\in E$, $n\ge N$, then the product of
all $p\in S$ with $a<p\le n$, $n-p\notin E$ and
$v_n=v_{n-p}\bmod p$ divides the nonzero evaluation. Its
logarithm is at most $3\kappa n/8+\log L\le\kappa n/2$
by taking $N$ large. The total available above $a$ is at
least $3\kappa n/4$. Hence either the error sum at $n$
in \eqref{eq:projectiveerrors} exceeds $\kappa n/8$, or
$\sum_{p\le n,\ n-p\in E}\log p\ge\kappa n/8$.

For real $X>0$ put $e(X)=|E\cap[0,X]|/X$. On the upper
half $(X/2,X]$ use \eqref{eq:projectiveerrors} and
Lemma~\ref{lem:primehits} with $\tau=\kappa/16$. For $X\ge N$
this gives
\[
              e(X)\le e(X/2)/2+C_\kappa e(X)^{3/2}
                                  +\epsilon(X),
\]
where $\epsilon(X)\to0$ independently of the auxiliary
polynomial. Here we used $e(X)\le1$ in the logarithmic
remainder.

The occurrence of $e(X)$ on the right needs a separate
smallness argument. Fix $0<\delta<1$ with
$C_\kappa\sqrt\delta\le1/4$. Take $N$ so large that
$\epsilon(X)\le\delta/8$ for all $X\ge N$. If $e$ ever
exceeds $\delta$, this first happens at an integer $X\ge N$,
since $e$ is nonincreasing between integers. At that integer
$e(X)\le\delta+1/X$ and $e(X/2)\le\delta$, giving
\[
      \delta<\delta/2+C_\kappa(\delta+1/X)^{3/2}+\delta/8,
\]
impossible for large $N$. Taking the upper limit in the
recurrence now gives $\limsup e\le(3/4)\limsup e$. Hence
$E$ has density zero. The finite family follows as before from
the argument with rational roots, applied to the finitely many
coordinate pairs.
\end{proof}

\subsection{A single map off a set of density zero}\label{sec:r10_single}
\sectionopening{In this subsection, we show that a function with few differences
under prime translations is constant outside a set of density zero
(Lemma~\ref{lem:primeconstant}). This gives a unique rational map
(Corollary~\ref{cor:uniqueprojective}). Proposition~\ref{prop:projectivecount}
relates the number of exceptions to the sum in
\eqref{eq:projectiveerrors} and is used in Theorem~\ref{th:charge}.}

\begin{lem}\label{lem:primeconstant}
Let $f$ be a function on the nonnegative integers with
values in any set. Suppose $\vartheta_S(x)\ge\kappa x$ for
all large $x$ with $0<\kappa\le1$. Write
\[
 d_M(p)=\sum_{0\le j<M-p}\mathbf1_{f(j+p)\ne f(j)},\qquad
 E_M=\sum_{\substack{p<M\\p\in S}}\log p\,d_M(p).
\]
For all sufficiently large $M$ one has
\[
           \min_c\#\{0\le j<M:f(j)\ne c\}\ll_\kappa E_M/M .
\]
In particular if $E_M=o(M^2)$ then $f$ is constant outside
a set of natural density zero.
\end{lem}
\begin{proof}
Call a prime in $S$ below $M$ good if $d_M(p)\le tM$ with
$t=64 E_M/(\kappa^2 M^2)$. The discarded log weight is
at most $\kappa^2M/64$, also when $E_M=0$. There is a good
prime $P$ in $[\kappa M/32,M/4]$, by the lower bound at
$M/4$ and the upper bound $4x$ for all primes at $x$.
Also the good primes $A$ up to $P$ have log weight at
least $\kappa P/2$.

View the first $P$ values of $f$ as a function on $\Z/P\Z$.
Let $\Delta(h)$ count disagreements with its translate
by $h$. For $p\in A$,
\[
           \Delta(p)\le d_M(p)+d_M(P)\le2tM.
\]
Indeed at a wrapped index compare $f(j)$ with $f(j+p)$,
then $f(j+p)$ with $f(j+p-P)$. All indices are below $2P$
and in each comparison no starting index is used twice.
By the triangle inequality $\Delta$ is subadditive and
$\Delta(-h)=\Delta(h)$. Thus $\Delta(h)\le4tM$
for $h\in D=A-A$ in the cyclic group.

We have $|D|\gg_\kappa P$. In fact the total weight of
ordered pairs in $A$ with product weights is at least
$\kappa^2P^2/4$, and the diagonal contributes $O(P\log P)$.
Each positive difference $h$ contributes $O(P W(h))$ by
\eqref{eq:pairupper}. Cauchy--Schwarz and the second moment
of $W$ give an upper bound $O(P\sqrt{P|D|})$ for their sum,
since the different positive differences remain distinct
modulo $P$.

The symmetric set $D$ contains zero and generates $\Z/P\Z$
as $P$ is prime and $|D|>1$. Every residue is a sum of at
most $3P/|D|$ elements of $D$. Indeed, take a shortest path
from zero to the residue using steps in $D$. Translates
of $D$ centered at every third vertex are disjoint, since
otherwise a segment of length at least three could be
replaced by two steps. Thus every $\Delta(h)$ is
$O_\kappa(tP)$. For the proportions $\rho_i$ of the values of $f$
on this period, averaging over $h$ gives
\[
                   1-\max_i\rho_i\le1-\sum_i\rho_i^2
                                      \ll_\kappa t .
\]
Extend the block periodically to $[0,M)$. The number of
differences from the values of $f$ is at most
$(1+M/P)d_M(P)$, since each disagreement along a progression
of step $P$ affects at most that many later positions.
This proves the estimate. If $E_M=o(M^2)$ a single value
has proportion greater than $3/4$ for every large $M$.
It cannot change on increasing $M$ by one. Its limiting
proportion is one.
\end{proof}

\begin{cor}\label{cor:uniqueprojective}
Under the hypotheses of Theorem~\ref{th:meanprojective}
there is a single tuple of integral polynomials, without a
common nonconstant factor, representing $v_n$ on a set of
density one. Its projective class over $\Q(T)$ is unique.
\end{cor}

\begin{proof}
Merge identical rational maps in the finite family of
Theorem~\ref{th:meanprojective} and assign to each $n$ one
map realizing $v_n$, choosing arbitrarily on the exceptional set. A
Bezout identity ensures that outside finitely many primes
the polynomial tuple of each map never reduces to the zero
vector. For each distinct pair of maps choose a nonzero
minor of their two tuples. Outside finitely many primes
this polynomial stays nonzero, so the two reduced maps can
agree at only a bounded number of residues, bounded by
its degree. For a fixed remaining prime $p<M$ these residues
account for $O(M/p+1)$ indices in $[0,M)$. The log-weighted
total of this error over all such primes is $O(M\log M)$,
by dyadic summation with $\vartheta_{\rm all}(x)\le4x$.
The finitely many omitted primes contribute $O(M)$. Indices with
an exceptional endpoint contribute $o(M^2)$, since each such
endpoint is counted with weight at most $8M$. All remaining
pairs assigned different maps contribute to
\eqref{eq:projectiveerrors}. Apply Lemma~\ref{lem:primeconstant}.
Uniqueness follows because agreement at infinitely many
integers forces every minor of the two tuples to vanish
identically.
\end{proof}

\begin{prop}\label{prop:projectivecount}
Let $P$ be the map of Corollary~\ref{cor:uniqueprojective}.
Put $E=\{a:v_a\ne[P(a)]\}$, $F(X)=|E\cap[0,X]|$ and
write $R_v(X)$ for the left side of
\eqref{eq:projectiveerrors}. Use $R_P(X)$ for the
corresponding sum with projective sequence $[P(a)]$.
If $E$ is nonempty, then
\[
 R_v(X)-R_P(X)=
   \sum_{\substack{a\in E\\a\le X}}
      \big(\vartheta_S(a)+\vartheta_S(X-a)\big)+o(X F(X)).
\]
Thus $R_v(X)=O(X)$ permits only finitely many exceptional
indices, and $R_v(X)=o(X)$ implies $E=\varnothing$ and
\eqref{eq:projective} everywhere.
\end{prop}
\begin{proof}
The displayed sum counts log weights of prime-difference
edges incident to exceptional endpoints with multiplicity.
For edges with a single such endpoint $a$, outside the
finitely many primes dividing a fixed Bezout constant of
$P$, the two polynomial values agree modulo $p$. An edge with
agreement also for the original projective points then forces $p$ to
divide a fixed nonzero minor of the matrix formed by $v_a,P(a)$,
using a primitive representative of $v_a$. There are at
most two neighbors for each prime. The weight lost at $a$
is therefore
$O(1+h(v_a)+D\log(2+a))=o(X)$ uniformly over $0\le a\le X$,
where $D$ is the maximum degree. This estimate includes the
finitely many omitted primes.

For edges having both endpoints in $E$, Cauchy--Schwarz
bounds the total weight by $\sqrt{F(X)}$ times the square
root of the second moment in the proof of
Lemma~\ref{lem:primehits}. This is
\[
 O\left(X^{3/4}F(X)^{5/4}
               +X^{1/2}F(X)\sqrt{\log X}\right)=o(X F(X)).
\]
Edges with no such endpoint contribute zero to the difference.

At least one of $a,X-a$ is at least $X/2$, proving the
two assertions on $E$. Finally $R_P(X)=O(X)$ because only
finitely many primes can contribute. For any fixed prime
$p$ the projective reductions of the primitive representatives
of $P(n)$ are periodic with period $p^{1+v_p(C)}$, where
$C\ne0$ is the cleared Bezout constant. Indeed the minimum
valuation of the entries is at most $v_p(C)$, and one divides
out that common power of $p$ before reduction. The remaining
common factor is a unit. A single discrepancy at $p\in S$
would thus recur with positive density, which is impossible
when $R_P(X)=o(X)$.
\end{proof}

A convenient sufficient condition for \eqref{eq:projectiveerrors}
is that for every fixed positive integer $K$ one has
\[
 \sum_{\substack{Y<p\le2Y\\p\in S}}\frac{\log p}p\,
   \frac1p\sum_{0\le j<Kp}\mathbf1_{v_{j+p}\ne v_j\bmod p}
                                    \longrightarrow0 .
\]
Indeed for $p<X/K$ use the bound $4X^2/K$ for the total
error. The remaining primes are covered by a bounded number
of dyadic intervals for fixed $K$, where multiplication by
$p^2\le X^2$ suffices. First let $X$ and then $K$ tend to
infinity.

\subsection{Logarithmically weighted congruence errors}
\label{sec:logdef}
\sectionopening{In this subsection, we characterize the sequences represented
by one polynomial tuple with only finitely many exceptions
(Theorem~\ref{th:charge}). We determine the least possible
logarithmic mean bound in \eqref{eq:chargebd} and use this
criterion in Subsection~\ref{sec:fixedrow}.}

We compare all pairs $m,n$ congruent modulo $p$. For each fixed
$(p,n)$ the same weight $\epsilon_p(n)$ occurs in every comparison.

For $\vartheta_S(x)\ge\kappa x$ as above suppose there are
numbers $\epsilon_p(n)\ge0$, $p\in S$, such that
\begin{align}
  m\equiv n\bmod p,\quad v_m\ne v_n\bmod p
      &\ \Longrightarrow\ \epsilon_p(n)+\epsilon_p(m)\ge1,
                                      \label{eq:chargecong}\\
 B(n)=\sum_{p\in S}\epsilon_p(n)\log p,\qquad
        \sum_{0\le n\le X}B(n)&=O(X\log X).       \label{eq:chargeht}
\end{align}

\begin{thm}\label{th:charge}
For $h(v_n)=o(n)$, conditions
\eqref{eq:chargecong}--\eqref{eq:chargeht} hold for some
weights $\epsilon_p(n)$ if and only if a single polynomial tuple as in
Theorem~\ref{th:projective} represents $v_n$ outside a
\emph{finite} set $E$. The tuple is unique as a rational
map. For any such weights,
\begin{equation}\label{eq:chargebd}
 |E|\limsup_{X\to\infty}\frac1{\log X}
                   \sum_{\substack{p\le X\\p\in S}}\frac{\log p}p
 \ \le\ \limsup_{X\to\infty}
                   \frac{\sum_{0\le n\le X}B(n)}{X\log X},
\end{equation}
where $E$ counts precisely the failures of this map.
Equality is attainable. If $S$ omits only finitely many
primes the factor multiplying $|E|$ is one, and the minimum
of $\limsup_{n\to\infty} B(n)/\log n$ is also $|E|$.
\end{thm}

\begin{proof}
First $R_v(X)\le2\sum_{n\le X} B(n)$ by the comparisons
at distance $p$. Corollary~\ref{cor:uniqueprojective} and
Proposition~\ref{prop:projectivecount} thus give a unique
map $P$ with $F(X)=|E\cap[0,X]|=O(\log X)$.

Take any fixed $J$ distinct $a_1,\ldots,a_J$ in $E$.
For primes above a fixed threshold $p_0$ the integers $a_i$ occupy
different residues and the discrepancies $v_{a_i}\ne[P(a_i)]$
survive reduction, by nonzero minors. Also no such prime
divides a fixed nonzero Bezout constant for $P$. Fix
$0<\eta<1$. By finiteness of $B(a_i)$, we can enlarge $p_0$
so that $\epsilon_p(a_i)\le\eta$ for all these $i$ at all
$p\in S$ above $p_0$. If $n\notin E$ and $n\equiv a_i\bmod p$,
then $v_n=[P(n)]$ reduces to $[P(a_i)]$ at this prime,
giving $\epsilon_p(n)\ge1-\eta$.

Put $Y=X/(\log X)^3$. For each $p_0<p\le Y$ each of the
$J$ residue classes contains at least $X/p-1-F(X)$ integers
$n\le X$ outside $E$. Thus
\begin{align*}
 \sum_{n\le X} B(n)
    &\ge (1-\eta)J
       \sum_{\substack{p_0<p\le Y\\p\in S}}
                 \log p\,(X/p-1-F(X))\\
    &\ge (1-\eta)J X
       \sum_{\substack{p\le X\\p\in S}}\frac{\log p}p
                       -o(X\log X).
\end{align*}
Indeed $Y(1+F(X))=o(X)$ and the omitted upper interval
contributes $O(\log\log X)$ in the sum of $(\log p)/p$ by the
dyadic upper bound on $\vartheta_{\rm all}$. By partial
summation the sum up to $X$ is at least $\kappa\log X-O(1)$.
Divide by $X\log X$ and let $\eta$ decrease to zero. This
bounds $J$ independently of the chosen $a_i$, proving
finiteness and \eqref{eq:chargebd}.

Conversely, given $P$ and a finite exceptional set, assign
weight one to every integer at each prime dividing the Bezout
constant. In addition assign one at $(p,n)$ whenever there
is $a\in E$ with $a\ne n$ and $p\mid n-a$. This covers
every discrepancy. The additional contribution to $B(n)$ is at most
$\sum_{a\in E,\ a\ne n}\log|n-a|$, giving the pointwise
upper bound $|E|\log n+O(1)$ at large $n$. Summing instead
over $p$ first, each $a$ contributes at most
\[
       X\sum_{\substack{p\le X\\p\in S}}\frac{\log p}p
                        +O(X)
\]
for $X\ge\max(E\cup\{1\})$, since at most $X/p+1$ integers
can contribute. This proves attainability in
\eqref{eq:chargebd}.

Finally $\sum_{p\le X}(\log p)/p=\log X+O(1)$.
For integral $X$, count the multiples of all prime powers
in $\log(X!)$. The powers of exponent at least two contribute
at most $X\sum_p(\log p)/(p(p-1))=O(X)$, and the errors
from rounding $X/p$ contribute $O(X)$. Compare with
$\log(X!)=X\log X+O(X)$ by integral bounds. Omission of
finitely many primes does not affect the leading coefficient.
The pointwise lower bound on the limsup follows from the
mean lower bound by summation.
\end{proof}

\subsection{An obstruction to surjectivity of the jet maps}
\label{sec:fixedrow}
\sectionopening{In this subsection, we apply Corollary~\ref{cor:uniqueprojective} to
the Pl\"ucker coordinates of $U_z^\perp$. Proposition~\ref{prop:fixedrow}
bounds the ranks at powers of $p$. A fixed rational family satisfying
\eqref{eq:rowagreement} cannot give \eqref{eq:jetmap} simultaneously
at all scales.}

Fix integers $0<r<d$ and rational subspaces $U_z\subset\Q^d$
of codimension $r$, for $z\ge0$. In comparing reductions,
always reduce the saturated lattices. Suppose
$h(U_z)=o(z)$ and, for some $S$ with
$\vartheta_S(x)\ge\kappa x$ for large $x$, $\kappa>0$,
\begin{equation}\label{eq:rowagreement}
 \sum_{1\le n\le X}
      \sum_{\substack{p\le n\\p\in S}}
         \log p\,\big(r-\dim(\overline{U_n^\perp}
                                     \cap\overline{U_{n-p}^\perp})\big)
                                      =o(X^2) .
\end{equation}
Bars denote reduction modulo the prime in the sum. For a
power $t$ of $p$, including $1$, and integer $k\ge1$, consider
vector polynomials $f(T)$ with values in
$(\mathbb F_p^d)^{\otimes k}$ and map their first $t$
Taylor coefficients at each sampled $z_i$ to the quotient
$(\mathbb F_p^d/\overline{U_{z_i}})^{\otimes k}$.
For an integer $w\ge1$ let $R_p(t,w,k)$ be the simultaneous rank on polynomials
of degree $<w$.

\begin{prop}\label{prop:fixedrow}
There is a fixed integer $D\ge0$ such that, for every
sufficiently large prime $p$, if $a$ of the sampled integers
$z_i\in\{0,\ldots,p-1\}$ are exceptional, then
\begin{equation}\label{eq:fixedrow}
       R_p(t,w,k)\le r^k w+kr^{k-1}Dt+ar^kt
                        \qquad(w\ge1,\ k\ge1,\ t=p^j,\ j\ge0).
\end{equation}
Here the exceptional indices form a fixed set of natural
density zero, independent of the remaining parameters.
If every pair of subspaces in \eqref{eq:rowagreement}
has identical reductions, one can take the exceptional
set empty.
\end{prop}

\begin{proof}
Use as $v_z$ the line of the exterior product of a lattice
basis of $U_z^\perp$. Its height differs from $h(U_z)$ by
at most $\frac12\log\binom dr$, by the volume calculation
of Theorem~\ref{th:alljettransfer}. Its reduction is the
line of the exterior product of a basis of the reduced
space. Such a line determines the space, since the latter
is the kernel of exterior multiplication by its generator
on vectors. In particular each discrepancy of projective
coordinates contributes at least one to the dimension difference in \eqref{eq:rowagreement}.
By Corollary~\ref{cor:uniqueprojective} we have a tuple of
integral polynomials of maximum degree $D$ giving these
lines outside the exceptional set. In the exact case use
Theorem~\ref{th:projective}. View the tuple as an exterior
$r$-vector $P(T)$. Outside a fixed finite set of primes
it reduces to a nonzero vector at every integer by the same
Bezout argument.

The map $u\mapsto u\wedge P(T)$ has kernel of dimension
$r$ over $\Q(T)$. Indeed this holds at infinitely many
integer values by construction. Thus the larger minors
vanish identically and a minor of rank $d-r$ does not.
The same rank holds over $\mathbb F_p(T)$ for every large
prime by reduction of these identities and of a nonzero
coefficient. In either field the exterior vector is a
multiple of a basis wedge of its kernel. In a basis starting
with these $r$ kernel vectors, each nonzero term of the
exterior vector must contain all $r$ of them.

Over $\mathbb F_p[T]$ take the module of polynomial vectors
in this kernel. It is free of rank $r$, by clearing
denominators and the coordinate projection argument of
Theorem~\ref{th:jetpowers}. Its basis wedge is primitive.
Indeed if the basis vectors were dependent modulo an irreducible
polynomial, a linear combination with coefficients not all
divisible by that polynomial could be divided by it and
would still be in the module. Expanding the result in the
basis gives a contradiction. As $P(T)$ is primitive too by
the Bezout identity, the two wedges are proportional by a
nonzero constant.

Choose basis vectors with the sum of their degrees $e_i$
minimal. Their leading coefficient vectors are independent,
since otherwise a vector of maximal degree in a dependence
could have its leading term canceled using monomial multiples
of the other basis vectors. This invertible basis change would lower
the sum. Consequently $\sum_i e_i=\deg P(T)\le D$.
Write $A(T)$ for the matrix with these vectors as linear forms. At each
nonexceptional sample $A(z_i)$ has full rank and its linear forms
span the reduced annihilator, by its basis wedge. Thus the
quotient maps there are equivalent to applying
$A(z_i)^{\otimes k}$ to the jet. Since $T^t\equiv z_i$
modulo $(T-z_i)^t$, these maps factor through the
polynomial $A(T^t)^{\otimes k} f(T)$. Its coordinate indexed
by $(i_1,\ldots,i_k)$ has degree strictly below
$w+t\sum_{j=1}^k e_{i_j}$. Summing these bounds gives
$r^k w+kt r^{k-1}\sum_i e_i$. The other $a$ nodes contribute
at most $ar^kt$ in rank. This proves \eqref{eq:fixedrow}.
\end{proof}

In particular the model of \eqref{eq:jetmap} with a fixed
family of rational half-dimensional subspaces satisfying
\eqref{eq:rowagreement} cannot give the displayed lower bound
there at all scales. To distinguish the constants, write
$D_*$ for the parameter called $D$ in that example. Fix
$s,\eta$ with $0<s<D_*-\eta$ and $s<1$, then $\delta$ and
$k_0,N$ as in the example, with $0<\delta<\min(s,\eta)$.
Set $k=k_0$, $r=d/2$, $w=\lfloor sNt\rfloor$. At independent
uniform nodes the expected rank of the simultaneous part,
divided by $Nt d^k$, is at most
\[
              2^{-k}\left(s+\frac{kD}{rN}+\frac nN o_{p\to\infty}(1)\right)
\]
at every Frobenius multiplicity, including $t=1$. For large $n$
and then sufficiently large $p$ this is strictly below
$2^{-k}(D_*-\eta)$. This restricts the use of a fixed
rational family to obtain both surjectivity and the prime
congruences. It leaves open the case of varying dimension
and of comparisons between different families under a
prime-dependent change of basis.

\paragraph{A sufficient condition for only finitely many exceptions.}
For two subspaces $U,U'$ of the given codimension put
\[
       d_p(U,U')=\frac2d\big(r-\dim(\overline{U^\perp}
                                        \cap\overline{(U')^\perp})\big).
\]
Fix $L\ge1$ and $0\le b_0<4/d^2$. Suppose for $p\in S$
and $m,n\ge0$ satisfying
$\binom mj\equiv\binom nj\bmod p$ for $0\le j\le L$ that
\[
 d_p(U_m,U_n)^2\le b_0+e_p(m)+e_p(n),\qquad
 e_p(n)\ge0,\qquad
              \sum_{p\in S}(\log p)e_p(n)\le C\log(n+2).
\]
If $p>L$ the binomial congruences are equivalent to
$m\equiv n\bmod p$ by taking $j=1$ and by invertibility of
the factorials. A projective discrepancy contributes at least
$4/d^2$ on the left. Thus use
$\epsilon_p(n)=e_p(n)/(4/d^2-b_0)$ in Theorem~\ref{th:charge},
omitting the finitely many smaller primes. When $h(U_n)=o(n)$
this proves Proposition~\ref{prop:fixedrow} with a fixed
finite exceptional set, of cardinality at most
$C/(\kappa(4/d^2-b_0))$ if
$\vartheta_S(x)\ge\kappa x$ eventually. Indeed deleting
finitely many primes does not change the logarithmic
limsup in \eqref{eq:chargebd}. The hypothesis on $b_0$ uses
discreteness of the ranks. The bound is not uniform for
unbounded dimension.

There is an even simpler restriction if $U_n$ is the value
at $(n,n)$ of a continuous map from
$\R\times\widehat\Z$ to the rational subspaces with the rank
metric $\partial_0/d$ of \S\ref{sec:wr}. The metric has a
positive minimum distance between distinct values in fixed
dimension. Each real fiber is connected, so the map is
constant there. The resulting function on the profinite
integers factors through a finite modulus. Indeed each point
has a neighborhood given by a residue class on which the
function is constant. Take a finite subcover by compactness
and use the least common multiple of its moduli. Thus $U_n$
is periodic. Under \eqref{eq:rowagreement} it must be constant.
The Pl\"ucker tuple has bounded height, and no nonconstant
rational map can take a fixed projective value at infinitely
many integers. Apply Corollary~\ref{cor:uniqueprojective} on
each residue class. Thus an exact
fixed-dimensional realization continuous on an entire
additive adelic orbit would be very restrictive.

\section{Finite rank estimates for the intersection comparison}
\label{sec:newtonrank}

\sectionopening{In this section, we derive \eqref{eq:farpair} of
Section~\ref{sec:markprojection} under explicit hypotheses on
two systems of linear maps. Proposition~\ref{prop:rectangle} gives
a lower bound from four inequalities on a final subspace.
Proposition~\ref{prop:upperfiltration} gives an upper bound from
a filtration by slopes. Propositions~\ref{prop:finitecompare}
and~\ref{prop:pairfromarea} explain how to compare the bounds.
The existence of systems compatible with the projections and
successive classes remains an additional hypothesis.}

\subsection{Restriction of a rank inequality}\label{sec:r10_restrict}
\sectionopening{In this subsection, we define $h_B(G;\lambda)$ by minimizing
a weighted sum of ranks over auxiliary spaces. We bound its change
on restricting $G$ (Lemma~\ref{lem:onecut}) for use in
Proposition~\ref{prop:rectangle}.}

All vector spaces in this subsection are finite-dimensional
over a fixed field. Let $W,E$ be nonzero, $J\subset W\otimes E$,
and let $A_p:E\to E_p$ be linear maps at the points of a finite
measure space $\Omega$ with weights $\mu_p$. Here $p$ is just
an index. Write $|V|=\dim V$ for a vector space and
$\mu_0=\sum_{p\in\Omega}\mu_p$.
A family $B=(B_p:F\to F_p)$ has constant normalized rank $v$
if $F\ne0$ and $\operatorname{rank} B_p=v|F|$ at every point.
Write $1$ for the identity family in dimension one. Tensor
products of families are taken pointwise.

For $T\ne0$ and $G\subset E\otimes T$, choose an arbitrary
additional space $L\ne0$ and write $R=T\otimes L\otimes F$.
Let $D\subset E\otimes R$. Define
\begin{align*}
 q(G,D)&=\frac1{|R|}\dim\operatorname{im}
   \left(W\otimes G\otimes L\otimes F\longrightarrow
     \frac{W\otimes E\otimes R}{J\otimes R+W\otimes D}\right),\\
 r_B(D)&=\frac1{|R|}\sum_p\mu_p
        \operatorname{rank}\big((A_p\otimes1_{T\otimes L}
                                         \otimes B_p)|_D\big),\\
 h_B(G;\lambda)&=\inf_{L,D}\{q(G,D)+\lambda r_B(D)\},
                         \qquad \lambda\ge0 .
\end{align*}
All tensor factors may be reordered by their canonical
permutations. Thus notation such as $r_{B'}(C)$ for
$C\subset E\otimes T\otimes F'$ means $L$ has dimension one.
For an image $G$ itself one can take $r_1(G)$ by leaving $T$
unchanged. These ranks need not be integers.

The function $h_B$ is concave in $\lambda$ as an infimum of
affine functions, and increasing in $G$ in the weak sense.
It is unchanged on replacing $G,T$ by
$G\otimes T',T\otimes T'$ with $T'\ne0$. Indeed one can
replace $D$ by $D\otimes T'$ without changing either normalized
rank. Conversely, every choice in the enlarged problem is allowed
in the original one by including $T'$ in $L$.

\begin{lem}\label{lem:onecut}
Let $B,B'$ have constant normalized ranks $v,v'$.
Given $C\subset G\otimes F'$ with $r_{B'}(C)\le\eta$,
for all $\lambda,\lambda'\ge0$ one has
\begin{equation}\label{eq:onecut}
 h_B(G;\lambda+v'\lambda')\ge h_B(C;\lambda)
           +h_{B\otimes B'}(G;\lambda')-\lambda'v\eta .
\end{equation}
For $n$ successive such restrictions, using a new copy of $F'$
each time, let $Y$ be the final subspace. Then for $0\le t\le n$
\begin{equation}\label{eq:allcuts}
 h_B(G;\lambda+t v'\lambda')\ge h_B(Y;\lambda)
           +t\big(h_{B\otimes B'}(Y;\lambda')-\lambda'v\eta\big).
\end{equation}
\end{lem}
\begin{proof}
Extend $D$ at $G$ by tensoring with $F'$ and put
\[
        D_0=D\otimes F',\qquad
        D_1=D_0+C\otimes L\otimes F .
\]
In the quotient for $q(G,D_0)$ first take the image from
$W\otimes C\otimes L\otimes F$, and then divide by it.
This gives the exact identity
\[
            q(G,D)=q(C,D_0)+q(G,D_1)
\]
where $F'$ enters $T$ for the first term on the right and the
last family for the second. The rank terms satisfy
\[
 r_B(D_0)=r_B(D),\qquad
 r_{B\otimes B'}(D_1)
          \le v'r_B(D)+v r_{B'}(C)
\]
by subadditivity on sums and multiplication of ranks on tensor
products. Use these subspaces on the right of \eqref{eq:onecut}
and take the infimum on the left.

For integer $n$, apply \eqref{eq:onecut} first with parameter
$\lambda+(n-1)v'\lambda'$ for $C$ and then successively
decrease this parameter by $v'\lambda'$. Every term with
$B\otimes B'$ is bounded below by its value on $Y$, by
monotonicity and invariance under additional tensor factors.
This gives \eqref{eq:allcuts} at $n$. At $0$ it follows from
the same monotonicity. Concavity gives the intermediate values.
\end{proof}

\subsection{Two directions of restriction}\label{sec:r10_rectangle}
\sectionopening{In this subsection, we apply Lemma~\ref{lem:onecut} in two directions
to derive \eqref{eq:rectangle} from \eqref{eq:fourterminal}
(Proposition~\ref{prop:rectangle}). Combining the bounds on complementary
sets gives \eqref{eq:rectsep}, used in Subsections~\ref{sec:slopecompare}
and~\ref{sec:area-pairing}.}

Take two families $B_i$ on $F_i$ of positive constant
normalized rank $v_i$ for $i=1,2$. For $I\subset\{1,2\}$
use the tensor product $B_I$ and product of ranks $v_I$,
with empty products one. Fix $a,x>0$, $\varepsilon,e,\Lambda\ge0$
and functions $\alpha,\beta:\Omega\to\R$. For $u,v\ge0$ put
$\kappa=(1+u)(1+v)$ and set
\[
 \begin{array}{c|cccc}
 I&\varnothing&\{1\}&\{2\}&\{1,2\}\\ \hline
 P_I&\alpha\beta&a\beta&a\alpha&a^2.
 \end{array}
\]

\begin{prop}\label{prop:rectangle}
Starting at $G$, suppose there are at least $u/(av_1)$
successive restrictions as in Lemma~\ref{lem:onecut} with
$B'=B_1$, followed by at least $v/(av_2)$ with $B'=B_2$,
ending at $Z$. At each step in direction $i$ assume
$\eta\le\varepsilon x v_i\mu_0$. Suppose
$\Delta=x\mu_0-r_1(Z)\le\varepsilon x\mu_0$ and for each
of the four subsets $I$ suppose that
\begin{equation}\label{eq:fourterminal}
 h_{B_I}(Z;a^{|I|}\Lambda)
   \ge v_I\left\{x\left(\int_\Omega P_I\,d\mu-a^{|I|}e\right)
                         -a^{|I|}\Lambda\Delta\right\}.
\end{equation}
Then
\begin{equation}\label{eq:rectangle}
 h_1(G;\kappa\Lambda)\ge
    x\left\{\int_\Omega(\alpha+u)(\beta+v)\,d\mu
                 -\kappa e-3\kappa\Lambda\varepsilon\mu_0\right\}.
\end{equation}
\end{prop}
\begin{proof}
Let $t_1=u/(av_1)$, $t_2=v/(av_2)$, and write $Y$ for the
subspace between the two chains. First apply \eqref{eq:allcuts}
to the first chain with
\[
  B=1,\quad \lambda=(1+v)\Lambda,\qquad
                      \lambda'=a(1+v)\Lambda .
\]
This leaves the two terms at $Y$ with families $1,B_1$,
coefficients $1,t_1$, and the indicated values of the parameter. Apply
\eqref{eq:allcuts} to each along the second chain, taking
$(\lambda,\lambda')=(\Lambda,a\Lambda)$ and
$(a\Lambda,a^2\Lambda)$ respectively. The sum of the
three error terms is at most
\[
 (u(1+v)+v+uv)\Lambda\varepsilon x\mu_0
            \le 2\kappa\Lambda\varepsilon x\mu_0 .
\]
The four remaining terms have coefficients
$1,t_1,t_2,t_1t_2$. Apply \eqref{eq:fourterminal} with
these coefficients. The main terms add up to the integral
in \eqref{eq:rectangle} times $x$, and the further subtractions
are $\kappa x e+\kappa\Lambda\Delta$. This proves the estimate.
\end{proof}

\paragraph{Combining complementary sets.}
Now let the whole measure have mass one. Use the superscript
$U$ on $r,h$ to restrict its weights to a subset $U$.
Suppose $G\subset E$ with $r_1^{U^c}(G)\le\varepsilon x$.
Use Proposition~\ref{prop:rectangle} with weights on $U$
starting at $G$, and with weights on $U^c$ starting at
$E$. The directions and families are allowed to differ in
these applications. Denote the two pairs of widths by
$(u,v),(u',v')$ and the maximum of the two values of
$\kappa$ by $K$. Evaluate the first infimum at $D=0$
and the second at $D=G$, without extra tensor factors.
Since $q(G,0)+q(E,G)=\dim((W\otimes E)/J)$, we obtain
\begin{align}
 \frac{\dim((W\otimes E)/J)}{x}
   &\ge \int_U(\alpha+u)(\beta+v)\,d\mu
           +\int_{U^c}(\alpha+u')(\beta+v')\,d\mu
            \notag\\[-2pt]
   &\hspace{12mm}{}-2K e-4K\Lambda\varepsilon .
                                           \label{eq:rectsep}
\end{align}
The last error includes $K\Lambda\varepsilon$ from the choice
$D=G$ on $U^c$.

\subsection{A sharp polynomial example}\label{sec:r10_grid}
\sectionopening{In this subsection, we realize the four inequalities
\eqref{eq:fourterminal} by polynomial multiplication and interpolation
on a Cartesian grid (Lemma~\ref{lem:r10_grid}). This proves sharpness
of \eqref{eq:rectangle} in the limit. We return to this example in
Subsection~\ref{sec:slopecompare}.}

Take integers $m,n\ge1$, $r,s\ge0$, $a\ge2$, and a field
with sufficiently many elements. Write
\[
 E=k[X,Y]_{\deg_X\le r,\ \deg_Y\le s},\qquad
 W=k[X,Y]_{\deg_X<m,\ \deg_Y<n}.
\]
Let $J$ be the kernel of multiplication and $A_p$ evaluation
at $p$ on a uniformly weighted Cartesian grid with at least
$m+r+a$ distinct first coordinates and $n+s+a$ distinct
second coordinates. Use $\alpha=m$, $\beta=n$, $x=1$,
$u=r$, $v=s$, $G=E$. The quotient in \eqref{eq:rectsep}
has dimension $(m+r)(n+s)$ by factoring monomials.

\begin{lem}\label{lem:r10_grid}
For the polynomial spaces and grid above, the hypotheses of
Proposition~\ref{prop:rectangle} hold on the whole grid with
$e=0$, $\varepsilon=(r+s)/a$ and $\Lambda=(m+r)(n+s)$.
\end{lem}
\begin{proof}
In direction one let $F_1=k[T]_{<a}$ with evaluation at
the first coordinate, and in direction two use the second
coordinate. Thus $v_1=v_2=1/a$. Make $r$ restrictions in
the first direction and $s$ in the second. At each first
restriction introduce a new variable $T_i$ and retain the
subspace having a factor $X-T_i$, with the remaining
$X$-degree bound reduced by one and the remaining $T_i$-degree
strictly below $a-1$. Continue with $Y-T'_j$ in the other
direction. Each restricted subspace lies in the preceding
one tensored with the new polynomial space. Each restriction
has rank zero for the indicated family, because $X,T_i$
or $Y,T'_j$ are evaluated at the same coordinate. The terminal
space is
\[
 Z=\prod_{i=1}^r(X-T_i)\prod_{j=1}^s(Y-T'_j)
      \ \bigotimes_{\tau\in\{T_i,T'_j\}} k[\tau]_{<a-1},
\]
where the tensor product ranges over all introduced variables.
On evaluation of $X,Y$ alone the product of linear factors stays
nonzero at every point. Thus $r_1(Z)=(1-1/a)^{r+s}=1-\Delta$
with $\Delta\le(r+s)/a$.

For any $I$ and any choice of $L,D$, multiply the factors in
$W,E$ and the new $F_i$, $i\in I$, identifying the new
variables with $X$ or $Y$, while retaining the earlier
variables and the vector factor $L$. This linear map kills
$J$ in the first two factors. Its image on the numerator
for $q(Z,D)$ before quotienting has normalized dimension
\[
  (1-\Delta)v_I
      (m+(a-1)\mathbf1_{1\in I})(n+(a-1)\mathbf1_{2\in I})
        \ \ge\ (1-\Delta)v_I P_I .
\]
Indeed multiplication by the common product of linear factors
is injective, and all monomials in the displayed ranges before
that multiplication are obtained. Its image on $W\otimes D$
has $X,Y$ degrees strictly below
\[
     d_1=m+r+(a-1)\mathbf1_{1\in I},\qquad
     d_2=n+s+(a-1)\mathbf1_{2\in I}.
\]
Values on any $d_1$ by $d_2$ subgrid determine each such
vector polynomial by univariate interpolation in succession.
At a point of that subgrid the value space has dimension
at most the rank of the evaluation on $D$, since $W$ evaluates to scalars.
Summing and averaging over subgrids therefore bounds the
normalized dimension of this second image by
$d_1d_2 r_{B_I}(D)\le a^{|I|}\Lambda r_{B_I}(D)$.
Consequently the first image dimension minus this bound is
a lower bound for $q(Z,D)$. As $P_I\le a^{|I|}\Lambda$,
this proves \eqref{eq:fourterminal} for every auxiliary space.
\end{proof}

Taking $\varepsilon=(r+s)/a$ and letting $a$ tend to infinity
in \eqref{eq:rectangle} recovers the full dimension from below,
using $D=0$ to compare with the actual quotient.
One may take an infinite field and a growing grid.

This example establishes sharpness of the rank estimate.
It does not construct the arithmetic evaluation spaces for
a Maass eigenform.

\subsection{A finite upper estimate from a filtration}\label{sec:r10_filtration}
\sectionopening{In this subsection, we compute $H(\lambda)$ using a filtration with
strictly decreasing slopes (Lemma~\ref{lem:finitefiltration}) and
bound it in terms of an intersection number under
\eqref{eq:ylayer}--\eqref{eq:pretest}
(Proposition~\ref{prop:upperfiltration}). We apply the bound in
Subsection~\ref{sec:area-pairing}.}

On a nonzero vector space
$V$ take finitely many linear maps $A_p$ with positive real
weights $\mu_p$ and joint kernel zero. Write
\[
 r(U)=\sum_p\mu_p\dim A_p(U),\qquad
 H(\lambda)=\frac1{r(V)}
       \min_{U\subset V}\{\dim V-\dim U+\lambda r(U)\}
           \quad(\lambda\ge0).
\]
Only finitely many rank tuples occur. We always mean linear
subspaces, including zero and the whole space.

\begin{lem}\label{lem:finitefiltration}
There is a filtration $0=V_0\subsetneq\cdots\subsetneq V_n=V$
with strictly decreasing slopes
\[
  d_i=\frac{\dim V_i-\dim V_{i-1}}{r(V_i)-r(V_{i-1})}>0
\]
such that, for $p_i=r(V_i)/r(V)$ and $w_i=p_i-p_{i-1}$,
\[
       H(\lambda)=\sum_i w_i\min(d_i,\lambda).
\]
On the quotient $V_i/V_{i-1}$ evaluate modulo $A_p(V_{i-1})$
at each point. For that system the corresponding function
is $\min(d_i,\lambda)$.
\end{lem}

\begin{proof}
At each step choose $V_i$ maximizing the slope among strict
extensions of $V_{i-1}$, taking one of largest dimension in
case of equality. At the first step the denominator is positive
by the common kernel condition. If a further strict extension
of $V_i$ leaves $r$ unchanged, it would have given a larger
slope in the preceding maximization. This proves positivity at
every step. A next slope at least the preceding one would give
at least the preceding slope across the two steps together by
a weighted average, contrary to the choice. Thus the slopes
decrease strictly.

For a subspace $U$ put $U_i=U\cap V_i$ and let $b_i,c_i$ denote
the increments of dimension and $r$ along the $U_i$.
The choice of slope gives
\[
   b_i\le d_i\big(r(U_i+V_{i-1})-r(V_{i-1})\big)\le d_i c_i .
\]
For the second inequality, $A_p(U_{i-1})$ is contained in
$A_p(U_i)\cap A_p(V_{i-1})$. Also $b_i\le d_i w_i r(V)$.
Consequently
\[
       d_i w_i r(V)-b_i+\lambda c_i
               \ge w_i r(V)\min(d_i,\lambda).
\]
Sum to obtain the lower bound. Taking the filtration member
at the end of the initial segment with $d_i>\lambda$ gives
equality. In the quotient every subspace has dimension at
most $d_i$ times its evaluation rank by the defining choice,
which gives the last assertion by testing zero and the whole
quotient.
\end{proof}

Use triples with the intersection form of
\S\ref{sec:markprojection}. Put $R_0=(1,1,0)$ and
$\mathcal V(X)=X\cdot X/2$, for a class $X$.

\begin{prop}\label{prop:upperfiltration}
Fix $\lambda,\delta,\epsilon_0\ge0$. Suppose the members
and successive quotients of the filtration carry classes
$X_i,Y_i$ in the space of triples. Put $X=X_n$, $X_0=0$,
$D=R_0\cdot X$ and assume $D\ge1+\delta$. For each
$u_i=\min(d_i,\lambda)$ determine $\ell_i$ and $Z_i$ by
\[
 \mathcal V(X)+D\ell_i+\delta|\ell_i|=u_i+\delta^2/4,\qquad
                        Z_i=X+\ell_i R_0 .
\]
Suppose further that at each step
\begin{align}
   \mathcal V(Y_i)&\ge u_i,\qquad Z_i\cdot Y_i\ge0, \label{eq:ylayer}\\
   Z_i\cdot(p_iX_i-p_{i-1}X_{i-1}-w_iY_i)&\ge0,
                                             \label{eq:quotest}\\
   p_i R_0\cdot(X_i-X)&\le\epsilon_0+
                  \delta\min(p_i,1-p_i).       \label{eq:pretest}
\end{align}
Then
\[
                  H(\lambda)\le \mathcal V(X)+\delta^2/4+
                                            \lambda\epsilon_0 .
\]
\end{prop}

\begin{proof}
The left side defining $\ell_i$ has slopes at least one,
so the $\ell_i$ are unique, nonincreasing, with
$\ell_1-\ell_n\le\lambda$. We chose the shift $\delta^2/4$
to complete a square, giving
$\mathcal V(Z_i)=u_i+(|\ell_i|-\delta/2)^2$.
Hence $Z_i\cdot Y_i\ge2u_i$. Indeed the form $\mathcal V$ in
coordinates $((a+b)/2,(a-b)/2,Z)$ is the square of the
first coordinate minus the squared norm of the others.
For $u_i>0$ the nonnegative pairing forces the first coordinates
to have the same sign. Cauchy--Schwarz in the remaining
coordinates and
$(ab-cd)^2-(a^2-c^2)(b^2-d^2)=(ad-bc)^2$
for $a\ge c\ge0$, $b\ge d\ge0$ give the assertion. At zero
use the sign assumption directly. Subtract $Z_i\cdot X$
to obtain
\[
    u_i\le \mathcal V(X)+Z_i\cdot(Y_i-X)-\delta|\ell_i|+\delta^2/4 .
\]
Multiply by $w_i$ and sum. By \eqref{eq:quotest} and
summation by parts,
\begin{align*}
 \sum_i w_i Z_i\cdot(Y_i-X)
 &\le\sum_{i<n}(\ell_i-\ell_{i+1})p_i R_0\cdot(X_i-X)\\
 &\le\lambda\epsilon_0+\delta\sum_i w_i|\ell_i|.
\end{align*}
For the last step apply \eqref{eq:pretest}, split each drop
$\ell_i-\ell_{i+1}$ into the drop in positive part and the
increase in negative part, and use the bounds $p_i$ and
$1-p_i$, respectively, on the minimum. The resulting sums
are bounded by the weighted means of the two parts by
telescoping. This proves the claim by
Lemma~\ref{lem:finitefiltration}.
\end{proof}

For instance, the first inequality of \eqref{eq:ylayer}
follows if each quotient system has
$H_i(t)^2\le t\mathcal V(Y_i)$ for $0<t\le\lambda$
and nonnegative $\mathcal V(Y_i)$. Take $t=u_i$ in the
quotient formula. This volume bound and
\eqref{eq:quotest}--\eqref{eq:pretest} are hypotheses about
the classes, independent of the existence of the filtration.

\subsection{A finite comparison through the evaluation maps}
\label{sec:slopecompare}
\sectionopening{In this subsection, we use the pointwise factorization
\eqref{eq:factortransport} to compare \eqref{eq:rectsep} directly
with $H(\lambda)$ (Proposition~\ref{prop:finitecompare}). The
hypotheses involve finitely many slope computations on the joint
images $M_I$. This gives an alternative comparison in
Subsection~\ref{sec:area-pairing}.}

Use the setting for the two complementary regions in
\eqref{eq:rectsep}, together with upper evaluation maps
$C_p:V\to V_p$ as in Lemma~\ref{lem:finitefiltration},
renamed to distinguish them from the lower maps $A_p$.
Write $r^S(U)=\sum_{p\in S}\mu_p\dim C_p(U)$, with
$r=r^\Omega$, $r(V)=x$. Let
$L:W\otimes E\to V$ be linear. Suppose for each $p$
there are a linear functional $\ell_p$ on $W$ and a
linear map $D_p:E_p\to V_p$ such that
\begin{equation}\label{eq:factortransport}
            C_p L(w\otimes e)=\ell_p(w)D_p A_p e .
\end{equation}
No surjectivity of $L$ is assumed.

For either region $S$ let $Z\subset E\otimes T$ be its
terminal subspace. For each $I\subseteq\{1,2\}$ write
$F=F_I$, $B_p=(B_I)_p$. Form the joint image
\[
 M_I=\operatorname{im}\left(
 ((L\otimes1_T)(W\otimes Z))\otimes F
  \xrightarrow{\oplus_{p\in S}\, C_p\otimes1_T\otimes B_p}
                 \bigoplus_{p\in S} V_p\otimes T\otimes F_p
                       \right).
\]
Let $\pi_p$ be coordinate projection and set
\begin{equation}\label{eq:finitecompare}
 R_I(c)=\frac1{|T||F|}
        \min_{Q\subseteq M_I}
        \left\{\dim M_I-\dim Q+
                      c\sum_{p\in S}\mu_p\dim\pi_p Q\right\}.
\end{equation}
There are only finitely many dimension tuples.
One may discard zero-weight points before forming the
image. For nonzero $M_I$ the minimum is given by the
slopes of Lemma~\ref{lem:finitefiltration} with the
indicated normalization.

\begin{prop}\label{prop:finitecompare}
Keep the chain, rank-deficit and initial subspace
assumptions for \eqref{eq:rectsep}. On each region
$S$, with widths $u_1,u_2$, replace \eqref{eq:fourterminal}
by the following finite set of inequalities. For each $I$ take
$0\le c_I\le a^{|I|}\Lambda$ with
\[
 R_I(c_I)\ge v_I\left\{
 x\left(\int_S P_I\,d\mu-a^{|I|}e\right)
                          -a^{|I|}\Lambda\Delta\right\},\qquad
 \sum_I c_I\prod_{j\in I}(u_j/a)\le\lambda+\epsilon_*,
\]
where $\Delta=x\mu(S)-r_1^S(Z)$ is computed with
the lower maps, and $\lambda,\epsilon_*\ge0$ are
common to the regions. If \eqref{eq:factortransport}
holds, the sum $\mathcal A$ of the two integrals
in \eqref{eq:rectsep} satisfies
\begin{equation}\label{eq:transportfree}
       \mathcal A\le H(\lambda)+\epsilon_*+2K e
                                         +4K\Lambda\varepsilon .
\end{equation}
\end{prop}

\begin{proof}
Fix $U\subseteq V$ and run the lower argument with
$J_U=L^{-1}(U)$. At the final subspace $Z$ take an
auxiliary space $L'$ and
$D\subseteq E\otimes T\otimes L'\otimes F$.
Write $R=T\otimes L'\otimes F$.
Map $W\otimes E\otimes R$ to the joint target above
tensored with $L'$, first applying $L$ to $W\otimes E$.
Write $Q'$ for the intersection of $M_I\otimes L'$
with the image of $J_U\otimes R+W\otimes D$.
Passing to the image cannot increase the quotient
dimension, so
\[
          q(Z,D)\ge\frac{|M_I||L'|-|Q'|}{|R|}.
\]
Moreover
\[
      \frac1{|R|}\sum_{p\in S}\mu_p
                         \dim(\pi_p\otimes1_{L'})Q'
                     \le v_I r^S(U)+r_{B_I}^S(D).
\]
Indeed $J_U$ maps into $U$ and the factors $B_p$
have normalized rank $v_I$. The factor $\ell_p(w)$
in \eqref{eq:factortransport} ensures that varying
$w$ in the second contribution only multiplies the
evaluated vectors by scalars.

The minimum in \eqref{eq:finitecompare} is unchanged
on tensoring the system with $L'$ and dividing by
$|L'|$. In one direction tensor a minimizer. In the
other direction filter $Q'$ by the initial coordinate
spaces of a basis of $L'$. The successive last-coordinate
images are subspaces $Q_j\subseteq M_I$ with dimensions
adding to $|Q'|$. Each $\pi_p Q_j$ lies in the
corresponding last-coordinate image for the filtration
of $(\pi_p\otimes1_{L'})Q'$. Hence
$\sum_j|\pi_p Q_j|\le |(\pi_p\otimes1_{L'})Q'|$.
Applying the original minimum to the $Q_j$ proves the
reverse inequality. We conclude for $J_U$ that
\[
 h_{B_I}^S(Z;a^{|I|}\Lambda)
             \ge R_I(c_I)-c_I v_I r^S(U)
\]
since $c_I\le a^{|I|}\Lambda$.

In the proof of Proposition~\ref{prop:rectangle} the
coefficient of the terminal term indexed by $I$ is
$\prod_{j\in I}(u_j/(av_j))$, where the empty
product is one. Thus the additional error on $S$
is at most $(\lambda+\epsilon_*)r^S(U)$.
Combine the two regions exactly as for \eqref{eq:rectsep}
and use
\[
 \dim((W\otimes E)/J_U)
           =\dim((\operatorname{im} L+U)/U)\le |V|-|U|.
\]
Since $r(U)\le x$, this gives
\[
 \mathcal A\le
 \frac{|V|-|U|+\lambda r(U)}x+\epsilon_*+2Ke+4K\Lambda\varepsilon .
\]
Minimizing over $U$ proves the claim.
\end{proof}

\paragraph{Cancellation before interpolation.}
In the preceding polynomial example on the whole grid
use multiplication for $L$, its polynomial image for
$V$, and evaluation for $C_p$. Then $r(V)=x=1$ and
\eqref{eq:factortransport} holds. Take
\[
      c_I=(m+(a-1)\mathbf1_{1\in I})
                        (n+(a-1)\mathbf1_{2\in I}).
\]
In the joint numerator image the common product of
linear factors defining $Z$ can be cancelled. Indeed
it is nonzero as a polynomial in the retained variables
both globally and at every point of the grid, so this
cancellation preserves the dimension of every subspace
and every evaluated dimension. The resulting vector
polynomials have separate degree bounds strictly below
the two factors of $c_I$. For every $Q\subset M_I$,
interpolating on each subgrid of the indicated sizes
and averaging therefore gives
$|Q|\le c_I\sum_p\mu_p|\pi_p Q|$.
Thus
\[
         R_I(c_I)=\frac{|M_I|}{|T||F|}
                              =(1-\Delta)v_I c_I .
\]
Since $P_I\le c_I\le a^{|I|}mn$, the terminal bounds
hold with $\Lambda=mn$ and $e=0$. In particular if
$m=n=1$ the sum $\sum_I c_I\prod_{j\in I}(u_j/a)$ is exactly $(1+u_1)(1+u_2)$.
The same calculation with $U=0$ gives the original
inequalities \eqref{eq:fourterminal} at this smaller $\Lambda$, since
$J_0=\ker L$.

\subsection{From the area comparison to the pairing}
\label{sec:area-pairing}
\sectionopening{In this subsection, we derive \eqref{eq:area-pairing} from
\eqref{eq:rectsep}, Proposition~\ref{prop:upperfiltration} and
\eqref{eq:ranktransport} (Proposition~\ref{prop:pairfromarea}).
We specify the bounds needed for \eqref{eq:farpair} and the
comparison needed to pass from a specialization to a generic class.}

Return to a probability space. Fix $s_1,s_2>0$ and put
\[
 d=2(s_1+s_2)+2,\qquad z=8d,\qquad c_i=z-3s_i/2.
\]
Let $g$ be bounded, real and of mean zero. Fix $U$ of mass $m$,
let $\alpha=1-g$, $\beta=1+g$ and prescribe the widths
\[
\begin{array}{c|cc}
        &\text{first}&\text{second}\\ \hline
 U      &c_1+s_1&c_2+2s_2\\
 U^c    &c_1+2s_1&c_2+s_2
\end{array}
\]
in \eqref{eq:rectsep}. They have means
$r=z+s_1(1/2-m)$ and $t=z-s_2(1/2-m)$.
Write $\mathcal A$ for the sum of the two integrals there.

\begin{prop}\label{prop:pairfromarea}
Let $F=(a_0,b_0,Z)$ with $a_0,b_0\ge0$, $a_0+b_0\le2$.
Assume
\[
        \|N\|^2=s_1s_2m(1-m),\qquad X=F+(r,t,N).
\]
Suppose there are systems as in \eqref{eq:rectsep} and
Proposition~\ref{prop:upperfiltration}, with these integrals
and this $X$ respectively, satisfying
\begin{equation}\label{eq:ranktransport}
         \dim((W\otimes E)/J)/x\le H(\lambda)+\epsilon_* .
\end{equation}
Then
\begin{align}
 (r,t,N)\cdot(F-R_0)
     &\ge -(s_1+s_2)\int_U g\,d\mu-\int g^2\,d\mu-\mathcal E,
                                      \label{eq:area-pairing}\\
 \mathcal E&=2K e+4K\Lambda\varepsilon+\epsilon_*
                      +\delta^2/4+\lambda\epsilon_0 . \notag
\end{align}
\end{prop}
\begin{proof}
Subtracting the two means of the factors in the integrand
leaves $-s_1(\mathbf1_U-m)-g$ and $s_2(\mathbf1_U-m)+g$.
Expanding their product gives
\[
 \mathcal A=(1+r)(1+t)-s_1s_2m(1-m)
               -(s_1+s_2)\int_U g\,d\mu-\int g^2\,d\mu.
\]
By the two estimates and \eqref{eq:ranktransport},
$\mathcal A\le\mathcal V(X)+\mathcal E$. Now
\[
 \mathcal V(X)=\mathcal V(F)+rt-\|N\|^2+(r,t,N)\cdot F
\]
and $\mathcal V(F)\le a_0 b_0\le1$. Cancellation gives
\eqref{eq:area-pairing}.
\end{proof}

Alternatively assume the hypotheses of
Proposition~\ref{prop:finitecompare} and the upper
filtration hypotheses of Proposition~\ref{prop:upperfiltration}.
Then \eqref{eq:transportfree} gives exactly the bound
$\mathcal A\le\mathcal V(X)+\mathcal E$ used in the proof.
Then there is no separate requirement
\eqref{eq:ranktransport}.

The same proof works for a sequence of finite systems with
the displayed quantities converging and with an extra error
tending to zero in \eqref{eq:ranktransport}. Only the masses,
the integral over $U$ and the second moment of $g$ enter
the numerical comparison. Even for a nonatomic space they can
be retained on a finite space. On each part of positive mass
use its conditional mean $h$ and variance $v$, and let
$|g|\le M$. If $M>|h|$, mix the point mass at $h$ with the
measure on $\{-M,M\}$ of mean $h$, giving the latter weight
$v/(M^2-h^2)\in[0,1]$. If $M=|h|$, use the point mass alone.
This reduction of the numerical data supplies neither the
four inequalities \eqref{eq:fourterminal} nor the comparison
\eqref{eq:ranktransport}.

For $F=(a_j,b'_j,JZ_j)$ in \eqref{eq:farnorm}, $g=u_j\psi$,
take
\[
 \theta_j=u_j^{3/5},\quad e=\theta_j^2,\quad
 \delta=2\theta_j,\quad \epsilon_0=10\theta_j^2,\quad
 \lambda=(4+2z)^2 .
\]
Here $J$ denotes the given isometry. We have
$R_0\cdot X\ge r+t\ge 1+\delta$ for large $j$. If the
systems exist with $\Lambda\varepsilon+\epsilon_*=o_U(u_j)$
then $\mathcal E+\int g^2\,d\mu=o_U(u_j)$, since $K$ is fixed.
In particular one may first take the other approximation
errors to zero for each fixed $j,U$. Equation
\eqref{eq:area-pairing} yields \eqref{eq:farpair} on this
space. Replacing the norm identity on $N$ by just
\eqref{eq:nearbound} would subtract the additional nonnegative
quantity $s_1s_2m(1-m)-\|N\|^2$ on the right. This explains
the role of the isometry in \eqref{eq:neariso}.

\paragraph{Passing from a specialization to a generic class.}
The generic $N$ may still be a contraction. The following
order comparison permits this. Write
\[
  \eta=(s_1(2-m),s_2(1+m),N),\quad C=(c_1,c_2,0),\quad
  \eta^c=(3s_1,3s_2,0)-\eta .
\]
Thus $\eta+C=(r,t,N)$. A subscript $\mathrm{sp}$ indicates a
second space of triples, with the same form on the first two
coordinates. Suppose the first two coordinates of
$\eta_{\rm sp}$ are unchanged and its third has the exact
norm required in Proposition~\ref{prop:pairfromarea}.
Suppose the latter proposition gives a bound
\[
       (\eta_{\rm sp}+C)\cdot(F_{\rm sp}-R_0)\ge B .
\]
Let $\deg$ stand for the ordered pair of first coordinates.
If $\deg F_{\rm sp}\le\deg F$ componentwise and
$\eta_{\rm sp}\cdot F_{\rm sp}\le\eta\cdot F$, then
$(\eta+C)\cdot(F-R_0)\ge B$. Indeed $C$ has nonnegative
degrees and the pairings with $R_0$ coincide on the two sides.

It suffices even to have such comparisons with $F$ replaced
by classes $F_\nu$ for every $\nu>0$ satisfying
\[
   \deg F_\nu\le\deg F+(\nu,\nu),\qquad
                  \eta^c\cdot F_\nu\ge\eta^c\cdot F.
\]
Here the lower bound $B$ is fixed, or may be replaced by $B-o(1)$
as $\nu$ tends to zero. For
\[
  (\eta+C)\cdot(F_\nu-F)=
   (z+3s_1/2,z+3s_2/2,0)\cdot(F_\nu-F)-\eta^c\cdot(F_\nu-F)
   \le (2z+3(s_1+s_2)/2)\nu.
\]
Let $\nu$ tend to zero. This argument uses only the intersection
with the complementary class in the indicated direction.

Thus a proof along these lines needs compatible arithmetic
evaluation systems, the four inequalities uniform in all
auxiliary spaces, the restrictions and separating subspace,
and a transfer as in \eqref{eq:ranktransport} to classes
satisfying \eqref{eq:ylayer}--\eqref{eq:pretest}. It further
requires the bounds \eqref{eq:farnorm} on common classes and
the indicated comparisons under specialization. These
realization problems are open here. In particular a choice
of Hilbert spaces giving the two desired scalar products
does not by itself produce the evaluations.

\section{Height bounds and orthogonal projection}
\label{sec:projectiontower}
\sectionopening{In this section, we derive the width bound \eqref{eq:narrowonetest} from three comparison inequalities. We then determine the minimum height for a prescribed width in one variable (Theorems~\ref{th:arbitrarywidth} and~\ref{th:tiltsharp}) and its order in several variables (Theorem~\ref{th:bilower}).}

We analyze the scalar estimate \eqref{eq:scalarprojection}.
The strategy of passing to a second specialized configuration,
changing one surface at a time and using widths of subspaces to
rule out a change in height is due to \emph{constantterm} \cite{CT}.
We give the numerical argument, including the effect of an
imperfect second specialization, and prove the requisite
height estimates in a model over a rational function field.
The existence of compatible geometric comparisons for the
Maass problem remains an additional hypothesis.

\subsection{Selecting the vector and the two comparison spaces}
\label{sec:r10_vector}
\sectionopening{In this subsection, we use the component of $w$ perpendicular to the range of $P$ to choose the vector in Lemma~\ref{lem:obstructionvector}. The second comparison space must satisfy \eqref{eq:blindtolerance} only on this vector.}

Use the triple notation of \S\ref{sec:markprojection}. Write
$[a,Z]=(a,a,Z)$, $R_0=[1,0]$, and use the maximum of the
two absolute values and the Hilbert norm for the norm of a
triple. Work over the reals, taking real parts of inner
products if necessary. For each Hilbert space we allow a
convex cone of triples containing all nonnegative combinations
of the two rulings $(1,0,0),(0,1,0)$ and contained in
\begin{equation}\label{eq:conetower}
 \{(a,b,Z):a,b\ge0,\ \|Z\|^2\le ab\}.
\end{equation}
The full cone in \eqref{eq:conetower} is one possibility.
In an intersection problem the prescribed cone might be
smaller. Say that $Z$ has bound $a$ if both $[a,\pm Z]$
belong to the prescribed cone. Maps act on the third
coordinate leaving the first two fixed.

At one mark let $J:F\to M$, $N:L\to M$ and $\tau:F_0\to F$
be isometries, $B=N^*J$, $P=\tau\tau^*$ and
\[
            w=B^*\eta,\qquad \eta\in L,\quad\|\eta\|\le1 .
\]
For example $N\eta$ could be the vector of
Lemma~\ref{lem:farfrompairs} in the common space. Suppose
$\eta$ has bound $a>0$, and the three isometries and their
adjoints preserve bounds. This last property is automatic
for the full cones, by contraction. For smaller cones it
requires a separate argument.

\begin{lem}\label{lem:obstructionvector}
Suppose that for some $z$ and $t>0$,
\[
       2\langle z,(1-P)w\rangle-\|(1-P)z\|^2>4t^2 .
\]
Put
\[
 r=(1-P)w,\qquad \Delta=\frac{r}{4a},\qquad
 E_0=B\Delta,\qquad D_0=B^*E_0 .
\]
Then $\Delta,E_0,D_0$ all have bound $1/2$,
$\Delta\perp\tau F_0$ and $\|D_0\|>2t^3/a$.
\end{lem}
\begin{proof}
Completing the square gives $\|r\|>2t$. The bounds on $w,Pw$
are both $a$, so $r$ has bound $2a$. This gives the three
bounds. Since
\[
  \langle Br,\eta\rangle=\|r\|^2,\qquad
          \|r\|\|B^*Br\|\ge\langle B^*Br,r\rangle=\|Br\|^2,
\]
we have $\|B^*Br\|\ge\|r\|^3$. Orthogonality is immediate.
\end{proof}

Thus failure of \eqref{eq:scalarprojection} supplies one such
vector, with $t=10^{-4}$, when the space and cone hypotheses
hold at all five marks. A uniform $a$ over the marks is
unnecessary. Even the bound on $\eta$ in the cone can be
weakened to approximation by vectors of norm at most one
each having some finite bound. Indeed the strict inequality
persists for one of them, with $z$ fixed.

We will use another pair of isometries $J':F\to M'$,
$N':L'\to M'$ for which
\begin{equation}\label{eq:blindtolerance}
                    \|N'^*J'\Delta\|\le\kappa .
\end{equation}
We require this inequality only for $\Delta$.
In particular, it holds with $\kappa=0$ if the range of
$J'^*N'$ is contained in $\tau F_0$. The comparison will
require more than a choice of orthogonal copies. It will
use a specialization relating their heights to the original
ones.

\subsection{Changing the heights one coordinate at a time}
\label{sec:r10_heights}
\sectionopening{In this subsection, we compare the heights before and after each replacement. Proposition~\ref{prop:slotheight} gives a geometric bound for the difference from $H$ after $n-1$ replacements.}

Fix $n\ge2$, number the coordinates from $0$ to $n-1$, and
take triples $\lambda_i$ in copies of the cone on $F$ with
\[
        \|\lambda_i-[1,D_0]\|\le\epsilon\le1/16 .
\]
For an object $Y$ use a height of the form
\begin{equation}\label{eq:slotheight}
         \Gamma_\alpha(Y)=h(Y)+
                \sum_{i=0}^{n-1} w_i\,\alpha_i\cdot\xi_i(Y)
\end{equation}
where $w_i\ge0$, $\xi_i$ lies in \eqref{eq:conetower}, and
the dot is the intersection pairing. In a larger space we
use the isometric image of $\alpha_i$ in the pairing.
When processing $j>0$, earlier coordinates are $\lambda_i$
and later ones are $R_0$. We write $\Gamma_j(A;Y)$ for
\eqref{eq:slotheight} with $A$ in coordinate $j$. Set
\[
      s=1/\sqrt2,\qquad
      \theta=\frac{1-s+\kappa}{1-s-2\epsilon}.
\]
Assume $\kappa\le1$. The triples $[s,D_0]$,
$[1+\kappa,D_0],[1+\kappa,E_0],[1+\kappa,\Delta]$
all lie in their prescribed cones, have norm at most two
and have self-intersection at least $1/2$, since
$2(s^2-1/4)=1/2$. The same numerical bounds hold for the
$\lambda_i$ by $2((15/16)^2-(9/16)^2)>1/2$.

The comparison assumptions for a step specify
the directions of all specializations. At entry we require
\begin{equation}\label{eq:lowerthreshold}
                 \Gamma_j([s,D_0];Y)\ge H
\end{equation}
for a fixed real $H$. At each comparison the initial height
can be computed on a common space, with the specified
fibre there. With the \emph{replacement} triple the value
on this space is at least the height of the indicated next
object. The terms outside coordinate $j$ are unchanged when
making a replacement on the common space. Denote an arbitrary
fibre $(a',b',V)$ by $\xi$ and use a map such as $J$
on a triple in the sense fixed above. The three comparisons
in order are
\[
\begin{array}{c|c|c|c}
 \text{space} & \text{fibre} &\text{initial triple}
                   &\text{replacement triple}\\ \hline
 M & J\xi    & J[1+\kappa,D_0] & N[1+\kappa,E_0]\\
 M & N\xi    & N[1+\kappa,E_0] & J[1+\kappa,\Delta]\\
 M'& N'\xi   & J'[1+\kappa,\Delta] & J'R_0 .
\end{array}
\]
The three fibres may be different. In each line $\xi$
satisfies \eqref{eq:conetower} in the indicated domain.
An enlarged comparison space can be used provided it
preserves these three pairing comparisons. Earlier coordinates
need only admit a common realization of their chosen
$\lambda_i$ during the step. There is no such requirement
on their other triples. Later coordinates use just the
rulings. Throughout, the maps between objects must be
available simultaneously for the family under consideration.

\begin{prop}\label{prop:slotheight}
If these comparisons are available successively for
$j=n-1,\ldots,1$, with each resulting object satisfying the hypotheses at
the next step, the composite $\delta$ satisfies
\begin{equation}\label{eq:loweredheight}
 \Gamma_{(\lambda_0,R_0,\ldots,R_0)}(\delta Y)-H
               \le\theta^{n-1}(\Gamma_\lambda(Y)-H).
\end{equation}
\end{prop}
\begin{proof}
The first two replacements preserve the value because
$J^*NE_0=D_0$ and $N^*J\Delta=E_0$. In the last comparison
the initial value minus its replacement before multiplication by $w_j$
is
\[
     \kappa(a'+b')-2\langle N'^*J'\Delta,V\rangle
               \ge\kappa(a'+b'-2\|V\|)\ge0 .
\]
Thus the height with $R_0$ is at most the entering height
with $[1+\kappa,D_0]$.

For the entering fibre put $q=w_j(a'+b')$ and
$G=\Gamma_j([1,D_0];Y)-H$. Then
$G\ge(1-s)q$ by \eqref{eq:lowerthreshold}. Perturbing the
triple by $\epsilon$ changes the height by at most
$w_j\epsilon(a'+b'+2\|V\|)\le2\epsilon q$. Consequently
\[
   \Gamma_j([1+\kappa,D_0];Y)-H=G+\kappa q
           \le\theta (G-2\epsilon q)
           \le\theta(\Gamma_j(\lambda_j;Y)-H).
\]
The middle inequality follows by multiplication by
$1-s-2\epsilon$, also when $q=0$. The resulting object is precisely
in the form required for the next step. Iteration proves
\eqref{eq:loweredheight}.
\end{proof}

For compatibility with exponential estimates, set $d=2t^3/a$
in Lemma~\ref{lem:obstructionvector} and take
\[
       \rho=(1-d^2/14)^{1/6},\qquad 0<d<\|D_0\|\le1/2 .
\]
Then $7/8<\rho^6<1$ and
\[
     (1-\|D_0\|^2)(8-7\rho^6)<(1-d^2)(1+d^2/2)<1 .
\]
The same strict bound holds with $1-\|D_0\|^2$ replaced by
$\lambda_i\cdot\lambda_i/2$ for sufficiently small $\epsilon$,
uniformly in the copies. Also
\begin{equation}\label{eq:kappabudget}
        \theta\rho<1\quad\Longleftrightarrow\quad
        \rho\kappa+2\epsilon<(1-s)(1-\rho).
\end{equation}
This permits a positive error in \eqref{eq:blindtolerance}
chosen after $\Delta$ and before the length $n$.

\subsection{Widths from two signed heights}
\label{sec:r10_signed}
\sectionopening{In this subsection, we bound the width of a subspace by averaging heights for two opposite signs (Lemma~\ref{lem:twosigns}). Combined with Proposition~\ref{prop:slotheight}, this gives \eqref{eq:narrowonetest}.}

Let $V=\bigoplus_{\nu\in I}G_\nu$ be a finite sum of
finite-dimensional vector spaces over any field. Use a fixed
positive multiple $r$ of dimension and put
$p(X)=r(V)-r(X)$ for $X\subset V$. For a sign function
$u:I\to\{-1,1\}$ let $Q_s=\bigoplus_{u(\nu)=s}G_\nu$ and
define the width
\[
     W_u(X)=r(X)-r(X\cap Q_+)-r(X\cap Q_-).
\]
For instance the graph of an isomorphism $Q_+\to Q_-$ has
width $r(Q_+)$. We have $W_u(X)\ge0$, with equality if and only if
$X=(X\cap Q_+)\oplus(X\cap Q_-)$, and
\begin{equation}\label{eq:widthquot}
 W_u(X)=\sum_{s=\pm1}\big(p(X)-p(X+Q_s)\big)-p(X)\le p(X).
\end{equation}
Indeed the rank in the quotient of the image of $Q_s$ is
$r(Q_s)-r(X\cap Q_s)$.

For a height $\ell$ on partial quotients of $V/X$ and numbers
$c_\nu$, consider the inequalities
\begin{equation}\label{eq:onesummand}
  p(Y)\ell(Y)\ge p(Y+G_\nu)\ell(Y+G_\nu)
              +(p(Y)-p(Y+G_\nu))c_\nu,
\qquad Y=X+\sum_{\nu'\in A}G_{\nu'} .
\end{equation}
A product by zero corank means zero, with no height required.

\begin{lem}\label{lem:twosigns}
If every $c_\nu=H$, then \eqref{eq:onesummand} implies
$\ell(X)\ge H$ for $p(X)>0$. If for each $s=\pm1$ the
inequalities hold for $\ell_s$ and $c_\nu=H+s u(\nu)$, then
\[
        W_u(X)\le p(X)\left(\frac{\ell_+(X)+\ell_-(X)}2-H\right).
\]
\end{lem}
\begin{proof}
Add all the summands one at a time and telescope. The total
decrease in corank is $p(X)$. For the signed assertion add
the summands with $u(\nu)=s$ first. They give the larger
value $H+1$, giving
\[
  p(X)\ell_s(X)\ge(H-1)p(X)+2(p(X)-p(X+Q_s)).
\]
Average and apply \eqref{eq:widthquot}. Only these two
orders are needed.
\end{proof}

The same implications hold for limits of the displayed ranks
and weighted heights, since they involve only finite sums
and weak inequalities. In particular, suppose the steps in
Proposition~\ref{prop:slotheight} preserve $p$, that the
unsigned inequality supplies \eqref{eq:lowerthreshold}, and that
the mean of the two final signed heights is the final height
there. For the subspace $X$ this gives
\begin{equation}\label{eq:narrowonetest}
  W_u(\delta X)\le
     \theta^{n-1}p(X)(\Gamma_\lambda(X)-H).
\end{equation}
Each sign in a given family can use a different pair of
heights. All must use the same final object. The inequality
is automatic for $p=0$.

\subsection{A model with a product formula}
\label{sec:r10_product}
\sectionopening{In this subsection, we use the product formula on $k(T)$ to prove the quotient inequality \eqref{eq:onesummand} and bound the height after a block diagonal change of basis (Proposition~\ref{prop:weightedcost}).}

In this model we can also treat several sign functions separately.

Let $K=k(T)$, with arbitrary constant field $k$, and use
additive logarithms $v$ of absolute values, with
\[
  v_P(f)=-(\deg P)\operatorname{ord}_P f,\qquad
  v_\infty(f/g)=\deg f-\deg g
\]
for monic irreducible $P$ and nonzero polynomials $f,g$
in the second formula. Put $v(0)=-\infty$. Factorization
gives $\sum_v v(x)=0$ for $x\in K^\times$, and
$v(x+y)\le\max(v(x),v(y))$. All nonzero constants have
logarithm zero at every place. Choose real numbers $l_\nu(v)$
of finite support, one family per block, and put
$H_\nu=\sum_v l_\nu(v)$. Use coordinates adapted to the
blocks over $K$ and let $i\mapsto\nu(i)$ give the block.
Write $r=c\dim$ with $c>0$. For $X\subset V$, let $A$ represent
a surjection with kernel $X$, and set
\begin{equation}\label{eq:valuedheight}
 p(X)\ell(X)=c\sum_v\max_J\left\{
 v(\det A_J)+\sum_{i\in J}l_{\nu(i)}(v)\right\}.
\end{equation}
Here $|J|=\operatorname{codim}X$. For $X=V$ we use the
empty minor of value one. The sum has finite support.
Changing the basis of the quotient adds zero
by the product formula. A constant change of basis inside a
block also leaves it invariant. Expand the new minors in the
old ones and apply the maximum inequality, then use the
inverse change for equality.

\begin{prop}\label{prop:weightedcost}
Formula \eqref{eq:valuedheight} satisfies
\eqref{eq:onesummand} with $c_\nu=H_\nu$.
Suppose also that $X$ is obtained from a constant subspace
$X_0$ by a block diagonal automorphism with blocks $\Phi_\nu$,
and $X_0$ contains the direct sum of constant subspaces
$B_\nu\subset G_\nu$ preserved by the respective automorphisms.
Write $e_\nu=\dim(G_\nu/B_\nu)$, $U_\nu$ for the matrix
induced by $\Phi_\nu^{-1}$ on this quotient in constant bases,
and choose a reference family $l_*(v)$ of sum $H$. Put
\begin{equation}\label{eq:paircost}
 C_\nu=\sum_v\max_{J,L,\ |J|=|L|}
    \left\{v\big(\det (U_\nu)_{J,L}\big)
              +|J|(l_\nu(v)-l_*(v))\right\}.
\end{equation}
Then
\begin{equation}\label{eq:pairupperheight}
         p(X)(\ell(X)-H)\le c\sum_\nu C_\nu.
\end{equation}
In particular $C_\nu\le e_\nu\eta$ for all $\nu$ gives
an upper bound $\eta\sigma$ where $\sigma=c\sum_\nu e_\nu$.
\end{prop}
\begin{proof}
At a partial quotient with kernel $Y$, choose a basis for
the target starting with the image of $G_\nu$. The columns
from this block have zero lower part. Fix columns from it
forming a basis for the image, and complete them at each
place by columns giving the maximum for the lower part.
The latter matrix represents the quotient with kernel
$Y+G_\nu$. The determinant factors, and the fixed minor in
the first block contributes just its size times $H_\nu$
on summation. This proves \eqref{eq:onesummand}.

For the upper bound factor out the $B_\nu$ first. In adapted
bases their columns vanish and have no effect. If $A_0$
is a constant matrix defining the remaining quotient with
kernel induced from $X_0$, then $A=A_0\bigoplus_\nu U_\nu$
defines the desired one. By determinant expansion a minor
using $j_\nu$ columns from block $\nu$ is a sum of constant
multiples of products of minors of orders $j_\nu$ in the
$U_\nu$. Subtract $(\sum j_\nu)l_*(v)$ locally from the
weighted expression. By the maximum inequality the remainder
is bounded by the sum of the local maxima in
\eqref{eq:paircost}. Sum and multiply by $c$.
\end{proof}

Each $C_\nu$ is itself one two-block height excess. Use the
quotient matrix $(I_{e_\nu},U_\nu)$ with weights $l_*,l_\nu$
and subtract $e_\nu H$ in unscaled dimension. Expanding along
the identity columns gives exactly \eqref{eq:paircost}. For
a scalar matrix $U_\nu=fI_{e_\nu}$ the height excess per dimension
is $\sum_v(v(f)+l_\nu(v)-l_*(v))_+$, where $x_+=\max(0,x)$.
This computation explains the use of paired systems and why
the sum of the dimensions of the varying parts is the relevant
factor, even when the corank of $X$ is much smaller.

\subsection{Width of a graph after specialization}
\label{sec:graphsurvival}
\sectionopening{In this subsection, we choose a constant change of basis after fixing the specialization. Theorem~\ref{th:coefficientgraph} gives a lower bound for the resulting width in terms of the degree.}

Here a specialization of constants is reduction in a valuation
ring $\mathcal O$ of $k$ to its residue field $\bar k$.
Thus for every $a\in k^\times$ at least one of $a,a^{-1}$
is integral. Extend to $K$ by giving a nonzero polynomial
the value of its coefficient of largest absolute value, in
the ordered value group of the valuation. This is multiplicative
because after scaling each polynomial to have integral
coefficients and one unit coefficient, the reductions multiply
to a nonzero polynomial. The residue field of the extension
is $\bar k(T)$. The base valuations $v$ in
\eqref{eq:valuedheight} are separate from this valuation.

For a subspace $X$ reduce its integral vectors and take their
image $\delta X$. A basis matrix can be normalized by making
a minor of maximal absolute value the identity by a change
of basis. All entries are then integral by Cramer's rule.
The integral vectors are precisely the integral combinations
of these basis vectors. Thus dimension is preserved. Also
$\delta(X\cap Y)\subset\delta X\cap\delta Y$ and
$\delta(X+Y)\supset\delta X+\delta Y$. For a quotient matrix
normalized in this way the specialized kernel is the kernel
of its reduction. Indeed inclusion holds, and both dimensions
are the same. A finite succession of such reductions, keeping
$T$ fixed, can be treated as one. For two steps take the
subring of the first valuation ring consisting of elements
whose residues lie in the second. Either a given nonzero
element or its inverse lies in this ring, by considering first
the nonunits and then the units of the first ring. The
residue is the successive residue. On polynomials normalized
for this combined valuation, a unit coefficient remains a
unit at both steps, so the construction on $K$ agrees with
successive reduction. Use the same normalized basis to see
the assertion for subspaces.

This operation also illustrates a height comparison in
Proposition~\ref{prop:slotheight}. Suppose all finite places
supporting some weight are monic integral polynomials with
distinct monic irreducible reductions of unchanged degrees.
Use the same weights on these reductions and at infinity.
Then
\[
                  \ell(\delta X)\le\ell(X)
                        \qquad(p(X)>0).
\]
To prove this, clear denominators of the quotient minors and
divide by their common polynomial factor, obtaining primitive
polynomials $m_J$. Such a common scaling leaves the height
unchanged. Multiply all by a scalar so that their coefficients
are integral with at least one unit. Their reductions represent
the minors of the specialized quotient up to a common factor
in $\bar k(T)^\times$. Indeed the ratios to a minor surviving
reduction are exactly those obtained by the normalized basis
construction. The degrees do not increase. At a weighted
finite place the order cannot decrease, by division by a
monic integral polynomial before reduction. At every other
finite place the original local term was zero by primitivity
and the new one is nonpositive. This proves the comparison
term by term, allowing new common factors.

\begin{thm}\label{th:coefficientgraph}
Let $\Phi\in\GL_e(k(T))$, $e\ge1$. Suppose a common nonzero
polynomial denominator makes the entries polynomials of degree
at most $D$. There is $P\in\GL_e(k)$, allowed to depend on
the specialization, such that
\begin{equation}\label{eq:survived}
 \frac{W_u(\delta\operatorname{graph}(\Phi P))}{ce}
               \ \ge\ \frac{\lceil e/(D+1)\rceil}{e}
\end{equation}
for the cut between the two copies of $K^e$.
In fact $D+1$ can be replaced throughout by the dimension over
$k$ of the span of all the entries of $\Phi$.
\end{thm}
\begin{proof}
Normalize the denominator $g$ to have integral coefficients
and a unit coefficient, and write $A=g\Phi$. Stack the
coefficient matrices of $A$ in degrees $0,\ldots,D$ into
a matrix with $e$ columns. This has rank $e$ by invertibility.
Choose $P$ to be the inverse of a maximal absolute value
$e\times e$ minor matrix of the stack. The product stack is
integral with a full rank reduction. The graph therefore
reduces to the graph of $\overline{AP}/\bar g$. Its width
is $c$ times the rank $q$ of $\overline{AP}$ over $\bar k(T)$.
Indeed its intersection with the first block is the kernel
and its intersection with the second is zero.

Choose $q$ independent equations of the reduced matrix. A constant
vector annihilated by all their coefficient covectors is killed by the
whole polynomial matrix. The full rank of the reduced stack
forces this vector to be zero. Hence $q(D+1)\ge e$.
For the refinement put $d'$ equal to the dimension of the
span of the entries. The same dimension applies to the entries
of $AP$, since right multiplication by $P$ is invertible and
constant and the denominator is common. The coefficient vectors
of these entries have rank $d'$, which cannot increase on
reduction. Each of the chosen equations therefore imposes at most
$d'$ scalar equations on a constant vector. Thus $qd'\ge e$.
\end{proof}

\begin{cor}\label{cor:twoblocks}
Suppose \eqref{eq:narrowonetest} holds with the same
specialization of constants for all graphs of $\Phi P$
with $P\in\GL_e(k)$. Suppose their initial heights
$\Gamma_\lambda$ are given by \eqref{eq:valuedheight} for
two blocks with weights $l_*,l_1$ of equal sum $H$. Let
$C_1$ in \eqref{eq:paircost} for $U_1=\Phi^{-1}$ satisfy
$C_1\le e\rho^n$. Then
\[
           \frac{\lceil e/d'\rceil}{e}
                          \le \theta^{n-1}\rho^n .
\]
In particular for \eqref{eq:kappabudget} there can be no
unbounded sequence of these comparisons with
$\min(d',e)=o((\theta\rho)^{-n})$.
\end{cor}
\begin{proof}
All the graphs have the same height by constant change
of basis. Their excess times $p=ce$ equals $cC_1$ by
the quotient matrix $(I_e,-\Phi^{-1})$ for $P=I_e$.
Apply \eqref{eq:narrowonetest} to the graph in
Theorem~\ref{th:coefficientgraph}. The left side of the
claimed inequality is at least $1/\min(d',e)$.
\end{proof}

\subsection{A dimension-free estimate for unscaled heights}
\label{sec:costrigidity}
\sectionopening{In this subsection, we bound the codimension of a subspace taken into a scalar multiple of $k^e$ by $U$ (Theorem~\ref{th:costrigidity}). For graphs, Proposition~\ref{prop:graphcost} gives the stronger inequality \eqref{eq:costwidthcontradiction} under the hypotheses of Corollary~\ref{cor:twoblocks}.}

For the precise formula \eqref{eq:valuedheight} there is
a stronger argument. The normalization matters. Here no
factor tending to zero multiplies the logarithms $v$.

\begin{thm}\label{th:costrigidity}
Let $U\in\GL_e(k(T))$ and let the finitely supported real
numbers $l(v)$ have sum zero. Put
\[
 C=\sum_v\max_{J,L,\ |J|=|L|}
       \big\{v(\det U_{J,L})+|J|l(v)\big\}.
\]
There are $f\in k(T)^\times$ and a subspace $W\subset k^e$
of codimension at most $2C$ over $k$ such that
\[
                        U W\subset f k^e .
\]
Consequently for every specialization of constants as in
\S\ref{sec:graphsurvival} there is $P\in\GL_e(k)$ such that
\[
       W_u(\delta\operatorname{graph}(U^{-1}P))
                                           \ge c(e-2C) .
\]
\end{thm}
\begin{proof}
At each place diagonalize $U$ by invertible changes of basis
over the local valuation ring,
and denote the logarithms of the absolute values of the
diagonal entries in decreasing order by $a_i(v)$.
To diagonalize, move an entry of largest absolute value to
the upper left and use its integral ratios with the other
entries with the same first or second index to clear them. Continue on
the remaining matrix. For each size $j$ the largest
logarithm among minors is invariant under each operation,
by expansion and the inverse operation, hence equals
$\sum_{i\le j}a_i(v)$. In particular the local contribution to $C$ is
$\sum_i(a_i(v)+l(v))_+$. The sum of all $a_i(v)$ over
$i,v$ is zero by the product formula for $\det U$. It
follows that
\[
                     \sum_{v,i}|a_i(v)+l(v)|=2C .
\]

Choose at every place a median $m_v$ among the $a_i(v)$,
for example the entry of index $\lceil e/2\rceil$. A median
minimizes the sum of absolute deviations by pairing extremes.
Thus $E=\sum_{v,i}|a_i(v)-m_v|\le2C$. At each finite place
$m_v$ is an integer multiple of $\deg P$, vanishing off a
finite set. Take $f=\prod_P P^{-m_{v_P}/\deg P}$. Its only
possible discrepancy from $m_v$ is at infinity, and there
\[
       e|v_\infty(f)-m_\infty|
          =e\left|\sum_v m_v\right|
          =\left|\sum_{v,i}(m_v-a_i(v))\right|\le E.
\]
Consequently
\begin{equation}\label{eq:totalpoles}
    \sum_{v,i}(a_i(v)-v(f))_+
       =\tfrac12\sum_{v,i}|a_i(v)-v(f)|\le E\le2C .
\end{equation}
The equality uses the product formula again.

Require $(U/f)w$ to be integral at $v$ for $w\in k^e$.
In the local diagonalization a diagonal factor with a pole
of order $b>0$ requires the corresponding coordinate after
the integral change of basis to vanish modulo the $b$-th
power of the maximal ideal. This imposes at most $b\deg P$
linear conditions over $k$ at $P$, and $b$ at infinity.
Indeed the local quotient is $k[T]/(P^b)$ at $P$ by polynomial
division and inversion of denominators prime to $P$, and
$k[T^{-1}]/(T^{-b})$ at infinity. These dimensions are
exactly the positive logarithms in \eqref{eq:totalpoles}.
The intersection $W$ of all the kernels therefore has
codimension at most $2C$. Having no poles, $(U/f)w$ is
constant for every $w\in W$.

Write $r_0=\dim W$ and choose a basis $w_1,\ldots,w_{r_0}$
of $W$ integral for the specialization of constants, with
independent reductions, by the maximal minor construction.
Choose $\lambda\in k^\times$ so that $\lambda/f$ is a unit
for the extended specialization valuation. This is possible
since its value group is that of $k$. Start $P$ with the
$r_0$ independent constant columns $\lambda Uw_i/f$. Complete
to an invertible constant matrix and scale each remaining
column by a nonzero constant so that its image under $U^{-1}$
is integral for this valuation. Then $U^{-1}P$ is integral
and its first $r_0$ columns reduce to a common nonzero scalar
times the independent reductions of the $w_i$. Its graph
reduces to a graph of width at least $cr_0$.
\end{proof}

For the stronger assertion about a constant subspace, the
factor two in $e-2C$ is sometimes necessary. For instance let
$U=TI_2-A$ with $A$ having irreducible quadratic characteristic
polynomial $P$ over $k$. The two logarithms in decreasing
order are $(1,1)$ at infinity and $(0,-2)$ at $P$, as seen
from the entries and the determinant. At every other place
they are zero. Taking $l(\infty)=-1$, $l(v_P)=1$ and zero
elsewhere gives $C=1$. No nonzero constant vector $w$ has
$Uw$ a rational multiple of a constant vector, since $w,Aw$
would be dependent over $k$.

For the graph itself we can improve the estimate. For a subspace
$E\subseteq (k(T)^e)^*$ of dimension $j$, let $A$ be a matrix
whose coordinate functionals form a basis of $E$. Put
\[
 \deg E=\sum_v\max_{|I|=j}v(\det A_{:,I}).
\]
This definition is independent of the basis by the product formula.

\begin{lem}\label{lem:r10_degree}
The degree of $E$ is the minimum of $\sum_{i=1}^j\deg b_i$
over bases $b_1,\ldots,b_j$ of $E$ with polynomial entries,
where $\deg b_i$ is the maximum degree of its entries.
In the notation of Theorem~\ref{th:costrigidity}, if $E$ is
spanned by $j$ independent coordinate functionals of $Q U^{-1}P$
with $P,Q\in\GL_e(k)$, then $\deg E\le C$.
\end{lem}
\begin{proof}
For $j=0$ both assertions follow from the empty minor.
Otherwise clear denominators and choose a polynomial basis
minimizing the sum of degrees. The leading coefficient vectors
are independent. Indeed, a dependence would cancel the leading
term of a participating vector of maximal degree by adding
polynomial multiples of the others, decreasing the sum.

The maximal minors have no common irreducible factor $P_0$.
Otherwise there is a nontrivial dependence modulo $P_0$.
Lift the coefficients to polynomials $a_i$ of degree less
than $\deg P_0$, lifting zero to zero. Choose $h$ with
$\deg b_h$ maximal among $i$ with $a_i\ne0$. The vector
\[
               P_0^{-1}\sum_i a_i b_i
\]
is polynomial of degree strictly less than $\deg b_h$ and
can replace $b_h$ because $a_h\ne0$. This contradicts minimality.
Thus all finite places contribute zero. Independence of the
leading coefficients gives a minor of degree $\sum_i\deg b_i$,
and expansion shows that none has larger degree.

Constant changes of basis on either side of $U$ preserve
the maximum logarithm among minors of each size by expansion
in both directions. Apply this to $P^{-1}UQ^{-1}$. Each
$j$-minor of its inverse is, up to sign, the complementary
$(e-j)$-minor divided by the determinant, by pairing the
two exterior powers into the top exterior power. Taking
the maximum at each place and summing gives $\deg E\le C$,
since the determinant has total logarithm zero and
$\sum_v(e-j)l(v)=0$.
\end{proof}

\begin{prop}\label{prop:graphcost}
In Theorem~\ref{th:costrigidity} the matrix $P$ obtained by
the coefficient method in Theorem~\ref{th:coefficientgraph}
for $\Phi=U^{-1}$ satisfies
\[
           W_u(\delta\operatorname{graph}(\Phi P))\ge c(e-C).
\]
\end{prop}
\begin{proof}
Let $q$ be the rank of the reduced matrix. Choose $q$ coordinate
functionals independent after reduction. Their span before
reduction has degree at most $C$ by Lemma~\ref{lem:r10_degree},
since multiplying $\Phi P$ by the common denominator $g$ does
not change the span of any subset of its coordinate functionals.
Its reduction has degree at most $C$ by the height comparison
in \S\ref{sec:graphsurvival} with zero weights. The chosen equations
are integral with a unit minor, so the reduced space is
exactly the span of the reduced equations. Its constant kernel
is zero by the full rank of the reduced coefficient stack.
A polynomial basis of degrees $D_1,\ldots,D_q$ for this
space imposes at most $\sum_i(D_i+1)$ conditions on constant
vectors. By Lemma~\ref{lem:r10_degree} the basis can be taken
with $\sum_i D_i\le C$. Thus $e\le q+C$, as desired.
\end{proof}

Under the hypotheses of Corollary~\ref{cor:twoblocks} this
proves the stronger necessary inequality
\begin{equation}\label{eq:costwidthcontradiction}
                     1\le (1+\theta^{n-1})\rho^n .
\end{equation}
Thus even arbitrarily large matrix sizes and degrees cannot
supply such a family for unbounded lengths with
\eqref{eq:kappabudget}. The choice of a constant matrix
\emph{after} fixing $\delta$ is crucial. For a single
predetermined graph even a nonzero constant multiple of the
identity can specialize to zero.

If every logarithm $v$ in the height is multiplied by $h^{-1}$
for some $h>0$, apply the theorem with weights multiplied
by $h$ and height at most $he\rho^n$. The resulting inequality
is only $1\le(h+\theta^{n-1})\rho^n$. Both the integrality
of pole orders in a fixed unit and the description of
specialization by a valuation of the constants are substantive
features of the model. In particular, a limit of normalized
ranks and normalized heights need not have either feature.

\subsection{Sharpness for one constant change of basis}
\label{sec:r10_sharp}
\sectionopening{In this subsection, we construct matrices from Wronskians for which the specialized graph has width at most $c$ (Proposition~\ref{prop:graphsharp}). Theorem~\ref{th:onegraphcost} determines the minimum height under this restriction.}

A more flexible constant change of basis does not remove
both the degree and the height hypotheses, even over a
Laurent series field.
We use the specialization $k=\Q((z))\to\Q$ at $z=0$, with
$T$ retained as an indeterminate. Write $\operatorname{ord}$
for the resulting additive valuation with
$\operatorname{ord}z=1$. Index all matrices below from zero.
Put
\[
 W=\left(\frac{d^j T^i}{dT^j}\right)_{0\le i,j<e},
          \qquad Z=\diag(1,z,\ldots,z^{e-1}).
\]
Here column zero is $(1,T,\ldots,T^{e-1})^t$.

\begin{prop}\label{prop:graphsharp}
For $\Phi=ZW^t$ and every $P\in\GL_e(k)$ the specialized
graph of $\Phi P$ has width at most $c$. Thus
\eqref{eq:survived} is sharp when $D=e-1$.
For $\Phi=WZW^t$ even the specialized graphs of
$Q\Phi P$ for arbitrary $Q,P\in\GL_e(k)$ have width at
most $c$, now with degree bound $2e-2$.
\end{prop}
\begin{proof}
For an invertible matrix $A$ write $\mu_j(A)$ for the
smallest order of its $j\times j$ minors, $\mu_0=0$.
The successive differences are the increasing orders of
the diagonal elements after elimination by integral
invertible operations. This follows as in the proof of
Theorem~\ref{th:costrigidity}, reversing the sign for orders.
Such operations on either side preserve the specialized
width because they reduce to separate automorphisms of
the two blocks. For a diagonal matrix the width divided by
$c$ counts diagonal entries of order zero. Positive orders
specialize to horizontal lines, negative ones to vertical
lines after clearing denominators.

For every $j$ the first $j$ coordinate functionals of $W^t P$ have a minor
of order exactly $\mu_j(P)$. Indeed take $j$ columns of $P$
attaining the minimum for some choice of coordinate indices, and normalize these
columns on the right by the inverse of that minor matrix.
The resulting columns are integral with independent
reductions. The determinant of their product on the left
by $(W^t)_{[j],:}$, where $[j]$ denotes the first $j$ indices, reduces to the Wronskian
of $j$ independent polynomials over $\Q$. This is nonzero.
Change their basis to polynomials of distinct degrees.
The leading determinant is then the product of their
leading coefficients times the Vandermonde determinant of
the degrees, since the falling factorials are monic of
successive degrees. Undoing the normalization proves the
claim. By transposition the corresponding assertion holds
for the first $j$ columns of $QW$.

Consequently
\[
 \begin{aligned}
 \mu_j(ZW^t P)&=\tbinom j2+\mu_j(P),\\
 \mu_j(QWZW^tP)&=\mu_j(Q)+\tbinom j2+\mu_j(P).
 \end{aligned}
\]
Indeed in the determinant expansion through $Z$, the
unique set attaining the smallest sum of orders is the
first $j$ indices. Choose the two outer index sets as
above to attain this minimum. The other terms have strictly
larger order, since minors of $W$ have nonnegative order.
In both formulas successive differences increase strictly,
hence at most one equals zero.
\end{proof}

The first example is of minimum height for width at most one
in units of dimension.

\begin{thm}\label{th:onegraphcost}
In the notation of Theorem~\ref{th:costrigidity} put
$\Phi=U^{-1}$. Assume for a fixed specialization of constants
as in \S\ref{sec:graphsurvival} that
\[
       W_u(\delta\operatorname{graph}(\Phi P))\le c
                         \quad\text{for all }P\in\GL_e(k).
\]
Then $C\ge\lfloor e^2/4\rfloor$. Equality holds in the
first example of Proposition~\ref{prop:graphsharp} with
zero weights.
\end{thm}
\begin{proof}
Write orders additively for the specialization valuation,
using its ordered abelian group. For any $P$ the diagonal
orders of $\Phi P$ after integral elimination are all
different. Otherwise one could shift a repeated order to
zero by multiplying $P$ by a common scalar in $k$, since
the value groups agree. This contradicts the hypothesis
by the diagonal argument in Proposition~\ref{prop:graphsharp}.

Fix $1\le j<e$. Scale the matrix of $\bigwedge^j(\Phi P)$
by a scalar so its entries are integral with at least one
unit. The reduction has rank one, by the diagonal form and
uniqueness of the smallest sum of $j$ orders. We claim that
its image line is independent of $P$. It is unchanged by
right multiplication by an integral invertible constant
matrix whose inverse is integral. When a single column of
$\Phi P$ is multiplied by a scalar, separate the columns
of the exterior matrix into those involving that column
and those omitting it. The first group acquires a common
scalar and the second is unchanged. The two groups can
be brought to equal minimum order using a scalar in $k$.
At that choice both groups contribute nonzero columns to
the same line. At any other choice only one contributes
and gives the same line, since scaling a whole group and
renormalizing changes its nonzero reduction by a scalar.
These operations generate $\GL_e(k)$, by diagonal elimination
over the valuation ring and arbitrary diagonal changes.

Let $I$ be a set of $j$ indices where this line has
nonzero exterior coordinate. For any constant $e\times j$
matrix $V$ of full column rank,
\begin{equation}\label{eq:allconstantminors}
                        \det(\Phi_{I,:}V)\ne0 .
\end{equation}
Indeed extend $V$ to a constant basis and give the other
columns sufficiently large positive orders that only the
first $j$ columns contribute to the leading exterior matrix.
Such a choice is possible in a nontrivial value group by
taking a value larger than all the finitely many required
differences. For the trivial valuation the hypothesis already
forces $e=1$ and there is nothing to prove.

Every nonzero polynomial covector in the rational span of
$\Phi_{I,:}$ has degree at least $e-j$. Otherwise its at most
$e-j$ coefficient covectors annihilate $j$ independent constant
vectors, contradicting \eqref{eq:allconstantminors}.
Lemma~\ref{lem:r10_degree} gives $C\ge j(e-j)$. Maximize over $j$, with the result
immediate if $e=1$.

For $\Phi=ZW^t$, all entries are polynomials and the determinant
is constant in $T$. The inverse has complementary minors
divided by this determinant. Hence with zero weights the
finite contributions vanish and the contribution at infinity equals the
largest degree of a minor of $\Phi$. For size $j$ this
degree is $j(e-j)$, by subtracting the sum of the derivative
orders from the sum of the monomial degrees. Equality uses
the first $j$ derivative orders and the last $j$ monomials,
again by the Vandermonde determinant.
\end{proof}

In particular let $e\ge2$ be at least
$(\theta^{n-1}\rho^n)^{-1}$ and divide every degree
logarithm by $h=\lfloor e^2/4\rfloor/(e\rho^n)$ in the
first example. With both weights zero, the initial height
excess of every graph is exactly $\rho^n$, and all these
graphs satisfy the numerical bound \eqref{eq:narrowonetest}
since $ce\theta^{n-1}\rho^n\ge c$.
This illustrates the dependence on the normalization in the scaled estimate. It does
not construct the signed final heights or the intervening
specializations for a Maass form.

\subsection{Simultaneous specialization and the minimum height at fixed width}
\label{sec:incidence}
\sectionopening{In this subsection, we express the maximum width through sums of specialized subspaces (Lemma~\ref{lem:simultaneousjump}). This gives the sharp lower bound \eqref{eq:sharpwidth} of Theorem~\ref{th:arbitrarywidth}.}

We strengthen the obstruction for general widths.
Fix the specialization of constants from
\S\ref{sec:graphsurvival}. For $U,\Phi=U^{-1}$ as in
Theorem~\ref{th:costrigidity} let
\[
  q=\max_{P\in\GL_e(k)}\frac{W_u(\delta\operatorname{graph}(\Phi P))}{c},
  \qquad
  F(V)=\delta(\Phi V_K)\quad(V\subset k^e),
\]
where $V_K$ denotes the span over $K=k(T)$. We have
$1\le q\le e$. The map $F$ preserves dimension and inclusion.
The following simultaneous statement will let us use
several constant spaces at once.

\begin{lem}\label{lem:simultaneousjump}
For every finite family of constant subspaces $V_i$ there is
a set $A$ of at most $q$ indices with
\begin{equation}\label{eq:compresssum}
           \sum_i F(V_i)\subseteq F\left(\sum_{i\in A}V_i\right).
\end{equation}
The number $q$ is the least possible uniform bound on
$|A|$. It is also given by
\begin{equation}\label{eq:singlebase}
 q=\max_{V_0\subsetneq k^e}
  \left(\dim\!\!\sum_{\substack{V\supset V_0\\
                    \dim V=1+\dim V_0}}\!\! F(V)-\dim V_0\right).
\end{equation}
\end{lem}
\begin{proof}
Choose a basis $\alpha_1,\ldots,\alpha_r$ of $\sum_i F(V_i)$
from the union of the spaces $F(V_i)$. Retain and reindex
only the corresponding $V_i$, allowing repetitions, so
$\alpha_i\in F(V_i)$. If $r\le q$ we already have
\eqref{eq:compresssum}. This covers the trivial valuation.
We now suppose $r>q$ and the value group nontrivial.
Use the additive order of the specialization and denote
its group by $\Gamma$. Form a matrix with the $e$ identity
columns of group zero and the columns $\Phi v$ for a
constant basis of each $V_i$, keeping the group index $i$
even for repeated columns. Write $g(l)$ for the group
of column $l$. For a basis $S$ of columns let $a_S$ be
the order of its determinant. For $t_0=0$ and
$t=(t_1,\ldots,t_r)\in\Gamma^r$ its weighted determinant order is
\[
                     a_S+\sum_{l\in S}t_{g(l)} .
\]
Let $b(S)$ count the columns of $S$ outside group zero.

\paragraph{Determinant orders in the value group.}
Multiply each group $i$ by a scalar in $k^\times$ of order
$t_i$, possible for the extended valuation in use. A basis
has minimum order exactly when no single exchange gives
strictly smaller order. Indeed the latter condition says
that the inverse of the scaled basis matrix sends all
columns into the valuation ring, by determinant expansion.
Then every other determinant divided by this determinant is
integral.

For a minimizing $S$, put $Y_S$ equal to the reduction of
the rational span of its nonidentity columns. If $S_*$ is
a minimizer with largest $b(S_*)$, then
\begin{equation}\label{eq:priceextremes}
      Y_S\subset Y_{S_*},\qquad b(S_*)-b(S)\le q .
\end{equation}
To prove inclusion, take an integral vector in the rational
span defining $Y_S$. Its coordinates on the scaled basis $S$
are integral, because the inverse sends the identity columns
to integral vectors. On the scaled basis $S_*$ each
nonidentity column of $S$ has integral coordinates, and the
coordinates on the identity columns of $S_*$ lie in the
maximal ideal. Otherwise exchanging such an identity column
would increase $b(S_*)$ at the same order. Subtracting the
resulting identity terms from our vector preserves its
reduction and leaves an integral vector in the span defining
$Y_{S_*}$.

For the bound on $b$, append to the nonidentity group the
images under $\Phi$ of a constant basis scaled by a common
scalar of sufficiently large order that none is used in any
minimum. This is possible by finiteness. The nonidentity
matrix now has the form $\Phi B$ for a constant rectangular
matrix $B$ of rank $e$. Integral invertible column
operations over $k$ with integral inverses reduce $B$ to
$(P,0)$ with $P\in\GL_e(k)$. Indeed move a nonzero
maximal minor of smallest order to the first $e$ columns,
then clear the others using integral coefficients by
Cramer's rule. These operations preserve the minimum order
of minors of each fixed size by expansion in both directions.
The minimum order with $j$ nonidentity columns is the
minimum order of a $j$-minor, by completion with identity
columns. For $\Phi P$ these minima have increasing successive
differences in the weak sense, the diagonal orders after
integral elimination. Therefore the range of $j$ giving
the overall minimum has length equal to the number of zero
orders. This is the specialized width in units of $c$, at
most $q$.

\paragraph{The finite arrangement of comparisons.}
First suppose $\Gamma$ is a subgroup of $\R$. Choose
$M\in\Gamma$ positive and larger than all absolute differences
of determinant orders. Subdivide $[-M,M]^r$ by all
equalities between orders for single exchanges. Include
every face in the subdivision. Each vertex has coordinates
in $\Gamma$, since its defining equations have the form
$t_i-t_j=\gamma$, with $t_0=0$ and $\gamma\in\Gamma$.
In fact connect $i$ and $j$ for each such equality. Every
index is connected to zero at a vertex, since otherwise
one could move the other component by a small common amount.
Each coordinate is a sum of at most $r$ signed constants
along a path.

For a general ordered group take $M$ in the group as above.
The same real subdivision can be used with the following
finite substitution. In the rational vector space generated
by the finitely many order constants, choose a real linear
functional after extension of scalars to $\R$ preserving
the signs of every nonzero sum of at most $2r+3$ signed
wall constants, including $M$. Here rational linear
relations have their usual meaning after clearing denominators,
since ordered groups have no torsion. Such a choice exists.
Take the finitely many designated positive vectors, including
negatives of those with negative sign. Their convex hull
does not contain zero. Otherwise a convex representation of
zero of minimal support would be affinely independent and
thus have rational coefficients by elimination, contradicting
positivity after clearing denominators. The inner product
with a closest point of this hull to zero is strictly
positive on the hull, by differentiation along segments.
Use this functional on the determinant orders and $M$.
The path description of a vertex now lifts it to $\Gamma^r$,
using the original wall constants along the same paths.
All other equalities and inequalities for single exchanges
and for the cube at that vertex are preserved, since each
comparison involves at most $2r+1$ signed constants. Thus at every
vertex we can use \eqref{eq:priceextremes} for the bases
admitting no improving single exchange.

For a cell $D$, including a cell of smaller dimension, put
$X_D=\sum_S Y_S$, where $S$ ranges over bases admitting no
improving single exchange at a point in its relative interior.
The set of such bases is nonempty by real minimization, and
is constant throughout the relative interior by construction.
Passing to a face can only add bases. Along a nested chain of
cells the $X_D$ are therefore nested in reverse order.
Their dimensions vary by at most $q$. Indeed take a vertex
of the smallest cell in the chain. Every basis in the chain
is locally minimizing at this vertex. Apply
\eqref{eq:priceextremes}, using its upper bound on the sum
of these spaces and its lower bound on the dimension of
any one of them.

\paragraph{Pivot indices and the fixed point.}
On the face $t_i=-M$ every locally minimizing basis has
nonidentity span containing $\Phi((V_i)_K)$. Otherwise a
column of group $i$ could replace an identity column for
a strict order decrease. Thus $\alpha_i\in X_D$ on that
face. On the face $t_i=M$ no column from group $i$ can
occur, since some identity column could replace it for
a strict order decrease. In particular if $D$ lies on the
faces $t_i=M$ for all $i\notin A$, then
\begin{equation}\label{eq:missedfaces}
                 X_D\subseteq F\left(\sum_{i\in A}V_i\right).
\end{equation}

Put $x_i=(M-t_i)/(2M)$ on the real cube. Extend the
$\alpha_i$ to a basis of the residue vector space over
$\bar k(T)$, keeping them first, and let $L_j$ be the span
of its first $j$ vectors. For any subspace $X$ use the set
of pivot indices
\[
       I(X)=\{j:\dim(X\cap L_j)>\dim(X\cap L_{j-1})\}.
\]
It has size $\dim X$ and is monotone under inclusion,
since the same vector proves membership
in the larger space. It contains $i$ whenever
$\alpha_i\in X$. If it contains $1,\ldots,r$, then
$X\supset L_r$ by summing dimensions.

Triangulate by taking barycentres of cells, with simplices
corresponding to chains of faces. This is obtained by coning
the boundary of each cell from its barycentre in increasing
dimension. Define $y:[0,1]^r\to[0,1]^r$ by giving its
$i$-th coordinate at the barycentre of $D$ the value
$\mathbf 1_{i\in I(X_D)}$ and extending affinely on each
simplex. The map is continuous since the definitions agree
on faces. It satisfies
\[
        x_i=1\ \Longrightarrow\ y_i(x)=1,\qquad
      \#\{i:0<y_i(x)<1\}\le q .
\]
For the second assertion the pivot sets on a simplex are
nested, and by \eqref{eq:priceextremes} at most $q$ indices
can be in the largest and absent from the smallest.

Take a fixed point of $x\mapsto\mathbf1-y(x)$. No $x_i$
is one, so every $y_i(x)$ is positive. Thus
$A=\{i:x_i>0\}$ has size at most $q$. Use a simplex
containing $x$ and retain just the vertices with positive
barycentric coefficients. All lie on $x_i=0$ for $i\notin A$,
so the corresponding cells are in the faces required for
\eqref{eq:missedfaces}. The largest pivot set among these
vertices contains all $r$ indices. Its space contains
$L_r$, proving \eqref{eq:compresssum}.

We prove the fixed point assertion. Embed the
cube in the simplex with vertices $0,r e_1,\ldots,r e_r$
and extend the map to this simplex by first clamping each
coordinate to $[0,1]$. In barycentric coordinates mark
each vertex of a subdivided simplex by any index where its
coordinate exceeds that of its image, unless it is already
fixed. On each original face the chosen indices must belong to the
indices of that face. The number of simplices carrying all
indices is odd. Indeed, numbering the indices from zero,
count incidences with facets carrying $0,\ldots,r-1$.
Boundary facets of this type lie on the face opposite $r$,
giving an odd count by induction starting with dimension
zero. Interior facets count twice. A simplex contributes
once for all indices, twice for just $0,\ldots,r-1$ with a
repetition, and otherwise zero. This proves the assertion.
Iterate barycentric subdivision. The diameters shrink by a
factor at most $r/(r+1)$ per step, since two vertices of a
new simplex are means over nested sets of old vertices.
By compactness take a subsequence of fully labeled simplices
shrinking to one point. At this point each coordinate is
at least that of its image by continuity, hence equal by
summation. Any fixed point belongs to the cube.

\paragraph{Sharpness of the number of indices.}
For each $V_0$ a finite subfamily suffices for the span in
\eqref{eq:singlebase}. By \eqref{eq:compresssum} the excess
in dimension is at most $q$. Conversely choose $P$ attaining
$q$ in the definition. Diagonalize $\Phi P$ over the
specialization valuation by always choosing a pivot of
least order in the unprocessed block. After permuting the
original columns into the order of these pivot choices,
the matrix has the form
\[
                        L\,\diag(d_i)\,R
\]
with $L$ integral invertible with integral inverse and $R$
upper unitriangular integral. In fact clear entries below
the pivot by integral elimination after permuting the equations.
Clear entries to its right by subtracting integral multiples
of the pivot column. This uses only earlier columns in later
ones in the final order. The diagonal orders increase weakly.
Exactly $q$ are zero. Let $a$ be the number of negative
orders. With the same permutation of the constant columns
of $P$, take $V_0$ to be the span of the first $a$ columns
and $V_i$ for $a<i\le a+q$ to be $V_0$ with column $i$
adjoined. The reduction of the image of $V_0$ is the span of
the first $a$ columns of $\bar L$. For column $i$ we may
subtract its components in these first $a$ directions over
$K$. The remaining components are integral, vanish beyond
index $i$ in the $L$-basis, and have a unit in position $i$.
They give $q$ independent vectors modulo $F(V_0)$.
This proves \eqref{eq:singlebase} and the optimality of
$q$ in \eqref{eq:compresssum}.
\end{proof}

\begin{thm}\label{th:arbitrarywidth}
With $C$ as in Theorem~\ref{th:costrigidity}, the sharp
bound in terms of $e,q$ alone is
\begin{equation}\label{eq:sharpwidth}
      C\ge\max_{t\in\Z_{\ge0}} t(e-qt)
       =\sum_{i=1}^q\left\lfloor e_i^2/4\right\rfloor
       \ge \frac{e^2-q^2}{4q},
\end{equation}
where the $e_i$ are positive integers summing to $e$ and
differing by at most one.
\end{thm}
\begin{proof}
The matrix $\Phi^{-t}$ gives the same $q$, since
$(\Phi P)^{-t}=\Phi^{-t}P^{-t}$ and inversion and
transposition preserve the number of zero diagonal orders.
Here the superscript $-t$ denotes inverse transpose.
For the associated map $F^\vee$ we have
\[
              F^\vee(V^\perp)=F(V)^\perp
\]
by bilinear orthogonality before reduction, testing integral
vectors, and equality of dimensions. By
\eqref{eq:compresssum} applied to the dual map,
\[
   \dim\sum_{\dim V=t} F^\vee(V)\le qt,\qquad
   \dim\bigcap_{\operatorname{codim} V=t} F(V)\ge e-qt
                   \qquad(0\le t\le e),
\]
since each span is attained by a finite subfamily.

Suppose $b=e-qt>0$. Choose $b$ coordinates on which
the displayed intersection projects surjectively.
Let $A$ be the composite of $\Phi$ with this coordinate
projection. For \emph{every} constant space $V$ of
codimension $t$ we have $A V_K=K^b$, since $b$ integral
vectors of $\Phi V_K$ have independent reductions after the
coordinate projection. A nonzero polynomial covector in the
rational span of $A$ must have degree at least $t$. Indeed
a covector of smaller degree has at most $t$ coefficient vectors,
so it annihilates a constant space of codimension $t$,
contradicting this surjectivity. Lemma~\ref{lem:r10_degree}
now gives $C\ge bt$.

Each function $t(e_i-t)$ has maximum
$\lfloor e_i^2/4\rfloor$ on nonnegative integers. Since
the $e_i$ differ by at most one, the maxima have a common
integer argument, namely the ceiling of half the smallest
$e_i$. This gives the equality in \eqref{eq:sharpwidth}.
Choosing a nearest integer to $e/(2q)$ proves the last
inequality.

For the examples take the direct sum of $q$ matrices $ZW^t$
of Proposition~\ref{prop:graphsharp} with positive sizes
$e_i$ summing to $e$ and differing by at most one. With
zero weights the height is $\sum_i\lfloor e_i^2/4\rfloor$,
since the local diagonal orders are concatenated and the
local heights add. To control the width even for constant
matrices mixing the blocks, note the differential identity
\[
            z\,\frac{d}{dT}(\Phi P)=J\Phi P ,
\]
where $J$ has one upper shift along each block, by the
successive derivatives in $W^t$. For any integral graph
vector $(v,w)$ the graph contains $(zv',zw'-Jw)$.
Differentiation preserves the Gauss valuation ring, by
the quotient rule with denominator of unit content. Thus
the reduction contains $(0,-J\bar w)$. The projection
onto the second factor of the reduced graph therefore
maps by $J$ into its vertical intersection. The difference
of their dimensions is the width divided by $c$, so it is
at most $\dim\ker J=q$. Equality holds for $P=I$, since
the reduction then has rank one per block.
This attains equality in the first bound of \eqref{eq:sharpwidth}.
\end{proof}

For instance, return to the scaled height with unit $1/h$
following \eqref{eq:costwidthcontradiction}. If all graphs
satisfy \eqref{eq:narrowonetest} and the initial height
bound in Corollary~\ref{cor:twoblocks}, then
$q\le e\theta^{n-1}\rho^n$ and the unscaled $C$ is at
most $he\rho^n$. As $\theta^{n-1}\rho^n\le1$,
Theorem~\ref{th:arbitrarywidth} gives
\[
         h\ge\frac{1-(\theta^{n-1}\rho^n)^2}
                         {4\theta^{n-1}\rho^{2n}} .
\]
The examples give the same dependence up to constants.
This bound concerns the model with a specialization of
constants and the specified height bound for every graph.

\subsection{Heights in several variables}
\label{sec:multicost}
\sectionopening{In this subsection, we bound $e-q$ by the sum of the coordinate heights. The examples of Theorem~\ref{th:multicost} show why the one-variable bound \eqref{eq:sharpwidth} does not extend to this sum.}

A sum of heights from separate coordinates behaves differently.
Use $K=k(T_1,\ldots,T_p)$ with $p\ge2$ and extend a valuation
of $k$ by retaining all variables as independent residue
variables, using the same coefficient rule. Use $q$ from
\S\ref{sec:incidence}, now over this extension. For each
$\ell$ let $C_\ell$ be the height in
Theorem~\ref{th:costrigidity} of $U=\Phi^{-1}$ in the
variable $T_\ell$, over the field of the other variables.
Each coordinate may use weights of sum zero.

\begin{thm}\label{th:multicost}
We have
\begin{equation}\label{eq:multilower}
                        e-q\le4\sum_{\ell=1}^p C_\ell .
\end{equation}
For $e=2^L$, $L\ge1$, there are examples in characteristic
zero with zero weights and $q=1$ for which
\begin{equation}\label{eq:multiupper}
             \sum_{\ell=1}^p C_\ell\le
                   6pe\sum_{i=1}^L 2^{-i(1-2/p)} .
\end{equation}
Thus the minimum at width one has order $e$ for fixed
$p\ge3$ on these sizes. Even for $p=2$ a lower bound
$ce^{1+\epsilon}$ with fixed $c,\epsilon>0$ is impossible.
\end{thm}
\begin{proof}
If the valuation is trivial then $q=e$. Otherwise $k$ is
infinite. By Theorem~\ref{th:costrigidity}, viewing $U$ as
a matrix in $T_\ell$ it agrees, up to a scalar, with a
matrix independent of $T_\ell$ on a space of codimension
at most $2C_\ell$ defined over the other variables.
Hence for a generic specialization $a_\ell\in k$ the
difference from $U|_{T_\ell=a_\ell}$ after an appropriate
scalar multiplication has rank at most $2C_\ell$. Indeed
with $f$ as in that theorem, $U/f$ and its specialization
agree on that space. Take all $a_\ell$ so that these rank
bounds hold successively after also specializing the
preceding variables. This is possible by avoiding the
finitely many zero sets of denominators, determinants and
nonzero scalar factors involved. A nonzero polynomial
over an infinite field cannot vanish on every tuple.
The rank bounds continue to hold by the minor identities.

By telescoping we obtain $U=\lambda U_0+E$ with
$U_0\in\GL_e(k)$, $\lambda\in K^\times$ and
$\operatorname{rank} E\le2\sum C_\ell$. Choose
$P=\mu U_0$ for $\mu\in k^\times$ with $\mu/\lambda$
a unit for the specialization, since the value groups
are equal. On $\ker E$ the map $\Phi P$ is scalar
multiplication by this unit. Hence the reduced graph has
both projections of rank at least $e-\operatorname{rank}E$,
by the reduction of a basis of $\ker E$. Subtracting $e$
from the sum of the two projection ranks gives its width
in units of dimension. This proves \eqref{eq:multilower}.

\paragraph{A bound on the number of independent parameters.}
We use the following elementary fact in constructing the
examples. Let $B$ be an $m$ by $m$ matrix over a field
$F$ with nullity $d\le2s$, $1\le s\le m$. Let $X,Y$
be matrices of sizes $m$ by $3s$ and $3s$ by $m$ over
an extension. If $B+XY$ has nullity at least $s$, then
\begin{equation}\label{eq:rankupdate}
               \operatorname{trdeg}_F F(X,Y)\le 6ms-s^2.
\end{equation}
Choose an $s$-plane $S$ in the kernel, and put
$G=S\cap\ker Y$, $a=\dim G$, so $G\subseteq\ker B$.
The spaces $G,S$ can be specified by at most
$a(d-a)+(s-a)(m-s)$ parameters. Indeed specify $G$ in
$\ker B$ and $S/G$ in the quotient by $G$, normalizing a
basis minor to the identity in each case. Given these,
$YG=0$ imposes $3sa$ independent equations on $Y$.
Then $XY|_S=-B|_S$ specifies $X$ on the $(s-a)$-plane
$YS$, imposing $m(s-a)$ further equations. The total
saving in transcendence degree is at least
\[
     3sa+m(s-a)-a(d-a)-(s-a)(m-s)
                  =s^2+a(2s-d+a)\ge s^2 .
\]
Linear systems here require at most one parameter per free
entry after elimination. This proves \eqref{eq:rankupdate}.

\paragraph{Full rank after projection onto the first coordinates.}
For $1\le i\le L$ take
\[
 s_i=2^{L-i},\qquad d_i=\lfloor 2^{2i/p}\rfloor,\qquad
                          N_i=(d_i+1)^p .
\]
Use a set $\mathcal P$ of $1+\sum_i(N_i-1)$ rational
points of affine $p$-space such that for each $i$ every
$N_i$ of them interpolate the polynomials of coordinate
degrees at most $d_i$. For each subset the corresponding
evaluation determinant is a nonzero polynomial in the
points, as one sees by using a Cartesian grid of $d_i+1$
distinct numbers in each variable. The product of all these
nonzero polynomials is nonzero at some rational tuple.

Over $\Q$ take polynomial matrices $X_i,Y_i$ of sizes
$e$ by $3s_i$ and $3s_i$ by $e$, with the coefficients
of their entries in the indicated monomial boxes all
algebraically independent, jointly across the steps.
Let $F$ be a field containing these coefficients in
characteristic zero and put
\[
                A_0=0,\qquad A_i=A_{i-1}+X_iY_i .
\]
For every $1\le m\le e$ and every constant $e$ by $m$
matrix $P$ over $F$ of rank $m$, we claim that
\begin{equation}\label{eq:universalmultirank}
                \det\big((A_L)_{[m],:}P\big)\ne0
\end{equation}
as a polynomial, with $[m]$ the first $m$ indices.
Here $P$ may depend on all the coefficients. Normalize
one minor of $P$ to the identity, leaving at most $m(e-m)$
parameters.

For this plane, keep all points initially. At step $i$
discard a remaining point if $(A_i)_{[m],:}P$ there has
nullity at least $s_i$. The preceding nullity at a remaining
point is at most $2s_i$ since $2s_1=e$ and
$s_{i-1}=2s_i$ for $i>1$. If $s_i>m$ no point is discarded.
Otherwise suppose at least $N_i$ points are discarded.
Reparametrize all entries at step $i$ by their values
at any $N_i$ of these points. This is an invertible
rational change by interpolation. Work over the field
generated by the entries of $P$ and all coefficients at
the other steps. At each of the chosen points the update
in the tested matrix is
\[
                     (X_i)_{[m],:}(Y_i P).
\]
These entries of the two factors are part of an invertible
linear coordinate system on the pair $(X_i,Y_i)$ at that
point, since $P$ has full column rank. By
\eqref{eq:rankupdate} at least $s_i^2$ parameters are lost
there. Sum these bounds over the points, using that the
transcendence degree of a union is at most the sum. Even
allowing the extra $m(e-m)$ parameters for $P$, the joint
transcendence degree of all coefficients would fall short
of their number, since $N_i s_i^2>e^2$. This contradicts
independence.

Thus at most $N_i-1$ points are lost at step $i$ for
the chosen plane. At least one survives through $s_L=1$,
giving \eqref{eq:universalmultirank}. The argument for
each plane uses the same independent coefficients, proving
the assertion simultaneously.

\paragraph{Reduction and degree.}
Use $k=F((z))$, reduction at $z=0$, and
$\Phi=\diag(1,z,\ldots,z^{e-1})A_L$. Taking $m=e$ in
\eqref{eq:universalmultirank} gives invertibility over
the function field. As in Proposition~\ref{prop:graphsharp}
one has
\[
           \mu_m(\Phi P)=\binom m2+\mu_m(P)
                              \quad(P\in\GL_e(k)).
\]
Indeed take columns realizing the least minor order of
$P$ and normalize on that minor. The first $m$ coordinate functionals of
$A_L$ on their reductions have nonzero determinant by
\eqref{eq:universalmultirank}. This realizes the least
possible order after the diagonal weighting. The successive
differences therefore increase strictly, so $q=1$, with
equality realized by $P=I$.

Factor $A_L$ into the horizontal concatenation of the
$X_i$ times the vertical concatenation of the $Y_i$.
In the minor expansion each step supplies at most $3s_i$
intermediate indices. Each minor of $\Phi$ thus has degree
at most $6\sum_i s_i d_i$ in every coordinate. For zero
weights the inverse has the same total height in a coordinate
as $\Phi$, by complementary minors and the product formula.
For $\Phi$ there are no finite poles in that coordinate,
and at infinity the largest degree gives its height. This
proves \eqref{eq:multiupper}.
\end{proof}

\subsection{The order for general widths in several variables}
\label{sec:bilower}
\sectionopening{In this subsection, we prove Theorem~\ref{th:bilower}. The lower bound in two variables follows by estimating the images of spaces of polynomials at several degrees. We also construct examples of each prescribed width.}

The logarithm for two variables in \eqref{eq:multiupper}
is necessary, and the transition from two to three variables
persists over the whole range of widths. We give a degree
estimate on the annihilator of the graph and apply it at
several polynomial degree bounds.

\begin{thm}\label{th:bilower}
In the setting of Theorem~\ref{th:multicost}, for $p=2$,
with arbitrary finitely supported weights of sum zero in
each coordinate,
\begin{equation}\label{eq:bilower}
             C_1+C_2\ \ge\ \frac{e}{324}\log_2(e/q).
\end{equation}
For every $e\ge1$ and $1\le q\le e$ there are
characteristic-zero examples with zero weights, width
exactly $q$ and
\[
        \sum_{\ell=1}^p C_\ell\le
        \begin{cases}
           36e\log_2(e/q)&(p=2),\\
           K_p(e-q)&(p\ge3)
        \end{cases}
\]
with $K_p$ depending only on $p$. In the second case
\eqref{eq:multilower} gives the opposite bound up to a
constant.
\end{thm}
\begin{proof}
We first prove the lower bound. Write $T,U$ for the two
variables, $K=k(T,U)$, $A=k[T,U]$. Here $U$ denotes a
variable, and the matrix used in both heights is
$\Phi^{-1}$. We may suppose $q<e$, so the specialization
valuation is nontrivial and $k$ is infinite. All degrees
in the lower bound are total degrees unless a variable
is specified.

\paragraph{A scalar normalization in both coordinates.}
For a rational space of covectors $B$ write $H(B)$ for the largest
degree of its primitive polynomial Pl\"ucker coordinates,
with $H(0)=0$. Use the maximal minors of any basis matrix,
clearing denominators and dividing by their common divisor.
The tuple is unique up to a nonzero constant. Its degree
in either single variable is its univariate height over
the field of the other variable. In fact primitivity
persists on this localization since it only inverts
polynomials, and the maximum of the local logarithms thus
vanishes at every finite univariate place. At infinity it
gives the maximal degree. The largest total degree is at
most the sum of the two separate maxima.

There is an $f\in K^\times$ such that for
$M=f\Phi$, $G=\operatorname{graph}(M)$ and $R=G^\perp$
the annihilator of the graph, we have
\begin{equation}\label{eq:bicost}
                   H(R)\le 2(C_1+C_2).
\end{equation}
Indeed for every irreducible $P\in A$ up to constant
multiples, diagonalize $\Phi^{-1}$ at $P$ and take the
median $m_P$ of the diagonal logarithms for the convention
$-\operatorname{ord}_P$, always using the same middle
index. All but finitely many are zero, since the matrix
and its inverse are integral away from finitely many
divisors. Use $f=\prod_P P^{-m_P}$. In a single coordinate
the finite places come from the $P$ of positive degree in
that coordinate, by localization of the polynomial ring.
Their logarithms are scaled by this positive degree.
Thus $f$ realizes both finite median choices at once.
The argument of \eqref{eq:totalpoles}, including the
correction at infinity separately in each variable, shows
that the zero-weight height of $M^{-1}$ in coordinate $\ell$
is at most $2C_\ell$. The maximal minors of $(I,-M^{-1})$
are precisely the minors of $M^{-1}$ up to signs, including
the empty one. This gives \eqref{eq:bicost}. The width
parameter of $M$ remains $q$, since $f$ is a constant
of $k^\times$ times a unit for the Gauss valuation and
the constant can be absorbed into the right change.

For $0\le r\le m=e$ take the minimum of $H(B)$ over
$r$-planes $B\subset R$. The minimum exists by integrality.
Let $h$ be the lower convex polygon through or below these
points, namely the lower boundary of their convex hull.
Set
\[
       c_j=h(m-j+1)-h(m-j),\quad 1\le j\le m .
\]
Thus $c_1\ge\cdots\ge c_m\ge0$ and their sum is $H(R)$.
The last slope in this ordering is nonnegative since
$h(0)=0$ and all heights are nonnegative.

\paragraph{A polynomial image estimate.}
Let $r=m-a$ be a vertex abscissa and take a minimizing
$r$-plane, also denoting by $B$ an $r$ by $2e$ polynomial
basis matrix for it. Write $A_D$ for polynomials of
degree at most $D\ge0$ and $N=\dim_k A_D=(D+1)(D+2)/2$.
We claim
\begin{equation}\label{eq:biimage}
       \dim_k B(A_D^{2e})
            \le \frac54 rN+\frac92\sum_{j>a} c_j^2 .
\end{equation}

We shall restrict successively to distinct lines $U=b$.
Let $g_n$ be the product of the first $n$ chosen factors
$U-b$, starting at $g_0=1$. Choose the factors coprime
to the greatest common divisor $g_B$ of the maximal minors
of $B$. Let $E_n$ be the subspace of $E_0=B(A_D^{2e})$
consisting of vectors divisible by $g_n$.
If $E_n\ne0$, take a $k$-basis of it as the columns of
$BX$ with all entries of $X$ in $A_D$. Write $s$ for
their rank over $K$ and $Y$ for their coordinate matrix
in a fixed $K$-basis of their span, so $Y$ has $s$ coordinate
functionals. Let $B''$ be a basis matrix of the $(r-s)$-dimensional
space of covectors in the span of the equations of $B$ that annihilate $X$.

For column sets $I,J$ of sizes $r-s,s$, respectively,
\[
  \det[B_{:,I},(BX)_{:,J}]
           =\lambda\,\det B''_{:,I}\det Y_{:,J}
\]
for one common nonzero $\lambda\in K$. Indeed change the
basis of the codomain so that the last $s$ basis elements span
the image of $BX$ and agree with the chosen basis there.
The first $r-s$ equations of the transformed $B$ give a basis of
the annihilator within its span, and the last $s$ coordinates of
the transformed $BX$ give $Y$. The primitive degree of this tuple
is $H(B'')+H(Y)$, where $H$ of a matrix denotes the height of
the span of its coordinate functionals. The pairwise products
of two primitive tuples form a primitive tuple, as one sees by considering
each irreducible factor, and maximal degrees add.

On the left expand through $B$ by minors. Each determinant
has degree at most $\deg g_B+H(B)+sD$ and is divisible
by $g_B$. It is also divisible by $g_n^s$, coprime to $g_B$.
Consequently
\[
 \begin{split}
        H(Y)&\le H(B)-H(B'')+s(D-n)\\
             &\le\sum_{j=a+1}^{a+s} c_j+s(D-n).
 \end{split}
\]
Here $H(B)=h(r)$ at the vertex and $H(B'')\ge h(r-s)$.

Choose the next line $U=b$ avoiding zeros of denominators
and a drop in rank in the fixed basis, $Y$ and their
product. Also keep at least one nonzero primitive minor
coordinate of $Y$ nonzero and its common rational scaling
defined and nonzero. All these requirements, including
coprimality and distinctness, exclude only finitely many
$b\in k$, by viewing nonzero polynomials as polynomials
in $U$ over $k(T)$. After restriction the univariate
height of the space of equations of $Y$ is at most $H(Y)$,
by specializing its primitive coordinates and removing
any new common divisor.

Let $M$ be any rank $s$ matrix over $k(T)$, and let $H'$
be the degree of the span of its coordinate functionals.
By Lemma~\ref{lem:r10_degree} this span has a polynomial
basis of degrees $d_i$ with $\sum_i d_i=H'$.
A constant column lies in $\ker M$ precisely when it
annihilates all the coefficient vectors of this basis.
There are at most $\sum_i(d_i+1)=s+H'$ such equations.
Hence the columns of $M$ span a space of dimension at most
$s+H'$ over $k$.

The restricted columns of $BX$ therefore span a space
over $k$ of dimension at most $s+H(Y)$. The kernel of
restriction on $E_n$ is $E_{n+1}$, giving
\[
       \dim_k E_n-\dim_k E_{n+1}
          \le\sum_{j>a}(D+1+c_j-n)_+ .
\]
The spaces eventually vanish by bounded degree. For each
real $c\ge0$, the terms through $n=D$ sum to $N+(D+1)c$.
The remaining sum is at most $c+c^2/2$ by comparison
with the integral of $(c-x)_+$ on $x\ge0$. Thus the
full sum is at most
\[
 N+(D+2)c+c^2/2 \le \tfrac54N+\tfrac92 c^2 ,
\]
since $(D+2)^2\le4N$. This proves \eqref{eq:biimage}
also for nonintegral slopes.

\paragraph{Polynomial pairs in the enlarged graph.}
At a vertex as above put $Z_a=\sum_{j>a}c_j^2$. We have
\[
         G'=\ker B=G+(0\times D_0)
\]
for a rational $a$-plane $D_0\subset K^e$, since $G'$
contains the graph and has dimension $e+a$. By
\eqref{eq:biimage} the space of pairs $(x,y)\in G'$
with entries in $A_D$ has dimension over $k$ at least
\[
          2eN-\tfrac54(e-a)N-\tfrac92 Z_a .
\]
Its projection to $y$ loses at most $aN$ dimensions.
In fact the kernel in $G'$ of the second projection has
dimension $a$ since $M$ is invertible. Select $a$ coordinates
injective on it and bound each polynomial coordinate by
$N$ parameters.

In the resulting space of polynomial $y$ choose a basis
$y_i$ integral with independent coefficient reductions,
by maximal-minor normalization on the coefficient vectors.
Over $\bar k(T,U)$ the reductions $\bar y_i$ then have rank
at least
\begin{equation}\label{eq:bigraphrank}
                       \tfrac34 e+\tfrac14a-\tfrac92 Z_a/N .
\end{equation}
Indeed a coordinate projection injective on their rational
span allows at most $N$ independent coefficient parameters
per retained coordinate.

For the upper estimate take any polynomial lifts $x_i$
of degree at most $D$. Choose a matrix $L$ integral with
integral inverse over the Gauss valuation ring of $K$
taking $D_0$ to the last $a$ coordinates. This follows by
normalizing a basis on a maximal minor and extending it
by coordinate vectors. The first $e-a$ coordinates of
$LMx_i$ equal those of $Ly_i$ and so are integral. Take
one $\tau\in k^\times$ of sufficiently large order that
the last $a$ coordinates of every $\tau LMx_i$ reduce to
zero. Only finitely many inequalities are needed and the
value groups agree. Put
\[
                   M_\tau=\diag(I_{e-a},\tau I_a) LM .
\]
Its width parameter is at most $q+a$. Left multiplication
by $L$ preserves width. Take $\tau$ of strictly positive
order and write $D_\tau=\diag(I_{e-a},\tau I_a)$.
For every constant right change let $X$ and $X'$ be the
reduced graphs before and after the diagonal scaling.
Integral vectors give $(I\oplus\bar D_\tau)X\subseteq X'$.
The horizontal intersection is preserved by this map,
and the vertical intersection loses at most $a$ dimensions.
Subtracting the two intersection dimensions from $e$
gives the claimed bound.

Each $x_i$ belongs to the rational span of a constant
subspace $V_i$ of dimension at most $N$, using the
coefficient vectors. The reductions of $M_\tau x_i$
lie in the corresponding spaces $\delta(M_\tau(V_i)_K)$.
By Lemma~\ref{lem:simultaneousjump} their collective
rank is at most $(q+a)N$. That proof only uses dimension
preservation and agreement of value groups for reduction,
which hold here also. These vectors are $\bar L\bar y_i$
with the last $a$ coordinates erased. Restoring those
coordinates adds at most $a$ to the rank. Comparing with
\eqref{eq:bigraphrank} gives
\[
            \tfrac92 Z_a/N\ge
                      \tfrac34(e-a)-(q+a)N .
\]

\paragraph{Combining several degrees.}
For $b=q,2q,4q,\ldots$ with $b\le e/8$, put
$a=\#\{j:c_j>c_{b+1}\}\le b$, so $e-a$ is a vertex.
Choose $D$ maximal with $N\le e/(8b)$. Since increasing
$D$ by one multiplies $N$ by at most three, we have
$N>e/(24b)$. The last inequality gives
$\tfrac92 Z_a/N\ge 13e/32$ and hence $Z_a\ge eN/12$.
Since $c_{a+1}=\cdots=c_{b+1}$,
\[
         e/\sqrt{288}
             \le b c_{b+1}+\sqrt{b\sum_{j>b}c_j^2}.
\]
Extend the sequence by zeros. The sum of $b c_{b+1}$
over $b=2^i q$, $i\ge0$, is at most $2H(R)$ by grouping
the preceding indices in $(b/2,b]$. For the square root
split the tail into intervals $(B,2B]$ with $B=2^i b$.
Each contributes at most $\sqrt{bB}\,c_{B+1}$ after
taking square roots. Summing first over $b\le B$
bounds the total by $2H(R)/(1-2^{-1/2})$.
Thus if there are $J_0$ terms with $b\le e/8$,
\[
        eJ_0\le150H(R)\le300(C_1+C_2),
\]
since $2\sqrt{288}(1+(1-2^{-1/2})^{-1})<150$.
For $e/q\ge2$ we have $\log_2(e/q)\le J_0+\log_2 8$
and $C_1+C_2\ge e/8$ by \eqref{eq:multilower}.
This gives \eqref{eq:bilower}, since $300+8\log_2 8=324$.
For $1\le e/q<2$ use
$\log_2(e/q)\le 2(1-q/e)/\log 2$ and
\eqref{eq:multilower} directly.

\paragraph{Every width occurs with the asserted height.}
For $q>e/2$ use the balanced blocks of
Theorem~\ref{th:arbitrarywidth} in a single variable,
taking the others unused. All steps of the width calculation
are unchanged over the larger field, including differentiation
in the first variable. The other coordinate heights vanish.
The first height is $e-q$ since all block sizes are one or two.
This also handles $q=e$.

For $q\le e/2$, repeat the interpolation construction in
Theorem~\ref{th:multicost} with
\[
  s_*=\lfloor(q+1)/2\rfloor,\quad
  J=\lceil\log_2(e/s_*)\rceil,\qquad
  s_i=\lceil e/2^i\rceil,\quad
  d_i=\lfloor(e/s_i)^{2/p}\rfloor
                      \quad(1\le i\le J).
\]
Now $s_J\le s_*$, $2s_1\ge e$, $2s_i\ge s_{i-1}$
for $i>1$, and $(d_i+1)^p s_i^2>e^2$. Thus the proof
with the same sizes $3s_i$ of updates gives a polynomial
matrix $A_J$ for which the first $m$ coordinate functionals restricted to
any constant $m$-plane over $F$ have nullity at most
$r=s_J-1$, for every $m$. Indeed at the surviving point
the nullity is below $s_J$, hence also over the function
field. The matrix is invertible over the function field
since its determinant is a nonzero polynomial in the
independent coefficients and the variables. One may
specialize the first update to the identity and every
other update to zero, using $3s_1\ge e$.

Take $k=F((z))$ and
$\Phi=\diag(1,z,\ldots,z^{e-1})A_J$. We show that its
width parameter is at most $1+2r\le q$. For
$P\in\GL_e(k)$ write
\[
       P=L\diag(z^{u_1},\ldots,z^{u_e})R',
                 \qquad u_1\le\cdots\le u_e
\]
by integral elimination, with $L,R'$ integral having
integral inverses. Ignore $R'$ and put $A'=A_J L$.
This is integral invertible with integral inverse,
as $A_J$ has invertible reduction over the residue
function field. Let $a_0,b_0$ count the strictly negative,
respectively nonpositive, numbers among $u_i+i-1$.
Then $b_0-a_0\le1$.

The leading $a_0$ by $a_0$ square of $\bar A'$ has rank
at least $a_0-r$, by the tested constant plane spanned
by the first $a_0$ columns of $\bar L$. On vectors
supported on the columns of a full-rank minor of this
square the map
\[
             \diag(z^{i-1}) A'\diag(z^{u_i})
\]
strictly increases the supremum norm of every nonzero
vector. Indeed for $a_0>0$ the right diagonal increases
the norm by a factor at least $|z|^{u_{a_0}}$, the selected
minor is an integral unit, and the left diagonal on those
coordinates gives a factor at least $|z|^{a_0-1}$. In diagonal
order coordinates the maximal dimension of a subspace
with strict norm increase is the number of negative orders.
The expanding coordinates give one such subspace and
projection to them is injective on any other one.
Integral units are isometries. Thus there are at least
$a_0-r$ negative orders.

The trailing $(e-b_0)$-square of $(\bar A')^{-t}$ has
nullity equal to that of the leading $b_0$-square of
$\bar A'$, hence at most $r$. Indeed $\bar A'$ identifies
the kernel of the latter with the intersection of the
image of the first $b_0$ coordinates and the last $e-b_0$
coordinates. This intersection is the kernel of the trailing
square of the inverse, and transposition preserves nullity.
Applying the norm argument to the inverse transpose with
reversed indices gives at least $e-b_0-r$ positive orders
of the original map. The argument is vacuous for empty
squares. At most $1+2r$ orders can therefore be zero.

To obtain exactly $q$, replace the powers of $z$ on the
left diagonal by one, one entry at a time. For each
fixed right change the counts of negative and nonpositive
orders both increase weakly and by at most one in a step.
For the second count use weak norm increase in the same
subspace characterization. The norm only grows in the
change, and restriction to the kernel of the one affected
coordinate functional reduces dimension by at most one. Thus the zero count
changes by at most one, as does its maximum over all
right changes. At the end the maximum is $e$, by using
the identity on the right. Some step, possibly the initial
one, has the desired maximum.

These coordinate scalings are constant in the variables and do
not affect the heights. The bound as in \eqref{eq:multiupper}
is $6p\sum_{i=1}^J s_i d_i$. For $p=2$ it is at most
$12eJ\le36e\log_2(e/q)$, since $s_*\ge q/2$.
For $p\ge3$ use $s_i\le 2e/2^i$ for $i\le J$ and
sum the geometric series with ratio $2^{-(1-2/p)}$.
The resulting bound is a constant depending only on $p$
times $e\le2(e-q)$. This proves the theorem.
\end{proof}
\subsection{Unequal totals and a sharp centered height}
\label{sec:tiltgraph}
\sectionopening{In this subsection, we allow the local weights to have nonzero sum. Theorem~\ref{th:tiltsharp} gives the sharp one-variable bound after centering, extending Theorem~\ref{th:arbitrarywidth}.}

The two blocks in a graph can be assigned different total
weights. In the notation for the coordinate heights allow
arbitrary finitely supported weights $l_\ell(v)$, and put
\[
          S_\ell=\sum_v l_\ell(v),\qquad
          C_\ell^\circ=C_\ell-\tfrac e2 S_\ell .
\]
These heights are nonnegative. With $a_i(v)$ the diagonal
logarithms for $\Phi^{-1}$ in the indicated coordinate,
the product formula gives
\begin{equation}\label{eq:centerabs}
                2C_\ell^\circ
                         =\sum_{v,i}|a_i(v)+l_\ell(v)|.
\end{equation}
Consequently the lower bounds \eqref{eq:multilower}
and \eqref{eq:bilower} hold with the centered heights.
Indeed in the proof of Theorem~\ref{th:costrigidity}
the median deviation is at most $2C_\ell^\circ$ by
\eqref{eq:centerabs}, and this is the only numerical
estimate needed for \eqref{eq:totalpoles} and the codimension
bound. The same modification applies in \eqref{eq:bicost}.
All subsequent arguments in the two lower bounds are
unchanged.

This centering is intrinsic to the two-block height.
Use \eqref{eq:valuedheight} with the sum over the places
in all the chosen coordinates, and with block weights
$l_{0,\ell},l_{1,\ell}$ of respective total sums
$H_0,H_1$ over all coordinates and places.
Take $l_\ell=l_{1,\ell}-l_{0,\ell}$. For every
$P\in\GL_e(k)$ we have
\begin{equation}\label{eq:tiltgraph}
       \ell(\operatorname{graph}(\Phi P))-\tfrac12(H_0+H_1)
                   = \frac1e\sum_\ell C_\ell^\circ .
\end{equation}
Indeed use the constant change to $P=I$, then the
quotient matrix $(I,-\Phi^{-1})$ and expand along its
identity columns. The uncentered height equals
$H_0+e^{-1}\sum_\ell C_\ell$. This proves the formula.
In particular opposite changes of the two total weights
leave their mean fixed.

\begin{thm}\label{th:tiltsharp}
Use one variable and omit the index $\ell$ on $C,S$.
For arbitrary real $S$ the sharp lower bound at given
$e,q,S$ is
\begin{equation}\label{eq:tiltsharp}
          C^\circ\ \ge\
          \frac12\sum_{i=1}^q\sum_{j=1}^{e_i}
                                  |e_i+1-2j+S|,
\end{equation}
where the $e_i$ sum to $e$ and differ by at most one.
\end{thm}
\begin{proof}
For each $0\le t\le\lfloor e/q\rfloor$ set $b=e-qt$.
The coordinate projection argument in the proof of Theorem~\ref{th:arbitrarywidth} gives
$b$ coordinate functionals of $\Phi$ whose span has degree
at least $bt$. This includes $b=0$ with height zero.
Their maximal minors are complementary $qt$-minors
of $\Phi^{-1}$ divided by its determinant, up to sign.
In bounding this degree by $C$, the extra local
summand $qt\,l(v)$ now has sum $qtS$. Thus
\[
              bt\le C-qtS=C^\circ+(e/2-qt)S.
\]
Replacing $\Phi$ by $\Phi^{-\mathsf T}$, its inverse
transpose, and $l$ by $-l$ preserves $q$ and $C^\circ$
by inversion of the local diagonal factors and
\eqref{eq:centerabs}. We therefore have
\begin{equation}\label{eq:tiltlines}
     C^\circ\ge
       \max_{0\le t\le\lfloor e/q\rfloor,\ t\in\Z}
                      \big\{t(e-qt)+(e/2-qt)|S|\big\}.
\end{equation}

Write $F(S)$ for the right side of \eqref{eq:tiltsharp}.
It is even in $S$. For an individual size $d=e_i$ its
contribution is
\[
   \max_{0\le t\le d,\ t\in\Z}
                     \big\{t(d-t)+(d/2-t)|S|\big\}.
\]
Indeed the ordered summands $d+1-2j+|S|$ have sum
$d|S|$, and the sum of the negatives of the last $t$
is $t(d-t)-t|S|$. When $S$ is integral these quadratics
have a common maximizing nonnegative integer $t$ for
all block sizes. The unconstrained centers
$(d-|S|)/2$ are integers or half-integers, at most a
half-unit apart, so a single nearest integer works for
all, replacing it by zero if negative. It is at most
the smallest block size. Thus \eqref{eq:tiltlines}
gives $C^\circ\ge F(S)$ for integral $S$.

For real weights, at each place separately round $l(v)$
at random to its two adjacent integer multiples of the
place degree, with probabilities giving expectation
$l(v)$. At infinity the degree is one. Leave exact
multiples fixed. Only finitely many choices are needed,
so we can use the product of these finite distributions.
All diagonal logarithms at that place are multiples of
the same degree. Thus each absolute value in
\eqref{eq:centerabs} is affine on the interval of
rounding. The expected centered height is exactly the
original centered height. The random total $S'$ is integral
with expectation $S$, and the expected value of $F(S')$
is at least $F(S)$ by applying the triangle inequality
to each summand. This proves \eqref{eq:tiltsharp}.

For equality use the balanced derivative blocks in
Theorem~\ref{th:arbitrarywidth}, with $l(\infty)=S$
and zero finite weights. At finite places the matrices
and their inverses are integral. In a size $d$ block
the maximal logarithm of a $j$-minor at infinity is
$j(d-j)$ by the calculation in
Theorem~\ref{th:onegraphcost}. Consecutive differences
are $d+1-2j$, and the multiset is unchanged by inversion
and reordering. Now \eqref{eq:centerabs} gives equality.
\end{proof}

The estimates require a joint realization of all the
graph heights by the indicated degree valuations and
specialization. Opposite changes of weights in abstract
height inequalities alone do not give this realization.

\section{Constructing the numerical height data}
\label{sec:heightdata}

\sectionopening{In this section, we derive the coefficients of
\eqref{eq:slotheight} and the signed heights of Lemma~\ref{lem:twosigns}.
Lemma~\ref{lem:powerdata} constructs the required intersection classes,
and Theorem~\ref{th:sharpsigns} determines the sharp lower bound on
$\eta$ for $h$ signs. Propositions~\ref{prop:projectivemodel}
and~\ref{prop:divisorcost} realize the heights on a blowup of a
product of surfaces. Lemma~\ref{lem:residuefull} explains the
restriction on scalar specialization that motivates the higher
rank construction of Section~\ref{sec:matrixprojective}.}

The use of
successive products of surfaces, a power of one class, and
exceptional classes with different initial segments of
coordinates is due to \emph{constantterm}. The computations
below use only the stated intersection relations. In particular
they do not assert the existence of
a geometric degeneration or of systems of sections with
prescribed behavior under it.

\subsection{Products and exceptional classes}\label{sec:r11_products}
\sectionopening{In this subsection, we compute the two highest powers of a class
$D$ under the intersection relations \eqref{eq:excproducts}
(Lemma~\ref{lem:r11_powers}). We use the formulas in
Lemma~\ref{lem:powerdata} and Proposition~\ref{prop:projectivemodel}.}

Work in a commutative graded real algebra with unit. Use
indices $0\le i<n$ for the surfaces. Triples of
\S\ref{sec:projectiontower} in factor $i$ give classes of
degree one, with products specified by
\[
        X_i Y_i=(X_i\cdot Y_i)P_i,\qquad
           X_i P_i=P_i^2=0 .
\]
Here $P_i$ has degree two, and the degree map on the top
part sends $\prod_i P_i$ to one. For each index $b$ take
a level $j_b\in\{0,\ldots,n-1\}$, mass $m_b>0$, and a class
$E_b$ of degree one. Put $d_j=2j+2$. Assume
\begin{equation}\label{eq:excproducts}
\begin{aligned}
 E_b E_{b'}&=0 \quad(b\ne b'),&
       X_i E_b=P_i E_b&=0\quad(i\le j_b),\\
 E_b^{d_{j_b}}&=-d_{j_b}!\,m_b\prod_{i\le j_b}P_i .
\end{aligned}
\end{equation}
These relations are consistent. Start with the tensor
product of the indicated degree-zero, degree-one and
degree-two spaces for all factors. Add a summand for each
$E_b^l$, $1\le l<d_{j_b}$, tensored with the factors of
indices $>j_b$. Use the displayed rules for multiplication.
Associativity follows since a top power of $E_b$ and a
positive lower power are both killed by the positive
degrees in the initial segment and by every other $E_{b'}$.

For $V_i=X_i\cdot X_i/2>0$ and $t_b\ge0$ put
\[
 D=\sum_i X_i-\sum_b t_b E_b,\qquad
 U_j=1-\sum_{j_b<j}\frac{m_b t_b^{d_{j_b}}}{\prod_{i\le j_b}V_i}.
\]
We use $U_0=1$ and include $j=n$.

\begin{lem}\label{lem:r11_powers}
With the preceding intersection relations, the classes of degrees
$2n$ and $2n-1$ are given by
\begin{align}
 \frac{D^{2n}}{(2n)!\prod_i V_i}
   &= U_n\prod_i P_i ,\label{eq:fullvolume}\\
 \frac{D^{2n-1}}{(2n-1)!\prod_i V_i}
   &=\sum_i\frac{U_i X_i}{V_i}\prod_{k\ne i}P_k
    -\sum_b\frac{t_b^{d_{j_b}-1}E_b^{d_{j_b}-1}}
      {(d_{j_b}-1)!\prod_{i\le j_b}V_i}
       \prod_{k>j_b}P_k .\label{eq:curvepower}
\end{align}
\end{lem}
\begin{proof}
In the formal series $\exp(zD)$ start with
$\prod_i(1+zX_i+z^2V_iP_i)$ and add
\[
 \sum_b\big(\exp(-zt_bE_b)-1\big)
                         \prod_{i>j_b}(1+zX_i+z^2V_iP_i).
\]
The coefficient of $z^{2n}$ gives \eqref{eq:fullvolume}.
For $z^{2n-1}$ only the last two nonzero powers of $E_b$
contribute. The top power corrects the terms in $X_i$
for $i>j_b$ exactly by its contribution to $U_i$.
\end{proof}

\subsection{Prescribing the coefficients of the power}\label{sec:r11_prescribe}
\sectionopening{In this subsection, we rescale the surface and exceptional classes
to obtain \eqref{eq:desiredpower} from \eqref{eq:curvepower}
(Lemma~\ref{lem:powerdata}). We verify the hypotheses for the
comparisons of Proposition~\ref{prop:slotheight} and prove
\eqref{eq:smallball} for use in Proposition~\ref{prop:projectivemodel}.}

Let $0<r<1$ and $v_i>0$. Write $v_{[j]}=\prod_{i\le j}v_i$.
Suppose $\alpha_i\cdot\alpha_i/2=v_i R_i$ with $R_i>0$ and
let the radii $s_b\ge0$ satisfy
\begin{equation}\label{eq:levelmass}
       \sum_{j_b=j}m_b s_b^{d_j}/v_{[j]}=\pi_j r^j,\qquad
                   \pi_j=1-r\quad(j>0).
\end{equation}
We seek the class
\begin{equation}\label{eq:desiredpower}
 C(\alpha,s)=
   \sum_i \frac{r^i}{v_i}\alpha_i\prod_{k\ne i}P_k
  -\sum_b \frac{s_b^{d_{j_b}-1}E_b^{d_{j_b}-1}}
               {(d_{j_b}-1)!\,v_{[j_b]}}\prod_{k>j_b}P_k .
\end{equation}
For a degree-one class $X$, use $C(\alpha,s)[X]$ for the
degree of its product with \eqref{eq:desiredpower}. In
particular
\begin{equation}\label{eq:positiveball}
 C(\alpha,s)[X_i]=\frac{r^i}{v_i}\alpha_i\cdot X_i,\qquad
 C(\alpha,s)[E_b]=d_{j_b} m_b s_b^{d_{j_b}-1}/v_{[j_b]} .
\end{equation}
The minus sign in \eqref{eq:desiredpower} and that in
\eqref{eq:excproducts} cancel. The height $C(\alpha,s)[X]/G$
for $G>0$ is of the form \eqref{eq:slotheight} whenever
the pairings against the separate surface factors have
the stated fibre interpretation. In the algebra just
constructed, this holds for a class with components in
\eqref{eq:conetower}.

\begin{lem}\label{lem:powerdata}
Suppose $0<Y_i\le1$ for $0\le i\le n$ and
$\pi_i+rY_{i+1}\le R_iY_i$ for $i<n$. Then
\eqref{eq:desiredpower} is the right side of
\eqref{eq:curvepower} for
\[
 X_i=\frac{w_i}{R_i}\alpha_i,\qquad
 t_b=c_{j_b}s_b,\qquad
 w_0=1,\quad c_i^{2i+1}=\prod_{k\le i}(w_k^2/R_k),\quad
 w_{i+1}=(w_i-\pi_i c_i)/r ,
\]
where all $c_i,w_i$ are positive. Moreover
$U_i=r^i w_i$ and $w_{i+1}\ge c_iY_{i+1}$.
\end{lem}
\begin{proof}
Use the positive root at every step. At zero $w_0/c_0=R_0$
and hence $w_1/c_0\ge Y_1$. Inductively maintain
$(w_i/c_{i-1})^{2i-1}\ge Y_i$ for $i>0$. Indeed
\[
   (w_i/c_i)^{2i+1}=R_i(w_i/c_{i-1})^{2i-1}
        \ge R_iY_i\ge 1-r+rY_{i+1}.
\]
Concavity of the $(2i+1)$-st root gives
$w_i/c_i\ge 1-r+rY_{i+1}^{1/(2i+1)}$. This proves the
induction and positivity. Now $V_i=v_i w_i^2/R_i$, so
$\prod_{k\le i}V_k=v_{[i]} c_i^{2i+1}$. Hence
$U_{i+1}=U_i-\pi_i r^i c_i$ and $U_i=r^i w_i$. Substituting
in \eqref{eq:curvepower} proves the formula.
\end{proof}

For the comparisons in Proposition~\ref{prop:slotheight}
take $r=\rho^6$ and suppose
\[
    \frac78\le r<1,\qquad
    \frac12\le v_i=\lambda_i\cdot\lambda_i/2,\qquad
                           v_i(8-7r)\le1 .
\]
These inequalities follow from the choice after that
proposition for sufficiently small $\epsilon$. At the
step with index $j>0$, the earlier $R_i$ are one, the
current one is at least $1/(4v_j)$ and later ones are
$1/v_i$. With $\pi_i=1-r$ for every $i$ take $Y_i=1$
through $j$ and $Y_i=1/8$ thereafter. At $j$ this uses
$1-r+r/8\le1/(4v_j)$, and later it uses
$1-r+r/8\le1/(8v_i)$. This also covers the initial
$\alpha=\lambda$ by using $j=n-1$.
At the end keep $\lambda_0$ and use the neutral triple
$[1,0]$ at all later indices. The ratios $R_i$ in
Lemma~\ref{lem:powerdata} are now $1,1/v_1,\ldots,1/v_{n-1}$.
The radii of level zero can be changed to any
$s_b\pm\sigma_b$ with $|\sigma_b|\le s_b$. Then
$\pi_0\le4(1-r)$, so $\pi_0+r/8\le1$. The same choice
with $j=0$ works. The two normalized powers average to the unperturbed
class because the exponent of $s_b$ in
\eqref{eq:desiredpower} is one at level zero.

Given fixed
classes $H_i$ with $0\le\alpha_i\cdot H_i\le4D_*$ for the
comparisons above, suppose $s_b\le\omega$ before the
changes and $128nD_*\omega<r^n$. For the rescaled data of
Lemma~\ref{lem:powerdata} one has
\begin{equation}\label{eq:smallball}
       t_b\sum_{i\le j_b}\frac{U_i}{V_i} X_i\cdot H_i
                                       < U_{j_b+1}.
\end{equation}
Indeed the sum is at most $8nD_*$ by the formula
for $U_i$, while $t_b\le2\omega c_{j_b}$ and
$U_{j_b+1}\ge r^n c_{j_b}/8$. In a geometric application
one still needs to prove that the powers used here are
positive on the required differences of systems. Neither
the multiplication table nor a positive top degree by
itself proves this.

\subsection{A sharp bound on the number of signs}\label{sec:r11_signs}
\sectionopening{In this subsection, we minimize $\eta$ subject to
\eqref{eq:roomcost}--\eqref{eq:calibration} for $y\in\{\pm1\}^h$.
Theorem~\ref{th:sharpsigns} gives a sharp bound, including an
integral construction when $\eta_*<1$. We apply its asymptotic
formula in Subsection~\ref{sec:r11_bounds}.}

Return to \eqref{eq:levelmass} with $\pi_j=1-r$ for
\emph{all} $j$. Use the notation
\[
 a=1-r,\quad p_j=ar^j,\quad
 \mu_b=m_bs_b^{d_{j_b}}/v_{[j_b]},\quad
 U=1-r^n/2,\quad C=2\sum_{j<n}r^j+nr^n .
\]
Here $C$ without arguments denotes a number. Zero-radius indices are omitted. For $h\ge1$ signs
let $y\in\{\pm1\}^h$. We seek nonnegative integers $t_{yb}$
supported at level zero with sum independent of $y$, positive
integers $k_b,M$, real numbers $\sigma_{ib}$ supported at
level zero with $|\sigma_{ib}|\le s_b$, and $G>0$.
Set
\[
       u_b(y)=\frac{k_b+t_{yb}}{M s_b},\qquad g=G/M .
\]
For $\eta>0$ we impose the inequalities and identities
\begin{align}
 \sum_b\mu_b u_b(y)^{d_{j_b}}&\le U ,
                                                \label{eq:roomcost}\\
 C-\sum_b d_{j_b}\mu_b u_b(y)&\le g\eta ,
                                                \label{eq:linearprice}\\
 2\sum_{j_b=0}\mu_b\frac{t_{yb}}{Ms_b}
                    \frac{\sigma_{ib}}{s_b}&=-g y_i
                   \qquad(1\le i\le h),\label{eq:calibration}
\end{align}
and $\sum_{j_b=0}\mu_b t_{yb}/s_b$ must be independent of
$y$. Use the degree-one classes
\[
 L_y=\sum_{j_b=0}t_{yb}(H_0-E_b),\qquad
 N_y=M\sum_j\lambda_j-\sum_b(k_b+t_{yb})E_b .
\]
Then $L_y$ has a common height $H=C(\lambda,s)[L_y]/G$.
It has the same height with the later $\lambda_j$ replaced
by $[1,0]$, and the radii $s_b\pm\sigma_{ib}$ in the final
comparison give heights $H\pm y_i$ by \eqref{eq:positiveball}
and \eqref{eq:calibration}. Also \eqref{eq:roomcost}
means every $U_j$ for $N_y$ is at least $r^n/2$, including
the last one giving its normalized top degree. By
\eqref{eq:positiveball} the condition \eqref{eq:linearprice}
means precisely
\begin{equation}\label{eq:nullcost}
                  C(\lambda,s)[N_y]+Mn r^n\le G\eta .
\end{equation}

Define increasing functions on $[0,1]$ by
\[
   A(x)=\sum_{j<n}p_j x^{d_j/(d_j-1)},\qquad
   B(x)=\sum_{j<n}d_jp_j x^{1/(d_j-1)} .
\]
There is a unique $x\in(0,1)$ satisfying
\begin{equation}\label{eq:sharpvalue}
               x(C-B(x))=2(U-A(x)).
\end{equation}
In fact $A'=xB'$ and
$B(1)=2\sum_{j<n}r^j-2nr^n$ by telescoping
$(j+1)(r^j-r^{j+1})$. The difference of the two sides
of \eqref{eq:sharpvalue} has positive derivative
$C-B(x)+xB'(x)$ in the interior and endpoint values
$-2U,(3n-1)r^n$.

\begin{thm}\label{th:sharpsigns}
With $x$ as above put
\[
       s_*=\sqrt{\frac{U-A(x)}{ah}},\qquad
       \eta_*=\frac{hs_*}{x}.
\]
Every choice satisfying \eqref{eq:roomcost}--\eqref{eq:calibration}
has $\eta\ge\eta_*$. If $\eta_*<1$, this is the infimum with
integer parameters as well. More precisely for every
$\eta>\eta_*$ one can use arbitrarily small radii and all
sufficiently large $M$ once the radii are chosen, with any
prescribed positive common mass $m_j$ per index at level $j$.
For fixed $r\in(0,1)$ as $n\to\infty$,
\begin{equation}\label{eq:signtariff}
       \eta_*=(1+o(1))
        \sqrt{h(3n-\tfrac12)r^n/(1-r)}
\end{equation}
uniformly in $h\ge1$.
\end{thm}
\begin{proof}
Average over uniform independent signs $y_i$. Multiplying
\eqref{eq:calibration} by $y_i$, taking means and summing
over $i$ gives
\[
 \sum_{j_b=0}\mu_b \mathbb E
     \left[(u_b(y)-x)\sum_i y_i\sigma_{ib}/s_b\right]=-hg/2 .
\]
The mean square of the inner sum is at most $h$.
Cauchy--Schwarz and $\sum_{j_b=0}\mu_b=a$ imply
\begin{equation}\label{eq:signvariance}
           \sum_{j_b=0}\mu_b\mathbb E(u_b(y)-x)^2
                                       \ge hg^2/(4a).
\end{equation}
For $d=d_j$, use the tangent inequality
\[
    u^d\ge d x u-(d-1)x^{d/(d-1)}
\]
at $x^{1/(d-1)}$, retaining the exact remainder $(u-x)^2$
when $d=2$. Summing and using \eqref{eq:roomcost},
\eqref{eq:linearprice} and \eqref{eq:signvariance} gives
\[
 xg\eta\ge x(C-B(x))+A(x)-U+\frac{hg^2}{4a}
                        = U-A(x)+\frac{hg^2}{4a}.
\]
The arithmetic-geometric mean inequality now gives
$\eta\ge\eta_*$.

For sufficiency take $N$ a power of two greater than $h$,
and use $N$ indices at each level with common radius
\[
                 s_j=\left(\frac{p_j v_{[j]}}{N m_j}
                                      \right)^{1/d_j}.
\]
Thus $s_b=s_j$ at level $j$. Take distinct nonconstant Walsh
characters $W_i=(W_{ib})_b$ on the $N$ indices of level zero.
By character orthogonality,
$\sum_b W_{ib}=0$ and $\sum_b W_{ib}W_{jb}=N\delta_{ij}$. Put
\[
 K=\lfloor s_* M s_0\rfloor,\qquad
 k_b=\lfloor x M s_0\rfloor-hK,\qquad
 t_{yb}=K\left(h-\sum_i y_i W_{ib}\right),\qquad
 \sigma_{ib}=s_0 W_{ib}
\]
at level zero. At all other levels use
$k_b=\lfloor x^{1/(d_j-1)}M s_j\rfloor$ and $t_{yb}=\sigma_{ib}=0$.
Let $\delta=\max_j 1/(M s_j)$. If
$\delta<\min(s_*,x-hs_*)$, then $K$ and all $k_b$ are
positive. All increments are nonnegative integers with
total $NhK$ and the weighted total is independent of $y$.
Also $k_b+t_{yb}\le2Ms_b$ since $hs_*<x<1$.

Walsh orthogonality gives \eqref{eq:calibration} with
$G=2aK/s_0$, exactly. At level zero the two perturbed masses
in \eqref{eq:levelmass} are both $2a$. The average of
$u_b(y)^2$ over that level is
\[
       \frac{\lfloor x M s_0\rfloor^2+hK^2}{(M s_0)^2}
                      \le x^2+hs_*^2 .
\]
Together with downward rounding on the other levels this
gives \eqref{eq:roomcost}, since $A(x)+ahs_*^2=U$.
For \eqref{eq:linearprice} the average $u_b(y)$ at level
$j$ is at least $x^{1/(d_j-1)}-\delta$. Thus it suffices
that
\begin{equation}\label{eq:signround}
       \eta\ge\frac{C-B(x)+\delta B(1)}{2a(s_*-\delta)} .
\end{equation}
The right side tends to $\eta_*$ by \eqref{eq:sharpvalue}.
First increase $N$ to make all radii small, then take $M$
sufficiently large.

For the asymptotic set $F(z)=z(C-B(z))+A(z)-U$. Thus
$F'(z)=C-B(z)>0$,
\[
       F(1)=(3n-\tfrac12)r^n,\qquad F(x)=U-A(x)>0 .
\]
Since $A(1)-A(x)\ge (1-r^n)(1-x)$, this gives
$1-x\le F(1)/(1-r^n)$. Moreover
\[
      0\le F(1)-F(x)\le(1-x)(C-B(x))=2(1-x)F(x)/x .
\]
It follows that $x\to1$ and $F(x)/F(1)\to1$, giving
\eqref{eq:signtariff}. These ratios do not depend on $h$.
\end{proof}

The number of indices at level zero must be at least $h+1$
if the weighted sums of the increments are fixed. Indeed
the vectors of increments vary in an affine hyperplane.
Their images in \eqref{eq:calibration} have affine span $\R^h$.
The least power of two greater than $h$
is therefore within a factor of two of this lower bound
before replication to make the radii small.

\subsection{Compatibility with the other bounds}\label{sec:r11_bounds}
\sectionopening{In this subsection, we deduce \eqref{eq:capacity} from
Theorem~\ref{th:sharpsigns} and choose the radii to satisfy
\eqref{eq:smallball}. We show how \eqref{eq:pairorder} bounds
the initial height, as used in Proposition~\ref{prop:divisorcost}.}

For fixed $\rho\in(0,1)$ as after
Proposition~\ref{prop:slotheight}, take $r=\rho^6$ and
$\eta=\rho^n$. For any fixed $0<\delta_0<1$ the preceding
construction works for all large $n$ and
\begin{equation}\label{eq:capacity}
       1\le h\le(1-\delta_0)\frac{(1-r)\rho^{-4n}}{3n}.
\end{equation}
Above the same bound with $1+\delta_0$ replacing $1-\delta_0$
it is impossible for large $n$. This follows from
\eqref{eq:signtariff} and \eqref{eq:signround}.
In particular $h\le\rho^{-n}$ is well inside the available
range.

For explicit simultaneous choices take a fixed power of
two $X>2/r$ and assume
$X^{-n^2}\le m_j\le X^{n^2}$, $1/2\le v_i\le1$. Use
\[
       N=X^{3n^2},\qquad P=X^{7n^2},\qquad M\ge P.
\]
For large $n$ we have $N>h$, $nN\le P$ and
\[
  X^{-5n^2}\le a(r/2)^n X^{-4n^2}\le s_j^{d_j}
                                  \le X^{-2n^2}.
\]
Consequently $\omega=X^{-n}$ bounds all the radii and
$\delta\le X^{-9n^2/2}$. We have $x\to1$ and $hs_*=x\eta_*$,
so $x-hs_*$ stays bounded away from zero. Also
$s_*\ge\sqrt{r^n/(2ah)}$ by $A(x)\le1-r^n$ and $B(1)$
is bounded for fixed $r$. Thus the rounding error in
\eqref{eq:signround} is $o(\eta)$ uniformly under
\eqref{eq:capacity}. The condition $128nD_*\omega<r^n$
holds for fixed $D_*$.

The smallness estimate \eqref{eq:smallball} holds also for
the classes $N_y$ with the data just constructed. Indeed
$V_i=M^2v_i$, $X_i=M\lambda_i$, and $U_i\le1$, so the
sum there is at most $8nD_*/M$. The multiplier $k_b+t_{yb}$
is at most $2M\omega$, whereas $U_{j_b+1}\ge r^n/2$.
The top degree of $N_y$ divided by $(2n)!$ is at least
$M^{2n}(\prod_i v_i)r^n/2$.

To bound the height of a pair, put
$H_{\rm tot}=\sum_i[1,0]_i$. Suppose the functional
$C(\lambda,s)$ is monotone for a specified order on degree-one
classes and a paired system has class $Z_{y,y'}$ satisfying
\begin{equation}\label{eq:pairorder}
        Z_{y,y'}\le L_{y'}+N_y+(10M/P) H_{\rm tot}.
\end{equation}
Then
\[
            C(\lambda,s)[Z_{y,y'}]/G\le H+\eta .
\]
Indeed $C(\lambda,s)[H_{\rm tot}]\le8n$ by
\eqref{eq:positiveball}, since the first two entries of every
$\lambda_i$ are at most two. The additional term is therefore
absorbed by $Mnr^n$ in \eqref{eq:nullcost} when $Pr^n\ge80$.
For systems of polynomials described just by degrees and
vanishing orders the relevant addition of orders is immediate.
If the first system for $y$ has imposed orders $k_b+t_{yb}$
and the second for $y'$ has orders $t_{y'b}$, then both
products obtained by interchanging $y$ and $y'$ vanish to
order at least $k_b+t_{yb}+t_{y'b}$. Every linear combination
does too, by multiplication and addition in powers of the
local ideal. The terms $L_{y'}+N_y$ reflect this sum of
orders. For systems involving quotients and varying ranks,
one needs the actual order comparison \eqref{eq:pairorder},
its monotonicity and the additional estimates allowing the
same systems to be used in the width estimates. We have proved the
numerical construction and the implication of that comparison.

\subsection{A realization by ordinary projective varieties}
\label{sec:geometricpower}
\sectionopening{In this subsection, we realize \eqref{eq:excproducts} on a blowup
of a product of copies of $E\times E$. Lemma~\ref{lem:cubicsurface}
describes the surface classes. Proposition~\ref{prop:projectivemodel}
gives simultaneous nefness for the finite family of divisors used
in Proposition~\ref{prop:divisorcost} and Section~\ref{sec:matrixprojective}.}

Work over $\C$ and let $E$ be the smooth plane cubic
$y^2=x^3-x$ with point at infinity $O$. Put $S=E\times E$,
and write
\[
  f=\{O\}\times E,\qquad g=E\times\{O\},\qquad
  Q=\Delta-f-g ,
\]
where $\Delta$ is the diagonal. Denote the graph of negation
by $\Delta^-$. We use intersection products of divisor classes
in cohomology, with top degree evaluated on the fundamental
class. For the conventions, restriction and projection formulas
see \cite[pp.~15--17, (1.4)--(1.5) and Rem.~1.1.13]{LazPos}.
In particular the degree is unchanged under pullback to a
birational smooth projective model in top dimension.

\begin{lem}\label{lem:cubicsurface}
The triples $(a,b,z)\mapsto af+bg+zQ$ on $S$ have the
intersection form of \S\ref{sec:markprojection} in one
primitive dimension. They are nef when $|z|\le\min(a,b)$.
Here nef means nonnegative intersection with all irreducible
curves. On these triples, intersection against any effective
divisor $B$ is given by pairing with a triple satisfying
\eqref{eq:conetower}.
\end{lem}
\begin{proof}
The line at infinity cuts $3O$, so $H=3(f+g)$ is very
ample by the plane embeddings followed by the Segre embedding.
We have $f^2=g^2=0$ by pulling back from curves and
$f\cdot g=1$. The function $x(P)-x(P')$ on $S$ has divisor
$\Delta+\Delta^- -2f-2g$. Indeed $x$ has a double pole at $O$
and away from the branch values its two points are interchanged
by $(x,y)\mapsto(x,-y)$. These two graphs meet transversely
at the three finite branch points and at $O$, by the local
parameters $y$ at the finite points and $x/y$ at infinity.
Each graph meets $f,g$ once transversely. Thus
$\Delta^2=(\Delta^-)^2=0$, $Q\cdot f=Q\cdot g=0$ and
$Q^2=-2$. All four curves are nef by their self-intersections
and nonnegativity of intersections of distinct curves. The
indicated triples are nonnegative combinations of $f,g$ and
one of the two graphs.

Put $a=g\cdot B$, $b=f\cdot B$, $z=-Q\cdot B/2$. To see
$ab\ge z^2$ let $F_{m,n}$ be the first Chern class of
the pullback of $\mathcal O_E(O)$ by $(P,P')\mapsto mP+nP'$.
The group law of the smooth cubic and inversion are
morphisms \cite[Cor.~4.3 and Thm.~4.4, p.~15]{FisherE}.
The classes $F_{1,\mp1}$ are those of the two graphs, since
the corresponding maps become projections after an invertible
change of variables on the product. Pulling back their
line bundle identity by any pair of the displayed morphisms
gives
\[
             F_{u+v}+F_{u-v}=2F_u+2F_v
                    \qquad(u,v\in\Z^2).
\]
This works also for a constant map, whose pullback class is
zero. Starting at $(0,0),(1,0),(0,1),(1,1)$, use the
recurrence in the second index at first indices zero and
one, then in the first index, to obtain
$F_{m,n}=m^2 f+n^2 g-mnQ$. These classes are nef by pullback
of a positive degree class on a curve. Hence
$m^2 b+n^2 a+2mnz\ge0$ on integer pairs and by homogeneity
and continuity on real pairs. This proves the assertion.
\end{proof}

In each factor of $S^n$ take the indicated smaller cone and
use $H_i=3(f+g)_i$. We use $H_i$ here for the fixed positive
class in \eqref{eq:smallball}. Then
$0\le\alpha_i\cdot H_i\le12$ for triples in this cone of
norm at most two. We may take for instance
$\lambda_i=[1,z]$ with rational $0<|z|\le1/2$ and choose
$r$ sufficiently close to one for $v_i=1-z^2$ to satisfy
$v_i(8-7r)<1$. The parameters of \eqref{eq:capacity}
are then available with $\rho=r^{1/6}$.

\begin{prop}\label{prop:projectivemodel}
Use $m_b=1/d_{j_b}!$ and any finite family of data
$D=\sum_i X_i-\sum_b t_b E_b$ as in
\eqref{eq:fullvolume}, with $X_i$ in the smaller cone.
Assume $U_n>0$ and \eqref{eq:smallball} for each member
of the family. There are points $p_b\in S^{j_b+1}$, with
pairwise distinct first coordinates, such that on the
blowup of $S^n$ at the disjoint centers
\[
                   \{p_b\}\times S^{n-j_b-1}
\]
the exceptional divisors satisfy \eqref{eq:excproducts}
and all these $D$ are nef. In particular this applies to
any fixed finite family of the rescaled classes in
Lemma~\ref{lem:powerdata} and all $N_y$ satisfying the
bounds in \S\ref{sec:heightdata}. Each of the corresponding
functionals $C(\alpha,s)$ is nonnegative on effective divisors.
\end{prop}
\begin{proof}
Proceed in increasing order of the levels. On the first
$j+1$ factors, after the lower levels and some of level $j$
have been treated, each new center is just a point on a
smooth projective variety of dimension $d=d_j$. Adding
factors commutes with the earlier blowups by flat base
change \cite[Lem.~31.33.3]{StacksBlow}. The point is
chosen off the earlier centers in the original product.
The blowup remains smooth and projective and its exceptional
divisor is $\mathbb P^{d-1}$ with normal line bundle
$\mathcal O(-1)$ by \cite[Lem.~37.17.3]{StacksBlow}.
The hypotheses there hold for a closed immersion of a smooth
point into this smooth variety. Thus the exceptional divisor
on its blowup has top self-intersection $(-1)^{d-1}=-1$
by restriction to this projective space. The top class
is consequently minus the pullback of the point class.
The earlier exceptional divisors are disjoint from it,
and any positive degree from the product of the first $j+1$ factors restricts
to zero on it. These statements persist on pullback and
give \eqref{eq:excproducts}.

First take rational data. Let $A$ denote the current divisor
on the variety of dimension $d$ before inserting $t_b E_b$, and $J$ the
pullback of $\sum_{i\le j}H_i$. By induction $A$ is nef,
since passing to a new factor just adds a nef pullback.
The final value of $U_{j+1}$ for these factors
is at most its value before the new center. The $U_i$
for $i\le j$ have their final values. Consequently
\eqref{eq:fullvolume}, \eqref{eq:curvepower} and
\eqref{eq:smallball} give
\begin{equation}\label{eq:bigprefix}
                        A^d>d\,t_b A^{d-1}J .
\end{equation}
Indeed divide by $d!\prod_{i\le j} V_i$ to obtain exactly
the previously available fraction on the left and the
left side of \eqref{eq:smallball} on the right.

For every sufficiently divisible and sufficiently large $k$
there is a nonzero section of $k(A-t_bJ)$. To see this,
choose a reduced divisor $T$ in the class of $J$, using
pullbacks of three distinct points in a plane line section
on each cubic coordinate. Choose the lines transverse so
that no earlier center is contained in any component.
Only finitely many points must be avoided in the coordinates
fixed at those centers. The components upstairs are then
the strict transforms with coefficient one. The bundle of
$J$ is globally generated, so has a section nonzero at the
generic point of every component of $T$, by avoiding finitely
many proper linear subspaces. Multiplication by its powers
on the reduced $T$ is injective. Restricting successively
after subtracting $T$ one copy at a time gives
\[
    h^0(k(A-t_bJ))\ge h^0(kA)-kt_b\,h^0(T,kA|_T).
\]
The last dimension is at most the sum over the irreducible
components of $T$ since their sections determine a section
on $T$. Asymptotic Riemann--Roch for a nef divisor on an
irreducible projective variety
\cite[Cor.~1.4.41, p.~69]{LazPos} applies to a fixed
integral multiple of $A$ and to its nef restrictions.
Hence the right side is at least
\[
             k^d\frac{A^d-dt_b A^{d-1}J}{d!}+O(k^{d-1}),
\]
positive by \eqref{eq:bigprefix}.

For each $A$ take one such section. Choose the new point
outside all their zero sets and all previous exceptional
divisors, with first coordinate avoiding those already
used. This is possible in a nonempty open subset of the
irreducible variety of dimension $d$. With $\mu$ the new blowup, $\mu^*J-E_b$
is globally generated. Indeed the product $S^{j+1}$ is very
amply embedded by the sum of the $H_i$, and its hyperplanes
through the new point generate the point ideal with this
twist. They generate also after the preceding blowups, which
are isomorphisms near this point. The point ideal pulls
back to $\mathcal O(-E_b)$ on the new blowup. Therefore
\[
     \mu^* A-t_b E_b=\mu^*(A-t_bJ)+t_b(\mu^* J-E_b)
\]
has nonnegative intersection with every curve meeting
$E_b$, since the effective representative of the first
term misses $E_b$. On curves disjoint from $E_b$ use the
nefness of $A$. This proves the induction.

For real data express each $X_i$ as a nonnegative combination
of the four generating curves. Enclose the coefficients and
the $t_b$ in small rational intervals in the nonnegative
half-line, fixing zero coefficients. At every vertex of the
box the strict inequalities on the $V_i,U_n$ and in
\eqref{eq:smallball} persist by continuity. Apply the preceding construction simultaneously
to the vertices of all these boxes. Nonnegativity on each curve is preserved under
convex combinations. This gives the assertion for real data.

Finally, $(2n)!\le(2n)^{2n}\le X^{n^2}$ for large $n$ and
any fixed $X>1$. Thus the prescribed masses are permitted
in the estimates of \S\ref{sec:heightdata}. For the stated
applications take the finitely many choices of the triples
in the smaller cone. The bounds on $U_n$ and the radii for
all the relevant divisors have already been proved.
By Lemma~\ref{lem:powerdata} the functional $C(\alpha,s)$
is intersection against a positive multiple of a power of
a nef real divisor. Its value on each prime divisor is
nonnegative by \cite[Thm.~1.4.9, p.~53]{LazPos}, applied to
a subvariety of dimension $2n-1$.
\end{proof}

\subsection{One divisor for all the heights of a quotient}\label{sec:r11_quotient}
\sectionopening{In this subsection, we construct a divisor $\mathcal D_A$ independent
of the height functional for a quotient matrix $A$.
Proposition~\ref{prop:divisorcost} gives the height bound for
$(1,f_{y'}/f_y)$ and the formula used in Section~\ref{sec:matrixprojective}.}

Continue on this blown-up variety $B$ and let $K=\C(B)$.
Take rational $\lambda_i$ as above. For each sign vector $y$ fix
representatives of $L_y$ and $N_y$ by using the same divisors
$H_0,E_b,\lambda_i$ for every $y$. In particular
$L_y+N_{y'}=L_{y'}+N_y$ as divisors since $\sum_b t_{yb}$
is independent of $y$. Each $L_y$ is globally generated.
For $j_b=0$ the hyperplanes in $|H_0|$ through the point
of the zeroth surface generate the twist of its ideal,
and the pullback of that ideal is the invertible ideal of
$E_b$. Tensor the resulting globally generated bundles.

By \eqref{eq:roomcost} the nef rational divisors $N_y$
have strictly positive top self-intersection. Clear their
denominators and use \cite[Cor.~1.4.41, p.~69]{LazPos}
again. After multiplying $M,k_b,t_{yb},G$ by one common
positive integer, we obtain simultaneously
\begin{equation}\label{eq:sectionfunctions}
          f_y\in K^\times,\qquad
                      \operatorname{div}(f_y)+N_y\ge0 .
\end{equation}
The quantities $u_b(y),g,H$ and the normalized inequalities
are unchanged. From here on the letters denote the scaled
data.

\begin{prop}\label{prop:divisorcost}
In this model the heights in \eqref{eq:valuedheight} can
be defined for every one of the functionals $C(\alpha,s)$,
including the signed ones, so as to satisfy
\eqref{eq:onesummand} with the corresponding heights of $L_y$.
For any fixed quotient their dependence on the surface
coordinates is as in \eqref{eq:slotheight}, and the two
signed heights average to the unperturbed final height.
For each pair $y,y'$ the quotient matrix
\[
              (1,U),\qquad U=f_{y'}/f_y
\]
with weights corresponding to $y',y$ in that order satisfies
\eqref{eq:pairorder} modulo principal divisors with zero
error term. Its initial height is at most $H+\eta$.
\end{prop}
\begin{proof}
For a functional $C'=C(\alpha,s)$ and each prime divisor
$D$ put
\[
   \gamma_D=C'[D]/G,\qquad
   v_D(F)=-\gamma_D\operatorname{ord}_D(F),\qquad
   l_y(D)=\gamma_D\operatorname{coeff}_D(L_y).
\]
Omit primes for which $\gamma_D=0$. All other coefficients
$\gamma_D$ are positive by Proposition~\ref{prop:projectivemodel}.
Every function in $K^\times$ has just finitely many nonzero
orders, and the sum of its logarithms is zero since a principal
divisor has zero first Chern class. The local maximum inequality
holds by the order of vanishing rule along a prime divisor.
Constants in $\C^\times$ have all logarithms zero. These
are all the properties used in Proposition~\ref{prop:weightedcost}
for the comparisons of quotient heights. In particular we have
\eqref{eq:onesummand} with $c_y=C'[L_y]/G$.

For a quotient of positive rank $b$ with matrix $A$ and
columns indexed by sign vectors $y_i$ (possibly repeated), put
\[
 \mathcal D_A=
   \max_{\substack{|I|=b\\\det A_I\ne0}}
       \left(\sum_{i\in I}L_{y_i}-\operatorname{div}(\det A_I)\right)
\]
where the maximum is taken coefficientwise. It has finite
support and does not depend on the functional. By
\eqref{eq:valuedheight} the height is
\[
                     \ell=C'[\mathcal D_A]/(Gb).
\]
In particular averaging the two signed heights is legitimate
even if some primes have zero weight for one sign. The class
of $\mathcal D_A$ has an effective representative since it
dominates any one of the terms in the maximum and each $L_y$
is globally generated.

The pairing of this effective representative with
$\alpha_i\prod_{k\ne i}P_k$ is computed on the surface
obtained by fixing general points in all other factors.
Indeed these point classes can be represented at any points.
For $i>0$ take the zeroth point away from all the zeroth
coordinates of the centers, so the surface is $S$. For
$i=0$ avoid the centers of positive level by the choice
in the next factor. This leaves the blowup of $S$ at the
level-zero points, since the other blowups are disjoint
from the selected surface. These surfaces cover a dense
open set as the fixed points vary, so we may require that
the surface is not contained in the effective divisor.
In the second case push the restricted divisor down to $S$,
discarding contracted components. Pairing with a pullback
is unchanged by this operation, by the projection formula.
In both cases Lemma~\ref{lem:cubicsurface} gives the
required triple $\xi_i$ in \eqref{eq:conetower}. This proves
\eqref{eq:slotheight} with $w_i=r^i/(v_i G b)$, since the
exceptional terms of \eqref{eq:desiredpower} are independent
of the $\alpha_i$.

Finally, for the displayed matrix $A=(1,U)$ one has
\[
\begin{aligned}
 \mathcal D_A-\operatorname{div}(f_y)
  &=\max\{L_{y'}-\operatorname{div}(f_y),
                     L_y-\operatorname{div}(f_{y'})\}\\
  &\le L_{y'}+N_y=L_y+N_{y'}
\end{aligned}
\]
by \eqref{eq:sectionfunctions}. Apply $C(\lambda,s)/G$
and use \eqref{eq:nullcost}. This proves the last two
claims.
\end{proof}

\subsection{A limitation on scalar specialization}\label{sec:r11_scalar}
\sectionopening{In this subsection, we show why the scalar construction of
Proposition~\ref{prop:divisorcost} cannot give \eqref{eq:narrowonetest}
for all constant rescalings at a common valuation preserving
relative transcendence degree. The value group equality of
Lemma~\ref{lem:residuefull} is the key point. We return to this
argument in Subsection~\ref{sec:r11_lines}.}

\begin{lem}\label{lem:residuefull}
Let $K/k$ be a field extension of finite transcendence
degree with $k$ algebraically closed. Let $v$ be an additive
valuation, now in the convention of orders, with residue
extension $\bar K/\bar k$. If
$\operatorname{trdeg}_{\bar k}\bar K=
\operatorname{trdeg}_k K$, then $v(K^\times)=v(k^\times)$.
\end{lem}
\begin{proof}
Take unit lifts of a transcendence basis of the residue
extension. Every nonzero polynomial in them with coefficients
in $k$ has value equal to the minimum of its coefficient
values. Indeed divide by a coefficient of minimal value
and reduce, using algebraic independence. Thus the lifts
are algebraically independent and their rational function
field over $k$ has the value group of $k$. The extension
of this field to $K$ is algebraic by the dimension hypothesis.
For $u\in K^\times$ a polynomial relation forces equality of
the minimal values of two distinct nonzero terms, so some
positive integer multiple of $v(u)$ belongs to $v(k^\times)$.
The latter group is divisible by algebraic closure, and the
ordered value group of $K$ is torsion-free. The result follows.
\end{proof}

For $y,y'$ with opposite signs in coordinate $i$, take the
kernels of $(1,aU)$ for \emph{all} $a\in\C^\times$. They
have the same height as $(1,U)$ since $a$ is constant.
If their common specialization is reduction for a valuation
as in Lemma~\ref{lem:residuefull}, choose $a$ with $aU$ a
unit. The corresponding specialized kernel has both
projections nonzero. Its width across the partition by the $i$th sign is its full
corank in the scaled units. Thus \eqref{eq:narrowonetest}
and Proposition~\ref{prop:divisorcost} would give
\[
                              1\le\theta^{n-1}\eta .
\]
This contradicts $\eta=\rho^n$ and $\theta\rho<1$.
The same argument applies if the value of this single $U$
belongs to the value group of the constants. In particular,
passing to a higher-dimensional ordinary function field
while preserving relative transcendence degree does not
repair the scalar obstruction. The argument uses both the
common choice of valuation and the availability of all the
constant rescalings.

\section{Comparisons for higher rank in the projective model}
\label{sec:matrixprojective}

\sectionopening{In this section, we construct matrices $B_y$ for which
a single sequence of valuation reductions gives the height and width
comparisons of Theorem~\ref{th:ordinarycomparison} for all transformed
constant subspaces. We use the divisors of Section~\ref{sec:heightdata}
and give the additional poles to the first coordinate in each block.
Subsection~\ref{sec:r11_lines} shows why the resulting bound per
dimension for a full graph need not hold on lines.}

Choose a rational number $0<\nu\le1/2$. Use
$\lambda_i=[1,\nu]$ in the cubic model,
$v_i=v=1-\nu^2$, $r=\rho^6\in(7/8,1)$ with
$v(8-7r)<1$, and $\eta=\rho^n$. Use any fixed
$0<\delta_0<1$ in \eqref{eq:capacity} and take $n$
sufficiently large. Let $\mathcal Y=\{\pm1\}^h$ for any
permitted $h$. The initial, final and signed final
functionals will be those in \S\ref{sec:heightdata}.

\begin{thm}\label{th:ordinarycomparison}
There is a choice of the projective data of
Proposition~\ref{prop:projectivemodel}, a field of real
constants $k$, a function field $K=k(B)$ of this model,
a positive integer $e$ and matrices $B_y\in\GL_e(K)$
indexed by $y\in\mathcal Y$ with the following properties.
Use the divisors $L_y$ and the corresponding quotient heights
of Proposition~\ref{prop:divisorcost}. The blocks are
$G_y=K^e$ and we use ordinary dimension for rank.
\begin{enumerate}
\item For any distinct $y,y'$ and every $P\in\GL_e(k)$,
in the two blocks $y',y$ the graph of $B_yP B_{y'}^{-1}$
has initial height at most $H+\eta$. Equivalently the
quantity in \eqref{eq:paircost} of its inverse, with weights of
$y$ relative to $y'$, is at most $e\eta$.
\item For \emph{all} constant subspaces $X_{\rm in}$ in the sum
of the blocks, set
\[
                    X=\left(\bigoplus_y B_y\right)(X_{\rm in})_K .
\]
There is one sequence of $n-1$ valuation reductions on
the coefficient fields, each preserving relative transcendence
degree, giving the comparisons of
Proposition~\ref{prop:slotheight} for these objects with
$\Delta=D_0=E_0=\nu$ and $\kappa=\epsilon=0$.

More precisely
a reduction is used at the second comparison of each step,
and the first and third use identity maps. At each step
the unsigned lower bound and at the end the signed bounds
of Lemma~\ref{lem:twosigns} hold. In particular
\[
  \Gamma_{\rm end}(\delta X)\le\Gamma_\lambda(X),\qquad
  W_u(\delta X)\le p(X)\big(\Gamma_\lambda(X)-H\big)
\]
for every sign coordinate $u$ and positive corank, using the composite
reduction $\delta$. The family includes the partial quotients
obtained by adding whole blocks.
\item After the first reduction, the width of each object
across any single block versus all the others is at most
one. This persists at every later step. For the graphs in
part one the maximum final width, for any cut separating
the two blocks and with $P$ varying, is exactly one.
\end{enumerate}
The conclusion holds for all sufficiently large $e$ with
suitable choices of the remaining scale and matrices.
\end{thm}

The claim is about the indicated family of subspaces. No
estimate on a collection of subspaces in the constant
field that would force a positive lower bound independent
of $e$ on \emph{normalized} width is assumed.

\subsection{The two primitive directions}\label{sec:r11_axes}
\sectionopening{In this subsection, we construct orthogonal primitive classes
$Q,Q'$ and use complex conjugation to show that real quotients
have zero pairing with $Q'$ on each surface. This reduces the
height comparisons of Theorem~\ref{th:ordinarycomparison} to
the inequality proved in Subsection~\ref{sec:r11_sizes}.}

On $E$ the automorphism $\iota:(x,y)\mapsto(-x,\mathrm i y)$
fixes $O$. Let $Q'$ denote the graph of $\iota$ minus
$f+g$. Its square is $-2$ and it pairs to zero with
$f,g$ by the corresponding assertions for $Q$, applying
the automorphism in the second factor. Also $Q\cdot Q'=0$.
The two graphs meet exactly at $(0,0)$ and $O$ on the
diagonal. The multiplier of the local parameter under
$\iota$ is $\mathrm i$ at the first and $-1/\mathrm i$
at the second if one uses $y,x/y$, respectively. Thus
both intersections are transverse. Complex conjugation of
the coefficients interchanges the graphs of $\iota$ and
$-\iota$, hence takes $Q'$ to $-Q'$ in divisor class by
the identity in Lemma~\ref{lem:cubicsurface} transported
by the same automorphism.

Use the real plane with orthonormal primitive coordinates
$Q,Q'$. Its triples with $|z|+|z'|\le\min(a,b)$ are nef
on $S$, by expressing them as nonnegative combinations of
the two rulings and the graphs with primitive parts
$\pm Q,\pm Q'$. Thus Proposition~\ref{prop:projectivemodel}
applies to any fixed finite family including the comparison
powers with primitive part along either axis. Its proof
uses precisely the curve intersections, expressions in
the nef generators, and the bound on $H_i$ verified here.

All the centers can be chosen real. In fact the real points
of the smooth cubic are Zariski dense, since they are
infinite and a proper closed subset of an irreducible
algebraic curve is finite. Their products are dense by
taking one fibre at a time. At each choice of a point the
required open set meets the open part where the previous
blowups are isomorphisms, and hence contains a real point.
Choose the divisors $L_y,N_y$ and the functions $f_y$ of
\eqref{eq:sectionfunctions} over the reals. For a nonzero
section, taking its sum with its conjugate or its difference
divided by $\mathrm i$ gives a nonzero real section in at
least one case. The divisor inequality defining the section
space is preserved under conjugation.

Use a countable subfield $k_0\subset\R$ containing the
finitely many required coefficients, enlarged when necessary
by finitely many real constants before choosing algebraically
independent parameters $z_1,\ldots,z_{n-1}\in\R$. Write
\[
         k_j=k_0(z_1,\ldots,z_j),\quad K_j=k_j(B),
         \qquad k=k_{n-1},\quad K=K_{n-1}.
\]
All heights will be computed on the complex variety using
these embeddings into $\C$. The rational function fields
satisfy $K_j=K_{j-1}(z_j)$ since the product of the cubics
is geometrically integral and the blowup has the same
function field. For instance use the affine cubic equation
successively on the separate coordinates, with a basis of
the square root extension in each variable since
$x^3-x$ has simple zeros. Thus reduction at $z_j=0$ has
residue field $K_{j-1}$ and preserves transcendence degree
over the respective constants. On subspaces it is the
maximal minor reduction in \S\ref{sec:graphsurvival}.

For any real quotient the divisor $\mathcal D_A$ of
Proposition~\ref{prop:divisorcost} is invariant under
conjugation. Its pairing with $Q'_i\prod_{l\ne i}P_l$
is zero by conjugating all classes, since the degree of an
intersection is unchanged and only $Q'_i$ changes sign.
Equivalently the degrees are computed by complex algebraic
intersection and conjugating a zero-cycle preserves its
degree. Thus the primitive parts of all the fibres under consideration
lie on the $Q$-axis in this plane. Their projected triples
satisfy \eqref{eq:conetower} by the proof of
Proposition~\ref{prop:divisorcost}.

Take $J=N$ the inclusion in the $Q$-axis, and for the
other comparison take $N'$ the same inclusion and $J'$
the inclusion in the $Q'$-axis. The triples on the two
lines in the domain use $|z|\le\min(a,b)$. All these embeddings
and their adjoints preserve bounds. We have $N^*J=1$
and $N'^*J'=0$. In the table of \S\ref{sec:projectiontower}
the first comparison is an equality and the third is an
equality on the fibre of a real quotient. At the second we must bound
the height after reduction with the current coordinate
$[1,0]$ by the entering height with $[1,\nu]$. This is
the only remaining transition inequality.

\subsection{Block counts of nonzero minors}\label{sec:r11_counts}
\sectionopening{In this subsection, we express the dimensions of the projection
and intersection of $X$ with each block in terms of nonzero
maximal minors \eqref{eq:extremecounts}. The quantity
\eqref{eq:mincount} determines which minors survive the first
reduction in Subsection~\ref{sec:r11_matrix}.}

Let $X$ be a subspace of dimension $d$ in a sum of blocks,
with basis in the columns of a matrix. Let $p_I(X)$ denote
its maximal minors indexed by coordinate subsets $I$, defined up to
a common nonzero factor.
For each $I$ of size $d$ put
$a_y(I)=\#\{i\in I:i\text{ in block }y\}$. Among nonzero minors the maximum
and minimum of $a_y$ are
\begin{equation}\label{eq:extremecounts}
           d_y^+=\dim\operatorname{pr}_y X,\qquad
           d_y^-=\dim(X\cap G_y).
\end{equation}
Indeed, restrict the coordinate functionals to $X$.
Take a maximal independent family from the block and complete it
to a basis of $X^*$ for the maximum. For the minimum start with
the complementary blocks, whose restrictions span a space of
dimension $d-\dim(X\cap G_y)$. Their difference is the width for the single
block. Call a block active on $X$ when $d_y^+>0$ and
$d_y^-<e$, and put $A(X)=\#\{y:y\text{ active on }X\}$. A block can be active even if the width there is
zero. Each remaining block is contained in $X$ or has zero
projection from $X$. The active set can
only shrink under reduction since both intersections with
a block and with its complement can only increase in
dimension. An invertible change within blocks preserves it.

For a constant space $X_{\rm in}$ over $k$ and each vector $a$ of
counts, put
\[
       m(a)=\min_{a(I)=a}\operatorname{ord}_{z_{n-1}}p_I(X_{\rm in})
\]
with $+\infty$ for vanishing minors or an empty set.
Common shifts of all the orders are immaterial.
We shall use the quantity
\begin{equation}\label{eq:mincount}
                        m(a)+\sum_y\binom{a_y}{2}.
\end{equation}

\subsection{A matrix for simultaneous reduction}\label{sec:r11_matrix}
\sectionopening{In this subsection, we construct $B_y^0$ so that the nonzero
maximal minors after the first reduction are indexed by initial
segments in each block. We deduce \eqref{eq:residueflags} and
the degree bound \eqref{eq:controlledminors}, used in
Subsections~\ref{sec:r11_excess} and~\ref{sec:r11_poles}.}

Write $\tau$ for the $x$-coordinate of the first cubic in
surface zero and $T$ for that of the first cubic in the last
surface. They are algebraically independent. Let
$D_\tau,D_T$ be their respective pole divisors on the
blown-up product. Their classes are $2f_0,2f_{n-1}$ by
pullback from the two cubics. In particular every unsigned
functional used in the comparisons, of the form
$\gamma=C(\alpha,s)/G$ with first triple $\lambda_0$, has
\begin{equation}\label{eq:fixedtau}
                           \gamma[D_\tau]=2/(vG).
\end{equation}

Choose $e\ge2$. Within a block number the coordinates
$1,\ldots,e$. Assign different positive powers of two
$b_{yi}$ to \emph{all} the pairs $(y,i)$, and write
$B_*=\sum_{y,i} b_{yi}$. Set
\[
\begin{gathered}
 V_{ij}=j^{i-1},\qquad R=I+E_{e1},\qquad
 Z=\diag(1,z_{n-1},\ldots,z_{n-1}^{e-1}),\\
           B_y^0=f_y R Z V\,\diag_i(T^{b_{yi}}).
\end{gathered}
\]
Here $E_{e1}$ is the matrix unit. For each $a$, the first $a$ coordinates of any
$a$ columns of $V$ form a nonsingular matrix by the Vandermonde
formula. All $B_y^0$ are invertible. We will add one more
factor later. For the moment put
\[
        X^0_{n-1}=\left(\bigoplus_y B_y^0\right)(X_{\rm in})_K
\]
and let $X^0_{j-1}$ denote reduction of $X^0_j$ at $z_j=0$.

For the first reduction temporarily omit $R$ on the left.
Before multiplication by $Z$, the minor on the first $a_y$
coordinates in each block is
\[
     \prod_y f_y^{a_y}
       \sum_{a(I)=a} c_I T^{\sum_{(y,i)\in I}b_{yi}}\ p_I(X_{\rm in})
\]
with all $c_I\in k_0^\times$ by the determinant expansion.
Its order is exactly $m(a)$ since the subset sums are
distinct and $T$ remains transcendental over the residue
constants. All minors of the same counts have order at
least $m(a)$. The diagonal $Z$ adds its least possible
order $\sum_y\binom{a_y}{2}$ just on the indicated initial
segments. Thus the nonzero minors of the reduced space
correspond exactly to the minimizing counts in
\eqref{eq:mincount}, each with these initial segments.
Indeed dividing the maximal minors of a basis matrix by
one of least order and reducing computes the minors of the
reduced space by normalization at those coordinates. Restoring
$R$ just applies this constant matrix after reduction.

At every subsequent reduction, in the coordinates before
$R$ the set of nonzero minors can only shrink by the same
normalization rule. In particular, for $0\le j\le n-2$
we have
\begin{equation}\label{eq:residueflags}
 \begin{aligned}
      d_y^+-d_y^-&\le1,\\
      \operatorname{pr}_y X^0_j&=R\langle e_1,\ldots,e_{d_y^+}\rangle,
       & X^0_j\cap G_y&=R\langle e_1,\ldots,e_{d_y^-}\rangle .
 \end{aligned}
\end{equation}
To prove the first assertion, take two nonzero minors
before $R$, with index sets $I,J$ such that $I$ has at
least two more indices in one block $y$ than $J$.
Choose $i\in I\setminus J$ in this block other than the
last index of its initial segment in $I$. The functionals indexed by $I\setminus\{i\}$ span a
hyperplane in the dual space. Since the functionals indexed by $J$
span the entire dual, some index in $J\setminus I$ can replace $i$
and give a nonzero minor. It belongs to another block because
both sets are initial segments in block $y$. This leaves a gap
in that block, a contradiction.

Before applying $R$, every coordinate functional beyond $d_y^+$
vanishes on the space, since it occurs in no basis of the dual.
Every index up to $d_y^-$ occurs in every such basis. Omitting
that coordinate lowers the rank, so the corresponding coordinate
vector lies in the space. Comparing dimensions proves the other
two assertions.

There is also a common degree bound. At every step the
maximal minors can be represented, up to a common scalar,
as
\begin{equation}\label{eq:controlledminors}
             p_I(X_j^0)=\left(\prod_y f_y^{a_y(I)}\right)P_I(T),
         \qquad P_I\in k_j[T],\quad \deg P_I\le B_* .
\end{equation}
This holds at entry by the determinant expansion. In each
reduction choose a common power of $z_j$ to make the
least coefficient order zero and reduce the polynomials.
The functions $f_y$ belong to $K_0^\times$, and
transcendence of $T$ over the residue constants prevents
a nonzero reduced polynomial from vanishing. This proves
the assertion by induction.

\subsection{The height before adding the extra poles}\label{sec:r11_excess}
\sectionopening{In this subsection, we express the excess of the quotient height
over $H$, multiplied by the corank, in terms of the maximal
minors of the kernel \eqref{eq:kernelprice}. We then prove
\eqref{eq:beforepoles}, used in Subsection~\ref{sec:r11_sizes}.}

Use any of the finitely many unsigned functionals $\gamma$
in the comparisons, including the initial and final ones.
All satisfy $\gamma[L_y]=H$ and give a common
$\gamma[N_y]$ independent of $y$, since
$N_y-L_y$ is independent of $y$. For a kernel $X$ of
dimension $d$ and corank $b$ set
\[
       \mathcal E_\gamma(X)=b(\ell_\gamma(X)-H)
\]
with value zero at corank zero. In terms of its maximal
minors we have
\begin{equation}\label{eq:kernelprice}
  \mathcal E_\gamma(X)=dH+
    \gamma\left[\max_{I:p_I\ne0}
       \left(-\operatorname{div}(p_I)-\sum_y a_y(I)L_y\right)\right].
\end{equation}
Indeed the minors of a quotient matrix are, up to signs
and one common scalar, the complementary minors of a basis
matrix of the kernel. This follows by choosing an identity
minor in the latter, when the two matrices take the forms
$\binom I A$ and $(-A,I)$. The contribution of all the
columns together is $(b+d)H$. Now use
Proposition~\ref{prop:divisorcost}. A single nonzero minor
gives the lower bound $\mathcal E_\gamma(X)\ge0$ since
principal divisors pair to zero.

For $X=X_j^0$ put $J=d-\sum_y d_y^-$. Then
\begin{equation}\label{eq:beforepoles}
       0\le\mathcal E_\gamma(X_j^0)\le
                     J\gamma[N_y]+B_*\gamma[D_T].
\end{equation}
Indeed set $F_y=-\operatorname{div}(f_y)-L_y$.
By \eqref{eq:sectionfunctions} we have
$F_y\le N_y-L_y$, with common right hand side. By
\eqref{eq:controlledminors}, the divisor inside the
functional in \eqref{eq:kernelprice} is at most
\[
         \sum_y d_y^- F_y + J(N_y-L_y) + B_*D_T,
\]
since every count vector contributes the same total $J$
beyond its lower bounds. Use $\gamma[F_y]=-H$.
For $j\le n-2$, \eqref{eq:residueflags} gives
$J\le A(X_j^0)$. At any step, if there are no active
blocks, the space is a sum of whole blocks and its excess
is exactly zero.

\subsection{Poles in the first coordinate of each block}\label{sec:r11_poles}
\sectionopening{In this subsection, we multiply the first coordinate in each block
by $u_{y,j}$ and compute the resulting change in the quotient
height. Formula \eqref{eq:extraprice} gives the comparison at
successive reductions in Subsection~\ref{sec:r11_sizes}.}

Choose distinct $a_{y,l}\in k_0$, $1\le l<n$, so that
no component of any fibre of $\tau$ at these values lies
in the support of any $L_y$ or $\operatorname{div}(f_y)$.
Avoid also branch values of $x$ and the values at the
first coordinates of all centers. There are only finitely
many exclusions. For a positive integer $L$ put
\[
  u_{y,j}=\prod_{l=1}^j\left(1+\frac{z_l}{(\tau-a_{y,l})^L}\right),
  \qquad D_{y,j}=\diag(u_{y,j},1,\ldots,1),\qquad
  X_j=\left(\bigoplus_y D_{y,j}\right)X_j^0.
\]
Use empty product one. Thus $B_y=D_{y,n-1}B_y^0$ at entry.
The matrices $D_{y,j}$ and their inverses are integral
for reduction at $z_j=0$ with reduction $D_{y,j-1}$ and
its inverse, respectively. Hence reduction really takes
$X_j$ to $X_{j-1}$. These transformations preserve all
the individual block counts.

We claim the exact identity
\begin{equation}\label{eq:extraprice}
       \mathcal E_\gamma(X_j)
       =\mathcal E_\gamma(X_j^0)+j\, A(X_j^0)\,L\gamma[D_\tau].
\end{equation}
Here and throughout, a zero or a pole of a function in
a geometric divisor refers to its order on the complex
variety, separately from the valuation of the parameters
$z_l$.

All zeros and poles of the individual factors above
are on mutually disjoint fibres of $\tau$. Indeed poles
occur at the distinct $a_{y,l}$. The zeros are over the
solutions of $(\tau-a_{y,l})^L=-z_l$, transcendental over
$k_0$. Two different $l$ cannot share such a solution by
algebraic independence. For the same $l$ and distinct
centers a common solution would be algebraic by subtracting
the two monic polynomials. None of these fibres contain
a center of the blowups. Every component over these values
still has $T$ transcendental over $\C$. Thus at their
generic points every nonzero $P_I(T)$ in
\eqref{eq:controlledminors} is a unit. The $f_y$ are units
as well and the $L_y$ have coefficient zero. For a zero
fibre this uses the fact that the fixed finite excluded
set of $\tau$-values is algebraic over $k_0$, which can
also be ensured by including all its real and imaginary
parts in $k_0$ at the start.

For each active block $y$, some nonzero minor of $X_j^0$
uses its first coordinate and another omits it.
The conditions are respectively that the first coordinate
functional be nonzero on the projection and that the first
coordinate vector of this block not belong to the space.
For $j\le n-2$ these follow from \eqref{eq:residueflags},
since $R e_1=e_1+e_e$ and $R^{-1}e_1=e_1-e_e$. At entry
the first coordinate of $B_y^0/f_y$ is the functional
$(T^{b_{yi}})_i$, which
annihilates no nonzero constant column. Also
\[
          f_y(B_y^0)^{-1}e_1
         =\diag_i(T^{-b_{yi}})V^{-1}
                           (e_1-z_{n-1}^{1-e}e_e).
\]
Every coordinate of $V^{-1}e_e$ is nonzero by the nonzero
minors on the first $e-1$ coordinates of $V$. Thus all coefficients
of the different powers of $T$ on the right are nonzero
and no nonzero constant linear functional annihilates it. Since
$X_{\rm in}\cap G_y$ is proper for an active block, this
excludes the coordinate vector at entry.

Consequently at a pole the maximum in \eqref{eq:kernelprice}
increases by the pole order, and at a zero it is unchanged
because the first coordinate can be omitted. For a block with zero
projection the factor never occurs. For a full block it
always occurs and contributes a principal divisor. The
pole divisor of each individual factor has class $LD_\tau$
since the fibres are linearly equivalent. This proves
\eqref{eq:extraprice}.

\subsection{Choice of the dimension and pole order}\label{sec:r11_sizes}
\sectionopening{In this subsection, we complete the proof of
Theorem~\ref{th:ordinarycomparison}. We choose the block dimension
$e$, a common scaling and the pole order $L$ so that
\eqref{eq:beforepoles} and \eqref{eq:extraprice} imply all
the required height comparisons.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:ordinarycomparison}]
First construct the divisors $L_y,N_y$, fixing the normalized
parameters including $g=G/M$. Put
\[
      B_0=\max_\gamma\gamma[N_y],\qquad
      b_0=Mn r^n/G>0 ,
\]
taking the maximum over the unsigned functionals. All
$\gamma[N_y]$ are nonnegative by
\eqref{eq:sectionfunctions}. The initial value is at most
$\eta-b_0$ by \eqref{eq:nullcost}. These numbers are
unchanged under any further common scaling of $M,k_b,t_{yb},G$.
Choose $e\ge2$ so large that
\[
                  e b_0\ge 1+2(n-1)(B_0+2).
\]
Fix the powers $b_{yi}$ for this $e$. Choose a sufficiently
large common positive integral scaling so that
$B_*\gamma[D_T]\le1$ for all these functionals,
and $2/(vG)\le1$. This is possible since $D_T$ has fixed
class. We may raise the $f_y$ to the same integer power
to keep \eqref{eq:sectionfunctions}. Take $L$ by rounding
$(B_0+1)vG/2$ up to an integer, so that
\[
            B_0+1\le P_*:=L\gamma[D_\tau]\le B_0+2
\]
simultaneously by \eqref{eq:fixedtau}.

At entry for a graph on two distinct blocks, take the
constant graph of $P$ in those blocks. There are two
active blocks, the dimension is $e$ and $J=e$. Equations
\eqref{eq:beforepoles} and \eqref{eq:extraprice} give
the initial excess at most
\[
                    e(\eta-b_0)+1+2(n-1)P_*\le e\eta .
\]
This computes the two-block excess even if there are
additional empty blocks, since the excess in
\eqref{eq:kernelprice} is unaffected by them.

For a general constant subspace, put $A_j=A(X_j^0)$.
At any step $j>0$ and for any two of the unsigned
functionals $\gamma,\gamma'$ under consideration, we have
\[
 \mathcal E_{\gamma'}(X_{j-1})
    \le A_{j-1}\big(B_0+1+(j-1)P_*\big)
    \le A_j jP_*\le \mathcal E_\gamma(X_j).
\]
Indeed $A_{j-1}\le A_j$, and when $A_{j-1}=0$ the left
side is zero. This proves the required transition by
taking the two functionals specified above, since the
corank is preserved. The comparison at the threshold $[s,\nu]$
uses the same lower bound zero on excess, because the
zeroth coordinate is unchanged. Proposition~\ref{prop:divisorcost}
supplies both the signed quotient inequalities and their
averaging. Thus Proposition~\ref{prop:slotheight} and
Lemma~\ref{lem:twosigns} give the claimed bounds. Adding
whole blocks commutes with the initial block matrices and
leaves us in the family. Their sum with a reduced space
also satisfies the signed quotient inequalities directly.

Finally \eqref{eq:residueflags} gives the width bound.
For a full two-block graph at entry take $P=I$ for odd $e$
and $P=z_{n-1}I$ for even $e$. The count $a$ in the second
block has minimum order zero in the first case and $a$ in
the second, since one can choose one of the two indices corresponding to
each coordinate in the two scalar blocks. Thus
\eqref{eq:mincount} has two consecutive minimizing counts
in each case. Both survive the first reduction and their
minors before the factors $D_{y,j}$ are over $K_0$, so
neither disappears under the remaining reductions. The
width is exactly one.
\end{proof}

\subsection{A lower bound for transformed constant lines}\label{sec:r11_lines}
\sectionopening{In this subsection, we apply the scalar argument of
Subsection~\ref{sec:r11_scalar} to transformed constant lines.
Lemma~\ref{lem:r11_lines} gives a lower bound that prevents
extension of the full graph estimate in Theorem~\ref{th:ordinarycomparison}
to the individual columns with a common small pole divisor.}

Consider invertible matrices on the two blocks indexed by
$y,y'$ with opposite signs in some coordinate. Assume the comparison is simultaneous
on all transformed constant lines, the specialization is
a valuation reduction with the same value group on the
constants as on the function field, and
\eqref{eq:narrowonetest} holds. In particular one can take
the successive reductions in Theorem~\ref{th:ordinarycomparison}.
Their composite has the lexicographically ordered values
of the successive orders and each such value is attained
by a monomial in the $z_j$.

\begin{lem}\label{lem:r11_lines}
Under these assumptions take nonzero constant columns $v,w$
in the two blocks.
Then for
\[
               X=\langle (B_y v,B_{y'}w)\rangle
\]
one must have
\begin{equation}\label{eq:smallcolumns}
                   \mathcal E_{\gamma_{\rm initial}}(X)
                                      \ge\theta^{1-n}.
\end{equation}
\end{lem}
\begin{proof}
Scale each column separately by a constant making
its smallest coordinate order zero. The same space need
not result, but its height is unchanged by the constant
changes within blocks. The resulting line reduces to a
line with nonzero projections on both sides, giving width
one. Thus \eqref{eq:narrowonetest} gives
$1\le\theta^{n-1}\mathcal E_{\gamma_{\rm initial}}(X)$,
which is \eqref{eq:smallcolumns}.
\end{proof}

In particular suppose all entries of every $B_y$ were
sections of $N_y+J'$ for the same extra divisor $J'$,
meaning $\operatorname{div}(b)+N_y+J'\ge0$ for every
nonzero entry $b$. By addition this holds for the nonzero
components of every column $B_yv$ with constant $v$.
Since $N_y-L_y$ is common, \eqref{eq:kernelprice} for
the displayed line would imply
\[
             \mathcal E_{\gamma_{\rm initial}}(X)
                         \le\gamma_{\rm initial}[N_y+J'] .
\]
Thus a common bound $\gamma_{\rm initial}[N_y+J']\le\eta$
is impossible for $\theta^{n-1}\eta<1$. The additional term in
\eqref{eq:extraprice} is proportional to the number of
active blocks even for lines. Part one of
Theorem~\ref{th:ordinarycomparison} is a bound per dimension
for the full pair. The difference matters for any application
requiring that arbitrary small parts of a matrix separately
obey the same bound per dimension.

The comparison here is for the displayed objects and
valuations. We have not constructed a map of the blowups
interchanging the two primitive directions, or an
identification of their ranks with arithmetic limits.
Constant changes of basis in the domain are absorbed in
$X_{\rm in}$. The proof of \eqref{eq:extraprice} after
the first reduction uses the specified bases in the target, so
the assertion does not include arbitrary further changes of basis
in the target by matrices singular under specialization.

\section{A restriction on using ordinary characteristic-zero ranks}
\label{sec:signrank}
\sectionopening{In this section, we compare the minimum distance from a split subspace with the mean displacement under signs (Theorem~\ref{th:signsplit}). This yields an obstruction in characteristic zero (Proposition~\ref{prop:twomatrices}). We study its failure over odd finite fields and its persistence for lifts in Theorems~\ref{th:oddtests}, \ref{th:liftbound} and~\ref{th:integertransfer}.}

To exploit a height estimate such as \eqref{eq:narrowonetest}
one would like a subspace which stays wide across some cut
after specialization and moves little under certain invertible
maps. We give an obstruction to realizing two such requirements
by ordinary vector spaces. It is uniform in the dimensions of
the spaces and in the multiplicities of their coordinates.
The use of permutation tables and auxiliary spaces of small
dimension in this argument is due to \emph{constantterm}.

\subsection{Signs on blocks}
\label{sec:r11_blocks}
\sectionopening{In this subsection, we prove Theorem~\ref{th:signsplit} by a filtration and a change of metric on each quotient. Corollary~\ref{cor:splitcollision} applies the estimate to partitions into fibres of a random map.}

The projection argument below is related to balancing a
configuration of complex subspaces. Hu
\cite[Def.~3.4 and Thm.~3.5, p.~13]{HuBalance} relates
polystability of a weighted configuration to a scalar sum
of orthogonal projections after changing the metric.
Here we need approximate balance of the separate diagonal
blocks of a single projection. We prove it directly.

Let $V=\bigoplus_{a\in I}V_a$ be finite-dimensional. A
\emph{split} subspace here is a direct sum of subspaces of
the individual blocks. Write
\[
 d(X,Y)=r(X)+r(Y)-2r(X\cap Y),\qquad
 D_*(X)=\min_{B\ {\rm split}}d(X,B).
\]
Again $r$ is any fixed positive multiple of dimension.
The triangle inequality follows by intersecting $X\cap Y$
and $Y\cap Z$ inside $Y$. If $\varepsilon_a=\pm1$, denote by
$S_\varepsilon$ the map multiplying block $a$ by
$\varepsilon_a$, that is, $S_\varepsilon=\bigoplus_{a\in I}\varepsilon_a\,\mathrm{id}_{V_a}$. In characteristic different from two,
\begin{equation}\label{eq:signdist}
              d(X,S_\varepsilon X)=2W_\varepsilon(X)
                 \le 2D_*(X).
\end{equation}
Indeed $X\cap S_\varepsilon X$ consists exactly of sums of
vectors in $X$ supported on the separate signs, by adding
and subtracting. The bound follows by comparison with a split
space.

\begin{thm}\label{th:signsplit}
Over any field of characteristic zero, let the signs have
any joint law with
$\Pr(\varepsilon_a\ne\varepsilon_b)\ge\delta$ for $a\ne b$.
Then
\begin{equation}\label{eq:rankobstruct}
           \mathbb E d(X,S_\varepsilon X)\ge 2\delta D_*(X).
\end{equation}
The coefficient $2$ is best possible. For two blocks take
$X$ the graph of an isomorphism and let the signs differ
with probability exactly $\delta$. Equality follows from
\eqref{eq:signdist} and the split space $0$.
\end{thm}

\begin{proof}
It suffices to consider ordinary dimensions. We first justify
passage to $\C$, since $D_*$ involves an optimization.
Under any field extension $L/k$, $D_*$ is unchanged. To see
the nontrivial inequality, take a split $B$ over $L$, of
dimension $b$, meeting $X_L$ in dimension $m$. Let $E\subset L$
be a finite-dimensional $k$-space containing $1$ and all
coordinates of a basis of $B\cap X_L$ in fixed block bases.
Let $E_j$ be the span of $j$-fold products from $E$ and
$d_j=\dim_k E_j$. Then $d_j$ is increasing in the weak
sense and at most polynomial in $j$, by counting monomials.
Thus $d_j/d_{j+1}\to1$ along some unbounded subsequence.

In $V\otimes E_{j+1}$ the $k$-space
$C=B\cap(V\otimes E_{j+1})$ is split in the original block
index. It has dimension at most $bd_{j+1}$ by projection to
$b$ coordinates injective on $B$, and meets $X\otimes E_{j+1}$
in dimension at least $md_j$ by the indicated basis.
Filter $E_{j+1}$ one basis vector at a time. The corresponding
successive images of $C$ are split subspaces of $V$, and
the images of its intersection with $X\otimes E_{j+1}$
lie in their intersections with $X$. Thus
\[
       d_{j+1}D_*(X)\le d(X\otimes E_{j+1},C)
                  \le d_{j+1}(\dim X+b)-2md_j .
\]
Divide and take the subsequence. The other inequality is
immediate by extending a minimizing space.

The coordinates of a basis of $X$ in block bases generate
a finitely generated field over $\Q$. Embed this field in
$\C$ by choosing algebraically independent complex numbers
for a transcendence basis and adjoining successive algebraic
roots. The choices exist since finitely generated fields and
their algebraic closures are countable, and $\C$ is algebraically
closed. The preceding argument and invariance of ranks of
finite matrices reduce the proof to $\C$.

Choose among nonzero split $B$ a maximizer of
$\dim(X\cap B)/\dim B$, taking one of largest dimension.
Repeat with the image of $X$ in $V/B$ and continue until the
whole space is exhausted. If $V=0$ the assertion is immediate.
Each next slope is strictly smaller. Indeed lifting a candidate
in the quotient adds its dimension and its intersection
dimension to the preceding two quantities, so an equal or
higher slope would contradict the choice. In the resulting
graded blocks $U_j$ of dimensions $n_j$ the induced spaces
$Y_j$ satisfy
\begin{equation}\label{eq:splitbalance}
   \dim(Y_j\cap C)\le\lambda_j\dim C\quad(C\text{ split in }U_j),
               \qquad \lambda_j=\dim Y_j/n_j .
\end{equation}
Here splitting is by the original index $a$. The filtration
is preserved by every sign matrix. The graded intersections
of $X$ and $S_\varepsilon X$ inject into the intersections
on the graded spaces, so their original distance is at least
the sum of the graded distances. Stopping the filtration
after the slopes at least $1/2$ gives a split space of
distance $\sum_j n_j\min(\lambda_j,1-\lambda_j)$ from $X$.
It remains to show that a piece $(U,Y,n,\lambda)$ satisfying
\eqref{eq:splitbalance} contributes at least
$4\delta n\lambda(1-\lambda)$ to the expected distance.

Choose orthonormal coordinates respecting the decomposition
of $U$, and a basis matrix $M$ for $Y$ in columns. We may
assume $0<\lambda<1$. We claim that by an invertible block
diagonal change $g$ the diagonal blocks of the orthogonal
projection $P$ onto $gY$ can be made arbitrarily close to
$\lambda I$. Consider
\[
 F(g)=\log\det(M^*g^*gM)-\lambda\log\det(g^*g).
\]
This is bounded below. Indeed write $g=\Omega\Sigma\Theta^*$ with
$\Omega,\Theta$ unitary and block diagonal and
$\Sigma=\diag(s_1,\ldots,s_n)$, ordering the coordinates so that
$s_1\ge\cdots\ge s_n>0$. Then $\det(g^*g)=\prod_i s_i^2$ and
$\det(M^*g^*gM)$ is the Gram determinant of $\Sigma\Theta^*M$.
The block diagonal unitary $\Theta^*$ preserves split subspaces,
so $\Theta^*Y$ also satisfies \eqref{eq:splitbalance}.
For any choice of the right unitary factor $\Theta$, the projection
of the transformed space $\Theta^*Y$ onto the first $l$ coordinates has
rank at least $\lambda l$ by \eqref{eq:splitbalance} applied
to the complementary coordinates. Keep each coordinate
functional in turn if it increases the rank on this space.
We obtain a nonzero maximal minor with index set $J$ satisfying
$|J\cap[1,l]|\ge\lambda l$ for every $l$. The maximum absolute
value among minors satisfying these counts is a positive
continuous function of the unitary factors. It has a uniform
positive lower bound by compactness, since there are only
finitely many orders of the coordinates. For every such $J$,
\[
   \sum_{i\in J}\log s_i-\lambda\sum_i\log s_i
    =\sum_{l<n}(|J\cap[1,l]|-\lambda l)\log(s_l/s_{l+1})\ge0 .
\]
Expanding the Gram determinant into squares of minors gives
the asserted bound.

Write $H$ for the block diagonal part of $P$ minus
$\lambda I$ and set $g_t=\exp(-tH)g$, $B_t=g_tM$.
Differentiating $P_t=B_t(B_t^*B_t)^{-1}B_t^*$ gives
$P_t'=-(1-P_t)HP_t-P_tH(1-P_t)$. Hence with the Frobenius
norm $\|\cdot\|_F$,
\[
 \begin{aligned}
 (F(g_t))'&=-2\tr(H(P_t-\lambda I)),\\
 (F(g_t))'|_{t=0}&=-2\|H\|_F^2,\qquad
 (F(g_t))''=4\|(1-P_t)HP_t\|_F^2\le4\|H\|_F^2 .
 \end{aligned}
\]
Taking $t=1/2$ decreases $F$ by at least $\|H\|_F^2/2$.
The lower bound proves the claim.

The map $g$ commutes with $S_\varepsilon$. For two orthogonal
projections $P,Q$, $\tr(PQ)$ is the sum of squared lengths
of projections onto the first space of an orthonormal basis
of the second, so it is at least the intersection dimension.
Thus
\[
 \mathbb E d(Y,S_\varepsilon Y)\ge
 \mathbb E\|P-S_\varepsilon P S_\varepsilon\|_F^2
       \ge4\delta\sum_{a\ne b}\|P_{ab}\|_F^2 .
\]
The sum tends to $n\lambda-n\lambda^2$ along the changes just
constructed, as $\|P\|_F^2=\tr P=n\lambda$. Summing proves
\eqref{eq:rankobstruct} since
$2\lambda(1-\lambda)\ge\min(\lambda,1-\lambda)$.
\end{proof}

\begin{cor}\label{cor:splitcollision}
Let $f$ be a random map of $I$ with
$\Pr(f(a)=f(b))\le p$ for every distinct pair. If $B_f$
splits according to the fibres of $f$, then
\[
           \mathbb E d(X,B_f)\ge\tfrac12(1-p)D_*(X).
\]
\end{cor}
\begin{proof}
Independently assign a uniform sign to each fibre, after
choosing $f$ and $B_f$. The resulting signs separate pairs
with probability at least $(1-p)/2$ and preserve $B_f$. Apply
Theorem~\ref{th:signsplit} and the triangle inequality.
\end{proof}

\subsection{An obstruction with only two matrices}
\label{sec:r11_two}
\sectionopening{In this subsection, we bound the displacement under interchange of two factors by the displacements under a diagonal sign matrix and the Walsh matrix (Proposition~\ref{prop:twomatrices}).}

Let $G=\mathbb F_2^n$ with $n\ge1$ and let $V$ be the direct
sum of copies of a nonzero space $A$ indexed by $G$. Normalize
$r(V)=1$. For an auxiliary finite nonempty set $J$ and an
invertible scalar matrix $M$ acting on the $J\times G$ indices
define
\[
       m_X(M)=\tfrac12d(X^{\oplus J}, M X^{\oplus J})
\]
where on the enlarged space ranks are again normalized to
one. This equals the normalized dimension of the image of
$MX^{\oplus J}$ modulo $X^{\oplus J}$. It is unchanged by
auxiliary repetition and inversion, and is subadditive on
products by the triangle inequality. Write $\mathcal S$ for
interchange of the two indices with $J=G$, and let
$\mathcal H=((-1)^{x\cdot y})_{x,y\in G}$ act on the
original index. The dot product here is over $\mathbb F_2$.

\begin{prop}\label{prop:twomatrices}
For each $n$ there is a diagonal sign matrix $\mathcal D$
with auxiliary index set $J=\mathbb F_2^k$,
$k=\lceil\log_2(16n)\rceil$, such that over every characteristic-zero field
and for every $A,X$ one has
\[
            m_X(\mathcal S)\le
                 12m_X(\mathcal D)+2m_X(\mathcal H).
\]
\end{prop}
\begin{proof}
Choose $M=2^k$ linear forms on $G$ such that every nonzero
element receives value one at least $M/4$ times. Indeed for
independent random forms and a fixed nonzero element, the
number $Z$ of ones satisfies $\mathbb E 2^{-Z}=(3/4)^M$.
Thus $\Pr(Z<M/4)\le2^{M/4}(3/4)^M<2^{-M/8}$. Sum over
the nonzero elements. Use their sign matrices in a block
sum $\mathcal D$. For a uniform auxiliary index every pair
is separated with probability at least $1/4$. Hence
$D_*(X)\le4m_X(\mathcal D)$ by Theorem~\ref{th:signsplit}.

On indices $(x,y)$, with $x$ auxiliary, the diagonal
$(-1)^{x\cdot y}$ has displacement at most $D_*(X)$ by
\eqref{eq:signdist} averaged over $x$. Conjugation by the
Walsh matrix in $x$ gives the shear $(x,y)\mapsto(x+y,y)$.
Indeed multiplication by the sign adds $y$ to the character
index, and $\mathcal H^2=2^n I$ by cancellation of nontrivial
characters. This conjugation preserves displacement since the auxiliary Walsh matrix preserves $X^{\oplus G}$. The
other shear $(x,y)\mapsto(x,y+x)$ obtained by conjugation
in $y$ has displacement at most $D_*(X)+2m_X(\mathcal H)$. The product
of the first, second and first shears interchanges $x,y$.
This proves the assertion.
\end{proof}

In particular one cannot fix $c>0$ and for every $\epsilon>0$
find arbitrarily large $n$ for which every two invertible
matrices $M_1,M_2$ with respective auxiliary dimensions $2^{k_1},2^{k_2}$ admit a
space satisfying
\[
 m_X(\mathcal S)\ge c,\qquad
       c\,m_X(M_j)\le\epsilon+(k_j/n)^c\quad(j=1,2).
\]
Taking the two matrices above would give
$c^2\le14\epsilon+12(k/n)^c$. The obstruction persists for
limits of these three displacements for fixed $n$, even
when the dimensions of $A$ are unbounded. Thus an approximation
by finite characteristic-zero ranks would already fail on
these three matrices if the displayed estimates held.

\subsection{Separation of permutations by random maps}
\label{sec:r11_permutations}
\sectionopening{In this subsection, we estimate collision probabilities for two maps on permutations. Corollary~\ref{cor:idealtable} gives a direct lower bound for displacement under a table of signs.}

Let $I$ now index distinct permutations $\pi_a$ of $[R]$,
and choose a random subset $S\subset[R]$ by independent
selection with probability $p>0$. The first map records
$\pi_a(i)$ for every $i\in S$. For a second map, use
two disjoint copies of $[R]$. Let $\widehat\pi_{a,S}$ interchange
$i$ on the left with $\pi_a(i)$ on the right for $i\in S$
and fix the remaining indices. Choose a uniform coloring
$k$ of the $2R$ indices in $m\ge2$ colors and record
$k\circ\widehat\pi_{a,S}^{-1}$.

If $\#\{i\in[R]:\pi_a(i)\ne\pi_b(i)\}\ge t$,
the collision probabilities of $\pi_a,\pi_b$ under the first and the
second map are at most
\[
                  (1-p)^t,\qquad (1-p+p/m)^t
\]
respectively. The first bound is immediate. For the second,
if $s$ differing positions were selected then the two
involutions disagree on at least $s$ left indices and at
least $s$ right indices. For the right indices use the
distinct images of the $s$ left ones under the first
permutation. Their relative permutation moves at least $2s$
indices, hence has at most $2R-s$ cycles including fixed
points. A collision requires the coloring to be constant
on each cycle and has conditional probability at most
$m^{-s}$. Averaging gives the second bound.

In characteristic zero suppose $r(V)=1$ and some binary cut has width $w>0$ at $X$.
By Corollary~\ref{cor:splitcollision}, the mean distance from $X$
to any space split along the fibres of the second map is at
least $pw/4$, even for $t=1$. Indeed $D_*(X)\ge w$ by
\eqref{eq:signdist}, and $1-(1-p+p/m)^t\ge p/2$.
Thus the stronger
request for mean error $(pw/(64\sqrt{2\pi}))^3$ is impossible
in this setting. The first map already
requires mean error at least $(1-(1-p)^t)w/2$.

There is also a direct obstruction which dispenses with
these two approximations. For each index $i$ introduce an
auxiliary coordinate $k_i$ in $[m]$ and take all copies of
$X$ with equal weights. For a table of signs $s_{j,l}$ with
$j\in[R]$, $l\in[m]$, act on copy $k$ in block $a$ by
\[
                    \prod_i s_{\pi_a(i),k_i}.
\]
Denote this invertible matrix by $T_s$. These are products
of local operations, one for each $i$, using only its auxiliary
coordinate and its image column.

\begin{cor}\label{cor:idealtable}
In characteristic zero some such table satisfies
\[
       d(X^{\oplus m^R},T_s X^{\oplus m^R})
                             \ge (1-1/m)D_*(X)
\]
with both ambient ranks normalized to one.
\end{cor}
\begin{proof}
Choose all signs independently and uniformly. For different
permutations the two products are different monomials unless
$k_{\pi_a^{-1}(j)}=k_{\pi_b^{-1}(j)}$ for every $j$. For
uniform $k$ this exceptional event has probability at most
$1/m$, by considering just one column with distinct preimages.
Different monomials disagree in sign with probability $1/2$.
Apply Theorem~\ref{th:signsplit} with this joint law of $k,s$
and then average over the copies.
\end{proof}

In particular suppose $L\ge2$, $m\ge L^4$, $\eta>0$, and
every $Y$ with $d(X,Y)\le\eta$ has some positive width across
a cut of the permutations. Then $D_*(X)>\eta$, and the
distance in Corollary~\ref{cor:idealtable} cannot be at most
$\eta/(2\log L)$ for every table, since
$2(\log2)(15/16)>1$. The last inequality follows already
from $\log 2=\int_1^2 dx/x>2/3$ by the tangent at $3/2$.
Here we use the exact transformations in the definition of $T_s$.

\subsection{A counterexample in characteristic three}
\label{sec:r11_three}
\sectionopening{In this subsection, we show that Corollary~\ref{cor:splitcollision} fails over $\mathbb F_3$. The fibres are those of linear forms and the subspaces are polynomial evaluation spaces.}

Index coordinates
by $x\in\mathbb F_3^n$ with representatives $0,1,2$ and let
$X$ consist of evaluations of polynomials of degree at most
$n-1$, with separate degrees at most two. Let $A$ be the
set of indices of weight $\sum x_i\le n-1$ as ordinary
integers. Evaluation on $A$ is an isomorphism, since
$\prod_i\binom{x_i}{a_i}$ for $a\in A$ gives a triangular
matrix with diagonal one when ordered by weight. Reflection
$x_i\mapsto 2-x_i$ preserves $X$ and sends $A$ into its
complement, so no nonzero vector of $X$ can be supported on
either side alone. The width at this cut is therefore
$|A|/3^n\to1/2$ for normalized ranks.

For any nonzero linear form use it as first coordinate.
Linear substitutions preserve the degree bound, since powers
are reduced by $x^3=x$. Retain the subspace of all functions
of the first coordinate times polynomials of degree at most
$n-3$ in the remaining coordinates, taking the span. It lies
in $X$, splits by the form, and its normalized codimension
in $X$ is bounded by the probability that $n-1$ independent
uniform digits have sum $n-2$ or $n-1$. Each such point
probability is $O(n^{-1/2})$. Indeed the probability at any
integer for $b$ digits is at most
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}
               \left|\frac{1+2\cos t}{3}\right|^b\,dt
       \ll (b+1)^{-1/2}
\]
by extracting the coefficient, using a Gaussian bound near
zero and strict decay on its complement. This estimate
also proves the preceding limit for $|A|$ by symmetry.
A uniform linear form, including zero, has collision
probability $1/3$ on any distinct pair. For zero take $X$
itself. The mean distance to the spaces just constructed tends to
zero. Yet $D_*(X)$ is at least the width at the cut $A$ by
\eqref{eq:signdist}, so the claimed lower bound in
Corollary~\ref{cor:splitcollision} would have lower limit at least $1/6$.

This example concerns linear maps only. It gives no
construction for the two maps on permutations. Conversely,
Theorem~\ref{th:signsplit} uses actual dimensions in
characteristic zero. In an approach in which rank is instead
a normalized difference of volumes of two lattices, it
would first be necessary to approximate the relevant
distances simultaneously by ordinary dimensions before
applying the obstruction. Additivity of a rank function
alone does not supply this approximation.

\subsection{Diagonal signs and the Walsh matrix over odd finite fields}
\label{sec:oddtests}
\sectionopening{In this subsection, we construct a common family of linear forms for all odd primes $p\le n$ (Theorem~\ref{th:oddtests}). Lemma~\ref{lem:r11_cut} gives the required width estimate. Proposition~\ref{prop:r11_grading} explains the additional restriction imposed by permutations.}

\begin{thm}\label{th:oddtests}
Let $n\ge3$, $G=\mathbb F_2^n$. There is a single choice
of $M=2^{\lceil\log_2(16n)\rceil}$ binary linear forms
$\ell_j$ separating every pair with frequency at least $1/4$
such that the following holds simultaneously for every odd
prime $p\le n$. Put $r_p=\lfloor\log_p n\rfloor$. For
each such $p$ there are a space $A$ over $\mathbb F_p$ and
$X\subset\bigoplus_G A$ with
\[
 \begin{aligned}
    m_X(\mathcal H)&=0,&
    \max_j m_X(D_{\ell_j})&\ll 1/\sqrt{r_p},\\
    m_X(\mathcal S)&\ge \tfrac12-
        O\left(\frac1{p\sqrt{r_p}}+\frac1{r_p\log p}\right).
 \end{aligned}
\]
Here $D_\ell$ is multiplication by $(-1)^{\ell(x)}$ on
the $G$-index. The constants are absolute.
In particular the upper bound tends to zero along every
sequence with $\log p=o(\log n)$, with the same choice of
the two matrices $\mathcal D,\mathcal H$ at each $n$.
\end{thm}

\paragraph{Pair separation with low polynomial degree.}
First consider a grid of $N=p^r$ coordinates indexed by
$z\in\mathbb F_p^r$. For a binary form $\ell$ write
$\ell_z\in\mathbb F_2$ for its coefficient at position $z$.
We construct a distribution on coefficient vectors $(\ell_z)_z$ such that
each sign function $z\mapsto(-1)^{\ell_z}$ is represented
over $\mathbb F_p$ by a polynomial of total degree at most
$7(p-1)$ and every nonzero binary tuple on the grid has
odd pairing with this vector with probability in $[25/54,1/2]$.

To prove this, work temporarily in an algebraic closure of
$\mathbb F_2$ with a primitive $p$-th root $\zeta$.
Such a root exists since $T^p-1$ has $p$ distinct roots and
$p$ is prime. For nonzero coefficients $a=(a_z)$, meaning
the tuple is nonzero, let $P(Q)$ be the proportion of
$\lambda\in\mathbb F_p^r$ for which
\[
                   \sum_z a_z\zeta^{Q(z)+\lambda\cdot z}\ne0 .
\]
The transform is invertible by summing characters, since
$p\ne0$ in this coefficient field. For a uniformly chosen
$Q(z)=\sum_{i<j}q_{ij}z_i z_j$ we have
\begin{equation}\label{eq:fouriersupport}
                         \mathbb E_Q P(Q)^{-1}\le 2p^2 .
\end{equation}

Induct on $r$, starting with $r=0$. Slice by the last
coordinate $j\in\mathbb F_p$. Fix all coefficients of $Q$
except those of the cross term $z_r L(z_1,\ldots,z_{r-1})$.
For each nonzero slice take its transformed support in the
first $r-1$ frequency coordinates, of density $P_j>0$.
The cross term translates the support by $-jL$. Let
$P=\sum P_j$ and let $Z$ be the sum over unordered pairs
of the intersection densities after translation. Distinct
slices have uniform relative shift, so
$\mathbb E_L Z=\sum_{i<j}P_iP_j\le P^2/2$.
A base frequency supporting at least one slice gives at
least one final frequency, and one supporting just a single
slice gives all $p$. The union has density at least $P/p$
and the part supporting exactly one has density at least
$P-2Z$. Thus
\[
 P(Q)\ge P/p^2,\qquad P(Q)\ge P-2Z,\qquad
   \mathbb E_L P(Q)^{-1}\le 1/P+p^2 .
\]
Indeed $1/P(Q)-1/P\le2p^2Z/P^2$. For $k\ge2$ nonzero
slices, $1/P\le k^{-2}\sum_j 1/P_j$, and the induction bound
is $2p^2/k+p^2\le2p^2$. For one nonzero slice the density
is unchanged. This proves \eqref{eq:fouriersupport}.

Take now a nonzero binary tuple $a$ on the grid. Choose
$Q$ as above and independently choose six uniform frequency
vectors $\lambda,L_1,\ldots,L_5$. Among the $p^5$ frequencies
\[
                  \lambda+\sum_{i=1}^5 b_i L_i
                            \qquad(b\in\mathbb F_p^5)
\]
each two with different indices are independent and uniform,
since $(1,b)$ and $(1,b')$ are independent for $b\ne b'$.
Conditional on $Q$, the count of hits on the support in
\eqref{eq:fouriersupport} has mean $p^5 P(Q)$ and variance
at most the same number. Thus the chance of no hit is at
most $1/(p^5 P(Q))$ by the second moment about the mean,
and at most $2/p^3$ after averaging. A hit implies that at
least one fibre of
\[
               z\longmapsto
              (Q(z)+\lambda\cdot z,L_1\cdot z,\ldots,L_5\cdot z)
\]
has an odd sum of the $a_z$. Otherwise every character sum
tested above would vanish in characteristic two. Assign
independent uniform elements of $\mathbb F_2$ to the fibres to obtain $\ell_z$.
If any sum is odd, the corresponding random coefficient makes the pairing uniform.
Hence the odd probability belongs to
$[(1-2/p^3)/2,1/2]\subseteq[25/54,1/2]$. Over $\mathbb F_p$
an arbitrary function of the six values, in particular
the resulting sign, can be interpolated with degree at most
$p-1$ in each. Substitution gives total degree at most
$7(p-1)$, proving the claim.

For each odd prime $p$ with $r_p\ge3$ allocate a disjoint
set of $p^{r_p-2}$ coordinates. This is possible since
$\sum_{p\ge3} n/p^2<n$ by comparison with the telescoping
sum over integers $l\ge3$ of $n/(l(l-1))$. Choose the coefficient vectors
independently on these grids by the preceding procedure and
independent uniform coefficients on the remaining positions.
Each nonzero binary vector now has odd pairing with probability
in $[25/54,1/2]$, by multiplying the expectations of the
independent signs, all nonnegative and at least one at most
$1-2(25/54)$. For $M$ independent forms the probability
that a specified nonzero vector gives at most $M/4$ ones
is bounded by
\[
                 2^{M/4}(83/108)^M<2^{-M/8},
\]
by the exponential moment used in Proposition~\ref{prop:twomatrices}.
Summing over the vectors proves the existence of a fixed
choice working on all grids.

For a given $p$ use its grid with $r=r_p-2$ if $r_p\ge3$.
If $1\le r_p\le2$, use any $p^{r_p}$ positions with $r=r_p$.
In the latter case each sign on that grid is automatically
represented by a polynomial of degree at most $2(p-1)$ by
interpolation, whatever the chosen forms. We always have
$r\ge r_p/3$ and will write $N=p^r$ for the selected grid
size.

\paragraph{The polynomial space.}
In $A=\mathbb F_p^{\mathbb F_p^r}$ take $Y$ the evaluation
space of polynomials of separate degrees $\le p-1$ and
total degree $\le b=r(p-1)/2-1$. Evaluation of all reduced
monomials is independent by univariate interpolation and
induction on the variables. Hence for $R=\dim Y/N$,
\begin{equation}\label{eq:centraldigits}
    \tfrac12-O(1/(p\sqrt r))\le R\le\tfrac12 .
\end{equation}
Indeed the distribution of the sum of $r$ independent
uniform digits between zero and $p-1$ is symmetric about
$b+1$, and each point mass is $O(1/(p\sqrt r))$.
To verify the latter bound take $r\ge2$ since $r=1$ is
immediate. In the coefficient integral use
$|\sin(pt/2)/(p\sin(t/2))|^r$ on $[-\pi,\pi]$. For
$|t|\le\pi/p$, the squared base is
$\mathbb E\cos(t(U-V))$ with independent digits $U,V$.
Use $1-\cos x\ge2x^2/\pi^2$ for $|x|\le\pi$ and
$\mathbb E(U-V)^2=(p^2-1)/6$ to bound the integral there
by a Gaussian integral of order $1/(p\sqrt r)$. For
$|t|\ge\pi/p$ use $(\pi/(p|t|))^r$, of integral
$O(1/(p(r-1)))$.

It follows that multiplication by any function taking
nonzero values and represented by a polynomial of degree
at most $d$ moves $Y$ by at most $O(d/(p\sqrt r))$ in
normalized half-distance. Indeed the part of total degree
at most $b-d$ maps into $Y$, since reduction by $T^p=T$
cannot increase degree. The omitted $d$ layers have the
stated bound.

\begin{lem}[Width at a random cut]\label{lem:r11_cut}
For any linear subspace $Y$ of a coordinate space of length
$N\ge3$ over a field of characteristic different from two,
suppose the permutations preserving $Y$ are doubly transitive
and $R=\dim Y/N\le1/2$. For independent uniform coordinate
signs $\varepsilon$,
\begin{equation}\label{eq:randomrank}
                \mathbb E W_\varepsilon(Y)
                            \ge R-O(1/\log N)
\end{equation}
in normalized ranks.
\end{lem}
\begin{proof}
We use the
threshold method of Kudekar et al.\
\cite[Thms.~19--20, pp.~7--8 and \S VI.D, p.~12]{Kudekar}.
For a Bernoulli subset $S$ of parameter $t$ let
$L(S)$ be the dimension of the vectors in $Y$ supported in
$S$. Adding an index $i$ changes $L$ by one precisely when
there is such a vector on $S\cup\{i\}$ nonzero at $i$.
This is an increasing event on the other $N-1$ indices
with probability $f(t)$ independent of $i$. Differentiating
the multilinear expectation in the $N$ inclusion probabilities
and setting all equal gives
\[
        \frac1N\frac{d}{dt}\mathbb E L(S)=f(t),
                   \qquad \int_0^1 f(t)\,dt=R .
\]
The stabilizer of $i$ acts transitively on the other
indices, so for every $t$ their influences on this event
are equal. Thus the monotone-set inequality
\cite[Thm.~19(a), p.~7]{Kudekar} gives
$f'(t)\gg(\log(N-1)) f(t)(1-f(t))$. This use of the
theorem involves only the indicator of membership
in $S$. Integrating gives
$\int_0^1 f(1-f)\ll 1/\log N$. If $f(1/2)\le1/2$, then
$\int_0^{1/2} f\le2\int_0^1 f(1-f)$. Otherwise the same
bound follows by using
$\int_0^{1/2} f\le\int_{1/2}^1(1-f)$.
If $S$ is the set of positive signs, then
\[
 W_\varepsilon(Y)=R-\frac{L(S)+L(S^c)}{N}.
\]
The two summands have equal expectation, and
$\mathbb E L(S)/N=\int_0^{1/2}f(t)\,dt$ since $L(\varnothing)=0$.
This proves \eqref{eq:randomrank}.
\end{proof}

The space in
\eqref{eq:centraldigits} satisfies the required symmetry
because invertible affine substitutions preserve total
degree after reduction and act doubly transitively.

\begin{proof}[Proof of Theorem~\ref{th:oddtests}]
Write $V=\mathbb F_p^G$, let $T_v$ be binary translation
and $D_v$ the sign with linear form $x\mapsto v\cdot x$.
For the binary unit vector $e_z$ at position $z$ set
$U_z=T_{e_z}D_{e_z}$. Let $U$ act on $V\otimes A$ by
$U_z$ on the component indexed by $z$ and put
\[
                        X=U(V\otimes Y).
\]
The Walsh matrix is invertible since $p$ is odd.
It exchanges translation and multiplication by a sign
under conjugation, so it conjugates $U$ to $-U$. This
proves $m_X(\mathcal H)=0$. Also
\[
        U^{-1}(D_\ell\otimes I)U
                   =D_\ell\otimes\diag_z((-1)^{\ell_z}) .
\]
The degree bound for the selected forms and the omitted
layers argument give the claimed upper bound on movement.

On $V\otimes V\otimes A$ write $U_1,U_2$ for the two
operators using the first or second $V$. The space
$V\otimes V\otimes Y$ is invariant under interchange of the two copies of $V$. Hence $m_X(\mathcal S)$
is the normalized half-distance from this space to its
image under $U_1^{-1}U_2$. The latter acts in component
$z$ by $B_z=U_z^{-1}\otimes U_z$. These are commuting
involutions because $U_z^2=-I$ and operators at distinct coordinates
commute. Their simultaneous eigenspaces are indexed by all
sign patterns and have the same dimension. Indeed they
split by the commuting projections $(I\pm B_z)/2$, and
conjugation by $D_{e_z}$ on the first factor changes
exactly the sign in position $z$. Thus $m_X(\mathcal S)$
is the uniform average of $W_\varepsilon(Y)$, by
\eqref{eq:signdist}. Apply \eqref{eq:centraldigits} and
\eqref{eq:randomrank}.
\end{proof}

\begin{prop}\label{prop:r11_grading}
Over any field use the second random map of
Subsection~\ref{sec:r11_permutations} with $m\ge2$ colors.
Suppose
$V=\bigoplus_j V^{(j)}$ is a decomposition such that every
block projection preserves each $V^{(j)}$ and
$X=\bigoplus_j(X\cap V^{(j)})$. Let each $V^{(j)}$ meet at most $Q$
permutation blocks. If the permutations disagree pairwise
on at least $R/16$ of the $R$ positions, and the selection
probability is $1/h$ with $h$ a positive integer, then for
any spaces $B_{S,k}$ split by the completed-permutation
coloring one has
\begin{equation}\label{eq:gradingbound}
    \mathbb E d(X,B_{S,k})\ \ge\
    \frac{W_u(X)}{4h t},\qquad
             t=\max(1,\lceil32\log_m Q/R\rceil)
\end{equation}
for every binary cut of the permutations, with $Q\ge1$.
\end{prop}

\begin{proof} For an ordered decomposition into pieces,
replace a space by the direct sum of the successive quotient
images of its intersections with the increasing partial
sums. This grading is dimension preserving, monotone, and
contracts distance, since the graded intersection is
contained in the intersection of the graded spaces. It fixes
each space already split and preserves splitting by any
commuting partition, since such projections preserve the
filtration and commute with projection to each piece. First
grade the approximants along the given ambient summands,
which fixes $X$. It suffices to argue for one summand and
then add, since distances and widths are additive there.

Randomly assign the $R$ positions independently to $h$ groups,
and in each group use $t$ independent uniform colorings,
independent also across groups. Each resulting map has the
required marginal law. As in the cycle count above, two
permutations at distance $d$ agree under all the maps with probability
at most $m^{-td}$, since their numbers of selected differences
sum to $d$. Thus with probability at least $1/2$ all permutations
in the summand are distinguished, by summing over fewer
than $Q^2/2$ pairs, or trivially if $Q=1$.

Grade $X$ successively by the $ht$ partitions. Each step
moves the current space by at most twice the distance
between the original $X$ and the approximant for the current
partition. Indeed apply all preceding gradings also to that
approximant, which remains split for this step, and use
contraction. When all permutations are distinguished the final
space splits by the individual permutations, since each block
projection is a product of fibre projections. The distance
traveled is at least $W_u(X)$. In fact the width is
$1$-Lipschitz in $d$ over any field. Under an inclusion
both intersection ranks increase by between zero and
the increase of rank, and in general one can pass through
the intersection. For each summand the event of separation
has probability at least $1/2$, since $td\ge2\log_m Q$ for
each pair. Summing the expected bounds over the summands gives
\[
  \tfrac12 W_u(X)\le 2ht\,\mathbb E d(X,B_{S,k}).
\]
This proves \eqref{eq:gradingbound}.
\end{proof}

In Theorem~\ref{th:oddtests} the original summands indexed by
$x\in G$ after applying $U$ are supported on the positions
$(x+e_z,z)$, one for each grid point. The corresponding
ambient summands are disjoint and respect the binary coordinate
projections. Thus $Q=p^r\le n$. If these binary indices are
assigned permutations as above and $R\ge32\log_m n$, then
$t=1$. For any positive width $w$ the resulting lower bound
$w/(4h)$ rules out a mean error $(w/(64h\sqrt{2\pi}))^3$
at ambient rank one. Also the vanishing upper bound uses
$\log p=o(\log n)$. It gives no arbitrary accuracy statement
with $n$ fixed as the characteristic tends to infinity.
Thus the conclusion for two particular matrices does not
extend by this argument to arbitrary matrices or to the
order of limits required in the arithmetic construction.

\subsection{Lifting subspaces modulo prime powers}
\label{sec:liftobstruction}
\sectionopening{In this subsection, we bound the error in the sign inequality for modules modulo $p^N$ by the heights of a rational flag (Theorem~\ref{th:liftbound}). This gives a lower bound for the heights of lifts of the examples in Theorem~\ref{th:oddtests}.}

We work with an entire sequence of
layers of a finite module. The estimate is uniform in the
number of blocks and their multiplicities.

Let $p$ be odd, $N\ge1$, $R=\Z/p^N\Z$ and $d\ge1$.
Split the $d$ coordinate indices into blocks. For submodules
of $R^d$ use the rank
\[
                r(X)=\frac{\log_p|X|}{dN}
\]
and the corresponding distance, width and minimum split
distance $D_*(X)$, minimizing over all split submodules.
Rank is additive on short exact sequences by counting, so
the distance is a metric by the same intersection argument
as for vector spaces. Use normalized dimension $1/d$ per
coordinate in $\Q^d$. For a rational space $F$ put
$\mathcal L(F)=F\cap\Z^d$ and let $h(F)$ be the natural
logarithm of the Euclidean norm of its primitive integral
Pl\"ucker vector, with $h(0)=0$. For an integral basis of
$\mathcal L(F)$ its maximal minors already give this
primitive vector up to sign. Indeed a saturated sublattice
admits a basis extending to one of $\Z^d$. This follows
by sending a primitive nonzero vector to the first coordinate
vector by the Euclidean algorithm and inducting on the
remaining coordinates.

For any $X\subset R^d$ one can take a decreasing flag
$F_1\supseteq\cdots\supseteq F_N$ in $\Q^d$ with
\begin{equation}\label{eq:flaglift}
 X=\sum_{t=1}^N p^{N-t}\mathcal L(F_t)\pmod {p^N},
                   \qquad
          \bar h=\frac1N\sum_{t=1}^N h(F_t).
\end{equation}
To see this diagonalize a generator matrix for $X$ by
changes of basis in the source and target over $R$. A nonzero
entry of least $p$-order divides every entry, so it can
be used as pivot to clear the other entries with either index in common, and induction
finishes. This writes $X$ as the sum of $p^{c_i}$ times
the lines of an $R$-basis, with $0\le c_i\le N$. Lift the
basis to integral columns and span $F_t$ by those for which
$c_i\le N-t$. The matrix of lifts has determinant prime to
$p$, so coefficients in this basis of any integral vector
are rational with denominators prime to $p$. Thus passage
to the saturation does not change the asserted images.
Conversely for any decreasing rational flag, a common
integral basis adapted to its saturated lattices exists
by extending bases successively, since each is saturated
in the next larger lattice. In such a basis it follows
by counting that
\begin{equation}\label{eq:flagvolume}
                  \log_p|X|=\sum_{t=1}^N\dim F_t.
\end{equation}

\begin{thm}\label{th:liftbound}
For every random block sign $S$ separating distinct blocks
with probability at least $\delta$ and every flag as in
\eqref{eq:flaglift}, one has
\begin{equation}\label{eq:flagobstruct}
 \mathbb E m_X(S)\ge \delta D_*(X)-
       \min_{1\le k\le N}
       \left(\frac{k-1}{N}+\frac{2\bar h}{dk\log p}\right),
\end{equation}
where the minimum uses integers $k$ and $m_X(S)=d(X,SX)/2$.
For a fixed rational flag, the same law of signs and
$X_p$ obtained by \eqref{eq:flaglift} at each odd prime,
\begin{equation}\label{eq:flagallprimes}
   \sum_{p>2}(\log p)
      \big(\delta D_*(X_p)-\mathbb E m_{X_p}(S)\big)_+
                         \le 2\bar h/d .
\end{equation}
\end{thm}
\begin{proof}
We first compare distances from split subspaces. For
a rational $F$ there is a largest split $B$ maximizing
\[
                  2\dim(F\cap B)-\dim B .
\]
Indeed the expression is integer-valued and bounded and
is supermodular in $B$. For the last assertion use
$(F\cap B)+(F\cap C)\subseteq F\cap (B+C)$, with exact
equality of the intersection terms for $B\cap C$. Two
maximizers therefore have maximizing sum. The largest
maximizers $B(F)$ are monotone in $F$. In fact if
$F\subseteq F'$ the increment
$\dim(F'\cap B)-\dim(F\cap B)$ is the dimension of the
image of $F'\cap B$ in $F'/F$, increasing in $B$.
With $B=B(F)$ and $C=B(F')$, supermodularity for $F$
shows the increase from $C$ to $B+C$ is at least the increase
from $B\cap C$ to $B$, hence nonnegative. The same is
true for $F'$ by the increment property. Thus $B+C=C$.

Apply \eqref{eq:flaglift} with the nested $B(F_t)$ to
obtain a split competitor for $X$. Its intersection with
$X$ contains the module from the nested $F_t\cap B(F_t)$.
Formula \eqref{eq:flagvolume} therefore gives
\begin{equation}\label{eq:splitlifting}
                     D_*(X)\le \frac1N\sum_t D_*(F_t).
\end{equation}

For a projection $P$ to a set of $d_P$ coordinates let
\[
          e_p(F,P)=\operatorname{ord}_p
             [\mathcal L(PF):P\mathcal L(F)] .
\]
Then
\begin{equation}\label{eq:projectionheight}
                        \sum_p e_p(F,P)\log p\le h(F).
\end{equation}
Let $b=\dim(PF)$ and choose $b$ of the projected coordinates
on which $PF$ projects injectively. Complete them to a set
of coordinates on which a basis matrix of $\mathcal L(F)$
has nonzero maximal minor. This is possible by extending
independent coordinate functionals on $F$ to a basis of $F^*$.
The projection of $P\mathcal L(F)$ onto the chosen $b$
coordinates has index in $\Z^b$ divisible by
$[\mathcal L(PF):P\mathcal L(F)]$, by injectivity on $PF$.
Every determinant of $b$ projected basis vectors in these
coordinates is therefore divisible by this latter index.
Laplace expansion along the chosen coordinates proves that
the completed minor is divisible by the same index. Its
absolute value is at most $\exp h(F)$ by the Gram determinant
formula, giving \eqref{eq:projectionheight}. The
case of zero projected rank has index one.

Fix $k$ and retain only indices $t$ in a uniformly chosen
residue class modulo $k$. In the module formed from the
saturated projected lattices $\mathcal L(PF_t)$, the decrease
in $\log_p$ cardinality on retaining those indices is at
most $(k-1)d_P$. In an adapted basis a coordinate present
through layer $a$ contributes $a$ to the full length and
the greatest retained index at most $a$ to the shortened
one, with zero contribution if none is retained. The
difference is at most $k-1$. Replacing the retained
saturated lattices by $P\mathcal L(F_t)$ loses at most
the sum of the retained $e_p(F_t,P)$. Indeed the direct
sum of the corresponding finite lattice quotients surjects
onto the quotient of the two sums modulo $p^N$ via the
respective multipliers $p^{N-t}$. The resulting smaller
module lies in $PX$. Averaging over the residue class yields
\[
       \log_p|PX|\ge\sum_t\dim PF_t
                     -(k-1)d_P-\frac1k\sum_t e_p(F_t,P).
\]

For a sign $S$ let $P_+,P_-$ be its two coordinate
projections. Since $2$ is a unit, $X+SX=P_+X\oplus P_-X$
by adding and subtracting vectors. Consequently
\[
   m_X(S)=r(P_+X)+r(P_-X)-r(X)
\]
as over $\Q$. Apply the last projection estimate twice,
use \eqref{eq:flagvolume}, and take the mean over signs.
We obtain
\[
 \mathbb E m_X(S)\ge
   \frac1N\sum_t\mathbb E m_{F_t}(S)
    -\frac{k-1}N
    -\frac1{dkN}\sum_{t,\,\pm}\mathbb E e_p(F_t,P_\pm).
\]
By Theorem~\ref{th:signsplit} and \eqref{eq:splitlifting}
the first term is at least $\delta D_*(X)$.
Apply \eqref{eq:projectionheight} either at one prime or,
for $k=1$, after summing over the odd primes. This proves
both inequalities.
\end{proof}

In particular, write $E$ for the minimum in
\eqref{eq:flagobstruct}. The shear argument of
Proposition~\ref{prop:twomatrices} works over $R$, since
$2^n$ is invertible, and still gives
\begin{equation}\label{eq:twolift}
 m_X(\mathcal S)\le
     12m_X(\mathcal D)+2m_X(\mathcal H)+12E .
\end{equation}
Indeed $D_*(X)\le4(m_X(\mathcal D)+E)$ by
\eqref{eq:flagobstruct} for the uniform choice among the
signs. Subadditivity and the bound $m_X(S)\le D_*(X)$
follow exactly as for subspaces by the metric property.
If $\beta=2\bar h/(dN\log p)\le1$ then
$E\le2\sqrt\beta$ by taking $k=\lceil N\sqrt\beta\rceil$,
or one for $\beta=0$. Thus $\bar h=o(dN\log p)$ rules
out positive limiting displacement under interchange with the two other
displacements tending to zero. At $N=1$ the stronger
linear error $2h(F)/(d\log p)$ holds. In particular in
the range $\log p=o(\log n)$ of
Theorem~\ref{th:oddtests}, every rational lift of its
examples satisfies
\[
                   h(F)\ge (1/48-o(1))\,d\log p
\]
by \eqref{eq:twolift}. These bounds concern lifts of
ordinary coordinate modules. They do not prove that a given
arithmetic rank obtained from lattice volumes has such lifts
with small normalized heights.

\subsection{An integral bound independent of the lift}
\label{sec:r11_integral}
\sectionopening{In this subsection, we transfer a determinantal inequality from discrete valuation rings containing $\Q$ to arbitrary real-valued valuation rings (Theorem~\ref{th:integertransfer}). Corollary~\ref{cor:commutativeobstruction} applies it with the matrix sizes fixed.}

There is a different obstruction with no height condition,
provided the sizes of the matrices are fixed. It holds at
every depth and, outside finitely many residue characteristics,
with zero error. The exceptional set below depends on the
\emph{full} matrix sizes, including the block multiplicities.

Let $\mathcal O$ be a commutative valuation ring of a field
with a real additive order $v$, $v(0)=+\infty$. Take
$0\ne t\in\mathcal O$ with $v(t)>0$. For a $d\times c$
matrix $A$ over $\mathcal O$ put
\begin{equation}\label{eq:discimage}
   r_t(A)=d-\frac1{v(t)}
        \min_{F} v(F),\qquad
   F\ \text{a maximal $d$-rowed minor of }(A,t I_d).
\end{equation}
Thus $t^d$ is among the minors. This measures the image
modulo $t$ in units of one free coordinate. Indeed by
clearing at a pivot of least order we can put $A$ in
diagonal form by integral invertible operations, taking
zeros for missing diagonal entries. These operations
preserve the minimum for the augmented matrix, since the
same left multiplications on the last columns can be undone
by column operations on those columns. For diagonal entries
$a_1,\ldots,a_d$ the minimum is
$\sum_i\min(v(a_i),v(t))$. In particular over the
localization of $\Z$ at $p$, with $t=p^N$, this is
\[
                 r_t(A)=N^{-1}\log_p|\operatorname{im}
                                       (A\bmod p^N)|.
\]
The same diagonal formula shows that $r_t(A)$ depends
only on the generated image modulo $t$, since the columns
of $(A,tI_d)$ generate its inverse image and equivalent
generating sets bound each other's minors by expansion.

\begin{thm}\label{th:integertransfer}
Fix finitely many matrices $A_i$ of sizes $d_i\times c_i$
with entries in $\Z[\mathbf x]$ and integers $u_i$.
Suppose
\begin{equation}\label{eq:discreteassumption}
                         \sum_i u_i r_t(A_i(\mathbf x))\ge0
\end{equation}
for every discrete valuation ring containing $\Q$, all
its integral $\mathbf x$ and every $t$ of finite positive
order. There is a positive integer $D$, depending only
on these polynomial matrices and integers, such that for
every $\mathcal O,v,t$ as in \eqref{eq:discimage}, and all
$\mathbf x$ in $\mathcal O$, one has
\begin{equation}\label{eq:universalprice}
                  \sum_i u_i r_t(A_i(\mathbf x))
                                  \ge -\frac{v(D)}{v(t)} .
\end{equation}
In particular the error vanishes when $D$ is a unit.
There is a terminating search for $D$ under the stated
hypothesis.
\end{thm}
\begin{proof}
Use indeterminates $\mathbf x,t$ first. For every $i$ choose
one nonzero polynomial $F_i$ among the maximal minors of
$(A_i,tI_{d_i})$, and let $F_{il}$ run over all such
minors. In the rational function field put
\[
      c=\sum_i u_i d_i,\qquad
      Y=t^{-c}\prod_i F_i^{u_i},\qquad
      B=\Z[\mathbf x,t,(F_{il}/F_i)_{i,l},Y].
\]
We claim $Y$ is a unit in $B_\Q=B\otimes_{\Z}\Q$.
Otherwise take a prime ideal containing $Y$ there.
The ring $B_\Q$ is a finitely generated $\Q$-algebra
and a domain. It is Noetherian by
\cite[Lem.~10.31.1]{StacksDVR}. The generic point of
its spectrum specializes to the chosen point, which is
distinct since $Y\ne0$. By
\cite[Lem.~28.5.10(1)--(2)]{StacksDVR} there is a
discrete valuation ring in its fraction field containing
$B_\Q$ with the chosen center. Here we use the identity
extension of the generic residue field, a finitely generated
field extension. In particular its order $w$ has $w(Y)>0$.
The ratios give $w(F_{il})\ge w(F_i)$ for every $l$.
Since $t^{d_i}$ occurs, $w(t)=0$ would force $w(F_i)=0$
for all $i$ and hence $w(Y)=0$. Thus $w(t)>0$, but
\[
                 w(Y)=-w(t)\sum_i u_i r_t(A_i(\mathbf x))
\]
in this discrete valuation ring, contrary to
\eqref{eq:discreteassumption}.

Clearing only the rational integer denominators of
$Y^{-1}\in B_\Q$ gives a positive integer $D_F$ and a
polynomial $P$ with integer coefficients such that
\begin{equation}\label{eq:certintegral}
        D_F=Y P\big(\mathbf x,t,(F_{il}/F_i)_{i,l},Y\big).
\end{equation}
After clearing the powers of $t$ and $F_i$, this is an
identity over $\Z$. It therefore specializes in any
characteristic if the chosen $F_i$ and $t$ remain nonzero.
For given integral values choose the $F_i$ attaining the
respective minima in \eqref{eq:discimage}, so these
nonvanishing requirements hold. If the sum on the left of
\eqref{eq:universalprice} is negative, then $v(Y)>0$ and
all the arguments of $P$ are integral. We get
$-v(t)\sum_i u_i r_t(A_i)=v(Y)\le v(D_F)$.
Take $D$ the product of the $D_F$ over the finitely many
choices. The assertion is vacuous when $D$ maps to zero.
Finally \eqref{eq:certintegral} can be searched for
by enumerating integer polynomials and positive integers
and testing the cleared identities. The preceding proof
guarantees success for every choice.
\end{proof}

For an integer
matrix $M$ on the copies indexed by $J$ and the $d$
coordinates, let $A$ generate a submodule $X$ modulo $t$.
With $A_J=I_J\otimes A$ put
\begin{equation}\label{eq:valuationmotion}
           m_X(M)=
       \frac{r_t((A_J,MA_J))-r_t(A_J)}{d|J|}.
\end{equation}
This is independent of the generators by
\eqref{eq:discimage}. The expression is the same as the
earlier displacement over $\Z/p^N\Z$ for an invertible
matrix, using the length formula for the sum.

\begin{cor}\label{cor:commutativeobstruction}
Fix $n$ and a block multiplicity $a\ge1$, put $d=2^n a$
and use the three matrices of
Proposition~\ref{prop:twomatrices} with any one choice of
the separating signs in that proof. Write
\[
       E(X)=\big(m_X(\mathcal S)-12m_X(\mathcal D)
                                      -2m_X(\mathcal H)\big)_+ .
\]
For every finitely generated submodule of
$(\mathcal O/t\mathcal O)^d$ one has
\begin{equation}\label{eq:integerobstruction}
                             E(X)\le v(D)/v(t)
\end{equation}
for a fixed positive integer $D$ depending on the matrices
and $d$. The bound is zero for all multiplicities in
residue characteristic zero. In particular for the
ordinary prime power rings,
\begin{equation}\label{eq:allorders}
   \sum_{p>2}(\log p)
      \sup_{\substack{N\ge1\\X\subseteq(\Z/p^N\Z)^d}}
                         N E(X)\le \log D .
\end{equation}
\end{cor}
\begin{proof}
One can use a $d$ by $d$ generator matrix, padding with
zero columns, by diagonalizing any finite generator
matrix over $\mathcal O$. Use its entries as variables.
The claimed inequality with error zero now has the form
\eqref{eq:discreteassumption} after multiplying through by
the positive common denominator in \eqref{eq:valuationmotion}.

In a discrete valuation ring containing $\Q$, the quotient
$R=\mathcal O/t\mathcal O$ contains a subfield mapping
isomorphically to its residue field $k$. The maximal ideal $\mathfrak m$ in $R$ is
nilpotent. Lift a transcendence basis of $k/\Q$ arbitrarily
to $R$. Nonzero polynomials over $\Q$ in these lifts are
units by reduction. Thus they generate a copy of the
rational function field. Take a maximal such subfield
lifting an intermediate field, by taking unions of chains.
Any omitted residue element is separably algebraic over
that intermediate field. Lift its minimal polynomial to this
subfield and take an arbitrary lift of the element.
The polynomial value lies in $\mathfrak m$ and its derivative
is a unit. Subtract the quotient of value by derivative.
Taylor expansion doubles the power of $\mathfrak m$
containing the value. Iteration gives a root with the
given residue. The lifted polynomial is irreducible over
the subfield by its isomorphism onto the intermediate field,
so adjoining this root enlarges the subfield, a contradiction.

Write $b$ for the order of $t$ in uniformizer units.
The ring $R$ now has dimension $b$ over this coefficient
field, since its successive maximal-ideal quotients have
dimension one. By diagonalization, $r_t(A)$ is exactly
the dimension of the image over this field divided by $b$.
Consequently all displacements in \eqref{eq:valuationmotion}
are those of ordinary characteristic-zero vector spaces
with block multiplicity $ab$. The integer matrices
act on the indicated indices and preserve the extra
multiplicity. Proposition~\ref{prop:twomatrices} applies
uniformly in $b$. This verifies the hypothesis of
Theorem~\ref{th:integertransfer} and gives
\eqref{eq:integerobstruction}, even after discarding
the improvement from the cleared positive denominator.
For the ordinary prime powers take $v=\operatorname{ord}_p$
and sum the inequalities $NE(X)\le\operatorname{ord}_p D$
to obtain \eqref{eq:allorders}.
\end{proof}

Thus for fixed matrices and bounded multiplicity the obstruction
persists as either the residue prime or the depth tends
to infinity, even for unrelated modules at the different
primes and depths. In residue characteristic zero one
can first take arbitrary finite multiplicities and then
pass to limits of the three displacements. In varying
positive residue characteristic the integer $D$ may depend
on a growing multiplicity. Neither \eqref{eq:allorders}
nor \eqref{eq:flagallprimes} supplies an estimate uniform
in all three of the multiplicity, the prime and the
choice of lifts. A normalized rank defined by other volume
functionals need not have the determinantal presentation
\eqref{eq:discimage}.

\paperpart{Matrix volumes and the crossing estimate}\label{part:volumes}

\section{From a volume of matrices to a flag and its displacement}
\label{sec:layerflag}
\sectionopening{In this section, we construct a flag from a volume
on rectangular matrices. The integral bound
\eqref{eq:interchangepositive} gives the displacement in
Theorem~\ref{th:volumeflag}. Theorem~\ref{th:flagband}
bounds the same displacement from above for certain
operators in characteristic zero. Subsection~\ref{sec:r12_finite}
compares the two bounds under a finite approximation hypothesis.}

The use of a universal family of modules, minimization over
lattices stable under matrix units, and interchange of two
indices in a flag is due to \emph{constantterm}. We work at
one place and bound the error for a fixed thickness $\delta$
before taking a limit. Section~\ref{sec:costvolume} treats the
separate question of obtaining the integral bound and comparing
volumes at different places.

\subsection{Matrix hypotheses and a universal module}\label{sec:r12_module}
\sectionopening{In this subsection, we test inclusions on quotients of
free modules in Lemma~\ref{lem:universaltest}. This gives
a volume on lattices and the exactness formula
\eqref{eq:cutexact} of Proposition~\ref{prop:volumelattice}.}

Let $\Lambda$ be an associative unital ring with a
distinguished unital subring $O$. Write $a\mapsto\pi_a$
for a homomorphism from $(\R,+)$ to the central units of
$\Lambda$. Assume $\pi_a\in O$ for $a\ge0$ and
$\bigcup_{a\ge0}\pi_{-a}O=\Lambda$. All matrices act on
columns from the left. Call a rectangular matrix full if it
has a right inverse over $\Lambda$. A volume $v$ is a
real-valued function on full matrices, of all finite sizes,
with the following properties.
\begin{enumerate}
\item $v(I_1)=0$. Permuting the target coordinates and
adding a left multiple of one of them to another preserve
volume. Scaling one target coordinate by $\pi_a$ subtracts
$a$ from volume.
\item $v(MA)\le v(M)$ when $A$ has entries in $O$ and
both $M,MA$ are full.
\item For full $M,N$,
\[
 v\begin{pmatrix}M&B\\0&N\end{pmatrix}\ge v(M)+v(N)
\]
with equality for $B=0$. The block matrix is full, by
solving for the bottom coordinates and then the top.
\end{enumerate}
In particular column permutations and invertible column
operations over $O$ preserve volume by using both directions
of part two. A matrix with zero target has volume zero,
since any two such matrices are right multiples of each
other and the block sum adds their volumes. If elementary additions on the left
are initially allowed only with coefficients in another
subring containing every $\pi_a$ for $a\ge0$ and admitting
the same clearing of denominators, the general rule follows.
First multiply the receiving coordinate by $\pi_a$ for sufficiently
large $a$, perform the cleared addition and undo the scaling.

For each $m\ge0$ and each left submodule $N\subset\Lambda^m$
use the quotient $\Lambda^m/N$ with its standard generators.
Form the left module $V$ and additive subgroup $Y$ given by
\[
       V=\prod_{m,N}\Lambda^m/N,\qquad
       Y=\prod_{m,N}\operatorname{image}(O^m\to\Lambda^m/N).
\]
Thus $OY\subset Y$. The summand with $m=1$ and $N=0$
tests membership in $O$. For matrices with the same
number of columns put
\[
            X(P,S)=\{Pz:z\in Y^m,\ Sz=0\}
                  \subset V^d\qquad (P\in\operatorname{Mat}_{d\times m}(\Lambda)).
\]
Call this a lattice if $\binom P S$ is full. A lattice
here need not be discrete. It is bounded above and below
by translates of $Y^d$ under $\pi_a$. Indeed clear
denominators in $P$ for the upper bound and in a right
inverse applied to $\binom I0$ for the lower bound.
Conversely a matrix $A$ maps a power of $Y$ onto a
subgroup containing $\pi_a Y^d$ for some $a$ only if it
is full. Test the individual standard columns in the free
coordinate $m=1,N=0$ and undo the scalar. The same
criterion on the lower bound suffices for $X(P,S)$ if
$S$ is full, since one can first lift the lower coordinates
and then correct the upper coordinates in the kernel of $S$.

\begin{lem}\label{lem:universaltest}
Inclusion $X(P,S)\subseteq X(P',S')$ holds exactly when
\[
                  P=P'A+B S,\qquad S'A=C S
\]
for some matrices $A$ over $O$ and $B,C$ over $\Lambda$.
No fullness is needed for this criterion.
\end{lem}
\begin{proof}
The matrices give the inclusion by taking $z'=Az$.
Conversely take $N$ to be the left span in $\Lambda^m$
of the vectors $(S_{ij})_{1\le j\le m}$ as $i$ varies. Take $z$ to have at the
coordinate $\Lambda^m/N$ the column of standard generators,
and to be zero elsewhere. Then $Sz=0$. A vector $z'$ giving
$Pz$ in the second presentation has at this coordinate
entries lifted from $O^m$. Write $(A_{ij})_j$ for the
lift of its $i$-th entry. For both $P-P'A$ and $S'A$ the
vectors with fixed first index belong to $N$, giving $B,C$.
\end{proof}

\begin{prop}\label{prop:volumelattice}
The volume
\begin{equation}\label{eq:volumecut}
              v(X(P,S))=v\binom P S-v(S)
\end{equation}
is well-defined and monotone. It adds on direct products
of lattices, and $v(\pi_a X)=v(X)-ad$ in $V^d$.
If $X\subset V^d$, $Z\subset V^b$ are lattices and
$F$ is a $b$ by $d$ matrix over $\Lambda$, the groups
$FX+Z$ and $X\cap F^{-1} Z$ are lattices and
\begin{equation}\label{eq:cutexact}
           v(FX+Z)+v(X\cap F^{-1}Z)=v(X)+v(Z).
\end{equation}
In particular the lattice volume is modular for sums
and intersections.
\end{prop}
\begin{proof}
For an inclusion as in Lemma~\ref{lem:universaltest}
start with the block diagonal matrix of $\binom{P'}{S'}$
and $S$. Add the first group of columns times $A$ to the
second group. Elementary additions on the left using $B,-C$ then give
\[
              \begin{pmatrix}P'&P\\S'&0\\0&S\end{pmatrix}.
\]
Reorder to a block triangular matrix with diagonal
$\binom P S$ and $S'$. Thus
$v\binom{P'}{S'}+v(S)\ge v\binom P S+v(S')$.
This proves monotonicity and well-definedness. Direct
products and shifts follow from the defining rules.

For exactness write $X=X(P,S)$ and $Z=X(P',S')$.
The matrix
\[
        M=\begin{pmatrix}
             P&0\\ S&0\\ FP&P'\\0&S'
           \end{pmatrix}
\]
has volume $v\binom P S+v\binom{P'}{S'}$ by elementary
operations on the left. Omitting the first block gives a
full matrix $N$, since the coordinate projection has a
right inverse. Present $FX+Z$ by $(FP,P')$ subject to the
two remaining constraints in $N$. Its volume is
$v(N)-v(S)-v(S')$. Present $X\cap F^{-1}Z$ by the first
block of $M$ subject to $N$. Its volume is $v(M)-v(N)$.
Addition gives \eqref{eq:cutexact}. Take $F=I$ for
modularity.
\end{proof}

\subsection{The interchange matrix and the volume bound}\label{sec:r12_interchange}
\sectionopening{In this subsection, we use the interchange matrix to
bound the integral $A(Y,M)$ from below for every lattice
stable under the matrix units (Lemma~\ref{lem:volumelower}).
This is the lower bound needed in Lemma~\ref{lem:layersecond}.}

Fix a positive integer $s$ and matrix units $e_{ij}$ in
$\Lambda$, with $\sum_i e_{ii}=1$ and
$e_{ij}e_{kl}=\mathbf1_{j=k}e_{il}$. Let
\[
              \mathcal T=(e_{ji})_{i,j=1}^s .
\]
This matrix squares to the identity by the matrix unit
relations. Assume $\pi_B e_{ij}\in O$ for all $i,j$,
where $B\ge1$. For example, it suffices that every
matrix unit be a word of total length at most $B$ in
elements $g$ with lengths $\ell_g\ge0$ satisfying
$\pi_{\ell_g}g\in O$, by centrality of the shifts.
Define
\[
       \mu(t)=v\begin{pmatrix}I_s&\pi_t\mathcal T\end{pmatrix}
                      \qquad(t\ge0).
\]
This is the volume of $Y^s+\pi_t\mathcal T Y^s$ by
\eqref{eq:volumecut}, hence nonnegative. It decreases
weakly and vanishes for $t\ge B$. The only quantitative
lower hypothesis in what follows is
\begin{equation}\label{eq:interchangepositive}
                         \int_0^\infty\mu(t)\,dt\ge sD .
\end{equation}

Call a lattice $M\subset V$ fixed if $e_{ij}M\subset M$
for all $i,j$. Fixed lattices are closed under sums,
intersections and shifts, and
\[
            H=\sum_{i,j} e_{ij}Y,\qquad
                \pi_B H\subset Y\subset H
\]
gives one of them. Indeed the matrix with entries $e_{ij}$
of size $1\times s^2$ is full by $\sum e_{ii}=1$.
Use the notation
\[
 \operatorname{ex}(X,Z)=v(X+Z)-v(Z)=v(X)-v(X\cap Z)
\]
in any common number of coordinates. This is nonnegative,
increasing in the first variable and decreasing in the
second by the two formulas. It satisfies the triangle
inequality through a third lattice $W$, since
$v(X+Z)\le v(X+W+Z)$ and
$\operatorname{ex}(X,W+Z)\le\operatorname{ex}(X,W)$.

\begin{lem}\label{lem:volumelower}
For every fixed $M$,
\[
  A(Y,M):=2\int_0^\infty
      \big(\operatorname{ex}(\pi_aY,M)+
                       \operatorname{ex}(\pi_a M,Y)\big)\,da
                       \ge D.
\]
\end{lem}
\begin{proof}
For $a\ge0$, $\mathcal T$ preserves $M^s$, so
$\pi_{2a}\mathcal T$ takes $(\pi_{-a}M)^s$ into
$(\pi_a M)^s$. In general $FZ\subset W$ implies
\[
                \operatorname{ex}(FX+W,W)\le
                             \operatorname{ex}(X,Z)
\]
by \eqref{eq:cutexact} since $F^{-1}W$ contains $Z$.
Use this with $X=Y^s$ and $F=\pi_{2a}\mathcal T$. Adding
$Y^s$ to $W=(\pi_a M)^s$ can only decrease the left
excess. The triangle inequality, or simply adjoining $W$
to $FX+Y^s$, gives
\[
      \mu(2a)\le s\big(\operatorname{ex}(Y,\pi_{-a}M)
                            +\operatorname{ex}(\pi_a M,Y)\big).
\]
The first term equals $\operatorname{ex}(\pi_aY,M)$ by
shifting both lattices. Integrate and use
\eqref{eq:interchangepositive}. Both terms on the right
are bounded on compact intervals and eventually zero by
the lattice bounds.
\end{proof}

\subsection{Minimization and a centered interval}\label{sec:r12_center}
\sectionopening{In this subsection, we minimize over stable lattices and
use Lemma~\ref{lem:r12_shift} to impose $v(M)=v(Y)$.
For the interval between opposite shifts of $M$, this gives
\eqref{eq:centeredestimate}.}

For lattices in $V$ put $C=4B$ and
\[
          E(M)=\int_{-C}^C \operatorname{ex}(\pi_a Y,M)\,da
                          +C v(M).
\]
Write $m$ for its infimum over fixed lattices.
The integrands are continuous, since changing $a$ by
$h$ changes the excess by at most $|h|$ by the triangle
inequality and the shift rule.

First one may minimize in $\pi_B H\subseteq M\subseteq H$
by replacing $M$ with $(M+\pi_B H)\cap H$. For $a\ge0$
the intersection with $\pi_a Y$ can only increase, so
the excess can only decrease. For $a\le0$ use the excess
plus $v(M)$, equal to $v(\pi_a Y+M)$. This can only
decrease since $\pi_B H\subseteq\pi_a Y$. Integrating
proves the assertion. In particular $m$ is finite by
the lower bound $C v(\pi_B H)$ and the competitor $H$.

\begin{lem}\label{lem:r12_shift}
For a lattice $M$ with $\pi_b Y\subseteq M\subseteq\pi_{-b}Y$
and $b+|u|\le C$ the shift formula is
\begin{equation}\label{eq:shiftenergy}
 E(\pi_u M)=E(M)+u\big(v(Y)-v(M)\big)+u^2/2 .
\end{equation}
\end{lem}
\begin{proof}
Indeed the integral is obtained by translating the
interval by $-u$, since
$\operatorname{ex}(\pi_aY,\pi_u M)
=\operatorname{ex}(\pi_{a-u}Y,M)$.
The integrand is zero at the positive end and
$v(Y)-v(M)-a$ at the negative end on the portions
changed. Their contribution is $u(v(Y)-v(M)+C)+u^2/2$.
The linear term from shifting the volume cancels $uC$.
\end{proof}

Take $0<\delta\le1/2$. Choose a fixed lattice in the
indicated interval with $E\le m+\delta^4/2$. It satisfies
the hypotheses of \eqref{eq:shiftenergy} with $b=B$
and $u=v(M)-v(Y)$ because $|u|\le B$. After this shift,
renaming the result $M$, we have
\begin{equation}\label{eq:almostnearest}
       v(M)=v(Y),\quad E(M)\le m+\delta^4/2,\quad
        \pi_{B+\delta^2}Y\subseteq M\subseteq\pi_{-B-\delta^2}Y.
\end{equation}
In fact the shift decreases the energy by $u^2/2$,
so $|u|\le\delta^2$.

Write $U=\pi_{-\delta/2}M$, $L=\pi_{\delta/2}M$.
For any fixed lattice $N$ with $L\subseteq N\subseteq U$
put $r_N=(v(N)-v(L))/\delta\in[0,1]$. Then
\begin{equation}\label{eq:centeredestimate}
 \int_{-C}^C
   \frac{\operatorname{ex}(\pi_aY\cap N,L)}\delta\,da
      -C r_N\ \le\ \frac\delta2 r_N(1-r_N)+\frac{\delta^3}2 .
\end{equation}
Indeed $\operatorname{ex}(Z\cap N,L)=
\operatorname{ex}(Z,L)-\operatorname{ex}(Z,N)$ by
$L\subseteq N$. Thus the left side is $(E(L)-E(N))/\delta$.
By \eqref{eq:shiftenergy},
$E(L)=E(M)+\delta^2/8$. Shifting $N$ by
$v(N)-v(Y)=\delta(r_N-1/2)$ gives
$E(N)\ge m+\delta^2(r_N-1/2)^2/2$. The lattice has
$b\le B+\delta^2+\delta/2$ and this shift is at most
$\delta/2$ in absolute value, as required in the formula.
Subtraction proves \eqref{eq:centeredestimate}.

\subsection{Ranks in the interval and the two moments}\label{sec:r12_moments}
\sectionopening{In this subsection, we give the quotient $U/L$ a rank
and compute the first two moments of the induced flag in
Lemma~\ref{lem:layersecond}. The estimate \eqref{eq:smallmeanon}
will control the mixed term of \eqref{eq:flagmetrics}.}

On the additive group $W=U/L$ consider the subgroups of
$W^j$ with inverse images $Z$ in $U^j$ that are lattices.
Their ranks are
\[
                  r(Z/L^j)=\frac{v(Z)-j v(L)}{\delta}.
\]
These ranks are monotone and modular with top rank $j$
and bottom rank zero. Direct products add ranks. Every
matrix over the ring generated by the matrix units and
integers acts between the corresponding powers of $W$.
For such a matrix $F:W^j\to W^l$, the inverse images
upstairs for the image
and the kernel on $Z/L^j$ are $FZ+L^l$ and
$Z\cap F^{-1}L^l$. Thus both are admissible and their
ranks add to that of $Z/L^j$ by \eqref{eq:cutexact}.
The analogous preimages of admissible subgroups are
admissible by the same formula. In this argument distinct
subgroups may have zero distance. Only the rank identities
and monotonicity are used.

Consider the decreasing family, or flag,
\[
            y(a)=\big((\pi_a Y\cap U)+L\big)/L,\qquad
            R(a)=r(y(a)).
\]
It is full for $a\le -B-1$ and zero for $a\ge B+1$ by
\eqref{eq:almostnearest}. For an admissible $Z\subset W$
stable under the matrix units, the inverse image $N$ is
fixed. Since $L\subset N\subset U$, the intersection
$y(a)\cap Z$ equals $((\pi_a Y\cap N)+L)/L$. Thus
\[
        r(y(a)\cap Z)=\operatorname{ex}(\pi_a Y\cap N,L)/\delta.
\]
It follows from \eqref{eq:centeredestimate} that
\begin{equation}\label{eq:smallmeanon}
    \int_{-C}^C\big(r(y(a)\cap Z)-\mathbf1_{a<0}r(Z)\big)\,da
      \le b_\delta:=\delta/8+\delta^3/2 .
\end{equation}

For a bounded decreasing flag $F$ of total rank one,
full below $-C$ and zero above $C$, denote its mean and
second moment by
\[
    m(F)=\int_{-C}^C (r(F(a))-\mathbf1_{a<0})\,da,\quad
    n(F)=2\int_{-C}^C a(r(F(a))-\mathbf1_{a<0})\,da .
\]
In powers of $W$ use the corresponding normalized rank,
dividing by the top rank, when forming these moments.

\begin{lem}\label{lem:layersecond}
One has
\[
                   m(y)=0,\qquad
         n(y)=A(Y,M)+\delta^2/12\ge D+\delta^2/12 .
\]
\end{lem}
\begin{proof}
Write $h(a)=\operatorname{ex}(\pi_aY,M)$. Then
\[
 R(a)=\frac{h(a-\delta/2)-h(a+\delta/2)}{\delta}
\]
by the difference formula used for \eqref{eq:centeredestimate}
with $N=U$. By \eqref{eq:almostnearest} we have
$h(a)=(-a)_++g(a)$ with $g$ supported on
$[-B-\delta^2,B+\delta^2]$. For $a\ge0$,
$g(a)=h(a)$ and $g(-a)=\operatorname{ex}(\pi_a M,Y)$,
by interchanging the two arguments in the excess and
shifting. The centered difference of $(-a)_+$ is one to
the left of $-\delta/2$, zero to the right of $\delta/2$,
and $1/2-a/\delta$ in between. Direct integration gives
mean zero and second moment $\delta^2/12$ for this
function. The centered difference of $g$ integrates to
zero and its integral against $2a$ is $2\int g$ by
translating variables. This is exactly $A(Y,M)$.
Apply Lemma~\ref{lem:volumelower}.
\end{proof}

\subsection{Interchange and the resulting displacement}\label{sec:r12_displacement}
\sectionopening{In this subsection, we compare the two flags on an
array by interchanging the indices. Theorem~\ref{th:volumeflag}
gives both the displacement bound \eqref{eq:swapvariance}
and the inclusions \eqref{eq:flagacts}.}

For two flags $F,H'$ of total rank one as above write
\[
\begin{split}
 P(F,H')=\int_{-C}^C\!\!\int_{-C}^C
  \big(&r(F(a)\cap H'(b))-\mathbf1_{a<0}r(H'(b))\\
       &-\mathbf1_{b<0}r(F(a))+\mathbf1_{a<0}\mathbf1_{b<0}
       \big)\,da\,db .
\end{split}
\]
In particular $P(F,F)=n(F)$ by using $F(\max(a,b))$
for the intersection. Set
\[
    d_2(F,H')^2=n(F)+n(H')-2P(F,H'),\qquad
    d_1(F,H')=\int_{-C}^C d(F(a),H'(a))\,da
\]
where $d$ uses normalized ranks. These expressions satisfy
\begin{equation}\label{eq:flagmetrics}
                    d_1^2\le d_2^2\le 2C d_1 .
\end{equation}
First take step flags on a common subdivision.
They give a joint probability distribution of two jump
locations in $[-C,C]$ with joint upper tails
$r(F(a)\cap H'(b))$, ignoring the endpoints of intervals.
Indeed consecutive rectangle differences are nonnegative
by modularity. For $F_1\supset F_2$, $H'_1\supset H'_2$,
the groups $F_2\cap H'_1$ and $F_1\cap H'_2$ have sum in
$F_1\cap H'_1$ and intersection $F_2\cap H'_2$.
The resulting masses sum to one by telescoping. Writing a
jump location $x$ as the integral of
$\mathbf1_{a<x}-\mathbf1_{a<0}$ identifies the pairing
with the product moment. Thus $d_1$ is the mean absolute
difference and $d_2^2$ the mean squared difference, proving
\eqref{eq:flagmetrics}. For arbitrary bounded flags sample
at a mesh tending to zero, keeping the endpoint values full
and zero. The integrals converge since every rank function
used for an intersection is bounded and decreasing separately
in the arguments. Indeed the difference of the two extreme
rectangular sums tends to zero by telescoping along each
coordinate, and the one-variable assertion is immediate.
This proves the estimates in general.

For a subgroup $X$ of $W$ write
\[
           T(X)=\mathcal T(X^s)\subset W^s,\qquad
           F(a)=T(y(a)).
\]
The flag $F$ has the same normalized moments as $y$ by
invertibility. On the product indexed by an $s$ by $s$
array let $F_{\rm row}$ impose $F$ for each fixed first
index and $F_{\rm col}$ for each fixed second index. Thus one
is obtained from the other by interchanging the two indices.
Both have top rank $s^2$ before normalization.

\begin{thm}\label{th:volumeflag}
With the preceding matrix hypotheses and
\eqref{eq:interchangepositive} we have
\begin{equation}\label{eq:swapvariance}
        d_2(F_{\rm row},F_{\rm col})^2
                 \ge 2D+\delta^2/6-4C b_\delta .
\end{equation}
Also, if $g=(g_{ij})$ is an integer matrix with
$\pi_{\ell_g}\sum_{ij}g_{ij}e_{ij}\in O$, $\ell_g\ge0$,
then
\begin{equation}\label{eq:flagacts}
                          g F(a)\subseteq F(a-\ell_g)
                       \qquad(a\in\R).
\end{equation}
In particular the same flag works for every such matrix,
even if the list is infinite.
\end{thm}
\begin{proof}
First $T(X)$ is stable under the simultaneous action of
any matrix unit on its coordinates. Indeed
\[
               e_{ij}(\mathcal T x)_k=e_{ik}x_j .
\]
This is the $k$-th coordinate of the image under $\mathcal T$
of the tuple with $x_j$ in position $i$ and zero elsewhere.
Consequently applying $\mathcal T$ at each fixed first index preserves
$F_{\rm col}(b)$, as each new column is a sum of old
columns acted on by matrix units and the map is involutive.
It takes $F_{\rm row}(a)$ to $y(a)^{s^2}$. This identifies
the rank of the intersection with the rank of
$y(a)^{s^2}\cap F_{\rm col}(b)$.

For any admissible $Z\subset W^j$ stable under the
simultaneous matrix units one has, in unnormalized ranks,
\[
 \int_{-C}^C\big(r(y(a)^j\cap Z)-\mathbf1_{a<0}r(Z)\big)\,da
                                                   \le j b_\delta .
\]
Indeed split off the last coordinate. Both its image on
$Z$ and its kernel remain stable. The projection of the
intersection is contained in the corresponding intersection
of images, while the kernel gives exactly the intersection
in the other $j-1$ coordinates. Additivity of ranks on
kernels and images proves the assertion by induction from
\eqref{eq:smallmeanon}. Apply it to $F_{\rm col}(b)$ and
divide by $s^2$. Integration in $b$ now gives
$P(F_{\rm row},F_{\rm col})\le2C b_\delta$, since the
other two terms in the pairing integrate to zero by
$m(y)=0$. Lemma~\ref{lem:layersecond} proves
\eqref{eq:swapvariance}.

Finally $g^\sharp=\sum g_{ij}e_{ij}$ preserves $U$ and
$L$ in the sense of inclusion, and takes $\pi_a Y$ into
$\pi_{a-\ell_g}Y$ by the hypothesis on $O$. Therefore it
takes $y(a)$ into $y(a-\ell_g)$. By the matrix unit
relations $g\mathcal T x=\mathcal T((g^\sharp x_i)_i)$,
which gives \eqref{eq:flagacts}.
\end{proof}

Thus as $\delta$ tends to zero the squared displacement
in these layers has lower limit at least $2D$. The proof
uses only one order and one volume. It does not imply that
the associated rank can be represented by matrices with
entries in a commutative valuation ring. In particular the
additive group of the universal module was chosen to test
relations in all finitely generated left modules.

\subsection{An obstruction independent of the range of the flag}
\label{sec:flagband}
\sectionopening{In this subsection, we use signs and Walsh matrices to
bound the displacement by the shift lengths alone. The
estimate in Theorem~\ref{th:flagband} is independent of
the interval $[-C,C]$ containing the flag values.}

For $n,N\ge1$ write $V=k^{\mathbb F_2^n}$ and $s=(2^n)^N$.
Consider a decreasing, bounded flag $F$ on $V^{\otimes N}
\otimes A=k^s\otimes A$, where $A$ is a nonzero
finite-dimensional space over $k$. In each tensor factor
of the first $N$ take a family of sign matrices separating
distinct coordinates with frequency at least $1/4$, and
the Walsh matrix $\mathcal H$ on that factor. All act
as the identity on the other factors. Form $F_{\rm row}$
and $F_{\rm col}$ on $s$ by $s$ arrays with entries in
$A$ exactly as above.

\begin{thm}\label{th:flagband}
Suppose $k$ has characteristic zero. Suppose for each of
the specified signs $S$ and each Walsh operator $H$ one has
\[
                 S F(a)\subseteq F(a-l),\qquad
                 H F(a)\subseteq F(a-h)
\]
at every $a$, with $l,h\ge0$. Then
\begin{equation}\label{eq:boundedflagdisplacement}
         d_2(F_{\rm row},F_{\rm col})^2
           \le 4N\big(l^2+(l+h/\sqrt2)^2\big)
           \le 4N\big(l^2+(l+3h/4)^2\big).
\end{equation}
\end{thm}
\begin{proof}
The flag has only finitely many values since it is nested
in a finite-dimensional space. Its defining matrices
therefore generate a finitely generated field over $\Q$.
Embedding this field in $\C$ preserves all the inclusions
and ranks needed in the statement, as in
Theorem~\ref{th:signsplit}. We work over $\C$.

\paragraph{Filtration of the multiplicity space.}
Use unnormalized dimensions for the following degree
function on subspaces $B\subseteq A$:
\[
   d_F(B)=\int_{-C}^C\big(\dim(F(t)\cap(\C^s\otimes B))
                                -\mathbf1_{t<0}s\dim B\big)\,dt.
\]
It is supermodular by the intersection inequality at each
$t$. Choose a nonzero $B$ maximizing $d_F(B)/(s\dim B)$,
taking one of largest dimension, and repeat with the
quotient flag on $\C^s\otimes(A/B)$. Such maxima exist
since the integral depends only on finitely many integer
intersection dimensions. Lifting a candidate in the
quotient adds its degree to the degree of $B$ and its
dimension to $\dim B$, by exactness on the intersections.
Thus the successive slopes strictly decrease.

Write the resulting filtration as
$0=B_0\subset B_1\subset\cdots\subset B_m=A$,
let $A_j=B_j/B_{j-1}$ and write $F_j$ for the flag induced
on $\C^s\otimes A_j$ by intersection and projection.
With $D_j=s\dim A_j$ and $\lambda_j=m(F_j)$ we have
\[
         d_{F_j}(B)\le s\lambda_j\dim B
                                 \qquad(B\subseteq A_j).
\]
The flag inclusions under all the operators are inherited
by the $F_j$, since the operators preserve the filtration.
Also the second moments add with dimension weights, by
additivity of the dimensions of the flag steps.

\paragraph{Balance in a graded piece.}
Suppress the subscript $j$ and denote the multiplicity
space of the piece by $B$, its dimension by $b$, and the
flag by $F'$ with mean $\lambda$. A flag on a Hermitian
space has a self-adjoint operator $D$ with this flag as
its upper spectral spaces, ignoring the choices at the
jump points. Take the orthogonal differences of consecutive
steps with eigenvalues the corresponding jump locations.
Then $\tr D=sb\lambda$, $\tr D^2=sb\,n(F')$ by the
moment formulas.

We claim that by changing $F'$ by $I_s\otimes g$,
$g\in\GL(B)$, we can make
\[
                 \tr_{\C^s}D-s\lambda I_B
\]
arbitrarily small in Frobenius norm, where the partial
trace sums the $s$ diagonal blocks. Write the jump values
$\beta_1>\cdots>\beta_u$. For $j<u$ let $M_j$ be a
basis matrix in columns for the flag step with jump
values through $\beta_j$ and put
$w_j=\beta_j-\beta_{j+1}$. With
$M_j(g)=(I_s\otimes g)M_j$, consider
\[
 \mathcal F(g)=
   \sum_{j<u} w_j\log\det\big(M_j(g)^*M_j(g)\big)
              -s(\lambda-\beta_u)\log\det(g^*g).
\]
For $u=1$ the required balance already holds.

This function is bounded below. Indeed, order the singular
values $a_1\ge\cdots\ge a_b$ of $g$ and use the corresponding
right singular basis of $B$, grouping the $s$ coordinate
functionals for each basis element. For each $j$ restrict
these functionals to the image of $M_j$. In order, retain
each functional independent of those already chosen,
giving a maximal set $I_j$. Let $n_{j,i}$ count those retained
from the first $i$
groups. This is the rank of the projection onto these
groups. The inequality on $d_{F'}$ for the last $b-i$
groups, subtracted from the equality on all of $B$, gives
\[
              \sum_{j<u}w_j n_{j,i}\ge
                  s(\lambda-\beta_u)i ,
\]
with equality at $b$. This uses
$D=\beta_u I+\sum_{j<u}w_j P_j$, where $P_j$ projects
to the $j$-th step, for the expression of the total
trace, and the analogous sum of intersection dimensions
for the degree on a subspace.

For any right singular basis there is therefore a tuple
of nonzero minors satisfying all these inequalities for initial segments.
The maximum of their weighted products
$\prod_{j<u}|\det(M_j)_{I_j,:}|^{2w_j}$ over tuples
satisfying the inequalities has a uniform positive lower
bound. Indeed take the minimum of this positive continuous
function on the compact unitary group, in the moving basis.
Expand each Gram determinant into squared minors and keep
the terms of such a tuple. The net coefficient of
$2\log(a_i/a_{i+1})$ in the resulting lower bound for
$\mathcal F$ is
$\sum_{j<u} w_j n_{j,i}-s(\lambda-\beta_u)i\ge0$.
The last $2\log a_b$ cancels, proving boundedness below.

For a given $g$ take $K=\tr_{\C^s}D-s\lambda I_B$
for its transformed flag. Differentiate along
$\exp(-tK)g$. The same Gram determinant computation as
in Theorem~\ref{th:signsplit} gives first derivative
$-2\|K\|_F^2$ at zero. The second derivative is at most
\[
             4\sum_{j<u}w_j\|I_s\otimes K\|_F^2
                  =4s(\beta_1-\beta_u)\|K\|_F^2
\]
everywhere along this curve. Hence taking
$t=1/(2s(\beta_1-\beta_u))$ decreases $\mathcal F$
by at least $\|K\|_F^2/(2s(\beta_1-\beta_u))$.
Applying this at points approaching the infimum proves
the claim.

\paragraph{Orthogonal projections on matrix spaces.}
Use the normalized Frobenius norm
$\|A'\|_2^2=\tr((A')^*A')/(sb)$ on this piece.
All the shifts still hold after the changes just made
since the changes commute with every tested operator.
Normalize the Walsh matrices to be unitary. The signs and
normalized Walsh matrices are self-adjoint involutions.
For any one of these operators $U'$ with shift $t_0$
its matrix in the spectral decomposition of $D$ has zero
entries between any two eigenvalues differing by more than
$t_0$. Indeed the shift inclusion excludes a drop larger
than $t_0$ by taking levels tending to the larger eigenvalue
from below, and self-adjointness gives the other direction.
Multiplying the entries by the eigenvalue differences gives
\[
                     \|DU'-U'D\|_2^2\le t_0^2 ,
\]
since $\|U'\|_2=1$.

At one site write $E$ for the orthogonal projection retaining
only the diagonal blocks in that coordinate. Averaging the
squared sign commutators gives
$\|D-ED\|_2^2\le l^2$, because each pair of unequal indices
contributes a squared difference of four with frequency at
least $1/4$. Write $H$ for the normalized Walsh operator
at this site and $E'D=H E(HDH) H$.
Let $Q$ at this site replace the diagonal blocks by their
average and kill all off-diagonal blocks. It is an
orthogonal projection, and $EE'=E'E=Q$. In fact conjugating
a block diagonal matrix by $H$ gives as each diagonal block
the average, since every entry of the Walsh matrix has
the same squared modulus, and the equal-block matrix is
itself fixed by this conjugation. Thus the ranges of
$E-Q$ and $E'-Q$ are orthogonal. Put $D_0=(E-Q)D$,
$D_1=(E'-Q)D$. We have $\|D_1\|_2\le\|D-ED\|_2\le l$.
Conjugation by $H$ interchanges the two ranges. Keeping
just these two orthogonal components gives
\[
  h^2\ge\|D-HDH\|_2^2
        \ge2\|D_0-HD_1H\|_2^2
        \ge2(\|D_0\|_2-\|D_1\|_2)^2 .
\]
Consequently
\[
         \|D-QD\|_2^2=\|D-ED\|_2^2+\|D_0\|_2^2
                                      \le l^2+(l+h/\sqrt2)^2 .
\]
The projections $Q$ for the $N$ sites commute and their
product is $D\mapsto I_s\otimes(\tr_{\C^s}D/s)$.
The squared error for the product is at most the sum
of the separate squared errors, by successively applying
the projections and using orthogonality. Passing to the
balanced limit gives
\[
                     n(F')-\lambda^2
                           \le N\big(l^2+(l+h/\sqrt2)^2\big).
\]

\paragraph{Returning to the original flag.}
Let $Z$ be the flag on $\C^s\otimes A$ giving weight
$\lambda_j$ on the successive quotients of the filtration
$\C^s\otimes B_j$. Then
\[
    P(F,Z)=n(Z)=\frac{\sum_j D_j\lambda_j^2}{\sum_jD_j},
    \qquad
    d_2(F,Z)^2=\frac{\sum_jD_j(n(F_j)-\lambda_j^2)}{\sum_jD_j}.
\]
For the first equality take the successive differences of
$\dim(F(t)\cap(\C^s\otimes B_j))$ in $j$. They give the
dimensions of $F_j(t)$, whose means are $\lambda_j$. Thus
the joint product moment is the displayed sum. The second
identity follows by additivity of second moments.

On the two-index array, repeating $Z$ along either index
gives the same flag $Z_*$. Both $F_{\rm row}$
and $F_{\rm col}$ have distance $d_2(F,Z)$ to $Z_*$.
We prove the triangle inequality for $d_2$. Given any three
finite flags $F_1,F_2,F_3$, choose a single basis splitting
$F_1,F_2$. Such a basis is obtained on their increasing
steps $U_i,V_j$ by choosing complements in $U_i\cap V_j$
to the sums of $U_{i-1}\cap V_j$ and $U_i\cap V_{j-1}$.
Induction on $i+j$ works since those two spaces intersect
in $U_{i-1}\cap V_{j-1}$. Now take the pivot sets of
the steps of $F_3$ in this ordered basis as in
Lemma~\ref{lem:simultaneousjump}. These nested sets define
a coordinate flag $F_3'$ with the same dimensions. For
each coordinate subspace, the intersection dimension with
a step of $F_3$ is at most that with the step of $F_3'$,
since the pivots of an intersection belong to both pivot
sets. Consequently
$d_2(F_i,F_3')\le d_2(F_i,F_3)$ for $i=1,2$.
The three coordinate flags satisfy the triangle inequality
by the Euclidean triangle inequality for the weights in
that basis. This proves the desired inequality with $F_3$
as the intermediate flag.
Applying it with $Z_*$ gives
$d_2(F_{\rm row},F_{\rm col})^2\le4d_2(F,Z)^2$.
The estimates on the pieces prove
\eqref{eq:boundedflagdisplacement}.
\end{proof}

\subsection{Finite tests for a putative realization by matrices}\label{sec:r12_finite}
\sectionopening{In this subsection, we correct approximate inclusions by
the sums in \eqref{eq:flagrepair}. This allows us to compare
Theorems~\ref{th:flagband} and~\ref{th:volumeflag} when
the indicated finite sets of ranks admit simultaneous
approximation.}

Assume $l,h$ are positive integers and $C$ is a positive
integer bounding the flag as above. For a positive integer
$k$ take times $a_i=i/k$, $-Ck\le i\le Ck$, using the
full and zero spaces at the endpoints. Use the left values
on the successive open subintervals to define a step flag.
It obeys the same inclusions since the shifts are multiples
of the mesh. The integrals defining its displacement converge
to the indicated integrals for the original flag, by the
same monotone sums as in \eqref{eq:flagmetrics}.

Suppose the ranks of these finite configurations can be
approximated simultaneously, to arbitrary accuracy for
each mesh, by ordinary characteristic-zero dimensions with
any finite auxiliary multiplicities. Precisely, include
the normalized ranks of the steps, their sums with the
neighboring steps and their sums with the required operator
images at the shifted levels. Include also all ranks of
sums of a step of $F_{\rm row}$ and a step of $F_{\rm col}$.
We may take the two
endpoint spaces full and zero in the approximants, since
the change in rank is bounded by their distance to the
corresponding endpoint. For this last assertion and below,
taking a sum with a fixed group or applying a linear map
cannot increase distance. For a nested pair the new
dimension difference is bounded by the original one by
the quotient map. The general assertion follows by passing
through the intersection.

Write $X_i$ for the approximating subspaces. Make the
inclusions exact by replacing $X_i$ with
\begin{equation}\label{eq:flagrepair}
        \widehat X_i=
        \sum_{\substack{j\ge i,\ w\\ j-k\ell(w)\ge i}} w X_j
                 \qquad(-Ck<i<Ck),
\end{equation}
where $w$ runs over words in the tested matrices, including
the identity of length zero, and $\ell(w)$ is the sum of the
lengths. Keep the endpoints fixed and extend constantly past
them. The sum is finite since all nonempty words have
positive integer length. The spaces are decreasing and the
shift inclusions hold by concatenation. For a fixed mesh
each repaired space differs in rank from the old space by
a quantity tending to zero. Indeed use the directed error
$r(Z+Z')-r(Z')$ of containment in $Z'$. It satisfies the
triangle inequality, is contracted under linear maps by
the image dimension estimate and is subadditive in $Z$
by adjoining one summand at a time. The measured errors
of the generating inclusions tend to zero. Those of any
word followed by a descent in the index are at most the
sum of the corresponding errors along the path. Summing
over the fixed finite list gives the assertion. Repetition
with normalized ranks therefore changes the ranks of sums
on the array by a quantity tending to zero.
Modularity recovers the intersection ranks. Applying
Theorem~\ref{th:flagband} and taking first the approximation
limit and then the mesh limit proves the same bound on
the original displacement.

An analogous bound holds for the ranks \eqref{eq:discimage}.
Take a bounded flag of finitely generated submodules over
$\mathcal O/t\mathcal O$ of the indicated tensor shape,
satisfying the exact inclusions. Normalize by the number
of coordinates. For sums use concatenated generators and
compute intersection ranks as the two ranks minus the sum
rank. This agrees with length over discrete valuation rings.
At a fixed mesh and fixed multiplicity the squared displacement
of the sampled flag is bounded by the last, rational bound
in \eqref{eq:boundedflagdisplacement} plus $v(D_k)/v(t)$
for some positive integer $D_k$ independent of the ring,
$t$ and the flag. To prove this, take a square variable
matrix of generators in each interior position and apply
\eqref{eq:flagrepair} as a polynomial construction, with
the actual identity and zero matrices at the endpoints.
The sums in \eqref{eq:flagrepair} are concatenations.
The repaired sequence is a flag satisfying the inclusions
for arbitrary entries. The squared displacement at this
mesh is a rational linear combination of the matrix ranks
in \eqref{eq:discimage}, by integration on the rectangles
and modularity. Include the constant term by the rank
of $I_1$. Over a discrete valuation ring containing $\Q$
the coefficient field argument in
Corollary~\ref{cor:commutativeobstruction} realizes this as
an ordinary flag with enlarged multiplicity, so
Theorem~\ref{th:flagband} applies. Clear denominators and
use Theorem~\ref{th:integertransfer}. Any exact flag with
the given multiplicity is produced unchanged on the mesh
by using its own generators, which can be taken square by
diagonal elimination.

In particular in residue characteristic zero the error
vanishes for every mesh, with arbitrary finite multiplicity.
The passage to a bounded continuous parameter uses the
monotone-sum argument also in this case. For example, for
finitely generated submodules $X\subseteq X'$ and $Z$ the
rank function obtained from the minors satisfies
\[
 0\le r_t(X'+Z)-r_t(X+Z)\le r_t(X')-r_t(X).
\]
Here ranks are in free-coordinate units. The first inequality
is monotonicity by expansion. For the second, present $X'$
by generators of $X$ and additional columns. The inequality
for arbitrary such matrices follows by
Theorem~\ref{th:integertransfer} from the discrete
characteristic-zero case. This gives the required monotonicity
of the intersection ranks computed by subtraction.
At growing residue prime or depth with fixed multiplicity
one can instead take the limit first on each fixed mesh.
For discrete quotients the approximation by the mesh is
uniform in the flag since all normalized ranks lie between
zero and one and the errors in the monotone sums are
bounded by a constant depending only on $C$ times the mesh.

\paragraph{An explicit choice with small word mass.}
For $n\ge1$ put $m=2^n$ and
$M=2^{\lceil\log_2(16n)\rceil}$. Use the $M$ single
signs from Proposition~\ref{prop:twomatrices} with
length $l=\log_2 M+3$, the Walsh matrix with length $h=3$,
and all $m^2$ matrix units with length $2n+3$.
For a set of matrices with assigned lengths, the
word mass is $\sum_{(g,a)}2^{-a}$ over the distinct pairs $(g,a)$ of
an attainable matrix $g$ and a total length $a$, including
$(I,0)$. The present mass is at most
\[
       \sum_{j\ge0}
          (M 2^{-l}+2^{-h}+m^2 2^{-(2n+3)})^j=8/5
\]
by counting all words before identifying repeats.

On $N$ tensor sites use the copies of all these matrices
acting one site at a time with the same lengths. Their
products include every matrix unit at total length
$B=N(2n+3)$. Thus if $\pi_{\ell_g}g^\sharp\in O$ for
these individual tests, the required bound on each
matrix unit follows. Suppose also
\[
                            D\ge c nN
\]
in \eqref{eq:interchangepositive} with $c>0$ independent
of $n,N$. If the finite rank approximations above were
available for arbitrarily small $\delta$ in
Theorem~\ref{th:volumeflag}, we would have
\[
             2cnN\le4N\big(l^2+(l+9/4)^2\big).
\]
Since $l=O(\log(n+1))$, this fails for all sufficiently
large $n$, uniformly in $N$. The argument uses the word
mass of the list on one site only. No uniform mass bound
on the larger list is needed for this deduction.

Accordingly a positive volume theorem with this growth
would have to allow ranks outside these approximation
classes. The calculation by itself does not decide
existence of the volumes. It shows why
approximating the ranks simultaneously by finite matrices
can lose the intended conclusion even though many of the
algebraic rank identities hold in both settings.

\section{From matrix weights to simultaneous volumes}
\label{sec:costvolume}
\sectionopening{In this section, we deduce the volume hypotheses of
Section~\ref{sec:layerflag} from Hypothesis~\ref{hyp:bitprice}.
Theorem~\ref{th:costvolume} gives the lower bound
\eqref{eq:volumegain} at the trivial absolute value and
the simultaneous comparisons
\eqref{eq:volumeproduct}--\eqref{eq:volumelimit} at the other places.}

We follow \emph{constantterm}'s method of interchanging
blocks, successively doubling the number of coordinates,
and selecting extremal volumes at the places. We give the
details of the construction of additive ranks and the
metric inequalities on permutations.

\subsection{Coefficients, orders and matrix weights}\label{sec:r12_orders}
\sectionopening{In this subsection, we define the orders on the matrix
ring and the weights used in Hypothesis~\ref{hyp:bitprice}.
The two inequalities in \eqref{eq:pricecover} compare these
weights at different places.}

Use the axiom of choice in its well-ordering form.
Here and below an ultrafilter on a set is a proper
filter containing either a set or its complement for
each subset. A collection with the finite intersection
property extends to an ultrafilter. Indeed well-order
all subsets and adjoin each one when the property persists.
At limit stages take the union. Every discarded subset has
complement containing a finite intersection of retained
sets. Closing under finite intersections and supersets
therefore suffices. A bounded real family has a unique
limit along an ultrafilter, by nested bisection of a
closed interval containing the family, taking a half whose
inverse image belongs to the filter. In particular a
product of closed bounded real intervals is compact in the
topology of coordinate convergence. For any closed sets
with the finite intersection property, extend the family
to an ultrafilter on the product and take the limits
coordinatewise. Every neighborhood testing finitely many
coordinates belongs to the filter, so the point lies in
all the closed sets. We will use this argument also for
closed subsets of such products.

Fix a field $K$ of characteristic zero and a unital
associative ring $A$. A coefficient system consists of
an ultrafilter $\mathcal U$ on the positive integers,
positive scales $H_\nu\in\Z$ tending to infinity along
$\mathcal U$, and maps
\[
          a\mapsto a_\nu\in\operatorname{Mat}_{d_\nu}(K)
                           \qquad(a\in A).
\]
On a set belonging to $\mathcal U$ one has
$1\le d_\nu\le H_\nu^L$ for a fixed integer $L$.
They preserve $1$, addition and multiplication along
$\mathcal U$, meaning that for each case of each
identity the equality holds on a set in the ultrafilter.
No faithfulness is assumed. For an absolute value $w$ on
$K$ write $a\in S_w(b)$ if for every $b'>b$ one has
\[
                 \max_{i,j} w((a_\nu)_{ij})
                            \le \exp(b'H_\nu)
\]
along $\mathcal U$. For the trivial absolute value $0_*$
this means either $b\ge0$ or $a_\nu=0$ along $\mathcal U$.
For every $w$, zero lies in all $S_w(b)$ and every fixed
integer lies in $S_w(0)$, by the identities on fixed
elements. In the zero case use $0+0=0$.

Take a nonempty finite list of absolute values $w_p$,
$p\in\mathcal P$, satisfying these two conditions.
\begin{enumerate}
\item For every $p$ and $a\in A$ there is a finite $b$
with $a\in S_{w_p}(b)$.
\item There is a unital subring $R_0\subset K$ with
$\prod_p w_p(x)\ge1$ for all $0\ne x\in R_0$, such that
for each fixed $a$ the entries of $a_\nu$ are in $R_0$
along $\mathcal U$.
\end{enumerate}
We call such a list a cover. Its second condition will
be used only in specifying the quantitative hypothesis.

Let $J$ be a nonempty finite set of size $s$ and $T$
a family of pairs $(g,\ell_g)$ of integer matrices on $J$
and nonnegative integral lengths. A matrix may occur with
several lengths. For a word, multiply the matrices and add
their lengths. As in \S\ref{sec:flagband} the word
mass sums $2^{-a}$ over distinct attainable pairs $(g,a)$,
including $(I,0)$. Say that $T$ spans when each matrix
unit is given by a word. In this section assume spanning.
Use the group ring
\[
       \Lambda_J=\operatorname{Mat}_J(A)[\R],\qquad
        \pi_a\pi_b=\pi_{a+b},\quad \pi_0=1 ,
\]
of finite formal sums with central symbols $\pi_a$.
Matrices over it have an additional, external pair of
indices. Integer matrices on $J$ are identified with
their images over $A$.

For $w$ among the displayed absolute values or $0_*$,
$\epsilon>0$, $q>0$, use two unital subrings
$O_{w,\epsilon,q}\subseteq D_{w,\epsilon}\subseteq\Lambda_J$.
Define $D_{w,\epsilon}$ by the generators $\pi_a B$
with all entries of $B$ in $S_w(a/\epsilon)$.
Define $O_{w,\epsilon,q}$ by the generators
\[
   \pi_a b I_J\quad(b\in S_w(a/\epsilon)),\qquad
   \pi_{q\ell_g}g\quad ((g,\ell_g)\in T).
\]
The inclusion follows from the assertion on integers.
The smaller order contains $\pi_a$ for every $a\ge0$.
Every element of the whole ring belongs to
$\pi_{-c}O_{w,\epsilon,q}$ for all sufficiently large $c$.
For a term $\pi_a b e_{ij}$ combine a word giving $e_{ij}$
with a scalar generator, using boundedness at $w$.
Then sum the finitely many terms. For $0_*$ always use
$\epsilon=1$.

\paragraph{Matrix weights.}
For orders $O\subset D$ as above, a weight $C$ assigns a
finite nonnegative real number to every finite rectangular
matrix over $\Lambda_J$, allowing empty sizes. Require
\begin{enumerate}
\item $C(I_1)\le1$. Left multiplication by a matrix over
$D$ and right multiplication by a matrix over $O$ do not
increase weight, with arbitrary compatible sizes.
\item For any rectangular $M,N$ and compatible $B$,
\[
 C(M\oplus N)\le C(M)+C(N),\qquad
 C(M\oplus N)\le C\begin{pmatrix}M&B\\0&N\end{pmatrix}.
\]
When $C(N)>0$, require $C(I_1\oplus N)\ge1+C(N)$.
\item For every $a\in\R$ and positive integer $u$,
\[
 \begin{split}
          C(\pi_a M)&=e^{-a}C(M),\\
 C\big((\pi_{\log u}M)^{\oplus u}\oplus N\big)&=C(M\oplus N).
 \end{split}
\]
\end{enumerate}
Here $\oplus$ denotes block diagonal sum. Source or target
permutations preserve weight in both directions. Hence all
matrix tests may be indexed by ordinary finite integer
intervals. Scaling forces the weight of a zero matrix to
vanish.

A system at scale $q$ consists of a weight $C$ for the
trivial absolute value and weights $C_{p,\epsilon}$ for
$w_p,\epsilon$ for every $p$ and every $\epsilon>0$,
with the same $T,q$. Require
\begin{equation}\label{eq:pricecover}
    |\mathcal P| C(M)\le\sum_p C_{p,\epsilon}(M),\qquad
    C_{p,\epsilon}(M)\le C\big(\diag(\pi_{-\epsilon b_i})M\big).
\end{equation}
For the second inequality take any $b_i\ge0$ for which
every entry $M_{ij}$ with fixed $i$ belongs to the additive subgroup
generated by the $\pi_a B$ with all coefficients $B_{kl}$
in $S_{w_p}(b_i)$ and unrestricted $a$. Such bounds exist
for every matrix. Zero bounds work on the subring of
formal sums with integer matrices as coefficients.
Call a matrix with entries in this subring short.

\subsection{The quantitative exchange condition}\label{sec:r12_condition}
\sectionopening{In this subsection, we state the lower bound
\eqref{eq:bitprice} for interchanging two factors and
formulate its consequence for volumes in
Theorem~\ref{th:costvolume}. Section~\ref{sec:raw} gives
a sufficient condition for the bound.}

For a permutation $g$ of $X\times J$, with $X$ a nonempty
finite external set, write $P_g$ for its permutation matrix
in $X$ by $X$ blocks over $\operatorname{Mat}_J(A)$. We
use $P_g e_i=e_{g(i)}$ on the full index set. If
$J=X\times J'$ let $\mathcal T_X$ denote the block matrix
of the permutation exchanging the external $X$ with this
internal factor, leaving $J'$ alone. In particular
$\mathcal T_J=(e_{ji})_{i,j\in J}$ exchanges the whole
internal index with a copy of it.

\begin{hyp}\label{hyp:bitprice}
There exists $0<c\le1$ such that for every positive integer
$Z'$ there are arbitrarily large integers $n$ for which
there is a $q>0$ with $cq^2n\le1$ and the following
uniform property. For every coefficient system as above,
every cover, every spanning $T$ of word mass at most
$Z'$ on a nonempty $J$, and every identification
$J=\{0,1\}^n\times J'$, there exists a system of weights
at scale $q$ satisfying \eqref{eq:pricecover} and
\begin{equation}\label{eq:bitprice}
            C([I_X,\mathcal T_X])\ge(1+c)2^n,\qquad
                              X=\{0,1\}^n .
\end{equation}
\end{hyp}

Here a positive constant without the upper restriction
can be decreased to one. For a family $T$ acting on a
single site $J_1$, denote by $T^{(N)}$ its copies acting
one site at a time on $J=J_1^N$ with the same lengths.

\begin{thm}\label{th:costvolume}
Assume Hypothesis~\ref{hyp:bitprice}. Let $Z$ be a
positive integer, $\ell=Z+2$, $L_0=16\ell+40$ and
choose $j\ge0$ with
\[
                    c^3 2^j\ge288 L_0^2 .
\]
Let $T$ be spanning of word mass at most $Z$ on
$J_1=\{0,1\}^{2^j}\times I$ for any nonempty finite $I$.
Fix any coefficient system and cover. For every $N\ge1$
take $T^{(N)}$ and the corresponding orders at $q=1$
on $J=J_1^N$. There is a volume $v$ for $0_*$ and
volumes $v_{p,\epsilon}$ for every $p\in\mathcal P$ and $\epsilon>0$
in the sense of \S\ref{sec:layerflag}, with the additional
property that a square left multiplier over the respective
$D$ never increases volume if the product remains full.
They satisfy for every full $M$
\begin{align}
     \frac1s\int_0^\infty
             v([I_J,\pi_t\mathcal T_J])\,dt
          &\ge \frac{25}{4608}c^3 2^j N,\label{eq:volumegain}\\
     |\mathcal P|v(M)&\le\sum_p v_{p,\epsilon}(M),
                         \label{eq:volumeproduct}\\
     v_{p,\epsilon}(M)&=v(M)\qquad(M\text{ short}),
                         \label{eq:volumeshort}\\
     \lim_{\epsilon\downarrow0}v_{p,\epsilon}(M)&=v(M).
                         \label{eq:volumelimit}
\end{align}
The integral in \eqref{eq:volumegain} has the same value
with any $v_{p,\epsilon}$ in place of $v$.
\end{thm}

The mass restriction here is on one site. The lower
bound is proportional to the number of sites, even
though all letter lengths are unchanged.

\subsection{Supporting additive ranks}\label{sec:r12_support}
\sectionopening{In this subsection, we construct an additive rank agreeing
with a given weight at one prescribed matrix
(Lemma~\ref{lem:supportingcost}). Lemma~\ref{lem:rankrow}
bounds the effect of diagonal multiplication for use in
Lemma~\ref{lem:limitvolume}.}

Call a rank for $(D,O)$ a nonnegative function $r$ on
all finite matrices satisfying the multiplier, triangular
and scaling rules for weights, with $r(I_1)=1$ and exact
addition on block diagonal sums. In particular the rule
for $u$ copies follows. For a general $d\times b$ matrix
$M$ we do not assume $r(M)\le d$.

\begin{lem}\label{lem:supportingcost}
If $C$ is a weight with $C(I_1)=1$, then for every matrix
$M_0$ there is a rank $r\le C$ with $r(M_0)=C(M_0)$.
\end{lem}
\begin{proof}
Use the commutative monoid of matrices up to independent
permutations of the two indices, with operation $\oplus$. Define
\[
         f_M(W)=C(W\oplus M)-C(W).
\]
By passing to submatrices and using subadditivity,
$0\le f_M\le C(M)$. Also $C(M^{\oplus u})=uC(M)$,
by the copies and scaling rules with the empty summand.

For a finite set $\mathcal F$ of matrices and an integer
$K_0\ge1$, average $f_M$ over all the following choices,
counting repetitions,
\[
 W=M_0^{\oplus m}\oplus\bigoplus_{B\in\mathcal F}B^{\oplus t_B},
 \qquad 0\le m<H,\quad 0\le t_B<K_0 .
\]
Take an integer $H>K_0^2(1+\sum_{B\in\mathcal F}C(B))$.
For $B\in\mathcal F$, translating $W$ by $B$ changes
the average of $f_M$ by at most $C(M)/K_0$, by telescoping
the $t_B$ coordinate. Telescoping instead in $m$, the
average of $f_{M_0}$ is at least
$C(M_0)-K_0\sum_{B\in\mathcal F}C(B)/H$. Indeed at the
upper end the weight is at least $HC(M_0)$ and at the
lower end it is at most the indicated sum before division
by $H$.

Take limits along an ultrafilter on the pairs
$(\mathcal F,K_0)$ containing all requirements that
$\mathcal F$ include a prescribed finite set and $K_0$
exceed a prescribed bound. The limits $r(M)$ have the
required upper bound and equality at $M_0$. The identity
\[
            f_{B\oplus M}(W)=f_B(W)+f_M(W\oplus B)
\]
gives additivity since the translated and untranslated
averages of $f_M$ have the same limit for fixed $B$.
More generally if
$C(W\oplus U)\le C(W\oplus V)+b$ for every $W$, subtracting
$C(W)$ and averaging gives $r(U)\le r(V)+b$.
For either multiplier rule extend the multiplier by an
identity on the coordinates of $W$. For the triangular
rule apply the weight inequality with diagonal blocks
$W\oplus M$ and $N$ and upper right block $\binom{0}{B}$.
This gives
\[
 C(W\oplus M\oplus N)\le
 C\left(W\oplus\begin{pmatrix}M&B\\0&N\end{pmatrix}\right),
\]
as required. Likewise
$f_{I_1}(W)=1$ by the unit rule for $C(W)>0$ and by
selecting $I_1$ if $C(W)=0$. The rule for copies passes
with a common summand, giving
\[
           u r(\pi_{t+\log u}M)=r(\pi_t M).
\]
The function on the right is decreasing in $t$ by the
multiplier rule, since $\pi_a\in O$ for $a\ge0$.
Writing $\varphi(t)=r(\pi_t M)$, for positive integers
$u,v$ the identity gives
\[
 \varphi(t+\log(u/v))=\varphi(t-\log v)/u
                      =(v/u)\varphi(t).
\]
Squeeze any real shift between logarithms of positive
rationals approaching it from both sides. Monotonicity
then gives $r(\pi_t M)=e^{-t}r(M)$ for every real $t$.
\end{proof}

A positive weight somewhere implies $C(I_1)=1$ by the
unit rule and subadditivity. In a system with this
property at $0_*$ the first comparison
\eqref{eq:pricecover} at $I_1$ gives
$C_{p,\epsilon}(I_1)=1$ at every place and scale.

\paragraph{Simultaneous attainment.}
For a normalized weight $C$ and a nonempty finite list of
matrices $M_1,\ldots,M_l$ one has
\begin{equation}\label{eq:c85deficit}
 \min_{r\le C}\sum_{i=1}^l\big(C(M_i)-r(M_i)\big)
 =\sum_{i=1}^l C(M_i)-C\left(\bigoplus_{i=1}^l M_i\right),
\end{equation}
where the minimum is over ranks for the same orders.
Indeed additivity gives the lower bound, and
Lemma~\ref{lem:supportingcost} applied to the block sum
attains it. Thus a single dominated rank attains $C$ on
an arbitrary family if and only if $C$ is additive on
every finite block sum from that family. Necessity follows
by domination and subadditivity. For sufficiency the ranks
dominated by $C$ form a closed subset of the compact product
$\prod_M[0,C(M)]$, since each defining identity or inequality
uses finitely many coordinates. The closed equality tests
have the finite intersection property by
\eqref{eq:c85deficit}, because every summand on the left
is nonnegative. Compactness gives the assertion.

\paragraph{Ranks of subgroups before taking a limit.}
Use the universal module of Lemma~\ref{lem:universaltest}
with $D$ in place of $\Lambda$, and with $O$ unchanged.
Thus we take products of quotients of finite free left
$D$-modules, and $Y$ is the product of the images of
the vectors over $O$. Use $X(P,S)$ with $P,S$ over $D$
and put
\[
             \rho(X(P,S))=r\binom P S-r(S).
\]
This is well-defined and monotone for \emph{all} such
presentations. The inclusion proof of
Proposition~\ref{prop:volumelattice} uses left operations
over $D$ and column operations over $O$ and thus applies
without fullness. The same block calculation gives
\[
       \rho(FX+Z)+\rho(X\cap F^{-1}Z)=\rho(X)+\rho(Z)
                    \qquad(F\text{ over }D).
\]
Indeed the new presentations in that proof also have
entries in $D$. This gives modularity, additivity on
products from the definition, and
$\rho(X)-\rho(FX)=\rho(X\cap\ker F)$ by $Z=0$.
In particular this difference is increasing under inclusion
of $X$. Here $\rho(0)=0$ and $\rho(MY^b)=r(M)$ for
every $M$ over $D$ with $b$ columns. These facts use
the vanishing of the rank of zero matrices, a consequence
of scaling.

\begin{lem}\label{lem:rankrow}
Suppose $M$ is $d\times b$ with right inverse $B$, and
$\pi_h M,\pi_h B$ have entries in $O$, with $h\ge0$.
For a rank $r$ and $F=\diag(\pi_{a_i})$, $a_i\ge0$,
one has
\begin{align}
            d e^{-h}&\le r(M)\le d e^h,\label{eq:rankbox}\\
 e^{-h}\sum_i(1-e^{-a_i})
      &\le r(M)-r(FM)\le e^h\sum_i(1-e^{-a_i}).
                         \label{eq:rankrow}
\end{align}
\end{lem}
\begin{proof}
One has
\[
           \pi_{2h}Y^d\ \subseteq X=\pi_h M Y^b
                           \ \subseteq Y^d .
\]
Indeed $(\pi_h M)(\pi_h B)=\pi_{2h} I_d$ by centrality,
and both factors preserve the corresponding powers of $Y$
since their entries lie in $O$. The three ranks
are $de^{-2h},e^{-h}r(M),d$. The decreases in rank under $F$
increase in the same order. Those of the outer terms
are $e^{-2h}\sum_i(1-e^{-a_i})$ and $\sum_i(1-e^{-a_i})$,
by additivity and scaling, and that of the middle one is
$e^{-h}(r(M)-r(FM))$. Multiplication of both chains
by $e^h$ gives the stated bounds.
\end{proof}

A direct matrix proof also
allows a different upper comparison. Put
$L_F(U)=r(U)-r(FU)$ for a left multiplier $F$ over $D$.
If $A$ has entries in $O$, then $L_F(UA)\le L_F(U)$.
Indeed the identity
\[
 \begin{pmatrix}I&0\\ F&-I\end{pmatrix}
 \begin{pmatrix}U&0\\0&FUA\end{pmatrix}
 \begin{pmatrix}A&I\\ I&0\end{pmatrix}
 =\begin{pmatrix}UA&U\\0&FU\end{pmatrix}
\]
bounds $r(UA)+r(FU)$ by $r(U)+r(FUA)$ using the
triangular rule on the right and both multiplier rules
on the left. Thus if
\[
 \pi_h I_d=MA_-,\qquad M=\pi_{-h}G A_+,
 \qquad A_-,A_+\text{ over }O,
\]
where $G$ is the block sum of $d$ copies of a single row
$g$, then for the diagonal $F$ of Lemma~\ref{lem:rankrow}
\[
 d e^{-h}\le r(M)\le d e^h r(g),\qquad
 e^{-h}S\le L_F(M)\le e^h r(g)S,\quad
 S=\sum_j(1-e^{-a_j}).
\]
The first comparison uses right multiplication alone.
The second uses the inequality for $L_F$ twice and
evaluates the two outer terms block by block by scaling.
In the lemma take $A_-=\pi_h B$, $g=(1)$ and
$A_+=\pi_h M$. Thus the unit upper factor follows from
clearing into the smaller order itself.

\subsection{Permutation length and the metric inequalities}\label{sec:r12_metric}
\sectionopening{In this subsection, we integrate the ranks attached to
permutations. The triangle inequality and the estimate for
commuting permutations in Lemma~\ref{lem:length} will be
used in Lemma~\ref{lem:r12_fixed}.}

Use for the moment only the orders at $0_*$ and any
rank for these orders at scale $q$. Every $P_g$ and its
inverse have entries in $D$, so have rank $|X|$ and act
by rank preserving maps on the subgroups just constructed.
Set for $a\ge0$
\[
 G_g(a)=\frac{r([I_X,\pi_a P_g])}{|X|}-1,\qquad
 d(g)^2=\tfrac12\int_0^\infty(G_g(a)+G_{g^{-1}}(a))\,da ,
 \qquad d(g)\ge0 .
\]
The notation $d(g)$ is local to this argument. The function
$G_g$ is decreasing, nonnegative, and at most one.
For these assertions multiply the second block of columns
by a nonnegative shift, select the first block, and
factor the concatenation through the direct sum by the
left multiplier $[I_X,I_X]$. Also
\[
               e^{-b}(1+G_g(a))\le 1+G_g(a+b)
                                      \qquad(b\ge0)
\]
by multiplying the first block at $a+b$ by $\pi_b$.
For large $t$, $\pi_t P_g$ and $\pi_t P_{g^{-1}}$
have entries in $O$, and for any such $t\ge0$ both gaps
vanish there by the right multiplier rule. Thus
$G_g(a)\le2(t-a)$ on $0\le a\le t$, by applying the
inequality with $b=t-a$ and using $1-e^{-b}\le b$.
Consequently
\begin{equation}\label{eq:cheapperm}
 \begin{split}
   d(g)&\le t
          \quad\text{if }\pi_t P_{g^{\pm1}}\text{ have entries in }O,\\
   d(g)&\ge c/2
          \quad\text{if }g^2=1,\quad G_g(0)\ge c>0 .
 \end{split}
\end{equation}
For the second assertion integrate $G_g(a)\ge c-2a$
on $[0,c/2]$.

\begin{lem}\label{lem:length}
For permutations on the same index set,
\[
      d(gh)\le d(g)+d(h),\qquad
      d(gh)^2\le d(g)^2+d(h)^2
                   \quad\text{if }gh=hg,\quad g^2=1 .
\]
\end{lem}
\begin{proof}
For $a>0$ put $F_g(a)=\pi_a P_g Y^X$, with $Y^X$
denoting a product indexed by $X$. Normalize ranks
by $|X|$, writing $\rho_*$ for the result. Use the common
top group $\sum_g P_gY^X$ at and below zero. For $b\ge a>0$
the containment $F_g(b)\subseteq F_g(a)$ follows from
$\pi_{b-a}Y\subseteq Y$, and likewise each positive term
lies in the common top. Its rank is finite
and may exceed one. We only use nonnegative jump locations
and the positive quadrant. We have
\[
    \rho_*(F_g(a))=e^{-a}.
\]
For $a,b>0$ the normalized excess of $F_g(b+a)$ over
$F_k(b)$, the rank of their sum minus that of $F_k(b)$,
equals $e^{-b}G_{k^{-1}g}(a)$. Indeed factor $\pi_b$
from the two blocks and use the left unit $P_k^{-1}$
over $D$.

For flags $A_1,A_2$ on the same top group put
\[
   P_+(A_1,A_2)=\int_0^\infty\!\!\int_0^\infty
           \rho_*(A_1(a)\cap A_2(b))\,da\,db,\qquad
   \|A_1\|^2=P_+(A_1,A_1)
\]
and use $\operatorname{dist}^2(A_1,A_2)=
\|A_1\|^2+\|A_2\|^2-2P_+(A_1,A_2)$.
For these particular flags the diagonal integrands
are $e^{-\max(a,b)}$. This also bounds the mixed
integrand by inclusion. Its integral outside $[0,L]^2$
is at most $2\int_L^\infty t e^{-t}\,dt=2(L+1)e^{-L}$.
Subtracting the mixed integrand
therefore gives the excess of the flag at the larger
argument over the one at the smaller argument, by
modularity. In detail set $u=k^{-1}g$. On the triangle
with arguments $(b+a,b)$, $a,b>0$, the difference is
$e^{-b}G_u(a)$, and on the other triangle it is
$e^{-b}G_{u^{-1}}(a)$. Both changes of variables have
absolute Jacobian one. Since the integral of $e^{-b}$ is
one, we obtain
\[
  2-P_+(F_g,F_k)=
  \int_0^\infty\big(G_u(a)+G_{u^{-1}}(a)\big)\,da
  =2d(u)^2 .
\]
Here $2$ is the common squared norm. The distance formula
therefore gives
\begin{equation}\label{eq:lengthmetric}
         \operatorname{dist}^2(F_g,F_k)=4d(k^{-1}g)^2 .
\end{equation}

\paragraph{Two elementary flag inequalities.}
Take finite step flags $A,B$ given by increasing chains
$A_i,B_j$ from zero to the common top, with decreasing
weights $x_i,y_j\ge0$ on the successive steps, allowing
weight zero. Define the sum flag by
\[
              (A+B)(t)=\sum_{x_i+y_j\ge t} A_i\cap B_j.
\]
For a downward closed set of pairs $(i,j)$ the rank of
the corresponding sum equals the sum over these pairs
of the mixed rectangle differences of
$\rho_*(A_i\cap B_j)$, as in \eqref{eq:flagmetrics}.
In fact adjoin one maximal corner $(i,j)$ to the set
with this corner removed. The preceding sum lies in
$A_{i-1}+B_{j-1}$. Its intersection with $A_i\cap B_j$
equals
\[
               (A_{i-1}\cap B_j)+(A_i\cap B_{j-1}),
\]
since the latter is contained in the preceding sum and
a decomposition in $A_{i-1}+B_{j-1}$ of an element of
$A_i\cap B_j$ already has the indicated memberships.
Modularity gives the rectangle difference.
It follows by summing $(x_i+y_j)^2$ against these
nonnegative differences that
\[
                \|A+B\|^2=\|A\|^2+\|B\|^2+2P_+(A,B).
\]
For a third flag $C$ we also have
\[
             P_+(A+B,C)\ge P_+(A,C)+P_+(B,C).
\]
Indeed, intersect each chain first with $C(b)$ and
apply the same calculation inside $C(b)$, summing
$x_i+y_j$ against the new rectangle differences.
The sum formed inside $C(b)$ lies in $(A+B)(t)\cap C(b)$.
Integrate first over $t$ and then over $b$.

The squared distance is nonnegative by using $(x_i-y_j)^2$
against the rectangle differences. Multiplying all
weights by a nonnegative scalar has the evident effect
on the pairing by change of variables. Expanding the
squared distance from $(1-u)A+uC$ to $B$, for $0<u<1$,
therefore gives
\[
  0\le (1-u)\operatorname{dist}^2(A,B)+u\operatorname{dist}^2(B,C)
                         -u(1-u)\operatorname{dist}^2(A,C).
\]
Divide by $u(1-u)$ and take $u$ proportional to
$\operatorname{dist}(A,B)$ in the ratio of the two
successive distances, using limits in the zero cases.
This proves the triangle inequality. Expanding the squared
distance between $A+C$ and $B+D'$ and applying the
pairing inequality twice gives
\[
 \begin{split}
 \operatorname{dist}^2(A,C)+\operatorname{dist}^2(B,D')
      \ \le\ &\operatorname{dist}^2(A,B)+\operatorname{dist}^2(B,C)\\
             &+\operatorname{dist}^2(C,D')+\operatorname{dist}^2(D',A).
 \end{split}
\]

Both inequalities pass to $F_g$ by truncation and mesh
approximation. Indeed the integrands of each pairing
are bounded by $e^{-\max(a,b)}$, with integral outside
$[0,L]^2$ at most $2(L+1)e^{-L}$. Inside that square
each is decreasing in both arguments, so the difference
of the upper and lower sums on a mesh of size $\eta$ is
at most $2L\eta$ times the top rank, by telescoping in
each variable. Explicitly take each flag at right
endpoints on $(0,L]$, zero above $L$, and the common top
at zero. These finite flags realize the lower sums for
all pairs on the same grid. The pairing error is at most
$2L\eta$ times the top rank plus $2(L+1)e^{-L}$, which
tends to zero for $L\to\infty$ and $L\eta\to0$.

Use the triangle for $1,g,gh$ in \eqref{eq:lengthmetric},
recalling $d(u)=d(u^{-1})$ by definition. For the
quadrilateral $1,g,gh,h$, division by four gives
\begin{equation}\label{eq:c87quad}
 d(gh)^2+d(g^{-1}h)^2
 \le d(g)^2+2d(h)^2+d(h^{-1}gh)^2 .
\end{equation}
Indeed the third side joins $gh$ to $h$ and thus
contributes the conjugate term. If $g,h$ commute this
term is $d(g)^2$. If also $g^2=1$ the two terms on
the left agree, giving the asserted bound. No invariance
under arbitrary conjugation is needed.
\end{proof}

\paragraph{Changing the external index.}
A permutation acting only on the external index has
length zero by \eqref{eq:cheapperm} with $t=0$.
Multiplying by it on either side preserves length by the
triangle inequality in both directions. Adding any unused
nonempty external factor preserves length, by direct sum
additivity and the normalization by $|X|$.
Suppose $J=K_1\times J'$ and $g$ acts on $X\times K_1$
alone, without dependence on $J'$. Its length is at most
twice that of the exchange of $K_1$ with a copy of itself.
In fact adjoin the external copy and conjugate $g$ by
the exchange. The conjugate is external and thus has
length zero. Apply the triangle inequality to the
expression of $g$ using the conjugate and the two exchanges.

\subsection{Passing from many binary coordinates to a fixed site}\label{sec:r12_fixed}
\sectionopening{In this subsection, we pass from a factor of varying
size to $N$ copies of a fixed set. Lemma~\ref{lem:r12_fixed}
gives the bound \eqref{eq:fixedgain}, proportional to $N$
after division by $q^2$.}

Put $m=2^j$ and $B=\{0,1\}^m$.

\begin{lem}\label{lem:r12_fixed}
Under the hypotheses of Theorem~\ref{th:costvolume}, for
arbitrarily small $q>0$ there are systems of weights on
$J=(B\times I)^N$ with a rank $r\le C$ for the trivial
absolute value such that the full exchange $\mathcal T_J$ satisfies
\begin{equation}\label{eq:fixedgain}
                    d(\mathcal T_J)^2
                         \ge c^3 q^2 mN/1152.
\end{equation}
\end{lem}
\begin{proof}
Here and below the exchange matrix and the permutation
it represents are denoted by the same symbol.

Apply the hypothesis with $Z'=(4Z)^N$ and take $n\ge mN$
arbitrarily large among the admissible integers.
The corresponding $q$ tends to zero since $cq^2n\le1$.
Choose $k\ge0$ and $R$ so that
\[
         2^k mN\le n< 2^{k+1}mN,\qquad R=2^{k+1}.
\]
Enlarge one site to $B^{\{0,1\}^{k+1}}\times I$.
Index the $R$ copies of $B$ at a site by
$x\in\{0,1\}^{k+1}$. The original generators act on the
copy at $x=0$ together with $I$. For $0\le i\le k$ add
the permutation $x\mapsto x+e_i$ (modulo two) of length
$i+\ell$, acting trivially on $I$.

These generators span. Conjugate old words for matrix units
by products of the new translations to obtain a matrix unit on
any one copy of $B$ together with $I$. Multiply one per
copy, choosing matching intermediate indices on $I$,
to obtain any matrix unit on the enlarged site.
Indeed, enumerate the copies from $1$ to $R$. In the
$r$-th factor take the prescribed unit on that copy
tensored with $e_{u_{r-1},u_r}$ on $I$ and identities
elsewhere. The product in increasing order has the
desired unit $e_{u_0,u_R}$ on $I$ for any choice of
the intermediate indices.
The new generators contribute $\sum_{i=0}^k 2^{-i-\ell}
\le 2^{1-\ell}$. A word with $u$ new generators consists
of these generators alternating with $u+1$ old words.
Counting old words by their distinct pairs bounds the
new word mass by
\[
                Z\sum_{u\ge0}(Z2^{1-\ell})^u\le 2Z ,
\]
since $Z\le2^Z$. On taking $N$ sites the mass is at most
$(2Z)^N$, since different sites commute and each resulting
pair is determined by a tuple of pairs on individual sites.
Spanning persists by multiplying the units one site at a
time. The enlarged family therefore satisfies the assumed
mass bound.

Choose $n$ of the $RmN$ coordinates to identify a factor
$\{0,1\}^n$. Obtain the system for this identification and
use Lemma~\ref{lem:supportingcost} to attain the weight in
\eqref{eq:bitprice}. This is possible because that weight
is positive, giving unit weight one. For this rank the
exchange of the factor $\{0,1\}^n$ has length at least $c/2$
by \eqref{eq:cheapperm}.

Take an external copy of the full array of $B$'s. Let
$P_i$ exchange the internal and external $B$'s on every
site at the indices $x$ supported on the first $i$
coordinates, $0\le i\le k+1$. Put $d_i=d(P_i)$.
Let $d$ be the exchange length for the entire distinguished
index $(B\times I)^N$ using $x=0$ and the internal
$I$ at every site. The comparison on external indices gives
\[
                  c/2\le 2d_{k+1},\qquad d_0\le 2d .
\]
Indeed the first comparison acts only on the factor of
all $B$'s and the second acts only on the distinguished
index, in both cases allowing external coordinates.

Let $U_i$ translate $x$ by $e_i$ in both arrays at every
site. The external part has length zero. The single-site
internal translations commute, are involutions, and their matrices after
a shift $q(i+\ell)$ belong to the right order by construction.
Thus by Lemma~\ref{lem:length} and \eqref{eq:cheapperm}
one has $d(U_i)\le q\sqrt N(i+\ell)$. The two involutions
$P_i$ and $U_i P_i U_i$ exchange disjoint sets of indices, and
their product is $P_{i+1}$. Hence
\[
 \begin{split}
          d_{i+1}^2
             &\le d_i^2+(d_i+2d(U_i))^2,\\
          d_{i+1}
             &\le\sqrt2\big(d_i+2q\sqrt N(i+\ell)\big).
 \end{split}
\]
The second line bounds both squares by the larger one.
Divide by $2^{(i+1)/2}$ and sum from $i=0$ to $k$.
With $x=2^{-1/2}$ we have
\[
 2\sum_{i\ge0}x^i(i+\ell)
 =\frac{2x}{(1-x)^2}+\frac{2\ell}{1-x}
 =(8+6\sqrt2)+(4+2\sqrt2)\ell\le L_0/2 .
\]
It follows that
\[
 c/2\le2\sqrt R\,(2d+q\sqrt N L_0/2),\qquad
 R\le\frac{2n}{mN}\le\frac{2}{cq^2mN}.
\]
Consequently
\[
 2d\ge q\sqrt N\left(\sqrt{c^3m/32}-L_0/2\right).
\]
By the choice of $j$ the square root is at least $3L_0$.
The parenthesis thus retains at least five sixths of
the square root. In particular
\begin{equation}\label{eq:c88gain}
 d^2\ge\frac{25}{4608}c^3q^2mN
       \ge\frac{1}{1152}c^3q^2mN .
\end{equation}

Finally embed the original matrix ring into the enlarged
one by acting as the identity on all unused copies,
sending $\pi_a$ to $\pi_a$. On coefficients this only
repeats entries and inserts zeros. Both orders and the
coefficient bounds are preserved in the required
direction, since all original generators act on the
distinguished index. Pull back the system of weights and
the rank along this embedding, applying it entrywise
to each external matrix. This preserves every weight and
rank rule as well as \eqref{eq:pricecover}. The original
exchange becomes exactly the distinguished exchange.
This proves \eqref{eq:fixedgain}.
\end{proof}

\subsection{The limit on full matrices}\label{sec:r12_limit}
\sectionopening{In this subsection, we take the limit of the differences
\eqref{eq:ranklinear} as the scale tends to zero.
Lemma~\ref{lem:limitvolume} gives compact convex sets of
volumes. At the trivial absolute value we deduce
\eqref{eq:maxdelta} from Lemma~\ref{lem:r12_fixed}.}

Choose systems just constructed along a sequence
$0<q_i\le1$ tending to zero, with respective weights
$C_i,C_{i,p,\epsilon'}$. Use one ultrafilter on the
positive integers containing every cofinite set.
Let $\sigma_q$ replace every $\pi_a$ by $\pi_{qa}$.
It is a ring automorphism. It sends both orders at
$q=1$ for $(w_p,\epsilon)$ to the corresponding orders
at $q$ for $(w_p,q\epsilon)$, since $qa/(q\epsilon)=a/\epsilon$.
It also sends the orders at $0_*$ and scale one to the
orders at $0_*$ and scale $q$, by the description of
$S_{0_*}$. Short matrices remain short.

For the trivial absolute value take any sequence of
ranks $r_i\le C_i$ for the indicated orders. For each
fixed $p,\epsilon$ the analogous sequences use ranks
dominated by $C_{i,p,q_i\epsilon}$ for the corresponding
orders. The trivial weight $C_i$ has unit value one because
it dominates the normalized rank in \eqref{eq:fixedgain}
and $C_i(I_1)\le1$. Each local weight also has unit
value one. Indeed the first inequality in \eqref{eq:pricecover}
on $I_1$ gives an average at least one and each summand
is at most one. Thus Lemma~\ref{lem:supportingcost} applies
at every stage and place. For a full $d\times b$ matrix $M$ put
\begin{equation}\label{eq:ranklinear}
         V_i(M)=\frac{r_i(\sigma_{q_i}M)-d}{q_i}.
\end{equation}
In each case take the coordinatewise ultrafilter limits
of all such choices of ranks, and then their closure
for coordinate convergence. Denote the resulting sets by
$\mathcal V_0$ and $\mathcal V_{p,\epsilon}$, respectively.

\begin{lem}\label{lem:limitvolume}
Each of these is a nonempty compact convex set of volumes
for the respective orders at $q=1$, satisfying the left
multiplier assertion of Theorem~\ref{th:costvolume}.
At any fixed full matrix $M$ the maximum value on the
set is the ultrafilter limit of \eqref{eq:ranklinear}
with the relevant weight in place of $r_i$. This maximum
is attained before taking the closure. More generally, on
any prescribed countable list of full matrices, the values
of any one volume in the closure are realized by a single
sequence of dominated ranks along the same ultrafilter.
\end{lem}
\begin{proof}
For fixed $M$ choose a right inverse and clear both
matrices into the smaller order at scale one by $\pi_h$
with $h\ge0$. After applying $\sigma_{q_i}$ the
clearing shift is $q_i h$. Thus \eqref{eq:rankbox}
bounds \eqref{eq:ranklinear} between $-dh$ and
$d h e^h$, by the mean value theorem. This gives all
the limits and compactness of their closure by the
product argument above. Convex combinations of dominated
ranks are dominated ranks, giving convexity, also after
closure.

For nonnegative shifts $a_j$ on the target coordinates of $M$, apply
\eqref{eq:rankrow} with shifts $q_i a_j$ and clearing
parameter $q_i h$. After division by $q_i$ the bounds
both tend to $\sum_j a_j$. More precisely, with $q=q_i$,
\begin{equation}\label{eq:c86rate}
 \left|V_i(M)-V_i(\diag(\pi_{a_j})M)-\sum_j a_j\right|
 \le q e^{qh}\sum_j(ha_j+a_j^2/2).
\end{equation}
Indeed the two bounds are sums of integrals of
$e^{q(\pm h-t)}$ over $0\le t\le a_j$. The difference
of each integrand from one is bounded in absolute value
by $q e^{qh}(h+t)$ by the mean value theorem.
The estimate is uniform in the chosen ranks.
The limiting volume decreases
by exactly this amount. This also gives arbitrary real
shifts by comparing two nonnegative changes starting
from appropriately shifted coordinates. The unit rule,
left multiplication with unchanged target size, right
multiplication, triangular and direct sum rules pass to
the limit since the target sizes cancel and the orders
are respected. General elementary additions on the left
follow by clearing the receiving coordinate as
in \S\ref{sec:layerflag}. These are closed conditions,
so hold on the closure. Finally at each $i$ use
Lemma~\ref{lem:supportingcost} on $\sigma_{q_i}M$.
The chosen rank equals the weight on this matrix. Its
sequence has a limit in every coordinate by the bounds
above. At $M$ it thus attains the upper bound given by
the weight, which holds on the closure by continuity of
coordinate evaluation. The choice can depend on $M$.

To prove the countable assertion, fix a volume $w$ in the
closure and list the tests as $M_1,M_2,\ldots$, allowing
repetitions for a nonempty finite list. For each $n$ choose
a sequence of ranks with limiting values within $1/(2n)$
of $w$ on the first $n$ tests. Write $V_i^{(n)}$ for
\eqref{eq:ranklinear} on this sequence. The set
\[
 E_n=\{i:\max_{1\le j\le n}
       |V_i^{(n)}(M_j)-w(M_j)|<1/n\}
\]
belongs to the ultrafilter. At $i$ use the rank from the
sequence with largest $n\le i$ such that $i\in E_n$, or
from the first sequence if there is none. On $E_N\cap
\{i\ge N\}$ the selected index is at least $N$ and the
first $N$ errors are less than $1/N$. This proves the
assertion. It does not require a single rank to maximize
different coordinates simultaneously.
\end{proof}

There is also a criterion for joint maximization after
rescaling. Write $C_i'$ for the relevant stage weight
and $m(M)$ for the coordinate maximum in the chosen set
of volumes. For full matrices $M_1,\ldots,M_l$,
\begin{equation}\label{eq:c85scaled}
 \sum_j m(M_j)-m\left(\bigoplus_j M_j\right)
 =\lim_{\mathcal U}
 \frac{\sum_j C_i'(\sigma_{q_i}M_j)
       -C_i'\left(\bigoplus_j\sigma_{q_i}M_j\right)}{q_i},
\end{equation}
where $\mathcal U$ here denotes the ultrafilter on the
stage indices. This follows from Lemma~\ref{lem:limitvolume}
since target counts cancel. The left side is the minimum
total shortfall from the individual maxima, by maximizing
at the full block sum and using additivity of volumes.
Thus a common maximizing volume exists on a family precisely
when the right side vanishes on every finite list from it,
by the same compactness argument as for \eqref{eq:c85deficit}.
For a countable family the common values can then be attained
as limits of a single sequence of ranks. Only the scaled
deficits need tend to zero along the ultrafilter.

On $\mathcal V_0$ the function
\[
        \Delta(v)=\frac1s\int_0^\infty
                      v([I_J,\pi_t\mathcal T_J])\,dt
\]
is continuous. Indeed for \eqref{eq:ranklinear} the
normalized integrand is $G_{\mathcal T_J}(q_i t)/q_i$,
using the rank at stage $i$. Let $B_0\ge1$ bound the
lengths of words for all matrix units in the fixed family
$T^{(N)}$. By the proof of \eqref{eq:cheapperm} the
integrand is decreasing, nonnegative and bounded by
$2(B_0-t)_+$. Indeed $\pi_{q_i B_0}e_{jk}$ belongs to
the smaller order for every matrix unit $e_{jk}$, by
padding its word with a nonnegative shift. Moreover for $u\ge0$, writing $G$ for
the gap at stage $i$, we have
\[
 0\le \frac{G(q_i t)-G(q_i(t+u))}{q_i}
 \le (1+G(q_i t))\frac{1-e^{-q_i u}}{q_i}\le 2u
\]
by the shift inequality preceding \eqref{eq:cheapperm}.
These properties pass to limits and closure since each
test involves at most two coordinates.
Upper and lower sums with $h$ equal subintervals of
$[0,B_0]$ differ by at most $2 B_0^2/h$ uniformly.
They are continuous functions of finitely many coordinates.
This proves continuity and permits passing the ultrafilter
limit under the integral. More explicitly, take at every
stage the distinguished rank of \eqref{eq:c88gain} after
restriction. For its limiting volume $v_*$ the lower and
upper sums at each fixed $h$ bound both $\Delta(v_*)$
and the ultrafilter limit of the stage integrals. Letting
$h$ tend to infinity proves equality. Since the exchange
is an involution, substitution $a=q_i t$ gives
\begin{equation}\label{eq:maxdelta}
 \max_{v\in\mathcal V_0}\Delta(v)\ge\Delta(v_*)
 =\lim_{\mathcal U}\frac{d_i(\mathcal T_J)^2}{q_i^2}
 \ge\frac{25}{4608}c^3 2^j N ,
\end{equation}
where $d_i$ denotes the length for the restricted rank.
This part used only the rank at the trivial absolute
value.
\subsection{Simultaneous comparison at the other places}\label{sec:r12_other}
\sectionopening{In this subsection, we use Lemma~\ref{lem:costdomination}
to compare the volumes simultaneously on all full matrices.
Successive maximization then gives the equalities on short
matrices and the convergence in Theorem~\ref{th:costvolume}.}

\begin{lem}\label{lem:costdomination}
Fix $\epsilon>0$.
\begin{enumerate}
\item For each $v\in\mathcal V_0$ one can choose
$w_p'\in\mathcal V_{p,\epsilon}$ simultaneously so that
\[
                 |\mathcal P|v(M)\le\sum_p w_p'(M)
                         \qquad\text{for every full }M.
\]
\item For each $p$ and $w'\in\mathcal V_{p,\epsilon}$
there is $y\in\mathcal V_0$ such that
\[
                  w'(M)\le y(M)+\epsilon\sum_i b_i
\]
for every full $M$ and every admissible choice of the
nonnegative bounds $b_i$ at $p$ in \eqref{eq:pricecover}.
\end{enumerate}
\end{lem}
\begin{proof}
We use the following separation argument. On a compact
convex set let a family of continuous affine functions
be closed under addition. If every function is somewhere
nonnegative then they are simultaneously nonnegative
at some point. Indeed otherwise finitely many already
have no such point. Their joint image $E$ is a compact
convex subset of $\R^k$ disjoint from the nonnegative
orthant. Choose $x\in E$ minimizing
$\sum_i(\min(x_i,0))^2$ and put $a_i=\max(-x_i,0)$.
Differentiating from $x$ toward any $y\in E$ gives
$a\cdot y\le a\cdot x=-\|a\|^2<0$. By compactness
one can approximate the $a_i$ by nonnegative rational
numbers with strict negativity preserved on $E$.
Clearing denominators gives an everywhere negative
sum of family members, a contradiction.

For part one take the differences of the right and left
sides on $\prod_p\mathcal V_{p,\epsilon}$. For part two
take the corresponding differences on $\mathcal V_0$,
indexing them also by the coefficient bounds. The differences
are closed under addition by direct sums and concatenation
of the bounds. It remains to verify each single inequality
with the varying side maximized.

Write $m_0(M)$ and $m_{p,\epsilon}(M)$ for the respective
coordinate maxima of Lemma~\ref{lem:limitvolume}. For a
full matrix with $d$ rows put
$M_b=\diag(\pi_{-\epsilon b_j})M$, also full since the
diagonal is invertible. The coefficient bounds are
unchanged by $\sigma_{q_i}$ since the exponents in the
row test are unrestricted. At local scale $q_i\epsilon$
the comparison matrix on the trivial side is exactly
$\diag(\pi_{-q_i\epsilon b_j})\sigma_{q_i}M=\sigma_{q_i}M_b$.
Consequently \eqref{eq:pricecover} gives
\begin{align*}
 |\mathcal P|\frac{C_i(\sigma_{q_i}M)-d}{q_i}
 &\le\sum_p\frac{C_{i,p,q_i\epsilon}(\sigma_{q_i}M)-d}{q_i},\\
 \frac{C_{i,p,q_i\epsilon}(\sigma_{q_i}M)-d}{q_i}
 &\le\frac{C_i(\sigma_{q_i}M_b)-d}{q_i}.
\end{align*}
Taking limits, the finite sum commutes with the limit and
the shift formula applies to every trivial volume, giving
\[
 |\mathcal P|m_0(M)\le\sum_p m_{p,\epsilon}(M),\qquad
 m_{p,\epsilon}(M)\le m_0(M_b)=m_0(M)+\epsilon\sum_j b_j.
\]
For part one use $v(M)\le m_0(M)$ and choose each local
maximizer separately. For part two use $w'(M)\le
m_{p,\epsilon}(M)$ and a trivial maximizer at $M$.
This verifies the single inequalities. The separation
argument gives the simultaneous choices, even when the
set of tests is uncountable.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:costvolume}]
First maximize $\Delta$ on $\mathcal V_0$. Among maximizers
successively maximize each short full matrix coordinate
in a fixed well-ordering. Next do the same for all full
matrix coordinates. At limit stages intersect the preceding
nonempty nested compact sets, so this procedure produces
a point $v$. It satisfies \eqref{eq:volumegain} by
\eqref{eq:maxdelta}.

We derive two consequences. Suppose $y_p\in\mathcal V_0$
and the average of the $y_p$ dominates $v$ on every
short full matrix. The matrices $[I_J,\pi_t\mathcal T_J]$
are short, so the average of their integrals dominates
$\Delta(v)$. Every $y_p$ must therefore maximize $\Delta$.
At each subsequent short coordinate the individual
values are at most the maximal choice there, once all
previous choices have been attained. The average bound
forces equality for every $p$. Transfinite induction
thus gives agreement with $v$ at every short coordinate.
If the original average dominance holds on all full
matrices, repeating the argument for the remaining
coordinates gives $y_p=v$ for all $p$.

For each $\epsilon>0$ use part one of
Lemma~\ref{lem:costdomination} to choose $v_{p,\epsilon}$
satisfying \eqref{eq:volumeproduct}, and part two to
choose $y_{p,\epsilon}\in\mathcal V_0$ with
\[
       v_{p,\epsilon}(M)\le
                   y_{p,\epsilon}(M)+\epsilon\sum_i b_i .
\]
On short full matrices use zero bounds. The average of
$y_{p,\epsilon}$ dominates $v$ there, so every
$y_{p,\epsilon}$ agrees with $v$ there by the first
consequence. The individual upper bounds together with
\eqref{eq:volumeproduct} now force \eqref{eq:volumeshort}.
In particular $[I_J,\pi_t\mathcal T_J]$ has a right
inverse obtained by selecting its first block, and is
short for every real $t$ since the exponents are unrestricted.
Thus the local integrands equal the trivial one pointwise.
The same $v$ works for every $\epsilon>0$, and the choice
at fixed $\epsilon$ works for every $t$ simultaneously.
The local integrals have the bound \eqref{eq:maxdelta}
without taking $\epsilon$ to zero.

We give a finite test for the remaining convergence.
Fix a full matrix $M$, a tolerance $\eta>0$, and put
$r=|\mathcal P|$. There exist a full matrix $N$ and a
number $\alpha>0$ such that for every tuple
$(z_p)\in\mathcal V_0^{\mathcal P}$,
\begin{equation}\label{eq:c83test}
 \sum_p z_p(N)\ge r v(N)-\alpha
 \quad\Longrightarrow\quad
 z_p(M)<v(M)+\eta\quad\text{for every }p .
\end{equation}
Indeed choose one index $p_0$. Restrict the product to the
compact convex subset defined by $z_{p_0}(M)\ge v(M)+\eta$.
If it is empty take $N=I_1$ and $\alpha=1$. Otherwise the
functions
\[
              (z_p)\longmapsto\sum_p z_p(H)-r v(H)
\]
indexed by full matrices $H$ cannot be simultaneously
nonnegative there, by the second consequence above.
They are continuous affine and closed under addition since
a block sum of full matrices is full and volumes add.
The separation argument of Lemma~\ref{lem:costdomination}
therefore supplies a single $N$ for which the function is
everywhere negative on this subset. Its maximum there is
strictly negative. Take $\alpha$ equal to half the absolute
value of this maximum. Since both the product and the sum
are invariant under permutation of the indices, the same
test excludes an excess at any $p$. This proves
\eqref{eq:c83test}.

For $H=M,N$ choose fixed row bounds at each $p$ as in
\eqref{eq:pricecover} and write $B_p(H)$ for their sum.
These numbers are finite by the first condition on a cover
and finiteness of the formal sums. By the two comparisons,
\[
 \sum_p y_{p,\epsilon}(N)\ge r v(N)-\epsilon\sum_p B_p(N).
\]
As soon as $\epsilon\sum_p B_p(N)\le\alpha$ and
$\epsilon\max_p B_p(M)\le\eta$, the test gives
$v_{p,\epsilon}(M)<v(M)+2\eta$ for every $p$.
Subtracting the other upper bounds in \eqref{eq:volumeproduct}
gives
\[
 v(M)-2(r-1)\eta\le v_{p,\epsilon}(M)<v(M)+2\eta.
\]
This proves \eqref{eq:volumelimit} uniformly over the choices
allowed by the two comparisons for this $v$. For any finite
list of matrices take the minimum of the resulting positive
bounds on $\epsilon$. The test matrix may depend on the
tolerance, so this proof supplies no rate uniform in all
full matrices.
\end{proof}

Theorem~\ref{th:costvolume} and
Theorem~\ref{th:volumeflag} now give the flag displacement
with $D=25c^3 2^j N/4608$, subject to
Hypothesis~\ref{hyp:bitprice}. In particular the
characteristic-zero obstruction of \S\ref{sec:flagband}
applies with $n=2^j$, $Z=2$ and a singleton $I$.
The only absolute value used in constructing the large
displacement was the trivial one. The cover comparison
is essential for the simultaneous choice, and does not
supply a proof of the bound \eqref{eq:bitprice}.

\section{From estimates for integer arrays to matrix weights}
\label{sec:raw}
\sectionopening{In this section, we prove Theorem~\ref{th:ladder}.
It deduces Hypothesis~\ref{hyp:bitprice} of
Section~\ref{sec:costvolume} from the obstruction to a
factorization in Hypothesis~\ref{hyp:ladder}. The latter is
treated in Section~\ref{sec:crossproof}. The implication proved
here is independent of that treatment.}

We use $h$ fixed and the sets $(\{0,1\}^{b_i})^h$ with
$b_i\to\infty$. The use of bounded integer tests followed by
two successive limits of increments is due to \emph{constantterm}.
The passage from an arbitrary coefficient field to integer
arrays must preserve uniformity in the coefficient systems.

\subsection{Integer tests and tensor products}\label{sec:r12_tests}
\sectionopening{In this subsection, we prove the approximation
in Lemma~\ref{lem:roundtest} and the estimate for tensor
products in Lemma~\ref{lem:neartensor}. The latter permits us
to add matrices in Proposition~\ref{prop:rawalgebra}.}

For a finite coordinate set $E$, $M\in K^E$, a finite
family $\mathcal F\subset\Z^E$, and $H\ge1$, write
\[
    M\in\mathcal H_H(\mathcal F)
\]
if every integer linear functional with coefficients of
absolute value at most $H$ killing $\mathcal F$ kills $M$.
The same notation applies to arrays by listing their
entries. Throughout, integer identities may be tested
over a field of characteristic zero. By the height of
an integer array here we mean the largest absolute value
of its entries, or zero for an empty array.

Suppose $L$ is an integral linear map on such arrays,
with target dimension and coefficient height at most $B$.
Then
\begin{equation}\label{eq:testpull}
   M\in\mathcal H_{HB^2}(\mathcal F)
       \quad\Longrightarrow\quad
            LM\in\mathcal H_H(L\mathcal F).
\end{equation}
This follows by composing a test with $L$. The tensor
operation requires some care because contracting a test
with entries in $K$ need not give an integral test.

\begin{lem}\label{lem:roundtest}
Let $m\ge2$ be an integer, $|E|,|\mathcal F|\le m$,
and suppose the members of $\mathcal F$ have height at
most $m$. For $a\in\{4,8\}$ put $\delta=1/(4m^a)$.
If $x\in\Z^E\cap\mathcal H_{m^{a+8}}(\mathcal F)$,
then for any real $t$ there are $z\in\Z^E$ and coefficients
$0\le a_f\le1$ with
\[
             \Big\|tx-z-\sum_{f\in\mathcal F}a_f f
                         \Big\|_\infty\le\delta .
\]
Moreover $x$ is a sum of integer vectors of height at
most $m^2+3\delta$ each within $3\delta$ in supremum
norm of the real span of $\mathcal F$. In particular
the conclusion with error $m^{-8}$ holds under the
test bound $m^{24}$ by taking $a=8$.
\end{lem}
\begin{proof}
Put $n=4m^a$, $l=16m^2$ and
\[
 K(u)=\left|\frac1n\sum_{j=0}^{n-1}
                      e^{2\pi\mathrm i ju}\right|^{2l}.
\]
Its Fourier coefficients are nonnegative, sum to one,
and vanish outside $[-l(n-1),l(n-1)]$. Indeed, writing
the $l$-th power of the normalized sum with coefficients
$p_j$, the coefficients of $K$ are
$\sum_j p_jp_{j+h}$ at frequency $h$, extending by zero.
By Cauchy--Schwarz the constant coefficient is the largest,
hence is at least $(2ln+1)^{-1}$. Also $K\le1$, and for
$\operatorname{dist}(u,\Z)\ge\delta$ the geometric sum and
$|\sin(\pi u)|\ge2\operatorname{dist}(u,\Z)$ give
$K(u)\le(2n\delta)^{-2l}=2^{-2l}$.

Integrate $\prod_{i\in E}K(tx_i-\sum_f a_f f_i)$ over
the unit cube of the $a_f$. Only frequency vectors
annihilating $\mathcal F$ survive, by integration of
integer exponentials. Their heights are at most
$ln=64m^{a+2}\le m^{a+8}$, so they annihilate $x$.
All surviving phases equal one. The integral is therefore
at least $(2ln+1)^{-|E|}$. This exceeds $2^{-2l}$ since
\[
 |E|\log_2(2ln+1)\le m(8+(a+2)\log_2 m)
                    \le18m^2<2l .
\]
Thus at some point all the arguments lie within $\delta$
of integers, as required.

Subdivide $[0,1]$ into intervals of lengths at most
$\delta/(1+\|x\|_\infty)$. Use the approximation at
the partition points, taking $z=0,x$ and all $a_f=0$
at the respective endpoints. Consecutive differences
of $z$ lie within $3\delta$ of combinations of the $f$
with coefficients of absolute value at most one, by
subtracting the approximations and bounding the increment
of $tx$ by $\delta$. Each such combination has height at
most $m^2$. The differences telescope to $x$.
\end{proof}

\begin{lem}\label{lem:neartensor}
Suppose two coordinate sets, two families $\mathcal F$,
$\mathcal G$ and all their integer entries have sizes
or absolute values at most $m$, an integer at least two.
For $x\in\mathcal H_{m^{12}}(\mathcal F)$ and
$y\in\mathcal H_{m^5}(\mathcal G)$ over $K$ one has
\[
               x\otimes y\in
                   \mathcal H_m(\mathcal F\otimes\mathcal G)
\]
where the last family consists of all pairwise products
in the tensor sense. The roles of the factors can be reversed.
\end{lem}
\begin{proof}
Choose a $\Q$-basis $\beta_1,\ldots,\beta_s$ of the
span in $K$ of the coordinates of $x$, and write
$x=\sum_\nu\beta_\nu x_\nu$ with rational vectors $x_\nu$.
Every qualifying integer test vanishes on each $x_\nu$
by linear independence. Clear denominators in each vector.
By bilinearity it suffices to prove the claim for integral
$x$, keeping $y$ over $K$.

For an integer bilinear test $B$ of height at most $m$
killing $\mathcal F\otimes\mathcal G$, use the decomposition
of $x$ in Lemma~\ref{lem:roundtest} with $a=4$.
For every summand $v$ there and $g\in\mathcal G$,
\[
                      |B(v,g)|\le 3m^4\delta=3/4<1 .
\]
Indeed subtract the real combination approximating $v$,
which pairs to zero. There are at most $m^2$ terms, with
test and $g$ entries bounded by $m$. By integrality
$B(v,g)=0$. The integer functional $B(v,\cdot)$ has height
at most $m^2(m^2+3\delta)\le m^5$, so $B(v,y)=0$ in $K$.
Sum over the decomposition. Interchanging the roles of
the factors amounts to transposing the test.
\end{proof}

\subsection{The array hypothesis}\label{sec:r12_array}
\sectionopening{In this subsection, we specify the factorization
of integer arrays and the order of the quantifiers in
\eqref{eq:rawtest}. We then state Hypothesis~\ref{hyp:ladder}
and Theorem~\ref{th:ladder}.}

An array represents a map from the free module on
$A_0\times B_0$ to that on $A_1\times B_1$. In tensor
products group all the $A$ factors together and all the
$B$ factors together. Thus in a tensor power the two
indices range over tuples. Adjoining factors of sizes
$u,v$ means tensoring with the identity on $[u]\times[v]$,
where $[u]=\{1,\ldots,u\}$.

For nonnegative $\rho,\rho'$ say an integer array $f$
has a factorization of size bound $B$ and weight at most $y$ if
\[
  f=OU,\quad U=\sum_{\nu=1}^s U_\nu^{(1)}\otimes U_\nu^{(2)},
        \qquad O=\sum_{\nu=1}^{s'} O_\nu^{(1)}\otimes O_\nu^{(2)}
\]
through two intermediate factors of sizes $p,p'$.
All factors are integer matrices of height at most $B$,
the four parameters $p,p',s,s'$ are positive integers,
and
\[
          pp'ss'\le B,\qquad
          \log(pp')+\rho\log s+\rho'\log s'\le y .
\]
The superscripts distinguish the two tensor factors.
We call $\log(pp')+\rho\log s+\rho'\log s'$ the weight
of this factorization.

Write $\mathcal R_{\rho,\rho'}(Y,x)$ for the following
assertion for a fixed integer array $Y$ and real $x$.
There is a $B_0\ge1$ such that for each $C,\eta>0$
there is a real $\lambda\ge1$ such that for every
sufficiently large positive integer $k$ the following
is possible. For some integer $1\le u\le e^{B_0\lambda k}$
the array $Y^{\otimes k}$ with additional factors of sizes $u,u$
belongs to
\begin{equation}\label{eq:rawtest}
         \mathcal H_{\exp(C\lambda k)}(\mathcal F),
                        \qquad |\mathcal F|\le e^{\eta k},
\end{equation}
where every member has a factorization of size bound
$e^{B_0\lambda k}$ and weight at most $kx+2\log u+\eta k$.
The same assertion with $\lambda=1$ throughout is
denoted by $\mathcal L_{\rho,\rho'}(Y,x)$. In particular
the constant $B_0$ precedes both $C$ and $\eta$,
even in $\mathcal R_{\rho,\rho'}$, where $\lambda$ varies.

For a set $D$ and positive integer $h$, let $X=D^h$
and $G=\mathfrak S_{2h}$. On $X\times X$ let $P_g$
permute the $2h$ individual coordinates according to
$g\in G$. Denote by $Y(D,h)$ the horizontal concatenation
of all the $P_g$. Thus $Y(D,h)$ maps the free module
on $(G\times X)\times X$ to that on $X\times X$.

\begin{hyp}\label{hyp:ladder}
There are a positive integer $h$, constants $\Delta,c_0>0$,
positive integers $b_i\to\infty$ and real $q_i\to0^+$
such that eventually
\[
  c_0 q_i^2 b_i\le1,\qquad
   \neg\mathcal R_{q_i,0}
       \big(Y(\{0,1\}^{b_i},h),\,2hb_i\log 2+\Delta\big).
\]
\end{hyp}

\begin{thm}\label{th:ladder}
Hypothesis~\ref{hyp:ladder} implies
Hypothesis~\ref{hyp:bitprice} with
\[
             c=\min\{1,c_0/h,\Delta/(2(2h)!)\}.
\]
More precisely, for each fixed $0<\theta<\Delta$ and
every sufficiently large $i$, the same $n=hb_i$ and $q=q_i$
work simultaneously for all positive integer mass bounds
$Z'$ with $Z'+1\le e^{\theta/q_i}$, with constant
\[
 c_\theta=\min\{1,c_0/h,(e^{\Delta-\theta}-1)/(2h)!\}.
\]
Only the resulting systems of weights may depend on the
data at this scale.
\end{thm}

We first construct nonnegative matrix functions without
the additional unit inequality for a direct sum. In
order to take the subsequent limits it is important that
the entire construction works for a common family of
tests, including the comparisons between places.

\subsection{The unnormalized matrix weight}\label{sec:r12_unnorm}
\sectionopening{In this subsection, we define $A_{w,\epsilon}$ by
\eqref{eq:rawexp}--\eqref{eq:rawprice} and state the uniform
bounds used in Propositions~\ref{prop:rawalgebra}
and~\ref{prop:rawplaces}.}

Use $T,J,q$ from \S\ref{sec:costvolume}, with $q>0$.
We need a one-sided presentation of an integer array with
column index $(a,b)$, where $b\in J^j$ and $a$ is the
first index. The target index set is arbitrary. A word on $j$
sites of total length at most $l$ here means a tensor product
of $j$ single-site words with sum of lengths at most $l$.
For a size bound $B$ and a weight bound $y$ require
a positive integer $P$, a nonnegative integer $l$ and
integer matrices $O_1,\ldots,O_P$ with columns indexed
by $J^j$, such that
\begin{equation}\label{eq:wordpresent}
  \log P+ql\le y,\qquad
       f_{:,(a,\cdot)}=\sum O_p W\quad\text{for each }a.
\end{equation}
The list of summands, allowing repetitions and empty sums,
may depend on $a$. Each $W$ is a word on the $j$ sites
of total length at most $l$. The quantities $P,2^l$, the
number of summands for any $a$, and the heights of all
$O_p,W$ used are at most $B$. In particular if $|J|^j\le B$
then $f$ has height at most $B^4$ by multiplication.
At $j=0$ use a singleton index set and the empty word.

For the coefficient system of \S\ref{sec:costvolume} set
\[
         L_\nu=1+\log H_\nu,\qquad
         \kappa_\nu=\epsilon/H_\nu .
\]
Discard the exceptional set for the dimension bounds.
Then $\kappa_\nu L_\nu\to0$ along $\mathcal U$.
Evaluate an external matrix $M$ over $\Lambda_J$ by
replacing each $A$-coefficient by its $d_\nu$ by $d_\nu$
representative and retaining each $\pi_e$ formally.
Regroup each index into a first factor consisting
of the external index and $[d_\nu]$, and a second one
$J$. This gives $M_\nu$ over $K[\R]$. Every fixed matrix
identity obtained by sums and products is respected along
$\mathcal U$ by finite intersection, including evaluation
of fixed integer entries as scalar matrices. We use
the tensor powers of these evaluated matrices.

For $w,\epsilon$ let $x$ be admissible for $M$ if
there exists $b_0\ge1$ with the following property for
every $C,\eta>0$. For $\nu$ in a set of $\mathcal U$,
for every sufficiently large $k$ depending on $\nu$,
and for every $0\le j\le k$, there is an expansion
\begin{equation}\label{eq:rawexp}
    M_\nu^{\otimes j}=\sum_i\pi_{e_i} S_i,\qquad
                    \#\{i\}\le e^{\eta k}
\end{equation}
with matrices $S_i$ over $K$ and real $e_i$. Repeated
exponents are allowed. For every $i$ there are $r_i\in\R$
and a family $\mathcal F_i$ of integer arrays satisfying
\begin{align}
   \kappa_\nu\log w(z)&\le r_i
                     \quad\text{for each nonzero entry }z\text{ of } S_i,
                  \label{eq:rawcoeff}\\
   S_i&\in\mathcal H_{\exp(C L_\nu k)}(\mathcal F_i),
                    \qquad |\mathcal F_i|\le e^{\eta k}.
                  \label{eq:rawinteger}
\end{align}
Every $f\in\mathcal F_i$ must admit \eqref{eq:wordpresent}
with size bound $e^{b_0 L_\nu k}$ and weight bound
\begin{equation}\label{eq:rawprice}
              j(\log d_\nu+x)+\eta k+e_i-r_i.
\end{equation}
Define $A_{w,\epsilon}(M)$ to be the infimum of $e^x$
over the admissible $x$. For $0_*$ write $A_0=A_{0_*,1}$.
The factor $\log d_\nu$ accounts only for the coefficient
matrices. The contribution from $J$ enters later when
passing to a factorization.

\paragraph{Uniformity of the estimates.}
In proving admissibility we may assume
$\eta\le1$. Call a quantity bounded exponentially here if
it is at most $\exp(B L_\nu k)$ with $B$ fixed independently
of $C,\eta,\nu,k,j$. All tensor dimensions in a fixed
calculation are bounded this way since $d_\nu\le H_\nu^L$
and $j\le k$. Fixed products and sums of exponentially
bounded quantities are of the same kind. In particular
the heights of members of the integer families are
bounded exponentially. This also applies to regrouping
a sum with exponentially bounded multiplicities. If a
resulting test has height at most $e^{C L_\nu k}$, any
fixed number of applications of \eqref{eq:testpull} and
Lemma~\ref{lem:neartensor} with these data are valid by
requesting original tests of height $e^{C' L_\nu k}$ for
sufficiently large fixed $C'$. For the tensor lemma take
$m$ to be the ceiling of the largest required dimension,
size, height, required test bound and two. Increasing $C'$
does not change any size exponent $b_0$.

A sum of exponentially many scalar terms at $w$, each
satisfying \eqref{eq:rawcoeff} with a common bound $r$,
satisfies it with bound $r+o(k)$, since the increase is
at most $B\kappa_\nu L_\nu k$. Here $o(k)$ denotes a
quantity bounded in absolute value by any given positive
multiple of $k$ on a set in $\mathcal U$ for all
sufficiently large $k$ there, uniformly in $j\le k$.
The same assertion holds for multiplication by integer
coefficients of exponentially bounded height since
$w(n)\le |n|$ for integers. In using the test bound
itself in a scalar sum the constant can also depend on
the fixed $C$. For fixed $\nu$ any polynomial in $k$ has
logarithm $o(k)$ in this convention, even if its degree
depends on $\nu$. We may therefore take a fixed number
of expansions with tolerance $\eta'$ much smaller
than $\eta$, and absorb both these logarithmic errors
and polynomial counts. Explicitly, if at most $d$
tolerances are added, use
$\eta'=\eta/(2d+2)$ and make the remaining errors at
most $\eta k/2$. Counts used for the size exponent are
always bounded exponentially independently of the
tolerances.

\subsection{Algebraic rules before normalization}\label{sec:r12_algebra}
\sectionopening{In this subsection, we prove the multiplication,
direct sum and scaling rules for $A_{w,\epsilon}$
(Proposition~\ref{prop:rawalgebra}). We give the argument for
shifted copies separately since we obtain only one inequality
until Subsection~\ref{sec:r12_limits}.}

\begin{prop}\label{prop:rawalgebra}
Each $A_{w,\epsilon}$ is finite and satisfies the weight
rules of \S\ref{sec:costvolume} with the following two
exceptions. The additional lower bound for $I_1\oplus N$
is omitted, and for the rule with $u$ copies only
\[
    A_{w,\epsilon}((\pi_{\log u} M)^{\oplus u}\oplus N)
                       \le A_{w,\epsilon}(M\oplus N)
\]
is asserted.
\end{prop}
\begin{proof}
We prove the assertions at the level of admissible
exponents and then take infima. At tensor degree zero,
use the identity on singletons, of weight zero. Zero
matrices need only the empty expansion at positive
degree and hence have weight zero.

\paragraph{Identities and shifts.}
For $I_a$ with $a\ge1$ the evaluated $j$-th tensor power
is an ordinary identity. For \eqref{eq:wordpresent} use
one block of its columns per value of the first index and the
identity word. This gives $P=(ad_\nu)^j$, $l=0$.
Take the identity itself for the singleton test family
and take $r=0$, giving admissibility of $\log a$.
A shift by $\pi_t$ adds $jt$ to the expansion exponents
$e_i$, so admissibility of $x$ is equivalent to that of
$x-t$ after the shift. This proves scaling.

\paragraph{Left multiplication.}
Let $L$ be a fixed matrix over $D_{w,\epsilon}$.
Its evaluated entries are finite sums of terms
$\pi_a z$ with $z\in K$ satisfying
$\kappa_\nu\log w(z)\le a+o(1)$ when nonzero. Here
$o(1)$ tends to zero along $\mathcal U$ and the bound
is uniform in all evaluated indices. Indeed this follows
for a generator from $S_w(a/\epsilon)$. On multiplying
any fixed number of generators the exponents add and
the inner index counts contribute at most a constant
times $\kappa_\nu \log(|J|d_\nu)=o(1)$. The same
holds for sums, so we may combine terms of equal degree.
Only a fixed finite set of exponents occurs.

Expand the entries of $(L^{(\nu)})^{\otimes j}$, writing
$L^{(\nu)}$ for the evaluated multiplier, and group the terms by scalar product
$\alpha$ and total exponent $a$. For fixed $\nu$ there
are polynomially many groups in $k$, since the products
are of length $j\le k$ from a fixed finite list of
commuting scalars and shifts. More precisely, if $D_\nu$
is the number of distinct pairs $(z,a)$ in the evaluated
entries, the multiplicities of the pairs determine the
group. Thus there are at most $(k+1)^{D_\nu}$ groups.
For $\nu$ fixed this is at most $e^{\eta k/4}$ for every
sufficiently large $k$, with the threshold allowed to depend
on $\nu$. For the height estimate, in contrast, fix a bound
$F\ge1$ on the number of exponents in a single entry,
independent of $\nu$. Each tensor entry contributes at
most $F^j$ choices before any grouping. We obtain a sum of
$\pi_a\alpha B$ with $B$ integral of exponentially bounded
height, counting choices in the tensor entries.
For $\alpha\ne0$ we have
$\kappa_\nu\log w(\alpha)\le a+o(k)$.
In the expansion of $(LM)_\nu^{\otimes j}$ use
\[
          \pi_{a+e_i}\alpha B S_i .
\]
The size bound on the scalar entries is $r_i+a+o(k)$
on the logarithmic scale of \eqref{eq:rawcoeff}. For
the tests use $B\mathcal F_i$, by \eqref{eq:testpull}
and linearity under the scalar $\alpha$. In the presentations
just replace each $O_p$ by $B O_p$. The heights stay
bounded exponentially and the weight is unchanged.
The increase $a$ of the exponent cancels the increase
in the coefficient bound, up to $o(k)$, proving the left
multiplier rule.

For an arbitrary fixed left multiplier over $\Lambda_J$,
boundedness at $w$ gives the same argument with $a+y+o(1)$
in place of $a+o(1)$ at each single factor for some fixed
$y\ge0$. Increase $x$ by $y$ in the conclusion.
Multiplying the identity on the left by an arbitrary
matrix thus proves finiteness.

\paragraph{Right multiplication.}
For a fixed matrix $R$ over $O_{w,\epsilon,q}$ each
evaluated block between two fixed values of the first index
is a sum of terms
\[
             \pi_a z W,\qquad
           \kappa_\nu\log w(z)\le a-q l+o(1)
                                   \quad(z\ne0),
\]
where $W$ is a fixed single-site word with length $l$.
Indeed for a scalar generator take the empty word, and
for a generator $g$ take $a=q\ell_g$, $z=1$ on the coefficient
diagonal. Integer matrices commute with scalar coefficients
over $A$. In products concatenate the words and use
the same coefficient bounds as for left multiplication.
More explicitly, distribute products of the fixed
generators before evaluation. Each term is a central
shift times an integer word times a scalar matrix $cI_J$,
$c\in A$. The order of the factors in $c$ is preserved
even when $A$ is noncommutative. Evaluating these fixed
products and sums requires only finitely many identities
along $\mathcal U$. The coefficient index products are
absorbed into the entries of $c_\nu$ before taking tensor
powers. Thus there is a fixed $F\ge1$ bounding the number
of terms per evaluated block, the heights of the integer
words used and $2^l$ for their lengths, independently
of $\nu$.

In the tensor power group again by scalar product
$\alpha$ and total exponent $a$, now also keeping total
word length $l$. There are still polynomially many groups
for fixed $\nu$, since multiplicities of the finitely
many triples $(z,a,l)$ determine a group. The word itself
is kept inside the integral matrix, so its ordered list of
tensor factors need not be recovered from those triples.
Again the number of groups is at most $e^{\eta k/4}$
eventually at fixed $\nu$, and for nonzero $\alpha$,
$\kappa_\nu\log w(\alpha)\le a-ql+o(k)$.
The integral matrix $B$ in each group has blocks that
are sums of tensor words of length $l$, with exponentially
bounded heights and counts, since the single-factor
words come from a fixed list. The new terms are
$\pi_{a+e_i}\alpha S_i B$, with coefficient bound
$r_i+a-ql+o(k)$. Use $\mathcal F_i B$ for the tests.
For each fixed first source index the product $fB$
is obtained by summing the old column blocks multiplied
on the right by these words. Append them to the words
in \eqref{eq:wordpresent}. The new allowed word length
is the old one plus $l$, with the same $P$ and $O_p$.
Thus the weight increases by at most $ql$, as allowed by
\eqref{eq:rawprice}. The counts, heights of products and
the bound for $2^l$ are all exponential in the specified
sense. In detail, each block has at most $F^j$ tensor
words, each of height at most $F^j$ and with $2^l\le F^j$.
Thus its height is at most $F^{2j}$. For each old word
$W_0$ and appended word $W_1$, each entry of $W_0W_1$
is a sum of $|J|^j$ products, so its height is at most
$|J|^j F^j$ times the original height bound.

\paragraph{Uniform estimates for both multipliers.}
Choose $b\ge1$ so that $Q=e^{bL_\nu k}$ bounds
$F^{2k}$, $|J|^k$, and the numbers of entries in the
argument, multiplier and result arrays, increasing $F$ to
serve both arguments. This uses only the fixed dimensions
and $d_\nu\le H_\nu^L$. For either integral operation
$S\mapsto BS$ or $S\mapsto SB$ the transpose increases
test height by at most $Q^2$ by summing at most $Q$
terms of multiplier height at most $Q$. Thus request the
original expansion at test exponent $C+2b$ and tolerance
$\eta/4$. Scalar multiplication by $\alpha$ is applied
after the test, using linearity over $K$. If the old size
exponent is $b_0$, then $b_0+2b$ suffices for the new
presentations. Indeed on the left this bounds the heights
of $BO_p$. On the right each list of summands grows by at
most $Q^2$ from the choices of intermediate first index
and appended word, and the same factor covers the preceding
height estimate. These size exponents do not depend on
$C,\eta$ or on the number of distinct evaluated scalars.

In both cases the component count is at most $e^{\eta k/2}$
and each integer family is an image of the old one.
Take the single-factor logarithmic errors at most
$\eta/4$ and $2b\kappa_\nu L_\nu\le\eta/4$ on a common
set in $\mathcal U$. The latter covers summing up to $Q$
products with integer entries of height at most $Q$.
Hence the new coefficient bound can be taken to be
$r_i+a-ql+\eta k/2$, with $l=0$ on the left.
After the degree shift by $a$, the available weight in
\eqref{eq:rawprice} increases by $ql+\eta k/4$ relative
to the original tolerance $\eta/4$. This proves both
multiplier assertions.

\paragraph{Addition.}
Take matrices of the same shape with admissible exponents
$x,y$. Expand the $j$-th tensor power of their sum by the
number $r$ of positions chosen from the first matrix.
Take expansions at degrees $r,j-r$ with the same
$k$, which is allowed by uniformity in the degree.
For a given pair of terms $S_i,S_{i'}'$ form the sum
of the $\binom jr$ simultaneous shuffles of
$S_i\otimes S_{i'}'$ on all indices, keeping
the relative order of each set of positions. The new
degree is $e_i+e'_{i'}$ and the coefficient bound is
$r_i+r'_{i'}+\kappa_\nu\log\binom jr$ in
\eqref{eq:rawcoeff}, by the triangle inequality. The
evaluation of the sum agrees with the sum of evaluations
on a fixed set in $\mathcal U$, so distributivity gives
the stated expansion at every tensor degree there.

Write $L_{j,r}$ for the sum of the simultaneous shuffle
maps. On integer tests its transpose is a sum of inverse
permutations, hence increases height by at most $\binom jr$.
Consequently a test of height $e^{CL_\nu k}$ annihilating
\[
 \{L_{j,r}(f\otimes f'): f\in\mathcal F_i,\
                         f'\in\mathcal F'_{i'}\}
\]
pulls back to a test of height at most $2^k e^{CL_\nu k}$
annihilating the tensor family. This implication does
not require the test to annihilate individual shuffles.

Here are explicit choices for Lemma~\ref{lem:neartensor}.
Take $0<\eta\le1$ and use $\eta'=\eta/4$ in both expansions.
Choose $B\ge1$ so that the two coordinate counts, family
sizes and family heights are bounded by $e^{B L_\nu k}$.
This is possible before specifying the input test exponent
by the two admissible size bounds and \eqref{eq:wordpresent}.
Put $D=\max(B,C+\log 2)$ and
$m=\lceil e^{D L_\nu k}\rceil$. Request the two expansions
at test exponents $12(D+\log 2)$ and $5(D+\log 2)$,
respectively, so their test heights are at least $m^{12}$
and $m^5$. The lemma now kills the pulled
back test on $S_i\otimes S'_{i'}$. The displayed family
has at most $e^{2\eta' k}$ members and the entire expansion
has at most $(j+1)e^{2\eta' k}$ terms. Both counts are
at most $e^{\eta k}$ for all sufficiently large $k$.

In \eqref{eq:wordpresent} tensor the two lists of $O$'s
and use one copy of that list per shuffle, with both sets
of indices permuted by the shuffle. For a fixed tuple of
first indices, split the tuple according to the shuffle,
take all pairs from the two corresponding lists of
summands and permute their tensor factors. Each tensor
word remains of length at most $l+l'$. In particular
$P$ becomes $\binom jr PP'$ in this construction and
all size bounds remain exponential. Its weight obeys
\eqref{eq:rawprice} with exponent $\log(e^x+e^y)$ since
\[
              \binom jr e^{rx+(j-r)y}\le(e^x+e^y)^j.
\]
Indeed, writing $\tilde r$ for the new coefficient
bound and $l,l'$ for the two word length bounds, we have
\[
 \begin{aligned}
 \log\left(\binom jr PP'\right)+q(l+l')
 &\le j\big(\log d_\nu+\log(e^x+e^y)\big)
       + e_i+e'_{i'}-\tilde r\\
 &\quad +2\eta' k+\kappa_\nu\log\binom jr .
 \end{aligned}
\]
The last line is at most $\eta k$ on the single set where
$\kappa_\nu\log 2\le\eta/2$. If the original size exponents
are $b_0,b_0'$, the exponent $b_0+b_0'+\log 2$ bounds
the new sizes, since each list of paired summands grows
by at most $2^k$ beyond the product of the original bounds.
This choice is independent of $C,\eta$. Thus
$\log(e^x+e^y)$ is admissible. Taking the two infima
independently proves subadditivity under ordinary matrix
addition, including when an infimum vanishes. By the multiplier rules, padding
a matrix by zeros in either index does not increase weight.
Adding the two zero-padded matrices gives subadditivity
on block diagonal sums.

\paragraph{Triangular blocks and shifted copies.}
We prove both rules at once. Let $H$ be upper block
triangular with $d\ge1$ diagonal blocks $M_1,\ldots,M_d$, possibly
rectangular, and fix positive integers $u_1,\ldots,u_d$.
We claim
\begin{equation}\label{eq:c93blocks}
 A_{w,\epsilon}\left(\bigoplus_{l=1}^d
       (\pi_{\log u_l} M_l)^{\oplus u_l}\right)\le A_{w,\epsilon}(H).
\end{equation}
Taking all $u_l=1$ gives triangular extraction. Taking
$H=M\oplus N$ and $(u_1,u_2)=(u,1)$ gives the copies rule.

Assign to each original target and first source index its
block number. In a tensor power of degree $j$ both sides
of an entry carry sequences of $j$ block numbers. On a nonzero
entry of the evaluated tensor of $H$ each target block number
is at most the corresponding source block number. Therefore if
the two sequences have the same counts of each block number, their
sums are equal and they agree position by position. This
uses only the vanishing of the lower blocks, which persists
on a fixed set in $\mathcal U$ before taking tensor powers.

Fix a count vector $m=(m_1,\ldots,m_d)$ with $\sum_l m_l=j$
and put $U_m=\prod_l u_l^{m_l}$. On either side of a
new entry with these counts, read the copy numbers first
in order of block number, then in order of position within
each block. This gives an index in the common set
$\prod_l[u_l]^{m_l}$ of cardinality $U_m$. Define an
integral linear map $E_m$ on arbitrary old arrays as follows.
If both count vectors equal $m$ and the two copy indices
agree, use the old entry obtained by forgetting the copy
numbers. Set every other entry to zero. In particular this map does not test equality
of the two sequences of block numbers on arbitrary arrays.
On the actual tensor, equality of sequences is automatic
where needed by the preceding paragraph. Consequently the
desired tensor is the sum over $m$ of the images of the
old tensor under $E_m$, shifted by $\log U_m$. All these
maps act coefficient by coefficient.

For each $m$, an old entry is used at most $U_m$ times,
once per common copy index. Thus the transpose map on
integer tests increases height by at most $U_m$. Writing
$u_*=\max_l u_l$, request the old expansion at test
exponent $C+\log u_*$, since $U_m\le u_*^k$ and $L_\nu\ge1$.
Each component maps to one component with the same
coefficient bound, and its family maps to a family of
at most the original cardinality by the test implication
of \eqref{eq:testpull} with this explicit height bound.

In \eqref{eq:wordpresent} replace each $O_p$ by $U_m$
matrices indexed by the copy index. The matrix for one
index repeats the old rows on the new target indices of
counts $m$ with that index, and is zero elsewhere. For
a first source index of counts $m$ use the old list of
summands after forgetting copy numbers, choosing in each
summand the matrix with the source copy index. Use the
empty sum for other first source indices. This realizes
$E_m$ even on the integer family members. It changes $P$
to $P U_m$ without changing the word length, the number
of summands per source index or the height bounds. The
extra $\log U_m$ in the weight is exactly the increase
of the formal degree in \eqref{eq:rawprice}.

Thus increasing the size exponent by $\log u_*$ suffices.
Only the count vectors split the expansion. There are at
most $(k+1)^d$ of them, so starting at tolerance $\eta/2$
gives at most $(k+1)^d e^{\eta k/2}\le e^{\eta k}$
components for all sufficiently large $k$, uniformly in
$j\le k$. This proves \eqref{eq:c93blocks} by taking infima.
\end{proof}

\subsection{The product of absolute values}\label{sec:r12_places}
\sectionopening{In this subsection, we use the product inequality on
$R_0$ to compare the weight at the trivial absolute value
with the geometric mean of the local weights. The two
comparisons in Proposition~\ref{prop:rawplaces} will pass to
the limits in Subsection~\ref{sec:r12_limits}.}

\begin{prop}\label{prop:rawplaces}
The functions $A_0,A_{w_p,\epsilon}$ satisfy
\eqref{eq:pricecover} in place of the corresponding weights.
In fact
\[
            A_0(M)\le
                 \left(\prod_p A_{w_p,\epsilon}(M)
                                    \right)^{1/|\mathcal P|}.
\]
More generally, for arbitrary $\epsilon_p>0$ put
$\omega_p=\epsilon_p^{-1}/\sum_l\epsilon_l^{-1}$. Then
\begin{equation}\label{eq:c92weighted}
 A_0(M)\le\prod_p A_{w_p,\epsilon_p}(M)^{\omega_p}
       \le\sum_p\omega_p A_{w_p,\epsilon_p}(M).
\end{equation}
\end{prop}
\begin{proof}
Fix the positive scales $\epsilon_p$ and choose admissible
$x_p$ at these scales. Put $\bar x=\sum_p\omega_p x_p$. We show global admissibility of $\bar x$,
using the actual coefficient array of each degree in
$M_\nu^{\otimes j}$ for $S_i$ with bound $r_i=0$ at
the trivial absolute value. There are polynomially many
degrees since the original degree set is finite.
Indeed if the degrees of $M$ form a set of size $m$,
their sums in degree $j\le k$ are specified by at most
$(k+1)^m$ multiplicity vectors. Use local expansions
with the same test exponent $C$ and tolerance $\eta/4$,
intersecting the finitely many sets in $\mathcal U$ and
taking the maximum of the thresholds for $k$ at each
remaining $\nu$. Write
\[
         y_p=j(\log d_\nu+x_p)+\eta k/4,\qquad
         X=j(\log d_\nu+\bar x)+\eta k .
\]
For a degree $e$ take the union of the local integer
families at that degree, retaining arrays whose given
presentations have weight at most $X+e$. The size bound
on presentations uses the largest of the finitely many
size exponents. The resulting family has cardinality
at most $|\mathcal P|e^{\eta k/2}$, since each place
has at most $e^{\eta k/4}$ components and each component
has at most $e^{\eta k/4}$ arrays in its integer family.
Both this bound and $(k+1)^m$ are at most $e^{\eta k}$
for sufficiently large $k$.

Let an integral test of height at most $e^{CL_\nu k}$
annihilate the retained family. At place $p$ every
component of degree $e$ with $r_i>y_p-X$ is killed by
this test, since all members of its family are retained
by \eqref{eq:rawprice}. Apply the test to the actual
coefficient array at $e$, obtaining $z$. For nonzero
$z$, summing over the remaining terms and entries gives
\[
         \kappa_{p,\nu}\log w_p(z)\le y_p-X+\eta k/4,
         \qquad \kappa_{p,\nu}=\epsilon_p/H_\nu .
\]
Indeed if the number of entries is at most $e^{B L_\nu k}$,
the triangle inequality and $w_p(n)\le |n|$ for integers
give an extra logarithmic weight of at most
$\kappa_{p,\nu}((C+B)L_\nu+\eta/4)k$. This is at most
$\eta k/4$ simultaneously for all $p$ on a set in
$\mathcal U$, independently of $j,k$ and of the test.
The local expansions may differ, but the scalar $z$ is
the pairing with the same actual coefficient array. For the finitely many coefficients
of $M$ we can assume the evaluated entries belong to
$R_0$, hence $z\in R_0$ by sums and products, for
every $j$. Since $\omega_p\kappa_{p,\nu}$ is independent
of $p$, the cover inequality gives
\[
 0\le\frac{\log\prod_p w_p(z)}{H_\nu\sum_l\epsilon_l^{-1}}
 \le\sum_p\omega_p(y_p-X+\eta k/4)=-\eta k/2 ,
\]
a contradiction. Thus $z=0$ as required in
\eqref{eq:rawinteger}. Independently approximate each local
infimum by admissible exponentials. The finite weighted
product is continuous even at zero because every weight
is positive. This proves the first inequality of
\eqref{eq:c92weighted}, and convexity of the exponential
followed by the same limit proves the second. Equal scales
give the required unweighted comparison.

Conversely, given any globally admissible exponent,
we may use the same description by the actual coefficient
array at each degree, with zero coefficient bound.
Indeed in an expansion at the trivial absolute value
every nonzero component has $r_i\ge0$, and we need
only unite its test families with those of the other
components of the same degree. Take the initial tolerance
smaller to allow for this union.

Apply this observation to
$M'=\diag(\pi_{-\epsilon b_a})M$, where $a$ indexes
the original external target indices and the bounds are those
of \eqref{eq:pricecover} for a fixed $p$. Group the
target indices of the tensor power according to
\[
                 t=\epsilon\sum_{i=1}^j b_{a_i}.
\]
There are polynomially many values of $t$. For each
degree $e$ of $(M'_\nu)^{\otimes j}$ take the part of
its coefficient array supported on one group of indices, with
zeros elsewhere. The row projection acts on each $O_p$ in
\eqref{eq:wordpresent} by zeroing the same rows, preserving
all bounds. Pulling a test back by this projection also
only zeros entries. Hence the projected coefficient array belongs to the
corresponding test space for the projected family. The number of groups
is at most $(k+1)^d$ for $d$ original target indices,
so the number of degree and group pairs is polynomial.
Its logarithmic coefficient bound at $p$ is at most
$t+o(k)$. In fact the condition at index $a$ gives bound
$\epsilon b_a+o(1)$ on each nonzero coefficient of the
evaluated matrix at this index, by finite addition of the defining terms.
In the tensor power multiply these coefficients and add
at most exponentially many products for any degree.
Restoring the shifts increases the degree to $e+t$.
More explicitly, start with global tolerance $\eta/4$,
so each union at a degree has size at most $e^{\eta k/2}$.
Take $r_i=t+\eta k/4$ on the restored component, valid
for $\nu$ in a set of $\mathcal U$ by the preceding bound.
The new allowance in \eqref{eq:rawprice} is
$j(\log d_\nu+x)+e+3\eta k/4$, at least the old allowance
$j(\log d_\nu+x)+e+\eta k/4$ for the global exponent $x$.
Coincident restored degrees may remain separate.
The resulting expansion proves the required local
admissibility and hence the second inequality.
\end{proof}

\subsection{A lower bound preserved by block sums}\label{sec:r12_lower}
\sectionopening{In this subsection, we construct a matrix $M$ from
the permutations of $2h$ coordinates. Lemma~\ref{lem:unithard}
bounds $A_0(M^{\oplus r})/r$ from below uniformly in $r$.
This uniformity is needed when we take the infimum over $r$
in Subsection~\ref{sec:r12_limits}.}

Choose $i$ as in Hypothesis~\ref{hyp:ladder}. For this
argument write $q=q_i$, $D=\{0,1\}^{b_i}$,
$X=D^h$, $s_0=|X|$, $G=\mathfrak S_{2h}$, and $Y=Y(D,h)$.
Take any identification $J=X\times J'$ and any family $T$
of word mass at most $Z\ge1$. Make $Y$ an external matrix
$M$ over $\Lambda_J$ by replacing its $X$ by $X$ blocks
on the second factor by the corresponding integer
matrices on $J$ acting on $X$ and as the identity on $J'$,
with zero formal degree. Thus $M$ has target rank $s_0$ and
source rank $|G|s_0$.

\begin{lem}\label{lem:unithard}
For every positive integer $r$ one has
\[
                A_0(M^{\oplus r})/r\ge
                           s_0\exp(\Delta-q\log Z).
\]
\end{lem}
\begin{proof}
In \eqref{eq:wordpresent},
$\#\{W:\text{tensor word of total length}\le l\}\le2^lZ^j$.
Indeed the sum of $2^{-\sum_i\ell_i}$ over all $j$-tuples of
attainable pairs $(g_i,\ell_i)$ is at most $Z^j$, and every such tuple under
consideration contributes at least $2^{-l}$. This
argument is valid for an infinite family $T$ since distinct
pairs are counted only once in the mass.

Consequently an array with presentation
\eqref{eq:wordpresent} of weight $y$ has a factorization at
$(q,0)$ of weight at most
\begin{equation}\label{eq:wordladder}
                  y+j(\log|J|+q\log Z).
\end{equation}
For each word $W$ put in the $(p,a)$ entry of a matrix
$B_W$ the number of occurrences of $O_p W$ with that
pair of indices in the chosen sum for $a$. The first
map of the factorization is $\sum_W B_W\otimes W$ and the
second is the matrix with block columns $O_p$.
The middle sizes are $P,|J|^j$. The first length is
at most $2^l Z^j$ and the second at most $|J|^{2j}$
by slicing on the pair of indices of the second factor,
using a matrix unit on those indices in each summand.
For a zero first map use one zero term. This proves
\eqref{eq:wordladder} since $\log 2\le1$.
The size bound stays exponential, including the product
of sizes and lengths.

Suppose $x$ is globally admissible for $M^{\oplus r}$.
We show
\begin{equation}\label{eq:cancelregister}
       \mathcal R_{q,0}
            (Y,x-\log r+\log s_0+q\log Z).
\end{equation}
Take $j=k$ and the degree zero coefficient family in the
global description just proved. The evaluated tensor
array is $Y^{\otimes k}$ with auxiliary identities of
sizes $a=(r d_\nu)^k$ and $b=|J'|^k$ on the two
respective factors, up to reordering inside each.
This uses evaluation of fixed integers as scalar matrices,
which holds on a single set in $\mathcal U$. As the target
array is integral and $K$ has characteristic zero,
annihilation in $K$ is precisely integral annihilation.

Tensor with further identities of sizes $b,a$ respectively.
Now both additional dimensions are $u=ab$. Write $E$ for the operation of adjoining the new
identities, with the product indices regrouped. For an
integer test $H$ on the enlarged array the pulled back
coefficient at any old entry is
\[
 (E^*H)_{\alpha,\beta}
   =\sum_{v=1}^{b}\sum_{w=1}^{a}
      H_{(\alpha,v,w),(\beta,v,w)}
\]
in the ungrouped coordinates. Thus the height increases
by at most $ab$. If $H$ annihilates every $Ef$ in the
new family, $E^*H$ annihilates every $f$ in the old one.
This gives the required test implication without increasing
the number of family members. In a factorization replace
each first factor of both maps by its tensor product
with $I_b$ and each second factor by its tensor product
with $I_a$. The middle sizes become $pb,p'a$, the lengths
$s,s'$ are unchanged, and no factor height increases.
Thus the weight increases by $\log(ab)$. The resulting weight bound is
\[
 \begin{split}
       &k(\log d_\nu+x+\log|J|+q\log Z)+\log(ab)+\eta k\\
       &\hspace{8mm}=k(x-\log r+\log s_0+q\log Z)+2\log u+\eta k .
 \end{split}
\]
For the order of choices let $b_0$ be the original
size exponent and put
\[
 A_r=L+\log r+\log |J'|,\qquad
 B_0=2b_0+3\log|J|+\log Z+A_r .
\]
Indeed $\log(ab)\le A_r L_\nu k$ by $d_\nu\le H_\nu^L$.
Before adjoining the extra identities the product of
middle sizes and lengths is at most
$P |J|^{3k}2^l Z^k$, with $P,2^l\le e^{b_0 L_\nu k}$.
The multiplicities in $B_W$ are at most the original
summand bound, and slicing the target blocks merely
selects entries. Thus $e^{B_0L_\nu k}$ bounds all required
sizes after enlargement.

Given $C,\eta>0$, request the original expansion at
$C+A_r$ and tolerance $\eta/2$. In the trivial absolute
value discard zero terms and retain just degree zero.
Every remaining coefficient bound $r_i$ is nonnegative,
and the union of the test families has cardinality at
most $e^{\eta k/2}e^{\eta k/2}$. Choose one $\nu$ in
the intersection of the admissibility set, the dimension
set and the set giving correct evaluation of the finitely
many fixed integer entries. Put $\lambda=L_\nu$. This
choice works for every sufficiently large $k$ at this
$\nu$, as \eqref{eq:cancelregister} requires. Here $B_0$
may depend on $r$ and $x$. Only the resulting lower bound
after division by $r$ has to be independent of $r$.
Since $\mathcal R_{q,0}$ is increasing in its rate
parameter, Hypothesis~\ref{hyp:ladder} forces the rate in
\eqref{eq:cancelregister} to exceed $2\log s_0+\Delta$.
Rearrange, exponentiate and take the infimum.
\end{proof}

\subsection{Two limits of increments}\label{sec:r12_limits}
\sectionopening{In this subsection, we first take a mean over direct
sums. Lemma~\ref{lem:r12_increment} then gives the two limits
of increments that enforce additivity for $M$ and for $I_1$,
respectively. We use the resulting estimate \eqref{eq:rawgain}
in the proof of Theorem~\ref{th:ladder}.}

We retain the matrix $M$ of Lemma~\ref{lem:unithard}.
For addition in this subsection use $\oplus$ on the
commutative monoid of matrices up to source and target
permutations. Write $rB$ for $r$ copies of $B$ in
this monoid, including the empty one at $r=0$.
Call an inequality between $B$ and $B'$ stable for a
function $a$ if $a(B+Z)\le a(B'+Z)$ for every $Z$.
The multiplier and triangular rules for the functions
just constructed are stable by adjoining identities
and grouping blocks, and the inequality with copies
is stable by definition.

For each of these nonnegative functions $A$ take
\[
                   a(B)=\lim_{r\to\infty}\frac{A(rB)}r .
\]
Here $a(B)=\inf_{r\ge1}A(rB)/r$, since for
fixed $m$ we can write $r=tm+j$ with $0\le j<m$ and
bound the numerator by $tA(mB)+A(jB)$.
The function $a$ is nonnegative, subadditive, homogeneous
for repetition, and at most $A$. It preserves stable
inequalities by applying them successively to each
copy. It preserves scaling by $\pi_t$ as well.
Consequently for every positive integer $u$,
\[
 \begin{split}
     a(B+Z)
       &=a\big(u(\pi_{\log u} B)+u(\pi_{\log u} Z)\big)\\
       &\le a\big(u(\pi_{\log u} B)+Z\big)\le a(B+Z).
 \end{split}
\]
The inequalities follow by applying the one-sided copies
rule to $Z$ and $B$, respectively. This gives the full
equality with copies.

\begin{lem}\label{lem:r12_increment}
Let $a$ be a finite nonnegative, subadditive function on
the above monoid, homogeneous under repetition and monotone
under addition of a summand. For any $V$ the limit
\[
              (D_V a)(B)=
                 \lim_{r\to\infty}\big(a(B+rV)-ra(V)\big)
\]
exists. The function $D_Va$ has the same properties,
is bounded above by $a$, and preserves all stable
comparisons. Moreover
\[
 (D_Va)(B+V)=(D_Va)(B)+a(V).
\]
If $a(B+V')=a(B)+c'$ for every $B$, the same identity
holds for $D_Va$ with the same $c'$.
\end{lem}
\begin{proof}
Subadditivity gives
$a(B+(r+1)V)-(r+1)a(V)\le a(B+rV)-ra(V)$.
Monotonicity and homogeneity give $a(B+rV)\ge ra(V)$.
Thus the limit lies between zero and $a(B)$.
Monotonicity and stable comparisons pass to the limit by
adjoining $rV$ to both arguments.
For subadditivity use
\[
 a(B+B'+2rV)-2ra(V)
 \le a(B+rV)-ra(V)+a(B'+rV)-ra(V)
\]
and pass to the limit. For $m\ge1$, taking the subsequence
$mr$ gives $(D_Va)(mB)=m(D_Va)(B)$ by homogeneity.
Translation of $r$ by one proves the identity for $V$.
For $V'$ apply the assumed identity to $B+rV$ before
subtracting $ra(V)$.
\end{proof}

Take the mean $a$ at the trivial absolute value and at
every local absolute value, writing $a_0$ and $a_{p,\epsilon}$
to distinguish them. Apply \eqref{eq:pricecover} to $r$
copies with repeated bounds, divide by $r$ and pass to
the limit in the finite sum. In particular, for any short
matrix $B$ the bounds may all be zero, giving
\[
 0\le \sum_{p\in\mathcal P}
       (a_{p,\epsilon}(B)-a_0(B))\le0,\qquad
       a_{p,\epsilon}(B)-a_0(B)\le0.
\]
Thus every summand vanishes. Since $M$ is short, we can
adjoin $rM$ to both sides of each comparison, assigning
zero bounds to the added indices, and subtract the same
$r a_0(M)$ at each place before taking limits. This proves
\eqref{eq:pricecover} for the functions $D_Ma$. Repeating
the zero-bound argument for these functions gives common
values on short matrices again. We may therefore apply
Lemma~\ref{lem:r12_increment} once more with $u_0=I_1$,
preserving the comparisons and the identity for $M$.

Now define at every place
\[
              C(B)=\frac{(D_{u_0}D_Ma)(B)}{(D_Ma)(u_0)}.
\]
The denominator is common to all these choices, including
all $\epsilon$. It is at most one and strictly positive.
Indeed $(D_M a)(M)=a(M)>0$ by
Lemma~\ref{lem:unithard}, while $M$ is a left multiplier
over $D$ applied to the identity of its column size, so
\[
               (D_M a)(M)\le |G|s_0 (D_M a)(u_0).
\]
In fact, using $a=a_0$ here, we have
\begin{equation}\label{eq:c90unit}
 \frac{\exp(\Delta-q\log Z)}{|G|}
 \le (D_Ma)(u_0)\le a(u_0)\le A_0(u_0)\le1 .
\end{equation}
The first inequality uses Lemma~\ref{lem:unithard} for
every repetition before taking the infimum, and the last
uses Proposition~\ref{prop:rawalgebra}. Thus
\eqref{eq:pricecover} holds for the normalized
functions. They satisfy exact unit addition and all
the stable rules. The copies equality and homogeneity
for repetition give
$u C(\pi_{\log u} B)=C(B)$. Since $C(\pi_t B)$ is
decreasing in $t$, the density argument in
Lemma~\ref{lem:supportingcost} gives exact scaling.
These are therefore weights in the required sense.
The same normalized weights also satisfy
\begin{equation}\label{eq:c92final}
 C(B)\le\sum_p\omega_p C_{p,\epsilon_p}(B)
\end{equation}
for all positive scales as in \eqref{eq:c92weighted}.
Indeed the last inequality there, combined with the first,
passes to the means by division by the repetition count.
After adjoining $rM$, subtract $ra_0(M)$ on both sides.
This equals the weighted sum of the corresponding local
subtractions since $M$ is short and the weights sum to one.
Pass to the limit and repeat for $u_0$, using the equality
on short matrices after the first increment. Division by
the common positive denominator proves \eqref{eq:c92final}.
This argument uses only the arithmetic mean bound after
the first subtraction.

Finally the second limit preserves exact addition
of $M$, so the global weight satisfies
\begin{equation}\label{eq:rawgain}
      C(M)=a(M)/(D_Ma)(u_0)
                     \ge s_0\exp(\Delta-q\log Z).
\end{equation}

\subsection{Interchanging two factors}\label{sec:r12_single}
\sectionopening{In this subsection, we use \eqref{eq:excessrows} to
deduce the inequality \eqref{eq:bitprice} for a single
interchange from \eqref{eq:rawgain} for the family of
permutations. This completes the proof of
Theorem~\ref{th:ladder}.}

\begin{proof}[Proof of Theorem~\ref{th:ladder}]
For the global weight just obtained, a scalar integer
$b$ by $a$ matrix $S$ and a matrix $V$ with target of rank $a$,
one has
\begin{equation}\label{eq:excessrows}
                   a+C(SV)\le b+C([I_a,V]).
\end{equation}
Indeed by ordinary matrix multiplication,
\[
 \begin{pmatrix}I_a&V\\0&SV\end{pmatrix}
 =
 \begin{pmatrix}0&I_a\\ I_b&S\end{pmatrix}
 \begin{pmatrix}I_b&0&0\\0&I_a&V\end{pmatrix}
 \begin{pmatrix}-S&0\\ I_a&0\\0&I\end{pmatrix}.
\]
The outer factors are allowed multipliers, including
$-S$ over the smaller order. Use the triangular rule and
exact unit addition on the two sides.

Use $S$ equal to the ordinary scalar matrix of the array
$Y$, with $a=|G|s_0^2$ and $b=s_0^2$. Its external column
index includes an additional $X$. Let $V$ interchange
this copy with the internal $X$ of $J=X\times J'$ and
fix all remaining indices. After $SV$, interchange the
second external $X$ with the internal $X$ once more.
The last permutation and its inverse are over the left
order, since their entries are unshifted integer matrices.
Omitting the unchanged $J'$ index and writing
$(u',w')=P_g(u,w)$ for the permutation of coordinates,
we obtain
\[
 (g,u,v;w)\ \longmapsto\ (g,u,w;v)\
 \longmapsto\ (u',w';v)\ \longmapsto\ (u',v;w').
\]
This is the action of $M$ with $v$ fixed. Thus $SV$ has the same weight as
$s_0$ copies of $M$, and $[I_a,V]$ that of $|G|s_0$
copies of $[I_X,\mathcal T_X]$, by reordering external
indices. Homogeneity on repetitions and \eqref{eq:excessrows}
give
\[
           C([I_X,\mathcal T_X])-s_0
                          \ge\frac{C(M)-s_0}{|G|}.
\]

Fix $0<\theta<\Delta$ and take any sufficiently large
$i$ in Hypothesis~\ref{hyp:ladder}. Put $n=hb_i$, $q=q_i$.
Only now choose $Z'$ with $Z=Z'+1\le e^{\theta/q}$,
the coefficient system, cover, identification and generators.
Regroup the $n$ bits into $h$ consecutive blocks of size
$b_i$ to identify the given factor with $X$. At these
fixed data first take the mean over repetitions, then
the increment along $M$, then the increment along $u_0$.
The common denominator in \eqref{eq:c90unit} is at least
$e^{\Delta-\theta}/|G|$. No rate of convergence of these
three limits uniform in the data is required, since none
of the limits is interchanged with a limit in $i$.

Combining the excess inequality with \eqref{eq:rawgain} gives
\[
 \frac{C([I_X,\mathcal T_X])}{2^n}-1
 \ge \frac{\exp(\Delta-q\log Z)-1}{|G|}
 \ge \frac{e^{\Delta-\theta}-1}{(2h)!}.
\]
Also $c_\theta q^2n\le c_0q_i^2b_i\le1$. This proves
the simultaneous assertion. For any prescribed $Z'$ the
bound eventually holds with $\theta=\Delta/2$
since $q_i\to0^+$. Now $hb_i\to\infty$ and
$e^{\Delta/2}-1\ge\Delta/2$, giving the stated $c$.
\end{proof}

\section{From a crossing inequality to a bound on factorizations}
\label{sec:crossproof}
\sectionopening{In this section, we deduce
Hypothesis~\ref{hyp:ladder} of Section~\ref{sec:raw}
from the crossing inequality of Corollary~\ref{hyp:crossing}.
Theorem~\ref{th:crossbridge} and its applications, including
Corollary~\ref{cor:existflag}, are conditional on the results
of OpenAI \cite{ATG} used in Section~\ref{sec:crossfinite}.
We have not verified the proofs in that preprint.}

We adapt \emph{constantterm}'s argument with four vertices,
two applications of the permutation array, and three
elementary matrix products. A common construction by
successive limits of increments gives the edge weights
in both applications. To choose the scales we need only
compare the values of a single function at $\rho$ and $9\rho$.

\subsection{The crossing condition}\label{sec:r13_cross}
\sectionopening{In this subsection, we identify the four indices
of the crossing tensor in Corollary~\ref{cor:crossarray}.
This gives Corollary~\ref{hyp:crossing}, the only external
obstruction used in the proof of Theorem~\ref{th:crossbridge}.}

For $k\ge1$ let $N=2^k$. On four coordinates
$x_0,x_1,x_2,x_3\in[N]$ write
\[
            \mathsf X_k(x)=\mathbf1_{x_0=x_2}
                                  \mathbf1_{x_1=x_3}.
\]
An array on these four coordinates is of the following
special form. Give each unordered pair $ij$ of vertices
an index $z_{ij}$ with $d_{ij}$ possible values.
At each vertex choose a zero-one function of $x_i$ and
the three incident indices. Multiply the four functions
and sum over all six indices. For $\delta>0$ call the
result thin if the construction can be made, for some
$0\le\theta\le1$, with
\[
 \begin{array}{ll}
         d_{01},d_{23}\le 2^{(\theta+\delta)k},&
         d_{03},d_{12}\le 2^{(1-\theta+\delta)k},\\
         d_{02},d_{13}\le 2^{\delta k}.&
 \end{array}
\]
The parameters and functions may vary from array to
array. For a finite family $\mathcal F$ of such arrays
let $\mathcal N_\epsilon(\mathcal F)$ denote the rational
span of the integer arrays within supremum distance
$\epsilon$ of the real span of $\mathcal F$.

\begin{cor}\label{hyp:crossing}
Conditionally on \cite{ATG} as in \S\ref{sec:crossfinite},
for $\delta=1/16$ and $C=2$, at every sufficiently
large $k$ no family of at most $2^{\delta k}$
thin arrays has
$\mathsf X_k\in\mathcal N_{2^{-Ck}}(\mathcal F)$.
\end{cor}
\begin{proof}
In \eqref{eq:crossarray} take $n=N$, let $a,b,c,d$
be $x_0,x_1,x_2,x_3$, and take
\[
          (i,j,l,h,p,q)
               =(z_{01},z_{12},z_{23},z_{03},z_{02},z_{13}).
\]
Then $T=\mathsf X_k$ and $\mathcal L_\epsilon(\mathcal F)$
from \S\ref{sec:crossfinite} is exactly
$\mathcal N_\epsilon(\mathcal F)$, including the rational
span after approximation. Corollary~\ref{cor:crossarray}
applies since $19<15\sqrt2$ and $2>1+1/32$.
\end{proof}

\begin{thm}\label{th:crossbridge}
Assume the results of OpenAI \cite{ATG} recorded in
\S\ref{sec:crossfinite}, a preprint not verified
here. Then Hypotheses~\ref{hyp:ladder} and~\ref{hyp:bitprice}
hold. In particular the simultaneous volumes of
Theorem~\ref{th:costvolume} exist.
\end{thm}

In the proof below any fixed $\delta,C>0$ and an
unbounded subsequence in Corollary~\ref{hyp:crossing}
would suffice. Its dependence on the preprint
\cite{ATG} enters only through that corollary.
The integer tests of \S\ref{sec:raw} suffice by
Lemma~\ref{lem:roundtest}.

\subsection{Supporting weights for equality tensors}
\label{sec:eqprices}
\sectionopening{In this subsection, we assign weights $p_{ij}$
to pairs of vertices by applying Lemma~\ref{lem:r12_increment}
to a function of tensors. Lemma~\ref{lem:wireprice} and
\eqref{eq:spareprice} allow us to use these weights in
Propositions~\ref{prop:binarygain} and~\ref{prop:freeexchange}.}

Fix finitely many vertices. A tensor has one finite
coordinate set at each vertex. Write its product with
another tensor by juxtaposition for the tensor product
grouped by vertex, and $T^k$ for the $k$-th such power.
A local map applies an integer linear map separately at
each vertex. Work with nonzero zero-one tensors, up to
separate reindexing, using other integer tensors as
approximants. For each pair $i,j$ the tensor $E_{ij}(d)$
has two coordinates of size $d$ and value one exactly
when they agree. Other coordinate sets are singletons.
Write $E_G$ for the product of $E_{ij}(2)^{g_{ij}}$
for a multigraph $G$ with nonnegative integer
multiplicities $g_{ij}$. Thus each edge carries one
binary index. Fix a nonnegative subadditive function
$\tau$ of multigraphs, with $\tau(0)=0$.

Let $f(T)$ be the infimum of $x\ge0$ such that some
constant $b$ suffices for the following assertion.
For all $C,\eta>0$ and all sufficiently large $k$,
\[
    T^k\in\mathcal H_{\exp(Ck)}(\mathcal F),\qquad
    |\mathcal F|\le e^{\eta k},
\]
where each member is an image of some $E_G$ by a
local map, with
\[
      g_{ij}\le bk,\qquad \tau(G)\le kx,\qquad
        \text{local matrix heights}\le e^{bk}.
\]
The graph may vary with the member. All tensors here
are on at least two vertices. This infimum is finite.
For example choose a tree on all vertices. Index each
edge by the support of $T$, enlarged to a set of cardinality
a power of two. At each vertex require that all incident
indices agree, that the common index belong to the support,
and that its coordinate at that vertex be the prescribed
coordinate. Connectedness gives precisely one choice for
each tuple in the support and none for any other tuple.
Tensor powers use the corresponding multiples of this
graph. The singleton tensor has weight zero.

The function $f$ has the following properties.
\begin{enumerate}
\item $f(TU)\le f(T)+f(U)$, $f(T^m)=m f(T)$ for positive
integers $m$, and $f(TU)\ge f(T)$.
\item Suppose for a fixed finite list $R_i$ the powers
$T^k$ admit the preceding approximations with each member
a local image of some $R_i^k$, with local heights bounded
by $e^{bk}$ for a fixed $b$. Then
\begin{equation}\label{eq:substituteT}
                       f(ZT)\le\max_i f(ZR_i)
\end{equation}
for every $Z$.
\end{enumerate}

For subadditivity use all products of the two approximating
families. Lemma~\ref{lem:neartensor} verifies the tests
after increasing $C$ by a fixed factor and a fixed
constant. In this integral case one can also contract a
test first against each approximant in one factor, then
against the actual target in the other factor. All
dimensions and integer heights grow at most exponentially
with a fixed exponent, so each contraction increases
the required test height by at most such a factor.
Use tolerance $\eta/2$ in each family. The graph weights
are subadditive. For homogeneity use exponents divisible
by $m$ in one direction. In the other write an arbitrary
exponent as $mj+a$, $0\le a<m$, and append a fixed exact
representation of $T^a$. Its bounded contribution divided
by $mj+a$ tends to zero before we take the infimum.
For $T'$ a local image of $T$, the
powers of this fixed map have exponential height, and
\eqref{eq:testpull} gives $f(ZT')\le f(ZT)$.
Fixing a supported tuple of $U$ gives $f(TU)\ge f(T)$.

For \eqref{eq:substituteT} append $Z^k$ to the given
approximations. Then substitute approximations to
$Z^k R_i^k$ in each term. A test killing the final
family pulls back through its local map and therefore
kills the corresponding image of $Z^k R_i^k$.
It thus kills the target by the first approximation.
Use \eqref{eq:testpull} twice, noting that the common
exponential dimension and height bounds are available
before choosing $C,\eta$. There are finitely many $i$
so the choices for the inner approximations can be
made uniform. Using tolerance $\eta/2$ at each step and
allowing an arbitrarily small increase on the right gives the claim.

The proof of Lemma~\ref{lem:r12_increment} uses only the
commutative monoid law and the stated properties of the
function. Apply it to the nonzero zero-one tensors under
multiplication, up to separate reindexing, writing
\[
             D_V f(T)=\lim_{r\to\infty}
                           \big(f(TV^r)-r f(V)\big).
\]
The lemma gives $D_Vf\le f$, preserves the properties in
part one, and makes adjoining $V$ exactly additive with
weight $f(V)$. All previous exact addition identities
persist. The operation also preserves
\eqref{eq:substituteT} since one can use $ZV^r$ as
context, subtract the same quantity and pass through
the finite maximum. Apply this successively to any
chosen finite list of tensors and then to the binary
equality tensors on all pairs of vertices. Write $g$
for the resulting function and $p_{ij}=g(E_{ij}(2))$.

One can even require exact addition on every tensor
while preserving all the identities already obtained.
Indeed there are only countably many finite zero-one
tensors up to reindexing on a fixed finite vertex set.
Starting with $g$, take further increments successively
along an enumeration of them. The functions decrease
pointwise and are bounded below by zero. Their limit
satisfies part one and \eqref{eq:substituteT}, since the
maximum there is finite. For any fixed tensor $V$, once
its increment has been taken, the identity for adjoining
$V$ persists at every later step, so it holds in the
limit. The constant in that identity equals the limiting
value at $V$ by taking the singleton context. In particular
for any prescribed $T_0$ there exists such an additive
function below $f$ attaining $f(T_0)$, by starting the
original list with $T_0$. This last choice is made
separately for each $T_0$.

For the finite construction already described we have
\begin{equation}\label{eq:equalityprice}
       g(TE_{ij}(d))=g(T)+p_{ij}\log_2 d,\qquad
                   g(E_G)=\sum_{i<j}p_{ij}g_{ij}\le\tau(G).
\end{equation}
For the first identity compare $d^m$ with the consecutive
powers of two below and above it by restricting indices
at the two vertices. Use $T^m$ as context and divide
by $m$. The second inequality follows from the exact
construction of $E_G^k$ on $kG$. The $p_{ij}$ are
nonnegative and satisfy the triangle inequality.
Contracting the two indices at an intermediate vertex
to their equality indicator gives the edge between
the other two vertices. Thus a path can replace an
edge at the sum of its individual weights.

\begin{lem}\label{lem:wireprice}
Suppose $T^k$ has approximations as in the definition
of $f$, except that $\tau(G)\le kx$ is replaced by
$g(E_G)\le ky$. Then $g(T)\le y$. The same holds with
an arbitrarily small positive increase in $y$.
\end{lem}
\begin{proof}
Take $k=mj$ for fixed $m$. Enlarge each multiplicity
$g_{ab}$ to $j\lceil g_{ab}/j\rceil$ by fixing unused
binary indices to zero at both endpoints. The new graphs are
$j$-fold copies of members of a fixed finite list, since
$\lceil g_{ab}/j\rceil\le bm+1$. Each graph in this
list that is used has weight at most
$my+\sum_{a<b}p_{ab}$ after division by $j$.
More precisely, take as the list all nonnegative integer
vectors $h$ with $h_{ab}\le bm+1$ and
$\sum_{a<b}p_{ab}h_{ab}\le my+\sum_{a<b}p_{ab}$.
This list is fixed before choosing tests or tolerances.
It is nonempty since $T^k$ has a nonzero coordinate and
the corresponding coordinate test of height one prevents
an empty approximating family. In particular $y\ge0$.
For $h_{ab}=\lceil g_{ab}/j\rceil$ the inequalities
follow from $g(E_G)\le mjy$ and nonnegativity of the
weights. The extra indices are removed by coordinate
selection in the local maps, with no increase in height.
Their original height bound $e^{b mj}$ has fixed exponent
$bm$ relative to $j$. A requested test height $e^{Cj}$
is obtained at exponent $C/m$ relative to $k$.
Apply the preserved \eqref{eq:substituteT} to $T^m$
with singleton context. The family can have the required
arbitrary exponential rate in $j$ by using tolerance
$\eta/m$ in $k$. We obtain
$mg(T)\le my+\sum_{a<b}p_{ab}$. Let $m$ tend to infinity.
If the bound is available at every $y+\xi$ with $\xi>0$,
apply this argument first at fixed $\xi$ and then let
$\xi$ decrease to zero. The corresponding size exponent
need not be uniform in $\xi$.
\end{proof}

\paragraph{Four vertices and additional factors.}
At four vertices numbered $0,1,2,3$, take $0,1$ for the
source and $3,2$ for the target, in the indicated orders.
A factorization with parameters $p,p',s,s'$ is a local
image of
\begin{equation}\label{eq:laddercycle}
                E_{03}(p)E_{12}(p')E_{01}(s)E_{23}(s').
\end{equation}
Indeed the entry from $(a,b)$ to $(d,c)$ is
\[
   \sum_{i,j,u,v}
             A(a,i,u)B(b,j,u)C(c,j,v)D(d,i,v)
\]
by taking $u,v$ to index the summands in the two layers.
The formula works in both directions with the same
bounds on local entries. One may ensure
\begin{equation}\label{eq:shrinkwire}
               p\le |\mathcal A|s,\qquad p'\le|\mathcal B|s
\end{equation}
where $\mathcal A,\mathcal B$ are the two source sets.
For example if $p$ is larger, replace $i$ by $(a',u')$,
use the equality indicator of $(a,u)=(a',u')$ at vertex
zero, and put $\sum_i A(a',i,u')D(d,i,v)$ at vertex
three. The new height is at most the cube of the old
size bound. Use the analogous change for the other
pair. The target analogue with $s'$ holds in the
same way. With equal-sized source and target index sets
at the ends of each of these two edges, use the end
with the smaller horizontal size to get both bounds
with $\min(s,s')$.

Lemma~\ref{lem:wireprice} extends to approximations
with additional indices as follows. Suppose a tensor
$T^k$ with two additional equality indices of size $u$
on two fixed pairs admits the tests and cardinalities
of $\mathcal L$, with $u$ and all sizes exponentially
bounded. Write $p_*$ for the sum of the two edge weights
per binary index. Suppose every approximant is a local image of
equality tensors with index set sizes $m_{ij}$, with
exponentially bounded local heights and
\begin{equation}\label{eq:spareprice}
             \sum_{i<j}p_{ij}\log_2 m_{ij}
                   \le ky+p_*\log_2 u+\eta k
\end{equation}
for arbitrarily small tolerance. Then $g(T)\le y$.
Indeed choose an integer $D_*$ with $u\le2^{D_*k}$.
On the additional pairs truncate to $2^{\lfloor\log_2 u\rfloor}$
values and append new binary equality indices to obtain
size $2^{D_* k}$ on each. Put $a=\lfloor\log_2 u\rfloor$ and $v=2^{D_*k-a}$.
The restriction has transpose given by zero padding.
Tensoring with the two equality tensors of size $v$
then pulls a test back by summing at most $v^2$ coefficients
at each entry. Thus the original test exponent need only
be increased by $2D_*\log 2$, independent of the choice
of $u$. The family cardinality is unchanged or decreases.
The local maps are restricted on target coordinates and
tensored with identities, so their heights stay bounded
by the original bound.

Round each $m_{ij}$ up to $2^{\lceil\log_2 m_{ij}\rceil}$
by padding the corresponding source coordinates of the
local maps with zeros. The graph price is now at most
\[
 ky+\eta k+p_*\log_2 u+p_*(D_*k-a)+\sum_{i<j}p_{ij}
 \le k(y+p_*D_*+\eta)+p_*+\sum_{i<j}p_{ij}.
\]
All multiplicities are $O(k)$ with constants independent
of the tests. For any $\xi>0$ take the original tolerance
below both $\xi/2$ and the desired cardinality tolerance,
then absorb the constant into $k\xi/2$ for large $k$.
The new target is exactly the $k$-th power of $T$ with
$D_*$ extra binary indices on each of the two pairs.
Lemma~\ref{lem:wireprice} bounds its base tensor by
$y+p_*D_*+\xi$. Subtract $p_*D_*$ by
\eqref{eq:equalityprice} and let $\xi$ decrease to zero.
This also applies if the four vertices are part of a
larger set with the others trivial, and if both target factors
of a factorization are combined at one vertex. In the latter
case sum the internal target index at that vertex,
which retains an exponential height bound.

\subsection{A quadratic lower bound for the binary exchange}
\label{sec:swaptariff}
\sectionopening{In this subsection, we deduce a quadratic lower bound
for the interchange of two factors of size two from
Corollary~\ref{hyp:crossing}. Proposition~\ref{prop:binarygain}
will give the lower bound needed to choose the scales
in Subsection~\ref{sec:r13_scales}.}

Let $W_D$ interchange the two factors of $D\times D$ for a
finite nonempty set $D$. Write $W=W_{\{0,1\}}$.

\begin{prop}\label{prop:binarygain}
Assume Corollary~\ref{hyp:crossing}, conditional on
\cite{ATG} as above. With $\gamma=1/16$, for every $\rho>0$
\[
      \mathcal L_{\rho,\rho}(W,2\log2+x)
            \quad\Longrightarrow\quad
      x\ge\frac{24}{23}\frac{\gamma^3\log 2}{(4+\gamma\rho)^2}\rho^2 .
\]
\end{prop}
\begin{proof}
Take vertices $A_i,B_i$ for $0\le i\le n$, $n\ge1$.
Let $X$ be the equality tensor with one edge on each
of $A_0B_n,A_nB_0$. A cut after $i$ for $0\le i<n$
groups the vertices into four parts $0,1,2,3$ consisting
respectively of the $A$'s to the left, the $A$'s to the
right, the $B$'s to the right, and the $B$'s to the left.
Index $i$ belongs to the left. Given a multigraph, let
$r_{ab}$ count the edges between parts $a,b$, ignoring
internal edges. Form $\tau$ by averaging over all cuts
the expression
\begin{equation}\label{eq:cutprice}
          \max(r_{01},r_{23})+\max(r_{03},r_{12})
                          +2(r_{02}+r_{13}).
\end{equation}
This is nonnegative and subadditive and vanishes on the
empty graph. Use this $\tau$ in \S\ref{sec:eqprices}.

\paragraph{A uniform gap.}
We have $f(X)\ge1+\gamma$ independently of $n$.
Otherwise for the $\delta$ in
Corollary~\ref{hyp:crossing} fix $n$ with
$f(X)<1+\delta$. Choose an admissible rate strictly
below $1+\delta$ in the definition of $f$, with its
fixed size exponent. At every sufficiently large $k$ the
array $X^k$ is therefore generated in the bounded-test
sense by local images of graphs of average weight at most
$(1+\delta)k$. In each member separately take a cut
having weight at most this. Combine the local maps in
each part, summing the internal edge indices in it. The
new local entries are at most exponential in $k$ since
$n$ is fixed, all original heights are exponentially
bounded and the number of internal binary indices is $O(k)$.
The target has the same four nontrivial indices at
the fixed endpoints for every cut, so always gives
$\mathsf X_k$ with the same ordering.

Replace each binary index on $02$ by two indices
along $01,12$, and each on $13$ by two along $12,23$.
At the intermediate vertex multiply the local function
by the indicator that the two new indices agree. Each old
assignment has exactly one contributing extension, and
the heights do not increase. Add unused binary indices,
fixed at zero, to make opposite sides equal in size.
This gives $v$ indices on each of $01,23$ and $u$ on
each of $03,12$, with $u+v$ at most \eqref{eq:cutprice},
since each diagonal index adds at most two to this sum.
The diagonals now have size one. In particular
$v+u\le(1+\delta)k$ suffices with the full allowance $\delta$.
For $v\le k$ take $\theta=v/k$, so $u/k\le1-\theta+\delta$.
For $v>k$ take $\theta=1$, since then $v/k\le1+\delta$
and $u/k<\delta$. Expand every local
integer map into signed binary digits, each digit a
zero-one function, with a common list of $O(k)$ scalar
coefficients. One can for example use separate digits
for the positive and negative parts. By multilinearity
each approximant is an integer linear combination of
$O(k^4)$ thin arrays. With initial family size
$\le 2^{\delta k/2}$, the resulting family $\mathcal F$
has size at most $2^{\delta k}$ for large $k$.
Annihilating it annihilates the original family.

The target has $16^k$ coordinates and these thin arrays
have height at most $2^{2(u+v)}\le2^{2(1+\delta)k}$
by counting the summation indices. Thus for $\delta=1/16$
we can take $m_k=16^k$ to bound the dimension, the family
size and the heights. In the original approximation use
test exponent $48\log 2$ and cardinality tolerance
$\delta(\log 2)/2$. These choices give test height
$m_k^{12}$ and the initial family bound used above.
No increase in test height is needed for taking signed
digits, since each old array is an exact linear combination
of the new arrays on the same coordinates.

Apply Lemma~\ref{lem:roundtest} with $a=4$. It expresses
$\mathsf X_k$ as a sum of integer arrays each within
$3/(4m_k^4)<2^{-2k}$ of the real span of $\mathcal F$.
Hence $\mathsf X_k\in\mathcal N_{2^{-2k}}(\mathcal F)$,
contradicting Corollary~\ref{hyp:crossing}. For other
fixed positive crossing parameters one may first decrease
$\delta$ to at most $1/16$ and enlarge $m_k$ to
$2^{\lceil\max(4,C) \rceil k}$, increasing the test exponent
accordingly. Only an unbounded set of forbidden $k$ is
needed since the approximations hold eventually.

\paragraph{Weights on the two chains.}
Choose $X$ first in the list for the operations $D_V$
and then all the binary edges. Write $p(A_i,B_j)=D_{ij}$
for the resulting edge weights, so
$D_{0n}+D_{n0}=f(X)\ge1+\gamma$.
Applying \eqref{eq:equalityprice} and \eqref{eq:cutprice}
to the two straight end edges together and to each
pair of successive chain edges together gives
\[
 D_{00}+D_{nn}\le1,\qquad
 p(A_i,A_{i+1})+p(B_i,B_{i+1})\le 1/n .
\]
The second pair crosses just the cut after $i$.
In particular
\begin{equation}\label{eq:edgepricebounds}
                          \gamma/2\le D_{ij}\le1 .
\end{equation}
Indeed bound each crossed end weight by the weight of
the path along the $A$ chain, then through $A_iB_j$,
then along the $B$ chain. Adding uses each chain edge once
and gives $1+\gamma\le2D_{ij}+1$. Conversely, take
two paths from $A_i$ to $B_j$ through the straight end
edges and add to get $2D_{ij}\le1+1$.

\paragraph{Factorization on a rectangle.}
Take a cell with vertices $0=A_i,1=A_{i+1}$,
$2=B_{j+1},3=B_j$ and let
\[
       D=D_{ij},\quad E=D_{i+1,j+1},\quad
       a=p_{01},\quad b=p_{23},\quad l=\min(D,E).
\]
Choose $n=\lceil4/(\gamma\rho)\rceil$, so
$a+b\le 2/n\le l\rho$. Suppose
$\mathcal L_{\rho,\rho}(W,2\log2+x)$ holds.
For its test family at power $k$ with additional dimension $u$,
write $P,Q,S,S'$ for the base-two logarithms of
$p,p',s,s'$ of a factorization and $z=\log_2 u$. Then
\[
       P+Q+\rho(S+S')
           \le 2(k+z)+(x+\eta)k/\log 2.
\]
By \eqref{eq:shrinkwire} and its target analogue we may
take $P,Q\le k+z+\min(S,S')$. Indeed all four outer
dimensions are $2^ku$. If $s\le s'$ compress from the
source and otherwise from the target, replacing each
vertical dimension only if it decreases. These two
replacements concern disjoint pairs of local maps and
leave $s,s'$ unchanged. They preserve the represented
integer array exactly, hence preserve all tests. The
factor heights are still bounded by the cube of the
original size bound and $P+Q$ has not increased.

By the triangle inequality
$|D-E|\le a+b$, so
\[
    aS+bS'+|D-E|\min(S,S')
                       \le (a+b)(S+S')\le l\rho(S+S').
\]
Indeed $|D-E|$ is bounded by the path from one vertical
edge to the other along the two horizontal edges. Also
$(a+b)\min(S,S')\le bS+aS'$. In particular,
\[
 DP+EQ\le l(P+Q)+|D-E|\big(k+z+\min(S,S')\big).
\]
Using $2l+|D-E|=D+E$ gives
\[
        DP+EQ+aS+bS'
             \le (D+E)(k+z)+l(x+\eta)k/\log 2.
\]
The target $W$ is the product of the two binary diagonal
edges of this cell and its additional indices are on $03,12$.
In \eqref{eq:spareprice} take $p_*=D+E$ and
$y=D+E+lx/\log 2$. The extra term $l\eta k/\log 2$
is arbitrarily small relative to $k$ since $l\le1$.
Taking $\eta$ small enough for both this term and the
cardinality bound gives
\[
            D_{i,j+1}+D_{i+1,j}-D_{ij}-D_{i+1,j+1}
                                    \le l x/\log 2 .
\]
Write $l_{ij}$ for the minimum in this cell. Summing
first over $j$ gives the difference between $D_{in}-D_{i0}$
and $D_{i+1,n}-D_{i+1,0}$. Hence
\[
 \gamma\le D_{0n}+D_{n0}-D_{00}-D_{nn}
 \le\frac{x}{\log 2}\sum_{0\le i,j<n} l_{ij}.
\]
In particular $x>0$.

We can improve the estimate $l_{ij}\le1$ near one corner.
Reverse both chains if necessary so $D_{00}\le1/2$, which
just permutes the cell minima. Travel from $A_i$ to $B_j$
through $A_0,B_0$. Up to index $\min(i,j)$ the two
chain errors together are at most $1/n$ per step, and the
remaining single steps also contribute at most $1/n$ each. Thus
\[
 l_{ij}\le D_{ij}\le\tfrac12+\max(i,j)/n .
\]
The function $(1/2-\max(s,t))_+$ decreases in each
variable. Its integral over each grid square is bounded
by its value at the lower left corner times $1/n^2$, so
\[
 \frac1{n^2}\sum_{i,j<n}(1-l_{ij})
 \ge\int_{[0,1]^2}(1/2-\max(s,t))_+\,ds\,dt
 =2\int_0^{1/2}t(1/2-t)\,dt=\frac1{24}.
\]
Consequently $x\ge 24\gamma\log 2/(23n^2)$.
Finally $n\le(4+\gamma\rho)/(\gamma\rho)$, including
when $n=1$, proving the assertion.
\end{proof}

\subsection{Obtaining prescribed partial exchanges}\label{sec:r13_partial}
\sectionopening{In this subsection, we use two copies of $Y(D,h)$ to
prescribe an interchange on any given $r$ of the $h$
positions. The uniform estimate \eqref{eq:partialexchange}
of Proposition~\ref{prop:freeexchange} supplies the
hypotheses of Proposition~\ref{prop:shear}.}

Let $P_r(D,h)$ be the horizontal concatenation of all
maps on $D^h\times D^h$ that exchange the two entries
in precisely an indicated set $Z\subseteq[h]$ of size
$r$, including $Z$ in the first source index.
Each such map exchanges in $Z$ and leaves the other
coordinates unchanged, including on tuples with repeated
entries.

\begin{prop}\label{prop:freeexchange}
For every positive integer $h$ and $\eta>0$ there
exists $\delta>0$ such that for $0<\rho<\delta$, any
finite nonempty $D$, $0\le r\le h$ and $y\in\R$, writing
$L=\log|D|$, the two assertions
\[
       \mathcal L_{4\rho,0}(Y(D,h),2hL+\delta),
        \qquad
       \mathcal L_{\rho,\rho}(W_D,2L+y)
\]
imply
\begin{equation}\label{eq:partialexchange}
       \mathcal L_{\rho,\rho}(P_r(D,h),2hL+ry+\eta).
\end{equation}
More precisely, restrict the indices $Z$ of $P_r(D,h)$
to any nonempty family $\mathcal Z$ of $M$ distinct
$r$-subsets, giving an array $P$. For $0<\rho\le1/2$
and $\xi\ge0$, assume instead
\[
 \mathcal L_{2\rho/(1-\rho),0}(Y(D,h),2hL+\xi),
 \qquad \mathcal L_{\rho,\rho}(W_D,2L+y).
\]
Then $\mathcal L_{\rho,\rho}(P,2hL+ry+\eta)$ holds
whenever $\eta>2\xi+3\rho\log M$.
\end{prop}
\begin{proof}
We prove the more precise statement. Set
$\sigma=2\rho/(1-\rho)$.
Use four vertices in the order of \eqref{eq:laddercycle}.
On graphs use the additive weight $\tau$ with edge values
in units of $\log 2$ given by
\[
             03,12:\ 1,\qquad 01,23:\ \rho,\qquad
                          02,13:\ 1+\rho .
\]
Each diagonal edge can be replaced by its path along
two sides at the same weight. Thus every local image
appearing in the definition of $f$ can be expressed
as a factorization of weight at $(\rho,\rho)$ at most the
given graph weight. Indeed use equality at the new
intermediate vertex and group parallel edges into one
index set. The heights and all size products remain
bounded by an exponential with a fixed exponent.

Suppose the conclusion for $P$ fails. Put
$x=2hL+ry+\eta$, $V=E_{03}(2)E_{12}(2)$.
Then
\[
                      f(PV^t)\ge x+2t\log2
                              \qquad(t\in\Z_{\ge0}).
\]
Otherwise these approximations give the desired factorizations
with additional dimension $2^{tk}$. For each fixed $t$
the new size exponent can depend on $t$ but is independent
of the tests and tolerance. Since $f(V)\le2\log2$, we have
\[
 t(2\log2-f(V))\le f(P)-x
\]
by subadditivity. Letting $t$ grow gives $f(V)=2\log2$,
and subtracting $tf(V)$ before taking the limit gives
$D_V f(P)\ge x$. Take increments first at $V$,
then at $P$, then at every binary edge. The second step
fixes the value $D_Vf(P)$ by exact addition along $P$.
All later steps preserve it and the value of $V$, so
$g(P)\ge x$. With $d_{ij}=p_{ij}/\log2$
we have
\[
      d_{03}=d_{12}=1,\qquad 0\le d_{01},d_{23}\le\rho ,
\]
using $g(V)=2\log2$ and the individual upper bounds.
Write $d=d_{02}+d_{13}$. Apply \eqref{eq:spareprice}
to the assumed factorizations for $W_D$. The four edge
weights are bounded above by the corresponding
coefficients of these factorizations. Since $W_D$ gives the
two diagonal equality tensors of size $|D|$, we get
\begin{equation}\label{eq:diagfree}
                           L(d-2)\le y .
\end{equation}

\paragraph{Two ways to group the target indices.}
For $o=2,3$ choose a permutation $g_o(Z)$ of the $2h$
positions for each $Z\in\mathcal Z$, to be specified
below. Replace the permutation index of $Y(D,h)$ by $Z$,
using the column with index $g_o(Z)$, and group the two
target factors at vertex $o$. Call the resulting tensor
$Y_o$. Before grouping, the new array satisfies the same
factorization bound as $Y(D,h)$. Indeed one selects columns
on the first source factor alone, leaving the additional
identity indices unchanged. Repetitions of a column do
not increase factor heights or middle dimensions. At
power $k$ the transpose of this selection raises test
height by at most $M^k$, so it suffices to request the old
test exponent increased by $\log M$. Put
\[
 \lambda=\min(d_{0o},d_{1o}),\qquad
 u=d_{0o}-\lambda,\quad v=d_{1o}-\lambda .
\]
One of the two weights is one, and their difference in
absolute value is at most $d_{01}$ by the triangle
inequality. Thus $1-\rho\le\lambda\le1$ and
$d_{01}+u+v\le 2\rho\le\sigma\lambda$.
Take a factorization for the assumed bound on $Y(D,h)$ at
power $k$ with additional dimension $w$. Impose
\eqref{eq:shrinkwire} before combining the target indices.
The two source dimensions after selection are $M^k |D|^{hk}w$ and
$|D|^{hk}w$. After grouping, the index on $23$ is
internal to vertex $o$ and contributes zero.
The resulting weight is bounded by
\[
\begin{split}
 &d_{0o}\log p+d_{1o}\log p'+d_{01}\log s\\
 &\quad\le \lambda(\log(pp')+\sigma\log s)
                  +u(k\log M+khL+\log w)+v(khL+\log w).
\end{split}
\]
In particular the coefficient of $\log w$ in the bound
is $d_{0o}+d_{1o}$, since the original allowance was
$2\log w$. The added equalities after grouping run from
the respective source indices to $o$. Apply \eqref{eq:spareprice}
to obtain
\begin{equation}\label{eq:mergedprice}
         g(Y_o)\le hL(d_{0o}+d_{1o})+\xi+\rho\log M.
\end{equation}

\paragraph{The local maps.}
There is an exact local image
\begin{equation}\label{eq:freerouting}
\begin{split}
 E_{01}(M)Y_3Y_2\quad\longmapsto\quad
     P\, &E_{03}(|D|^r)E_{13}(|D|^{h-r})\\
         &{}\cdot E_{12}(|D|^r)E_{02}(|D|^{h-r}).
\end{split}
\end{equation}
To see this, write $(Z,a),b$ for the source indices of $P$ and
$x',y'$ for the target indices at vertices three and two.
Use increasing order within $Z$ and its complement
$Z^c$, and denote concatenation of lists by brackets.
Denote the endpoints of the four extra edges on the
right in displayed order by
\[
                (u_0,u_3),\quad(v_1,v_3),\quad
                         (w_1,w_2),\quad(t_0,t_2).
\]
Vertex zero prescribes $Z$ at its end of $E_{01}(M)$,
and vertex one sums over $\mathcal Z$ at the other end.
The equality tensor leaves exactly the term indexed by $Z$.

Use $[u_0,a_{Z^c}]$ and $[b_Z,v_1]$ as the source lists
to $Y_3$, with prescribed target lists $x',[u_3,v_3]$.
The permutation $g_3(Z)$ at vertex zero sends the first $r$
entries of the second list to $x'_Z$, the last $h-r$
entries of the first list to $x'_{Z^c}$, and the two
other segments to the second target list in order. The
conditions are precisely
\[
      x'_Z=b_Z,\quad x'_{Z^c}=a_{Z^c},\quad
                            u_3=u_0,\quad v_3=v_1.
\]
For $Y_2$ use $[a_Z,t_0]$ and $[w_1,b_{Z^c}]$ as source indices,
with target indices $[w_2,t_2],y'$. Choose $g_2(Z)$ giving
\[
      y'_Z=a_Z,\quad y'_{Z^c}=b_{Z^c},\quad
                            w_2=w_1,\quad t_2=t_0.
\]
These are permutations of positions depending only on
$Z$ at vertex zero. Each selection involves only coordinates
at the vertex in question. At vertex one the summation
index determines both selections. Hence we have local
integer maps with no extra multiplicity. They include $r=0,h$.

Using \eqref{eq:equalityprice}, \eqref{eq:mergedprice}
and subadditivity in \eqref{eq:freerouting} gives
\[
   g(P)+2rL+(h-r)Ld
            \le \rho\log M+hL(2+d)+2\xi+2\rho\log M .
\]
Subtracting the extra edges and using \eqref{eq:diagfree}
gives $g(P)\le 2hL+ry+2\xi+3\rho\log M<x$, a contradiction.
For the original assertion take all $r$-subsets and
\[
 \xi=\delta=\min\left\{\frac12,\frac{\eta}{2(2+3h\log 2)}\right\}.
\]
Since $M\le2^h$ and $\rho<\delta$, the required strict
inequality follows. Also $\sigma\le4\rho$, so lowering
the first coefficient to $\sigma$ only decreases the
factorization weight. This choice of $\delta$ is independent
of $D$, $r$ and $y$.
\end{proof}

\subsection{Removing a variable exponential scale}\label{sec:r13_batch}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:batch}.
It permits us to replace $\mathcal R$ by $\mathcal L$
at a smaller first coefficient in the proof of
Theorem~\ref{th:crossbridge}.}

The allowance $\lambda$ in \eqref{eq:rawtest} results
from the varying coefficient dimension. We remove it
by splitting the tuple of indices into consecutive blocks.
We expand the matrices on both sides of a block in signed
binary digits. The resulting increase in the required test
height at each replacement is
uniform, even when the number of blocks depends on the
requested height.

\begin{prop}\label{prop:batch}
For a fixed integer array $T$ on finite nonempty
index sets and any real $x$,
\[
        \mathcal R_{\lambda,0}(T,x)
             \quad\Longrightarrow\quad
        \mathcal L_{\rho,0}(T,x)
                     \qquad(\lambda>\rho\ge0).
\]
Here $\lambda$ denotes a coefficient. We use
$\Lambda$ for the varying scale in $\mathcal R$.
\end{prop}
\begin{proof}
Write $A,B$ for the source sets and $A',B'$ for the
target sets. Choose an integer $c\ge3$ bounding all
four sizes and the height of $T$. Put
\[
  \gamma=\big(\log(|A'||B'|)+\rho\log(|B'||B|)-x\big)_+,
       \qquad u=\frac{\gamma}{(\lambda-\rho)\log c}.
\]
Choose an integer $L\ge3+u+(-x)_+/\log c$ and a real
\[
          \alpha\ge(2L\log c+x_++1)\max(1,1/\lambda).
\]
All are fixed independently of the test exponent and
tolerance.

Given $C,\delta>0$ let $\eta=\min(\delta,1)/2$.
Take $C_1\ge1$ bounding the size exponent in
$\mathcal R$. Invoke it with tolerance $\eta$ and
test exponent $4C_1(C+14\alpha)$, obtaining $\Lambda$.
Put
\[
 \begin{gathered}
       m=\lceil C_1\Lambda\rceil,\qquad
       k=m\kappa+j,\quad 0\le j<m,\\
       R=c^k,\qquad N=R^L,\qquad E=e^{\alpha k},
                              \qquad H=e^{Ck}.
 \end{gathered}
\]
For every sufficiently large $k$ there is a test family
at power $\kappa$ for $T^\kappa$ with additional dimensions $n,n$,
where $1\le n\le R$, with at most $e^{\eta\kappa}$
members. The test height can be taken at least $HE^{14}$,
the size bound at most $R$ and the weight at most
$x\kappa+2\log n+\eta\kappa$ at $(\lambda,0)$.
Indeed $C_1\Lambda\kappa\le k\le 2m\kappa\le4C_1\Lambda\kappa$
for $\kappa\ge1$, and $m$ stays fixed as $k$ tends
to infinity.

\paragraph{Arrays at an intermediate step.}
Denote by $S_h(p,q)$ the array $T^h$ with additional
factors $p,q$. Start with $S_k(N,N)$ and consider
successively arrays of the form
\[
      Z=W S_h(p,q)V,\qquad
      V=\sum_{\nu=1}^s f_\nu\otimes g_\nu,\qquad
      \mathcal B=\log(pq)+\lambda\log s+xh .
\]
The external indices always remain those of $S_k(N,N)$.
The entries of $W,f_\nu,g_\nu$ have absolute value at
most one. The matrix $W$ has no restriction on its
tensor length. Initially use identity maps, $s=1$ and
$\mathcal B=xk+2\log N$. There will be at most $m$
steps each increasing $\mathcal B$ by at most
$\eta\kappa+2\log2$. Thus at every step for large $k$
we have
\[
        \log(pq)+\lambda\log s
                 \le (2L\log c+x_++1)k .
\]
Indeed at depth $i\le m$ the accumulated increase is at
most $\eta k+2m\log2\le k$ for all sufficiently large $k$,
and $x(k-h)\le x_+k$. This is an induction bound: at
depth $i$ it uses only the estimates for the preceding
$i$ replacements. Consequently $pq,s\le E$, each intermediate individual
index set has size at most $E^2$, and each external
individual index set has size at most $E$. Entries of
$S_h$ have absolute value at most $E$.

\paragraph{Replacing one block.}
Suppose $h\ge\kappa$ and $p,q>R$.
Put $p_0=\lceil p/n\rceil$ and $q_0=\lceil q/n\rceil$.
Embedding $[p],[q]$ in $[p_0]\times[n],[q_0]\times[n]$
gives $S_h(p,q)$ as a local restriction of
\[
                    S_{h-\kappa}(p_0,q_0)
                                      \otimes S_\kappa(n,n)
\]
by splitting tuples in both factors and using the same
embeddings at the target. In the expression
for $Z$ replace the second tensor factor here by a
variable array $D$. This defines an integral linear map
$\Psi(D)$ to the external array. The image of a matrix
unit has height at most $E^{10}$, since each of two
matrix products sums at most $E^4$ terms and the
heights of $W,S_{h-\kappa},V$ are at most $1,E,E$,
respectively. The external array has at most $E^4$
entries. For any external integral test $\ell$ of height $H$,
each coefficient of $\ell\circ\Psi$ is the value of
$\ell$ on one such image, of absolute value at most
$HE^4 E^{10}$. Thus \eqref{eq:rawtest} implies
\[
 \ell(\Psi(D))=0\ \text{for every member }D
       \quad\Longrightarrow\quad \ell(Z)=0 .
\]
The next replacement again starts with the original
external test $\ell$. Only the invocation at a single
block uses $\ell\circ\Psi$, so the increase of test height
occurs only once, independently of the depth.

For a member $D=O_1U_1$ of this family with parameters
$p_1,q_1,s_1,s'_1$, insert the first layer next to $V$
and the second next to $W$. Between them is
$S_{h-\kappa}(p_0p_1,q_0q_1)$, since the intermediate
indices of $D$ are passed through it unchanged.
The new first map is a sum of $ss_1$ tensor products,
by distributing the two decompositions. The embeddings
and reorderings are local. Each matrix in these tensor
products has height at most $E^3$ by summing over
at most $E^2$ entries of products of height at most $E$.
The matrix $O_1$ has height at most $E^3$ from its
decomposition, so the new final matrix has height at most
$E^7$ after multiplication into $W$. The new value of
$\mathcal B$ exceeds the old one by at most
\[
    2\log 2-2\log n-x\kappa+\log(p_1q_1)+\lambda\log s_1
                                      \le2\log2+\eta\kappa ,
\]
using $np_0\le2p$, $nq_0\le2q$.

Set $D_0=\lfloor7\alpha k/\log2\rfloor+1$.
Expand the new $W$ and the two lists of local factors of
the new $V$ in signed binary digits with $D_0$ places.
For each triple of digit positions form the corresponding
digit matrix of $W$ and the sum of the $ss_1$ products of
the corresponding digits of the factors of $V$. The array
before this operation is an integer linear combination
of at most $D_0^3$ such arrays, by distributing the
three expansions. Thus annihilation of all of them
implies annihilation of the original, with no change
in test height. All entries required to be at most one
again have this bound. This completes a step, reducing
$h$ by $\kappa$ and producing at most $e^{\eta\kappa}D_0^3$
arrays per initial array.

\paragraph{Stopping and bounding the final size.}
If $h=j$ or $s\ge R^u$, absorb $S_h$ into $V$ by
slicing $T^h$ on the pair of second-factor indices.
This expresses $T^h$ as a sum of $(|B'||B|)^h$ products
of first-factor slices with matrix units. Keep the
additional identities on both sides. The new middle sizes
are $|A'|^hp, |B'|^hq$. The weight at $(\rho,0)$ is at
most
\[
               \mathcal B+h\gamma-(\lambda-\rho)\log s .
\]
The increase is bounded by $m\gamma$ if $h=j$ and by
zero if $s\ge R^u$.

For $s<R^u$ and $p\le R$, put $C'=W S_h$ and use a
single tensor product in place of $V$. Its first factor
stacks the $f_\nu$ and its second is the identity on the
entire second external source set $Y$.
The new final matrix is given by
\[
     O'_{i,((a,\nu),y)}=\sum_b C'_{i,(a,b)}g_\nu(b,y).
\]
Multiplying gives exactly $Z$. The new middle sizes
are $|A|^h ps$ and $|Y|=|B|^k N$, giving weight at most
$(L+3+u)\log R\le xk+2\log N$. Here $C'$ has height
at most $E^5$ and $O'$ at most $E^7$. If $q\le R$
interchange the two factors in this argument.
In all other cases another replacement is possible,
until $h=j$ after at most $m$ steps.

We can bound the product of the four parameters directly.
Since $R^2\le E$, in the first stopping case the product
of the middle sizes is at most $R^2pq\le E^2$ and the
first length is at most $sR^2\le E^2$. Its local factors
have height at most $E^3$ by multiplication over at most
$E^2$ local indices with entries of $T^h$ bounded by $E$.
Slicing $W$ on the second source and target indices gives
length at most $E^2 E=E^3$ without increasing height.
In the narrow case the stacked middle size is at most
$R^2s\le E^2$, the other at most $E$, and the first
length is one. The same slicing gives length at most
$E^3$ even after interchanging the factors. Thus the
parameter product is at most $E^7$ in both cases, and
this bound covers all factor heights as well.
The weight of each final array is at most
\[
      xk+2\log N+\eta k+m(2\log2+\gamma)
                     \le xk+2\log N+\delta k
\]
for large $k$, and the number of final arrays is at most
$(e^{\eta\kappa}D_0^3)^m\le e^{\delta k}$ eventually.
An integral test of height $H$ annihilating all final arrays
annihilates each preceding family in turn and hence the
initial array. The additional size $N$ is also at most
$E^7$. Indeed, after fixing $C,\delta$ and hence $m$,
we can require both $m(2\log2+\gamma)$ and $3m\log D_0$
to be at most $(\delta-\eta)k$, since $D_0=O(k)$.
Only the threshold for $k$ depends on these choices.
This proves the assertion with size exponent
$7\alpha$ independent of $C,\delta$.
\end{proof}

\subsection{Weighted bounds for Laurent polynomial matrices}\label{sec:r13_laurent}
\sectionopening{In this subsection, we bound the coefficients
of tensor powers of sums and products in
Lemma~\ref{lem:weightcalculus}. Proposition~\ref{prop:shear}
uses these bounds to pass from the partial interchanges
to a single interchange.}

Use the Laurent
indeterminate $z$. Fix $\rho\ge0$ and a real $\mu$.
For $0<\tau\le1$ and a matrix $M(z)$ of Laurent
polynomials over $\Z$ with two source and two target
factors, write $\mathcal C_\tau(M,x)$ for the following
condition. For every $C,\eta>0$, for all sufficiently
large $k$, and separately for every integer $j$, the
coefficient array
\[
                  [z^j] M(z)^{\otimes k}
\]
with additional dimensions $u,u$ belongs to the test space of
a family as in \eqref{eq:rawtest} with $\lambda=1$.
Require a common size bound $e^{B_0 k}$ before choosing
$C,\eta$, including $u$ and the full factorization size.
The integer $u$ may depend on $j$. Require
\begin{equation}\label{eq:weightedladder}
       \tau\log(pp')+\rho\log(ss')
                 \le kx+j\mu+2\tau\log u+\eta k .
\end{equation}
For a zero coefficient use the empty family. For a
constant integer array this is precisely
$\mathcal L_{\rho/\tau,\rho/\tau}(M,x/\tau)$,
by adjusting the arbitrarily small tolerances.

\begin{lem}\label{lem:weightcalculus}
Write an upper bound $x$ at weight $\tau$ to mean
$\mathcal C_\tau(M,x)$.
\begin{enumerate}
\item Multiplying by $\pm z^a$ changes a bound to $x-a\mu$.
Fixed local permutations, restrictions and padding by
zeros preserve bounds. Tensor products add bounds at a
common weight, and $M^{\otimes m}$ has bound $mx$ if and
only if $M$ has bound $x$ for a positive integer $m$.
For an identity $I_m$ on either one of the two factors,
\[
 \mathcal C_\tau(M\otimes I_m,x+\tau\log m)
             \quad\Longleftrightarrow\quad\mathcal C_\tau(M,x).
\]
\item If $M,N$ have bounds $x,y$ at weights $\tau,\tau'$
and can be composed with $\tau+\tau'\le1$, the product
$MN$ has bound $x+y$ at weight $\tau+\tau'$.
\item For a sum of $m\ge1$ same-shaped arrays with bounds
$x_i$ at a common weight $\tau$ put $b=\tau+2\rho$.
The first expression below is a bound, hence so is the second:
\begin{equation}\label{eq:weightedsum}
 b\log\left(\sum_{i=1}^m e^{x_i/b}\right)
 \le \tau\log\left(\sum_{i=1}^m e^{x_i/\tau}\right)
                                      +2\rho\log m .
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
Here every factor and every target coefficient is
integral. All dimensions, heights, numbers of entries
and multiplicities of the operations on one power $k$
below are bounded by $e^{O(k)}$ with a fixed exponent,
independent of $C,\eta$. For coefficient entries of
tensor powers this follows by expanding products of
polynomials from a fixed list. For a product involving
a fixed number of arrays use the bounds on the factorizations,
noting that a factorization of size at most $B$ has entries
bounded by $B^5$ by the four-factor expression in
\eqref{eq:laddercycle} and the bound on the product of
the index sizes.

Consequently any integral linear operation here preserves
the test comparisons after increasing $C$ by a fixed
constant, by \eqref{eq:testpull}. For a bilinear operation
first fix an approximant in the first factor and use
the second test comparison, then fix the second target
and use the first. This also works with a fixed number
of factors by iteration. For sums of targets take the
union of the families. In particular polynomially many
degree choices increase the exponent of the family size
by arbitrarily little if we decrease the original
tolerance. Only $O(k+1)$ degrees per tensor power are
possible.

Whenever approximations for the same index sets require
a common additional dimension, choose an exponentially
bounded integer $U$ at least each existing size. For
an array whose two actual additional dimensions are $u,v$,
tensor with identities of dimensions
$\lceil U/u\rceil,\lceil U/v\rceil$ and restrict both
factors to $U$ values. Choose the same restrictions
on source and target. The intermediate dimensions grow
by the two factors, and the two lengths need not change.
The increase in $\tau\log(pp')$ is at most
\[
            2\tau\log U-\tau\log(uv)+2\tau\log2 .
\]
This is exact compensation up to a bounded error which
can be absorbed by the tolerance. If $M$ has an extra
identity on one factor of dimension $m$, the actual
additional dimensions at power $k$ are $m^k u,u$ up to order.
Choose $U=m^k u$ and tensor the other factor with $I_{m^k}$.
This adds $k\tau\log m$ to the weight while increasing
the allowance for additional dimensions by $2k\tau\log m$.
Conversely, to append the prescribed identity, tensor the
corresponding local map in each layer with $I_{m^k}$,
keeping $u$ unchanged. Only one intermediate size is
multiplied by $m^k$, proving the reverse implication. All added dimensions are bounded by
exponentials with fixed exponents, since a common
maximum suffices.

Shifting by $z^a$ shifts degrees by $ka$ at power $k$,
and signs do not affect annihilation. The local changes
in part one act on the corresponding factors of the
factorization. For a tensor product the coefficient at a given
degree is a sum of products over the two degrees adding
to it. Tensoring factorizations multiplies the corresponding
parameters and the two additional dimensions. Make the latter
common across the summands as just explained. This
proves addition of bounds, hence also the upper bound
$mx$ for the $m$-fold tensor power.

Conversely write $k=mn+a$, $0\le a<m$. For degree $j$ use
\[
 \sum_d [z^{j-d}](M^{\otimes m})^{\otimes n}
                  \otimes [z^d]M^{\otimes a}.
\]
There are boundedly many nonzero residual coefficients,
each with a fixed exact factorization by matrix units.
Tensoring with it pulls a test back by contraction against
a fixed array, multiplying its height by at most a constant
independent of $j,n,u$. Thus exponent $(m+1)C$ at $n$
suffices eventually for exponent $C$ at $k$. With input
tolerance $\eta/2$ the weight before equalization is at most
\[
 nmx+(j-d)\mu+2\tau\log u+\eta n/2+O(1).
\]
The difference $ax+d\mu$ is bounded. Equalization introduces
only a bounded error and union multiplies the family size
by a bounded factor. This proves the assertion uniformly
in $j$ even when the coefficients use different $u$.

For composition choose common additional dimensions before
multiplying. For each product of two factorizations keep
the smaller of the two middle products $pp'$. The
other factorization can be expanded as a sum of at most
the product of its two lengths of matrices of the
form $A\otimes B$. Multiply this sum into the adjacent
layer of the retained factorization. Thus the new length
product is at most the product of the two old length
products, and entries still have exponential bounds
because the contraction sums have exponentially many
terms. For $w,w'$ the two logarithms of the middle
products, use
\[
             (\tau+\tau')\min(w,w')\le\tau w+\tau'w'.
\]
The additional allowances add to $2(\tau+\tau')\log U$,
and the degrees add. Take the union over the possible
degree pairs. This proves part two.

For part three expand the power of the sum by
multiplicities $k_i$, $\sum_i k_i=k$, and degrees $j_i$
in the corresponding $M_i^{\otimes k_i}$. There are
polynomially many such choices. Each contribution is
a sum of
$J=k!/\prod_i k_i!$ simultaneous permutations of the
positions in a single product of coefficient arrays.
Use the integral map summing these permutations on
each approximant to the product. The factor by which
the test height increases is at most exponential since
$J\le m^k$. Keep the extra indices fixed. For each factorization stack the
$J$ copies of its first intermediate factor, one
per permutation, and leave the second intermediate
factor unchanged. Both decompositions use at most $J$
times their old length. Indeed extend each matrix on the
first factor of each copy by zeros outside
its own block. In the product only matching copies meet,
so the sum is realized. The weight increase is at most
$\tau\log J+2\rho\log J$.
By the multinomial expansion,
\[
            \sum_i k_i x_i+b\log J
                      \le kb\log\sum_i e^{x_i/b},
\]
since $J\prod_i(e^{x_i/b})^{k_i}$ is a single term
in the $k$th power of the sum. This bounds both length
increases together with the increase of the middle size.
After equalizing additional dimensions we get the first
bound in \eqref{eq:weightedsum}. For the comparison apply
concavity of $t^{\tau/b}$ to the arithmetic mean of
$e^{x_i/\tau}$ and take logarithms.

The bounds just used at variable powers $k_i$ are
uniform. For any
$\beta>0$ and $k_i\ge\beta k$, the test exponent
$(C+C_*)/\beta$ at $k_i$ covers the final test height and
the increase due to contractions, for a fixed $C_*$
chosen from the size and dimension bounds. For
$k_i<\beta k$ use a single exact factorization for each
coefficient, with additional dimension one. Take the first
map to be the identity and express the coefficient in
the second map by matrix units on the second factor. Its logarithmic size,
weight and the absolute value of $k_i x_i+j_i\mu$ are
each bounded by a fixed multiple of $k_i$ for nonzero
coefficients. This also holds at $k_i=0$ with singleton
indices. The total extra weight is at most a fixed
multiple of $m\beta k$. First choose $\beta$ small
relative to the requested tolerance and take the original
tolerances smaller still. All resulting size exponents
are independent of $\beta$, since both the exact and
the approximate factorizations used fixed size exponents.
The bounded increases from equalizing additional dimensions and
the logarithms of the polynomial counts fit the
remaining tolerance for large $k$. This proves all
quantifier assertions.
\end{proof}

\begin{prop}\label{prop:shear}
Let $\sigma=W_D$, $d=2\log|D|$, $h\ge1$. Suppose for
all $0\le r\le h$ that
\[
            \mathcal L_{9\rho,9\rho}
                (P_r(D,h),hd+9r\mu+1)
\]
holds. Put $b=1/9+2\rho$ and
$\eta_0=(1/9+b\log(h+1))/h$. Then
\[
 \mathcal L_{\rho,\rho}\left(\sigma,\,
 d+18\rho\log2+3\eta_0+\frac{3\mu^2}{4b}\right)
\]
holds. In particular
\begin{equation}\label{eq:shear}
       \mathcal L_{\rho,\rho}\left(\sigma,\,
          d+14\mu^2+3\frac{1+\log(h+1)}{h}+24\rho\right)
\end{equation}
holds.
\end{prop}
\begin{proof}
All additional block indices in the matrices below belong
to the first factor. For an array on the two original
factors, possibly with these additional indices, call
the amount over $\tau d$ in an upper bound its excess.
At weight $\tau=1/9$ consider the block matrix
\[
                              R=[I,\ z\sigma].
\]
In $R^{\otimes h}$ restrict the source indices to tuples
with $r$ occurrences of the second block. The resulting
array, padded by zeros, is $z^r$ times $P_r(D,h)$
after reindexing the choices by their selected sets.
By hypothesis at weight $1/9$ its bound is $hd/9+1/9$,
since the Laurent shift cancels $r\mu$.
Use \eqref{eq:weightedsum} on these $h+1$ summands, then
divide by $h$ using the power rule. The excess for $R$
is at most $\eta_0$.

At the same weight put
\[
   L=\begin{pmatrix}0&I\\I&z\sigma\end{pmatrix},
   \qquad
   D_{ij}(w)=(E_{1-i,1-j}+wE_{ij})\otimes I
                     \qquad (i,j\in\{0,1\})
\]
with the $E_{ij}$ here the two by two matrix units.
The identity on the two factors has bound $\tau d$
by its exact one-term factorization. The matrix $L$ is the
matrix $R$ padded with zeros plus an isolated identity block.
Its excess is at most
$b\log(1+e^{\eta_0/b})$ by \eqref{eq:weightedsum}.
Likewise for
\[
            S_{ij}(c,c')=D_{i1}(cz^{-1})L D_{0j}(c'z)
                                  \qquad (c,c'\in\{1,-1\})
\]
the outer factors have excess bounds
$b\log(1+e^{\mu/b})$ and $b\log(1+e^{-\mu/b})$,
respectively, since multiplication by $z^{-1}$ adds
$\mu$ and multiplication by $z$ subtracts $\mu$.
Composition twice gives $S_{ij}$ weight $1/3$. Using
$(1+e^v)(1+e^{-v})=4\cosh^2(v/2)$, its excess is at most
\[
 3b\log2+b\log\frac{1+e^{\eta_0/b}}2
                 +2b\log\cosh\frac{\mu}{2b}
 \le 3b\log2+\eta_0+\frac{\mu^2}{4b}.
\]
Indeed $\eta_0\ge0$ and $\cosh t\le e^{t^2/2}$ follows
term by term from $(2m)!\ge2^m m!$.

For the signs, the left multiplier sends row $1$ to row
$i$ with multiplier $cz^{-1}$ and row $0$ to row $1-i$
unchanged. The right multiplier sends column $0$ to
column $j$ with multiplier $c'z$ and column $1$ to
column $1-j$ unchanged. Thus in row order $(i,1-i)$
and column order $(j,1-j)$ the four blocks are
$\left(\begin{smallmatrix}cc'I&c\sigma\\0&I\end{smallmatrix}\right)$.
Returning to the usual orders and using $\sigma^2=I$ gives
\[
\begin{split}
  &S_{10}(1,-1)S_{11}(1,1)S_{00}(-1,-1)\\
  &\quad=
  \begin{pmatrix}0&I\\-I&\sigma\end{pmatrix}
  \begin{pmatrix}I&0\\\sigma&I\end{pmatrix}
  \begin{pmatrix}I&-\sigma\\0&I\end{pmatrix}
          =\begin{pmatrix}\sigma&0\\0&\sigma\end{pmatrix}.
\end{split}
\]
The product has weight one. The final matrix is $\sigma$
tensored with a two-dimensional identity on the first
factor. Cancel this factor by Lemma~\ref{lem:weightcalculus},
subtracting $\log2$. Since $9b-1=18\rho$, this proves
the first bound. Now $3/(4b)\le27/4$ and
$\eta_0\le(1+\log(h+1))/h+2\rho$ by $\log(h+1)\le h$.
These imply \eqref{eq:shear}.
\end{proof}

\subsection{Choosing a common sequence of scales}\label{sec:r13_scales}
\sectionopening{In this subsection, we compare $e(9\rho)$ with
$e(\rho)$ along a sequence tending to zero. This proves
Theorem~\ref{th:crossbridge}. Corollary~\ref{cor:existflag}
then gives flags satisfying \eqref{eq:flagacts} and
a lower bound for their displacement.}

\begin{proof}[Proof of Theorem~\ref{th:crossbridge}]
Define
\[
       e(\rho)=\inf\{x:\mathcal L_{\rho,\rho}
                                      (W,2\log2+x)\}.
\]
By Proposition~\ref{prop:binarygain} there is $a>0$
with $e(\rho)\ge a\rho^2$ on $0<\rho\le1$.
Also $e(\rho)\le\rho\log 4$. Use the binary exchange
as the first map, a sum of four products of matrix
units, and the identity as the second map, tensoring
for each power. This is an exact factorization.

There is a fixed $C\ge1$ and there are
arbitrarily small $\rho>0$ such that
\begin{equation}\label{eq:ninefold}
 \mathcal L_{t\rho,t\rho}(W,2\log2+Ct^2e(\rho))
                         \qquad\text{for every }t\ge1 .
\end{equation}
To see this, put $f(s)=e(s)/s^2$ for $s>0$.
It is nonnegative by Proposition~\ref{prop:binarygain}
and $f(s)\le(\log4)/s$. If $f$ is bounded above by $M$,
take $C=1+M/a$. For every $0<\rho\le1$ and $t\ge1$,
$f(t\rho)<Cf(\rho)$. Otherwise take $C=2$. Given
$0<\epsilon<1$, choose $r>0$ with
$f(r)>2(\log4)/\epsilon$. The supremum of $f$ on
$[r,\infty)$ is finite. Choose $\rho\ge r$ with $f(\rho)$
strictly greater than half that supremum. Then
$\rho<\epsilon$ and again $f(t\rho)<Cf(\rho)$ for
all $t\ge1$. In either case $e(t\rho)<Ct^2e(\rho)$,
so the definition of infimum and upward closure give
\eqref{eq:ninefold} without assuming attainment.
The factors may depend on $t$.

Take $u=10^{-5}/C^2$, $\mu=18Cu$ and a positive integer $h$
with $(1+\log(h+1))/h\le u/12$. Use
Proposition~\ref{prop:freeexchange} with this $h$ and
$\eta=1$ to obtain $\delta>0$ before choosing the alphabet.
For each positive integer $i$ prescribe any positive
integer $m_i$, for example $4^i$. Choose a scale
$\rho=\rho_i$ as in \eqref{eq:ninefold} with
$0<\rho<\min(1/i,u/(m_i\log4))$ and put
\[
 b=b_i=m_i\left\lceil\frac{u}{m_i e(\rho)}\right\rceil,
                  \qquad q=q_i=72\rho .
\]
Then $b$ is divisible by $m_i$, and $b\to\infty$ since
$e(\rho)\to0$. As $m_i e(\rho)<u$, eventually
\[
    u\le b e(\rho)<2u,\qquad
    q^2 b\le 72^2\cdot 2u/a,\qquad
    9\rho<\delta,\qquad \rho<u/100 .
\]
In particular, applying \eqref{eq:ninefold} at $72t$ gives
\[
       \mathcal L_{tq,tq}(W,2\log2+t^2/b)
                       \qquad(t\ge1),
\]
since $72^2 C b e(\rho)<2\cdot72^2 C u<1$.
For $D=\{0,1\}^b$ put $d=2b\log2$.
Apply \eqref{eq:ninefold} at $9$ and take the $b$-fold
tensor power using Lemma~\ref{lem:weightcalculus}. This gives
\[
              \mathcal L_{9\rho,9\rho}(W_D,d+9\mu)
\]
since $81Cb e(\rho)\le162Cu=9\mu$.

Suppose $\mathcal R_{q,0}(Y(D,h),hd+\delta)$ holds.
By Proposition~\ref{prop:batch} we obtain
$\mathcal L_{36\rho,0}(Y(D,h),hd+\delta)$.
Apply Proposition~\ref{prop:freeexchange} with $9\rho$
in place of its coefficient and $y=9\mu$. We
obtain every hypothesis of Proposition~\ref{prop:shear}.
By \eqref{eq:shear} and the reverse power rule for
$W_D=W^{\otimes b}$ this implies
\[
 b e(\rho)\le 14(18Cu)^2+u/4+24u/100
                       =0.53536u<u ,
\]
a contradiction. Thus the sequence of $b,q$ just
chosen gives Hypothesis~\ref{hyp:ladder} with
$\Delta=\delta$ and $c_0=a/(2\cdot 72^2 u)$.
Combining Theorems~\ref{th:ladder} and
\ref{th:costvolume} proves the remaining conclusion.
\end{proof}

\begin{cor}\label{cor:existflag}
Under the assumption of Theorem~\ref{th:crossbridge}, for the data of Theorem~\ref{th:costvolume}, use the
constant $c$ supplied by Theorems~\ref{th:crossbridge}
and~\ref{th:ladder}. For every $\epsilon_0>0$ the
trivial place admits a flag with all the inclusions
\eqref{eq:flagacts} and
\[
   d_2(F_{\rm row},F_{\rm col})^2
                       \ge \frac{25}{2304}c^3 2^j N-\epsilon_0.
\]
Alternatively, a single layer width independent of $N$
gives a lower bound $c^3 2^j N/128$ for every $N$.
For the signs and Walsh transform of \S\ref{sec:flagband},
at all sufficiently large $j$ uniformly in $N$, the flags
at this width or any smaller positive width lie outside
the class admitting simultaneous approximation by ordinary
characteristic-zero dimensions defined in \S\ref{sec:r12_finite}.
\end{cor}
\begin{proof}
Put $n=2^j$. Since $T$ spans, choose one word for each
one-site matrix unit and an integer $B_1\ge1$ bounding
their lengths. Concatenating these words on the $N$ sites
gives every matrix unit at length at most $B=NB_1$.
Thus at the trivial place the order contains each
$\pi_B e_{ij}$, and we may take $C=4NB_1$ throughout
the layer construction. The interchange in
\eqref{eq:volumegain} is the matrix of
\eqref{eq:interchangepositive}, so take
$D=25c^3nN/4608$. For $0<\delta\le1/2$,
$b_\delta=\delta/8+\delta^3/2\le\delta/4$.
Theorem~\ref{th:volumeflag} supplies all the inclusions
and gives
\[
 d_2(F_{\rm row},F_{\rm col})^2
 \ge N\left(\frac{25}{2304}c^3 n-4B_1\delta\right).
\]
Taking $\delta\le\epsilon_0/(4NB_1)$ proves the first
claim. For the second it suffices to take
\[
  0<\delta\le\delta_*=
     \min\left\{\frac12,\frac{c^3n}{2048 B_1}\right\},
 \qquad \frac{25}{2304}-\frac1{512}>\frac1{128}.
\]
The choice of lattice may depend on $N$.

For the explicit list in \S\ref{sec:r12_finite}, take
$Z=2$ since the one-site mass is at most $8/5$, and
take $I$ a singleton and $B_1=2n+3$. Even
$\delta=c^3/10240$ works for every $n\ge1$ for which
the volume theorem applies, since $B_1\le5n$.
The sign length is $l=j+7$ and the Walsh length is $3$.
If the finite configurations admitted the indicated
approximations, repairing the inclusions at each mesh
by \eqref{eq:flagrepair} and then taking the mesh limit
would give \eqref{eq:boundedflagdisplacement}. Dividing
both bounds by $N$ would yield
\[
      c^3 2^j/128\le4\big((j+7)^2+(j+7+9/4)^2\big).
\]
This fails for all sufficiently large $j$, independently
of $N$. Shrinking the width further to meet the absolute
tolerance preserves this contradiction.
\end{proof}

The simultaneous comparisons are statements about
volumes of full matrices. Section~\ref{sec:simlen} constructs a common rank and
the compatible lengths at the other places.

\section{The exact weight of an interchange by modular comparison}
\label{sec:modularcost}
\sectionopening{In this section, we determine the least exponent
for interchanging two factors with possibly unequal weights
(Theorem~\ref{th:exactexchange} and
Corollary~\ref{cor:roughexchange}). We also prove a uniform
form of Hypothesis~\ref{hyp:ladder} in
Theorem~\ref{th:eachbinary}.}

Write $W_D$ for the interchange of the two copies of a finite
nonempty set $D$. We retain the order of quantifiers in
Section~\ref{sec:raw}. Both directions of the exact formula
for positive weights use results of the preprint
of OpenAI \cite{ATG}, which we take as hypotheses.
The lower bound uses a modular spectral plane. The construction
in the other direction uses spectral comparison and the squared
midpoint inequality. Theorem~\ref{th:eachbinary} uses the
plane but does not require the converse construction.

\begin{thm}\label{th:exactexchange}
Let $u,v\ge0$ and
\[
          \Lambda(u,v)=\min\{\sqrt{1+uv},1+\min(u,v)\}.
\]
For any finite nonempty $D$ and real $x$,
\[
     \mathcal L_{u,v}(W_D,x)
             \quad\Longleftrightarrow\quad
     x\ge 2\Lambda(u,v)\log|D|.
\]
The construction for $\Leftarrow$ needs no additional factors
and uses only local entries in $\{0,1\}$. Moreover for
fixed test exponent $C$ and tolerance $\eta$ the number
of family members may be bounded independently of the
power $k$. For $uv>0$ the
equivalence assumes the results of \cite{ATG} stated in
Subsection~\ref{sec:r13_comparison}. For $uv=0$ the equivalence does not require those results.
\end{thm}

\subsection{Modular comparison and the midpoint inequality}
\label{sec:r13_comparison}
\sectionopening{In this subsection, we state the comparison
\eqref{eq:mcompare} used in Lemma~\ref{lem:modalprice}.
We fix the normalization of spectral points and recall the
midpoint inequality needed for \eqref{eq:quadmod}.}

Fix a finite set of at least two vertices. The direct
sum of tensors uses separate blocks at every vertex,
and the product groups the tensor factors at each vertex.
A restriction is the result of applying a local linear
map at every vertex. We recall the following precise
statements of \cite[pp.~7--9, Def.~5.1, p.~12,
Lemmas~5.2--5.3, pp.~12--14, \S5.2, p.~14, and
Thm.~5.8, p.~16]{ATG}.

\begin{enumerate}
\item For integral tensors write $X\preceq_M Y$ if
for each $\epsilon>0$, each positive integer $c$, and
all sufficiently large $j$, one can write
\begin{equation}\label{eq:mcompare}
      X^j=P_j+G_j+L_j,\qquad
      G_j\in2^{cj}\Z\text{ entrywise},\qquad
      \|L_j\|_\infty\le 2^{-cj}.
\end{equation}
Here $P_j$ is a restriction of a direct sum of at most
$2^{\epsilon j}$ copies of $Y^j$ by dyadic matrices.
Both their absolute entries and denominators are bounded
by $2^{O(j)}$, with constants allowed to depend on
$X,Y,\epsilon,c$. There is no magnitude restriction on
$G_j$, and the two errors can occur in the same entry.
For rational tensors choose integral representatives by
nonzero scalar rescaling. These choices give the same
relation by transitivity and inclusion of rational
restriction \cite[Lemma~5.2, pp.~12--13]{ATG}. Indeed
a nonzero rational rescaling and its inverse can each
be applied at one vertex.
\item A modular spectral point $\phi$ on these vertices
takes nonnegative real values on rational tensors. It is
additive on direct sums, multiplicative on products,
one on the unit tensor and zero on the zero tensor.
It is monotone under restriction and under $\preceq_M$.
Conversely $\phi(X)\le\phi(Y)$ for all modular spectral
points implies $X\preceq_M Y$.
\item Use $H=a\log\phi$ with $a>0$, in natural logarithms.
Let $d_{ij}=H(E_{ij}(2))/\log2$. Then
$H(E_{ij}(s))=d_{ij}\log s$ by comparing powers, as
in \eqref{eq:equalityprice}. The $d_{ij}$ are a
pseudometric. Every finite planar configuration occurs
with its Euclidean distances. One can use compatible
values on the whole plane, unchanged by adjoining
trivial factors or grouping factors at a common point.
We may take $H=0$ on nonzero tensors at just one point.
The convention on zero tensors is always $H(0)=-\infty$.
\end{enumerate}

In the third assertion the planar values in the cited
paper use base two. Multiplying those values by $\log2$
gives our convention, so a unit segment has binary wire
value $\log2$. Moving a leg of dimension $q$ between
vertices $i,j$ contributes at most $d_{ij}\log q$ in either
direction: tensor with $E_{ij}(q)$ and contract at the
old vertex against the equality of its two indices.
In particular grouping legs at distance zero preserves
the value. For a sum on a fixed set of vertices of
positive diameter the direct sum and its restriction give
\begin{equation}\label{eq:msum}
   H\left(\sum_i T_i\right)\le
                 a\log\left(\sum_i e^{H(T_i)/a}\right).
\end{equation}
The number $a$ is the value of a binary index shared by
all vertices divided by $\log2$. Thus $a$ is at most
the length of any spanning tree, by copying the binary index
along the tree, and at least any pair distance,
by retaining just two endpoints. When auxiliary vertices
are deleted one must use the scale of the remaining
vertices. Indeed on the remaining set $S$ let $a_S$ be
the value of its shared binary index divided by $\log2$,
computed with trivial factors elsewhere. For $a_S>0$
the spectral point on $S$ is $\exp(H/a_S)$ by
\cite[\S3.2, pp.~8--9, and \S5.2, p.~14]{ATG}.
For $a_S=0$ all the legs can be grouped at one vertex,
where every nonzero tensor has value zero. In this case
the maximum of the summand values bounds the sum.

We will also use the squared midpoint inequality of
\cite[Prop.~3.3 and Thm.~3.4, p.~9]{ATG}. Every
metric quotient of such a finite spectral configuration
embeds isometrically in a geodesic space in which a
midpoint $m$ of $a_1,a_2$ satisfies
\[
      2d(z,m)^2\le d(z,a_1)^2+d(z,a_2)^2
                                       -\tfrac12d(a_1,a_2)^2 .
\]
Indeed the modular points are ordinary spectral points
over $\Q$ with further monotonicity. Multiplication of
all distances by a common constant preserves this
inequality. No extension retaining modular monotonicity
is needed for this part.

\subsection{From bounded tests to spectral inequalities}
\label{sec:mtocard}
\sectionopening{In this subsection, we pass from integral tests
to modular comparison in Lemma~\ref{lem:modalprice}. We
account for the additional identity factors used in
Theorems~\ref{th:exactexchange} and~\ref{th:eachbinary}.}

\begin{lem}\label{lem:modalprice}
Suppose an integral nonzero tensor $T$ has the following
property. There is a constant $B$ such that for each
$C,\eta>0$ and all sufficiently large $k$,
\[
        T^k\in\mathcal H_{\exp(Ck)}(\mathcal F),
                    \qquad |\mathcal F|\le e^{\eta k}.
\]
Each member is an integral local image of some $E_G$
with at most $Bk$ edges and local heights at most $e^{Bk}$.
For a fixed modular value $H$ suppose the graphs
can be taken with $H(E_G)\le (y+\eta)k$. Then $H(T)\le y$.
\end{lem}
\begin{proof}
Fix an integer $m\ge1$ and $\sigma>0$. Write $k=mj$.
Round the multiplicity of each pair up to a multiple of
$j$, fixing the extra binary indices to zero at both
ends. The resulting graph consists of $j$ copies of a
graph $A$ with
\[
          A_{ab}\le Bm+1,\qquad
          H(E_A)\le m(y+\sigma)+\sum_{a<b}H(E_{ab}(2)),
\]
provided $\eta\le\sigma$. Let $Y_m$ be the direct sum
of one $E_A$ for every graph satisfying these bounds.
The number of summands is polynomial in $m$.
Each member is now a local image of $Y_m^j$ by
projecting onto the block with the same $A$ in all
$j$ positions. These projections do not enlarge the
height.

We claim $T^m\preceq_M Y_m$. Given $\epsilon,c$ as
in \eqref{eq:mcompare}, take $\eta$ so small that
$e^{\eta m}\le 2^\epsilon$ and $\eta\le\sigma$.
Let $v$ be the number of vertices and $Q$ the number
of coordinates of $T$. Choose an integer
\[
 A>\max\{1,c,\epsilon,m\log_2 Q,\,
               Bm(1+v/\log2)\},\qquad M_j=2^{Aj}.
\]
Indeed each member has height at most
$2^{B k}e^{vBk}$ by contraction, and the coordinate
and family counts are bounded by $Q^{mj}$ and
$2^{\epsilon j}$. Thus $M_j$ bounds all three quantities
independently of $C$. Take $C=12A(\log2)/m$, so the
available height is $M_j^{12}$. Lemma~\ref{lem:roundtest}
with $a=4$ and $t=2^{-cj}$ gives an integral $Z_j$ and
$0\le a_f\le1$ such that
\[
 \left\|T^{mj}-2^{cj}Z_j-\sum_f 2^{cj}a_f f\right\|_\infty
       \le \frac{2^{cj}}{4M_j^4}\le 2^{-cj}/4 .
\]
Set $G_j=2^{cj}Z_j$. Round each $2^{cj}a_f$ down to
a multiple of $2^{-(2A+c+1)j}$. This changes the sum
entrywise by at most $M_j^2 2^{-(2A+c+1)j}\le 2^{-cj}/2$.
The rounded sum is $P_j$: use one copy of $Y_m^j$ per
member, scaling the local map at just one vertex of that
copy by the rounded coefficient. The new entries have
absolute value at most $2^{cj}e^{Bmj}$ and denominators
dividing $2^{(2A+c+1)j}$. The number of copies is at
most $2^{\epsilon j}$, and the remaining discrepancy
is $L_j$.
This proves the claim with both errors as stated.

Consequently $mH(T)\le H(Y_m)\le m(y+\sigma)+O(\log(m+1))$
by additivity of $\phi$ on direct sums. Let $m$ tend
to infinity and then $\sigma$ to zero.
\end{proof}

\begin{lem}\label{lem:r13_cancel}
In Lemma~\ref{lem:modalprice} allow the tested tensor to be
\[
 T^k\prod_{e\in P}E_e(w_e),\qquad
 \text{with graph bound }\quad
 (y+\eta)k+\sum_{e\in P}d_e\log w_e .
\]
Here $P$ is a fixed finite set of vertex pairs and
$d_e=d_{ij}$ for $e=\{i,j\}$. The positive integers
$w_e\le e^{Bk}$ may depend on the test parameters and
on $k$, but are common to the family in a given test.
Then $H(T)\le y$. In particular two additional equalities
of the same size $w$ on pairs $ij,lm$ allow the term
$(d_{ij}+d_{lm})\log w$.
\end{lem}
\begin{proof}
Choose a positive integer $D_*\ge B/\log2$ before any
test parameters. Put $s_0=\sum_{e\in P}d_e$ and
$T_*=T\prod_{e\in P}E_e(2^{D_*})$. Given $C,\eta>0$,
invoke the hypothesis at tolerance $\eta/2$ and exponent
$C+|P|D_*\log2$. Put $b_e=\lfloor\log_2 w_e\rfloor$,
so $0\le b_e\le D_*k$. On each pair retain the first
$2^{b_e}$ indices at both ends and tensor with an equality
of size $2^{D_*k-b_e}$. Reordering indices gives $T_*^k$.

To pull back a test, sum its entries along the matching
indices of the newly inserted equalities and pad the
discarded coordinates by zero. Each sum contains at most
$2^{|P|D_*k}$ entries. Thus the exponent chosen above
covers every integral test of height $e^{Ck}$, without
knowing the $w_e$ when making that choice. The number
of family members does not increase. In a local image
the projections select rows, and the new binary edges
pass through identity maps. Thus local heights do not
increase and there are at most $(B+|P|D_*)k$ edges.
Their values are at most
\[
 (y+s_0D_*\log2+\eta/2)k+
       \sum_{e\in P}d_e(\log w_e-b_e\log2).
\]
The last sum is at most $s_0\log2$, hence at most
$\eta k/2$ eventually. Lemma~\ref{lem:modalprice} gives
$H(T_*)\le y+s_0D_*\log2$. Multiplicativity of the
spectral point gives $H(T_*)=H(T)+s_0D_*\log2$.
\end{proof}

For nonbinary edge sizes, first combine all equalities
on each pair into one. Increasing its size to the next
power of two and projecting back adds at most
$d_{ij}\log2$ per pair to the bound. The number of pairs
is fixed. Grouping vertices contracts internal indices
locally, preserving exponential bounds on heights since
there are at most exponentially many terms.

\subsection{The quadrilateral and the converse construction}
\label{sec:r13_quad}
\sectionopening{In this subsection, we prove
Theorem~\ref{th:exactexchange}. A planar quadrilateral gives
the lower bound. For the upper bound we first establish
\eqref{eq:quadmod} and then use subdivision to control the
two diagonals simultaneously.}

\begin{proof}[Proof of Theorem~\ref{th:exactexchange}]
First take $u,v>0$. Put $u'=\min(u,v+2)$,
$v'=\min(v,u+2)$. Place vertices $0,1$ at
$(\mp u'/2,0)$ respectively, and $3,2$ at
$(\mp v'/2,\sqrt{1-(u'-v')^2/4})$ respectively.
Since $|u'-v'|\le2$ the height is real, including
zero in the collinear case. The legs $03,12$ have length
one. Each diagonal has squared length
\[
  1-\tfrac14(u'-v')^2+\tfrac14(u'+v')^2=1+u'v'.
\]
Writing $t=\min(u,v)$ gives
$1+u'v'=1+t\min(\max(u,v),t+2)=\Lambda(u,v)^2$.

Use the planar modular value on these four vertices.
For $\mathcal L_{u,v}(W_D,x)$ at power $k$ with additional
dimension $w$, each member of the test family in
\eqref{eq:laddercycle} has a presenting graph of value
\[
 \log(pp')+u'\log s+v'\log s'
 \le (x+\eta)k+2\log w .
\]
Passing to binary edges requires at most
$(2+u'+v')\log2$ and the number of edges is at most
$4+\log_2(pp'ss')=O(k)$ uniformly in the tests.
Use half the requested tolerance to absorb the constant.
With source order $0,1$ and target order $3,2$ the
interchange ties $0$ to $2$ and $1$ to $3$, whereas
the additional identities tie $0$ to $3$ and $1$ to $2$.
Thus the tested tensor is
\[
 (E_{02}(|D|)E_{13}(|D|))^k E_{03}(w) E_{12}(w).
\]
Since $d_{03}+d_{12}=2$, Lemma~\ref{lem:r13_cancel}
cancels precisely $2\log w$ and gives
$x\ge(d_{02}+d_{13})\log|D|=2\Lambda(u,v)\log|D|$.

For the reverse inequality consider any modular
spectral point on four vertices. Rescale its distances
so that
\[
        \max(d_{03},d_{12},d_{01}/u,d_{23}/v)=1 .
\]
The original maximum is positive since the four
sides span a connected graph and together can supply
the shared binary index. In the geodesic extension
the midpoint inequality gives
\begin{equation}\label{eq:quadmod}
     d_{02}^2+d_{13}^2
                \le d_{03}^2+d_{12}^2+d_{01}^2+d_{23}^2 .
\end{equation}
Indeed take the midpoint $m$ of $02$ and apply the
inequality from vertices $1,3$, using
$d_{13}^2\le2d_{1m}^2+2d_{3m}^2$.
In fact
\[
     d_{02}^2+d_{13}^2-d_{03}^2-d_{12}^2\le 2d_{01}d_{23}.
\]
To see this, divide the segments $01,32$ into $a,b$
equal intervals respectively. Apply \eqref{eq:quadmod}
to the four endpoints of every pair of intervals.
Indeed, for subdivision points $x_i$ from $0$ to $1$
and $y_j$ from $3$ to $2$, put $F_{ij}=d(x_i,y_j)^2$.
The difference to be summed is
$F_{i,j+1}+F_{i+1,j}-F_{ij}-F_{i+1,j+1}$.
Its sum is $F_{0b}+F_{a0}-F_{00}-F_{ab}$, while the
upper bounds sum to $(b/a)d_{01}^2+(a/b)d_{23}^2$.
Minimize over positive rational $b/a$, using limits if
one distance is zero. It follows by Cauchy--Schwarz
that $d_{02}+d_{13}\le2\sqrt{1+uv}$.
Going round the shorter base gives the additional
bound $2+2\min(u,v)$. Thus in this normalization
\[
           H(W_D)\le x_0:=2\Lambda(u,v)\log|D|.
\]

For each positive integer $m$ use just four alternatives.
Writing $w_e=1,1,u,v$ on sides $e=03,12,01,23$
respectively, put
\[
     Y_m=\bigoplus_e E_e(2^{b_e}),\qquad
     b_e=\left\lceil\frac{mx_0}{w_e\log2}\right\rceil .
\]
At least one side has $d_e=w_e$. Thus
$H(Y_m)\ge mx_0\ge H(W_D^m)$ for every modular point
with its own normalization, so
$W_D^m\preceq_M Y_m$. This suffices with a size exponent
fixed before the test exponent and the tolerance, as
follows.

Write $W_0=\sum_e w_e$, $w_+=\max_e w_e$ and
$w_-=\min_e w_e>0$. Given $\eta>0$, choose an integer
$m\ge1$ and $0<\theta\le1$ so that
\[
   (w_+\log2+W_0\log8)/m<\eta/4,\qquad
   2W_0\theta\log2<\eta/4.
\]
For $k=mj+r$, $0\le r<m$, use \eqref{eq:mcompare}
with $\epsilon=1$, and tensor through with the
exact $W_D^r$. Realize the latter by two identity
factors of size $|D|^r$ and an exchange in the first
layer expressed as $|D|^{2r}$ products of matrix units.
Each of the $2^j$ possible copies of $Y_m^j$ expands into
$4^j$ blocks, each a product of the four side equalities.
Their local maps have dyadic height $O(j)$
for fixed $c,m$. Expand each map in positive and
negative binary digits. This gives a linear combination
of at most $8^j O_{c,m}((j+1)^4)$ contractions with
zero-one local maps, including the tensor factors
for the remainder. The scalars of this linear
combination need no bound. The four-factor identity
\eqref{eq:laddercycle} gives factorizations with
\[
 \begin{split}
  \log(pp')+u\log s+v\log s'
        &\le j(mx_0+\max_e w_e\log2)+O_D((1+u)r),\\
  \log(pp'ss') &\le j(mx_0/\min_e w_e+\log2)
                                               +4r\log|D|.
 \end{split}
\]
These estimates suffice for the exponential
cardinality allowance. We now bound the number of
family members independently of $k$.

\paragraph{Grouping the binary contractions.}
Each scalar in the expansion above has the form
$\pm2^a$ with $|a|\le K_{c,m}(j+1)$ for a fixed constant:
each of four dyadic maps contributes one signed binary
place, since both magnitude and denominator are bounded
by an exponential in $j$. Put $l=\lceil\theta k\rceil$.
Group the terms by sign, by $\lfloor a/l\rfloor$, and by
the four integers $\lceil(\log_2 n_e)/l\rceil$, where
$n_e$ are the four side sizes $p,p',s,s'$.
There are boundedly many groups for fixed $c,m,\theta$.
Indeed every $\log n_e$ lies between zero and
$Kk$, where $K=x_0/w_-+\log2+4\log|D|$ by the second
estimate above.

Within a group take out the common signed scalar
$\pm2^{l\lfloor a/l\rfloor}$. The remaining coefficient
of each term is a positive integer less than $2^l$,
even for negative $a$. Repeat that contraction with
this multiplicity. Pad its four indices by zeros to
the common sizes $2^{l\lceil(\log_2 n_e)/l\rceil}$.
If there are $J$ terms after repetition, append an index
in $[J]$ to every side. At each vertex put zero unless
both added indices agree, and otherwise use the
binary local map of that index. The cycle is connected,
so all added indices coincide in any nonzero contribution.
Each added index occurs once in the resulting sum of contractions,
with no change to the external indices. This realizes
the whole group after removal of its scalar by one
factorization with zero-one local entries.

The increase of each side logarithm is at most
\[
 l\log2+\log J\le 2l\log2+j\log8+O_{c,m}(\log(j+1)).
\]
Thus the total weight is at most
\[
 kx_0+j(w_+\log2+W_0\log8)+2W_0\theta k\log2
                      +O_{D,u,v,c,m}(\log(k+1)),
\]
which is at most $kx_0+\eta k$ eventually. Also the
logarithm of the product of sizes is at most
$(K+4(2\log2+\log8+1))k$ eventually. This exponent
precedes $C,\eta$, since only the threshold absorbs the
logarithmic error. The bounded number of groups is at
most $e^{\eta k}$ for large $k$.

Given $C$ in the test, take $c$ so large that
\[
         2^{cj}>2e^{Ck}|D|^{4k}
\]
for all sufficiently large $j$ and $0\le r<m$.
Any integral test of height at most $e^{Ck}$ killing
the family kills the entire restricted term in
\eqref{eq:mcompare} tensored with $W_D^r$. Its
value on the target is therefore within $1/2$ of
a multiple of $2^{cj}$. This value is an integer
of absolute value less than $2^{cj}/2$, so it is zero.
The prescribed comparisons follow with additional dimension one.

Finally suppose $uv=0$. At power $k$ use $p=p'=|D|^k$.
Take the identity in the factor of positive weight, if
any, and realize the interchange in the other by the sum
of $|D|^{2k}$ products $e_{ij}\otimes e_{ji}$ of matrix
units. If both weights vanish either order works.
This single exact array gives the bound $2k\log|D|$.
Conversely, decreasing both weights to zero preserves any
given bound. Lemma~\ref{lem:ranktest} below applies since
$\mathcal L$ implies $\mathcal R$ and $W_D$ is a permutation
of rank $|D|^2$. The proof of that lemma uses only integral
tests. Thus $x\ge2\log|D|$, including when $|D|=1$.
\end{proof}

\subsection{Interchange with a variable size exponent}
\label{sec:r13_variable}
\sectionopening{In this subsection, we remove the varying size
exponent at the expense of decreasing both positive weights
(Lemma~\ref{lem:batchboth}). Lemma~\ref{lem:ranktest}
handles the boundary case, completing the argument for
Corollary~\ref{cor:roughexchange}.}

\begin{lem}\label{lem:batchboth}
For a fixed integral array $T$ on finite nonempty index sets,
any real $x$ and $\lambda>\rho\ge0$, $\mu>\sigma\ge0$,
\[
      \mathcal R_{\lambda,\mu}(T,x)
                         \ \Longrightarrow\
      \mathcal L_{\rho,\sigma}(T,x).
\]
\end{lem}
\begin{proof}
We give the changes to the proof of
Proposition~\ref{prop:batch}, retaining its notation.
Keep its $\gamma$ and put
\[
 \begin{split}
 u&=\frac{\gamma}{\min(\lambda-\rho,\mu-\sigma)\log c},\\
 L&\ge3+2\rho+(1+\rho+\sigma)u+(-x)_+/\log c,\\
 \alpha&\ge(2L\log c+x_++1)\max(1,1/\lambda,1/\mu),
 \end{split}
\]
with $L$ an integer. Maintain the outer matrix $W$
as a sum of $t$ products just like the inner $V$,
also with factors of height at most one. Use
\[
     \mathcal B=\log(pq)+\lambda\log s+\mu\log t+xh .
\]
In fact the induction bounds the product $pqst$ by $E$:
\[
 \min(1,\lambda,\mu)\log(pqst)
 \le\mathcal B-xh\le (2L\log c+x_++1)k .
\]
The second inequality uses at most $m$ previous increases
of size $\eta\kappa+2\log2$, exactly as before.
Now $W$ has height at most $E$, so the pullback
estimate uses $HE^{15}$. Accordingly request exponent
$4C_1(C+15\alpha)$ in $\mathcal R$. Multiplication
into the two outer matrices multiplies both lengths,
and gives individual matrix heights at most $E^3$
on both sides by the same local index bound.
The increase in $\mathcal B$ is bounded by
\[
   2\log 2-2\log n-x\kappa+\log(p_1q_1)
              +\lambda\log s_1+\mu\log s'_1
                    \le2\log2+\eta\kappa .
\]
Use four digit positions in the expansion, giving
$D_0^4$ choices. Since the number of steps is bounded
independently of $k$, the resulting family still meets
the requested cardinality bound eventually.

For $h=j$ or $\max(s,t)\ge R^u$ absorb $S_h$ into
the first factor of the composition as before. The final weight is at most
\[
    \mathcal B+h\gamma-(\lambda-\rho)\log s
                                  -(\mu-\sigma)\log t,
\]
which adds at most $m\gamma$ if $h=j$. If
$\max(s,t)\ge R^u$ the sum of the two subtracted terms is at least $u\log R\min(\lambda-\rho,\mu-\sigma)
=k\gamma$, so there is no increase.

Otherwise $s,t<R^u$. If $p\le R$, make the same
absorption. The first middle size is at most $R^2$,
the first length at most $sR^2$ and the second length
is still $t$. Apply the target analogue of
\eqref{eq:shrinkwire} to the second middle index.
More explicitly, write $G_a(z,y)$ and $H_b(y',z)$ for
the two local matrices on this side with middle index
$z$, source $y$, target $y'$ and summand indices $a,b$.
When this reduces the size, replace $z$ by $(w,d)$
ranging over the second external target and $[t]$.
The two new entries are
\[
 \sum_z H_d(w,z)G_a(z,y),\qquad
 \mathbf1_{w=y'}\mathbf1_{d=b}.
\]
Summation over $w,d$ recovers the old contraction at
every fixed $a,b$. Thus the second middle size is at
most $|B'|^kNt\le R^{L+1+u}$. The weight is at most
\[
    (L+3+u+\rho(u+2)+\sigma u)\log R
                                \le xk+2\log N .
\]
For $q\le R$ compress the first middle index using
$|A'|^kNt$ instead. Both arguments use the unchanged
length $t$ at the target end.

In either stopping case absorption multiplies the product
of middle sizes by at most $R^2$ and the first length by
at most $R^2$. Compression never increases a size. Hence
the final parameter product is at most $ER^4\le E^2$
since $\alpha\ge 2L\log c$ and $L\ge3$. The absorbed
local matrices have height at most $R^2$: the additional
identity fixes its own index, so at most $R$ entries
of height at most $R$ are summed against factors of
height one. The target factors still have height one.
The displayed compression therefore has height at most
$RE\cdot R^2\le E^2$, since the old middle size is at
most $R\max(p,q)$. Thus $2\alpha$ is a size exponent
independent of $C,\delta$. The terminal test argument
is unchanged.
\end{proof}

\begin{lem}\label{lem:ranktest}
For any nonzero integral matrix $T$ in the two-factor
format, put $r=\operatorname{rank}_{\Q}T$. Then
\[
 \mathcal R_{0,0}(T,x)\quad\Longleftrightarrow\quad
 \mathcal L_{0,0}(T,x)\quad\Longleftrightarrow\quad
 x\ge\log r .
\]
The lower bound requires only integral tests of height one.
\end{lem}
\begin{proof}
For the rank obstruction under
modular comparison see \cite[Lemma~5.2, pp.~12--13]{ATG}.

Suppose $X\in\mathcal H_H(\mathcal F)$ has rank $n>0$
and the integral matrices in $\mathcal F$ have height at
most $M\ge1$. Select $n$ independent columns of $X$.
On those columns stack the members of $\mathcal F$
vertically and let $d$ be the rank of this stack. Then
for every integer $1\le L\le H$,
\[
 (L+1)^n\le (2LnM+1)^d,\qquad
 d\le\sum_{f\in\mathcal F}\operatorname{rank}_{\Q} f .
\]
Indeed choose $d$ rows spanning the row space of the
stack. Their simultaneous evaluation on $\{0,\ldots,L\}^n$
is injective. Otherwise subtract two distinct points
with equal evaluations, extending the difference by zero
on the other columns. The resulting vector $z$ satisfies
$fz=0$ for every $f$, whereas $Xz\ne0$ by independence.
Choosing $i$ with $(Xz)_i\ne0$ gives a forbidden test
$Y\mapsto(Yz)_i$ of height at most $L$. Each evaluation
is an integer in $[-LnM,LnM]$, proving the count.

Suppose $\mathcal R_{0,0}(T,x)$ and choose $\eta>0$
with $x+2\eta<\log r$ if possible. Fix the test exponent
$C=1$. The resulting scale $\lambda$ is fixed as $k$
grows. With additional dimension $w$ the target has rank
$n=r^k w^2$ by tensoring a rank normal form of $T$ with
itself and the identities. Each member has rank at most
$pp'\le w^2e^{(x+\eta)k}$. Hence
$d/n\le e^{(x+2\eta-\log r)k}$ by the family size bound.
For the exponent $B_0$ in \eqref{eq:rawtest} we may use
$M=e^{5B_0\lambda k}$ since each entry sums at most
$pp'ss'$ products of four local entries.
As $w\le e^{B_0\lambda k}$, taking $L=1$ gives
\[
 \log2\le (d/n)\log(2nM+1)
 \le e^{(x+2\eta-\log r)k}
      (\log3+k\log r+7B_0\lambda k).
\]
The right side tends to zero, proving necessity.

Conversely express the columns of $T$ in a basis of
$r$ of its columns over $\Q$. Clearing denominators
gives $aT=OU$ with integral matrices, $a$ a positive
integer and middle sizes $r,1$. Expand each layer as a
finite sum of products of matrix units on its two factors,
absorbing integer coefficients in the first factors.
At power $k$ use the single array $(aT)^{\otimes k}$
with these tensorized layers. The parameter product and
local heights are bounded by a fixed exponential in $k$,
the weight is $k\log r$, and additional dimension one
suffices. Every test killing this array kills $T^{\otimes k}$
since $a^k\ne0$. This proves $\mathcal L_{0,0}$ and
hence $\mathcal R_{0,0}$ by taking $\lambda=1$.
\end{proof}

\begin{cor}\label{cor:roughexchange}
Theorem~\ref{th:exactexchange} holds with $\mathcal R$
in place of $\mathcal L$, under the same hypotheses.
\end{cor}
\begin{proof}
For $u,v>0$ apply Lemma~\ref{lem:batchboth} with
$(\lambda,\mu)=(u,v)$ and $(\rho,\sigma)=(u-\epsilon,v-\epsilon)$,
where $0<\epsilon<\min(u,v)$. Theorem~\ref{th:exactexchange}
gives $x\ge2\Lambda(u-\epsilon,v-\epsilon)\log|D|$.
The minimum defining $\Lambda$ is continuous, so letting
$\epsilon$ decrease to zero proves the lower bound. Only
scalar inequalities pass to the limit, and the size exponents
in Lemma~\ref{lem:batchboth} may depend on $\epsilon$.
If either weight vanishes, decrease both to zero and use
Lemma~\ref{lem:ranktest} with $r=|D|^2$. In all cases
Theorem~\ref{th:exactexchange} at scale one gives the
reverse implication with the same bounded family size
and binary local entries.
\end{proof}

\subsection{A uniform obstruction at every large binary size}
\label{sec:finitepower}

\sectionopening{In this subsection, we prove
Theorem~\ref{th:eachbinary} by applying
Lemmas~\ref{lem:modalprice} and~\ref{lem:r13_cancel}
on two rectangles. We obtain the obstruction for every
sufficiently large $b$ and deduce an explicit constant
in Hypothesis~\ref{hyp:bitprice}.}

We use only monotonicity under modular comparison and
the planar existence theorem. The sign in the block
matrix below forces the two exterior subsets of size
$h/2$ to be complements.

\begin{thm}\label{th:eachbinary}
Conditionally on \cite{ATG} as in \S\ref{sec:modularcost},
in Hypothesis~\ref{hyp:ladder} one may take
\[
 c_0=1,\qquad b_i=i,\qquad q_i=1/\sqrt i
\]
with any of the choices
\[
 (h,\Delta)\in\{(36,1/30),(54,1/2),(56,1/2),(64,1/2)\}.
\]
For each sufficiently large $b_i$, a subfamily of at
most $\binom h{h/2}$ permutations in $Y$ already
gives the failure in that hypothesis.
\end{thm}

\begin{proof}
We first work with an arbitrary integer $h\ge1$, a finite nonempty set
$D$, $L=\log|D|$, $d=2L$ and $\Delta,\rho>0$.
For $0\le r\le h$, let $Y_r$ be the concatenation of
the permutations indexed by $Z\subseteq[h]$, $|Z|=r$,
given by
\[
   ([u,v],[w,t])\longmapsto
         (\operatorname{merge}_Z(w,v),[u,t]).
\]
Here $u,w$ have length $r$ and $v,t$ length $h-r$.
The merge puts the two lists in $Z$ and its complement
respectively, in increasing order. Put the selector
in the first source factor as before. Put
\[
    \tau=1/2,\qquad a=\sqrt{\tau^2+\rho^2},\qquad
    e=a-\tau=\frac{\rho^2}{a+\tau},\qquad \mu=de .
\]
For the moment suppose that
\begin{equation}\label{eq:finitepowerass}
             \mathcal L_{2(\rho+e),0}(Y_r,hd+\Delta)
                          \qquad(0\le r\le h/2).
\end{equation}
The case $r=0$ is automatic: the only permutation is
the identity, with both lengths one and middle sizes
$|D|^h$ at one copy. We will need no larger selectors
than those in \eqref{eq:finitepowerass}. Work with a modular value $H$ on the whole
plane. Use rectangles of width $\rho$ and height $\tau$,
placing the source at the lower corners $0,1$ and the
target at the upper corners $3,2$, in left to right order.

\paragraph{Partial exchanges.}
Fix $0\le r\le h/2$. For $o=2,3$ place both target indices
of $Y_r$ at $o$ and call the resulting tensor $Y_{r,o}$.
Place its source indices in order
at $0,1$ when $o=3$, and in order at $1,0$ when
$o=2$. In each case the selector is directly below
$o$. We claim that
\begin{equation}\label{eq:geomerge}
 H(Y_{r,o})\le hL(\tau+a)+\tau\Delta.
\end{equation}
For a factorization at power $k$ with additional dimension $w$
apply \eqref{eq:shrinkwire} before identifying the two
target vertices. In \eqref{eq:laddercycle} the upper
horizontal index becomes internal. The following pairs
are ordered by the original two source factors, so the
first always carries the selector:
\[
\begin{array}{c|cc|cc}
 o & \text{source vertices}&\text{target vertices}
       &\text{edge of size }p&\text{edge of size }p'\\ \hline
 3 &(0,1)&(3,3)&03&13\\
 2 &(1,0)&(2,2)&12&02
\end{array}
\]
In either row the second edge is the diagonal. Its
source has size $|D|^{kh}w$, with no factor counting
subsets, so $p_*=p'\le |D|^{kh}w s$ after compression.
Using $2\tau=1$ gives
\[
\begin{split}
  \tau\log(pp')+\rho\log s+e\log p_*
  &\le \tau(\log(pp')+2(\rho+e)\log s)\\
  &\quad{}+e(khL+\log w).
\end{split}
\]
The coefficient of $\log w$ is $2\tau+e$ after the
bound in \eqref{eq:rawtest} and the accompanying weight
inequality are used. This equals the sum of the two
distances for the additional equalities. If the original
size bound is $M$, compression raises local heights to
at most $M^3$. Contracting the internal index of size
$s'\le M$ gives height at most $M^7$. Grouping target
indices only reshapes the test. After binary rounding
as above the graph value is at most
\[
 k\big(hL(\tau+a)+\tau\Delta+\tau\eta\big)
       +(\tau+a)\log w+(\rho+\tau+a)\log2 ,
\]
where $\eta$ is the input tolerance. Taking $\eta$ small
and then $k$ large, Lemma~\ref{lem:r13_cancel} gives
\eqref{eq:geomerge}.

Now apply the local restriction \eqref{eq:freerouting}
to these two grouped arrays. To verify the change of
selectors use the notation there. Feed
$[u_0,a_{Z^c}],[b_Z,v_1]$ to $Y_{r,3}$ and
$[w_1,b_{Z^c}],[a_Z,t_0]$ to $Y_{r,2}$, in these
orders. At vertex zero fix the selector of $Y_{r,3}$
and the near end of $E_{01}(\binom hr)$ to the given $Z$.
At vertex one sum over the far end, using its index both
for the selector of $Y_{r,2}$ and for the splits of $b$.
Exactly one summand survives. Thus the respective target indices are
$x',[u_3,v_3]$ and $y',[w_2,t_2]$ under
exactly the conditions of \eqref{eq:freerouting}.
The four returned equalities
have value $2r\tau L+2(h-r)aL$, and the selector has
value $\rho\log\binom hr$. Subtracting the returned
values from twice \eqref{eq:geomerge} plus this selector
term leaves $2h\tau L+2r(a-\tau)L+2\tau\Delta+
\rho\log\binom hr$. Hence
\begin{equation}\label{eq:finitepartial}
    H(P_r(D,h))\le\tau hd+r\mu+E,\qquad
    E=2\tau\Delta+\rho h\log2 .
\end{equation}
Both estimates hold at each of the translations of
the rectangle to be used below, by the same proof.

\paragraph{Two rectangles.}
Take $h=2m$, let $C_i=\binom hi$ and put
\[
 \sigma=W_D,\qquad
 A=\begin{pmatrix}0&I\\-I&\sigma\end{pmatrix},\qquad
 A^2=\begin{pmatrix}-I&\sigma\\-\sigma&0\end{pmatrix}.
\]
The two blocks on the first factor are indexed by $0,1$.
In $A^{\otimes h}$ denote by $B_{ij}$ the part with
source and target indices of Hamming weights $i,j$.
It is zero unless $i+j\ge h$. For $0\le i+j-h\le h/2$
there is a local restriction
\begin{equation}\label{eq:finiterow}
  P_{i+j-h}(D,h) E_{03}(C_j)
                                  \quad\longmapsto\quad B_{ij}.
\end{equation}
Write $S,T$ for the supports of these source and target
indices. The extra equality supplies $T$ to vertex zero.
Require $S\cup T=[h]$ there, use the subset
$S\cap T$ of size $i+j-h$ and include
the sign $(-1)^{h-i}$. These conditions and this sign
give exactly the block in question, since precisely
the $h-i$ positions outside $S$ contribute a minus
sign. The value of the extra index is unique. Hence
\[
 H(B_{ij})\le\tau hd+E+\mu(i+j-h)+\tau\log C_j.
\]

Stack two rectangles and take weight $m$ on both
outer indices. The resulting block of $(A^2)^{\otimes h}$
can be nonzero only for disjoint supports, by the zero
entry in $A^2$. Thus they are complements, so each
position contributes $\sigma$ up to sign. We have
a copy of $\sigma^{\otimes h}$ times a vertical equality
of size $C_m$: relabel the upper support by its complement
and remove the common sign $(-1)^m$ contributed by the
$m$ positions with source bit zero. These operations
are invertible local maps.
Its value is $hd\sqrt{1+\rho^2}+\log C_m$.
On the other hand it is the sum of $B_{im} B_{mi}$
for $m\le i\le h$, the right factor on the bottom.
In both factors the partial exchange has $r=i-m\le h/2$.
Accordingly \eqref{eq:finiterow} and its bound are used
only in this range of $r$.
Each product contracts the two copies of each
intermediate index at the same point, a local rational
restriction. On the four outer points the scale $s$
of \eqref{eq:msum} satisfies $1\le s\le 1+2\rho$ by
a vertical edge and a tree with both horizontal edges.
We obtain
\begin{equation}\label{eq:stripineq}
 hd(\sqrt{1+\rho^2}-1)
 \le 2E+s\log\sum_{i=m}^h
    (C_i/C_m)^{1/(2s)}\exp\big(\mu(2i-h)/s\big).
\end{equation}
Indeed the upper and lower values add to at most
\[
 hd+2E+2\mu(i-m)+\tfrac12(\log C_m+\log C_i).
\]
After contraction the two middle vertices carry trivial
factors. Delete them before applying \eqref{eq:msum} on
the outer vertices. Subtracting $\log C_m$ for the
resulting vertical equality leaves $\tfrac12\log(C_i/C_m)$
in each summand, giving \eqref{eq:stripineq}.

\paragraph{The parameters.}
Fix one of the stated pairs $(h,\Delta)$. Take
$D=\{0,1\}^b$, $q=1/\sqrt b$, $\rho=q/\sqrt5$.
Suppose $\mathcal R_{q,0}(Y_r,hd+\Delta)$ holds
simultaneously for $1\le r\le m$ at arbitrarily large
$b$. Since $e\le\rho^2$, eventually
$2(\rho+e)<\sqrt5\,\rho=q$. Proposition~\ref{prop:batch}
applied separately at each $b,r$ gives
\eqref{eq:finitepowerass}. No common size exponent as
$b$ varies is needed. Put $u=(\log2)/5$. Rationalizing
the square roots and using $d\rho^2=2u$ gives
\[
 d(\sqrt{1+\rho^2}-1)\longrightarrow u,\qquad
 \mu\longrightarrow 2u,\qquad
 2E\longrightarrow 2\Delta,\qquad s\longrightarrow1 .
\]
The sum in \eqref{eq:stripineq} is finite with fixed
$h$. Passing to the limit and exponentiating yields
\[
 e^{-2\Delta}\le
 \sum_{i=m}^h \sqrt{C_i/C_m}\,2^{(4i-3h)/5}.
\]

We prove the strict reverse inequality in integers.
For each $i$ let $a_i$ be the least nonnegative integer
satisfying
\[
 a_i^{10} C_m^5\,2^{(6h-8i)_+}
 \ge 10^{40} C_i^5\,2^{(8i-6h)_+}.
\]
Thus $a_i/10^4$ bounds the corresponding summand above.
The totals below are obtained by exact integer arithmetic: for each $h$,
with $m=\lfloor h/2\rfloor$ and $C_i=\binom hi$, each $a_i$ is the least
nonnegative integer satisfying the displayed inequality, and the table lists
$C_m$ and $\sum_{i=m}^h a_i$.
\[
\begin{array}{c|r|r}
 h&C_m&\sum_{i=m}^h a_i\\ \hline
 36&9075135300&9289\\
 54&1946939425648112&3542\\
 56&7648690600760440&3171\\
 64&1832624140942590534&2019
\end{array}
\]
For $h=36$ we have $9289/10^4<14/15\le e^{-1/15}$.
For the other rows $3542/10^4<4/11<e^{-1}$, since the
exponential series at one through degree three plus the
tail bound $(1/24)\sum_{j\ge0}5^{-j}$ is less than $11/4$.
This contradiction proves failure for some $1\le r\le m$
at every sufficiently large $b$, with $q^2 b=1$.
This also gives failure for the full $Y$, since
restricting the selector preserves any such upper
bound, by padding tests by zeros.
\end{proof}

\begin{cor}\label{cor:r13_constant}
Under the same assumptions as Theorem~\ref{th:eachbinary},
Hypothesis~\ref{hyp:bitprice} holds with
\[
                 c=\frac{1}{30\binom{36}{18}}.
\]
\end{cor}
\begin{proof}
Use $h=36$, $\Delta=1/30$ and $\theta=1/3000$.
For each sufficiently large $b$ use a failing
$Y_r$ in the proof of Theorem~\ref{th:ladder}.
Lemma~\ref{lem:unithard} uses only the failure of
the bound for that array. In \eqref{eq:excessrows}
the number of copies of the exchange per $s_0$ is now
$\binom{36}r$ instead of $72!$. No multiplication of
the permutations occurs. For every fixed mass bound
$Z'$ we eventually have $q\log(Z'+1)\le\theta$. Since
$\Delta-\theta=33/1000$ and
$33/1000+(33/1000)^2/2>1/30$, the relative increase is at least
\[
 \frac{e^{\Delta-\theta}-1}{\binom{36}r}
       \ge \frac{1}{30\binom{36}{18}} .
\]
Finally $n=36b$ gives $cq^2n=36c\le1$.
\end{proof}

The two-rectangle proof uses the original permutation
of source coordinates. It avoids both the
increments of \S\ref{sec:eqprices} and the choice
of a subsequence in \eqref{eq:ninefold}.

\paperpart{Flags, heights and Gaussian limits}\label{part:flags}

\section{Simultaneous lengths at the individual places}
\label{sec:simlen}

\sectionopening{In this section, we deduce Theorem~\ref{th:simlen}
from the simultaneous volumes of Theorem~\ref{th:costvolume}.
The lengths at all places have the same limiting slope, which
we realize as a rank in Lemma~\ref{lem:limitmodule}. This rank
enters the height inequality in Section~\ref{sec:lenheight}.}

We follow \emph{constantterm}'s construction with short lattices.
The flag of Section~\ref{sec:layerflag} used only the trivial
absolute value. To work at all places with one sequence of
widths, we bound the distance between two nearly minimizing
lattices quadratically in the widths. A translation of the
interval then gives exact linearity at the trivial place.
When we obtain the required volumes by invoking
Theorem~\ref{th:crossbridge} or Theorem~\ref{th:eachbinary},
the results here and in the following sections are conditional
on the preprint \cite{ATG}.

\subsection{The common rank and the local lengths}\label{sec:r14_lengths}
\sectionopening{In this subsection, we fix the orders, the volumes
and the bound $D$ in \eqref{eq:interchangepositive}.
We define a ranked module and state the product and slope
inequalities of Theorem~\ref{th:simlen}.}

Use the coefficient system, cover and orders of
\S\ref{sec:costvolume} with $q=1$ and a spanning list.
Write $R=\operatorname{Mat}_J(A)$, $s=|J|$ and
$\Lambda=R[\R]$, with shifts $\pi_a$. Assume all the
volumes of Theorem~\ref{th:costvolume}, with whatever
positive lower bound $D$ is available in
\eqref{eq:interchangepositive}. For the families there
one may take $D=25c^3 2^j N/4608$ directly by
\eqref{eq:volumegain}: its left side is the integral
in \eqref{eq:interchangepositive} divided by $s$. Write $*$ for the trivial
place and $\mathcal D_p=D_{w_p,1}$, including
$\mathcal D_*=D_{0_*,1}$. Each order $\mathcal D_p$
contains all nonnegative shifts and every finite
matrix over $\Lambda$ can be put over all the orders
by multiplication by some $\pi_e$, $e\ge0$.

By a ranked module we mean a left $R$-module $W$
with specified additive subgroups in each $W^d$.
These include zero and $W^d$ and are closed under
products, intersections, sums and images and inverse
images by matrices over $R$. The matrices act on
columns by additive maps. Rank $r$ is monotone,
zero on zero, additive on products and satisfies
$r(W)=1$ and
\[
          r(U)=r(fU)+r(U\cap\ker f)
\]
for the indicated subgroups and matrices. In particular
the addition map gives modularity. We require the
rank distance $r(U+V)-r(U\cap V)$ to separate these
subgroups and to be complete in each power.

\begin{thm}\label{th:simlen}
There is a ranked module with a decreasing bounded
flag $y(t)$ in $W$, left continuous in rank distance.
It is stable at each $t$ under all $b I_J$, $b\in A$.
The flag $F(t)=\mathcal T(y(t)^s)$ satisfies
\eqref{eq:flagacts}, has mean zero and satisfies
\[
                  d_2(F_{\rm row},F_{\rm col})^2\ge2D.
\]
Mark the subgroups $X_t=y(t)$ and $X_\diamond=W$.
For a list $C$ of marks put $X_C=\prod_i X_{C_i}$
and $\rho(f,C)=r(fX_C)$ for matrices $f$ over $R$.

There are nonnegative lengths $\ell_p(M,C)$ for every
$p\in\mathcal P\cup\{*\}$ and every matrix $M$ over
$\Lambda$ with as many columns as the length of $C$.
Write $M\vee N=\binom M N$ and
\[
   \ell_p(M\mid N,C)=\ell_p(M\vee N,C)-\ell_p(N,C).
\]
The following properties hold simultaneously.
\begin{enumerate}
\item Left multiplication by a rectangular matrix over
$\mathcal D_p$ cannot increase length. We have
\[
 \ell_p(M\mid N\vee M',C)\le\ell_p(M\mid N,C).
\]
If $A'$ is a matrix all of whose nonzero entries
$A'_{ij}$ are $\pi_e$, $e\ge0$, with $C_i=C'_j$, then
\[
    \ell_p(MA'\mid NA',C')\le\ell_p(M\mid N,C).
\]

\item For all $M,C$,
\begin{equation}\label{eq:lenproduct}
       \sum_{p\in\mathcal P}\big(\ell_*(M,C)-\ell_p(M,C)\big)
                                                        \le0 .
\end{equation}
\item For a matrix $f$ over $R$ and $b\ge0$ we have
\begin{equation}\label{eq:lenslope}
\begin{split}
       \ell_*(\pi_{-b} f,C)&= b\rho(f,C),\\
 -\sum_{q\in\mathcal P,\ q\ne p}\ell_q(f,C)
         \ \le\ \ell_p(\pi_{-b}f,C)-b\rho(f,C)
                                &\le\ell_p(f,C)
                                  \quad (p\in\mathcal P).
\end{split}
\end{equation}
At every place the difference
$\ell_p(\pi_{-b}f,C)-b\rho(f,C)$ decreases weakly
to a finite limit as $b\to\infty$. More precisely,
for $b,e>0$ we have
\begin{equation}\label{eq:localsloperate}
 0\le e\rho(f,C)-
 \big(\ell_p(\pi_{-(b+e)}f,C)-\ell_p(\pi_{-b}f,C)\big)
 \le \frac eb\sum_{q\in\mathcal P}\ell_q(f,C).
\end{equation}
For $f=I$ the length is exactly $b\,r(X_C)$ at all places.
\end{enumerate}
\end{thm}

\subsection{Common short presentations}\label{sec:r14_short}
\sectionopening{In this subsection, we minimize the energy over
lattices admitting the same short presentation at every place.
Lemma~\ref{lem:quadcenter} controls the variation of the
center. We use this estimate in Lemma~\ref{lem:r14_slope}.}

Use the universal module $V$ of \S\ref{sec:layerflag}.
For a place $\omega=*$ or $(p,\epsilon)$ use its
order $O_\omega$ and the corresponding subgroup
$Y_\omega$ and volume $v_\omega$. In the first case
use $\epsilon=1$. Write $Y$ for the family of these
subgroups. Use a pair $P,S$ of short matrices with
$\binom P S$ full to present a family of lattices
$X_\omega(P,S)$ at all places. We call this a short
family. Its volume is independent of $\omega$ by
\eqref{eq:volumecut} and \eqref{eq:volumeshort}.
Sums, intersections, shifts and direct products of
short families have common short presentations by
the block matrices of Proposition~\ref{prop:volumelattice}.
So do $FX+Z$ and $X\cap F^{-1}Z$ when $F$ is short.

Every short family at $\omega$ is stable under every
$\pi_a b I_J$ with $b\in S_{w_p}(a/\epsilon)$, using
$0_*$ in the trivial case. This element preserves
$Y_\omega$ by definition and commutes with the
entries of both short matrices, which have integer
matrix coefficients. Thus a short family stable under
the matrix units at every place is stable under the
whole of $D_{w_p,\epsilon}$ there, by expanding each
generator in matrix units. In particular at the
trivial place it is stable under $R$.

Take $B\ge1$ as in \S\ref{sec:layerflag} using
the spanning words. In this section let $m$ be the
infimum of $E$ over short families fixed under the
matrix units at every place. All volumes in this
minimization are common. In particular $E(X)$ is
independent of the place for a short family $X$, since
$\pi_aY\cap X$ is short for every fixed $a$.
The hull $H=\sum e_{ij}Y$ has the single block row of
all matrix units as a common short presentation with no
equations. This row is full since the diagonal units sum
to one. Products of matrix units preserve $H$, and the
spanning words give $\pi_B H\subseteq Y\subseteq H$
simultaneously in all the smaller orders.

Clipping $X$ to $(X+\pi_B H)\cap H$ thus stays in the
class and does not increase energy, by the two half-interval
estimates preceding Lemma~\ref{lem:r12_shift}. In particular
$m$ is finite. Choose one clipped family $X$ with
$E(X)\le m+\delta^4/2$, where $0<\delta\le1/2$.
Since $\pi_B Y\subseteq X\subseteq\pi_{-B}Y$ we have
$|u|\le B$ for $u=v(X)-v(Y)$. This is a single real
number for all places. The short fixed family
$M_\delta=\pi_u X$ has volume $v(Y)$, and
\[
 m\le E(M_\delta)=E(X)-u^2/2
\]
by \eqref{eq:shiftenergy}. Hence $|u|\le\delta^2$ and
\eqref{eq:almostnearest} holds at every place.
Here the infimum is over the entire class, so the shifted
family need not remain clipped.

We justify the use of \eqref{eq:swapvariance} at the
trivial place with this more restricted infimum.
The only competitors besides those just considered
are the lifts $N$ used in \eqref{eq:centeredestimate}.
In the proof for the displacement, these arise from
$F_{\rm col}(b)$ and successive projections and kernels
under deletion of coordinates. They have common short
lifts between the respective powers of
$L=\pi_{\delta/2}M_\delta$ and
$U=\pi_{-\delta/2}M_\delta$. Indeed the lift of
$y(b)$ is $(\pi_bY\cap U)+L$. Taking $\mathcal T$
and then adding the lower endpoint, or imposing a
coordinate kernel by taking the inverse image of the
lower endpoint, uses the short operations above.
A coordinate projection likewise uses the image and
addition of the lower endpoint. For deletion of
coordinates in a kernel first impose that kernel,
then project onto the remaining coordinates.
Simultaneous matrix-unit stability of the transformed
subgroups holds place by place by the calculation
in Theorem~\ref{th:volumeflag} and is preserved
by these coordinate operations. Thus every one-coordinate
competitor actually used is in the minimizing class.
We make no assertion that arbitrary lattices at the
trivial place have a common short presentation.

For short families of the same shape put
\[
                g(X,Z)=v(X+Z)-v(X\cap Z).
\]
By modularity $g(X,Z)=\operatorname{ex}(X,Z)+\operatorname{ex}(Z,X)$,
and taking the sum or intersection with a
fixed lattice contracts $g$. For instance for
$X\subset Z$ the changes in the volumes of the
sum and intersection are nonnegative and add to
$v(Z)-v(X)$. For general $X,Z$ pass through their
intersection. Also $g$ satisfies the triangle inequality:
for any $X,Z,Q$, the sum of $X\cap Q$ and $Z\cap Q$
lies in $Q$, and their intersection lies in $X\cap Z$.
Modularity gives
$v(X\cap Q)+v(Z\cap Q)\le v(Q)+v(X\cap Z)$, as needed
after expanding $g$.

\begin{lem}\label{lem:quadcenter}
For $0<\delta,\eta\le1/2$,
\[
          g(M_\delta,M_\eta)\le
                                  \sqrt{2(\delta^4+\eta^4)} .
\]
More generally let $X,Z$ be short fixed families between
$\pi_{B+1/4}Y$ and $\pi_{-B-1/4}Y$. Put
$u_X=v(X)-v(Y)$ and similarly for $Z$. Then
\[
 g(X,Z)^2+(u_X+u_Z)^2\le4\big(E(X)+E(Z)-2m\big).
\]
\end{lem}
\begin{proof}
The energy is submodular. Indeed the sum of the two
intersections with $\pi_aY$ lies in $\pi_aY\cap(X+Z)$
and their intersection is $\pi_aY\cap X\cap Z$.
Use modularity and
$\operatorname{ex}(\pi_aY,X)=v(\pi_aY)-v(\pi_aY\cap X)$,
then integrate. Write $J'=X+Z$, $I'=X\cap Z$. By
modularity and the definition of $g$,
\[
 u_{J'}=\tfrac12(u_X+u_Z+g(X,Z)),\qquad
 u_{I'}=\tfrac12(u_X+u_Z-g(X,Z)).
\]
Both $N=J',I'$ are short fixed families in the same
interval. With $b=B+1/4$ we have
$b+|u_N|\le2b\le4B$, so $\pi_{u_N}N$ competes for $m$
and \eqref{eq:shiftenergy} gives $E(N)\ge m+u_N^2/2$.
Consequently
\[
 E(X)+E(Z)\ge E(J')+E(I')
 \ge 2m+\tfrac14\big(g(X,Z)^2+(u_X+u_Z)^2\big).
\]
Apply this to $M_\delta,M_\eta$ using
\eqref{eq:almostnearest} to obtain the first assertion.
\end{proof}

Thus any minimizing sequences in this interval give
the same point of the metric completion after identifying
families at zero distance. Indeed the inequality applies
to any two terms, even from different sequences.
It does not require a minimizing short presentation.

Use the layer $W_\delta=M_{\delta,*}/\pi_\delta M_{\delta,*}$
at the trivial place, carrying the ranks defined
as in \S\ref{sec:layerflag}. At every place let
\[
     X_{\delta,t}=M_\delta\cap\pi_tY,\qquad
     X_{\delta,\diamond}=M_\delta.
\]
At the trivial place take their images in $W_\delta$
as marks. Multiplication by $\pi_{\delta/2}$ identifies
the old centered interval with this layer, preserving
all ranks by the shift formula. The new flag at $t$
is the old one at $t-\delta/2$ under this identification.
It has mean $\delta/2$. All inclusions persist, and
$d_2(F_{\rm row},F_{\rm col})$ is unchanged by simultaneous
translation, by the two-flag law of Section~\ref{sec:layerflag}.
The mark families
satisfy the same bound as in Lemma~\ref{lem:quadcenter}
by intersection. Using the unshifted $t$ in
$X_{\delta,t}$ is important. For example if
$M_\delta=Y$, the original centered mark at $t=0$
is lifted in this new layer by $\pi_{\delta/2}Y$.
The volume of its image after a shift by $-b\delta$
modulo $Y$, divided by $\delta$, is $(b-1/2)_+$.
The mark has rank $1/2$, but this length is not
$b/2$. In the translated flag at zero the lift is
$Y$ and the length for $b\ge0$ is exactly $b$.

\subsection{Lengths before passage to the limit}\label{sec:r14_before}
\sectionopening{In this subsection, we express each length as a
volume difference in two ways in \eqref{eq:lenkept}.
We prove the comparison \eqref{eq:prelencomp}, the estimate
\eqref{eq:lenchange} and convexity in the shift parameter.
These are the estimates needed in Subsection~\ref{sec:r14_slopes}.}

Fix $F\in\operatorname{Mat}_{d\times k}(\Lambda)$.
For a product $X$ of $k$ short
one-coordinate families and a short one-coordinate
family $M$ set
\begin{align}
 L_\omega(F;X,M)&=v_\omega(FX+M^d)-d v_\omega(M)
       \notag\\
   &=v_\omega(X)-v_\omega(K_F),\qquad
        K_F=X\cap F^{-1}M^d .\label{eq:lenkept}
\end{align}
In these expressions use the groups at the indicated
place. The second formula follows from
\eqref{eq:cutexact}. In particular the length is
nonnegative. The matrix used to compute its volume
can be chosen independently of the place, although
the volume itself may depend on the place.
Indeed with $X=X(P,S)$ and $M^d=X(P',S')$ use the
matrix
\[
             \begin{pmatrix}
                 FP&P'\\ S&0\\0&S'
             \end{pmatrix}
\]
from the proof of Proposition~\ref{prop:volumelattice}
and subtract $v(S)+v(S')+dv(M)$. For fullness, given
a column $(a,b,c)$ solve $Sz=b$ first and then
$(P'z',S'z')=(a-FPz,c)$ using the two right inverses.
This works over $\Lambda$ for any $F$. The matrix need
not be short, whereas the three subtracted volumes are
common by shortness. Consequently
\begin{align}
  |\mathcal P|L_*(F;X,M)&\le
                   \sum_p L_{p,\epsilon}(F;X,M),\notag\\
  \lim_{\epsilon\downarrow0}L_{p,\epsilon}(F;X,M)
                                      &=L_*(F;X,M).
                                      \label{eq:prelencomp}
\end{align}
The inequality applies for each fixed choice even if
that choice varies with $\epsilon$. The limit assertion
here is for fixed data.

The length is increasing in $X$ and decreasing in $M$.
For nested source lattices the change is at most their volume
difference by the second expression in \eqref{eq:lenkept}.
For nested targets it is at most $d$ times their
volume difference by the first. Passing first from $X$
to $X\cap X'$ and then comparing $M$ with $M\cap M'$
therefore gives
\begin{equation}\label{eq:directedlength}
 L_\omega(F;X,M)-L_\omega(F;X',M')
 \le \operatorname{ex}(X,X')+d\operatorname{ex}(M',M).
\end{equation}
Indeed the source change alters the length by at most $v(X)-v(X\cap X')$.
Enlarging the source to $X'$ and decreasing the target
to $M\cap M'$ can only raise length. The final target
change alters the length by at most $d(v(M')-v(M\cap M'))$.
In particular, uniformly in $F,\omega$,
\begin{equation}\label{eq:lenchange}
  |L_\omega(F;X,M)-L_\omega(F;X',M')|
                     \le g(X,X')+d g(M,M').
\end{equation}
Here $g$ adds on products. The subgroups $K_F$ are
lattices at each place, even when $F$ is not short.

We state a comparison for nested lattices. If a matrix $A'$ maps $Z$ into
$U$, and $U_0\subseteq U$, then
\[
       v_\omega(Z)-v_\omega(Z\cap(A')^{-1}U_0)
         =v_\omega(A'Z+U_0)-v_\omega(U_0)
         \le v_\omega(U)-v_\omega(U_0).
\]
For $Z=K_{NA'}$ computed on $X'$, $U=K_N$ on $X$,
$U_0=K_N\cap K_F$, this proves contraction of the
conditional increment upon right substitution whenever
$A'X'\subseteq X$. We have $K_{F\vee N}=K_F\cap K_N$.
Modularity and
\[
   (K_F\cap K_N)+(K_{F'}\cap K_N)\subseteq K_N
\]
give the asserted submodularity. A left multiplier
preserving the corresponding powers of $M$ can only
increase the kept subgroup, hence cannot increase
the length.

In particular the function
\[
                       t\longmapsto L_\omega(\pi_{-t} F;X,M)
\]
is increasing, convex and $\min(k,d)$-Lipschitz.
Indeed it equals both $L_\omega(F;X,\pi_t M)$ and
$L_\omega(F;\pi_{-t}X,M)$ by centrality and the shift
formula. The first expression gives monotonicity and
the bound $d$ on increments per unit shift, while the
second gives the bound $k$.
For convexity write $K_t=X\cap F^{-1}\pi_t M^d$.
If $a\le b$ and $u\ge0$, $\pi_{b-a}$ takes $K_a$
into $K_b$ and the preimage of $K_{b+u}$ within
$K_a$ is precisely $K_{a+u}$. The comparison just
proved shows that increments of length $u$ are
nondecreasing. This gives midpoint convexity and
hence convexity by continuity and dyadic approximation.

\subsection{The simultaneous limit and its slopes}\label{sec:r14_slopes}
\sectionopening{In this subsection, we define the simultaneous
limits \eqref{eq:limlength}. Lemma~\ref{lem:r14_slope}
compares the convex functions at different places. We then
deduce \eqref{eq:lenslope} and identify the common slope
with the limit of the image ranks.}

Take a sequence $\delta=1/(j+2)$, $j\ge1$, and
one ultrafilter $\mathcal U$ containing the cofinite sets.
Let $\Theta_\delta$ be the ring automorphism induced by
$\pi_a\mapsto\pi_{\delta a}$, fixing $R$. Define
\begin{equation}\label{eq:limlength}
 \ell_p(F,C)=\lim_{\mathcal U}\delta^{-1}
        L_{p,\delta}(\Theta_\delta F;X_{\delta,C},M_\delta),
 \qquad X_{\delta,C}=\prod_i X_{\delta,C_i}.
\end{equation}
Use the same formula with $*$ in place of $(p,\delta)$
for $\ell_*$. The map $\Theta_\delta$ takes
$\mathcal D_p$ into $D_{w_p,\delta}$ by the definition
of the generators. It also preserves $\mathcal D_*$
because smallness for $0_*$ depends only on the sign
of the bound, or vanishing along the coefficient
ultrafilter. Here the smaller orders defining the lattices
still use the original lengths $\ell_g$ at $q=1$.
In particular $\Theta_\delta$ sends $\pi_{\ell_g}g$ to
$\pi_{\delta\ell_g}g$, and we require no inclusion
of the smaller orders under this map.

Choose $e\ge0$ putting $\pi_e F$ over every
$\mathcal D_p$. The scaled map sends
$M_\delta^k$ into $(\pi_{-\delta e}M_\delta)^d$
and sends $(\pi_{\delta e}M_\delta)^k$ into $M_\delta^d$.
Since $X_{\delta,C_i}\subseteq M_\delta$, the two
expressions in \eqref{eq:lenkept} bound the unnormalized
length by $d\delta e$ and $k\delta e$ respectively.
For the latter use $\pi_{\delta e}X_{\delta,C}\subseteq K_{\Theta_\delta F}$.
This proves boundedness after division by $\delta$.

In fact the limit is independent of the choices of
centers satisfying \eqref{eq:almostnearest} within the
short fixed class, for the same volumes and ultrafilter.
For two choices $M_\delta,\widetilde M_\delta$ each
directed excess equals half their distance since their
volumes agree. It is at most $\delta^2$ by
Lemma~\ref{lem:quadcenter}. Intersecting both with a
fixed lattice contracts directed excess: for $U,V,Q$
the sum $(U\cap Q)+(U\cap V)$ lies in $U$, so modularity
gives $\operatorname{ex}(U\cap Q,V\cap Q)\le
\operatorname{ex}(U,V)$. Thus each mark contributes at most
$\delta^2$ in either direction. Applying
\eqref{eq:directedlength} both ways bounds the change
after division by $\delta$ by $(k+d)\delta$, even for
the varying matrix $\Theta_\delta F$. This argument
does not compare different ultrafilters.

The product comparison \eqref{eq:lenproduct} follows
from \eqref{eq:prelencomp} for the same scaled map at
all places. Left multiplication and the inequality for
conditional increments pass to the limit. For right substitution
the equality of marks and the nonnegative shifts imply
$\Theta_\delta(A')X_{\delta,C'}\subseteq X_{\delta,C}$.
This proves the first two parts of Theorem~\ref{th:simlen}.

For a constant matrix $f$ over $R$ set
\[
       A_{\omega,\delta}(t)=
               L_\omega(\pi_{-t} f;X_{\delta,C},M_\delta).
\]

\begin{lem}\label{lem:r14_slope}
For fixed $f\in\operatorname{Mat}_{d\times k}(R)$ and $C$,
there is an increasing convex $\min(k,d)$-Lipschitz function $A$
such that $A(0)=0$ and
\[
 \sup_{t\in\R}|A_{*,\delta}(t)-A(t)|
      \le (k+d)\delta^2/\sqrt2,\qquad
 \lim_{\delta\downarrow0}A_{(p,\delta),\delta}(t)=A(t)
\]
for every $p\in\mathcal P$ and every fixed $t\in\R$.
In fact $A_{(p,\epsilon),\delta}(t)\to A(t)$ as
$\epsilon,\delta\downarrow0$ independently, locally uniformly
in $t$ and in the real entries of $C$ with the positions of
the $\diamond$ marks fixed. Here $A$ depends on $C$.
\end{lem}
\begin{proof}
By \eqref{eq:directedlength} and Lemma~\ref{lem:quadcenter},
using equal volumes of the centers and contraction of
directed excess as above, at any single place $\omega$ we have
\[
 \sup_{t\in\R}|A_{\omega,\delta}(t)-A_{\omega,\eta}(t)|
 \le (k+d)\sqrt{(\delta^4+\eta^4)/2}.
\]
At $*$ the functions therefore converge uniformly. Let
$\eta\downarrow0$ to get the asserted error. The limit
inherits monotonicity, convexity and the Lipschitz bound.
It vanishes at zero since $R$ preserves $M_{\delta,*}$.

At $(p,\epsilon)$ first compare widths $\delta$ and
$\eta$ by the same estimate. For fixed $\eta,t,C$ the
matrix $\pi_{-t}f$ and both short families at width $\eta$
are fixed, so \eqref{eq:prelencomp} gives
$A_{(p,\epsilon),\eta}(t)\to A_{*,\eta}(t)$ as
$\epsilon\downarrow0$. This convergence is uniform on
compact parameter sets. Indeed changing $t$ to $t'$ introduces an error of
at most $d|t-t'|$. Changing a real mark from $u$ to $u'$
introduces an error of at most $|u-u'|$ by \eqref{eq:lenchange}, since
intersection with the fixed center contracts $g$ and
$g(\pi_uY,\pi_{u'}Y)=|u-u'|$. Sum these bounds and use
a finite net, the same for every $\epsilon$.
Writing $\|\cdot\|_K$ for the supremum over any such
compact set, we obtain
\[
 \limsup_{\epsilon,\delta\downarrow0}
     \|A_{(p,\epsilon),\delta}-A\|_K
     \le (k+d)\sqrt2\,\eta^2 .
\]
Indeed the comparisons at widths $\delta,\eta$ and between
$A_{*,\eta}$ and $A$ each contribute at most
$(k+d)\eta^2/\sqrt2$ in the limit. Let $\eta\downarrow0$.
\end{proof}

Put $\rho(f,C)=A'_+(0)$, which exists and is finite by
convexity and the Lipschitz bound. Thus
\[
   \ell_*(\pi_{-b}f,C)
          =\lim_{\mathcal U}\frac{A_{*,\delta}(b\delta)}\delta
          =b\rho(f,C)\qquad(b\ge0).
\]
At a nontrivial place we have no corresponding error
estimate of order $o(\delta)$ for the moving widths.
Instead put $G=A_{(p,\epsilon),\delta}$. For $0<u<t$,
monotonicity and convexity give
\[
  0\le\frac{G(u)-G(0)}u\le\frac{G(t)-G(0)}t .
\]
For fixed marks, take the upper limit as $\epsilon,\delta,u$
tend to zero independently, keeping $t$ fixed. The right side
converges to $(A(t)-A(0))/t$ by Lemma~\ref{lem:r14_slope}.
Now let $t\downarrow0$. In particular, setting
$\epsilon=\delta$ and $u=b\delta$ for $b>0$, multiplying by
$b$ and taking the ultralimit in \eqref{eq:limlength} gives
\[
     0\le\ell_p(\pi_{-b}f,C)-\ell_p(f,C)\le b\rho(f,C).
\]
Write $R_p(b)=\ell_p(\pi_{-b}f,C)-b\rho(f,C)$.
By \eqref{eq:lenproduct} applied to $\pi_{-b}f$ and
the exact formula at $*$, $\sum_{p\in\mathcal P}R_p(b)\ge0$.
As $R_q(b)\le\ell_q(f,C)$, this proves the lower bound
in \eqref{eq:lenslope}. For $f=I$ every unshifted length
is zero by $X_{\delta,C}\subseteq M_\delta^k$, giving equality.

Each $R_p$ is convex: the functions
$\delta^{-1}A_{(p,\delta),\delta}(b\delta)-b\rho(f,C)$
are convex in $b$ and the same ultrafilter gives finite
limits at every fixed $b$. A positive secant slope would
force unbounded growth to the right, contrary to the
upper bound. Thus $R_p$ decreases weakly to a finite limit.
Comparing adjacent secants gives
\[
 0\le\frac{R_p(b)-R_p(b+e)}e
 \le\frac{R_p(0)-R_p(b)}b
 \le\frac1b\sum_{q\in\mathcal P}\ell_q(f,C),
\]
proving \eqref{eq:localsloperate}. At $*$ the remainder
vanishes identically.

Finally, for the constant $f$ the image rank of the product of the indicated
marks on the layer at $*$ is precisely
\[
        \frac{v_*(f X_{\delta,C}+
                       (\pi_\delta M_\delta)^d)
                        -d v_*(\pi_\delta M_\delta)}{\delta}
                      =\frac{A_{*,\delta}(\delta)}{\delta}.
\]
Indeed $f$ preserves the lower endpoint in the
corresponding powers. The limit equals $\rho(f,C)$.

\subsection{Realization of limiting ranks}\label{sec:r14_realize}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:limitmodule}
and use it to finish Theorem~\ref{th:simlen}. The construction
realizes the limiting lattice of subgroups on an actual module
and the limiting flag is left continuous in rank distance.}

The ordinary ultraproduct of the groups may retain
nonzero subgroups of limiting rank zero. In the construction
below, each class of subgroups has a tuple detecting strict
inclusions, and each tuple in an image has a preimage.

\begin{lem}\label{lem:limitmodule}
Suppose that at each index of a countably incomplete
ultrafilter there is an $R$-module with the specified
subgroups, operations and rank identities in the
definition above, without requiring separation or
completeness. Take families of the specified subgroups
in a given power, identifying two families when their
rank distance has limit zero. With coordinatewise
operations and limiting ranks these classes can be
realized exactly as the specified subgroups of a
ranked module. This also holds for any fixed collection
of additional additive operators acting at all indices,
provided the hypotheses hold for the enlarged ring of
operators.

The realization can be chosen with the following additional
property. Each finite tuple $z$ has a least specified subgroup
containing it, denoted by $\tau(z)$, and every class occurs
as such a subgroup. If $D$ is a class on two blocks of
coordinates and $\pi_1 D=\tau(z)$, there is a tuple $u$
with $\tau(z,u)=D$.

More generally, fix a set $I$ before choosing the realization.
For any finite tuple $z$ in it, consider classes $D_F$ on the
coordinates of $z$ followed by those indexed by $F$, for all
finite $F\subseteq I$. Suppose $D_\varnothing=\tau(z)$ and
forgetting $G\setminus F$ carries $D_G$ onto $D_F$ whenever
$F\subseteq G$. Then a single family $(u_i)_{i\in I}$ realizes
$\tau(z,(u_i)_{i\in F})=D_F$ for every such $F$.
\end{lem}

\begin{proof}
The rank identities show that all displayed operations
descend to the classes. We give the details for the
maps. For $X\subseteq Y$ the image rank difference
under a matrix is at most the original rank difference
by subtraction of the two kernel identities. For
preimages the kernels coincide and the image ranks
are those of the intersections with the range, giving
the same comparison. For general $X,Y$ go through
$X\cap Y$. For sums and intersections use modularity
as for $g$ above. Products add distances. The triangle
inequality follows by the directed excess argument of
\S\ref{sec:layerflag}. We therefore have lattices of
classes in every arity, with $X\le Y$ defined by
$X\cap Y=X$. All identities of the indicated operations
holding at each index pass to them. In particular the
image operation is left adjoint to preimage. Indeed
$X\le f^{-1}(fX)$ and $f(f^{-1}Y)\le Y$ pass to the
classes, as does monotonicity.

These lattices are complete for the rank distance.
Choose from a Cauchy sequence a subsequence $X_n$
with consecutive distances below $2^{-n}$ and choose
representatives. By countable incompleteness there
are decreasing sets in the ultrafilter with empty
intersection. Intersect the $n$-th set with the
conditions that the first $n$ consecutive distances
of representatives be below $2^{-j}$ at step $j$,
retaining decreasing sets. At an index in the last
such set numbered $m$ take the representative of
$X_m$, and use zero off the first set. On the $n$-th
set its distance from $X_n$ is at most $2^{1-n}$.
This gives the desired limit.

\paragraph{Generic tuples.}
We construct variables with a specified joint class
for every finite list of distinct variables, consistent
under coordinate projections and permutations. Start
with one tuple of distinct new variables for each
class in each positive arity, with that class as its
joint class. Use products for tuples from distinct
blocks, projecting if only some coordinates of a block
are specified. For a tuple of formal left $R$-linear
combinations of the variables, use the matrix image
of the joint class on any finite collection containing
all its variables. Consistency makes this independent
of the collection.

At the next step, for every old term tuple $z$ and
every class $D$ on its coordinates and finitely many
additional coordinates, if the class of $z$ lies
in the projection of $D$, adjoin a separate tuple
$u$ of fresh variables requiring $(z,u)$ to have
class contained in $D$. Here and below containment
refers to the class order. For a finite set of these
requirements use all their old variables and any
others being considered. Take the old joint class
times the unrestricted class on the new variables,
intersected with each inverse image imposing its
requirement. Its projection on the old variables
is exactly the old class. To see this, eliminating
one tuple $u$ replaces its condition by the condition
that $z$ lie in the projection of $D$. This identity
holds for actual subgroups by the definition of
projection and hence passes to classes. The latter
condition is automatic by the hypothesis in the
construction and adjunction. It does not involve any
other fresh tuple.

Explicitly, let $H$ be the joint class of the old variables
$x$, write $z=Bx$, and let $D$ have second block of size $m$.
Write $\top_m$ for the full class of arity $m$ and
$C(x,u)=(Bx,u)$. For
\[
                 K=(H\times\top_m)\cap C^{-1}D
\]
the two projection identities we need are
\begin{equation}\label{eq:c80lift}
 \pi_x K=H\cap B^{-1}(\pi_1D),\qquad
 CK=D\cap(BH\times\top_m).
\end{equation}
For actual subgroups the first identity eliminates $u$.
For the second, if $(b,u)$ is in the intersection on the
right, choose $x\in H$ with $Bx=b$, giving a lift in $K$.
The reverse inclusion follows from the definition. These identities hold identically, so they hold in
the quotient even when $BH\le\pi_1D$ holds only there.
Thus the old class is unchanged whenever $BH\le\pi_1D$,
and the joint class of $(z,u)$ is exactly $D$ if $BH=\pi_1D$.
Other simultaneous requirements leave this calculation
unchanged by eliminating their fresh blocks first. Indeed, for
a projection $p$ forgetting one block and any constraint $E$
on the retained variables,
$p(L\cap p^{-1}E)=p(L)\cap E$, again an identity before
taking classes.

To evaluate a joint class on just some variables,
complete the needed fresh tuples, include the old
variables in their defining conditions and project.
Adding any other fresh tuple and its condition does
not affect this projection by the preceding elimination.
Adding old variables does not affect it by consistency
at the preceding step, since unused variables can be
projected before imposing the conditions. Thus we
have the required consistency after each extension.

For the assertion about $I$, include at every extension one
fresh block indexed by $I$ for each old term tuple $z$ and
each compatible system as in the statement, using the term
class of $z$ for $D_\varnothing$. These choices form a set,
since the systems belong to a product of sets of classes.
Use only the finite part $F$ of a block under consideration
and impose $D_F$ there. Indeed, write $C_F(x,u_F)=(Bx,u_F)$
and let $p$ forget the coordinates in $G\setminus F$ while
retaining $x$. Then
\[
 p\big((H\times\top_G)\cap C_G^{-1}D_G\big)
       =(H\times\top_F)\cap C_F^{-1}D_F ,
\]
where $\top_G$ denotes the full class on $G$. Before taking
classes this identity holds with the projection of $D_G$
in place of $D_F$, by lifting the missing coordinates while
keeping $x$ fixed. Compatibility gives the displayed equality
in the quotient. All other constraints in the same step
involve only retained variables and hence commute with this
elimination as above. The case $F=\varnothing$ discards the
whole finite part of the block. Thus the joint classes are
consistent, and \eqref{eq:c80lift} gives the prescribed class
on every finite part paired with $z$. This argument requires
no infinite intersection of sets in the ultrafilter.

Iterate over the nonnegative integers. Every finite list of
terms uses only finitely many variables and hence occurs at
a common finite stage, regardless of the size of $I$.

\paragraph{The module.}
In the free module of terms quotient by the terms
whose class is zero. This is a submodule since the
joint class of two zero-class terms is contained in
the product of the two zero classes and matrix maps
send zero to zero. More generally, equivalent tuples
have equal classes. Their joint class is contained in
the kernel of subtraction by adjunction. To justify equality
of the projected classes, for every joint class $H$ use
\[
 \pi_1(H\cap\ker(\pi_1-\pi_2))
   =\pi_2(H\cap\ker(\pi_1-\pi_2)).
\]
This holds coordinatewise before passage to classes, and
the intersection is $H$ for the joint class in question.
Conversely a tuple of class zero has every coordinate of
class zero by projection, so it vanishes in the quotient.
In the other direction, if all coordinates vanish, the joint
class lies in the intersection of the inverse images of zero
under the coordinate projections. This finite intersection
equals zero at each index, hence also in the class lattice.

For each class
$X$ take the subgroup of term tuples in this quotient
whose class is contained in $X$. It is closed under
addition and inverses by applying the same argument
to the product $X\times X$. The order is reflected
because the initial generic tuple has exactly class
$X$. In particular the subgroup corresponding to the joint
class of $z$ is $\tau(z)$, since membership in any other
specified subgroup is precisely containment of that class.
For a given $D$ projecting onto $\tau(z)$, choose term
representatives of $z$ at a common finite stage. The next
stage supplies $u$ with the exact joint class by
\eqref{eq:c80lift}, and all later stages preserve it.
For a compatible system the variables of its one designated
block at that stage similarly give all the required solutions
in the quotient at once. Zero
and top are realized as such.

Intersections and products are respected by the class
order and projections. Inverse images are respected
by adjunction. For the image under a matrix $f$, a
tuple of class contained in $fX$ has a preimage in
$X$ by applying the fresh-variable construction to
the class of pairs $(fx,x)$ for $x$ in $X$, namely
the image of $X$ under $\binom f I$. The two projected
requirements give membership and equality in the
term quotient. Conversely applying $f$ to a tuple
in $X$ gives a tuple in $fX$. Subgroup sums follow
by the addition map. Give these subgroups the ranks
of their classes. This proves all assertions.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:simlen}]
At the trivial place abbreviate $M=M_{\delta,*}$,
$L=\pi_\delta M$ and $v=v_*$. Both $M$ and $L$ are stable
under $R$ by \S\ref{sec:r14_short} and centrality of the
shift. Thus $W_\delta=M/L$ is a left $R$-module. For every
lattice $L^k\subseteq Z\subseteq M^k$ specify the subgroup
$Z/L^k$ of rank $(v(Z)-kv(L))/\delta$. In particular the
rank of $W_\delta$ is one since $v(L)=v(M)-\delta$.
Monotonicity, modularity and additivity on products follow
from the corresponding volume identities.

For $f\in\operatorname{Mat}_{d\times k}(R)$, the lifts of
the image and the kernel on this subgroup are respectively
$fZ+L^d$ and $Z\cap f^{-1}L^d$. They are lattices by
\eqref{eq:cutexact}, and their ranks add to
\[
 \frac{v(fZ+L^d)-dv(L)+v(Z\cap f^{-1}L^d)-kv(L)}{\delta}
       =\frac{v(Z)-kv(L)}{\delta}.
\]
Likewise $M^k\cap f^{-1}Z'$ lifts the inverse image for
$L^d\subseteq Z'\subseteq M^d$. The subgroups themselves
need only be additive. No individual stability of $Z$ under
$R$ is required.

For a list $C$ of $k$ marks, the lift of their product is
$Z=X_{\delta,C}+L^k$ at this place. Since $fL^k\subseteq L^d$,
the image lift is $fX_{\delta,C}+L^d$. Shifting both terms
of the volume difference by $-\delta$ gives the identity
\begin{equation}\label{eq:c81layer}
 \frac{v(fZ+L^d)-dv(L)}{\delta}
 =\frac{v(\pi_{-\delta} f X_{\delta,C}+M^d)-dv(M)}{\delta}
 =\frac{A_{*,\delta}(\delta)}{\delta}.
\end{equation}
In particular one uses the unshifted marks in this calculation.
Apply Lemma~\ref{lem:limitmodule} with the chosen ultrafilter,
which is countably incomplete by the cofinite tails.
The marked classes give the desired $X_t$ and
$X_\diamond$. By \eqref{eq:c81layer} and Lemma~\ref{lem:r14_slope}
the image rank $r(fX_C)$ equals $A'_+(0)$, the value
$\rho(f,C)$ used in the slope calculation. Indeed replacing
$A_{*,\delta}(\delta)$ by $A(\delta)$ in the quotient introduces an error of
at most $(k+d)\delta/\sqrt2$ and $A(0)=0$. The flag steps are stable under $b I_J$
since the short families at the trivial place are
stable under these scalars. All asserted inclusions
pass to classes.

For left continuity put
\[
                 h_\delta(t)=\operatorname{ex}(\pi_tY,M_\delta).
\]
These functions are decreasing, convex and $1$-Lipschitz
by the unscaled length argument with $F=1$, source $Y$
and parameter $-t$. By \eqref{eq:directedlength} in both
directions with the same source, their difference at widths
$\delta,\eta$ is bounded uniformly in $t$ by
$g(M_\delta,M_\eta)/2$, since the two targets have equal
volume and hence equal directed excesses. Lemma~\ref{lem:quadcenter}
gives a convex limit $h$ with
$\sup_t|h_\delta(t)-h(t)|\le\delta^2/\sqrt2$ by sending
$\eta$ to zero. Put $T=\pi_tY$. The shift rule gives
$h_\delta(t-\delta)=\operatorname{ex}(T,L)$. Hence
\begin{align*}
 h_\delta(t-\delta)-h_\delta(t)
 &=v(T\cap M)-v(T\cap L)\\
 &=v((T\cap M)+L)-v(L).
\end{align*}
Dividing by $\delta$ gives exactly the layer rank of the
mark at $t$. Its difference from
$(h(t-\delta)-h(t))/\delta$ is at most $\sqrt2\,\delta$.
The limit is therefore $-h'_-(t)$ even at a corner of $h$. The left derivative is left continuous,
since for $u<s<t$ the slope on $[u,s]$ is at most
$h'_-(s)\le h'_-(t)$ and one can first let $s$
increase to $t$, then $u$ increase to $t$.
For nested groups a difference of ranks is their
distance. This proves left continuity. The endpoint
bounds follow from \eqref{eq:almostnearest}, for example
with a common interval $[-4B,4B]$.

Write $C=4B$ for the endpoint bound, $R_\delta(t)$ for
the layer rank just computed and $R(t)=-h'_-(t)=r(y(t))$.
There is a quantitative comparison of their moments.
Set $e_\delta=h_\delta-h$. By \eqref{eq:almostnearest}
and equality of volumes, $h_\delta(t)=(-t)_+$ for
$|t|\ge B+1$, and the same holds for $h$. Thus
$e_\delta$ vanishes outside $[-B-1,B+1]$. We have
\[
 R_\delta(t)=\frac1\delta\int_0^\delta R(t-u)\,du+
              \frac{e_\delta(t-\delta)-e_\delta(t)}{\delta}.
\]
Indeed the integral of the left derivative recovers increments
of $h$, by bounding each secant between the two endpoint
derivatives and summing over a partition. The last term has
integral zero and integral against $2t$ equal to $2\int e_\delta$
by translation. All changes from the step $\mathbf1_{t<0}$
are supported in $[-C,C]$. Translating $R$ to $R(t-u)$ adds
$u$ to the mean and $2u m(y)+u^2$ to the second moment,
as follows by translating the centered integrand and adding
the indicator of $[0,u)$. Since the translated layer flag
$y_\delta$ has mean $\delta/2$, averaging gives
\[
 m(y)=0,\qquad
 \left|n(y_\delta)-n(y)-\delta^2/3\right|
 \le 2\sqrt2(B+1)\delta^2 .
\]
The same statements hold for the normalized row and column
flags by invertibility and additivity on products.

For the mixed term let $J_\delta(a,b)$ be the rank of the
intersection of the row flag at $a$ and the column flag at
$b$, divided by $s^2$, and let $J$ denote its counterpart in
the limit. The two marginal rank functions agree, so the
indicator terms cancel on subtracting the mixed pairing
from the self-pairing. Thus the squared displacement is
\[
 2\int_{[-C,C]^2}\big(R_\delta(\max(a,b))-J_\delta(a,b)\big)
 \,da\,db ,
\]
and likewise for $R,J$. Both terms inside parentheses take
values in $[0,1]$ and decrease separately in each coordinate.
On a square grid of mesh at most $q$ the difference of the
two extreme sums for each term is at most $4Cq$. Indeed
change the first coordinate from left to right endpoints,
telescoping with error at most $q$ per unit length in the second
coordinate, then reverse the roles. Hence replacing the
displayed integral including its factor two by the corresponding
corner sum contributes at most $16Cq$, uniformly in the layers and
the limit. For fixed grid the sums pass to the ultralimit by
Lemma~\ref{lem:limitmodule}, since products, matrix images
and intersections give precisely the ranks at those corners.
Letting $q$ decrease to zero proves convergence of squared
displacements along the ultrafilter. The translation of both
flags preserves the displacement, so \eqref{eq:swapvariance}
and $b_\delta=\delta/8+\delta^3/2$ give the lower bound $2D$.
\end{proof}
\section{An additive height and the kernel--image inequality}
\label{sec:lenheight}

\sectionopening{In this section, we construct an additive height
and prove the kernel--image inequality of
Theorem~\ref{th:finiteheight} from Theorem~\ref{th:simlen}.
Corollary~\ref{cor:finitegraph} evaluates the height of a graph.
We use these results in Section~\ref{sec:infinitesites}.}

We follow \emph{constantterm}'s construction for a finite
cover: for a spanning denominator the conditional length
is independent of the presentation, and an arbitrary
product factor is retained in the determinant comparison
so that the inequality can be averaged.

\subsection{The finite-cover statement}\label{sec:r14_finite}
\sectionopening{In this subsection, we specify the subgroups given
by \eqref{eq:presdef} and state the height and local value
properties in Theorem~\ref{th:finiteheight}.}

Use the data and lengths of Theorem~\ref{th:simlen}.
Call a subgroup of $W^d$ definable if it can be written
\begin{equation}\label{eq:presdef}
                  Y=P(X_C\cap\ker G)
\end{equation}
with $P,G$ matrices over $R$. The definable subgroups
include all products of marked subgroups and $W^d$ for
each $d$. They are closed under products, images and
restriction to kernels (block matrices, composing $P$,
appending equations to $G$), hence under sums,
intersections and inverse images, by equating the two
images and projecting.

\begin{thm}\label{th:finiteheight}
On these subgroups there are a nonnegative real height
$H(Y)$, additive on products and zero on all marked
products, and local values $\Delta_p(a,Y)$ for
$p\in\mathcal P$, $Y\subseteq W^d$ and $a\in\R^d$.
They are unchanged by simultaneous permutations of
coordinates and components of $a$. The local values add on
products with concatenated vectors and satisfy
\begin{align*}
 \Delta_p(0,Y)&=0,\qquad
       \Delta_p(a+t\mathbf1,Y)=\Delta_p(a,Y)+t\,r(Y),\\
 \Delta_p(a,Y)&\le\Delta_p(b,Y)\quad (a\le b),\\
 |\Delta_p(a,Y)-\Delta_p(a,Z)|
       &\le \|a\|_\infty\big(r(Y+Z)-r(Y\cap Z)\big).
\end{align*}
On $\{(x,x):x\in W\}$ the value at $(u,v)$ is
$\min(u,v)$.

For a family $D=(D_p)$ of such vectors write
$V_D(Y)=\sum_p\Delta_p(D_p,Y)$ and
$\deg_D(Y)=V_D(Y)-H(Y)$.
For every matrix $f$ over $R$ put
$K=Y\cap\ker f$, $Z=fY$. If $D,E$ have the dimensions
of the source and target respectively and satisfy
\begin{equation}\label{eq:morphshift}
              \pi_{E_{pk}-D_{pi}} f_{ki}\in\mathcal D_p
                                    \qquad(p,k,i),
\end{equation}
then
\begin{equation}\label{eq:kerimageht}
              \deg_D(Y)\le\deg_D(K)+\deg_E(Z).
\end{equation}
\end{thm}

\subsection{Conditional increments and equations}\label{sec:r14_increments}
\sectionopening{In this subsection, we derive the increment
\eqref{eq:lenincrement} from the common slope. We impose
the equations $Gx=0$ by a second limit, giving the rank
formula \eqref{eq:lencutrank}.}

Fix a place, including possibly $*$, and omit its
index. Write $M\preceq N$ if $M=AN$ for some matrix
$A$ over $\mathcal D$. Put $U_b M=\pi_{-b}M$.
Thus $M\preceq U_b M$
for $b\ge0$. If $M=AN$ for some matrix $A$ over
$\Lambda$, then $M\preceq U_bN$
for all sufficiently large $b$, by clearing finitely many
coefficients.

For a product of marks put
\[
  \gamma_C(M\mid N)=\ell(M\mid N,C),\qquad
  S_C(M\mid N)=\lim_{b\to\infty}\gamma_C(U_bM\mid U_bN).
\]
The expression is increasing in $b$, by right substitution
with a nonnegative diagonal shift, and $S_C\in[0,\infty]$. Both $\gamma_C$ and $S_C$ are
nonnegative, vanish if $M\preceq N$, are increasing
in $M$ and decreasing in $N$ for this order, and
satisfy the chain identity
\begin{equation}\label{eq:lenchain}
  S(M\vee M'\mid N)=S(M\mid N)+S(M'\mid N\vee M).
\end{equation}
For $\gamma_C$ use the left multiplier and conditional
increment inequalities of Theorem~\ref{th:simlen}. For example
when $N\preceq N'$ one may replace $N'$ by $N\vee N'$
without changing any length involving $N'$.
The identity follows by subtraction. Pass to the
increasing limit to obtain these facts for $S_C$,
which is also unchanged by a common shift of both
arguments.

For any constant matrix $f$ and $e\ge0$,
\begin{equation}\label{eq:lenincrement}
                 S_C(U_e f\mid f)=e\,\rho(f,C).
\end{equation}
Indeed before the limit the expression is
$\ell(U_{b+e}f,C)-\ell(U_bf,C)$.
For $e>0$ these increments converge to $e\rho(f,C)$
by \eqref{eq:localsloperate}. The assertion at $e=0$
is immediate.

In \eqref{eq:lenincrement} we can replace both occurrences
of $f$ on the left by $N$ if $f=AN$ and $N=Bf$ over
$\Lambda$. Choose $a,c\ge0$ by clearing the coefficients
of $A$ and then of $U_a B$, so that
$f\preceq N'=U_aN\preceq U_cf$. Compute
$S_C(U_eN'\mid f)$ along the chains through $N'$ and
through $U_e f$. Both chains lie between $f$ and
$U_{c+e}f$, so every summand is bounded by
$(c+e)\rho(f,C)$ by \eqref{eq:lenincrement}. Thus in
\[
 S_C(N'\mid f)+S_C(U_eN'\mid N')
 =e\rho(f,C)+S_C(U_eN'\mid U_e f)
\]
we may cancel the equal outer terms by common shift
invariance. Shifting back by $-a$ gives the claim.

We repeatedly compare two such ordered functions.
If they agree on a finite increment from
$A$ to $B$ with $A\preceq B$, they agree on each
successive increment of any chain from $A$ to $B$.
Indeed the successive nonnegative differences add to
zero. In particular, if $\ell(U_b f,C)=b\rho(f,C)$
for all $b\ge0$, then
\begin{equation}\label{eq:satgamma}
      S_C(M\mid N)=\gamma_C(M\mid N)
      \quad\text{when }f\preceq N
       \text{ and } M,N\text{ lie in the }\Lambda
                                  \text{-row span of }f .
\end{equation}
Use $\gamma_C\le S_C$ on the chain
$f\preceq N\preceq N\vee M\preceq U_e f$
for large $e$. This applies at all places with $f=I$,
and at $*$ with every constant $f$. In particular
$S_C(M\mid I)=\ell(M,C)$, since $\ell(I,C)=0$ and
$0\le\ell(I\mid M,C)\le\ell(I,C)$ by submodularity.

For constant $G$, impose the equations $Gx=0$ by
\[
  S_{C,G}(M\mid N)=\lim_{b\to\infty}
                              S_C(M\mid N\vee U_bG).
\]
This decreasing limit in $[0,\infty]$ retains the
order properties, the chain identity and common shift
invariance (translate $b$). We will also use
\begin{equation}\label{eq:weakrow}
   \lim_{b\to\infty} S_C(M\mid N\vee U_{-b}Q)=S_C(M\mid N).
\end{equation}
The upper bound follows from monotonicity. For a
lower bound first fix the common shift $U_t$ in the
definition of $S_C$. For large $b$ the additional
matrix $U_{t-b}Q$ lies in the order, so has zero length
and can be dropped in both lengths defining $\gamma_C$.
Now take the supremum over $t$.

For a constant $f$ we obtain
\begin{equation}\label{eq:lencutrank}
        S_{C,G}(U_e f\mid f)=e\,r(f(X_C\cap\ker G))
                                        \qquad(e\ge0).
\end{equation}
Apply \eqref{eq:lenincrement} with the matrix
$f\vee U_bG$ in place of $f\vee G$. Their spans
over $\Lambda$ agree. Split the increment by adding
first $U_e f$, then $U_{b+e}G$. The first term tends
to the left side of \eqref{eq:lencutrank}. The second,
after shifting by $U_{-b}$ and dropping the redundant
block $U_{-b}f$, is
\[
            S_C(U_e G\mid G\vee U_{e-b}f),
\]
which tends to $e\rho(G,C)$ by \eqref{eq:weakrow}.
Projection from $(f\vee G)X_C$ onto $GX_C$ has kernel
identified with $f(X_C\cap\ker G)$. Rank exactness now
proves the formula.

\paragraph{A finite approximation to the constrained rank.}
The two limiting operations above can be combined with
an explicit error. Write
\[
 K=f\vee G,\quad E(H)=\sum_{q\in\mathcal P}\ell_q(H,C),
 \qquad r_0=r(f(X_C\cap\ker G)).
\]
Choose $c\ge0$ with $\pi_c f$ over the order at the place
in question. For $b>e+c$, $e\ge0$ and $t>0$ we have
\begin{equation}\label{eq:cutrate}
 -\frac{b+e}{t}E(K)
 \le \gamma_C(U_{t+e}f\mid U_t f\vee U_{t+b}G)-e r_0
 \le \frac{e}{b-e-c}E(G).
\end{equation}
Indeed put $N_b=f\vee U_bG$. On the chain
\[
 K\preceq N_b\preceq N_b\vee U_e f\preceq U_{b+e}K
\]
compare $S_C$ with $(M,N)\mapsto\gamma_C(U_t M\mid U_t N)$.
All differences of successive increments are nonnegative
and their sum is at most $(b+e)E(K)/t$ by
\eqref{eq:lenincrement} and \eqref{eq:localsloperate}
(with zero difference at $*$). This bounds the loss on
the middle increment. Its value for $S_C$ is at least
$e r_0$ by monotonicity and \eqref{eq:lencutrank}.

For the upper bound the splitting used above gives
\[
 S_C(U_e f\mid N_b)-e r_0
 =e\rho(G,C)-S_C(U_eG\mid G\vee U_{e-b}f).
\]
Bound the last conditional length below by its defining
finite increment at shift $u=b-e-c>0$. The extra block
then becomes $\pi_c f$, of zero length since it is
dominated by the identity. Dropping it leaves
$\ell(U_{u+e}G,C)-\ell(U_uG,C)$, which proves the upper
bound by \eqref{eq:localsloperate}. For $e=0$ the middle
expression in \eqref{eq:cutrate} is zero directly.
In particular, for fixed $e$ one can take $t=b^2$ and
obtain error $O(1/b)$ as $b\to\infty$. At $*$ both
comparisons are exact since both constant matrices have
linear shifted length there.

\subsection{Independence of the presentation}\label{sec:r14_presentation}
\sectionopening{In this subsection, we prove that the conditional
length is intrinsic for a spanning denominator
(Lemma~\ref{lem:r14_intrinsic}). We then prove
\eqref{eq:lenker} and the product formula needed in
Lemma~\ref{lem:hgraph}.}

For a presentation $\Phi=(C,G,P)$ in \eqref{eq:presdef},
put
\[
          L^\Phi(M\mid N)=S_{C,G}(MP\mid NP).
\]
It satisfies the same order and chain properties,
and for $f$ constant
\[
                 L^\Phi(U_e f\mid f)=e\,r(fY)
                                        \qquad(e\ge0)
\]
by \eqref{eq:lencutrank}. Again $f$ on the left can
be replaced by a matrix generating the same left
$\Lambda$-module of linear forms, by the common shift
and cancellation argument after \eqref{eq:lenincrement}.

Call $N$ spanning if $AN=I$ for some matrix $A$ over
$\Lambda$.
\begin{lem}\label{lem:r14_intrinsic}
For a spanning $N$ the quantity $L^\Phi(M\mid N)$ is finite
and depends on $\Phi$ only through $Y$. At a fixed place
it is increasing under inclusion of $Y$.
\end{lem}
\begin{proof}
For a spanning $N$ the preceding increment formula gives
$L^\Phi(U_eN\mid N)=e\,r(Y)$. Since $M\preceq U_eN$
for large $e$, this proves finiteness. More explicitly, if
$AN=I$, choose $e\ge0$ with $\pi_e MA$ over the order.
Then $M=(\pi_e MA)U_eN$, so $e\,r(Y)$ is an upper bound.

For two presentations of $Y$ combine their two lists
of marks, take both sets of equations on the
separate blocks and add the images. This presents
$Y+Y=Y$. Its conditional length dominates each of the
two original ones. Indeed right substitution by the
injection of either block preserves each corresponding
mark. It recovers $MP,NP$ and the corresponding
equations, the others becoming zero. Thus the
claim follows from right contraction, first for each
pair of shifts, then by the two limits. At a spanning
$N$ all three functions agree on the increment from
$N$ to $U_eN$. They therefore agree at $M\mid N$,
by inserting $N\vee M$ in this interval for large
$e$. Write their common value as $L_{p,Y}(M\mid N)$
with the place restored. Combining presentations of
$Y\subseteq Y'$ in the same way shows monotonicity
in $Y$.
\end{proof}

Two more properties follow. For spanning $N$ and
a constant matrix $f$,
\begin{equation}\label{eq:lenker}
   \lim_{b\to\infty} L_{p,Y}(M\mid N\vee U_b f)
                  =L_{p,Y\cap\ker f}(M\mid N).
\end{equation}
Indeed the equations in the second presentation are
$G\vee fP$. The two decreasing infima for the separate
shifts of $G,fP$ equal the infimum along the diagonal.
The left side is the infimum over $a,b\ge0$ of
\[
 S_C(MP\mid NP\vee U_aG\vee U_b fP).
\]
Replacing both parameters by $\max(a,b)$ can only decrease
this expression, and the diagonal infimum gives the right
side. Every augmented denominator still contains $N$.

\paragraph{Uniform error for imposing equations.}
We control \eqref{eq:lenker} uniformly on an interval
of denominators and numerators. Fix $\Phi=(C,G,P)$ for $Y$,
put $H=G\vee fP$ and $K=Y\cap\ker f$, and take $a,d,c\ge0$
such that
\[
 U_{-a}I\preceq N\preceq N\vee M\preceq U_dI,
 \qquad \pi_c P\text{ is over the order}.
\]
Such constants exist by clearing coefficients of a left
inverse of $N$, of $N\vee M$ and of $P$, respectively.
For $b>d+c$ we claim
\begin{equation}\label{eq:lenkerrate}
 0\le L_{p,Y}(M\mid N\vee U_b f)-L_{p,K}(M\mid N)
 \le \frac{a+d}{b-d-c}\sum_{q\in\mathcal P}\ell_q(H,C).
\end{equation}
At $*$ the difference vanishes for all such $b$.

Indeed, to a step $A\preceq B$ of the displayed chain
assign $L_{p,Y}(B\mid A\vee U_b f)-L_{p,K}(B\mid A)$.
All denominators span since they dominate $U_{-a}I$.
These differences are nonnegative by \eqref{eq:lenker}
and monotonicity in $b$. They add along the chain by
\eqref{eq:lenchain}, since in the first increment function
the same extra block is retained at every step. The middle
step gives the difference in \eqref{eq:lenkerrate}, so it
suffices to bound the difference between the endpoints.
The contribution for $K$ is exactly $(a+d)r(K)$.
For $Y$ take the shift of $G$ equal to $b$ instead of
taking the infimum, and shift all rows by $U_a$. This gives
the upper bound
\[
 S_C(U_{a+d}P\mid P\vee U_{b+a}H).
\]
Apply the upper estimate in \eqref{eq:cutrate} with
$(P,H,a+d,b+a)$ in place of $(f,G,e,b)$ and let $t$
increase to infinity. The rank there is $r(K)$ since
$P(X_C\cap\ker H)=K$. This proves the bound and the
assertion at the trivial place.

\paragraph{Products.}
For products $Y\times Z$ the conditional length with
separate diagonal blocks in numerator and denominator and
spanning denominators is the sum of those for the two
factors. Split the numerator by \eqref{eq:lenchain}.
In each increment only one block enters the numerator.
Projection onto that block in the list of marks gives the
upper bound by its own increment, since extra equations
and linear forms in the denominator can only decrease it.
Injection of the same block gives the reverse bound,
since the other equations and linear forms then vanish.
Both substitutions use only zero and identity entries
between the same marks. Explicitly, write $A_i,B_i$ for
the numerator and denominator on the $i$-th list of marks
after composing with its presentation map, with the shifted
equations included in $B_i$. At a fixed common shift,
absorbed into these blocks, the two increments are
\[
 \gamma_{C_1\sqcup C_2}((A_1,0)\mid B_1\oplus B_2),
 \qquad
 \gamma_{C_1\sqcup C_2}((0,A_2)\mid (B_1\vee A_1)\oplus B_2).
\]
For instance deleting the first denominator block in the
second expression increases it weakly. The result is at
most $\gamma_{C_2}(A_2\mid B_2)$ by right substitution
with the second projection. Substituting the second
injection in the original expression gives the opposite
inequality. The first expression works identically with
the blocks exchanged. The identities thus hold before
either limit, so taking first the common shift and then
the equation shift preserves the sum.
This also proves that adding
extra coordinates with zero numerator and identity
denominator does not change an increment.

\subsection{Local values and the graph limit}\label{sec:r14_graph}
\sectionopening{In this subsection, we define the local values
$\Delta_p$ and verify \eqref{eq:volincrement}. Lemma~\ref{lem:hgraph}
computes the limit for a shifted graph that we use in
\eqref{eq:htlocal}.}

For $a\in\R^d$ put $\Pi_a=\operatorname{diag}(\pi_{a_i})$
and
\[
        \Delta_p(a,Y)=L_{p,Y}(I\mid\Pi_a)
                                 -L_{p,Y}(\Pi_a\mid I).
\]
The antisymmetric difference of two spanning
families of linear forms is additive through any third such
family: by \eqref{eq:lenchain}, for spanning
$A,B$ and any $D$ dominating $A\vee B$,
\[
 L_{p,Y}(A\mid B)-L_{p,Y}(B\mid A)
 =L_{p,Y}(D\mid B)-L_{p,Y}(D\mid A),
\]
since the common last step from $A\vee B$ to $D$ cancels.
Taking the same $D$ for all three pairs gives additivity.
For $a\le b$ we have
$\Pi_b\preceq\Pi_a$, so
\begin{equation}\label{eq:volincrement}
          \Delta_p(b,Y)-\Delta_p(a,Y)=L_{p,Y}(\Pi_a\mid\Pi_b).
\end{equation}
This proves monotonicity and the translation formula
since $\Pi_a=U_e\Pi_{a+e\mathbf1}$ for $e\ge0$ and
both matrices span. For $e<0$ translate back by $-e$.
In particular, bounding $b$ between $a\pm\|b-a\|_\infty\mathbf1$
gives
\[
 |\Delta_p(b,Y)-\Delta_p(a,Y)|\le r(Y)\|b-a\|_\infty .
\]
The product rule proved above gives additivity.
Permutation of the coordinates just reindexes the linear forms
and the presentation. If $Y\subseteq Z$ and
$\|a\|_\infty\le e$, compare the increments from
$-e\mathbf1$ to $a$ and from $a$ to $e\mathbf1$
using monotonicity of $L_{p,Y}$ in $Y$. This gives
\[
         |\Delta_p(a,Y)-\Delta_p(a,Z)|\le e(r(Z)-r(Y)).
\]
For arbitrary $Y,Z$ pass through their intersection.
The zero twist and the zero subgroup give zero by
definition and by the increment formula respectively.
For the diagonal subgroup use $P=\binom11$ with
domain $W$. The two shifted coefficients generate the same
module over the order as $\pi_{\min(u,v)}$ alone.
This gives the asserted local value.

For $K=Y\cap\ker f$ and $Z=fY$ as in the theorem use
the formal matrix
\[
                       T_B=\binom I{U_B f}\qquad(B\ge0).
\]
It acts by right multiplication over $\Lambda$;
shifts need not act on $W$.

\begin{lem}\label{lem:hgraph}
For any matrix $M$ on the joint coordinates, any spanning
denominator $N$ and every place, including $*$,
\[
      \lim_{B\to\infty}L_{p,Y}(MT_B\mid NT_B)
                                      = L_{p,K\times Z}(M\mid N).
\]
In particular we may take $N=I$. For fixed $e\ge0$ the
error is $O(1/B)$ uniformly when
$I\preceq N\preceq N\vee M\preceq U_e I$.
At $*$ the error is eventually zero on this interval.
\end{lem}
\begin{proof}
Suppress the place. First assume $I\preceq N$ and put
$Q=[f,0]$. We prove the finite comparison
\begin{equation}\label{eq:hgraphupper}
   L_Y(MT_B\mid NT_B)
          \le L_{Y\times Z}(M\mid N\vee U_B Q).
\end{equation}
All denominators here span since $T_B$ contains $I$
and $T_B\preceq NT_B$.
For a presentation $(C,G,P)$ of $Y$ use two copies
of its domain and constraints to present $Y\times Z$,
with separate maps $P,fP$. Right substitution on
the two copies by $\binom{\pi_B I}I$ is allowed
by equality of the marks. The resulting map is
$\pi_B T_B P$, the equations become $\pi_B G,G$.
The first of these equation blocks is redundant.
Applying right contraction, then the defining limits,
gives
\[
                L_Y(MT_B\mid NT_B)\le L_{Y\times Z}(M\mid N).
\]
Indeed the common shift on the two families of linear forms
can be dropped by shift invariance of $S_{C,G}$.
One can also add $U_b[f,0]$ to the denominator on
the right for any $0\le b\le B$. Its pullback after
the common shift is removed is the matrix
$U_b f$, already dominated by $T_B$ and hence by
$NT_B$. Taking $b=B$ proves \eqref{eq:hgraphupper}.

Choose $e\ge0$ so that $N\vee M\preceq U_e I$.
For a step $A\preceq D$ in
\[
 I\preceq N\preceq N\vee M\preceq U_e I
\]
write $x,y,z$ for the three increments
\[
 L_Y(DT_B\mid AT_B),\qquad
 L_{K\times Z}(D\mid A),\qquad
 L_{Y\times Z}(D\mid A\vee U_B Q).
\]
We have $x\le z$ by \eqref{eq:hgraphupper} and $y\le z$
by \eqref{eq:lenker}, since $(Y\times Z)\cap\ker Q=K\times Z$.
Each list adds along the chain, including the last one since
the extra rows are retained throughout. Moreover
\[
 \sum x=e\,r(Y)=e\,r(K\times Z)=\sum y
\]
by the spanning increment formula and rank exactness for $f$.
Thus on every step both $z-x$ and $z-y$ lie between zero
and the same total $\sum(z-y)$. This bounds $|x-y|$ by
that total, with no factor for the number of steps.

To evaluate the bound put $\widetilde P=P\oplus fP$,
$\widetilde G=G\oplus G$ and $\widetilde C=C\sqcup C$,
using the presentation above. Choose $c\ge0$ with
$\pi_c\widetilde P$ over the order. Applying
\eqref{eq:lenkerrate} to the endpoints with $a=0,d=e$
gives for $B>e+c$
\[
 \sum(z-y)\le
 \frac{e}{B-e-c}\sum_{q\in\mathcal P}
       \ell_q(\widetilde G\vee Q\widetilde P,\widetilde C).
\]
At $*$ this total is zero by the same argument.
The middle step yields the claimed estimate since appending
denominator rows to the numerator changes no increment.

Finally, if $AN=I$ over $\Lambda$, take $a\ge0$ with
$\pi_a A$ over the order. Then $I\preceq U_aN$.
Replace $M,N$ by $U_aM,U_aN$ and take $e$ large enough
to dominate both shifted matrices by $U_e I$. The shift
commutes with right multiplication by $T_B$ and cancels
in both conditional lengths. This proves the assertion for
every spanning denominator.
\end{proof}

\subsection{The two determinant comparisons}\label{sec:r14_determinant}
\sectionopening{In this subsection, we compare the increment of $f$
at a local place in \eqref{eq:htlocal} with the exact
value at the trivial place in \eqref{eq:htbase}. We use
both estimates in \eqref{eq:bspect}.}

Set
\[
               A_p(B)=L_{p,Y}(U_B f\mid I)\qquad(B\ge0).
\]
We first show that $A_p(B)-B r(Z)$ decreases weakly to
a finite limit, even without choosing twists. Fix a
presentation $\Phi=(C,G,P)$ of $Y$ and put $J=fP\vee G$.
For $h\ge0$ the chain identity gives
\begin{align*}
 0\le A_p(B+h)-A_p(B)
 &=L^\Phi(U_{B+h}f\mid I\vee U_B f)\\
 &\le L^\Phi(U_{B+h}f\mid U_B f)=h\,r(Z).
\end{align*}
The last step uses common shift invariance and
\eqref{eq:lencutrank}. We keep $\Phi$ fixed at the last
denominator, which need not span.

For the lower bound write $E(J)=\sum_{q\in\mathcal P}\ell_q(J,C)$.
For $p\in\mathcal P$ we claim
\begin{equation}\label{eq:detresidue}
 -E(J)-\ell_p(P,C)\le A_p(B)-B r(Z)\le A_p(0).
\end{equation}
Suppress $p$. For any $t\ge0$ set $u=\max(B,t)$.
On the chain
\[
 J\preceq fP\vee U_tG\preceq U_B fP\vee U_tG
      \preceq U_u J
\]
the excess of $S_C$ over $\gamma_C$ on each step is
nonnegative. Their sum, by \eqref{eq:lenincrement}, is
\[
 u\rho(J,C)-\ell(U_uJ,C)+\ell(J,C)\le E(J)
\]
by \eqref{eq:lenslope}. The middle step therefore gives
\[
 \gamma_C(U_B fP\mid fP\vee U_tG)
 \ge S_C(U_B fP\mid fP\vee U_tG)-E(J).
\]
Replacing $fP$ in the denominator on the left by $P$
contributes at most $\ell(P,C)$. Indeed dropping $fP$ increases
the increment weakly, and adjoining $P$ decreases it by
at most $\gamma_C(P\mid U_tG)\le\ell(P,C)$ by the chain
identity. Bound the resulting increment above by $S_C$
with the same arguments and let $t$ tend to infinity.
The left side after this change tends to $A_p(B)$,
and the unchanged $S_C$ on the right tends to $B r(Z)$
by \eqref{eq:lencutrank}. This proves \eqref{eq:detresidue}.

For $p\in\mathcal P$ and
$a=D_p$, $a'=E_p$ satisfying \eqref{eq:morphshift},
we claim
\begin{equation}\label{eq:htlocal}
 \lim_{B\to\infty}\big(A_p(B)-B r(Z)\big)
          \le\Delta_p(a,K)+\Delta_p(a',Z)-\Delta_p(a,Y).
\end{equation}
Subtracting a common scalar from the two vectors
does not affect the condition or the right side by
rank exactness. We can therefore suppose both vectors
nonpositive. In the order $\preceq$ at $p$ we have
\[
         I\preceq\Pi_a,\qquad
         f\preceq\Pi_{a'}f,\qquad
         \Pi_{a'}f\preceq\Pi_a .
\]
For the last assertion the required matrix of
coefficients is precisely $\Pi_{a'}f\Pi_{-a}$.
Put $M=\operatorname{diag}(\Pi_a,\Pi_{a'})$. Then
\begin{align*}
 A_p(B)+L_{p,Y}(MT_B\mid T_B)
      &=L_{p,Y}(U_Bf\vee MT_B\mid I)\\
      &=L_{p,Y}(\Pi_a\mid I)+L_{p,Y}(U_B\Pi_{a'}f\mid\Pi_a)\\
      &\le -\Delta_p(a,Y)+B r(Z).
\end{align*}
For the inequality choose any presentation $\Phi$ of
$Y$ before changing the denominator. Then
\[
 L_{p,Y}(U_B\Pi_{a'}f\mid\Pi_a)
 \le L^\Phi(U_B\Pi_{a'}f\mid\Pi_{a'}f)=B r(Z)
\]
by the common $\Lambda$-span with $f$. This avoids
assuming presentation independence at the possibly
nonspanning denominator $\Pi_{a'}f$. In the second equality
of the calculation, $U_B f$ is redundant because it is
dominated by $U_B\Pi_{a'}f$. Since both twist vectors are
nonpositive, additivity on products gives
\[
 L_{p,K\times Z}(M\mid I)=-\Delta_p(a,K)-\Delta_p(a',Z).
\]
Subtracting the graph increment thus gives precisely the
signs in \eqref{eq:htlocal} by Lemma~\ref{lem:hgraph}.
More explicitly, put $e=\max(\|a\|_\infty,\|a'\|_\infty)$
after the common translation. Then $M\preceq U_eI$.
With $Q,\widetilde P,\widetilde G,\widetilde C,c$ as in
that lemma, for $B>e+c$ we obtain
\[
\begin{split}
 A_p(B)-B r(Z)
 &\le \Delta_p(a,K)+\Delta_p(a',Z)-\Delta_p(a,Y)\\
 &\quad+\frac{e}{B-e-c}
    \sum_{q\in\mathcal P}
       \ell_q(\widetilde G\vee Q\widetilde P,\widetilde C).
\end{split}
\]
This bounds the excess over the determinant comparison
at finite $B$. For instance, take $Y=W$, $f=I$, $a=0$ and
$a'=1$. The required coefficient is $\pi_1$ in the order.
The spanning increment formula gives $A_p(B)=B$, whereas
the right side of \eqref{eq:htlocal} is one. Thus the
finite error estimate need not measure the distance to
the actual limit.

At the trivial place we have the stronger identity
\begin{equation}\label{eq:htbase}
                    A_*(B)=B r(Z)\qquad(B\ge0).
\end{equation}
Indeed use a presentation $(C,G,P)$ of $Y$. For
each $t\ge0$,
\begin{align*}
 S_C(U_B fP\mid P\vee U_tG)
    &=\gamma_C(U_B fP\mid P\vee U_tG)\\
    &=\gamma_C(U_B fP\mid fP\vee U_tG)\\
    &=S_C(U_B fP\mid fP\vee U_tG).
\end{align*}
The first and third equalities use \eqref{eq:satgamma}
with constant families $P\vee G$ and $fP\vee G$
respectively. The middle equality follows since both
$P$ and $fP$ have zero length at $*$. Let $t$ tend
to infinity and apply \eqref{eq:lencutrank}.
This proves \eqref{eq:htbase} without a local
integrality condition on $f$.

\subsection{Averaging on products}\label{sec:r14_average}
\sectionopening{In this subsection, we prove the comparison
\eqref{eq:bspect} with a free product factor $Q$ and
average the increments over products. This completes
Theorem~\ref{th:finiteheight} and gives the graph formulas of
Corollary~\ref{cor:finitegraph}.}

\begin{proof}[Completion of the proof of Theorem~\ref{th:finiteheight}]
For each definable $Y$ put
\[
  b(Y)=\sup_M\sum_{p\in\mathcal P}
         \left(L_{*,Y}(M\mid I)-L_{p,Y}(M\mid I)\right).
\]
This is nonnegative by $M=I$. It vanishes on any
marked product by \eqref{eq:lenproduct} and
\eqref{eq:satgamma} for $f=I$. It is unchanged by
coordinate permutations and cannot decrease upon
adjoining a product factor, by extending each numerator
with zero columns. Initially allow $+\infty$.
In fact $b(Y\times Q)\ge b(Y)+b(Q)$, since a block
diagonal numerator gives the sum of the two expressions
by the product rule, and the blocks can be chosen independently.

For $Y,K,Z$ as above put
\[
 \sigma(f,Y)=\sum_{p\in\mathcal P}
         \lim_{B\to\infty}\big(A_p(B)-B r(Z)\big).
\]
This is finite by \eqref{eq:detresidue}, independently of
any twists. For every admissible pair of twists,
\eqref{eq:htlocal} gives
$\sigma(f,Y)\le T:=V_D(K)+V_E(Z)-V_D(Y)$.
We claim
\begin{equation}\label{eq:bspect}
        b(K\times Z\times Q)\le b(Y\times Q)+\sigma(f,Y)
\end{equation}
for any definable $Q$.

First omit $Q$. If $b(Y)=+\infty$ the comparison is
automatic. Otherwise for each matrix $M$ on the two
blocks apply the definition of $b(Y)$ to
$U_B f\vee MT_B$. The chain identity gives
\[
 \sum_p \big(L_{*,Y}(MT_B\mid T_B)
                  - L_{p,Y}(MT_B\mid T_B)\big)
                   \le b(Y)+\sum_p(A_p(B)-A_*(B)).
\]
Send $B$ to infinity for this fixed $M$ using
Lemma~\ref{lem:hgraph} and \eqref{eq:htbase}. The sum
is finite, so its rightmost contribution tends to
$\sigma(f,Y)$. Only now take the supremum over $M$.
For general $Q$ use $[f,0]$ on $Y\times Q$. The new
kernel and image are $K\times Q$ and $Z$. At every
place and every $B$ the product rule gives
\[
 L_{p,Y\times Q}(U_B[f,0]\mid I)
   =L_{p,Y}(U_Bf\mid I)+L_{p,Q}(0\mid I)=A_p(B),
\]
where a zero row block can be appended without effect.
Thus $\sigma([f,0],Y\times Q)=\sigma(f,Y)$, as needed.

In particular, for every $Y$ there is a marked product
$C_Y$ and a finite constant $t_Y\ge0$ such that
\begin{equation}\label{eq:bspectbound}
                  b(Y\times Q)\le b(C_Y\times Q)+t_Y
                                              \quad\text{for all }Q.
\end{equation}
Indeed start from $C_Y=X_C$ in \eqref{eq:presdef},
take the kernel for $G$, then its image under $P$.
Apply \eqref{eq:bspect} twice, discarding the
unwanted factor by monotonicity each time. Explicitly,
with $U=X_C\cap\ker G$ one may take
\[
             t_Y=\sigma(G,X_C)+\sigma(P,U).
\]
Indeed the two comparisons give \eqref{eq:bspectbound}
with this finite sum. Taking no extra factor yields
$0\le b(Y)\le t_Y$, proving both finiteness and the
claimed sign without assuming a sign for either summand.

Pass to the commutative monoid of the definable
subgroups up to coordinate permutation, writing $+$
for product within this paragraph. Put
\[
      h(Y)=\sup_{C'\text{ a marked product}} b(Y+C').
\]
The marked products include the empty one and are
closed under products. Therefore $h(Q+C')=h(Q)$ for
each such $C'$, by monotonicity and inclusion of the
index sets in the suprema. By \eqref{eq:bspectbound},
$h(Y)\le t_Y$. For any two marked products $C',C''$,
\[
 h(Y+Q)\ge b(Y+C'+Q+C'')\ge b(Y+C')+b(Q+C'').
\]
Taking separate suprema and using \eqref{eq:bspectbound}
for the upper bound gives
\[
           0\le b(Y)\le h(Y)\le h(Y+Q)-h(Q)\le t_Y .
\]
Inequality \eqref{eq:bspect} holds for $h$ as well,
with the same $\sigma(f,Y)$, by adjoining a marked
product to $Q$ and taking the supremum.

For a finite subset $F$ of the monoid and $m\ge1$,
average $h(Y+Q)-h(Q)$ over
\[
                     Q=\sum_{A\in F} j_A A,\qquad
                           0\le j_A<m
\]
with repetitions. Take an ultralimit of these averages
as $F$ increases and $m\to\infty$, using a single
ultrafilter containing all tails. Call it $H(Y)$.
The tails have the finite intersection property by taking
unions of the finite sets and maxima of the lower bounds on
$m$. Every average belongs to $[h(Y),t_Y]$, so its
ultralimit exists there. For marked $Y$ the increment
vanishes identically.

Write $d_Y(Q)=h(Y+Q)-h(Q)$. For $A\in F$, fixing
the indices other than $j_A$ with partial sum $Q_0$ gives
\[
 \frac1m\sum_{j=0}^{m-1}
 \big(d_Y(Q_0+(j+1)A)-d_Y(Q_0+jA)\big)
 =\frac{d_Y(Q_0+mA)-d_Y(Q_0)}m .
\]
This has absolute value at most $t_Y/m$, even when
different indices give the same monoid element. Thus the
averages of $d_Y(Q+A)$ and $d_Y(Q)$ have the same limit.
Now $d_{Y+Z}(Q)=d_Y(Q+Z)+d_Z(Q)$ proves additivity.
Finally subtract $h(Q)$ on both sides of
\eqref{eq:bspect} for $h$ and take the same averages and
limit. We obtain the stronger bounds
\begin{equation}\label{eq:residualheight55}
 b(Y)\le H(Y)\le t_Y,\qquad
 H(K)+H(Z)-H(Y)\le \sigma(f,Y)\le T .
\end{equation}
The last inequality uses the given twists. Rearranging
gives \eqref{eq:kerimageht}.
\end{proof}

\begin{cor}\label{cor:finitegraph}
For a matrix $f$ over $R$ let $J_f=\binom I f$.
For every definable $Y$ and twists $D,E$ as
in \eqref{eq:morphshift}, one has
\begin{align}
 \Delta_p((D_p,E_p),J_fY)
    &=\Delta_p(D_p,Y)+L_{p,Y}(f\mid I),\label{eq:graphvalue}\\
 H(J_fY)&=H(Y)+\sum_{p\in\mathcal P}L_{p,Y}(f\mid I).
       \label{eq:graphheight}
\end{align}
Let $q$ project the graph to its first coordinates.
At each place, including $*$, choose $c\ge0$ with
$\pi_c f$ over the order. Then
\begin{equation}\label{eq:graphres55}
\begin{aligned}
 L_{p,Y}(U_B J_f\mid I)-B r(Y)
     &= L_{p,Y}(f\mid I) &&(B\ge0),\\
 L_{p,J_fY}(U_B q\mid I)-B r(Y)
     &=-L_{p,Y}(f\mid I) &&(B\ge c).
\end{aligned}
\end{equation}
In particular, for the graph $\Gamma_f$ on the full
domain, if
$\pi_{E_{pk}} f_{ki}\in\mathcal D_p$ for all $p,k,i$,
then
\[
                    H(\Gamma_f)=V_{(0,E)}(\Gamma_f).
\]
Every step of the turned flag $F$ of
Theorem~\ref{th:simlen} has zero height. If
$a\in A$ has coefficient matrices zero along the
coefficient ultrafilter, it acts as zero on $W$
through $a I_J$.
\end{cor}
\begin{proof}
In a presentation of $Y$ replace $P$ by $J_fP$ to
present the graph. Consequently for any spanning denominator
$N$ on the graph coordinates we have
\[
 L_{p,J_fY}(M\mid N)=L_{p,Y}(MJ_f\mid NJ_f).
\]
Indeed both sides use identical lists of forms and equations,
and $NJ_f$ spans since $N$ has a left inverse and $qJ_f=I$.
For the first line of \eqref{eq:graphres55} split the increment
along $I\preceq J_f\preceq U_B J_f$. Its two parts are
$L_{p,Y}(f\mid I)$ and $B r(Y)$ by the spanning increment
formula. For the second line, pulling back gives
$L_{p,Y}(U_B I\mid J_f)$. Now
$I\preceq J_f\preceq U_B I$ for $B\ge c$, since
$\pi_B f$ is over the order. Subtracting the first step
from the total $B r(Y)$ proves the assertion.

Thus $\sigma(J_f,Y)$ and $\sigma(q,J_fY)$ are opposite
by summing \eqref{eq:graphres55} over the places
in $\mathcal P$. Both kernels are zero on the indicated
domains, and zero has height zero since it occurs as a
flag mark in each factor. Applying the first comparison
$H(K)+H(Z)-H(Y)\le\sigma(f,Y)$ in
\eqref{eq:residualheight55} to these two maps gives
\eqref{eq:graphheight} in both directions. In particular
the height formula requires no choice of twists.

For the local formula assume \eqref{eq:morphshift}. The matrices $\Pi_{(D_p,E_p)}J_f$
and $\Pi_{D_p}$ generate the same module of linear forms by
\eqref{eq:morphshift}. The difference defining the
local value of the graph is therefore the antisymmetric
difference for $J_f$ and $\Pi_{D_p}$ on $Y$. Split it
through $I$. The first term is $L_{p,Y}(f\mid I)$
since $J_f$ contains the block $I$. This proves
\eqref{eq:graphvalue}.
The full domain is a marked product, so the particular
case follows by taking $D=0$.

For $F(t)$
apply \eqref{eq:kerimageht} at zero twists to
$\mathcal T$ on $y(t)^s$. The entries of $\mathcal T$ are matrix units,
which belong to every $\mathcal D_p$ because
$1\in S_{w_p}(0)$. Thus the zero twists are admissible.
The source is a marked product of height zero, and
$\mathcal T$ is an involution, so the kernel is zero.
With all local values at zero equal to zero, the inequality
becomes $-H(y(t)^s)\le-H(F(t))$. Nonnegativity now gives
$H(F(t))=0$.

Finally $\pi_{-\delta}a I_J$ preserves $M_{\delta,*}$
because $a\in S_{0_*}(-\delta)$. Hence $a I_J$ takes
$M_{\delta,*}$ into $\pi_\delta M_{\delta,*}$. It
is zero on each layer. More explicitly, the image of the
full group under $a I_J$ is the zero class in
Lemma~\ref{lem:limitmodule}, hence the zero subgroup in the
realization. This also proves equality of the actions of
$a I_J$ and $b I_J$ whenever $a_\nu=b_\nu$ along the
coefficient ultrafilter, since $(a-b)_\nu=a_\nu-b_\nu$
there. This scalar action commutes with each matrix unit,
so the same conclusion holds entry by entry for matrices
over $R$.
\end{proof}

\section{A height and a flag on infinitely many sites}
\label{sec:infinitesites}

\sectionopening{In this section, we use Theorems~\ref{th:simlen}
and~\ref{th:finiteheight} to prove Theorem~\ref{th:infinitesites}
under a uniform volume hypothesis. The constant subspaces
of Corollary~\ref{cor:infconst} will be used in
Section~\ref{sec:orthcopies}.}

We follow \emph{constantterm} in separating two limits.
First matrix entries are measured on the scale $n!$,
with a simultaneous bound at all places distinguished from
bounds at individual places. Then, with the first ultrafilter
fixed, the finite sets of sites and primes increase. The
algebra action is constructed in this second limit, with
representatives attaining the limiting height.

\subsection{The operators and the divisor convention}\label{sec:r14_divisors}
\sectionopening{In this subsection, we define the algebra
$\mathcal A$ by \eqref{eq:infadm} and use the weaker
condition \eqref{eq:infweak} to specify the maps
\eqref{eq:fits} in the kernel and image inequality
\eqref{eq:inftwist}.}

Let $K$ be a number field of degree $d_K$, and
$\mathcal V$ the set of its nonzero prime ideals
together with one symbol $\infty$. Set
\[
 w_{\mathfrak p}(x)=(\Nm\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(x)},
 \qquad
 w_\infty(x)=\left(\max_{\sigma:K\hookrightarrow\C}|\sigma x|\right)^{d_K},
\]
with value zero at zero. The second function is only
a size bound. Individual ordinary absolute values
$|\sigma x|$ will be used in applying the volume
theorem. Write $\mathcal D=\R^{(\mathcal V)}$ for
the real vectors of finite support, ordered
coordinatewise, with
$\partial A=\sum_v A_v$. Thus the standard vectors
are positive, pairwise disjoint and of degree one.
Minimum and maximum are taken coordinatewise.

Fix a nonprincipal ultrafilter $\mathcal U$ on the
positive integers and put $m=m_n=n!$, $[m]=\{1,\ldots,m\}$.
Take the underlying set of sites to be $\R$. A
kernel on a finite subset $I$ is a sequence of
matrices $a_n$ over $K$ on $[m]^I$. Extend to any
larger finite set by the identity in the other
coordinates. Identify two kernels if on the union
of their sites their extensions agree along
$\mathcal U$. The extension adds only zero entries
and repetitions. Its interpretation on all sites
has entry zero if the indices differ anywhere off
$I$ and otherwise uses the entry on $I$. Thus
multiplication amounts to an ordinary finite matrix
product on a common set of sites.

Call $a$ \emph{admissible} if there is $A\in\mathcal D$
such that along $\mathcal U$
\begin{equation}\label{eq:infadm}
       w_v((a_n)_{ij})\le \exp(m A_v)
                      \qquad\text{for every }v,i,j .
\end{equation}
Here one set in the ultrafilter works for all $v$
at once. The admissible classes form a unital
$K$-algebra $\mathcal A$. Indeed after passing to
a common $I$ the maximum at a finite prime is
submultiplicative, and for each embedding we lose
at most a factor $m^{|I|}$ on multiplication and
two on addition when bounding by the maximum.
Thus enlarging the infinite coordinate by a fixed
constant suffices. Scalars in $K$ have nonunit
size at only finitely many finite places when
nonzero.

For $a\in\mathcal A$ and $E\in\mathcal D$ write
$a\ll_{\mathcal U} E$ (a weak bound, with no implied
constant) if for each $v$ and each $c>E_v$, along
$\mathcal U$,
\begin{equation}\label{eq:infweak}
              w_v((a_n)_{ij})\le \exp(mc)\qquad(i,j).
\end{equation}
The set can depend on $v,c$. This holds for $E=A$
in \eqref{eq:infadm}. Every fixed scalar has weak
bound zero, though $2$ fails \eqref{eq:infadm} with
$A=0$. The same matrix estimates, using
$\log(m^{|I|})=o(m)$, show that weak bounds add
under products and combine by maximum under sums.
Zero satisfies every weak bound. For a matrix $f$
over $\mathcal A$ and source and target lists of
divisors $D,E$, write
\begin{equation}\label{eq:fits}
             f:D\to E\quad\text{if}\quad
                 f_{ki}\ll_{\mathcal U} E_k-D_i\quad(k,i).
\end{equation}
For an integer matrix it suffices that $D_i\le E_k$
at each nonzero entry.

\paragraph{Optimal exponents and finite support.}
For $0\ne a\in\mathcal A$ define
\[
 \lambda_v(a)=\lim_{\mathcal U}
   \frac{1}{m}\log\max_{i,j} w_v((a_n)_{ij}),
\]
using zero for the whole expression when $a_n=0$.
This convention concerns only an exceptional set since $a$
is nonzero. Extension by an identity preserves the maxima.
We claim that these limits exist as real numbers, that
$\sum_v|\lambda_v(a)|<\infty$, and that
\begin{equation}\label{eq:optweak56}
 a\ll_{\mathcal U} E\ \Longleftrightarrow\
 \lambda_v(a)\le E_v\ \text{for all }v,\qquad
 \inf_{a\ll_{\mathcal U} E}\partial E=\sum_v\lambda_v(a)\ge0.
\end{equation}
The infimum is over $E\in\mathcal D$.

Indeed, choose $A$ as in \eqref{eq:infadm} and restrict to
the common set there on which $a_n\ne0$. Denote the displayed
logarithmic maxima before passage to the limit by $l_{v,n}$.
For fixed $n$ they vanish outside finitely many places,
since each nonzero entry is a unit away from finitely many
primes. Choosing any one nonzero entry $x$ and using
$\prod_\sigma|\sigma x|\le w_\infty(x)$, the product formula
\cite[Thms.~7.14--7.15, pp.~111--112]{Milne} gives
$\sum_v l_{v,n}\ge0$. Thus
\[
 0\le A_v-l_{v,n},\qquad
 \sum_v(A_v-l_{v,n})\le\partial A .
\]
In particular every coordinate is bounded on this common
set. Taking ultralimits first on finite subsums gives
$\sum_v(A_v-\lambda_v(a))\le\partial A$, proving absolute
summability and the sign assertion. The equivalence follows
from the strict thresholds in \eqref{eq:infweak}. For finite
$S$ containing the support of $A$, the divisor equal to
$\lambda_v(a)$ on $S$ and zero elsewhere is a weak bound,
since $\lambda_v(a)\le A_v$. Its degree tends to the
asserted infimum as $S$ increases. Thus a least weak bound
exists in $\mathcal D$ precisely when $\lambda(a)$ has finite
support. In particular, any weak bound of degree zero for
a nonzero kernel must equal $\lambda(a)$.

For example take $K=\Q$, enumerate the primes as $p_j$
for $j\ge1$, and use the scalar sequence on the empty
set of sites
\[
 a_n=\prod_{j=1}^n p_j^{\lfloor m\,2^{-j}/\log p_j\rfloor}.
\]
It satisfies \eqref{eq:infadm} with $A_\infty=1$ and
all other coordinates zero. At every fixed $p_j$ the
limiting exponent is $-2^{-j}$. The exponent at $\infty$
is one, since it is at most one and its lower limit is
at least each finite partial sum of $\sum_j2^{-j}$.
Thus the infimum degree is zero but no finite divisor
attains it. Below we use actual finite bounds throughout.

\subsection{Passage from finite sets to all sites}
\label{sec:r14_allsites}
\sectionopening{In this subsection, we construct the module
of Theorem~\ref{th:infinitesites}. Lemma~\ref{lem:r14_minimum}
gives the minimum in \eqref{eq:limminht} needed to pass
the degree inequality to the limit.}

\begin{lem}\label{lem:r14_minimum}
Let $\mathcal W$ be a countably incomplete ultrafilter
and $(S_\alpha,\operatorname{dist}_\alpha)$ nonempty pseudometric
spaces of uniformly bounded diameter. On families modulo
limiting distance zero use the limiting distance.
For arbitrary $H_\alpha:S_\alpha\to[0,\infty]$ put
\[
 H(X)=\inf_{[Y_\alpha]=X}\lim_{\mathcal W}H_\alpha(Y_\alpha).
\]
The infimum is attained and $\{H\le b\}$ is closed for
each finite $b$. More precisely, for $j\ge1$ and
$X=[Y_\alpha]$ define
\[
 h_j(X)=\lim_{\mathcal W}\min\left\{j^2,\,
  \inf_{z\in S_\alpha}\big(H_\alpha(z)+
      j\operatorname{dist}_\alpha(z,Y_\alpha)\big)\right\}.
\]
These bounded $j$-Lipschitz functions increase to $H$, and
for $\mathcal F=\{Z:H(Z)<\infty\}$ we have
\begin{equation}\label{eq:htpenalty}
 \lim_{j\to\infty} h_j(X)/j=\operatorname{dist}(X,\mathcal F),
 \qquad \operatorname{dist}(X,\varnothing)=+\infty .
\end{equation}
\end{lem}
\begin{proof}
Use the compact interval topology on $[0,\infty]$,
for instance via $x\mapsto x/(1+x)$ with $\infty$ sent
to one. The triangle inequality gives the stated Lipschitz
bound even before taking limits, since the constant $j^2$
is an additional competitor. This proves independence of
the representative. Monotonicity in $j$ is immediate.
Testing any family representing $Z$ and then taking the
infimum over such families gives
\[
 h_j(X)\le H(Z)+j\operatorname{dist}(Z,X).
\]
In particular $b=\sup_j h_j(X)\le H(X)$.

Suppose $b<\infty$. For $j$ large enough that $j^2>b+1$,
on a set in $\mathcal W$ the truncated infimum is less
than $b+1/j$. Thus truncation is inactive there and we
can choose $Z_\alpha^j$ with
\[
 H_\alpha(Z_\alpha^j)+
 j\operatorname{dist}_\alpha(Z_\alpha^j,Y_\alpha)<b+1/j.
\]
Intersect the good sets up to each $j$ (starting at the
first such index) with a decreasing sequence in $\mathcal W$
having empty intersection. For each $\alpha$ use the choice
at the last index whose resulting set contains $\alpha$,
using $Y_\alpha$ outside the first set. On the $j$-th set
this family has height at most $b+1/j$ and distance at
most $(b+1/j)/j$ from $Y_\alpha$. Hence it represents
$X$ and has limiting height at most $b$. This proves
attainment and equality. If $b=\infty$ every representative
has infinite limiting height. The finite sublevels are closed
as intersections of the corresponding sublevels of $h_j$.

For \eqref{eq:htpenalty} the test at any $Z\in\mathcal F$
bounds the upper limit by $\operatorname{dist}(Z,X)$.
Conversely whenever $h_j(X)<j^2$, take any $\eta>0$
with $h_j(X)+\eta<j^2$. As above choose a family on
a set in $\mathcal W$ with penalized value below
$h_j(X)+\eta$, filling in arbitrarily elsewhere. Its
class lies in $\mathcal F$ and its distance from $X$
is at most $(h_j(X)+\eta)/j$. Letting $\eta$ decrease
to zero gives
\[
 h_j(X)/j\ge\min\{j,\operatorname{dist}(X,\mathcal F)\},
\]
also true when the cap is reached. This proves the limit,
including the empty case.
\end{proof}

\begin{thm}\label{th:infinitesites}
Let $J$ be a nonempty finite set and $T$ a spanning
list as in \S\ref{sec:costvolume}. Suppose that
for the finite coefficient systems constructed
below the volume hypotheses of
Theorem~\ref{th:simlen} hold with the same $D_0>0$
in place of $D$. There is a ranked $\mathcal A$-module
$W$ with the following properties.
\begin{enumerate}
\item Its specified subgroups are $K$-subspaces.
There is a nonnegative height, possibly infinite,
with closed sublevels at all finite bounds. It is
finite on a dense family containing zero and the
whole space, closed under products, sums, intersections,
images and inverse images by matrices over
$\mathcal A$. Height is zero on zero and the whole
space, and additive on products in this family.
For any two members $X,Y$ of this family in the same
power we also have
\[
           H(X+Y)+H(X\cap Y)\le H(X)+H(Y).
\]
\item For each list $D$ of $l$ divisors there is a
continuous value $V_D$ on the specified subspaces
of $W^l$. It is zero on zero and for zero twists,
adds on products with concatenated lists, and satisfies
\[
    V_{D+A\mathbf 1}(X)=V_D(X)+r(X)\partial A,\qquad
    V_{(A,B)}(\{(x,x):x\in W\})=\partial(A\wedge B).
\]
For $X$ of finite height set $\deg_D X=V_D(X)-H(X)$.

For $f:D\to E$ one has
\begin{equation}\label{eq:inftwist}
       \deg_D X\le\deg_D(X\cap\ker f)+\deg_E(fX),
   \qquad
       \deg_{(D,E)}(J_fX)=\deg_D X ,
\end{equation}
where $J_f=\binom I f$. In particular the graph on
the full source has degree zero for twists $(0,E)$
if $f:0\to E$.
\item There is a bounded decreasing left continuous
flag $F$ in $W^J$, with each step of height zero
and invariant under the simultaneous action of
$\mathcal A$. It has mean zero, satisfies
\eqref{eq:flagacts} for $T$ and has
\[
             d_2(F_{\rm row},F_{\rm col})^2\ge 2D_0 .
\]
Here, as in \eqref{eq:swapvariance}, normalize by
the rank of the top in the power under consideration.
\end{enumerate}
Consequently, under the hypotheses of Theorem~\ref{th:costvolume}
(in particular Hypothesis~\ref{hyp:bitprice}), for the $J_1,T$ and $j$ of
Theorem~\ref{th:costvolume} all these conclusions hold
for each $N\ge1$ with $J=J_1^N$, list $T^{(N)}$
and $D_0=25c^3 2^j N/4608$. The module may depend
on $N$.
\end{thm}

\begin{proof}
We start with the finite coefficient systems.
\paragraph{Finite sets of sites and primes.}
For a finite set of sites $P$ and finite set $S$
of finite primes use the ring $A_{P,S}$ of sequences
on $[m]^P$ satisfying \eqref{eq:infadm} for every $n$
with some fixed divisor, and integral outside $S$
at every $n$. The preceding ring estimates hold
also for this ring, taking the supremum of the
bounded sequence $\log(m)/m$. It gives a coefficient
system with scale $m$ and dimension $m^{|P|}$, by
evaluation on the sequences. Use the list of all
embeddings, each with its ordinary absolute value,
and the absolute values $w_{\mathfrak p}$ for
$\mathfrak p\in S$. The ring of $S$-integers supplies
the required subring in the cover condition. Indeed
for $0\ne x\in K$,
\[
       \prod_{\sigma:K\hookrightarrow\C}|\sigma x|\,
             \prod_{\mathfrak p} w_{\mathfrak p}(x)=1
\]
by \cite[Thms.~7.14--7.15, pp.~111--112]{Milne}.
The two members of each complex pair account for
the square in that formula. All omitted factors
are at most one on the given subring. Boundedness
at the retained places follows from \eqref{eq:infadm}.

For $A\in\mathcal D$ put
\[
             A(\sigma)=A_\infty/d_K,\qquad
             A(\mathfrak p)=A_{\mathfrak p}
                                  \quad(\mathfrak p\in S).
\]
These evaluations commute with minima and maxima,
and their sum is $\partial A$ when $S$ contains
the finite support away from $\infty$. A weak bound
$E$ for such a sequence implies membership in
$S_{w_p}(E(p))$ at each place in the cover. For an
embedding apply \eqref{eq:infweak} with threshold
$d_K c$ to obtain the desired bound with $c>E(\sigma)$.

\paragraph{The common ring acting in the limit.}
Index the finite systems by $\alpha=(P,S)$ and use an
ultrafilter $\mathcal W$ containing every upper tail for
inclusion. The sets $|P|\ge j$ belong to $\mathcal W$
and have empty intersection. For each $\alpha$ use
the ranked module from Theorem~\ref{th:simlen} and
only the definable subgroups of
Theorem~\ref{th:finiteheight}. They carry the ranks
and heights there, denoted by $r_\alpha,H_\alpha$.
Use $V^\alpha_D$ for the sum of local values with
the preceding evaluations of the divisors in $D$.

Let $B_{P,S}$ denote the image of $A_{P,S}$ in
$\mathcal A$. These are unital subrings. They increase
with $P,S$ because extension by the identity preserves
the entry bounds and integrality outside $S$ implies
integrality outside every larger set. Moreover
\[
                    \mathcal A=\bigcup_{P,S}B_{P,S}.
\]
Indeed replace any representative in \eqref{eq:infadm}
by zero at the exceptional indices $n$. It then belongs
to $A_{P,S}$ when $P$ contains its sites and $S$ contains
the finite part of the support of the bound. This uses
a single exceptional set for all places.

The action of $A_{P,S}$ on the finite-stage module by
scalar matrices on $J$ descends to $B_{P,S}$. Two lifts
of the same element agree as sequences along $\mathcal U$,
since both have already been extended to $P$. Their actions
therefore agree by Corollary~\ref{cor:finitegraph}.
In particular every finitely generated unital subring of
$\mathcal A$ acts on every stage in some upper tail.
It suffices to include its generators. This assertion
concerns subrings, since the entire field $K$ need not
be available at any one finite stage.

For each stage let the free associative unital ring
$\Z\langle X_a:a\in\mathcal A\rangle$ act by sending
$X_a$ to this operator if $a\in B_{P,S}$ and to zero
otherwise. All its matrix operations preserve definable
subgroups, since for finitely many entries we can use
lifts in $A_{P,S}$. For a fixed $f:D\to E$, include all
its entries and the supports of all its twists on one
tail. On that tail any lifts of the entries satisfy
\eqref{eq:morphshift} for the evaluated twists. For each
retained place and each strictly larger threshold the
weak estimate survives equality along $\mathcal U$ and
extension by the identity. The shift at an embedding is
$((E_k)_\infty-(D_i)_\infty)/d_K$, and at a finite
prime it is $(E_k)_{\mathfrak p}-(D_i)_{\mathfrak p}$.
There is no intersection over all thresholds or over
all primes in this step.

Apply Lemma~\ref{lem:limitmodule} with this free ring
and $\mathcal W$. Each polynomial relation in the kernel
of $X_a\mapsto a$ acts by zero on the tail containing
its finitely many generators. Its image on the full group
is therefore the zero class and hence the zero subgroup
in the realization. This proves factorization through
$\mathcal A$. Equivalently, for any finite matrix $f$
over $\mathcal A$ and class $X=[X_\alpha]$ the resulting
action satisfies
\[
 fX=[f_\alpha X_\alpha],\qquad
 f^{-1}X=[f_\alpha^{-1}X_\alpha]
\]
in the respective arities, where the second formula
denotes inverse image. Any choices of lifts on a tail
give these same classes by the finite-stage descent.
No compatibility maps between the underlying modules at
different stages are required. The resulting $K$-action
is faithful since it is unital and $r(W)=1$.

In fact all realized subgroups are $K$-linear.
For each fixed scalar in $K$, include in $S$ all primes
at which its size exceeds one. The constant scalar
representative then belongs to $A_{P,S}$ for every $P$,
and acts by a central element of the corresponding matrix
ring. Each of the
original marks is invariant under it by
Theorem~\ref{th:simlen}, hence so is each definable
subgroup by its presentation \eqref{eq:presdef}.
The inclusions pass to classes. This applies
separately to every scalar.

\paragraph{Volumes and minimizing representatives.}
For a fixed list $D=(D_i)$ put
$L_D=\sum_v\max_i|(D_i)_v|$, with zero for an empty
list. The Lipschitz estimate of
Theorem~\ref{th:finiteheight} gives uniformly
\[
      |V^\alpha_D(X)-V^\alpha_D(Y)|\le
                 L_D\,\operatorname{dist}_\alpha(X,Y).
\]
In particular the absolute values are bounded by
$L_D$ times the arity. Thus $V_D(X)=
\lim_{\mathcal W}V^\alpha_D(X_\alpha)$ is well
defined on classes and is continuous. The product,
translation and diagonal formulas pass to the
limit since all primes needed for each identity
are present on a tail.

Use extended nonnegative limits to put
\begin{equation}\label{eq:limminht}
 H(X)=\inf_{[X_\alpha]=X}
                \lim_{\mathcal W}H_\alpha(X_\alpha).
\end{equation}
In arity $l$ the diameter is at most $l$ since
$r_\alpha(X+Y)-r_\alpha(X\cap Y)\le l$.
Lemma~\ref{lem:r14_minimum} therefore gives minimizing
representatives and closed finite sublevels. No continuity
of the individual $H_\alpha$ is needed.

\paragraph{Exactness and the class of subspaces.}
If $X$ has finite height use a minimizing family
in the finite inequality \eqref{eq:kerimageht} for
a lift of $f:D\to E$. The sum of the heights of
the kernel in $X_\alpha$ and the image is bounded
above by
\[
 H_\alpha(X_\alpha)+V^\alpha_D(X_\alpha\cap\ker f_\alpha)
 +V^\alpha_E(f_\alpha X_\alpha)-V^\alpha_D(X_\alpha).
\]
The right side is bounded on a set in $\mathcal W$ by
minimality of the chosen family and the uniform volume
bounds. Both heights on the left are nonnegative, so each
has a finite ultralimit. Write $U_\alpha=X_\alpha\cap\ker
f_\alpha$ and $Z_\alpha=f_\alpha X_\alpha$. By the action
construction these represent $U=X\cap\ker f$ and $Z=fX$.
In particular $H(U)$ and $H(Z)$ are finite.

For a family $\mathbf Y=(Y_\alpha)$ representing a class $Y$
of finite height write
\[
 \epsilon(\mathbf Y)=\lim_{\mathcal W}H_\alpha(Y_\alpha)-H(Y)
 \in[0,\infty].
\]
Denote by $g_\alpha$ the difference between the displayed
upper bound and $H_\alpha(U_\alpha)+H_\alpha(Z_\alpha)$.
Passing to the limit gives the exact identity
\begin{equation}\label{eq:degreegap56}
 \deg_D U+\deg_E Z-\deg_D X
   =\lim_{\mathcal W} g_\alpha+
       \epsilon(\mathbf U)+\epsilon(\mathbf Z).
\end{equation}
Indeed the volume terms pass to the limit on every
representative and $\epsilon(\mathbf X)=0$. All three
terms on the right are nonnegative, since $g_\alpha\ge0$
on a tail. This gives the first inequality in
\eqref{eq:inftwist}. Equality holds precisely when
the finite differences tend to zero along $\mathcal W$
and both induced families minimize height. In particular,
in the equality case these conditions hold for every
minimizing family of $X$.

The graph equality follows by using
$J_f:D\to (D,E)$ and first projection in reverse.
Both have zero kernel on the indicated subspace,
and zero has height zero by the finite formulas.
In fact the graph preserves the excess of any representative.
\[
 \epsilon\big((J_{f_\alpha}X_\alpha)_\alpha\big)
      =\epsilon(\mathbf X).
\]
For the finite graphs \eqref{eq:graphvalue} and
\eqref{eq:graphheight} express the height change as the
volume change on a tail. This change has a finite limit,
equal by the graph equality to $H(J_fX)-H(X)$. This also
proves the assertion for infinite excess, since adding a
bounded quantity preserves divergence to $+\infty$.

Product representatives give $H(X\times Y)\le
H(X)+H(Y)$ for finite heights. Conversely use
projection to $X$ with twists zero and then project
its kernel to $Y$, giving the reverse inequality.
Thus for product representatives the two excesses add,
by finite-stage additivity and the sum rule for nonnegative
extended limits. Even for a minimizing family representing
$X\times Y$ which need not consist of products, the two
coordinate projections give minimizing families of the
factors. Indeed the kernel of projection to $X$ is
$0\times Y$, of height $H(Y)$ by product additivity.
Hence the degree inequality for this projection is an
equality at zero twists, and \eqref{eq:degreegap56} applies.
Interchanging the factors proves the other assertion.

Apply the same zero-twist inequality to addition on
$X\times Y$. Its kernel consists of $(x,-x)$ with
$x\in X\cap Y$. Projection to the first coordinate cannot
increase height by the zero-twist inequality. Thus the
height of the intersection is at most that of the kernel,
proving the asserted submodularity.

Every matrix has some bound with source twists
zero by taking maxima of finitely many admissible
bounds. Thus finite heights persist under images
and imposing equations. Products and these two
operations give sums, intersections and inverse
images. The full space has height zero. We now
retain precisely the rank closure of this finite
height family in every arity. This preserves
completeness and all required operations by their
continuity as proved in Lemma~\ref{lem:limitmodule}.
The underlying group and the operators stay unchanged.
It gives the asserted density.

Equivalently, a family $X_\alpha$ survives this restriction
if and only if for every $\epsilon>0$ there exist a finite
$C$ and a family $Z_\alpha$ of definable subgroups with
\[
 \operatorname{dist}_\alpha(X_\alpha,Z_\alpha)\le\epsilon,
 \qquad H_\alpha(Z_\alpha)\le C
\]
on a set in $\mathcal W$. Indeed such a family represents
a finite-height class within $\epsilon$. Conversely take a
finite-height class within $\epsilon/2$ and use a minimizing
representative with $C$ one larger than its limiting height.
Thus by \eqref{eq:htpenalty} the precise condition is
$h_j(X)=o(j)$, whereas finite height requires bounded $h_j(X)$.

\paragraph{Passage of the flag.}
At index $\alpha$ use the flag of Theorem~\ref{th:simlen},
\[
                 F_\alpha(t)=\mathcal T(y_\alpha(t)^s),
                 \qquad s=|J|.
\]
The turn is applied once. Its steps are definable
and have height zero by Corollary~\ref{cor:finitegraph}.
They are invariant under the scalar matrices from
$A_{P,S}$ since the turning matrix commutes with
these. There is a common $B$ with
$F_\alpha(-B)$ full and $F_\alpha(B)$ zero. Indeed
the bound in Theorem~\ref{th:simlen} was obtained
from lengths of finitely many words for the matrix
units, independently of the cover. Put
\[
          G(t)=[F_\alpha(t)],\qquad
          F(t)=\lim_{u\uparrow t}G(u).
\]
This limit exists since $G$ is decreasing and the
distance for nested subspaces is their rank difference.
Completeness here is that of the retained closed family.
For $u<v<t$ we have $G(t)\subseteq F(t)\subseteq F(v)
\subseteq G(u)$ by closedness of inclusions. Taking $u$
up to $t$ proves left continuity. We may enlarge $B$
by one for both endpoint assertions.

In fact one can realize all these left limits by a single
choice of shifts $\eta_\alpha\in(0,1]$ with
$\lim_{\mathcal W}\eta_\alpha=0$, so that
\begin{equation}\label{eq:simflag56}
              F(t)=[F_\alpha(t-\eta_\alpha)]
                       \qquad(t\in\R).
\end{equation}
Let $R(t)=r(G(t))/s$. The set of $t$ with $R(t-)>R(t)$
is countable, since the disjoint open intervals
$(R(t),R(t-))$ each contain a rational. Exhaust it by
increasing finite sets $D_j$. At index $j\ge1$ impose
\[
 \left|r_\alpha(F_\alpha(t-1/j))/s-R(t-1/j)\right|
           <1/j\qquad(t\in D_j).
\]
These finitely many tests hold on a set in $\mathcal W$.
Intersect the sets up to $j$ with $\{|P|\ge j\}$ and use
$\eta_\alpha=1/j$ at the last resulting set containing
$\alpha$, taking one off the first set. Then $\eta_\alpha$
tends to zero and the class on the right of
\eqref{eq:simflag56} has normalized rank $R(t-)$ at each
listed point. For every $t$ this class contains $G(t)$
and lies in $G(u)$ for every $u<t$, hence lies in $F(t)$.
At unlisted points the two extremes have equal rank.
At listed points equality follows from the tests and
separation. This proves \eqref{eq:simflag56} without
intersecting uncountably many sets.

Each shifted step has height zero and is invariant under
the action of every fixed coefficient on a tail. These
properties therefore pass to $F$ by \eqref{eq:limminht}
and the common ring action. Since the same shift is used
at $t$ and $t-\ell_g$, \eqref{eq:flagacts} passes directly.
The shifted flags have mean $\eta_\alpha$ by translation
and unchanged squared displacement, since both jump
locations are translated equally. For each fixed grid,
\eqref{eq:simflag56} passes the marginal ranks divided by
$s$ and the intersection ranks of the row and column flags
divided by $s^2$ to the limit. On $[-B-1,B+1]$ the
one-variable extreme sums for a normalized rank differ by
at most the mesh $q$, and the squared displacement error is
at most $16(B+1)q$ by the grid estimate in the proof of
Theorem~\ref{th:simlen}. Thus $F$ has mean zero and its
squared displacement is the ultralimit of the finite ones,
at least $2D_0$.

For the specialization fix $N$. Words for the matrix units
on each copy of $J_1$, multiplied over the $N$ copies,
give the matrix units on $J_1^N$ with lengths bounded
independently of $P,S$. Apply Theorem~\ref{th:costvolume}
to each finite system with this same list $T^{(N)}$.
The integral in \eqref{eq:interchangepositive} is $s$
times the left side of \eqref{eq:volumegain}, where
$s=|J_1|^N$. Thus one may take $D_0=25c^3 2^jN/4608$
uniformly, with no further division by $s$. This deduction takes
Hypothesis~\ref{hyp:bitprice} as given. Obtaining it from
Theorem~\ref{th:crossbridge} or from
Corollary~\ref{cor:r13_constant} is conditional on the
indicated results of \cite{ATG}.
\end{proof}

\subsection{Local terms and constant subspaces}
\label{sec:r14_constant}
\sectionopening{In this subsection, we state the separate
contributions to $V_D$ in \eqref{eq:infaddlocal} and deduce
Corollary~\ref{cor:infconst}. The latter is used to
pass to subquotients in Lemma~\ref{lem:copyquot}.}

The proof of Theorem~\ref{th:infinitesites} gives
\begin{equation}\label{eq:infaddlocal}
 V_D(X)=\sum_v V_{D^{[v]}}(X),\qquad
 |V_D(X)-V_D(Y)|\le L_D\,\operatorname{dist}(X,Y).
\end{equation}
Here $D^{[v]}$ retains just the coordinate $v$ in
every divisor. Indeed these assertions hold for each $\alpha$ by grouping all embeddings at $\infty$.
Also $V_D$ is increasing in $D$. In particular
the separate terms can be tested with a single
divisor coordinate at a time.

\paragraph{Absolutely summable twists.}
We can allow each $D_i$ to lie in $\ell^1(\mathcal V)$,
with $\partial$ still given by summation. For finite
twists $D,E$ put $A_v=\max_i|(D_i-E_i)_v|$. Comparing
$D$ with $E\pm A\mathbf1$ gives
\begin{equation}\label{eq:twistcont56}
          |V_D(X)-V_E(X)|\le r(X)L_{D-E}.
\end{equation}
In particular the series in \eqref{eq:infaddlocal} converges
absolutely for summable twists, since the absolute value
of its $v$-term is at most $r(X)\max_i|(D_i)_v|$.
This defines the unique continuous extension in the norm
$L_D$. Both estimates pass to the limit, as do monotonicity,
translation, products and the diagonal formula, by truncating
all divisors to the same finite sets.

For summable twists define $f:D\to E$ by the same
placewise thresholds as in \eqref{eq:fits}. Then
\eqref{eq:inftwist} still holds. Indeed choose a finite
set $S_0$ containing the supports of one admissibility
bound \eqref{eq:infadm} for each entry. On every finite
$S\supseteq S_0$ truncate both lists by setting all
coordinates outside $S$ to zero. The conditions at the
retained places are unchanged, and outside $S$ every
entry has weak bound zero by admissibility. Hence each
truncated pair satisfies \eqref{eq:fits}. The spaces in
\eqref{eq:inftwist} are independent of $S$ and have finite
height when $X$ does, so \eqref{eq:twistcont56} proves
the assertion by passage to the limit.

For example, for $0\ne a\in\mathcal A$ put
$\lambda=(\lambda_v(a))_v$ as in \eqref{eq:optweak56}.
Using $a I:0\to\lambda\mathbf1$ on a power of $W$ gives
for every finite-height $X$
\begin{equation}\label{eq:optimalheight56}
 H(X\cap\ker(aI))+H(aX)
       \le H(X)+r(aX)\sum_v\lambda_v(a).
\end{equation}
Indeed the only nonzero twist contribution is
$V_{\lambda\mathbf1}(aX)=r(aX)\partial\lambda$.
If the infimum degree in \eqref{eq:optweak56} is zero,
both resulting heights vanish whenever $H(X)=0$,
even if no finite divisor attains the infimum.
This assertion concerns heights alone. Invariance under
other operators requires a separate argument.

\begin{cor}\label{cor:infconst}
Call a specified subspace constant if it has height
zero and is invariant under all diagonal actions
of $\mathcal A$. These subspaces form a closed
sublattice containing zero and the full space.
They are preserved by products and by images and
inverse images under matrices over $K$. Matrices
in $\operatorname{GL}_l(K)$ preserve height.
\end{cor}
\begin{proof}
At zero twists \eqref{eq:inftwist} gives
\[
       H(X\cap\ker f)+H(fX)\le H(X)
\]
for a matrix over $K$, since every entry
has weak bound zero. Apply this to a matrix and
its inverse for height invariance, using preservation
of finite height in both directions. These operations
also preserve invariance under the diagonal actions
by commutation. Products give sums by addition and
intersections by imposing equality of the two coordinates
and projecting. For an inverse image of $Y$ under $f$,
impose $fx=y$ on the product of the full source with $Y$
and project to $x$. Finally the zero-height condition
is closed, and for each fixed $a$ the condition
$(aI)X\subseteq X$ is the closed equality
$((aI)X)\cap X=(aI)X$ by continuity of image and
intersection. Taking the intersection over all $a$
proves closedness.
\end{proof}

Matrices at disjoint finite sets of
sites commute in this action: on their union the two
matrices at each index have the forms $A\otimes I$ and
$I\otimes B$, with product $A\otimes B$ in both orders.
A finitary permutation
$g$ acts by the kernel with entry
$\mathbf1_{x\circ g=y}$. Its product with the
kernel for $h$ is the kernel for $gh$, and
conjugation carries an entry $a(x,y)$ to
$a(x\circ g,y\circ g)$. Indeed left multiplication
selects the row $x\circ g$, and right multiplication by
the inverse selects the column $y\circ g$. Thus a kernel
on $I$ moves to one on $g(I)$. Such a
permutation and its inverse have weak bound zero.
These permutations act inside each constant step.
Producing a second permutation action which commutes
with all the kernels and moves one flag to another
will require a separate argument.

\section{Orthogonal copies of a one-site flag}
\label{sec:orthcopies}

\sectionopening{In this section, we use the linear growth of
the squared displacement in Theorem~\ref{th:infinitesites} to
obtain the family of flags in Theorem~\ref{th:orthcopies}.
We prove orthogonality at every level, as needed in
Section~\ref{sec:condition}.}

We follow \emph{constantterm}'s argument by projection,
grading and symmetrization. A single rounding parameter
suffices for all flags in a finite family. The change
in squared distance under a variation of the rounded
flag gives the estimate for arbitrary subspaces.

\subsection{Statement and conventions}\label{sec:r14_orth}
\sectionopening{In this subsection, we introduce the restricted
mean $m_a$ and the normalized pairing used in
Theorem~\ref{th:orthcopies}. We distinguish the action
$\theta$ there from the action of permutations in
$\mathcal A$ described in Subsection~\ref{sec:r14_constant}.}

Use a ranked module over $\mathcal A$ with all the
properties of parts one and two of
Theorem~\ref{th:infinitesites} and
\eqref{eq:infaddlocal}. Throughout this section a
subspace means one of the specified subspaces. As
in Corollary~\ref{cor:infconst}, a constant subspace
has height zero and is invariant under the diagonal
action of every kernel in $\mathcal A$. A flag
is decreasing, left continuous in rank distance
and bounded, with the full and zero subspaces at
the two ends. To distinguish the step condition
from a flag with one jump, we say that a flag has
constant steps when every one of its subspaces
is constant.

In a positive-arity power with top space $V$, use the unnormalized
mean on a subspace and the normalized moments
\[
\begin{split}
 m_a(X)&=\int_\R
   \big(r(a(t)\cap X)-\mathbf1_{t<0}r(X)\big)\,dt,\\
 \langle a,b\rangle&=\frac1{r(V)}
     \int_\R\big(m_a(b(t))-\mathbf1_{t<0}m_a(V)\big)\,dt,\\
 \|a\|^2&=\langle a,a\rangle,\qquad
 d(a,b)^2=\|a\|^2+\|b\|^2-2\langle a,b\rangle.
\end{split}
\]
Thus $d=d_2$ in \eqref{eq:flagmetrics}. All unmarked
distances between flags in this section are normalized.
Repeating a flag on several independent blocks
preserves these distances. On an array of two
equal indices write $a^{[1]},a^{[2]}$ for the flags
imposing $a$ in the first and the second index
respectively, with all other indices fixed.

\begin{thm}\label{th:orthcopies}
Let $T$ be spanning on $J_1$ of size $d_0\ge1$.
Suppose that for each $N\ge1$ in some such module
there is a flag $y$ in the power indexed by $J_1^N$,
with constant steps and satisfying the generator bounds
\eqref{eq:flagacts} for $T^{(N)}$, such that
\begin{equation}\label{eq:farall}
             d(y^{[1]},y^{[2]})^2\ge D N
                                      \qquad(D>0).
\end{equation}
Then there is a module of the same kind with a flag
$z_s$ in the $J_1$-power for each $s\in\R$, uniformly
bounded with constant steps and satisfying
\eqref{eq:flagacts} for $T$. Write $V=W^{J_1}$.
They satisfy
\begin{align}
 m_{z_s}(V)&=0,\qquad \|z_s\|^2\ge D/100,
                                                  \label{eq:copynorm}\\
 m_{z_s}(Y^{J_1})&\le0\qquad(Y\subseteq W),
                                                  \label{eq:copysemi}\\
 m_{z_s^{[1]}}(z_{s'}^{[2]}(t))&=0
                      \qquad(s\ne s',\ t\in\R). \label{eq:copyortho}
\end{align}
There is an action $\theta$ of the finitary permutations
of $\R$ by invertible $\mathcal A$-linear maps on $W$
such that
\[
                    \theta(g)z_s(t)=z_{g s}(t)
\]
under diagonal action. The graphs of the $\theta(g)$
are constant subspaces. In particular their images
and inverse images on subspaces are specified.
Under the hypotheses of Theorem~\ref{th:costvolume} one
may take $D=c^3 2^j/576$.
\end{thm}

We call \eqref{eq:copysemi} semistability. It concerns
every specified $Y$, of any height. Likewise
\eqref{eq:copyortho} concerns each step of the
second flag. Vanishing of the integral pairing is
used only together with semistability.

\subsection{Projection by maximizing the restricted mean}\label{sec:r14_projection}
\sectionopening{In this subsection, we construct the nearest flag
whose steps belong to a prescribed closed sublattice.
Lemma~\ref{lem:copyproj} shows that this projection is
nonexpanding and respects inclusions under the stated maps.}

The triangle and quadrilateral inequalities proved
for nonnegative step flags in
\S\ref{sec:costvolume} hold here. For finite flags
translate all weights by a common constant to make
them nonnegative. The distances are unchanged by
the joint rectangle formula in \eqref{eq:flagmetrics}.
Use the same mesh argument as there for bounded
flags. Moreover distance zero implies equality,
since $d_1=0$ gives equality almost everywhere
and the flags are left continuous. We use in
particular
\begin{equation}\label{eq:copyquad}
 d(a,c)^2+d(b,e)^2\le d(a,b)^2+d(b,c)^2+d(c,e)^2+d(e,a)^2 .
\end{equation}

\begin{lem}\label{lem:copyproj}
Let $\mathcal P$ be a closed sublattice of subspaces
of $V$ containing zero and $V$. For each flag $a$
there is a unique closest flag $A$ with steps in
$\mathcal P$. It satisfies
\begin{align}
 m_a(X)&\le m_A(X)\quad(X\in\mathcal P),\qquad
        m_a(A(t))=m_A(A(t)),\label{eq:copymean}\\
 d(a,A)^2+d(A,b)^2&\le d(a,b)^2
                  \quad(b\text{ with steps in }\mathcal P).
                                                  \label{eq:copyproj}
\end{align}
The projection does not increase distances. More precisely,
$A(t)$ is the largest maximizer in $\mathcal P$ of
$G_t(X)=m_a(X)-t r(X)$. For $X\in\mathcal P$ set
$\delta_t(X)=G_t(A(t))-G_t(X)$. Then for every $h>0$
\begin{equation}\label{eq:projstab57}
 \operatorname{dist}(X,A(t))\le
 \frac{\delta_t(X)}h+r(A(t-h))-r(A(t+h)),
\end{equation}
where the subspace distance uses unnormalized ranks.

Suppose that $f$ is a matrix over $\mathcal A$
between two powers, with closed sublattices $\mathcal P,\mathcal Q$,
such that for $X\in\mathcal P$, $Z\in\mathcal Q$
one has
\[
             X\cap f^{-1}Z\in\mathcal P,\qquad
                         fX+Z\in\mathcal Q.
\]
If $f a(t)\subseteq b(t-l)$ for every $t$, then
$f A(t)\subseteq B(t-l)$ for the two projections.
\end{lem}
\begin{proof}
For each $t$ maximize $G_t(X)=m_a(X)-t r(X)$ over
$\mathcal P$. This function is bounded and continuous
by the rank estimates for intersections on the bounded
interval of the flag. It is supermodular, since
\[
    (X\cap a(u))+(Y\cap a(u))\subseteq(X+Y)\cap a(u)
\]
and ranks are modular. Hence the deficit from the
supremum at a finite sum is at most the sum of
the deficits. Any monotone sequence of subspaces
in $\mathcal P$ has a limit there, since on nested
pairs distance is rank difference. It is the
corresponding supremum or infimum by closedness
of inclusion. Choose $X_j$ with deficit at most $2^{-j}$.
For each $k$ the sums $X_k+\cdots+X_n$ increase to
a subspace $Y_k$ with deficit at most $2^{1-k}$ by
continuity. Since $Y_{k+1}\subseteq Y_k$, their limit
exists in $\mathcal P$ and has deficit zero. This uses
only completeness and the rank bound, without compactness.
Sums of
maximizers are again maximizers, so by summing a
sequence of maximizers whose ranks tend to the
supremum among maximizers we get one of greatest
rank. It contains all maximizers by applying the
same assertion to its sum with any other. Denote
it by $A(t)$.

For $s<t$ compare $A(s),A(t)$ with their sum at
$s$ and their intersection at $t$. The increase
in the sum of the two objective functions is at least
\[
                (t-s)\big(r(A(t))-r(A(s)\cap A(t))\big).
\]
Hence $A(t)\subseteq A(s)$. The limit from below
is a maximizer at $t$ by continuity and therefore
equals $A(t)$. If all weights of $a$ lie in $[-B,B]$,
then $|m_a(X)|\le Br(X)$ and
$|m_a(V)-m_a(X)|\le B(r(V)-r(X))$, by integrating
the two differences of ranks. This gives the
endpoint values for $|t|>B$.

For the stability estimate write $U=A(t-h)$, $L=A(t+h)$.
Comparing $U$ with $U+X$ at $t-h$ gives
\[
 G_t(U)-G_t(U+X)\ge h\big(r(X)-r(X\cap U)\big).
\]
By supermodularity the left side is at most
$G_t(X\cap U)-G_t(X)$. Next compare $L$ with
$L\cap X$ at $t+h$. Since $L\subseteq U$, we get
\[
\begin{split}
 h\big(r(L)-r(L\cap X)\big)
 &\le G_t(L)-G_t(L\cap X)\\
 &\le G_t(L+(X\cap U))-G_t(X\cap U).
\end{split}
\]
Adding bounds the sum of the two rank losses by
$\delta_t(X)/h$. Replacing $U$ and $L$ in these losses
by $A(t)$ increases their sum by at most
$r(U)-r(A(t))+r(A(t))-r(L)$, since intersection
cannot increase a nested rank difference. The resulting
sum is $\operatorname{dist}(X,A(t))$, proving
\eqref{eq:projstab57}. Thus at any continuity point of
$r(A(t))$ every maximizing sequence converges to $A(t)$,
by first fixing $h$ and then sending it to zero.

For $X\in\mathcal P$ put $X_s=X\cap A(s)$. For
$s<t$ compare $A(t)$ with $A(t)+X_s$ and use
supermodularity. This gives
\[
            m_a(X_s)-m_a(X_t)
                \le t\big(r(X_s)-r(X_t)\big).
\]
Sum on a partition starting below all weights and
ending above all weights. The right side tends
to $m_A(X)$ by summation by parts, proving the
first inequality in \eqref{eq:copymean}. For
$X=A(v)$ include $v$ in the partition. Below $v$
all differences vanish, and for $v\le s<t$ the
reverse inequality with coefficient $s$ holds
by maximality of $A(s)$ against $A(t)$. The two
sums differ by at most the mesh times $r(X)$,
which proves equality. This also covers $V$.

Consequently $\langle a,b\rangle\le\langle A,b\rangle$
for every $\mathcal P$-flag and
$\langle a,A\rangle=\|A\|^2$. Expansion proves
\eqref{eq:copyproj} and uniqueness. For later use, expanding
the same distances for arbitrary bounded flags $b,c$ gives
\begin{equation}\label{eq:projdef57}
 \frac{r(V)}2\big(d(a,b)^2-d(a,c)^2\big)
 =\int_{\R}\big(G_t(c(t))-G_t(b(t))\big)\,dt .
\end{equation}
Indeed the cross terms give the difference of restricted
means, and the two second moments give the difference of
ranks weighted by $t$. The reference terms cancel on a
common bounded interval containing all jumps. In particular
for $c=A$ and a $\mathcal P$-flag $b$, the integrand is
$\delta_t(b(t))$.

For another projection $b\mapsto B$ onto the same family,
add \eqref{eq:copyproj} with competitor $B$ to
its counterpart for $b$ with competitor $A$. Apply
\eqref{eq:copyquad} to the cycle $a,b,B,A$ to get
$d(A,B)^2\le d(a,b)^2$.

For the map assertion set $X'=X\cap f^{-1}Z$ and
$Z'=fX+Z$. The sum of the two ranks is unchanged
by exactness for $(x,z)\mapsto fx+z$ on $X\times Z$.
Its kernel projects injectively onto $X'$ and its
image is $Z'$. Apply the same operation to $X\cap a(u)$ and
$Z\cap b(u-l)$. The resulting subspaces are contained
in $X'\cap a(u)$ and $Z'\cap b(u-l)$ by the assumed
inclusion. Integrate the rank inequality, using
\[
   G_t(X)=\int_\R
        \big(r(X\cap a(u))-\mathbf1_{u<t}r(X)\big)\,du
\]
and the analogous expression with argument $u-l$
and cutoff $t-l$ for $b$. The two cutoff terms
cancel in the comparison. Thus the sum of the
objectives at $t,t-l$ can only increase. At the
two largest maximizers $X=A(t),Z=B(t-l)$ both
transformed terms must still maximize. This gives
$Z'=Z$ and proves the assertion.
\end{proof}

\subsection{Projections at a tensor coordinate}\label{sec:r14_defects}
\sectionopening{In this subsection, we measure by $\delta_i$ the
squared distance to flags repeated in coordinate $i$.
We prove \eqref{eq:exposeexact} and \eqref{eq:exposedist},
then use the commuting involutions to obtain
\eqref{eq:sumdefects}.}

Fix $N$ and put $R_0=d_0^N$, the rank of the
power indexed by $J_1^N$. For a tensor coordinate
$i$ call a subspace repeated at $i$ if it is a
product of $d_0$ copies of the same subspace, one
for every value of coordinate $i$. Equivalently it
is stable under all matrix units at $i$. Indeed
a matrix unit extracts one slice and inserts it
at any index, and we can then sum over the indices.
These subspaces form a closed sublattice containing
the endpoints. Write $P_i$ for projection of flags
to this sublattice and put
\[
                     \delta_i(a)=d(a,P_i a)^2.
\]
Fix $l\ge1$ bounding the lengths of chosen words for
the matrix units on $J_1$. Call a flag admissible
in this subsection if its steps are constant and
it obeys the inequalities of $T^{(N)}$.

Projection $P_i$ preserves the inequalities at
other coordinates by Lemma~\ref{lem:copyproj},
since the matrices there commute with the matrix
units at $i$. At $i$ itself all the inequalities
hold because the steps are repeated and the lengths
are nonnegative. Repetition at another coordinate
is also preserved by applying the same argument
with length zero. For constancy let $A=P_i a$
and project $A$ again, now onto the sublattice
of constant subspaces, obtaining $B$. By
Corollary~\ref{cor:infconst} the map assertion of
Lemma~\ref{lem:copyproj} applies to the matrix
units, so $B$ is repeated at $i$. If $a$ has
constant steps, use \eqref{eq:copyproj} first for
$a,A,B$, then for $A,B,a$. Indeed
\[
 d(a,A)^2+d(A,B)^2\le d(a,B)^2,\qquad
 d(A,B)^2+d(B,a)^2\le d(A,a)^2 .
\]
Adding forces $d(A,B)=0$.
Hence $P_i$ preserves admissibility.

For admissible $a$ set $H(t)=\sum_{u,v} E_{uv}^{(i)}a(t)$
using the matrix units at $i$. This is a repeated
flag by the matrix unit rule and continuity of the
subspace operations. It satisfies
$a(t)\subseteq H(t)\subseteq a(t-l)$. Projecting
these inclusions by the map assertion for the
identity gives
\[
             P_i a(t)\subseteq H(t)\subseteq P_i a(t-l),
\]
where $P_i a(t)$ denotes $(P_i a)(t)$. Thus $a$
and $P_i a$ lie within a shift $l$ of each other
in both directions. These comparisons are preserved
by every further projection. In particular
\begin{equation}\label{eq:copydefect}
          \delta_i(a)\le l^2,\qquad
          \delta_i(P_j a)\le\delta_i(a).
\end{equation}
For the first inequality, the two shifts imply
that the absolute difference of weights on every
positive mass rectangle is at most $l$ up to twice
the mesh. Indeed if one weight exceeds the other
by more, the earlier subspace at the higher cutoff
is contained in the other at the next cutoff,
so the rectangle difference vanishes. Let the mesh
tend to zero. For the second inequality compare
$P_j a$ with $P_jP_i a$, repeated at $i$, and
use nonexpansiveness.

\paragraph{Interchanging a single coordinate with an external one.}
For $a$ on $J_1^N$ write $\rho a$ for the repetition
on $J_1\times J_1^N$ with $d_0$ copies and write
$E_i a$ for this flag after interchanging the external
index with coordinate $i$. It is repeated at $i$.
If $a$ is repeated at $i$, then $E_i a=\rho a$
since the two coordinates then simply index identical
copies. Define
\[
              \partial_0(b)=\inf_M d(b,\rho M)^2
\]
on this larger power, with all flags $M$ allowed. Then
\begin{equation}\label{eq:exposeexact}
         \partial_0(E_i a)=\delta_i(a).
\end{equation}
Indeed projection onto external repetitions preserves
repetition at $i$. A flag repeated at both coordinates
is $\rho M$ with $M$ repeated at $i$, hence $E_i M$.
Conversely any such $E_i M$ qualifies. Since $E_i$
preserves normalized distances, minimization proves
the identity. In fact uniqueness shows that the closest
external repetition to $E_i a$ is precisely $\rho P_i a$.
Thus for every flag $b$ on the original power,
\begin{equation}\label{eq:exposeprojection57}
 \delta_i(a)+d(P_i a,b)^2\le d(E_i a,\rho b)^2
\end{equation}
by \eqref{eq:copyproj}. No admissibility condition is
needed for this estimate. An inequality for a generator acting at
$i$ on $a$ becomes the same inequality in the
external coordinate on $E_i a$.

For two distinct coordinates $i,j$, let $a$ be repeated
at $j$ and $b$ repeated at $i$. On
$J_1^2\times J_1^N$ impose $E_i a$ using the first
external index, repeated for each value of the second,
and $E_j b$ using the second in like manner. Write
these as $(E_i a)^{[1]},(E_j b)^{[2]}$, keeping the
$N$ other indices as a single block. Then
\begin{equation}\label{eq:exposedist}
           d((E_i a)^{[1]},(E_j b)^{[2]})=d(a,b).
\end{equation}
In fact start with $d_0^2$ copies of both flags and
perform both interchanges on both arrays. For each flag
the interchange involving its repeated coordinate has no
effect, and the two interchanges commute.

\paragraph{A lower bound for the sum of the defects.}
In the double power indexed by $J_1^N\times J_1^N$,
let $\sigma_i$ exchange the two copies of coordinate
$i$ and let $\sigma$ be their product. For any flag
$u$ in the double power,
\[
                d(u,\sigma u)^2\le\sum_i d(u,\sigma_i u)^2 .
\]
Indeed for commuting involutions $g,h$ apply
\eqref{eq:copyquad} to $u,gu,ghu,hu$. Its diagonals
have equal lengths and opposite sides agree. Induct
over the factors. Here the two diagonals both
have length $d(u,ghu)$, since $g^{-1}h=gh$, and the
two side lengths are $d(u,gu)$ and $d(u,hu)$. Each
partial product is again an involution commuting with
the next factor.

For $u=a^{[1]}$ one has the two-sided comparison
\begin{equation}\label{eq:singleswap57}
 2\delta_i(a)\le d(u,\sigma_i u)^2\le4\delta_i(a).
\end{equation}
Indeed keep the $i$-th index of the second array as
the external coordinate. Fixing its other $N-1$ indices
leaves the pair $\rho a,E_i a$. Thus both flags are
products of $d_0^{N-1}$ identical blocks up to a common
permutation, and normalized distance is unchanged.
Taking $b=a$ in \eqref{eq:exposeprojection57} gives the
lower bound. For the upper bound, $\rho P_i a$ is at
distance $\sqrt{\delta_i(a)}$ from both flags, since the
interchange fixes it. Apply the triangle inequality.

Consequently
\[
 \sqrt{DN}\le d(y^{[1]},\sigma y^{[1]})
 \le 2d(y,a)+2\Big(\sum_i\delta_i(a)\Big)^{1/2}.
\]
In particular, writing $x_+=\max(x,0)$, we have
\[
 \sum_i\delta_i(a)\ge
       \big(\tfrac12\sqrt{DN}-d(y,a)\big)_+^2 .
\]
Squaring the preceding upper bound more crudely gives
\begin{equation}\label{eq:sumdefects}
       DN\le 8d(y,a)^2+8\sum_{i=1}^N\delta_i(a).
\end{equation}
Here $y$ is from \eqref{eq:farall}. We used the triangle
inequality through $u,\sigma u$, followed by
$(x+z)^2\le2x^2+2z^2$.

\subsection{Selection of a finite set of coordinates}\label{sec:r14_selection}
\sectionopening{In this subsection, we choose coordinates whose
defects remain large after projection in the other
coordinates. Lemma~\ref{lem:copystar} gives the common
flag $M$ and the pairwise bounds used in \eqref{eq:copygraded}.}

\begin{lem}\label{lem:copystar}
Given $n\ge1$ and $0<\eta^2<D/100$ with $\eta>0$,
one can choose $N$, a flag $M$ on $J_1^N$, and $n$
flags $a_s$ on $J_1\times J_1^N$, all with constant
steps. Each $a_s$ satisfies the $T$ inequalities
in the external index and is within a shift $l$
of $\rho M$ in both directions. Put
$D_s=\partial_0(a_s)$. Then
\begin{align}
 D_s&\ge D/100,\qquad
 \sum_s\big(d(a_s,\rho M)^2-D_s\big)\le\eta^2/2,\label{eq:copystar}\\
 d(a_s^{[1]},a_t^{[2]})^2
             &\le D_s+D_t+\eta^2/2\qquad(s\ne t).
                                          \label{eq:copystarpair}
\end{align}
\end{lem}
\begin{proof}
Set $\lambda=D/32$ and
$\epsilon=\lambda\eta^2/(2n^2 l^2)$. We will test only
$n^2$ losses, counting repetitions. This permits the choice
\[
 J_0=n\lceil l^2/\epsilon\rceil,\qquad
 N=1+\left\lfloor 16(J_0l)^2/D\right\rfloor .
\]
In particular $N=O_{D,l,\eta}(n^6)$.
Start with $y$ and apply blocks of at most $n$
successive projections whenever such a block
decreases the sum of all defects by at least
$\epsilon N$. By \eqref{eq:copydefect} at most
$J_0$ individual projections are used, since the initial
sum is at most $Nl^2$ and the final sum is nonnegative.
By construction $(J_0l)^2<DN/16$. At the resulting flag $z$
the sum of the defects is at least $DN/16$ by
\eqref{eq:sumdefects} and $d(y,z)\le J_0l$.
The set $I$ of coordinates with $\delta_i(z)\ge\lambda$
therefore has at least $\lambda N/l^2$ members, since
$2\lambda N\le\sum_i\delta_i(z)\le\lambda N+l^2|I|$.

Choose $i_1,\ldots,i_n$ independently and uniformly
in $I$. Apply $P_{i_1},\ldots,P_{i_n}$ to $z$ in that
order to obtain $M$. Write $z_s$ for the result omitting
position $s$, and $z_{st}$ for the result omitting both
$s,t$, always preserving the order of the remaining
positions. Put $q_s=\delta_{i_s}(z)$. Consider the losses
\[
\begin{aligned}
 u_s&=q_s-\delta_{i_s}(z_s) &&(1\le s\le n),\\
 v_{st}&=q_s-\delta_{i_s}(z_{st}),\qquad
 w_{st}=q_t-\delta_{i_t}(P_{i_s}z_{st}) &&(s<t).
\end{aligned}
\]
The last test appends a projection after the omissions.
It does not require commuting it past any other projection.

Each loss is nonnegative by \eqref{eq:copydefect}.
For a loss testing position $r$ condition on all choices
except $i_r$. Its second flag $z'$ is then fixed, obtained
by at most $n$ projections without using position $r$.
This remains true if two sampled indices happen to agree.
The conditional expectation of the loss is
\[
 \frac1{|I|}\sum_{i\in I}\big(\delta_i(z)-\delta_i(z')\big)
       \le\frac{\epsilon N}{|I|}\le\frac{\epsilon l^2}{\lambda},
\]
by the stopping rule and nonnegativity outside $I$.
As $n+2\binom n2=n^2$, the expected total loss is at
most $\eta^2/2$. Fix a choice with
\[
               \sum_s u_s+\sum_{s<t}(v_{st}+w_{st})
                    \le\eta^2/2 .
\]
The coordinates must be distinct. If $i_t=i_s$ for
$t\ne s$, then $z_s$ is repeated at $i_s$ because
the projection at position $t$ imposes repetition and
later projections preserve it. This gives
$u_s=q_s\ge\lambda>\eta^2/2$, a contradiction.

Put $a_s=E_{i_s} z_s$.
Omitting $s$ from any of these lists containing it
changes the result by squared distance at most $q_s$,
by \eqref{eq:copydefect} at the insertion point and
nonexpansiveness afterwards. The analogous statement
for the shift $l$ follows by order preservation.
Since $M$ is repeated at every selected coordinate,
$E_{i_s}M=\rho M$. Hence
\[
    d(a_s,\rho M)^2\le q_s,\qquad
    D_s=\delta_{i_s}(z_s)\ge q_s-\eta^2
                    \ge \lambda-\eta^2\ge D/100 .
\]
In particular $0\le d(a_s,\rho M)^2-D_s\le u_s$.
Summing gives \eqref{eq:copystar}.

For $s<t$, project $z_{st}$ first at $i_s$.
Since $M$ is repeated at both marked coordinates,
\eqref{eq:copyproj} and the choice of indices give
\[
\begin{split}
 d(z_{st},M)^2
   &\ge \delta_{i_s}(z_{st})
                         +\delta_{i_t}(P_{i_s}z_{st})\\
   &=q_s+q_t-v_{st}-w_{st}.
\end{split}
\]
In the quadrilateral $z_{st},z_s,M,z_t$ the squared
side lengths are bounded in order by $q_t,q_s,q_t,q_s$
by the omission estimate. Thus \eqref{eq:copyquad} gives
\[
 d(z_s,z_t)^2\le q_s+q_t+v_{st}+w_{st}
 =D_s+D_t+u_s+u_t+v_{st}+w_{st}
 \le D_s+D_t+\eta^2/2 .
\]
Since $z_s$ is repeated at $i_t$ and $z_t$ at $i_s$,
\eqref{eq:exposedist} gives \eqref{eq:copystarpair}.
Interchanging the two external indices gives the same
bound for the reverse order.
\end{proof}

\subsection{Passage to a constant subquotient}\label{sec:r14_quotient}
\sectionopening{In this subsection, we prove that the height
and twisted volumes descend to $U/L$ for constant
$L\subset U$ of distinct ranks. We use
Lemma~\ref{lem:copyquot} both for the graded space
and for symmetrization.}

The divisors remain unchanged throughout the construction.

\begin{lem}\label{lem:copyquot}
Let $L\subset U$ be constant subspaces of some
power $W^q$, with $b=r(U)-r(L)>0$. The module
$W'=U/L$ carries a structure of the same kind as
in the opening of this section. In arity $e$ take
the subspaces with specified inverse image $X$
between $L^e$ and $U^e$. For $X'=X/L^e$ put
\begin{align*}
 r'(X')&=(r(X)-e\,r(L))/b,\qquad H'(X')=H(X)/b,\\
 V'_D(X')&=\big(V_{\widehat D}(X)
                      -V_{\widehat D}(L^e)\big)/b ,
\end{align*}
where $\widehat D$ repeats each twist $q$ times.
Write $P(Y)=((Y\cap U^e)+L^e)/L^e$ and let
$\delta,\delta'$ denote the respective rank distances. Then
\[
 b\,\delta'(P(Y),P(Z))\le\delta(Y,Z),\qquad
 b\,H'(P(Y))\le H(Y).
\]
Induction sends constant subspaces to constant subspaces,
and a subspace in the quotient is constant exactly when
its lift is constant. Successive constant subquotients
give the same structure as the direct subquotient by
the lifted pair.
\end{lem}
\begin{proof}
All kernel actions descend since $L,U$ are invariant.
Sums, intersections and products commute with lifting.
For an $f$ with entries in $\mathcal A$ write
$\widehat f$ for its action repeated on the $q$
internal coordinates. Images lift by adjoining the
bottom subspace to the image under $\widehat f$,
and inverse images by intersecting with the top.
In particular the indicated family is closed under
all the required operations.

For a map from arity $e$ to arity $k$ put
\[
         X_0=X\cap\widehat f^{-1}L^k,\qquad
         X_1=\widehat f X+L^k.
\]
The map
\[
          X\times L^k\longrightarrow X_1,\qquad
                   (x,z)\longmapsto\widehat f x+z
\]
is surjective with kernel the graph of $-\widehat f$
on $X_0$. Projecting this graph onto $X_0$ preserves
rank by exactness. Thus
\[
 r(X)+k\,r(L)=r(X_0)+r(X_1).
\]
Subtracting $(e+k)r(L)$ and dividing by $b$ gives
rank exactness on $W'$. Lifting multiplies rank
distances by $b$, since the two bottom terms cancel
in the rank of the sum minus the rank of the intersection.
The interval of lifts is closed, giving completeness
and closedness of the finite height sublevels.
For a fixed $C$, both intersection with $C$ and addition
of $C$ decrease rank distance weakly. Indeed, for a nested
pair the two resulting rank increments are nonnegative
and sum to the original increment by modularity. For
an arbitrary pair pass through its intersection and
use the triangle inequality. Applying this twice to the
lift of $P$ proves the first bound. For $H(Y)<\infty$,
submodularity and the zero heights of $U^e,L^e$ give
\[
 H((Y\cap U^e)+L^e)\le H(Y\cap U^e)\le H(Y).
\]
Thus finite height approximations to the lift of $X'$
induce finite height approximations to $X'$. Submodularity
itself descends by lifting both arguments and dividing
by $b$. Product additivity follows since the bottom
ranks add and heights add on products. Each diagonal
kernel preserves both ends of the interval, so invariance
of a quotient subspace is equivalent to invariance of
its full lift inside $U^e$. This and the height bound
give both assertions on constants.

If $f:D\to E$, the surjection above fits twists
$(\widehat D,\widehat E)$ and $\widehat E$.
By \eqref{eq:inftwist} its kernel has degree
$\deg_{\widehat D} X_0$. Hence for finite height
we have
\[
       \deg_{\widehat D}X+\deg_{\widehat E} L^k
           \le \deg_{\widehat D}X_0+\deg_{\widehat E}X_1 .
\]
Subtract $\deg_{\widehat D}L^e+\deg_{\widehat E}L^k$
and divide by $b$ to obtain the quotient inequality.
The graph equality follows by applying it to the
graph map and projection.

All volume identities except the diagonal one follow
directly by subtraction, including translation by a
common twist. The Lipschitz bound of
\eqref{eq:infaddlocal} is unchanged since $L_{\widehat D}=L_D$.
For monotonicity when $D\le E$, apply the
quotient inequality to the identity on subspaces
of finite height, then use density. The lifted
diagonal is
\[
             Z=\{(x,y)\in U^2:y-x\in L\}.
\]
By \eqref{eq:infaddlocal} it suffices to take twists $A,B$
supported at one place at a time. Suppose
$A\le B$. The map $(x,y)\mapsto(x,y-x)$ carries
$Z$ onto $U\times L$. It and its inverse fit the
same pair of repeated twists, so their degrees
agree by exactness. Both subspaces have height
zero. Thus the lifted volume is
$r(U)\partial A+r(L)\partial B$ by the product
and translation rules. Subtracting the volume of
$L^2$ and dividing by $b$ gives $\partial A$.
Interchange the factors for $B\le A$. Summing over
the separate places proves the diagonal identity.

Finally, let $L^e\subseteq L_1\subseteq U_1\subseteq U^e$
lift a second constant pair of rank difference $b'>0$
in the quotient. Then $bb'=r(U_1)-r(L_1)$. The map
$x+L^e\mapsto x+L_1$ on $U_1/L^e$ identifies the second
quotient with $U_1/L_1$ and intertwines the kernel actions.
In arity $m$ the lifts in either description form exactly
the interval from $L_1^m$ to $U_1^m$. For a lift $Z$ there,
write $D^{(j)}$ for the list repeating each twist $j$ times.
The twice normalized volume is
\[
 \frac{(V_{D^{(eq)}}(Z)-V_{D^{(eq)}}(L^{em}))
       -(V_{D^{(eq)}}(L_1^m)-V_{D^{(eq)}}(L^{em}))}{bb'}
 =\frac{V_{D^{(eq)}}(Z)-V_{D^{(eq)}}(L_1^m)}{r(U_1)-r(L_1)}.
\]
The same cancellation gives $(r(Z)-m\,r(L_1))/(bb')$
for rank, and height is simply $H(Z)/(bb')$.
\end{proof}

\subsection{Rounding and grading at the common center}\label{sec:r14_grading}
\sectionopening{In this subsection, we round $M$ on a translated
grid and bound the increase in squared distance by
\eqref{eq:copyround} on average. Lemma~\ref{lem:r14_grade}
then gives the two estimates in \eqref{eq:copygraded}.}

To obtain $n$ flags, apply Lemma~\ref{lem:copystar}
with $2n$ positions and $0<\eta\le1$, $\eta^2<D/100$.
We select the $n$ positions to keep only after rounding.
This makes the error bound independent of $n$ while
retaining $N=O_{D,l,\eta}(n^6)$.
For $0\le u<1$ round weights $x$ of $M$ to
$\eta\lfloor x/\eta+u\rfloor$, meaning explicitly
\[
        M_u(t)=M((j-u)\eta)\qquad
                         ((j-1)\eta<t\le j\eta,\ j\in\Z).
\]
The steps are constant subspaces, and the flags $M,M_u$
are within shift $\eta$ of each other.

We have for all $s$
\begin{equation}\label{eq:copyround}
    \int_0^1 d(a_s,\rho M_u)^2\,du
                       \le d(a_s,\rho M)^2+\eta^2/4 .
\end{equation}
For a single weight the two possible rounded values
have mean $x$ and variance at most $\eta^2/4$.
For arbitrary flags we argue directly.
For the pairing with $a_s$, integrate in $u$ the sum
\[
 \frac{\eta}{d_0 R_0}\sum_{j\in\Z}
 \big(m_{a_s}(\rho M((j-u)\eta))-\mathbf1_{j\le0}m_{a_s}(V)\big),
\]
where $V$ is the full power on the $d_0R_0$ indices.
Only finitely many terms are needed, uniformly in
$u$. Integration on each cell gives precisely
$\langle a_s,\rho M\rangle$. For the squared norm
use the second moment integral with weight $2t$.
After averaging, the weight on
$((j-1)\eta,j\eta]$ is changed from $2t$ to
$(2j-1)\eta$. This is the derivative of the linear
interpolant of $t^2$ on the grid. The interpolant
exceeds $t^2$ by $(t-(j-1)\eta)(j\eta-t)$, between
zero and $\eta^2/4$. Integrating the derivative
difference against the normalized rank tail
minus $\mathbf1_{t<0}$ therefore gives at most
$\eta^2/4$. Indeed for a step tail this follows by
telescoping the successive rank drops, the correction
at zero vanishing. General tails follow by monotone
mesh bounds on each of finitely many cells. This
proves \eqref{eq:copyround}.

Write $e_s(u)=d(a_s,\rho M_u)^2-D_s$. Each is nonnegative
because $\rho M_u$ is a competitor in the infimum.
By \eqref{eq:copystar} and \eqref{eq:copyround},
\[
 \int_0^1\sum_{s=1}^{2n}e_s(u)\,du
 \le \eta^2/2+2n\eta^2/4=(n+1)\eta^2/2.
\]
Choose one $u$ for which the sum is at most this bound
and put $M'=M_u$. At least $n$ positions satisfy
\begin{equation}\label{eq:copyexcess}
    0\le e_s=e_s(u)=d(a_s,\rho M')^2-D_s\le \eta^2/2 .
\end{equation}
Indeed $n+1$ strict violations would already exceed the
bound. Retain any $n$ such positions and relabel them.
The original center $M$ and the selected flags are unchanged,
so every pair estimate in \eqref{eq:copystarpair} still holds.

\paragraph{The graded space.}
Let $c$ range over consecutive multiples of $\eta$
from one at which $M'$ is full to one at which it
is zero. Write
\[
       U_c=M'(c),\qquad L_c=M'(c+\eta),\qquad
       W'=\Big(\prod_c U_c\Big)\Big/\Big(\prod_c L_c\Big).
\]
By telescoping, the rank before division in
Lemma~\ref{lem:copyquot} is $b=R_0$. The lemma
applies since the factors are constant.
For any flag $a$ on a power of $W^{R_0}$ with $p$
blocks put
\[
  \mathcal G(a)(t)=\prod_c
       \operatorname{image}\big(a(t+c)\cap U_c^p
                                    \longrightarrow (U_c/L_c)^p\big)
                               \ \subseteq (W')^p .
\]
This is a flag by the rank continuity of the
operations on lifts. It has constant steps when
$a$ does. The construction commutes with repetitions
and block permutations. It preserves generator
inequalities and inclusions up to a common shift,
since the matrices on the block indices commute
with reduction in each grade. In particular the
repetition of $M'$ grades to the flag with all
weights zero. Indeed if $t\le0$ all the images are
full and if $t>0$ all vanish. It follows that
$z_s=\mathcal G(a_s)$ satisfies the generator inequalities and has
all weights between $-l-\eta$ and $l+\eta$.

\begin{lem}\label{lem:r14_grade}
For flags $a,b$ on the same $p$ blocks, write $\rho_p M'$
for the repetition of $M'$ on those blocks. Then
\[
 \|\mathcal G(a)\|^2=d(a,\rho_p M')^2,\qquad
 d(\mathcal G(a),\mathcal G(b))\le d(a,b).
\]
The normalized mean of $\mathcal G(a)$ is the normalized
mean of $a$ minus that of $\rho_p M'$.
\end{lem}
\begin{proof}
Before dividing by $R_0$, the rank at level $t$
of the $c$-th image in the product equals
\[
       r(a(t+c)\cap U_c^p)-r(a(t+c)\cap L_c^p).
\]
These are exactly the upper tails of the weights
$x-c$ in the joint rectangle calculation for $a$
and the repetition of $M'$ on the $p$ blocks, with
the second weight equal to $c$. More explicitly, for
a step flag $a$ take the first differences in its
jumps to obtain the joint masses. For general $a$
the same moment identities follow from one-variable
mesh bounds for the two decreasing tails at each
of the finitely many $c$. Consequently the normalized
mean of $\mathcal G(a)$ is the difference of the
normalized means, and the normalized second moment is
$d(a,\rho_p M')^2$.

Also $d(\mathcal G(a),\mathcal G(b))\le d(a,b)$ for
two flags on the same power. First leave out the
translations by $c$ at each grade. Ranks of the
marginals then telescope to their original values
after normalization by the top rank. For an
intersection the induced image in each grade is
contained in the intersection of the two images,
so normalized intersection ranks can only increase.
Thus the pairing can only increase, proving contraction
before translating. Translating weights of both flags
by $-c$ on the $c$-th block does not change their
squared distance. This follows from the rectangle
formula on each nonzero block with unnormalized
rank, since the differences of weights are unchanged
and the block contributions add.
\end{proof}

In particular, by \eqref{eq:copystarpair},
\begin{equation}\label{eq:copygraded}
   \|z_s\|^2=D_s+e_s\ge D/100,\qquad
   \langle z_s^{[1]},z_t^{[2]}\rangle
                   \ge -\eta^2/4\quad(s\ne t).
\end{equation}
Indeed grading commutes with both repetitions, so
contraction with $p=d_0^2$ gives
\[
 D_s+e_s+D_t+e_t-2\langle z_s^{[1]},z_t^{[2]}\rangle
 \le d(a_s^{[1]},a_t^{[2]})^2\le D_s+D_t+\eta^2/2.
\]
The nonnegative excesses can only improve the lower bound.

\subsection{Raising the center and testing every subspace}\label{sec:r14_raise}
\sectionopening{In this subsection, we vary the common flag
on initial segments of consecutive mesh intervals. The bound
\eqref{eq:copyraise} for leading subspaces gives
\eqref{eq:copyalmost} without assuming that the tested
subspace splits over the graded pieces.}

Let $Y\subset W'$ be arbitrary and lift it to
a subspace $\widetilde Y$ between the two products.
For each $c$ set all later coordinates of $\widetilde Y$
equal to zero and project to coordinate $c$, obtaining
$Z_c$. Then
\[
        L_c\subseteq Z_c\subseteq U_c,\qquad
        \sum_c (r(Z_c)-r(L_c))=R_0 r'(Y).
\]
For the first inclusion use a vector supported at $c$
in the bottom product, and for the second use the top
product. For the rank identity project first to the last coordinate and then
to the preceding coordinate on the kernel, and
continue. Each projection splits the rank into the
rank of its image and that of the next kernel.
The leading subspace of an intersection is contained
in the intersection of the leading subspaces, since
the same zero conditions are used on both sides.
After regrouping coordinates, the leading subspace
of $\widetilde Y^p$ is $Z_c^p$, since one can choose
the $p$ lifts independently.

Write $a=a_s$, $p=d_0$ and $G_c(X)=m_a(X)-c\,r(X)$.
We claim
\begin{equation}\label{eq:copyraise}
 R_0\,m_{z_s}(Y^p)\le
       S:=\sum_c\big(G_c(Z_c^p)-G_c(L_c^p)\big).
\end{equation}
In fact the lift of $z_s(t)$ is the product of
$(a(t+c)\cap U_c^p)+L_c^p$. Intersect with
$\widetilde Y^p$. The leading subspace at $c$
lies in
\[
       \big((a(t+c)\cap U_c^p)+L_c^p\big)\cap Z_c^p
                   =(a(t+c)\cap Z_c^p)+L_c^p .
\]
Sum the resulting rank bounds and subtract the
bottom ranks. This gives
\[
 R_0\,r'(z_s(t)\cap Y^p)\le
      \sum_c\big(r(a(t+c)\cap Z_c^p)-r(a(t+c)\cap L_c^p)\big).
\]
The corresponding cutoff terms agree by the rank
identity above. Integrating and changing variables
to $t+c$ proves \eqref{eq:copyraise}. Indeed the cutoff
after substitution is $\mathbf1_{u<c}$ instead of
$\mathbf1_{u<0}$, accounting for the term $-c\,r(X)$.

Put $y=r'(Y)\in[0,1]$. For $0\le h\le\eta$ replace
$M'$ on each $(c,c+h]$ by $Z_c$, leaving the rest
unchanged. The resulting $B_h$ is a left continuous
flag since $U_c\supseteq Z_c\supseteq L_c=U_{c+\eta}$
at consecutive levels. The previous value on each
changed interval was $L_c$. No invariance or height
condition is required of a competitor in $D_s$. Expand
the distance by using the restricted mean for
the pairing and the integral with weight $2t$ for
the second moment. The result is
\begin{align*}
 &\frac{pR_0}{2}
       \big(d(a,\rho M')^2-d(a,\rho B_h)^2\big)\\
 &\qquad=\sum_c\int_c^{c+h}
        \big(G_t(Z_c^p)-G_t(L_c^p)\big)\,dt
       =h S-\tfrac12 h^2 p R_0 y .
\end{align*}
Write $\mu=m_{z_s}((W')^p)/p$ and $q=m_{z_s}(Y^p)/p$.
By Lemma~\ref{lem:r14_grade}, $\mu$ is the normalized
mean of $a$ minus that of $\rho M'$. The change to
$\rho B_h$ increases the latter mean by $hy$, by
integration of the rank increments. Adding a constant
$v$ to all weights of $B_h$ therefore changes
$d(a,\rho B_h)^2$ by $v^2-2v(\mu-hy)$, by expanding
the squared weight difference. Take $v=\mu-hy$.
The translated flag is still a competitor, so by
\eqref{eq:copyraise}
\[
 e_s\ge 2h S/(pR_0)-h^2y+(\mu-hy)^2
      \ge 2h q-h^2y+(\mu-hy)^2.
\]
At $h=0$ this gives $\mu^2\le e_s$. Dropping the
square and taking $h=\sqrt{e_s}\le\eta$ gives
\begin{equation}\label{eq:copyalmost}
 m_{z_s}(Y^p)\le \tfrac p2(1+y)\sqrt{e_s}
       \le p\eta/\sqrt{2},\qquad
 |m_{z_s}((W')^p)|\le p\sqrt{e_s}\le p\eta/\sqrt{2}.
\end{equation}
If $e_s=0$, divide by $2h$ for $h>0$ after dropping
the square and let $h$ decrease to zero. Keeping the
square gives the additional centered estimate
\[
 q-y\mu\le\frac{e_s-\mu^2}{2h}+\frac h2 y(1-y)
                    \qquad(0<h\le\eta).
\]
This proves that for each fixed $n$ the errors
in \eqref{eq:copygraded} and \eqref{eq:copyalmost}
can be made arbitrarily small by first choosing
$\eta$ and then taking the required tensor power.

\subsection{Symmetrization and the second action}\label{sec:r14_symmetry}
\sectionopening{In this subsection, we average over the permutations
of a finite index set and pass to the limit. We then
deduce \eqref{eq:copyortho} from \eqref{eq:copysemi} and
the sign of the pairing, completing the proof of
Theorem~\ref{th:orthcopies}.}

\begin{proof}[Proof of Theorem~\ref{th:orthcopies}]
Fix a finite nonempty set $I\subset\R$, put
$n=|I|$ and use the preceding construction with
restricted means at most $\epsilon_I$, absolute
total means at most $\epsilon_I$ and normalized
pairings at least $-\epsilon_I$, where
$\epsilon_I=1/(n+1)$. Index the flags by $I$.

Use Lemma~\ref{lem:copyquot} again with bottom zero
and top the whole power of $W'$ indexed by
$G=\mathfrak S_I$. In this module use, for $s\in I$,
the flag on the $J_1$-power given on block $\tau$
by $z_{\tau^{-1}s}$, taking the product over $\tau$.
Let $\theta_I(g)$ permute blocks by left multiplication
by $g$. Thus the new block at $\tau$ comes from
$g^{-1}\tau$, whose index is $\tau^{-1}gs$. This
proves equivariance at every level. The action commutes
with the kernel algebra. Before normalizing the power,
the graph is the image of the full space under the
matrix stacking the identity above the permutation
matrix. It is constant by Corollary~\ref{cor:infconst},
and remains so by Lemma~\ref{lem:copyquot}.

All normalized pairings and moments are averages
over the blocks by the product rule for ranks, so
the bounds persist. For a general subspace $Y$
of this new module use the leading subspaces
$Y_\tau$ in any ordering of the blocks. As in
\eqref{eq:copyraise}, intersections of $Y^{J_1}$
with a product have rank at most the sum of the
corresponding intersection ranks with
$Y_\tau^{J_1}$, divided by $|G|$. The cutoff terms
agree by exactness. Thus the new restricted mean
is at most the average of those tested on the
individual blocks, still bounded by $\epsilon_I$.
This argument includes subspaces mixing the blocks.

\paragraph{The limit.}
Take an ultrafilter containing every upper tail
of these sets $I$. For the missing flags use the
flag with all weights zero. For a finitary permutation
$g$ use the preceding action if $I$ contains its
support and the identity otherwise. Take the
rank limit by Lemma~\ref{lem:limitmodule} as in
Theorem~\ref{th:infinitesites}, including the new
operators as free generators. Here the coordinate
modules satisfy the hypotheses for this enlarged ring.
Indeed, on expanding each coordinate into its $|G|$
blocks, every added generator is a permutation matrix
or the identity, and every kernel acts block diagonally.
Thus every matrix over the enlarged ring expands to a
matrix over $\mathcal A$ on powers of $W'$. Its images
and inverse images are specified, and rank exactness
follows on dividing the expanded identity by $|G|$.
This ultrafilter is countably incomplete by
$|I|\to\infty$. Each fixed group relation and
commutation relation holds on a tail and passes
to the realized module by its image rank.

All
specified subspaces remain $K$-linear. The height
and volume arguments apply without change, using
\eqref{eq:infaddlocal} for the uniform bounds
and \eqref{eq:limminht} on all classes. Indeed
in all the finite systems the same divisors occur and every
fixed matrix satisfying \eqref{eq:fits} already
satisfies \eqref{eq:inftwist}. The new operators
have graphs of height zero in the limit, since
their graphs are the images of the whole space
by the corresponding graph matrices and had
zero height for each $I$. They are invariant
under the diagonal kernel actions by commutation.
Applying any one of these operators amounts to
intersecting with its graph and projecting. Hence
the finite height class and its closure are still
preserved. The same argument works for the inverse
and for the operations with any finite matrix of
these operators, by taking finite products of graphs
and imposing the equations for its sums and
compositions.

Write $b_{I,s}$ for the symmetrized flags. A single
family of shifts suffices for every real index. Indeed,
fix $s_0$ and apply the proof of \eqref{eq:simflag56}
to $b_{I,s_0}$, using $|I|\ge j$ in the diagonal choice.
This gives $0<h_I\le1$ tending to zero along the
ultrafilter and a left continuous flag
$z_{s_0}(u)=[b_{I,s_0}(u-h_I)]$. For each $s$ take
the transposition of $s_0$ and $s$ (the identity for
$s=s_0$). Its action is a rank isometry by exactness
and invertibility. On the tail containing the two indices
it carries the first flag to the second. Hence
\[
 z_s(u)=[b_{I,s}(u-h_I)]
\]
is left continuous as well. For any fixed $g,s$,
equivariance follows on the tail containing $s$ and the
support of $g$. This uses no intersection of tails
over all indices. The shifted steps have height zero
and are invariant under each diagonal kernel on a tail.
The generator inequalities pass since both arguments
use the same shift.

All shifted weights lie in $[-l-2,l+2]$. Translating
both flags preserves their squared distance. The change
in each normalized second moment is at most
$2(l+1)h_I+h_I^2$, so by polarization the pairings
also have unchanged limits. The grid estimates in
Theorem~\ref{th:infinitesites} now give
\eqref{eq:copynorm} and for $s\ne t$
\[
                \langle z_s^{[1]},z_t^{[2]}\rangle\ge0.
\]
For any specified $Y=[Y_I]$ put $p=|J_1|$.
Such representatives exist even in the retained
rank closure, since we took the closure inside the
complete space of classes. Write $r_I$ for stage rank.
For fixed $u$ the ultralimit of
$r_I(b_{I,s}(u-h_I)\cap Y_I^p)$ is
$r(z_s(u)\cap Y^p)$. These decreasing functions
take values in $[0,p]$, so their upper and lower
sums on the common interval differ by at most $p$
times the mesh. The cutoff at zero is integrated
exactly by including zero in the grid. Thus
\[
 m_{z_s}(Y^p)=\lim_{\mathcal U}
 \big(m_{b_{I,s}}(Y_I^p)+h_I p\,r_I(Y_I)\big)\le0,
\]
where $\mathcal U$ denotes the chosen ultrafilter.
Indeed the first term is at most $\epsilon_I$ on
the tail containing $s$, and the correction lies
between zero and $p h_I$. This proves \eqref{eq:copysemi}
without a height bound on the representatives.

\paragraph{Orthogonality at all levels.}
Fix $s\ne t$ and $B=z_t(u)\subseteq W^{J_1}$.
Order the second index, so that each value of this
index gives one block in $z_s^{[1]}$. The leading
subspace at index $i$ of $z_t^{[2]}(u)$ is $B_i^{J_1}$,
where $B_i\subseteq W$ is the leading subspace
of $B$ in the same order. This follows by imposing
the later zeros separately for every first index.
The leading subspace bound once again gives
\[
          m_{z_s^{[1]}}(z_t^{[2]}(u))
                  \le\sum_i m_{z_s}(B_i^{J_1})\le0 .
\]
The integral of the left side is nonnegative by
the pairing bound and the vanishing total mean
in \eqref{eq:copynorm}. The integrand is left
continuous by rank continuity of the restricted
mean, so vanishes everywhere. This proves
\eqref{eq:copyortho}. The final specialization
follows from Theorem~\ref{th:infinitesites}.
\end{proof}

\section{Conditioning on disjoint sites}
\label{sec:condition}

\sectionopening{In this section, we pass from the orthogonal flags
of Theorem~\ref{th:orthcopies} to an exact system
(Proposition~\ref{prop:condstart}). Proposition~\ref{prop:condpiece}
constructs the successive quotients and Lemma~\ref{lem:cutneutral}
controls the heights of their flag steps. We use these results
in Section~\ref{sec:extremalranks} to obtain multiplicativity of
rank on disjoint supports.}

The identity \eqref{eq:copyortho} is an integral in one
coordinate; we need a statement for individual subspaces,
including those used in degree comparisons. Following the
conditioning argument of \emph{constantterm}, we impose the
mean identities away from the support and pass to
successive quotients of a maximizing filtration.
The extremal choice in the next section will force the
variations of rank to vanish. We consider only the case
without additional terms for a list of operators.

\subsection{Supports, degrees and the mean identities}\label{sec:r15_support}
\sectionopening{In this subsection, we define the site actions, the
covariance $C(X,Y)$ and the degrees $g_D$.
Proposition~\ref{prop:condstart} gives the vanishing
integral \eqref{eq:biasintegral} used in
Lemma~\ref{lem:cutneutral}.}

Put $\Omega=\R$. Keep the algebra $\mathcal A$
and the weak bounds of \S\ref{sec:infinitesites}.
To carry both actions, set
\[
      \mathcal B=\mathcal A[\mathfrak S_{\rm fin}(\Omega)] .
\]
In this group ring the formal permutations commute
with $\mathcal A$. A finite support for an element
of $\mathcal B$ is a finite subset of $\Omega$
on which its coefficient kernels can all be
represented and outside which its permutations
act trivially. Write $\mathcal B_I$ for
the corresponding subalgebra for a finite $I$.
We require only a support, with no minimality
condition. Subalgebras for disjoint sets commute.
Give an element a weak bound $E$ if all its
coefficients have weak bound $E$, and use
\eqref{eq:fits} also for matrices over $\mathcal B$.
Graph always means the graph on the full domain
unless a restriction is specified.

Let $p_g$ denote the index permutation kernel
from the end of \S\ref{sec:infinitesites}. The
unit $u_g=p_g[g]$ has weak bound zero, as does
its inverse. Conjugation by $u_g$ relabels kernels
and formal permutations by $g$. More generally
every injection of sites acts on $\mathcal B$
by relabeling finite supports, conjugating the
formal permutations on their moved points and
extending by the identity elsewhere. On a fixed
finite set of sites this agrees with relabeling
by a single finitary permutation. These operations
preserve weak bounds.

We use ranked modules over $\mathcal B$ with
specified $K$-subspaces as before. In addition
we use an action on these subspaces by \emph{all}
permutations of $\Omega$. It preserves ranks,
products, intersections, sums and matrix operations,
with the entries of the matrices relabeled. For
finitary $g$ it is the diagonal action of $u_g$.
A countable set $S$ supports $X$ if each permutation
fixing $S$ pointwise fixes $X$. Require that
\begin{enumerate}
 \item every subspace has a countable support,
and the graph of every $b\in\mathcal B_I$ is
supported on $I$,
 \item if $S$ supports $X$ and $I\cap S=\varnothing$,
then every element of $\mathcal B_I$ sends $X$
into itself by diagonal action.
\end{enumerate}
An injection $e:\Omega\hookrightarrow\Omega$ acts
on subspaces by extending its restriction to a
countable support to a permutation, possible since
the complements both have cardinality $|\R|$.
This is well defined by using the union of two
supports. The same observation proves compatibility
with all the operations and composition. Only
finitary permutations are required to act on the
underlying vectors.

For $X\subset W^m$, $Y\subset W^n$ write $X^{[1]}$
and $Y^{[2]}$ for their repetitions on $m$ by $n$
arrays in the first and second directions. Write
\[
       X\boxtimes Y=X^{[1]}\cap Y^{[2]} .
\]
No algebraic tensor product of the vector spaces
is assumed here. Choose injections $e,o$ identifying
two disjoint copies of $\Omega$ with a partition
of $\Omega$. Write $X^e,X^o$ for the moved subspaces
and put
\[
                C(X,Y)=r(X^e\boxtimes Y^o)-r(X)r(Y).
\]
This is symmetric, independent of the choice of
the two injections, and equal to
$r(X\boxtimes Y)-r(X)r(Y)$ for disjoint supports.
Indeed match the countable supports by one
permutation, transposing arrays for symmetry.
For fixed arities $m,n$ we have
\[
 |C(X,Y)-C(X',Y')|
 \le n\operatorname{dist}(X,X')+m\operatorname{dist}(Y,Y').
\]
Indeed for $X\subseteq X'$ both terms defining $C$
increase by amounts between zero and $n(r(X')-r(X))$,
by modularity after repeating $n$ times. Pass through
$X\cap X'$ and use symmetry for the other variable.
The covariance vanishes if either argument is full or zero.

\paragraph{Degrees with a small error.}
Use $\mathcal D$ and the lists of twists of
\S\ref{sec:infinitesites}. Fix $\delta\ge0$. We use
a dense family of subspaces of finite height in
each arity, closed under the same operations as
before. Write $g_D(X)$ for the degree of such a
subspace and $H(X)=-g_0(X)$. Off this family use
$H=+\infty$, $g_D=-\infty$. Require closed finite
sublevels of $H$, invariance of the degrees under
site permutations, and
\begin{equation}\label{eq:conddeg}
 \begin{gathered}
     g_0(W)=0,\qquad g_D(0)=0,\qquad
                         g_0(X)\le\delta r(X),\\
     g_{D+A\mathbf1}(X)=g_D(X)+\partial A\,r(X),\\
     g_D(X)-g_0(X)=
                  \sum_v\big(g_{D^{[v]}}(X)-g_0(X)\big).
 \end{gathered}
\end{equation}
Here and below identities involving differences of
degrees apply on the finite-height family. Degrees
add on products with concatenated twists. For each
$f:D\to E$ over $\mathcal B$ require
\begin{equation}\label{eq:condfibre}
 g_D(X)+g_E(Y)\le
           g_D(X\cap f^{-1}Y)+g_E(fX+Y).
\end{equation}
In particular the degree is supermodular in $X$,
by taking $f=I$ and the same twists. With $Y=0$
we recover the kernel and image inequality, hence
also the graph identity as in \eqref{eq:inftwist}.
Conversely that inequality implies
\eqref{eq:condfibre}, by applying it to
$(x,y)\mapsto fx+y$ on the product. The kernel
has the degree of $X\cap f^{-1}Y$ by the graph
identity for $-f$. Ranks always give equality
in the analogue of \eqref{eq:condfibre}.

Some consequences will be used repeatedly.
For $D\le D'$ and $X\subseteq Y$, the identity
from $D$ to $D'$ applied to $Y,X$ gives
\[
          g_{D'}(X)-g_D(X)\le g_{D'}(Y)-g_D(Y).
\]
In particular these differences are nonnegative.
Bound all entries of $D$ between $-A$ and $A$,
where $A_v=\max_i|(D_i)_v|$. Apply the preceding
inequality to the successive differences from
$-A\mathbf1$ to $D$, and from $D$ to $A\mathbf1$.
By translation and passage through intersections
the volume $V_D=g_D-g_0$ satisfies
\begin{equation}\label{eq:condlip}
     |V_D(X)-V_D(Y)|\le L_D\operatorname{dist}(X,Y),
                          \qquad L_D=\partial A.
\end{equation}
It has a unique continuous extension to all the
subspaces, and $g_D$ is upper semicontinuous.
For $\delta=0$ this gives the full height and volume
requirements from \S\ref{sec:infinitesites}.
Indeed for the diagonal formula take the two twists
supported at a single place. The map $x\mapsto(x,x)$
from the smaller twist and projection to the
corresponding coordinate give equality of degrees
on the diagonal and the domain. Apply the same
fact at zero twists and then \eqref{eq:conddeg}.

\paragraph{Flags and their means.}
Fix the set $J_1$ and generators of
Theorem~\ref{th:orthcopies} and a bound $B>0$.
Include in the system a family $z_s$, $s\in\Omega$,
of flags on the $d_0$-th power with steps of finite
height, full below $-B$, zero above $B$ and
satisfying \eqref{eq:flagacts} for $T$. We require
each step to be invariant under the simultaneous
action of $\mathcal A$, including kernels at $s$. Require
$g z_s(t)=z_{gs}(t)$ for all site permutations.
Put
\[
       b_s(X)=\int_\R
        \big(r(z_s(t)\boxtimes X)-\mathbf1_{t<0}d_0r(X)\big)\,dt.
\]
Require mean zero on the full power and
\begin{equation}\label{eq:condbias}
                b_s(X)\le0,\qquad
    b_s(X)=0\quad\text{if $X$ has a support omitting }s .
\end{equation}
We call the data just specified a system with error
$\delta$. Call it exact when $\delta=0$ and all the
flag steps have height zero.

\begin{prop}\label{prop:condstart}
The conclusion of Theorem~\ref{th:orthcopies}
provides an exact system for a suitable $B$,
with the same flags and moments. In any system,
for every $s$ and $X$,
\begin{equation}\label{eq:biasintegral}
                   \int_\R C(z_s(t),X)\,dt=0 .
\end{equation}
\end{prop}
\begin{proof}
Let $[g]$ act by $\theta(g)$. All matrix operations
over $\mathcal B$ are available by using the
operator graphs, as in the proof of
Theorem~\ref{th:orthcopies}. To prove rank exactness
directly, adjoin to each vector the images under the
finitely many $\theta(g)$ occurring in the matrix.
This enlarged subspace is specified by intersecting
with graphs. It has the original rank by bijective
projection to the original coordinates. Apply the matrix over
$\mathcal A$ on the enlarged tuple. Its kernel
again projects bijectively to the original kernel,
proving rank exactness over $\mathcal B$.

We first extend degree comparison to these matrices.
For $h=\theta(g)$ its graph has height zero and
rank one. Thus its degree at twists $(A,A)$ is
$\partial A$ by common translation. For $X$ of
arity $k$ take the product of $X$ with $k$ copies
of this graph at twists $D,(D,D)$, grouped as
$(x,u,hu)$. The map to $x-u$ with target twist
$D$ is onto the whole power. Its degree cancels
the graph degree. The kernel inequality of
Theorem~\ref{th:infinitesites} thus gives
\[
       \deg_D X\le\deg_{(D,D,D)}\{(x,x,hx):x\in X\}.
\]
Projection to the first and last entries together
and then to the first entry shows
$\deg_{(D,D)} J_h X=\deg_D X$. In particular
adjoining the results of any finite number of
these operators at the repeated source twists
preserves degree. Inductively, apply
the same graph argument to the entire tuple for
the next operator, then discard the extra coordinates
by projection, keeping the old tuple. Both
projections back to the old tuple are injective
on the graphs. All new subspaces have finite height
by products, intersection with equations and projection.
For a matrix $f:D\to E$ over $\mathcal B$ apply
this construction with every formal permutation
occurring in it. On the enlarged tuple $f$ is
given by a matrix over $\mathcal A$ fitting the
new twists, by the definition of the weak bound.
On the kernel the added coordinates again preserve
degree by the same argument. This proves the
kernel and image inequality for $f$, hence
\eqref{eq:condfibre}. In particular all $u_g$
preserve degrees by using their inverses, and
therefore also preserve heights, volumes and ranks.

Next observe that for every matrix $f$ over $K$,
\begin{equation}\label{eq:biasfibre}
  b_s(X)+b_s(Y)\le b_s(X\cap f^{-1}Y)+b_s(fX+Y).
\end{equation}
For a fixed level apply $(x,y)\mapsto fx+y$
along the second index of the two arrays. The
kernel on the product of the intersections defining
the restricted means is identified by first projection with
$z_s(t)\boxtimes(X\cap f^{-1}Y)$, since the steps
are $K$-linear. The image is contained in
$z_s(t)\boxtimes(fX+Y)$. Integrating the rank
inequality gives the assertion as the cutoff terms
cancel. For arity one we have $b_s(X)\le0$ by
\eqref{eq:copysemi}, and in every arity by successive
coordinate projections in \eqref{eq:biasfibre} with
$Y=0$. Consequently vanishing of $b_s$ is preserved under
intersections, sums, images and inverse images by
matrices over $K$, using zero and the full space
as needed. The functions $b_s$ add on products.

For finite $I$ retain the finite-height $X$ satisfying
\[
 \mathcal B_J X\subseteq X\quad(J\cap I=\varnothing),
             \qquad b_s(X)=0\quad(s\notin I).
\]
In this display the action on $X$ is diagonal.
The conditions are preserved by the preceding
operations with a union of the finite sets.
The step $z_s(t)$ qualifies for $I=\{s\}$ by
\eqref{eq:copyortho} and the two actions on the
flags. The graph of $a\in\mathcal B_I$ qualifies
for $I$ by commutation with the disjoint operators.
Indeed $a$ preserves every step at $s\notin I$,
so projection to the domain identifies the graph
intersection in $b_s$ with $z_s(t)$ itself. The
integral is zero by centering. This proves closure
also under all required matrix operations, using
the graph presentations.

On the union of the retained families define the
action of an arbitrary permutation by taking a
finitary permutation with the same restriction
to $I$ and applying its $u_g$. Such an extension
is obtained by completing a permutation on the
finite union of domain and image. This is independent
of the choice since the quotient of any two extensions
fixes $I$, so it and its inverse preserve $X$.
The definition is compatible with enlarging $I$.
The kernel part of $u_g$ fixes all the flag steps
by constancy and the inverse, and the second part
sends the index $s$ to $gs$. Hence the two defining
conditions on $X$ are transported to the same
conditions for the moved set. Using common extensions
for finite lists proves the action and all its
compatibilities.

Take the rank closure of this union, with the
original height restricted to that closure. The
finite-height subspaces are dense there by construction.
It is complete and the isometric action extends to it, still
preserving heights by the original finitary invariance
and the following observation. Every limit of a
sequence from the union has the union $S$ of their
finite sets as a countable support. For a general
permutation on $S$ the moved limit is obtained by
finitary extensions on increasing finite subsets
covering $S$, acting on the limit itself. Indeed on
each approximant those actions eventually agree,
and all are isometries. Lower semicontinuity of
height gives one inequality. Applying the inverse
gives the other, and continuity handles volumes.
In particular an injection preserves these same values
by extending it on $S$. The original disjoint action
persists off $S$ by continuity of images and inclusions.
For the mean identities we have, uniformly in $s$,
\[
 |b_s(X)-b_s(X')|\le B d_0\operatorname{dist}(X,X').
\]
Indeed for $X\subseteq X'$ set $\Delta=d_0(r(X')-r(X))$.
The increment of the intersection rank lies in
$[0,\Delta]$. After the cutoff is subtracted, the
increment of the integrand lies in $[-\Delta,0]$ on
$[-B,0)$ and in $[0,\Delta]$ on $[0,B]$, and vanishes
elsewhere. Integrate and pass through $X\cap X'$.
Thus $b_s(X)=0$ for $s\notin S$, even if $H(X)$ is infinite.

If $S'$ is any other countable support, move a finite
set $J$ disjoint from $S'$ off $S$ by a permutation
fixing $S'$ and conjugate back. This proves the
second support requirement with $S'$ in place of $S$.
Taking $J=\{s\}$ in the same argument proves the
vanishing of $b_s$. Thus we have an exact system.
Finally in any system the support of $X^o$ can be
taken inside $o(\Omega)$, which omits $e(s)$. Therefore
\[
 \int_\R C(z_s(t),X)\,dt
   =b_{e(s)}(X^o)-r(X)b_{e(s)}(W)=0.
\]
Here the two cutoff terms cancel since $r(W)=1$
and $r(X^o)=r(X)$. This proves \eqref{eq:biasintegral}.
\end{proof}

\paragraph{Least supports in the constructed system.}
In the rank closure just constructed each $X$ even has
a least countable support. Fix the support $S$ obtained
from a sequence of finite approximants and put
\[
 S_*=\{s\in S:(s\,t)X\ne X\text{ for some }t\notin S\}.
\]
For a given $s$ the test is independent of $t\notin S$
by conjugation with permutations fixing $S$. Any other
countable support $S'$ contains $S_*$, since one may
test with $t$ outside $S\cup S'$. Conversely, every
transposition outside $S_*$ fixes $X$. For two points
of $S\setminus S_*$ use a third point outside $S$
and write their transposition as a product of three
swaps with that point. The other cases follow directly
from the test or the support property. Thus every
finitary permutation fixing $S_*$ fixes $X$.
For an arbitrary permutation fixing $S_*$, complete
its restrictions on increasing finite sets exhausting
$S\setminus S_*$ to finitary permutations on the
complement of $S_*$. These agree eventually on each
approximant's finite support, hence converge in their
action on $X$ by isometry. This proves the claim.
The approximation step uses the particular construction
and is not required in the definition of a system.

\subsection{An increasing sequence of slopes}\label{sec:r15_slopes}
\sectionopening{In this subsection, we construct a filtration from
maximizers of a modified degree. Lemma~\ref{lem:r15_slopes}
gives the slope inequalities used in Lemma~\ref{lem:condinduct}
and Proposition~\ref{prop:twotilts}.}

For an exact system choose a positive arity $n$,
a list of twists $D$, two subspaces $Z_0,Z_1$ of
$W^n$, and real $\lambda\ge0,w$. Write
\[
       t(X)=g_D(X)+\lambda\sum_{b=0,1}r(X\cap Z_b)+w r(X),
       \qquad L_t=L_D+2\lambda+|w|.
\]
The test subspaces $Z_b$ may have infinite height.
We call $t$ a modified degree. Its value is supermodular on
the finite-height subspaces, upper semicontinuous
and bounded above. In fact for $V=W^n$,
\begin{equation}\label{eq:tiltspread}
    t(X)\le L_t r(X),\qquad
    t(X)\le t(V)+L_t(n-r(X)).
\end{equation}
Use \eqref{eq:condlip} at zero and at $V$, the
rank bound on intersections, $g_0(X)\le0$ and
$g_0(V)=0$.

For $s\in\R$ put $F_s(X)=t(X)-s r(X)$ and
$P(s)=\sup_X F_s(X)$. This is finite by
\eqref{eq:tiltspread} and $F_s(0)=0$. Choose $X_i$
with $P(s)-F_s(X_i)\le 2^{-i}$ for $i\ge1$.
By supermodularity the deficit of a sum is at most
the sum of the deficits, since the deficit of the
intersection is nonnegative. For fixed $k$ the sums
$X_k+\cdots+X_m$ converge as $m\to\infty$ to a
subspace $Y_k$, since nested subspaces have distance
equal to the absolute difference of their bounded ranks.
By upper semicontinuity $P(s)-F_s(Y_k)\le 2^{1-k}$.
The $Y_k$ decrease, by closedness of inclusion, so
they too converge. Their limit attains $P(s)$ and
has finite height.

If $s<u$ and $X,Y$ maximize $F_s,F_u$ respectively,
supermodularity and rank modularity give
\[
 0\ge F_s(X+Y)+F_u(X\cap Y)-F_s(X)-F_u(Y)
    \ge (u-s)\big(r(Y)-r(X\cap Y)\big).
\]
Thus $Y\subseteq X$. By \eqref{eq:tiltspread} the only
maximizers for $s<-L_t$ and $s>L_t$ are respectively
$V$ and zero.

Use finitely many consecutive points of a grid
of spacing $\delta>0$ extending strictly beyond
these ends. Choose a maximizer at each boundary.
We can include any one prescribed maximizer at its
given parameter by translating the grid. Omit the
intervals with identical endpoints. For each
remaining interval $[s_j,s_j+\delta]$ write $A_j,B_j$
for the respective maximizing subspaces, so
$B_j\subsetneq A_j$. Put
\[
       p_j=r(A_j)-r(B_j),\qquad
       \mu_j=\frac{t(A_j)-t(B_j)}{p_j}.
\]
\begin{lem}\label{lem:r15_slopes}
For this subdivision the slopes are nondecreasing and satisfy
\[
     s_j\le\mu_j\le s_j+\delta,\quad
     |\mu_j|\le L_t,\quad
     \sum_j p_j=n,\quad \sum_j p_j\mu_j=t(V).
\]
Put $\Delta_j f=f(A_j)-f(B_j)$ for a function $f$
on the boundary subspaces. Then
\begin{equation}\label{eq:slopeparts}
       \sum_j\mu_j\Delta_j f\le0
    \quad\text{if } f\le0,\quad f(V)=f(0)=0 .
\end{equation}
For every real $u$ we also have
\begin{equation}\label{eq:sloperamp}
 0\le P(u)-\sum_j p_j(\mu_j-u)_+\le n\delta/4.
\end{equation}
\end{lem}
\begin{proof}
Compare $A_j$ and $B_j$ at both ends of their interval.
The optimality inequalities give
\[
 s_j p_j\le t(A_j)-t(B_j)\le(s_j+\delta)p_j .
\]
Thus the slopes are nondecreasing. The first has
$A_j=V$ and hence $\mu_j\ge-L_t$ by the second bound
in \eqref{eq:tiltspread}. The last has $B_j=0$ and
hence $\mu_j\le L_t$ by the first bound. Both sum
identities telescope, using
$t(0)=0$. In \eqref{eq:slopeparts} the coefficient of each
intermediate value of $f$ is the next slope minus the
preceding one. This proves the inequality.

Write $Q(u)=\sum_j p_j(\mu_j-u)_+$. The positive terms
form a final segment, and each final segment without
positive parts sums to $F_u$ at its first subspace.
The empty segment gives zero. Thus $Q$ is the maximum
over just the boundary subspaces, and agrees with $P$
at all grid points and outside the grid.
On a cell $[a,b]$ with endpoint maximizers $A,B$,
$P$ lies below the chord between its endpoint values
by convexity, whereas $Q$ lies above both lines
$F_u(A),F_u(B)$. If $A=B$ this gives equality.
Otherwise write $p=r(A)-r(B)$ and
$\mu=(t(A)-t(B))/p$. Subtracting the two lines
from the chord gives
\[
 0\le P(u)-Q(u)\le\frac p\delta
 \min\{(u-a)(b-\mu),(b-u)(\mu-a)\}.
\]
The right side peaks at $\mu$ with value at most
$p\delta/4$, proving \eqref{eq:sloperamp}.
Integrating these triangles and summing also gives
$\int_\R(P-Q)\le n\delta^2/8$.
\end{proof}

\subsection{The system on one successive quotient}\label{sec:r15_piece}
\sectionopening{In this subsection, we transfer the operators,
degrees and flags to $A_j^o/B_j^o$. In
Proposition~\ref{prop:condpiece} the error in the
degree bound is at most the mesh $\delta$ times the rank.}

We put the modified degree on sites moved by $o$ and all
the operators and flags on sites moved by $e$.
Write $D\boxplus E$ for the array with entries
$D_i+E_j$ in the given order. For a list $E$ of
length $m$ define on the $m$ by $n$ array
\[
    T_E(Y)=g_{E\boxplus D}(Y)+
       \lambda\sum_{b=0,1} r\big(Y\cap (Z_b^o)^{[2]}\big)+w r(Y).
\]
If $Y$ has finite height then so does any subspace
obtained from it by the specified matrix operations
and adjoining other finite-height spaces. We will
use $T_E$ only on such subspaces.

\begin{prop}\label{prop:condpiece}
For each retained interval there is a system with
error $\delta$ on $W_j=A_j^o/B_j^o$. Rank and
degrees for a subspace $Y'$ of arity $m$ with
lift $Y$ are
\begin{align}
 p_j r_j(Y')&=r(Y)-m r(B_j),\label{eq:cutrank}\\
 p_j g^j_E(Y')&=T_E(Y)-T_E((B_j^o)^m)-\mu_j p_j r_j(Y').
                                         \label{eq:cutdegree}
\end{align}
The finite-height condition on $Y'$ is that on
$Y$. Denote by $Q_j(X)$ the image of
$X\cap(A_j^o)^m$ modulo $(B_j^o)^m$ in $W_j^m$
for $X$ in the original array. Define
\[
                  X_j=Q_j((X^e)^{[1]})
                            \qquad(X\subseteq W^m).
\]
The flags in the new system have steps $z_s(t)_j$.
More precisely, put $\alpha_j=\mu_j-s_j$ and
$\beta_j=s_j+\delta-\mu_j$. For $m>0$ and
$x=r_j(Y')$ we have
\begin{equation}\label{eq:cutbothends}
 g^j_0(Y')\le \min\{\beta_j x,\alpha_j(m-x)\}
          \le \delta x(1-x/m)\le m\delta/4 .
\end{equation}
\end{prop}
\begin{proof}
All lifted subspaces in the defining interval are
used. The operators act via their relabeling by
$e$, repeated along the internal coordinate. They
descend since their supports are disjoint from
those of $A_j^o,B_j^o$. Rank, completeness and
the subspace operations follow as in the proof of
Lemma~\ref{lem:copyquot}. Both endpoints have
finite height. To approximate a lift, approximate
it in the original space, intersect with the top
power and add the bottom power. These operations
preserve finite height and do not increase rank
distance, as in Lemma~\ref{lem:copyquot}. This gives
density after division by $p_j>0$. The lift formulas
for images and inverse images give closure of the
finite-height family. At a fixed twist \eqref{eq:cutdegree} is
upper semicontinuous by continuity of the other
terms besides the original degree, since distances
between lifts are $p_j$ times distances below.

Act on lifts by the permutation that moves $e(s)$
to $e(gs)$ and fixes all the $o$ sites. This fixes
the endpoints and the moved tests, so preserves
\eqref{eq:cutrank} and \eqref{eq:cutdegree}. It
relabels operators and acts by the required units
for finitary permutations. Any countable support
of a lift, pulled back by $e$, supports its
quotient subspace. Disjoint operators preserve
the subspace for this support by the original
condition, hence for any support by moving off
the first one as in Proposition~\ref{prop:condstart}.
Operator graphs are supported on the prescribed
finite sets since the actions respect relabeling.

\paragraph{The degree calculation.}
Both formulas add on products. The degree is zero
at zero, and $g^j_0(W_j)=0$ by the definition of
$\mu_j$. Translation follows from \eqref{eq:cutrank}
and translation before taking the quotient. The
local sum formula of \eqref{eq:conddeg} follows
by subtracting at $E=0$. Indeed in the original
degree the change from the list with entries $D_k$
to the one with entries $E_i+D_k$ splits as a sum
of changes at single places.

For a matrix $f:E\to F$ use its relabeled and
repeated matrix $\widehat f$. It fits the lists
$E\boxplus D$ and $F\boxplus D$, and carries each
$(Z_b^o)^m$ into the corresponding repetition in the target
by disjointness and addition. Hence
\eqref{eq:condfibre} holds also for $T_E,T_F$ on
the lifts. Indeed let $U,V$ be the source and target
repetitions of one test. For lifts $Y,Z$, the map
$(y,z)\mapsto\widehat f y+z$ on
$(Y\cap U)\times(Z\cap V)$ has kernel projecting
bijectively onto $Y\cap\widehat f^{-1}Z\cap U$,
since $\widehat f U\subseteq V$. Its image is
contained in $(\widehat f Y+Z)\cap V$. Thus each
test contributes a nonnegative difference to the
right side minus the left side, as $\lambda\ge0$.
The linear rank term cancels. For lifts $Y,Z$ the two
subspaces $Y\cap\widehat f^{-1}Z$ and
$\widehat f Y+Z$ are already the lifts of the two
quotient operations, since $Z$ contains its bottom
and the matrix preserves the endpoints. Subtract
the two bottom values and use rank equality to
cancel the $\mu_j$ terms, obtaining
\eqref{eq:condfibre} in the quotient.

For the error bound first take $m=1$. Relabeling
the two tests and the chosen maximizing subspace
by $o$ preserves maximality. Indeed one permutation
realizes $o$ on the union of their countable
supports and one can then use its inverse on any
competitor. Maximality at the right and left endpoints
respectively gives
\begin{align*}
 T_0(Y)-T_0(B_j^o)&\le (s_j+\delta)p_j x,\\
 T_0(Y)-T_0(A_j^o)&\le -s_j p_j(1-x).
\end{align*}
Since $T_0(A_j^o)-T_0(B_j^o)=\mu_j p_j$,
\eqref{eq:cutdegree} gives both bounds in the minimum
of \eqref{eq:cutbothends} for $m=1$.

For $m>1$ project onto one coordinate and continue
on the kernel after deleting that coordinate.
Deleting a zero coordinate preserves degree by the
projection and inverse inclusion at zero twists.
If $Y_i$ are the successive images with ranks $x_i$,
rank exactness and \eqref{eq:condfibre} with zero
target subspace give
\[
 \sum_{i=1}^m x_i=x,\qquad
 g^j_0(Y')\le\sum_{i=1}^m g^j_0(Y_i).
\]
Sum each of the two bounds separately to obtain
the minimum in every arity. Taking their weighted
average with weights $1-x/m,x/m$ gives the quadratic
bound since $\alpha_j+\beta_j=\delta$. Its maximum
is $m\delta/4$. In particular the required error
bound $\delta x$ holds, including at $x=0$.

\paragraph{The flags.}
Taking moved repetitions and images on the interval
preserves nesting and endpoints. For left continuity
use $p_j\operatorname{dist}_j(X_j,Y_j)\le
n\operatorname{dist}(X,Y)$, since the repetition
multiplies distances by $n$ and the operations on
lifts are contractions.
The generator inequalities pass by applying each generator
to representatives. The relabeled kernels preserve
the moved steps by $\mathcal A$-invariance and
preserve the endpoints by disjointness. This proves
$\mathcal A$-invariance also on the quotient, whose
scalar action agrees with that of $K$ since relabeling
fixes scalars. The support action carries
the steps as required. For any $Y'$ and lift $Y$
as above we have
\begin{equation}\label{eq:cutbias}
     p_j b_s^j(Y')= b_{e(s)}(Y)-b_{e(s)}((B_j^o)^m)
                         = b_{e(s)}(Y) .
\end{equation}
Indeed $z_{e(s)}(t)\boxtimes Y$ projects onto the
array intersection for the integral on the left.
To lift such an array, for each of the $m$ coordinates
choose a representative satisfying the flag
condition in the $d_0$ direction and lying inside
the top of the interval. These choices automatically
satisfy the other condition since $Y$ is the full
inverse image of $Y'$. More precisely put
$P=z_{e(s)}(t)\boxtimes Y$ and $L=(B_j^o)^{m d_0}$.
The lift of the intersection is $P+L$, so
\eqref{eq:cutrank} and modularity give its quotient
rank multiplied by $p_j$ as
\[
    r(P+L)-r(L)=r(P)-r(P\cap L),\qquad
    P\cap L=z_{e(s)}(t)\boxtimes(B_j^o)^m .
\]
Subtract the cutoff by \eqref{eq:cutrank}
and integrate. The bottom term vanishes by the
original disjointness. Thus all restricted means $b_s^j$ are nonpositive
and vanish off the pulled-back support of the lift,
hence off any support as before. Taking the top
for $Y$ proves mean zero. This verifies every
required condition.
\end{proof}

\subsection{Average inequalities and heights of the induced steps}\label{sec:r15_average}
\sectionopening{In this subsection, we sum the quotient ranks
and degrees to obtain \eqref{eq:cutvariation}.
Lemma~\ref{lem:cutneutral} bounds the expected absolute
height uniformly over all flag levels.}

For a fixed subdivision write $\Delta_j C(X,\cdot)=
C(X,A_j)-C(X,B_j)$. For every $X$ of arity $m$,
\begin{align}
 p_j(r_j(X_j)-r(X))&=\Delta_j C(X,\cdot),
                                          \label{eq:cutcov}\\
 \sum_j p_j r_j(X_j)&=n r(X).
                                          \label{eq:cutrankavg}
\end{align}
Indeed $p_j r_j(X_j)=r(X^e\boxtimes A_j^o)-r(X^e\boxtimes B_j^o)$
by \eqref{eq:cutrank} and modularity. Sum and telescope. In particular, integrating
the ranks of the flag steps with the second moment
weight gives
\[
             \sum_j p_j\|z_s^j\|^2=n\|z_s\|^2 .
\]

For any finite-height $Y$ on the $m$ by $n$
array and twist $E$ in the first direction,
\begin{align}
      \sum_j p_j r_j(Q_jY)&=r(Y),\label{eq:cutgeneralrank}\\
      \sum_j p_j\big(g^j_E(Q_jY)+\mu_j r_j(Q_jY)\big)
                                    &\ge T_E(Y).
                                      \label{eq:cutgeneraldeg}
\end{align}
The first assertion is the same telescoping.
For the second apply supermodularity of $T_E$
to $Y\cap(A_j^o)^m$ and $(B_j^o)^m$. Their sum
is the lift of $Q_jY$. Thus the $j$-th term is at
least $T_E(Y\cap(A_j^o)^m)-T_E(Y\cap(B_j^o)^m)$.
Sum over $j$. For $Y=(X^e)^{[1]}$ one has
\[
       T_E(Y)=n g_E(X)+t(V)r(X)+
                              \lambda\sum_{b=0,1} C(X,Z_b),
\]
by the product and translation formulas for the
copies of $X$, and the definition of $C$ for
the two intersection terms. Using the weighted
sum of the slopes gives
\begin{equation}\label{eq:cutvariation}
 \sum_j p_j\big(g^j_E(X_j)-g_E(X)\big)
      \ge \lambda\sum_{b=0,1} C(X,Z_b)
                 -\sum_j\mu_j\Delta_j C(X,\cdot).
\end{equation}

\begin{lem}\label{lem:cutneutral}
Fix a modified degree on an exact system and select
$j$ with probability $p_j/n$. Write $h_j(u)=H_j(z_s^j(u))$.
Uniformly in the choice of subdivision of mesh $\delta$,
\[
 \sup_{s,u}\mathbb E_j |h_j(u)|\longrightarrow0
 \quad(\delta\to0),\qquad
 \mathbb E_j\int_\R |h_j(u)|\,du\le B d_0\delta .
\]
In particular the heights converge to zero in probability
at every level, with a uniform probability bound.
\end{lem}
\begin{proof}
Let $F$ be the right side of \eqref{eq:cutvariation}
divided by $n$, and put $f(u)=F(z_s(u))$.
Site symmetry within each quotient makes $h_j(u)$
independent of $s$. Thus we may fix a single $s$.
The functions $h_j$ are measurable by left continuity
of the flags and lower semicontinuity of the heights.
Both $h_j$ and $f$ vanish outside $[-B,B]$, and
$\int_\R f=0$ by \eqref{eq:biasintegral}.
Set $a=\delta d_0/4$. Since the original steps have
height zero, \eqref{eq:cutvariation} at zero twists
and \eqref{eq:cutbothends} give
\[
 f(u)\le -\mathbb E_j h_j(u)\le a,\qquad h_j(u)\ge-a.
\]
Hence $\mathbb E_j|h_j(u)|\le 2a-f(u)$ on $[-B,B]$.
Integration gives the stated bound $4Ba$.

For the uniform assertion, $F$ is Lipschitz with
constant $K_0=2\lambda+2L_t$ independent of the grid.
Indeed $C(X,Y)/n$ is $1$-Lipschitz in $X$ for $Y$ of
arity $n$ by \S\ref{sec:r15_support}. Summation by
parts in the slope term gives successive slope
differences at the intermediate subspaces, with
absolute sum at most $2L_t$ by Lemma~\ref{lem:r15_slopes}.
The endpoint covariances vanish. Since $f\le a$
and has integral zero, $\int_\R(-f)_+\le 2Ba$.
For any $v$ and $h>0$, averaging on $[v-h,v]$ gives
\[
 -f(v)\le 2Ba/h+K_0\big(r(z_s(v-h))-r(z_s(v))\big).
\]
Here we used nesting to express distance as a rank
difference. At fixed $v$ the last term tends to zero
as $h\downarrow0$, even at a jump.

To make this uniform, fix $\epsilon>0$ and choose
finitely many levels $v_i$ whose ranks form an
$\epsilon$-net in the range of the rank function,
a subset of $[0,d_0]$. By nesting the corresponding
steps form an $\epsilon$-net in rank distance.
Choose one $h>0$ making every rank difference in the
last display at $v_i$ at most $\epsilon$. Thus
\[
 \sup_u\mathbb E_j|h_j(u)|
 \le 2a+2Ba/h+2K_0\epsilon .
\]
Let $\delta$ tend to zero with this $h$ fixed, then
let $\epsilon$ tend to zero. Markov's inequality
gives the probability assertion.
\end{proof}

\section{Extremal choice and multiplicative ranks}
\label{sec:extremalranks}

\sectionopening{In this section, we choose an exact system by
successive maximization (Lemma~\ref{lem:condoptimal}).
The variance estimate \eqref{eq:variancegain} and
Lemma~\ref{lem:condinduct} yield the rank formula
in Theorem~\ref{th:condrank}. Section~\ref{sec:prodslopes}
uses the same choice for degrees.}

Throughout we fix $K,\mathcal B,T,B$ as in an exact
system provided by Proposition~\ref{prop:condstart}.

\subsection{Successive maximization}\label{sec:r15_optimization}
\sectionopening{In this subsection, we define the objectives
\eqref{eq:lexscore} and the order of maximization.
Lemma~\ref{lem:condoptimal} gives a single assignment
and finite conditions for upper bounds on its objective values.}

Use finite expressions, each taking
a subspace as value in a given arity. Start with
zero, the graphs of elements of $\mathcal B$, and
the flag steps $z_s(u)$. Allow intersections,
inverse images under matrices over $K$, and
permutations of sites. In particular the full
space is available by an inverse image. We also
allow a variable subspace $X_R$ with optimization index
\[
     R=(k,D,S_0,S_1,f_0,f_1,a,w,\beta),
                 \qquad a\ge0,\quad\beta>0,\quad w\in\R.
\]
Here $k\ge1$, $D$ is a list of $k$ twists, $S_i$
are earlier expressions, and $f_i$ are matrices over
$K$ from their respective arities to $k$. Every
occurrence of $X_R$ denotes the same subspace.
Each expression is built in finitely many steps,
so $S_0,S_1$ use only previously defined variables.
Arity zero needs no optimization.

Declare a countable support for each expression as follows.
Use the empty set, a fixed finite support for the
operator, and $\{s\}$ respectively for the three
initial kinds. Use the union for intersections,
the same set for inverse images, and transport
the set by a permutation. For an index, use the
union of the declared supports of $S_0,S_1$
enlarged by a fixed countably infinite set outside
that union. An assignment in a system chooses a
finite-height $X_R$ on its declared support for
each index. Any such assignment makes all expressions
finite-height subspaces supported as declared.

For each $R$ evaluate at $Y=X_R$ the function
\begin{equation}\label{eq:lexscore}
       J_R(Y)=g_D(Y)+a\sum_{b=0,1}r(S_b\cap f_b^{-1}Y)
                               +w r(Y)+\beta r(Y)^2 .
\end{equation}
We use the same symbol for an expression and its value
when the assignment is understood. By exactness
of rank,
\begin{equation}\label{eq:tiltscore}
 J_R(Y)=t_R(Y)+\beta r(Y)^2+
                         a\sum_b r(S_b\cap\ker f_b),
\end{equation}
where $t_R$ is the modified degree with the displayed $D,a,w$
and tests $f_b S_b$. Writing the objective initially
with inverse images will be important when passing
to the quotients. First maximize $\|z_0\|^2$.
Then well order the indices $R$ by the total number
of variable occurrences in the expanded expression for
$X_R$, breaking ties by a fixed well ordering. Every
variable in $S_0,S_1$ precedes $X_R$. Write $J_i$ for
the objectives in this order, including the first one.

\begin{lem}\label{lem:condoptimal}
There is an exact system with an assignment whose
objective values $c_i$ have the following properties.
\begin{enumerate}
\item The first objective value is at least that of the given
exact system.
\item For each $i$ and each $\xi>0$ the bound
$J_i\le c_i+\xi$ holds in all systems with assignments
satisfying some finite list of requirements chosen
for $i,\xi$ from the three types
\[
       \delta<\epsilon,\qquad H(z_s(u))<\epsilon,\qquad
                       J_h>c_h-\epsilon\quad(h<i),
                          \qquad \epsilon>0.
\]
For an index $R$ at position $i$ the same requirements
suffice for $J_R(Y)\le c_i+\xi$ for every $Y$
of finite height in the relevant arity.
\end{enumerate}
In the selected system, for each $R$ and
$r_*=r(X_R)$,
\begin{equation}\label{eq:linearmax}
      t_R(Y)+2\beta r_* r(Y)
          \le t_R(X_R)+2\beta r_*^2-\beta(r(Y)-r_*)^2.
\end{equation}
\end{lem}
\begin{proof}
Choose $c_i$ successively. Suppose that all finite
lists of the three types with indices $h<i$ are
satisfiable. Initially use the given exact system,
with zero assigned to every variable. Take the infimum
over the cofinal collection of such lists including
$\delta<1$, of the supremum of $J_i$ under each list. This defines a finite real $c_i$.
Indeed under $\delta<1$ the first objective value is bounded
by $B^2$ and each subsequent one has an upper
bound depending only on the data of the index,
by \eqref{eq:condlip}, \eqref{eq:conddeg} and
the arities. The supremum is nonnegative since
setting $X_R=0$ gives a nonnegative objective value without
affecting any earlier objective value. Indeed an objective
depending on $X_R$ through either of its two expressions would
have strictly more variable occurrences. An earlier objective
therefore keeps every one of its arguments unchanged.

For a finite list $\mathcal L$ of earlier requirements,
adjoin $\delta<1$. Its supremum is at least $c_i$, so
for any $\epsilon>0$ some assignment satisfying the
enlarged list has $J_i>c_i-\epsilon$. This meets any
finite number of new lower bounds by taking the smallest
tolerance. At a limit ordinal a finite list involves
only finitely many earlier indices and has already been
treated. Conversely some list has supremum below
$c_i+\xi$ by the infimum property. These two uses of
the infimum require no attainment at a finite stage. The assertion
about the initial objective value and the upper bounds
in part two follow by construction.

At index $R$ one may test the upper bound against
any $Y$ of finite height. A permutation fixing
the declared supports of $S_0,S_1$ pointwise can
move the rest of a countable support of $Y$ into
the extra countably infinite set. Extend the
resulting injection on the countable union to
a permutation. It preserves the objective at
$Y$ since both expressions $S_0,S_1$ are fixed. Reassigning
this moved subspace to $X_R$ changes no earlier
objective value or flag, proving the uniform assertion.

\paragraph{Realizing all the lower bounds.}
Choose one system and assignment for each finite
list of requirements with arbitrary indices
in the third type. Include also an integer $m\ge1$
in the index and impose $\delta<1/m$. Take an
ultrafilter containing all tails for inclusion of
lists and increase of $m$. This again is countably
incomplete. The finite expressions in the fixed sets of
parameters form a set. For each list one may first
restrict to systems with assignments of least
set-theoretic rank and then apply the axiom of choice.

Use Lemma~\ref{lem:limitmodule} for $\mathcal B$.
In the realized module take only classes with
representatives having a common countable support.
The operations preserve this property by taking
unions and adjoining the finitely many sites of
operator entries. These classes are closed in
rank distance. Indeed the diagonal choice for a
convergent sequence uses at most the countable
union of the supports of its representatives.
Site permutations act on classes term by term,
preserving the operations with relabeled entries.
For finitary permutations this action agrees
with the diagonal $u_g$, by the image identity
in the realization lemma.
The realized module is a vector space over $K$ by
the unital scalar action. Each inclusion $aX_i\subseteq X_i$
for $a\in K$ passes to the class by the same image
identity, so the specified subgroups are $K$-linear.

Define height by \eqref{eq:limminht} using only
these supported representatives. In arity $k$, the
height in a system with error $\delta$ is at least
$-k\delta$. Adding $k\delta$ makes it nonnegative
without changing its limit since $\delta\to0$.
The diagonal argument of Lemma~\ref{lem:r14_minimum}
therefore gives attainment for finite heights and
closedness of sublevels. Indeed the representatives
used in that argument are supported on the countable
union of their individual supports. The limiting
height is nonnegative. The uniform estimate
\eqref{eq:condlip} defines the limiting $V_D$ by
any such representatives. Set $g_D=V_D-H$.
In particular a representative minimizing height
realizes the limiting degree at every twist
simultaneously. On arbitrary supported representatives
one has
\begin{equation}\label{eq:bestrep}
            g_D([Y_i])\ge\lim_{\mathcal U'}g^i_D(Y_i)
\end{equation}
with $\mathcal U'$ denoting this ultrafilter
and allowing $-\infty$ on the right.

For $X,Y$ of finite height use minimizing representatives
on the left in \eqref{eq:condfibre}, taking them
to be zero off a set in the ultrafilter on which
all their heights are finite. Both degrees on the right are bounded above uniformly on a set in
the ultrafilter by \eqref{eq:condlip} and the
error bound. The inequality bounds their sum
from below, so both resulting subspaces have finite height
and the limit inequality follows from
\eqref{eq:bestrep}. Product representatives
give subadditivity of height, and the two
projections give equality as in the proof of
Theorem~\ref{th:infinitesites}. The remaining
degree identities follow from those of the
volumes, and the unit has height zero. Invariance
under permutations holds since the admissible
representatives for the infimum correspond in
both directions.

Retain the rank closure of the finite-height
family. It has the required operations and density.
Graphs of fixed operators are retained. In fact
for any operator $f:0\to E$ the graph equality
gives $H(\Gamma_f)=V_{(0,E)}(\Gamma_f)$ in each system,
uniformly bounded by \eqref{eq:condlip}.
As before, every matrix has some such bound.

For each flag take pointwise classes and then their
left limits. The pointwise classes have height zero
by the requirements and \eqref{eq:bestrep}, so the
left limits do also. The uniform bound passes and
all moments, including the restricted means on supported
classes, pass by the monotone mesh argument of
Theorem~\ref{th:infinitesites}. The action and
generator relations pass by closedness. So does
$\mathcal A$-invariance of each step, first for
pointwise classes by the image identity and then
by continuity at left limits. Each class
has a countable support given by its representative
family. For this support the disjoint action
condition and vanishing of the means away from the support
pass from the individual systems. For any other support use
the last argument in Proposition~\ref{prop:condstart}.
We have obtained an exact system.

\paragraph{Evaluation of expressions.}
For each index take the class of its chosen values,
which has the common declared support. It has finite
height. Indeed along the ultrafilter its objective value is
at least $c_i-1$ at its position $i$, and all terms
in \eqref{eq:lexscore} apart from $g_D$ are bounded
in absolute value for this index. Now
\eqref{eq:bestrep} applies. Each expression evaluated
in the limiting assignment contains the class
of its evaluations. This is equality at a variable
or a graph. At a flag step it follows from the
decreasing order and taking left limits. For the
other operations use monotonicity. All these
classes of evaluations have finite height as
well, since they are obtained from the pointwise
classes by finite operations on the subspaces.

The coefficient $a$ in \eqref{eq:lexscore} is
nonnegative. Thus the inclusions for the expressions $S_0,S_1$,
\eqref{eq:bestrep} for the subspace $X_R$ itself and exact
rank convergence for $X_R$ give a limiting objective value
at least $c_i$. This also holds for the initial objective value
by convergence of moments. All the lower bounds are
therefore satisfied simultaneously. For any $i,\xi$ the
finite list giving its upper bound is now satisfied,
since the error and the step heights vanish and every
earlier value is at least its prescribed value. Letting
$\xi$ decrease to zero gives equality at every index. Comparing with
arbitrary $Y$ and expanding the square in
\eqref{eq:tiltscore} proves \eqref{eq:linearmax}.
\end{proof}

\paragraph{Stability in rank distance.}
In any system with an assignment put $X=X_R$ and
$L(Y)=t_R(Y)+2\beta r(X)r(Y)$, using the expressions from
that assignment. Suppose $J_R(Y)\le J_R(X)+\epsilon$
for every finite-height $Y$. This holds with
$\epsilon=0$ in the selected system, and with
$\epsilon=2\xi$ under the finite conditions in part two
together with $J_R(X)>c_i-\xi$. Then
\begin{equation}\label{eq:linearmaxdistance}
 L(X)-L(Y)\ge
 \tfrac{\beta}{2}\big(\operatorname{dist}(X,Y)^2+
                   (r(X)-r(Y))^2\big)-2\epsilon .
\end{equation}
Indeed \eqref{eq:tiltscore} gives
$L(X)-L(Z)\ge\beta(r(Z)-r(X))^2-\epsilon$.
Apply this to $Z=X+Y$ and $Z=X\cap Y$. By
supermodularity of $L$ the sum of these two deficits
is at most $L(X)-L(Y)$. The two nonnegative increments
$r(X+Y)-r(X)$ and $r(X)-r(X\cap Y)$ sum to the
rank distance and differ by $r(Y)-r(X)$, proving
\eqref{eq:linearmaxdistance}.

In particular, in the selected system $X_R$ is the
unique maximizer of $t_R(Y)-s r(Y)$ at $s=-2\beta r_*$.
The uniqueness proves by induction
that every expression in this particular assignment
has a \emph{finite} support. For an index use the
union of finite supports of the two expressions $S_0,S_1$, since
the objective is invariant under any permutation
fixing that union. The other operations have
the assertion by construction.

\subsection{Variation of the objective values}\label{sec:r15_variance}
\sectionopening{In this subsection, we compare the objective values
before and after passage to successive quotients.
The quadratic term controls the variance of the ranks
in \eqref{eq:variancegain}. We apply this bound in
Lemma~\ref{lem:condinduct}.}

Fix this exact system with its assignment. Use
a subdivision of any modified degree $t$ on a positive arity $n$.
Assign to each index in interval $j$ the subspace
$(X_R)_j$ of Proposition~\ref{prop:condpiece}.
This respects the declared countable support,
by equivariance under permutations. The assigned
values have finite height by the description of
lifts. For every expression $S$,
\[
            (S)_j\subseteq S\text{ evaluated in interval }j .
\]
Indeed the operation $X\mapsto X_j$ preserves
inclusions and commutes with permutations. It
takes intersections into intersections and
inverse images into inverse images by lifting a
representative. It takes an operator graph onto
its induced graph because the moved operator
preserves both endpoints. It gives precisely
the induced flag step or variable at the other
initial cases. This proves the inclusion inductively.

Write $J_{i,j}$ for the objective value in this assignment
on interval $j$ and put
$\Delta r_j=r_j((X_R)_j)-r(X_R)$ for an index
$R$ at position $i$. By \eqref{eq:cutvariation},
\begin{equation}\label{eq:variancegain}
 \begin{split}
 \sum_j p_j(J_{i,j}-c_i)\ \ge\
    &\lambda\sum_{b=0,1} C(X_R,Z_b)\\
    &+\sum_j p_j\big(\beta(\Delta r_j)^2-\mu_j\Delta r_j\big).
 \end{split}
\end{equation}
The tests $Z_b$ and coefficient $\lambda$ here are
those of the subdivision, and $\beta$ is from the index.
Indeed the preceding inclusion for
$S_b\cap f_b^{-1}X_R$ and \eqref{eq:cutrankavg}
give nonnegative changes in the weighted intersection
terms. The linear changes of rank cancel by the
same identity, including the linear term from
expanding the square. Apply \eqref{eq:cutcov} to
the remaining slope term.

We say that the subdivisions for $t$ preserve the $i$-th
objective value if $J_{i,j}$ converges in probability to
$c_i$ as the mesh tends to zero, with probabilities $p_j/n$,
uniformly in the subdivisions. For a finite list, convergence
in probability follows from individual convergence by the union
bound. Suppose all earlier values are preserved. For every $\xi>0$,
Lemma~\ref{lem:condoptimal} and
Lemma~\ref{lem:cutneutral} imply
\[
  \Pr(J_{i,j}>c_i+\xi)\longrightarrow0 .
\]
Indeed each one of the finitely many required
conditions holds with probability tending to one.
The current objective value has a fixed upper bound on these
systems for mesh at most one, even on the exceptional
set, by \eqref{eq:condlip} and \eqref{eq:conddeg}.
Indeed, write $U_j=J_{i,j}-c_i$ and let $M$ be a
common nonnegative upper bound for $U_j$. Then
\[
 \mathbb E[(U_j)_+]\le \xi+M\Pr(U_j>\xi).
\]
Taking the upper limit at fixed $\xi$ and then
letting $\xi$ decrease to zero proves convergence
of the mean positive excess. In particular
\begin{equation}\label{eq:scorelimit}
           \limsup_{\delta\to0}\sum_j p_j(J_{i,j}-c_i)\le0 .
\end{equation}
If the corresponding lower limit is nonnegative,
$\mathbb E|U_j|=2\mathbb E[(U_j)_+]-\mathbb E U_j$
tends to zero as well, giving convergence at $i$.
This argument requires no uniform lower bound on the
objective values. For the first objective value
the weighted change is identically zero by the
moment calculation after \eqref{eq:cutrankavg}.

\begin{lem}\label{lem:condinduct}
At every index $R$ the following assertions hold.
\begin{enumerate}
\item If $C(X_S,Z)=0$ for all strictly earlier
indices $S$, then $C(X_R,Z)\le0$.
\item Suppose the two tests $Z_b$ of a modified degree $t$
satisfy $C(X_S,Z_b)=0$ for all indices up to and
including $R$. Then this modified degree preserves the objective value
of $R$, and
\[
                    C(X_R,Y)=0
\]
for every maximizer $Y$ of $t(Y)-s r(Y)$, for
every real $s$.
\end{enumerate}
\end{lem}
\begin{proof}
Use induction in the stated well order, proving
the first assertion and then the second at each
stage. For the first one take both tests to be
$Z$ of arity $n$ and use the modified degree
$g_0(Y)+2\lambda r(Y\cap Z)$ for any $\lambda>0$.
The case of arity zero is immediate. All earlier
objective values are retained by induction, using
part two at each earlier index. Put $q=r(Z)$.
Here $0\le\mu_j\le 2\lambda$ on every grid.
Indeed $t(Y)\le t(V)=2\lambda q$ and
$t(Y)\le2\lambda r(Y)$ since $g_0(Y)\le0$.
Apply these bounds to the first and last slopes
respectively and use monotonicity.

By telescoping, the weighted mean slope is
$\bar\mu=2\lambda q/n$. Since $\mu_j^2\le 2\lambda\mu_j$,
\[
 \sum_j p_j(\mu_j-\bar\mu)^2
 \le 2\lambda n\bar\mu-n\bar\mu^2
 =4\lambda^2 q(1-q/n).
\]
As $\sum_j p_j\Delta r_j=0$, we can replace $\mu_j$
by $\mu_j-\bar\mu$ in \eqref{eq:variancegain}.
Completing the square gives
\[
 2\lambda C(X_R,Z)\le
 \sum_j p_j(J_{i,j}-c_i)+\frac{\lambda^2}{\beta}q(1-q/n).
\]
Take the upper limit as the mesh tends to zero
at fixed $\lambda$ using \eqref{eq:scorelimit},
then divide by $2\lambda$ and let $\lambda$ decrease
to zero.

For the second assertion all earlier objective values are
again retained, and by induction all maximizers
at all subdivision boundaries have zero covariance with
each earlier $X_S$. The first assertion at $R$
therefore gives nonpositive covariance with $X_R$
at all boundaries. Use \eqref{eq:slopeparts} for
$f(Y)=C(X_R,Y)$. Since $p_j\Delta r_j=\Delta_j f$,
the entire slope term in \eqref{eq:variancegain}
is nonnegative after the minus sign. The test
covariances vanish by assumption. Hence
\[
        0\le\beta\sum_j p_j(\Delta r_j)^2
                  \le\sum_j p_j(J_{i,j}-c_i).
\]
In particular, for $U_j=J_{i,j}-c_i$,
\[
 \mathbb E|U_j|+\beta\mathbb E[(\Delta r_j)^2]
 \le 2\mathbb E[(U_j)_+].
\]
The right side tends uniformly to zero, proving
preservation and vanishing variance. For any prescribed
maximizer $Y$ use subdivisions containing it at arbitrarily
fine mesh. Let $I$ be the final segment of retained intervals
from $Y$ down to zero and put $q=r(Y)$. Then
$\sum_{j\in I}p_j=q$ and telescoping gives
\[
 C(X_R,Y)=\sum_j p_j(\mathbf1_{j\in I}-q/n)\Delta r_j .
\]
Here we subtracted a constant using the zero mean of
$\Delta r_j$. By Cauchy--Schwarz,
\[
 |C(X_R,Y)|^2\le q(1-q/n)\sum_j p_j(\Delta r_j)^2 .
\]
This tends to zero, proving the remaining assertion.
\end{proof}

\subsection{From optimal subspaces to a dense family}\label{sec:r15_dense}
\sectionopening{In this subsection, we first show that the
covariances with all the chosen subspaces vanish.
We then prove their density in the restricted system
of Theorem~\ref{th:condrank}.}

Call $Z$ independent of the chosen subspaces when
$C(X_R,Z)=0$ for every index $R$. This property
holds for every step of every flag. Indeed, by
induction over the indices using the first part of
Lemma~\ref{lem:condinduct}, the covariance with
the current $X_R$ is nonpositive at every step.
The integral is zero by symmetry and
\eqref{eq:biasintegral}. Left continuity therefore
gives equality at every step.

For a matrix $f$ over $K$ and arbitrary $Z,U$,
\begin{equation}\label{eq:covfibre}
 C(X,Z)+C(X,U)\le
             C(X,Z\cap f^{-1}U)+C(X,fZ+U).
\end{equation}
Use the intersection rank argument of
\eqref{eq:biasfibre} with $X^e$ in the first
index and the moved subspaces in the second.
The products of ranks cancel. If $Z,U$ are
independent of the chosen subspaces, then so are both new
subspaces. For each successive index, induction
gives vanishing for the new subspaces at the
earlier indices, hence nonpositivity for each at
the current index by Lemma~\ref{lem:condinduct}.
Their sum is nonnegative by \eqref{eq:covfibre},
so both vanish. This proves closure under images,
inverse images, sums and intersections by using
zero, full spaces and the identity as appropriate.
Independence of the chosen subspaces is also preserved
by permutation of sites, since either argument
of $C$ can separately be moved by a permutation
without changing $C$: use a permutation
on its copy of the sites fixing the other copy.

For a graph of $a\in\mathcal B$ the covariance
with any subspace vanishes. Move the graph and
the subspace apart. The moved operator preserves
the moved subspace. Hence projection to the domain
of the graph identifies the array intersection
with that subspace, preserving its rank. This gives
the assertion since the graph has rank one.

All expressions are now independent of the chosen subspaces by
induction on the expression. The only remaining
case is a variable $X_R$ itself. Its expressions $S_0,S_1$
are independent of the chosen subspaces by induction, hence
so are their images $f_b S_b$. Apply the second
part of Lemma~\ref{lem:condinduct} at every index,
with modified degree $t_R$. Its hypothesis holds at
every index because the two tests are already independent
of \emph{all} the chosen subspaces. By \eqref{eq:linearmax}
we can take $Y=X_R$ at parameter $-2\beta r(X_R)$.
This proves the induction step without assuming
independence of $X_R$ from itself.

In each positive arity take the rank closure of
the values of all expressions. This is also the closure
of the chosen subspaces, and it contains the images
of expressions under matrices over $K$. Indeed let
$Y=fS$ of arity $k$ be such an image. Choose indices
with both expressions equal to $S$, both maps $f$, zero twists,
$w=-a$, $\beta=1$ and $a>0$. By \eqref{eq:tiltscore}
the objective up to an additive constant is
\[
             -H(X)-a\,\operatorname{dist}(X,Y)+r(X)^2 .
\]
Comparing the chosen $X$ with $Y$ gives
$a\operatorname{dist}(X,Y)\le k^2+H(Y)$. Let $a$
increase to infinity. Taking $f=I$ gives the
assertion about the two closures.

Restrict the family once to this closure, retaining
the existing module, degrees and site action.
Intersections, inverse images under matrices
over $K$ and permutations are operations on expressions.
Products follow by taking inverse images under
projections and then intersecting. The image argument
and continuity give closure under images, hence
also under sums.
The operator graphs then supply the operations
over $\mathcal B$ by intersection and projection.
No support condition changes on a retained subspace,
since its stabilizer is unchanged. All flag steps
and operator graphs are expressions. The retained family
is complete by closedness, the height sublevels are
relatively closed, and finite heights are dense
because the expressions have finite height. Thus the restricted family gives
an exact system with the same objective values. In particular
all the upper bounds of Lemma~\ref{lem:condoptimal}
still apply. The arguments for subdivisions and preservation of the values
apply inside this restricted system as well.

\begin{thm}\label{th:condrank}
Assume the hypotheses of Theorem~\ref{th:orthcopies}.
There exists an exact system with $\|z_s\|^2\ge D/100$
for the same $D$, having a dense family
of finite-height subspaces of finite support and
satisfying
\begin{equation}\label{eq:condrank}
     r(X\boxtimes Y)=r(X)r(Y)
               \quad\text{for any disjointly supported }X,Y .
\end{equation}
In positive arity every finite-height $Y$ admits a sequence
of chosen subspaces $X_i$ of finite support such that
\[
 \operatorname{dist}(X_i,Y)\longrightarrow0,\qquad
 H(X_i)\longrightarrow H(Y),\qquad
 g_D(X_i)\longrightarrow g_D(Y)
\]
with degree convergence uniform for $L_D$ in any bounded range.
For every modified degree, the subdivisions preserve
all objective values of the chosen assignment in the
sense of Subsection~\ref{sec:r15_variance}.
\end{thm}
\begin{proof}
Use the restricted system. By independence of the
expressions from the chosen subspaces, their common density and
continuity in both variables, $C(X,Y)=0$ identically.
Now use the definition of $C$ and the second part
of Lemma~\ref{lem:condinduct}. The norm assertion
follows from the first objective value and site symmetry.

For the height assertion let $Y$ have arity $k>0$.
For integers $i>2k$ take an expression $S_i$ within $i^{-2}$
of $Y$ in rank distance. Use the same optimization
as above with $f=I$, $a=i$ and $S=S_i$, and denote
the chosen subspace by $X_i$. Each $X_i$ has finite
support by the uniqueness argument after
\eqref{eq:linearmaxdistance}. The uniform competitor
assertion of Lemma~\ref{lem:condoptimal} in the exact
system allows comparison directly with $Y$ even when
$Y$ is not an expression. Thus
\[
 H(X_i)+i\operatorname{dist}(X_i,S_i)
 \le H(Y)+i\operatorname{dist}(Y,S_i)+r(X_i)^2-r(Y)^2.
\]
Since $|r(X_i)^2-r(Y)^2|\le2k\operatorname{dist}(X_i,Y)$,
the triangle inequality gives
\[
 H(X_i)+(i-2k)\operatorname{dist}(X_i,Y)\le H(Y)+2/i .
\]
Nonnegativity of height first gives convergence in
rank distance. Lower semicontinuity then forces
$H(X_i)\to H(Y)$ and even $i\operatorname{dist}(X_i,Y)\to0$.
Finally \eqref{eq:condlip} gives
\[
 |g_D(X_i)-g_D(Y)|\le
 |H(X_i)-H(Y)|+L_D\operatorname{dist}(X_i,Y).
\]
No bound on the heights of the auxiliary expressions $S_i$
was used.
\end{proof}

For example let $X$ of arity $m$ be supported on
$S$ and have finite height, and let $Y$ be a
finite-height subspace in the other factor supported
off $S$. Equation~\eqref{eq:condrank} imposes no
additional restriction on the heights. To recover
the degree on their array intersection we will
test all the slopes at once.

\section{Products of degrees and upper bounds for slopes}
\label{sec:prodslopes}

\sectionopening{In this section, we derive the degree formula
\eqref{eq:sloproduct} and the bound on quotient slopes in
Theorem~\ref{th:sloproduct} from the system of
Theorem~\ref{th:condrank}. We then obtain the displacement
estimate of Theorem~\ref{th:farflag} under the hypotheses
of Theorem~\ref{th:costvolume}.}

We work in the restricted exact system throughout.
We combine two modified degrees on an array and restrict
their maxima to prescribed intervals of subspaces, up to
an arbitrarily small error.

\subsection{Combining two modified degrees}\label{sec:r15_combined}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:twotilts}
by estimating the first modified degree on each successive
quotient for the second. The bound \eqref{eq:shiftuniform}
is uniform in the added linear term.}

Use a modified degree $u$ on $W^k$ with parameters
$(E,Y_0,Y_1,a,v)$ and a modified degree $t$ on $W^n$ with
parameters $(D,Z_0,Z_1,\lambda,w)$, so for example
$u(X)=g_E(X)+a\sum_b r(X\cap Y_b)+v r(X)$.
For a subspace $U$ on $k$ by $n$ arrays put
\begin{equation}\label{eq:twotilts}
\begin{split}
   (u*t)(U)={}& g_{E\boxplus D}(U)+(v+w)r(U)\\
             &+a\sum_b r(U\cap Y_b^{[1]})
                        +\lambda\sum_b r(U\cap Z_b^{[2]}).
\end{split}
\end{equation}

\begin{prop}\label{prop:twotilts}
Assume the pair $Y_b$ has a support disjoint from
a support of the pair $Z_b$. Suppose $h$ is a real
function on $[-L_t-1,L_t+1]$ satisfying
\[
     u(Y)+\mu r(Y)\le h(\mu)
               \quad\text{for all finite-height }Y
                           \text{ and all such }\mu.
\]
Suppose also $\sum_j p_j h(\mu_j)\le M$ for every
subdivision of $t$ of sufficiently small mesh. Then
\[
                       (u*t)(U)\le M
\]
for every finite-height $U$, with no restriction
on its support.
\end{prop}

\begin{proof}
First replace the two pairs of test subspaces in
\eqref{eq:twotilts} by $Y_b^e$ and $Z_b^o$.
Keep the hypotheses about $u,t$ in the original
system. We will prove the conclusion for this
moved expression for arbitrary, possibly overlapping,
original test subspaces.

Suppose first that the $Y_b$ are values of expressions.
Take a subdivision of $t$ and in each interval use the induced
assignment of \S\ref{sec:extremalranks}. Let $u_j$
be the modified degree with the same data as $u$ using the
values of those expressions in interval $j$. We claim
that for each $\epsilon>0$ the bound
\begin{equation}\label{eq:shiftuniform}
    u_j(Q)+\mu r_j(Q)\le h(\mu)+\epsilon
\end{equation}
holds with probability tending to one, simultaneously
for every finite-height $Q$ in the quotient and
every $\mu$ in the indicated interval.

For the proof take a finite $\eta$-net of shifts $\nu$
in the interval. For each $\nu$ use an optimization index
with the two expressions, identity maps, twists $E$, coefficient
$a$, linear term $v+\nu$ and a common $\beta>0$.
Write $X_\nu$ for its chosen value in the exact
system. Theorem~\ref{th:condrank}, Lemma~\ref{lem:cutneutral}
and the finite upper bound conditions of
Lemma~\ref{lem:condoptimal} show that with probability
tending to one we have for all such $Q,\nu$
\[
 u_j(Q)+\nu r_j(Q)+\beta r_j(Q)^2
     \le u(X_\nu)+\nu r(X_\nu)+\beta r(X_\nu)^2+\xi
\]
for any fixed $\xi>0$. Indeed take the union of the
finite lists of requirements for the net points. Each
requirement fails with probability tending to zero.
For the earlier objectives this uses preservation for
the fixed $t$, and for the step heights it uses
Lemma~\ref{lem:cutneutral}. The competitor clause holds
on the resulting event for all $Q$ at once, without
a union bound over subspaces. For each $\mu$ choose $\nu$ with
$|\nu-\mu|\le\eta$. Using the hypothesis at $X_\nu$
and the shift $\mu$ gives
\[
\begin{split}
 u_j(Q)+\mu r_j(Q)-h(\mu)
 &\le (\mu-\nu)(r_j(Q)-r(X_\nu))\\
 &\quad+\beta(r(X_\nu)^2-r_j(Q)^2)+\xi
 \le k\eta+\beta k^2+\xi .
\end{split}
\]
Indeed both ranks lie in $[0,k]$. Choose the parameters
so that this last bound is at most $\epsilon$.
This proves \eqref{eq:shiftuniform} without comparing
$h$ at two different points.

For the given $U$, the rank identity
\eqref{eq:cutgeneralrank} on $U\cap(Y_b^e)^{[1]}$
and the inclusion for expressions give
\[
 r(U\cap(Y_b^e)^{[1]})\le
     \sum_j p_j r_j(Q_j U\cap Y_{b,j}).
\]
Here $Y_{b,j}$ denotes the value of the expression in interval
$j$. Indeed each class on the left after passage
to the quotient is represented by an element both
in $U$ and in the repetition of $Y_b^e$, hence
belongs to both images and therefore to the
intersection on the right. Apply
\eqref{eq:cutgeneraldeg} and \eqref{eq:cutgeneralrank}
to $U$. It follows that the moved expression is
bounded above by
\[
        \sum_j p_j\big(u_j(Q_jU)+\mu_j r_j(Q_j U)\big).
\]
By \eqref{eq:conddeg} and \eqref{eq:condlip},
each summand in parentheses is at most
$C_0=k(L_E+1+2a+|v|+L_t)$ for mesh at most one,
since $|\mu_j|\le L_t$. Also $h(\mu)\ge0$ by taking
$Y=0$. If the exceptional intervals have probability
$\rho$, their total weight is $n\rho$. Thus the
displayed sum is at most
\[
 \sum_j p_j h(\mu_j)+n\epsilon+n C_0\rho .
\]
First fix $\epsilon$ and the associated net and parameters.
As the mesh tends to zero we have $\rho\to0$, giving
the bound $M+n\epsilon$. Now let $\epsilon$ tend to zero.

For arbitrary test subspaces, approximate each $Y_b$ by
an expression within rank distance $\eta$. In the
hypothesis we can replace $h$ by $h+2a\eta$
and $M$ by $M+2an\eta$. The moved expression changes
by at most $2an\eta$ as well, since each repetition
multiplies rank distance by $n$. Thus the bound before
taking the limit is $M+4an\eta$. The approximants need
no support restriction because their images under $e$
are automatically supported away from the $o$ sites.
Let $\eta$ tend to zero. Finally, for test subspaces with disjoint supports
one permutation agrees with $e$ on the first
support and with $o$ on the second. Use the
moved inequality at the image of $U$ by this
permutation. Invariance proves the proposition.
\end{proof}

\paragraph{A bound from two finite subdivisions.}
For any modified degree $u$ put
$H_u(x)=\max_X(u(X)+x r(X))$. The maximum exists by
\S\ref{sec:r15_slopes}. Let $\mathcal P$ be a subdivision
of $u$ with weights $q_i$, slopes $\nu_i$ and mesh
$\gamma$, and $\mathcal Q$ a subdivision of $t$ with
data $p_j,\mu_j,\delta$. Define
\[
 S(\mathcal P,\mathcal Q)
   =\sum_{i,j}q_i p_j(\nu_i+\mu_j)_+,\qquad
 S_*=\sup_{\mathcal P,\mathcal Q}S(\mathcal P,\mathcal Q).
\]
The supremum is finite since the slopes are bounded
by $L_u,L_t$ and the total weight is $kn$. Under
the disjointness hypothesis of Proposition~\ref{prop:twotilts},
for every finite-height $U$ and every pair of subdivisions we have
\[
 (u*t)(U)\le S_*\le
 S(\mathcal P,\mathcal Q)+\tfrac{kn}{4}(\gamma+\delta).
\]
Indeed by \eqref{eq:sloperamp} at parameter $-\mu_j$,
\[
 0\le \sum_j p_j H_u(\mu_j)-S(\mathcal P,\mathcal Q)
       \le kn\gamma/4.
\]
Letting $\gamma$ decrease to zero shows that
$\sum_j p_j H_u(\mu_j)$ is at most $S_*$ for every $\mathcal Q$.
Apply the proposition with $h=H_u$ and $M=S_*$.
For the other inequality, take arbitrary subdivisions
$\mathcal P',\mathcal Q'$. Keeping $\mathcal Q'$ fixed
and using the last estimate twice gives
\[
 S(\mathcal P',\mathcal Q')
 \le S(\mathcal P,\mathcal Q')+kn\gamma/4.
\]
Interchanging the roles of the factors gives
$S(\mathcal P,\mathcal Q')\le
 S(\mathcal P,\mathcal Q)+kn\delta/4$.
Take the supremum over the primed subdivisions.
Thus the limiting bound is symmetric in the two factors
and independent of the choices at ties.

\subsection{Restricting the maximum to an interval of subspaces}\label{sec:r15_interval}
\sectionopening{In this subsection, we show how a large coefficient
$A$ restricts the maximization to $P\subseteq Z\subseteq Q$.
Lemma~\ref{lem:sloclip} gives the required uniformity for
bounded shifts in Lemma~\ref{lem:sloapprox}.}

Let $d=g_E$ on an arity $k$. For $P\subseteq Q$ of
finite height, put
\[
 \mathcal L_{P,Q;A}^d(U)
       =d(U)+A\big(r(U\cap P)+r(U\cap Q)-r(U)\big).
\]
We use two consequences of the upper semicontinuity
proved above. At a fixed finite-height $X$ and
any $\epsilon>0$ there is a constant $C\ge0$ with
\begin{equation}\label{eq:slolocal}
            d(Y)\le d(X)+C\operatorname{dist}(X,Y)+\epsilon
                     \qquad\text{for all }Y .
\end{equation}
Indeed choose $\delta>0$ so that $d(Y)\le d(X)+\epsilon$
for $\operatorname{dist}(X,Y)<\delta$. If $M$ is a finite
upper bound for $d$, then $C=(M-d(X))/\delta$ works on
the complement of this ball as well.

\begin{lem}\label{lem:sloclip}
Given $R>0$ and $\epsilon>0$, for all sufficiently
large $A$ and $|\mu|\le R$, every finite-height $U$
satisfies, with $Z=(U\cap Q)+P$,
\[
   \mathcal L_{P,Q;A}^d(U)+\mu r(U)
        \le A r(P)+d(Z)+\mu r(Z)+\epsilon .
\]
For fixed $P,Q$ the threshold for $A$ can be taken
uniform over all twists with $L_E\le L$ for any fixed
$L\ge0$.
\end{lem}
\begin{proof}
Write $\delta_1=r(U+Q)-r(Q)$ and
$\delta_2=r(P)-r(U\cap P)$. Then $r(U)-r(Z)=
\delta_1-\delta_2$, and the coefficient of $A$
on the left is $r(P)-\delta_1-\delta_2$.
Supermodularity first against $Q$ and then
against $P$ gives
\[
 d(U)-d(Z)\le d(U+Q)-d(Q)+d(U\cap P)-d(P).
\]
Apply \eqref{eq:slolocal} at $Q,P$ for the zero-twist
degree $g_0=-H$, each with error $\epsilon/2$.
Let $C$ be the larger constant. Adding the volume
differences introduces an error of at most $L(\delta_1+\delta_2)$
by \eqref{eq:condlip}, since the distances to $Q,P$
are exactly $\delta_1,\delta_2$. Put $A_0=C+L+R$.
As $|\mu(r(U)-r(Z))|\le R(\delta_1+\delta_2)$, we get
\begin{equation}\label{eq:clipremainder}
\begin{split}
 \mathcal L_{P,Q;A}^d(U)+\mu r(U)-A r(P)
 &\le d(Z)+\mu r(Z)+\epsilon\\
 &\quad -(A-A_0)(\delta_1+\delta_2).
\end{split}
\end{equation}
This proves the assertion for $A\ge A_0$.
\end{proof}

\paragraph{Distance to the interval.}
The sum $\delta_1+\delta_2$ is the rank distance
from $U$ to the interval $[P,Q]$. Indeed for every
$V$ in the interval we have
\[
 r(U+V)-r(U)\ge r(U+P)-r(U)=\delta_2,\qquad
 r(U)-r(U\cap V)\ge r(U)-r(U\cap Q)=\delta_1.
\]
Both are equalities at $Z$, since $U+Z=U+P$
and $U\cap Z=U\cap Q$. In particular the objective
on the left of \eqref{eq:clipremainder} is exactly
$d(U)+\mu r(U)$ minus $A$ times this distance.

The restricted maximum of $d(V)+\mu r(V)$ exists
by the summable-deficit proof in \S\ref{sec:r15_slopes}.
The interval is closed, contains $P$ of finite height
and is stable under sums and intersections. Write $M_{E,\mu}$
for the restricted maximum. The unrestricted maximum of the left
side of \eqref{eq:clipremainder} exists by the same
argument for modified degrees with $A\ge0$. It lies
between $M_{E,\mu}$ and $M_{E,\mu}+\epsilon$ for
$A\ge A_0$. Moreover, if $U$ is within $\tau\ge0$
of this unrestricted maximum in objective value, then
\[
 0\le M_{E,\mu}-d(Z)-\mu r(Z)
       +(A-A_0)\operatorname{dist}(U,Z)\le\epsilon+\tau .
\]
For $A\to\infty$ and $\tau\to0$ this implies
$A\operatorname{dist}(U,Z)\to0$ uniformly for the
indicated twists and shifts. Indeed first fix
$\epsilon$, use $A\ge2A_0$, and then let $\epsilon$
decrease to zero.

\subsection{The degree of the corner and the quotient bound}\label{sec:r15_corner}
\sectionopening{In this subsection, we compute the degree of
$C_0=Y'\boxtimes X+Y\boxtimes X'$ and bound the slopes
above $C_0$. Lemma~\ref{lem:sloapprox} allows an error
$m$ in each slope inequality. At $V=C_0$ the slopes drop
out, giving the degree identities of Theorem~\ref{th:sloproduct}.}

Consider finite-height subspaces
\[
       Y'\subseteq Y\subseteq W^k,\qquad
       X'\subseteq X\subseteq W^n
\]
with disjoint supports for the two pairs. We assume
$k,n>0$, since the assertions are trivial otherwise.
In this subsection abbreviate
\[
\begin{gathered}
 d=g_E,\quad e_0=g_D,\quad g=g_{E\boxplus D},\\
 p=r(Y'),\quad q=r(Y)-p,\quad s=r(X'),\quad x=r(X),\\
 F=d(Y'),\quad G=d(Y)-F,\quad H=e_0(X'),\quad J=e_0(W^n).
\end{gathered}
\]
Write
\[
 C_0=Y'\boxtimes X+Y\boxtimes X'.
\]
The two summands intersect in $Y'\boxtimes X'$, so
\eqref{eq:condrank} gives $r(C_0)=px+qs$.

\begin{lem}\label{lem:sloapprox}
Suppose $m\ge0$ and that, on the respective intervals,
\begin{align}
 d(Z)&\le F+b(r(Z)-p)+m
             &&(Y'\subseteq Z\subseteq Y),\label{eq:slofirst}\\
 e_0(Z)&\le H+a(r(Z)-s)+m
             &&(X'\subseteq Z\subseteq X).\label{eq:slosecond}
\end{align}
Then for $C_0\subseteq V\subseteq Y\boxtimes X$,
\begin{equation}\label{eq:sloapprox}
\begin{split}
       g(V)\le{}&g(Y'\boxtimes X)+qH+Gs\\
             &+(a+b)(r(V)-px-qs)+(n+q-s)m .
\end{split}
\end{equation}
\end{lem}

\begin{proof}
If $V$ has infinite height, then $g(V)=-\infty$.
Suppose henceforth that $V$ has finite height. If $q=0$, then
$Y'=Y$ and $V=Y'\boxtimes X$, giving the claim.
Suppose $q>0$ and fix $\epsilon>0$. Set
\[
        \Delta=bq+m-G\ge0,\qquad u_0=\Delta/B ,
\]
where $B>0$ is so large that $u_0\le q$ and that
$B-b$ is at least the constant of \eqref{eq:slolocal}
at $Y$ for this $\epsilon$. For $Z$ in the first
interval and $z=r(Z)-p$ we have both
\[
 d(Z)-F\le bz+m,\qquad
 d(Z)-F\le G+(B-b)(q-z)+\epsilon .
\]
Consequently
\begin{equation}\label{eq:slobend}
     d(Z)-F\le bz+m-B(z-q+u_0)_++\epsilon .
\end{equation}
For $z\le q-u_0$ this is the first bound with error
$\epsilon$. For $z\ge q-u_0$, substituting $Bu_0=bq+m-G$
recovers the second bound. In particular the value at $q$
is bounded by $G+\epsilon$ even if \eqref{eq:slofirst}
is strict at $Y$.

Use the two modified degrees
\[
        u=\mathcal L^d_{Y',Y;A},\qquad
        t=\mathcal L^{e_0}_{X',X;T}-(a+b)r .
\]
Choose $T$ large enough in Lemma~\ref{lem:sloclip}
for both shifts $-a,-a-B$, and \emph{then} $A$
large enough there for $|\mu|\le L_t+1$. Use
error $\epsilon$ in both choices. In
Proposition~\ref{prop:twotilts} we can take
\[
 \begin{split}
 h(\mu)={}&Ap+F+p\mu+m+2\epsilon\\
        &+(q-u_0)(\mu+b)_+ +u_0(\mu+b-B)_+.
 \end{split}
\]
Indeed after applying Lemma~\ref{lem:sloclip} to
the first factor and \eqref{eq:slobend}, we need
only bound $(\mu+b)z-B(z-q+u_0)_+$ on $[0,q]$.
The two successive slopes are $\mu+b,\mu+b-B$
on intervals of lengths $q-u_0,u_0$ respectively.
Since the slopes decrease, a maximum is obtained
by traversing just the initial intervals with positive
slope. This gives the asserted bound, including when
one interval has zero length.

For $\ell=0,B$ we have on every subdivision
\[
 \begin{split}
    \sum_j p_j(\mu_j+b-\ell)_+
       &\le \max_Z \big(t(Z)+(b-\ell)r(Z)\big)\\
       &\le (T-a-\ell)s+H+m+\epsilon .
 \end{split}
\]
The first inequality is \eqref{eq:sloperamp}.
For the second, use the choice of $T$ to restrict
to the second interval with error $\epsilon$ after
adding $Ts$. There \eqref{eq:slosecond} gives
$e_0(Z)-(a+\ell)r(Z)\le H+m-(a+\ell)s$
since $\ell\ge0$. As
$\sum p_j\mu_j=t(W^n)=J+T(x+s-n)-(a+b)n$,
Proposition~\ref{prop:twotilts} gives for every
finite-height $U$
\begin{align*}
 (u*t)(U)\le{}&n(Ap+F+m+2\epsilon)\\
     &+p\big(J+T(x+s-n)-(a+b)n\big)\\
     &+q\big((T-a)s+H+m+\epsilon\big)-\Delta s .
\end{align*}

Now take $U=V+(Y')^{[1]}$. We have
\[
 \begin{gathered}
  V\cap(Y')^{[1]}=Y'\boxtimes X,\qquad
  r(U)=pn+r(V)-px,\qquad U\subseteq Y^{[1]},\\
  U\cap X^{[2]}=V,\qquad
  U\cap(X')^{[2]}=Y\boxtimes X'.
 \end{gathered}
\]
For the first identity use both inclusions for
$V$. For the penultimate identity subtract the
$V$ component of an element of the intersection.
The remainder is in $Y'\boxtimes X\subseteq V$.
For the last use $U\subseteq Y^{[1]}$ and
$U\supseteq C_0$.

By additivity and translation,
$g((Y')^{[1]})=nF+pJ$ since
$J=\sum_i\partial D_i$. Supermodularity yields
$g(U)\ge g(V)+nF+pJ-g(Y'\boxtimes X)$.
Inserting these formulas into \eqref{eq:twotilts}
gives the lower bound
\begin{align*}
 (u*t)(U)\ge{}&g(V)-g(Y'\boxtimes X)+nF+pJ+Apn\\
       &+T\big(qs+p(s+x-n)\big)-(a+b)(pn+r(V)-px).
\end{align*}
The $T$ coefficient in the upper bound is
$p(x+s-n)+qs$, exactly the one in the lower bound.
The terms $Apn+nF+pJ-(a+b)pn$ also cancel, leaving
\[
 g(V)-g(Y'\boxtimes X)
 \le qH+(a+b)(r(V)-px)-aqs-\Delta s
       +(n+q)m+(2n+q)\epsilon .
\]
The remaining term $-aqs-\Delta s$ equals
$-(a+b)qs-ms+Gs$. Hence the claimed estimate
holds with additional error $(2n+q)\epsilon$.
Let $\epsilon$ tend to zero. Although $B,T,A$ were chosen
successively in terms of $\epsilon$, none occurs in this
last error bound.
\end{proof}

\begin{thm}\label{th:sloproduct}
In the exact system of Theorem~\ref{th:condrank},
with the notation and disjoint supports just specified,
\begin{align}
    g(Y\boxtimes X)&=x d(Y)+(p+q)e_0(X),\label{eq:sloproduct}\\
    g(C_0)&=g(Y'\boxtimes X)+g(Y\boxtimes X')
                              -g(Y'\boxtimes X').\label{eq:slocorner}
\end{align}
If the upper slope bounds \eqref{eq:slofirst}
and \eqref{eq:slosecond} hold with $m=0$, then
every $C_0\subseteq V\subseteq Y\boxtimes X$
satisfies
\[
       g(V)-g(C_0)\le (a+b)(r(V)-r(C_0)).
\]
\end{thm}
\begin{proof}
For every $m>0$ one can choose $a,b$ satisfying
the two bounds with that error by using
\eqref{eq:slolocal} at $X',Y'$. Apply
Lemma~\ref{lem:sloapprox} with $V=C_0$. The term
with $a+b$ vanishes, so letting $m$ go to zero
gives
\begin{equation}\label{eq:slouppercorner}
          g(C_0)\le g(Y'\boxtimes X)+qH+Gs .
\end{equation}

Use \eqref{eq:slouppercorner} first with pairs
$(0,Y)$ and $(X,W^n)$ to get
$g(Y\boxtimes X)\le r(Y)e_0(X)+x d(Y)$.
Next use $(Y,W^k)$ and $(X,W^n)$. The result is
\[
 \begin{split}
   g(Y^{[1]}+X^{[2]})\le{}&g(Y^{[1]})
                  +(k-r(Y))e_0(X)\\
                         &+(d(W^k)-d(Y))x .
 \end{split}
\]
Supermodularity bounds the left side below by
$g(Y^{[1]})+g(X^{[2]})-g(Y\boxtimes X)$.
Since $g(X^{[2]})=k e_0(X)+x d(W^k)$, comparison
gives the reverse product inequality, proving
\eqref{eq:sloproduct}.

It follows that $qH+Gs=g(Y\boxtimes X')-
g(Y'\boxtimes X')$. Thus \eqref{eq:slouppercorner}
and supermodularity for the two summands of $C_0$
give equality \eqref{eq:slocorner}. Finally take
$m=0$ in Lemma~\ref{lem:sloapprox} to get the
slope assertion.
\end{proof}

\paragraph{Several slope bounds on the first interval.}
The same argument allows a concave piecewise linear
upper bound $\phi$ on $[0,q]$, with $q>0$.
Suppose $d(Z)-F\le\phi(r(Z)-p)$ throughout
$[Y',Y]$. Let $c_i$ be the successive slopes on
segments of lengths $l_i$ and put
\[
 M(\nu)=\max_{X'\subseteq Z\subseteq X}
       \{e_0(Z)-H+\nu(r(Z)-s)\}.
\]
This maximum exists by the closed interval argument
of \S\ref{sec:r15_interval}. For any real $w$ and
$C_0\subseteq V\subseteq Y\boxtimes X$ we have
\begin{equation}\label{eq:cornerpolygon}
\begin{split}
 g(V)-g(C_0)-w(r(V)-r(C_0))
 \le{}&(n-s)\phi(0)+s(\phi(q)-G)\\
      &+\sum_i l_i M(c_i-w).
\end{split}
\end{equation}
In particular both endpoint errors disappear when the
upper bound agrees with the degree differences at the
two endpoints.

To prove this, take $V$ of finite height and replace
$a+b$ by $w$ in the two modified degrees of
Lemma~\ref{lem:sloapprox}. Choose $T$ for the finitely
many shifts $c_i-w$ in Lemma~\ref{lem:sloclip},
then $A$ for $|\mu|\le L_t+1$, with error $\epsilon$
in each application. Now the upper bound for the
first maximum is
\[
 Ap+F+p\mu+\phi(0)+\epsilon+\sum_i l_i(\mu+c_i)_+ ,
\]
by summing the positive slopes of $\phi(z)+\mu z$.
For the second maximum at shift $c_i$ we have
\[
 \max_Z(t(Z)+c_i r(Z))
 \le Ts+H+(c_i-w)s+M(c_i-w)+\epsilon .
\]
Using \eqref{eq:sloperamp} and Proposition~\ref{prop:twotilts}
as before, and comparing at $U=V+(Y')^{[1]}$, gives
\[
\begin{split}
 g(V)-g(Y'\boxtimes X)
 \le{}&w(r(V)-px-qs)+qH+n\phi(0)\\
 &+s\sum_i l_i c_i+\sum_i l_i M(c_i-w)+(n+q)\epsilon .
\end{split}
\]
Use $\sum_i l_i c_i=\phi(q)-\phi(0)$,
$g(C_0)-g(Y'\boxtimes X)=qH+Gs$ and let
$\epsilon$ decrease to zero. This proves
\eqref{eq:cornerpolygon}.
\subsection{Matrix actions and changes of coordinates}\label{sec:r15_actions}
\sectionopening{In this subsection, we construct neutral
isomorphisms by matrix units and approximate the action
of a permutation on specified subspaces. These arguments
are used in Proposition~\ref{prop:polposition}.
Theorem~\ref{th:farflag} describes the resulting flag and
its displacement.}

Call a specified subspace
\emph{neutral} when its height is zero. This
condition is closed, is preserved by products,
and is preserved by taking images and inverse
images by matrices with weak bound zero.
Indeed use \eqref{eq:condfibre} at zero twists
with $Y=0$ for images and $X$ the full source for
inverse images. Both heights on the right must vanish
when the two spaces on the left are neutral. Sums and
intersections are included. Constancy in
\S\ref{sec:orthcopies} requires also invariance
under $\mathcal A$.

The system constructed above has the following
three properties.
\begin{enumerate}
\item For every finite nonempty $I$ there is
a neutral $Q\subseteq W$ and a $K$-linear
isomorphism $Q^I\to W$ with neutral graph.
\item For $g$ a permutation of $\Omega$ fixing
a countable $R$ pointwise, any specified $X$
and $\epsilon>0$, some automorphism of $W$ with
neutral graph supported off $R$ sends $X$ by
diagonal action to within rank distance $\epsilon$
of $gX$. For finitary $g$ we can obtain equality.
\item One may use a varying family of matrix sizes
and copies in the kernel action, as detailed below.
\end{enumerate}

To prove the first assertion, at one site identify
$[m]$ with $I\times [m/|I|]$ for all sufficiently
large indices of the ultrafilter. This is possible
since $m=n!$. Let $E_{ij}$ be the elementary matrix
in the first index repeated over the second. Initial
values can be taken zero. These are admissible
kernels with weak bound zero. In $\mathcal A$,
\[
      \sum_i E_{ii}=1,\qquad E_{ij}E_{kl}=\mathbf1_{j=k}E_{il}.
\]
Fix $o\in I$ and put $Q=E_{oo}W$. The mutually
inverse maps are
\[
   (x_i)\longmapsto\sum_i E_{io}x_i,\qquad
   w\longmapsto (E_{oi}w)_i,
\]
by the two identities. The graph of the latter
is neutral by \eqref{eq:condfibre} at zero twists
applied to the graph map and its projection.
Swapping the source and target blocks gives the graph
of the first map, still neutral. Projecting this graph
bijectively to each side gives $|I|r(Q)=r(W)=1$ by
rank exactness. All these choices can be made at any
prescribed site.

For the second assertion use $u_g$ if $g$ is
finitary. Its graph has height zero and is supported
on the finite set of moved sites. In general, choose
$Y$ of finite support within $\epsilon/2$ of $X$
by Theorem~\ref{th:condrank}. Extend the restriction
of $g$ to this finite support by a finitary $h$
fixing $R$ pointwise. This is possible by completing
the partial bijection off $R$ on the union of its
domain and image. Since $u_hY=gY$ and the actions
preserve distance,
\[
 \operatorname{dist}(u_hX,gX)
 \le \operatorname{dist}(u_hX,u_hY)+\operatorname{dist}(gY,gX)
 =2\operatorname{dist}(X,Y)<\epsilon .
\]
For finitely many $X$ the same $h$ works, by using the
union of the supports of their approximants. More generally
the approximation holds uniformly on any totally bounded
family in a fixed arity, and $g$ can even be an injection
fixing $R$ pointwise. Indeed such an injection acts
isometrically on subspaces by extending it on the union
of the two countable supports being compared. Choose a
finite $\epsilon/4$-net within the family, and approximate
each member of the net within $\epsilon/4$ by a subspace
of finite support. The same finite extension argument
applies since $g$ maps the complement of $R$ into itself.
Every member of the family is now within $\epsilon/2$
of an approximant on which the two actions agree, giving
the desired estimate. This includes the entire range
of any one flag, since the rank distance between nested
steps is the absolute difference of their ranks.

For the third assertion fix a finite set $I$ of
sites and for each $n$ an injection
\[
            j_n:\iota_n\times C_n\hookrightarrow[m_n]^I .
\]
For a square matrix $a_n$ on $\iota_n$ use the kernel
on $I$ with entries
\[
        K_n(j_n(u,c),j_n(v,c))=a_n(u,v)
\]
and zero in all other positions. We call the data
$(I,j_n)$ a chart. As always extend by the identity
outside $I$. The estimates \eqref{eq:infadm} and
\eqref{eq:infweak} for $a_n$ hold also for $K_n$.
Consequently an admissible sequence acts on $W$
with a finite-height graph supported on $I$. For
each weak bound $E$ the graph has degree zero
with twists $(0,E)$, by the graph identity at
the full domain. The place vectors in $\mathcal D$
have degree one and distinct ones have meet zero.

This construction respects equality along the
ultrafilter and addition within the chart. For
finite $\iota_n$ it respects multiplication there,
since the intermediate index has to belong to
the same copy. The identity matrix acts via the
projection on the used configurations. For the
one-element chart at no sites this gives the
global identity. On two disjoint sets of sites
the product of the actions is that of the Kronecker
product on the product chart. Indeed the intermediate
configuration is fixed by the respective identity
conditions on the other set, and the two entries
multiply. Under a site permutation the graph is
carried to the graph given by relabeling the
chart. This follows from the action on $\mathcal B$
and its graphs, or by first matching the permutation
on $I$ by a finitary permutation.

\paragraph{Rank of the chart projection.}
For any sets $D_n\subseteq[m_n]^I$ let $P_D$ be
the kernel of diagonal projection onto $D_n$. Then
\begin{equation}\label{eq:chartdensity}
 r(P_D W)=\lim_{\mathcal U}\frac{|D_n|}{m_n^{|I|}} .
\end{equation}
In particular the identity of the chart has image rank
given by this formula with $D_n$ the image of $j_n$.
Both the projection and its complementary projection
have neutral graphs by their zero weak bounds.

To prove the formula we may adjoin a fresh site with
the identity action, repeating $D_n$ along it. This
preserves both sides and allows us to assume $I\ne
\varnothing$. Fix a positive integer $b$. For $n\ge b$
partition the configurations into $b$ equal blocks,
possible because $b$ divides $n!$. Permutations of
configurations have admissible permutation matrices
with admissible inverses. Hence the block projections
have images of equal rank by conjugation. Their images
sum directly to $W$ since the projections are pairwise
orthogonal idempotents summing to the identity. Rank
exactness of addition on their product gives rank $1/b$
for each. All these identities need hold only along
$\mathcal U$.

Write $\alpha$ for the limit in \eqref{eq:chartdensity}.
If $0\le a\le b$ is an integer with $a/b<\alpha$, on
a set in $\mathcal U$ a permutation carries the first
$a$ blocks into $D_n$. The conjugated projection has
image contained in $P_DW$, giving $a/b\le r(P_DW)$.
For $a/b>\alpha$ interchange the roles of the two
sets to get the opposite inequality. Rational approximation
and $0\le r(P_DW)\le1$ give the formula, including the
endpoints. In particular a chart of limiting density
zero acts by zero, since each of its operators factors
through its identity projection and rank separates
subspaces.

\begin{thm}\label{th:farflag}
Let $c,Z,j,J_1,T$ satisfy the hypotheses of
Theorem~\ref{th:costvolume}, and let $K$ be any
number field. There is a ranked module over
$\mathcal B$ having the exact degree, support,
product and slope properties proved above and
the three properties of this subsection. On the
power indexed by $J_1$ there is a bounded flag
$y$ with constant steps satisfying
\eqref{eq:flagacts} for $T$ and
\begin{equation}\label{eq:slodisp}
      d(y^{[1]},y^{[2]})^2\ge\frac{c^3}{28800}\,2^j .
\end{equation}
\end{thm}
\begin{proof}
Under the hypotheses of Theorem~\ref{th:costvolume},
Theorem~\ref{th:infinitesites} supplies the flags on all
tensor powers required in Theorem~\ref{th:orthcopies},
with $D=c^3 2^j/576$. Pass to the exact system of
Theorem~\ref{th:condrank} and apply Theorem~\ref{th:sloproduct}.
Set $y=z_s$ for one site $s$. Its steps have height
zero by exactness and are invariant under
$\mathcal A$. The mean of the first repetition
on the second repetition at $t$ is
$b_s(z_s(t))\le0$ by \eqref{eq:condbias}.
The total mean vanishes, so integration gives
$\langle y^{[1]},y^{[2]}\rangle\le0$. Therefore
\[
      d(y^{[1]},y^{[2]})^2\ge 2\|z_s\|^2
           \ge 2D/100,\qquad D=c^3 2^j/576 .
\]
All squared distances are normalized by the rank of the
ambient power as in \S\ref{sec:orthcopies}.
\end{proof}

Theorem~\ref{th:farflag} assumes Hypothesis~\ref{hyp:bitprice}
through Theorem~\ref{th:costvolume}. For the conditional
derivations of that hypothesis see Theorem~\ref{th:crossbridge}
and Corollary~\ref{cor:r13_constant}.

\section{Neutral complements by polynomial evaluation}
\label{sec:neutralcomplement}

\sectionopening{In this section, we use polynomial evaluation
to construct a common neutral complement in
Theorem~\ref{th:polcommon}. Proposition~\ref{prop:polquot}
then transfers the matrix estimates on a subquotient
to the original module. Corollary~\ref{cor:polwindow}
allows us to do this for an integral of flags in
Section~\ref{sec:simcubes}.}

We work in the system just obtained. The splittings
we need must have graphs of height zero.

We use the following conventions. For neutral
subspaces $X,Y$, possibly in different powers of
$W$, call a $K$-linear map $X\to Y$ neutral if its
graph is neutral. Such maps have neutral kernels
and images, and transport neutral subspaces to
neutral subspaces by image and inverse image.
Indeed each operation uses only products, intersections
and coordinate projections. The same argument
works with \emph{specified} in place of neutral.
A graph transports rank under a bijection by rank
exactness for its two projections. Restricting to
a neutral subspace, composing neutral maps and
taking their direct sums give neutral maps by
the same operations. Inverting a bijection simply
interchanges the coordinates of the graph.

\subsection{The rank of an interpolation space}\label{sec:r15_interpolation}
\sectionopening{In this subsection, we compute the normalized
rank of the coefficient space cut out by evaluation
conditions. Lemma~\ref{lem:polbinom} expresses it as
a binomial expectation using the independence formula
\eqref{eq:condrank}.}

Fix $l\ge1$ and let $X_1,\ldots,X_n\subseteq W^l$
have ranks $lp_i$, $0\le p_i\le1$, on pairwise disjoint
countable supports. On arrays with $n$ indices of
size $l$, write $X_i^{[i]}$ for the condition that
each line in direction $i$ belongs to $X_i$. Set
$V_n=W^{[l]^n}$, including $V_0=W$. Take distinct
rational numbers $a_1,\ldots,a_n$. For $k\ge0$
consider polynomials
\[
              P(t)=\sum_{h=0}^{k-1} v_h t^h,
                        \qquad v_h\in V_n .
\]
For $k=0$ this denotes just the zero polynomial.
Write $F_{n,k}\subseteq V_n^k$ for the coefficients
satisfying $P(a_i)\in X_i^{[i]}$ for every $i$.
These are specified subspaces supported on the
union of the given supports.

\begin{lem}\label{lem:polbinom}
Let $N_n$ count successes in $n$ independent trials
with success probabilities $1-p_i$. Then
\[
                r(F_{n,k})/l^n=\mathbb E (k-N_n)_+ .
\]
For $p_i=p$ this is the binomial law with parameters
$n,1-p$. At any additional rational point $a$ distinct
from the $a_i$, evaluation on $F_{n,k}$ has image of
rank $l^n\Pr(N_n<k)$.
\end{lem}
\begin{proof}
With no conditions the normalized rank is $k$, and
for $k=0$ it is zero. For $n,k\ge1$, first impose
the first $n-1$ conditions. At each value of the last
index this gives $F_{n-1,k}$ separately. Evaluate
at $a_n$ on $F_{n-1,k}$. Its kernel consists of the
polynomials $(t-a_n)Q$ whose coefficient tuple
for $Q$ belongs to $F_{n-1,k-1}$. Indeed division by this monic
factor and multiplication by it are inverse scalar
linear maps between the two coefficient spaces.
The earlier conditions are equivalent because
$P(a_i)=(a_i-a_n)Q(a_i)$ with $a_i-a_n\ne0$ for
$i<n$. This includes $k=1$, when the kernel is zero.

Write $H\subseteq V_{n-1}$ for the image of this
evaluation. Its support lies in the union of the
first $n-1$ supports. In $V_n$ the new condition
therefore restricts the repeated image to
$H\boxtimes X_n$, of rank $lp_n\,r(H)$ by
\eqref{eq:condrank}. Every element of this intersection
lifts by choosing one preimage for each last index.
The evaluation kernel occurs $l$ times, so
\[
 r(F_{n,k})=l\,r(F_{n-1,k-1})+lp_n\,r(H),\qquad
 r(H)=r(F_{n-1,k})-r(F_{n-1,k-1}).
\]
Thus, writing $f_{n,k}=r(F_{n,k})/l^n$, we have
\[
          f_{n,k}=p_n f_{n-1,k}+(1-p_n) f_{n-1,k-1}.
\]
Conditioning on the last trial gives precisely this
recursion with the stated initial values. At a fresh
point $a$, for $k\ge1$ the same division identifies
the evaluation kernel with $F_{n,k-1}$. The normalized
image rank is therefore the expectation of
$(k-N_n)_+-(k-1-N_n)_+=\mathbf1_{N_n<k}$.
For $k=0$ both sides vanish.
\end{proof}

\subsection{Simultaneous approximation}\label{sec:r15_approximation}
\sectionopening{In this subsection, we use \eqref{eq:polvariance}
to construct a neutral subspace of nearly prescribed
rank and nearly minimal intersections with a finite
family. Proposition~\ref{prop:polposition} is the
approximation used in Theorem~\ref{th:polcommon}.}

\begin{prop}\label{prop:polposition}
For any totally bounded family of specified $X\subseteq W^l$
in rank distance, in particular any finite family,
and any $\epsilon>0$, one can choose nested neutral
subspaces $P=P(t)\subseteq W^l$, increasing in $t\in[0,l]$, with
\[
        |r(P)-t|\le\epsilon,\qquad
        r(P\cap X)\le(t+r(X)-l)_++\epsilon
\]
for every member of the family. No height condition
is required on the given subspaces. More precisely, for
any integer $n\ge\max\{1,l/\epsilon,l^2/(4\epsilon^2)\}$
we may take $r(P(t))=(l/n)\lfloor nt/l\rfloor$ for $l>0$.
For $l=0$ take $P(0)=0$ throughout.
\end{prop}
\begin{proof}
Assume $l>0$. Choose a finite $\epsilon/8$-net within the family
and first consider only the members of this net. Fix $n$
as above and put $k=\lfloor nt/l\rfloor$. Let
$U\subseteq V_n^n$ be the image of evaluation
at $a_1,\ldots,a_n$ of all polynomials of degree
less than $k$ as above. The scalar matrix has a
left inverse on coefficients by interpolation at
the first $k$ points, using the usual polynomials
$\prod_{h\ne j,\, h\le k}(t-a_h)/(a_j-a_h)$.
Thus $U$ is neutral of rank $kl^n$ by rank exactness
and the zero weak bound of scalar matrices. At $k=0$
take $U=0$. These spaces are nested as $k$ increases.

Move the countable union of the supports of the net to
$n$ pairwise disjoint copies by permutations $g_i$.
Indeed choose disjoint sets of the required cardinality
and extend each bijection by matching the complements.
For each net member $X$ let $X_i=g_i X$ and
$p=r(X)/l$. The intersection of $U$ with the
product of the $X_i^{[i]}$ in the respective evaluation factors
has rank $r(F_{n,k})$. By Lemma~\ref{lem:polbinom},
\begin{equation}\label{eq:polvariance}
 \frac{r(F_{n,k})}{nl^n}
   \le \left(\frac{k}{n}-(1-p)\right)_+
                         +\frac{1}{4\sqrt n}.
\end{equation}
Indeed put $D=n(1-p)-N_n$. The increase over the
positive part at the mean, before division by $n$,
is at most $\mathbb E[D_+]$ by subadditivity. Since
$\mathbb E D=0$, independence and Cauchy--Schwarz give
\[
 \mathbb E[D_+]=\tfrac12\mathbb E|D|
       \le \tfrac12\sqrt{np(1-p)}\le \tfrac14\sqrt n .
\]

Set $\eta=\epsilon/4$. By \S\ref{sec:r15_actions}
choose finitary $h_i$ with
$\operatorname{dist}(h_i X,g_i X)<\eta$ for all
net members $X$ simultaneously. These choices are
independent of $k$. Replacing $X_i$ by $h_i X$
changes the $i$-th condition by at most $l^{n-1}\eta$
in rank distance, by repetition over the other indices.
Product distances add and intersection with $U$ is
nonexpanding, so the intersection rank increases
by at most $nl^{n-1}\eta$ before division.
No independence of the replacement conditions is needed.
Apply the neutral automorphism $u_{h_i}^{-1}$ in
the $i$-th evaluation factor and permute its indices
to put $i$ first. Then $U$ is taken to a
neutral $U'$ on $b=nl^{n-1}$ copies of $W^l$,
and the condition becomes $X^b$. We have
\[
       r(U')/b=lk/n,\qquad
       r(U'\cap X^b)/b
         \le (t+r(X)-l)_++l/(4\sqrt n)+\eta.
\]

Finally use the matrix units of Subsection~\ref{sec:r15_actions}
with $|I|=b$ at one site outside the supports of
all $n+1$ spaces $U'$ and of all net members $X$.
This excludes only countably many sites. Use it along the
$b$ copies, separately in each of the $l$ coordinates.
The neutral space $P$ is the image of
$U'\cap Q^{bl}$ under this isomorphism $Q^{bl}\to W^l$.
Under the same isomorphism $X^b\cap Q^{bl}$ goes
onto $X$. Indeed all the matrix units used in
both directions preserve $X$ by disjointness.
Explicitly, the inverse sends $x\in X$ to the tuple
$(E_{oi}x)_i$ by diagonal action, and the forward map
sums $E_{io}x_i$ over the copies. Since the map is
injective, $P\cap X$ is the image of
$(U'\cap X^b)\cap Q^{bl}$. Both $U'$ and $U'\cap X^b$
are supported away from the chosen site. Hence
\eqref{eq:condrank} with the last factor $Q$ of rank
$1/b$ gives
\[
 r(P)=r(U')/b=lk/n,\qquad
 r(P\cap X)=r(U'\cap X^b)/b .
\]
The same changes of coordinates, intersection and
isomorphism for every $k$ preserve nesting. The rank
error is at most $l/n\le\epsilon$, and the intersection
error on the net is at most
$l/(4\sqrt n)+\eta\le3\epsilon/4$. For any other
member, moving to its net point introduces an error of at most
$\epsilon/8$ in the intersection rank and at most
$\epsilon/8$ in the positive part. This proves both
bounds simultaneously for all $t$.
\end{proof}

\subsection{Exact common complements}\label{sec:r15_common}
\sectionopening{In this subsection, we iterate the approximation
while controlling the distance moved in \eqref{eq:polmove}.
The limit gives Theorem~\ref{th:polcommon}, and its graph
application gives Corollary~\ref{cor:poliso}.}

\begin{thm}\label{th:polcommon}
Every nonempty totally bounded family of specified $X_i\subseteq W^l$
of the same rank $x$ has a common neutral complement.
For any neutral $C\subseteq W^l$ put
\[
 d(C)=\sup_i r(X_i\cap C),\qquad
 v(C)=\sup_i\big(l-r(X_i+C)\big).
\]
Then the infimum of $\operatorname{dist}(C,B)$ over common
neutral complements $B$ is $d(C)+v(C)$.
\end{thm}
\begin{proof}
Put $a=l-x$. Modularity gives $v(C)=a-r(C)+d(C)$.
For any such $B$, the spaces $C\cap B$ and $C\cap X_i$
are disjoint inside $C$, so $r(C\cap B)\le r(C)-d(C)$.
Since $r(B)=a$, this proves the lower bound
\[
 \operatorname{dist}(C,B)=r(C)+a-2r(C\cap B)\ge d(C)+v(C).
\]

Fix $\epsilon>0$. We construct a neutral $C''$ with
\begin{align}
 d(C'')&\le 2\epsilon,\qquad v(C'')\le 3\epsilon,\label{eq:poldef}\\
 \operatorname{dist}(C,C'')&\le d(C)+v(C)+2\epsilon .
                                           \label{eq:polmove}
\end{align}
Intersection and sum with a fixed space preserve total boundedness.
Indeed for nested arguments the two rank increments are nonnegative
and add to the original increment by modularity. For arbitrary
arguments pass through their intersection to see that each operation
is nonexpansive.

Apply Proposition~\ref{prop:polposition} to the family $X_i\cap C$
with target $l-d(C)$ to obtain $P_1$. Put $C'=C\cap P_1$,
$c'=r(C')$. Then
\[
 r(C)-c'\le l-r(P_1)\le d(C)+\epsilon,\qquad
 d_i=r(X_i\cap C')\le\epsilon .
\]
In particular $t=(a-c')_+\le v(C)+\epsilon$.
For $c'\le a$ we have $t+r(X_i+C')=l-d_i$, and
for $c'>a$ this sum is at most $l$ since $t=0$.
Apply the proposition to the family $X_i+C'$ with target $t$,
using the rounding down in its statement. We get $P_2$ with
$t-\epsilon\le r(P_2)\le t$ and
$e_i=r((X_i+C')\cap P_2)\le\epsilon$.
Put $C''=C'+P_2$. Then
\[
 r(X_i+C'')=x+c'-d_i+r(P_2)-e_i,\qquad r(C'')\le c'+r(P_2).
\]
Thus $r(X_i\cap C'')\le d_i+e_i$ and the deficiency
in the sum is at most $a-c'-t+d_i+e_i+\epsilon\le3\epsilon$.
This gives \eqref{eq:poldef}. Passing through $C'$ introduces an error of
at most $d(C)+\epsilon+t$, proving \eqref{eq:polmove}.

Start at $C_0=C$ and make successive corrections with
$\epsilon_j=\delta 2^{-j}$ for $j\ge1$, where $\delta>0$.
After the first step $d(C_j)+v(C_j)\le5\epsilon_j$, so
\[
 \sum_{j\ge1}\operatorname{dist}(C_{j-1},C_j)
 \le d(C)+v(C)+7\delta .
\]
Completeness and closedness give a neutral limit $B$.
By continuity each $X_i\cap B$ has rank zero and
each $X_i+B$ has full rank. Strict increase of rank on strict
inclusions gives a common complement. Letting $\delta$ decrease
to zero proves the infimum formula without requiring attainment.
\end{proof}

\begin{cor}\label{cor:poliso}
Any two neutral subspaces $E\subseteq W^u$ and
$F\subseteq W^v$ of equal rank admit a neutral
isomorphism. For neutral $E'\subseteq E$ one
can take a neutral complement to $E'$ in $E$.
\end{cor}
\begin{proof}
Take a common neutral complement $C$ to $E\times0$
and $0\times F$ in $W^{u+v}$. Then
$C\cap(E\times F)$ is neutral by closure under products
and intersections. Both coordinate projections restrict to
bijections on it, so it and its transpose give mutually inverse
neutral maps. Indeed each $(x,0)$ for $x\in E$ has a unique
decomposition into an element of $C$ and one
of $0\times F$, giving exactly one point of the
intersection with first coordinate $x$. Interchange
the roles for the second coordinate. For the last
assertion intersect a neutral complement of $E'$
in $W^u$ with $E$.
\end{proof}

\subsection{Transferring a quotient to the original module}\label{sec:r15_transfer}
\sectionopening{In this subsection, we construct projections of
every rank in $[0,1]$. In Proposition~\ref{prop:polquot}
one such projection and Corollary~\ref{cor:poliso} give
a single subspace working for all scalar matrices at once.}

At one site let $p_t$ be the diagonal projection on
the first $\lfloor t m_n\rfloor$ coordinates at index $n$,
for $0\le t\le1$. Put $Q_t=p_t W$.

\begin{lem}\label{lem:r15_projections}
The spaces $Q_t$ are neutral, and
\[
  p_s p_t=p_{\min(s,t)},\qquad
            r(Q_t)=t,\qquad r((p_t-p_s)W)=t-s\quad(s\le t).
\]
\end{lem}
\begin{proof}
The coordinate projections are partial identity matrices, so the
same weak bound zero as for the matrix units of
Subsection~\ref{sec:r15_actions} applies. Their images are neutral.
Multiplication of projections retains the shorter initial segment.
For $t=h/b$ partition into $b$ consecutive blocks of size
$m_n/b$ for $n\ge b$, using $m_n=n!$. The matrix units identify
their images, whose ranks sum to one. Thus the first $h$
blocks have rank $h/b$. Squeezing between rational endpoints
gives the result for every $t$. For $s\le t$ the complementary
idempotents on $Q_t$ give $Q_t=Q_s\oplus(p_t-p_s)W$.
\end{proof}

For specified $X,Y$ in a common power put
\[
             e(X,Y)=r(X)-r(X\cap Y).
\]
For an endomorphism $f$ write $e_f(X)=e(fX,X)$.
For a finite set $I$ write $X^I$ for $|I|$ copies
on separate blocks. When the internal index set
is $B$ and $f$ is a matrix over $K$ on $I\times B$,
write $f^{[\rho]}$ for its repetition along an
additional index $\rho$.

\begin{prop}\label{prop:polquot}
Let $B,\rho$ be nonempty finite sets and
$E'\subseteq E\subseteq W^\rho$ neutral with
$d=r(E)-r(E')>0$. For any neutral
$X\subseteq W^{B\times\rho}$ with
$(E')^B\subseteq X\subseteq E^B$, there is a
neutral $Z\subseteq W^B$ such that
\begin{equation}\label{eq:polquot}
          e_f(Z^I)=d^{-1}e_{f^{[\rho]}}(X^I)
\end{equation}
for \emph{every} finite $I$ and every matrix $f$
over $K$ on $I\times B$.

More generally fix a countable support $S$ for $E',E$.
For every finite $B$ and every such $X$ supported on $S$,
one can choose $Z_X$ simultaneously so that
\[
 r(Z_X)=\frac{r(X)-|B|r(E')}{d},\qquad
 e(f Z_X,Z_Y)=d^{-1} e(f^{[\rho]} X,Y)
\]
for any other such space $Y$ indexed by $D$ and any scalar
matrix $f:K^B\to K^D$. The choices commute with finite products.
\end{prop}

\begin{proof}
For the original assertion include a support of $X$ in $S$.
Choose a positive integer $m$ with $md\ge1$ and at one site
outside $S$ take $p=p_{1/(md)}$, $Q=pW$ as in
Lemma~\ref{lem:r15_projections}. For every $S$-supported
specified $A\subseteq W^k$ put $R(A)=(pA)^m$, applying
$p$ diagonally and grouping the copies by coordinate.
Disjointness gives $pA\subseteq A$, so $pA=A\cap Q^k$.
By \eqref{eq:condrank},
\[
 r(R(A))=m\,r(Q)r(A)=r(A)/d .
\]
The intersection description shows that $R$ preserves
intersections. It preserves products and commutes with scalar
images by linearity over $K$, repeating the matrix on every
copy. All these operations on the arguments preserve support on $S$.
Thus the same site works regardless of the number of matrices.

Write $L=R(E')$, $U=R(E)$ and $T_X=R(X)$. These spaces
are neutral, $L^B\subseteq T_X\subseteq U^B$ and
$r(U)-r(L)=1$. By Corollary~\ref{cor:poliso} choose once
and for all a neutral splitting $U=L\oplus V$ and a neutral
isomorphism $\phi:V\to W$. Put
\[
 A_X=T_X\cap V^B,\qquad Z_X=\phi^B(A_X).
\]
Subtracting the $L^B$ component stays in $T_X$, so
$T_X=L^B\oplus A_X$. This proves the rank formula and
neutrality of $Z_X$. Every operation here acts separately
on product factors.

Write $\widehat f$ for $f$ repeated on the internal coordinates
and the $m$ copies. By the properties of $R$,
$e(\widehat f T_X,T_Y)=d^{-1}e(f^{[\rho]}X,Y)$.
Even for a singular or rectangular matrix,
$\widehat f L^B\subseteq L^D$ and $\widehat f V^B\subseteq V^D$,
whence
\[
 (\widehat f T_X)\cap T_Y
 =\widehat f L^B\oplus\big((\widehat f A_X)\cap A_Y\big).
\]
The first summand cancels in the excess. The diagonal copies
of $\phi$ intertwine $\widehat f$ on $V$ with $f$ on $W$
and preserve ranks, giving $e(f Z_X,Z_Y)$ as claimed.
Taking both arguments equal to $X^I$ proves \eqref{eq:polquot}.
\end{proof}

\subsection{Integrating decreasing families of subspaces}\label{sec:r15_integral}
\sectionopening{In this subsection, we integrate subspaces using
the same projections for every family. Lemma~\ref{lem:r15_integral}
expresses the excess of two integrals by \eqref{eq:polint},
which gives the normalization in Corollary~\ref{cor:polwindow}.}

\begin{lem}\label{lem:r15_integral}
Let $F,G$ be decreasing families of neutral subspaces in
$W^b$ on $[0,1]$, with a common countable support.
Choose one site outside this support. The sums below
converge in rank distance as the mesh tends to zero,
independently of the tags. Their limits are neutral and
satisfy \eqref{eq:polint}. The construction respects
inclusions, finite products, intersections, sums and images
under scalar matrices. The rank distance from a tagged sum
to the limit is at most the mesh times $r(F(0))-r(F(1))$,
with the analogous assertion for $G$.
\end{lem}
\begin{proof}
Use the projections of Lemma~\ref{lem:r15_projections}
at the chosen site. For a partition
$0=t_0<\cdots<t_N=1$ and tags $u_j\in[t_{j-1},t_j]$
put
\[
    S(F)=\bigoplus_{j=1}^N (p_{t_j}-p_{t_{j-1}})F(u_j).
\]
The projections act diagonally. Each term is
neutral and the sum is direct by the projection
identities. For two choices $F,G$ with this same
partition, tags and new site, we have
\[
  r(S(F))=\sum_j(t_j-t_{j-1})r(F(u_j)),\quad
  e(S(F),S(G))=\sum_j(t_j-t_{j-1})e(F(u_j),G(u_j)).
\]
Indeed images under each projection are intersections
with its range as above. Intersections of block
sums split block by block by applying the projections.
Use \eqref{eq:condrank}. The formulas require
only that the site be outside the supports and
so also hold for arbitrary finitely many chosen
values. In particular the distance formula follows
by adding the two excesses.

Under refinement a sum is unchanged if the
old subspace is used on every part of each old
interval, since the projections of the refinement
preserve it and sum to the old projection.
Choosing new tags instead changes it by rank
distance at most
\[
     \sum_j(t_j-t_{j-1})\big(r(F(t_{j-1}))-r(F(t_j))\big)
 \le \big(r(F(0))-r(F(1))\big)\max_j(t_j-t_{j-1}).
\]
Indeed the two values on each refined interval are nested
between the old endpoint values. Comparing two sums with a
common refinement now bounds their distance by the total rank
drop times the sum of their meshes. Completeness and closedness
give a neutral limit $\mathcal I(F)$ and sending one mesh to
zero gives the stated error. The old support enlarged by the
chosen site supports the limit, since permutations fixing it
fix every sum and act by isometries.

With synchronized tags and partitions, inclusion and products
are preserved termwise. Intersections split as above, and sums
and scalar images commute with the projections by linearity.
All resulting families are decreasing. Continuity of the
operations in rank distance gives the assertions at the limit.

For $F,G$ on a common support, using the same
new site for both integrals,
\begin{equation}\label{eq:polint}
    e(\mathcal I(F),\mathcal I(G))
                    =\int_0^1 e(F(t),G(t))\,dt .
\end{equation}
Indeed the scalar sums above converge to the
left side for every choice of tags. Equivalently
the integrand is the difference of the decreasing
ranks of $F(t)$ and $F(t)\cap G(t)$. With $G=0$
this is the corresponding rank formula.
\end{proof}

In fact any countable collection of decreasing families has
a common countable support. For each family take supports at
rational levels, at finite endpoints and at every discontinuity
of the rank. The latter set is countable since the disjoint
open intervals between the one-sided rank limits at jumps each
contain a rational. At any remaining level approximate by
rational levels. Nestedness makes the distance equal to the
absolute rank difference, which tends to zero. Thus every
permutation fixing the countable union of the supports fixes
all steps by continuity. This applies also on $\R$.

\begin{cor}\label{cor:polwindow}
Let $B,\rho$ be nonempty finite sets and let $a>0$.
Let $x$ be a bounded flag with neutral
steps in $W^\rho$, and $Y$ one in $W^{B\times\rho}$,
with
\[
           x(t+a)^B\subseteq Y(t)\subseteq x(t-a)^B .
\]
Then a single neutral $Z\subseteq W^B$ satisfies
\begin{equation}\label{eq:polwindow}
       2a|\rho|\, e_f(Z^I)=
                  \int_{\R} e_{f^{[\rho]}}(Y(t)^I)\,dt
\end{equation}
for all $I,f$ as in Proposition~\ref{prop:polquot}.
More generally, with $x,a,\rho$ fixed, consider any collection
of such $Y$ with common countable support, allowing $B$ to vary.
There are simultaneous choices $Z_Y$, respecting finite repetitions,
such that for any two members $Y,Y'$ indexed by $B,D$ respectively
and any scalar matrix $f:K^B\to K^D$,
\[
 2a|\rho|\, e(fZ_Y,Z_{Y'})
 =\int_{\R} e(f^{[\rho]}Y(t),Y'(t))\,dt .
\]
\end{cor}

\begin{proof}
Take $R>a$ so large that $x(t)$ is full for
$t\le -R+a$ and zero for $t\ge R-a$. Using a single site
outside the combined supports, average $x(t+a),x(t-a)$ and
all $Y(t)$ under $t=2Ru-R$, $0\le u\le1$, obtaining
$E',E$ and $X_Y$ respectively. Then
$(E')^B\subseteq X_Y\subseteq E^B$. Writing $h(t)=r(x(t))$,
we have
\[
 \begin{aligned}
 2R\big(r(E)-r(E')\big)
 &=\int_{-R}^R\big(h(t-a)-h(t+a)\big)\,dt\\
 &=\int_{-R-a}^{-R+a}h(t)\,dt-\int_{R-a}^{R+a}h(t)\,dt
 =2a|\rho|.
 \end{aligned}
\]
The averaged spaces have a common countable support including
the integration site. Apply Proposition~\ref{prop:polquot}
using a second site outside this enlarged support. With
$d=r(E)-r(E')$ it gives
\[
 d\, e(fZ_Y,Z_{Y'})=e(f^{[\rho]}X_Y,X_{Y'})
 =\frac1{2R}\int_{-R}^R e(f^{[\rho]}Y(t),Y'(t))\,dt
\]
by \eqref{eq:polint}. The integrand vanishes on the left tail
because the target is full and on the right because the source
is zero. This proves the mixed formula. Both constructions
respect repetitions, so taking the same repeated flag on both
sides gives \eqref{eq:polwindow}.
\end{proof}

Thus $Z$ lies
in the original $W$. Different choices for finitely
many intervals can be made there, keeping the same
heights, chart actions, ranks and previously
constructed subspaces.

\section{Simultaneous matrix tests and nearly Euclidean cubes}
\label{sec:simcubes}

\sectionopening{In this section, we deduce Theorem~\ref{th:simcubes}
from Theorem~\ref{th:farflag}, with the same positive constant
$c$ of Hypothesis~\ref{hyp:bitprice}. The matrix tests will pass
to a common limit in \S\ref{sec:matrixlimit}, and the cubes will
give additive flags in \S\ref{sec:additivecube}.}

We follow the argument of \emph{constantterm} for the subdivision
into blocks, truncation and choice of scale. The polynomial
construction keeps all the neutral subspaces in one module.
The constants are independent of the number of tests.

\subsection{Matrix tests and flags at the vertices of a cube}\label{sec:r16_tests}
\sectionopening{In this subsection, we state the two conclusions of
Theorem~\ref{th:simcubes}. The first concerns the normalized
quantities $m_f$ in \eqref{eq:smallrequests}. The second controls
the distances, tails and permutation action in
\eqref{eq:cubeside}--\eqref{eq:cubegate}.}

For a finite set $P$ write $\mathbb B(P)=\{0,1\}^P$,
and use $\mathbb B_h$ for the first $h$ positions,
numbered from zero. In the conventions of
\S\ref{sec:neutralcomplement} put
\[
             m_f(X)=\frac{e_f(X^I)}{|I|\,|B|}
 \quad\text{for }X\subseteq W^B,\quad
                f\text{ a matrix on }I\times B.
\]
Here $I,B$ are nonempty. Thus $0\le m_f(X)\le1$.
Let $\tau$ denote the permutation matrix exchanging
the two indices when $I=B$.

For bounded flags $x,y$ on $V$ define the normalized
integral
\begin{equation}\label{eq:tailxy}
      T_{x,y}(b)=\frac1{r(V)}
             \int_{\R}e(x(t+b),y(t))\,dt\qquad (b\in\R).
\end{equation}
For a subset $S$ of the $n$ positions, let
$\tau_S$ interchange the coordinates in $S$ of two vectors
in $\mathbb B_n$, fixing the other coordinates.
A permutation of an index set acts on arrays by
permuting positions, with $(g v)_i=v_{g^{-1}i}$.

\begin{thm}\label{th:simcubes}
Assume Hypothesis~\ref{hyp:bitprice}. There are $\gamma,C>0$ and $j_0$ depending
only on the exchange constant $c$ with the
following property. Fix a number field $K$,
an integer $n\ge0$, a real $\epsilon>0$ and
any finite collection of tests. A test
consists of a level $j\ge j_0$ and $r$ integer
matrices $f_i$ on $\mathbb B_{k_i}\times
\mathbb B_{2^j}$, $0\le i<r$, with $k_i\ge0$.
A single system as in Theorem~\ref{th:farflag}
has both properties below.
\begin{enumerate}
\item For every test there is a neutral
$X\subseteq W^{\mathbb B_{2^j}}$ with
\begin{equation}\label{eq:smallrequests}
       m_\tau(X)\ge\gamma,\qquad
       m_{f_i}(X)\le\frac{r+\sqrt{k_i}}{\sqrt{2^j}}
                         \quad(0\le i<r).
\end{equation}
In fact $r$ in the numerator may be replaced by
$\log_2(i+2)$ for each $i$ simultaneously.
\item There are a nonempty finite set $\kappa$,
an action $g\mapsto A_g$ of the permutation group
of $\mathbb B_n$ on $\kappa$, and bounded flags
$y_S$ with neutral steps on $W^\kappa$ indexed by
subsets of the $n$ positions. They satisfy
\begin{align}
 \big|d(y_S,y_T)^2-|S\triangle T|\big|
                     &\le\epsilon,\label{eq:cubeside}\\
 T_{y_S,y_T}(b)&\le C/b^4
          &&(|S\triangle T|=1,\ b>0),\label{eq:cubetail}\\
 A_g y_S(t)&\subseteq y_T(t-\epsilon)
          &&((g,g)\tau_S=\tau_T(g,g),\ t\in\R).
                                             \label{eq:cubegate}
\end{align}
Moreover the same flags satisfy, for $r=|S\triangle T|$,
$b>0$ and every integer $m\ge1$,
\[
 b^{2m} T_{y_S,y_T}(b)
 \le 2^{2m}B_m(2r/\lambda)^{2m+1},
\]
where $B_m$ and $\lambda$ are specified below.
\end{enumerate}
\end{thm}

The following choices make the dependence on $c$ explicit.
Put $l=3$, $H=450$ and $\lambda=\tfrac12\sqrt{c^3/28800}$.
For integers $m\ge1$ define
\[
 B_m=5^{m(m+1)}54^{2m+1},\qquad
 A_m=(128 B_m/\lambda^2)^{1/(2m-1)},\qquad
 K_0=1+\min_{m\ge1}A_m .
\]
We may take
\[
 \gamma=\frac{\lambda^2}{128 K_0^2},
 \qquad C=(2H/\lambda)^5,\qquad
 j_0=\max\{17,\lceil4\log_2(38l/\lambda)\rceil\}.
\]
In particular for every $\eta>0$ we have
$\gamma\gg_\eta c^{3+\eta}$ uniformly for $0<c\le1$.
Only the auxiliary scale $J$ and the resulting construction
need to adapt to the given finite collection of tests.
All distances on flags are normalized as in \S\ref{sec:orthcopies}.

\subsection{Differences of weights}\label{sec:r16_weights}
\sectionopening{In this subsection, we express the square of the
distance as an integral in \eqref{eq:cubedtwo}. The truncation
estimate of Lemma~\ref{lem:cubeclip} will be used in
Lemma~\ref{lem:cubethin}.}

For step flags the joint probability of
\eqref{eq:flagmetrics} identifies $T_{x,y}(b)$
with $\mathbb E(U-V-b)_+$, where $U,V$ are the
two jump weights. Indeed the integrand after
normalization is the probability of
$V<t\le U-b$ up to endpoints. Hence, for bounded
flags,
\begin{align}
  d_1(x,y)&=T_{x,y}(0)+T_{y,x}(0),\label{eq:cubedone}\\
  d(x,y)^2&=2\int_0^\infty(T_{x,y}(b)+T_{y,x}(b))\,db,
                                              \label{eq:cubedtwo}\\
  T_{x,y}(0)&\le d(x,y),\qquad
        4b T_{x,y}(b)\le d(x,y)^2\quad (b\ge0).\label{eq:cubetailone}
\end{align}
For step flags use $z_++(-z)_+=|z|$ and
$2\int_0^\infty(z-b)_+\,db=z_+^2$ with $z=U-V$.
The last two bounds follow from Cauchy--Schwarz and
$4b(z-b)_+\le z^2$, the latter by $(z-2b)^2\ge0$ when $z>b$.

To pass to the limit, take a grid of mesh at most $\eta$
on a common interval $[-C,C]$ containing all jumps in its
interior. On $(t_{i-1},t_i]$ take $x_\eta(t)=x(t_i)$,
leaving the constant tails unchanged. Nestedness gives
\[
 d_1(x_\eta,x)\le\frac{\eta}{r(V)}
 \sum_i\big(r(x(t_{i-1}))-r(x(t_i))\big)=\eta .
\]
For subspaces the change of $e(X,Y)$
is bounded by the sum of the rank distances of
the two arguments. This follows by the triangle
inequality $e(X,Z)\le e(X,Y)+e(Y,Z)$, obtained
by intersecting first with $Y$ and then $Z$.
Integration and translation give
\[
 |T_{x,y}(b)-T_{x_\eta,y_\eta}(b)|
 \le d_1(x,x_\eta)+d_1(y,y_\eta)\le2\eta
\]
for every real $b$. For $b\ge2C$ both tails vanish.
Also $d(x,x_\eta)\le\sqrt{2C\eta}$ by \eqref{eq:flagmetrics},
and likewise for $y$, so the triangle inequality gives
convergence of distances. This proves all three formulas.
Each tail is convex and decreasing in $b$, as a limit of
averages of convex decreasing positive parts.

Call $x,y$ close with shift $h\ge0$ when
$x(t)\subseteq y(t-h)$ and $y(t)\subseteq x(t-h)$
for all $t$. Then
\begin{equation}\label{eq:cubecloseness}
               d(x,y)^2\le h d_1(x,y),\qquad d(x,y)\le h.
\end{equation}
For step flags the inclusions give $T_{x,y}(h)=T_{y,x}(h)=0$,
hence $|U-V|\le h$ almost surely. Thus $(U-V)^2\le h|U-V|$.
Since $x(t+\eta)\subseteq x_\eta(t)\subseteq x(t)$
and similarly for $y$, the sampled inclusions hold with shift
$h+\eta$. Let $\eta$ tend to zero. Also, if $x,x'$ and $y,y'$
are close with shift $h$, then
\begin{equation}\label{eq:cubemove}
          T_{x,y}(b+2h)\le T_{x',y'}(b).
\end{equation}
Indeed $x(t+b+2h)\subseteq x'(t+b+h)$
and $y'(t+h)\subseteq y(t)$. Use these inclusions
in the integral and translate $t$.

\paragraph{Clipping.}
For $a\ge0$ put
\[
           [x:y]_a(t)=(x(t)+y(t+a))\cap y(t-a).
\]
It is a bounded flag by nesting and continuity
of the subspace operations. It is close to $y$
with shift $a$ and preserves neutrality. Moreover
\begin{equation}\label{eq:cubeclip}
       d_1([x:y]_a,x)=T_{y,x}(a)+T_{x,y}(a).
\end{equation}
For $A\subseteq B$ the intersection of
$L=(X+A)\cap B$ with $X$ is $X\cap B$, and
$L=(X\cap B)+A$. Thus
\[
 e(X,L)=e(X,B),\qquad e(L,X)=e(A,X),\qquad
 r(L)=r(X)+e(A,X)-e(X,B).
\]
Apply the first two identities level by level
and translate the integration variable.

\begin{lem}\label{lem:cubeclip}
Suppose $y,z$ are close with shift $h\ge0$ and let $a>b>0$
with $h\le a-b$. For $L_w=[x:w]_a$ we have
\[
 d(L_y,L_z)^2\le h^2\sum_{w\in\{y,z\}}
 \left(\frac{T_{w,x}(b)}{a-b}+
       \frac{T_{x,w}(b)}{a+h-b}\right).
\]
In particular, if $a=3b$, $h\le b$ and the four tails
are at most $M$, then $d(L_y,L_z)\le h\sqrt{2M/b}$.
\end{lem}
\begin{proof}
If $y=z$ the assertion is immediate. Otherwise the two
clipped flags are close with shift $h$ since
$x(t)\subseteq x(t-h)$ and both shifted copies of $z$
are contained in the corresponding copies of $y$ at $t-h$,
and conversely. Keeping $x(t)$ fixed instead gives
\[
 L_z(t),L_y(t)\subseteq
 D(t)=(x(t)+y(t+a-h))\cap y(t-a-h).
\]
Thus $e(L_z(t),L_y(t))\le r(D(t))-r(L_y(t))$.
Use the preceding rank formula for each term.
After integration the upper constraints contribute
$T_{x,y}(a)-T_{x,y}(a+h)$ by translation, giving
\[
 T_{L_z,L_y}(0)\le T_{y,x}(a-h)-T_{y,x}(a)
             +T_{x,y}(a)-T_{x,y}(a+h).
\]
For any such tail $T$ and $b\le u<v$, convexity gives
\[
 T(u)-T(v)\le\frac{v-u}{v-b}\big(T(b)-T(v)\big)
             \le\frac{v-u}{v-b}T(b).
\]
Apply this first on $[a-h,a]$ and then on $[a,a+h]$
when $h>0$. For $h=0$ both differences vanish.
Exchange $y,z$, add and use \eqref{eq:cubedone} and
\eqref{eq:cubecloseness}. For $a=3b$ both denominators
are at least $2b$, giving the stated specialization.
\end{proof}

\subsection{Interchanging selected coordinates}\label{sec:r16_positions}
\sectionopening{In this subsection, we compare two placements of
a flag by the set of positions on which they differ.
Lemma~\ref{lem:cubetri} gives the inequalities
\eqref{eq:cubesub} and \eqref{eq:cubesubset} used below
for dyadic blocks.}

Given a flag $y$ on $W^{\mathbb B(P)}$ and an
injection $i:P\hookrightarrow Q$ of finite sets,
write $i_* y$ for its repetition on $W^{\mathbb B(Q)}$
with $P$ placed at $i(P)$. For each fixed choice
of coordinates in $Q\setminus i(P)$ impose $y$ on the
remaining entries at that level. This operation
is functorial under composition, commutes with
sums, intersections and clipping, and preserves
normalized tails and distances of two flags moved
by the same injection. These facts follow by
grouping the repetitions for each fixed choice
of unused coordinates.

Take two injections $i,i'$ of $P$ agreeing off
$S\subseteq P$ and using distinct new positions
for their two copies of each element of $S$.
Precisely, $i(p)=i'(q)$ if and only if $p=q\notin S$.
Write
\[
       D_y(S)=d(i_*y,i'_*y),\qquad
       T_y(S,b)=T_{i_*y,i'_*y}(b).
\]
For independence of the placements, start with one copy
of $P$ and a second copy of $S$ only. Place the first flag
on $P$ and the second on the same positions off $S$ and the
extra copy on $S$. The precise coincidence condition above
gives an injection of this union into $Q$ inducing $i,i'$.
Each unused position doubles both ranks and the normalizing
rank. Exchanging the two copies of each position in $S$
interchanges the flags by a single permutation. Thus even
the ordered tails agree in the two directions. We have $D_y(\varnothing)=0$
and $D_y(P)=d(y^{[1]},y^{[2]})$.

\begin{lem}\label{lem:cubetri}
For arbitrary $S,T\subseteq P$ and
$S\triangle T\subseteq U\subseteq S\cup T$,
\begin{align}
      D_y(U)^2&\le D_y(S)^2+D_y(T)^2,
                                            \label{eq:cubesub}\\
      D_y(S)&\le \sqrt{2}\,D_y(T)\quad(S\subseteq T).
                                            \label{eq:cubesubset}
\end{align}
Also $|D_y(S)-D_z(S)|\le 2d(y,z)$, and
$D_{i_* y}(U)=D_y(i^{-1}U)$, with the corresponding
identity for tails.
\end{lem}

\begin{proof}
Construct four placements around a quadrilateral, sending
$p$ to $(p,k)$ with the tags $k$ in cyclic order given by
\[
\begin{array}{c|cccc}
 &1&2&3&4\\ \hline
 p\notin S\cup T &0&0&0&0\\
 p\in S\setminus T &0&1&1&0\\
 p\in T\setminus S &0&0&1&1\\
 p\in(S\cap T)\setminus U &0&1&0&1\\
 p\in S\cap T\cap U &0&1&2&3
\end{array}
\]
The first coordinate prevents coincidences between distinct
positions. Adjacent columns differ on $S,T,S,T$ respectively,
including the last and first columns. Opposite columns differ
on $U$ in both cases. Hence \eqref{eq:copyquad} gives
$2D_y(U)^2\le2D_y(S)^2+2D_y(T)^2$.
This includes the symmetric difference and the union.
Taking both side sets equal to $T$ permits any diagonal
set $S\subseteq T$ and proves \eqref{eq:cubesubset}.

Changing $y$ to $z$ moves each endpoint by $d(y,z)$,
giving the asserted bound by the triangle inequality.
Finally if two placements of $Q$ differ precisely on $U$,
composing both with $i$ gives placements of $P$ differing
precisely on $i^{-1}U$. Functoriality proves both formulas.
\end{proof}

\subsection{Families of flags in one module}\label{sec:r16_families}
\sectionopening{In this subsection, we apply Theorem~\ref{th:farflag}
to block diagonal matrices. Proposition~\ref{prop:cubesupply}
gives a flag for each list of matrices in a common module.}

Put $M=2^J$ and let $P$ consist of the first $M$
binary positions. Write $R_i=2^{i/2}$, $S_i$ for
the first $2^i$ positions, $0\le i\le J$,
and $h_i$ for the interchange of $S_i$ with the
next $2^i$ positions for $i<J$. Let
\[
        l=3,\qquad \lambda=\tfrac12\sqrt{c^3/28800}.
\]
For a list of integer matrices $g_i$ on
$\mathbb B(P)$ indexed from zero, call a flag $y$
suitable if it is bounded with neutral steps and
\begin{enumerate}
 \item $D_y(P)\ge\lambda R_J$,
 \item the two placements differing at the first
position alone are close with shift $l$,
 \item $(h_i)_*y$ and $y$ are close with shift
$(i+1)l$ for $0\le i<J$,
 \item $g_i y(t)\subseteq y(t-w_i)$ for the indices of the
list and every $t$, where $w_i=4+2\lceil\log_2(i+1)\rceil$.
\end{enumerate}

\begin{prop}\label{prop:cubesupply}
For any positive integer $q$ and all sufficiently
large $J$ depending only on $c,q$, for any $K$
and any $q$ finite lists as above, one system as in
Theorem~\ref{th:farflag} has a suitable flag for each
list. More precisely it suffices that
\[
 \lambda R_J\ge4\lceil\log_2 q\rceil+8 .
\]
\end{prop}
\begin{proof}
Use $\mathbb B(P)\times[q]$ as the index set.
Extend the lists by zeros to the same length. Put
$L=\lceil\log_2 q\rceil$ and assign lengths to the generators
as follows.
\begin{itemize}
\item Give length $w_i$ to the block diagonal matrix with the
$i$-th matrices of the $q$ lists on its diagonal, and length
$(i+1)l$ to the matrix acting by $h_i$ in every block,
whenever defined.
\item Give length $l$ to the three matrix units
$E_{00},E_{01},E_{10}$ on the first binary position,
acting by the identity on the other positions and on $[q]$.

\item Give length $2L+4$ to each of the $q^2$ matrix units on
$[q]$ and length $2(M+L)+4$ to each matrix unit on the full
index set.
\end{itemize}
The last family ensures spanning. Write $w=\sum2^{-\ell}$,
summed over these generators with assigned lengths $\ell$.
Grouping the list indices by the ceiling of $\log_2(i+1)$ gives
\[
 \sum_{i\ge0}2^{-w_i}
 =\frac1{16}\left(1+\sum_{d\ge1}2^{d-1}2^{-2d}\right)
 =\frac3{32}<\frac17=\sum_{i\ge0}2^{-3(i+1)}.
\]
Since $q\le 2^L$ and the full index set has size $2^M q$,
\[
 w\le 2\sum_{i\ge0}2^{-3(i+1)}+3\cdot2^{-3}
       +q^2 2^{-2L-4}+(2^M q)^2 2^{-2(M+L)-4}
 \le \frac27+\frac38+\frac18=\frac{11}{14}.
\]
Counting every word before identifying equal matrix and length
pairs gives word mass at most $\sum_{k\ge0}w^k\le14/3$,
including the empty word. Thus we may take $Z=5$ and
$L_0=16(5+2)+40=152$ in Theorem~\ref{th:costvolume}.
Its scale condition already follows from our hypothesis, since
\[
 c^3 2^J=115200(\lambda R_J)^2
 \ge115200\cdot8^2\ge288\cdot152^2 .
\]
Theorem~\ref{th:farflag} therefore gives a bounded flag $z$
with constant steps and $d(z^{[1]},z^{[2]})\ge2\lambda R_J$.

For a block index $u$ let $\iota_u$ be inclusion into block
$u$ with zeros elsewhere and put $y(t)=\iota_u^{-1}z(t)$.
This is a bounded flag by continuity of inverse images, with
neutral steps. For a block diagonal generator $G$ of length
$\ell$ and its $u$-th block $g$, the identity
$\iota_u g=G\iota_u$ gives $g y(t)\subseteq y(t-\ell)$.
This applies to the list entries, interchanges and first-bit
units. For interchanges the inverse is the same involution,
giving the other inclusion. Also $E_{11}=I-E_{00}$ has
shift $l$ because both terms send $y(t)$ into $y(t-l)$.

For the first-bit comparison use positions $p,p'$ for the
two copies. Fix any unused bits and write the array as
$v_{\alpha,\beta}$ with $\alpha,\beta\in\{0,1\}$ at $p,p'$,
leaving the other active bits implicit. If each column
$v_{\bullet,\beta}$ belongs to $y(t)$, then for each $\alpha$
\[
 v_{\alpha,\bullet}=\sum_{\beta=0}^1
 E_{\beta\alpha} v_{\bullet,\beta}\in y(t-l).
\]
The reverse inclusion follows on exchanging the two positions.

Finally write $s=2L+4$ and let $\pi_v$ extract block $v$.
The generator $\iota_u\pi_v$ gives
$\pi_v z(t)\subseteq y(t-s)$ for every $v$. Conversely if
$w_v\in y(t)$ for all $v$, then
$\sum_v(\iota_v\pi_u)\iota_u w_v\in z(t-s)$.
Thus $z$ and the repetition of $y$ are close with shift $s$,
with no factor $q$ since all summands lie in the same step.
Repetition does not change the distance between
the first and second placements on an array, since
the two additional block indices simply give $q^2$ copies.
The triangle inequality and \eqref{eq:cubecloseness}
therefore give
\[
        D_y(P)\ge 2\lambda R_J-2(2L+4)\ge\lambda R_J
\]
by the bound on $J$, independently of the lists and their lengths.
\end{proof}

\subsection{Bounds on dyadic blocks}\label{sec:r16_blocks}
\sectionopening{In this subsection, we estimate the distance on a
dyadic block in \eqref{eq:cubedyadic}. Lemma~\ref{lem:cubethin}
bounds the tail on such a block, as required for
\eqref{eq:cubetail}.}

First suppose only that
\[
             D_y(S_0)\le L,\qquad
        d((h_i)_*y,y)\le (i+1)L\quad(0\le i<j)
\]
for $j\le J$, $L\ge0$. We allow additional
positions on which the $h_i$ act trivially.
Put $D_i=D_y(S_i)$. The second half of $S_{i+1}$
is $h_i^{-1}S_i$, so its displacement is at most
$D_i+2(i+1)L$ by Lemma~\ref{lem:cubetri}. Applying
\eqref{eq:cubesub} and the Euclidean triangle inequality gives
\[
 D_{i+1}\le\sqrt{D_i^2+(D_i+2(i+1)L)^2}
         \le\sqrt2 D_i+2(i+1)L.
\]
Divide by $R_{i+1}$ and sum from $i$ to $j-1$.
Since $i+k+1\le(i+1)(k+1)$, the total increment
is bounded above by
\[
 \frac{(i+1)L}{R_i}\sqrt2\sum_{k\ge0}(k+1)2^{-k/2}
 =\frac{(i+1)L}{R_i}(8+6\sqrt2)
 \le17\frac{(i+1)L}{R_i}.
\]
This gives
\[
 \frac{D_y(S_j)}{R_j}\le
 \frac{D_y(S_i)+17(i+1)L}{R_i}
               \quad(0\le i\le j),\qquad
        D_y(S_j)\le18L R_j .
\]
For a suitable flag we obtain
\begin{equation}\label{eq:cubedyadic}
     \lambda R_i-17(i+1)l\le D_y(S_i)\le18l R_i
                                      \quad(0\le i\le J).
\end{equation}
For the first $k$ positions $U_k$, $1\le k\le M$,
let $2^i$ be least with $2^i\ge k$. Then $2^i<2k$ and
$U_k\subseteq S_i$. Thus
\begin{equation}\label{eq:cubeprefix}
           T_y(U_k,0)\le D_y(U_k)\le 36l\sqrt{k}
\end{equation}
by \eqref{eq:cubesubset} and $\sqrt2\cdot18l\sqrt{2k}=36l\sqrt k$.
This also holds for $k=0$ by the empty placement difference.

\begin{lem}\label{lem:cubethin}
For a suitable flag $y$ and $0\le j\le J$ put
$U=18l R_j$. For every $b>0$ and integer $m\ge0$,
\[
 b^{2m} T_y(S_j,b)\le 5^{m(m+1)}U^{2m+1}.
\]
If a permutation of the positions exchanges
$S_j$ with a disjoint block $S'$ and carries $y$
to a flag close to it with shift at most $27R_j$,
then
\begin{equation}\label{eq:cubethin}
       b^4 T_y(S',b)\le (H R_j)^5,\qquad H=450 .
\end{equation}
\end{lem}
\begin{proof}
Write $T(b)=T_y(S_j,b)$. We prove
\begin{equation}\label{eq:cubestep}
              b^2 T(5b)\le U^2 T(b)\qquad (b>0).
\end{equation}
For $b\le U$ this follows by monotonicity. Otherwise
$b>(j+1)l$ since $j+1\le3R_j$ by the binomial lower
bound $R_j\ge1+j(\sqrt2-1)$.

Adjoin a disjoint copy $S_j'$ of $S_j$ to $P$.
Let $y_0$ use the original positions and let $x$ use
$S_j'$ in place of $S_j$, leaving the remaining positions
unchanged. Repeat both on the union and put $Y=[x:y_0]_{2b}$.
To compare placements of $Y$ differing on the first bit,
adjoin one more position outside this entire union and move
the original first bit there. To compare $Y$ with $(h_i)_*Y$
for $i<j$, extend $h_i$ by the identity on $S_j'$.
Both operations fix the placement of $x$, since $h_i$
moves only positions in $S_j$.

In either comparison the two placements of $y_0$ are close
with shift $h$ equal to $l$ or $(i+1)l$, respectively.
Each agrees with $x$ off $S_j$ and uses no position of
$S_j'$ on $S_j$. Thus all four ordered tails against $x$
at $b$ equal $T(b)$ by Lemma~\ref{lem:cubetri}.
Clipping commutes with placement. Apply Lemma~\ref{lem:cubeclip}
with $a=2b$ and $h\le b$, so both denominators are at
least $b$. The resulting distances are at most
$2h\sqrt{T(b)/b}$. Hence the preceding dyadic estimate
applies to $Y$ with $L=2l\sqrt{T(b)/b}$, giving
$D_Y(S_j)\le18L R_j$.

Now duplicate the original $S_j$ in two placements of the
whole enlarged index set, keeping $S_j'$ fixed. The tail
for $y_0$ is still $T$ by pullback. Each placement of $Y$
is close to the corresponding one of $y_0$ with shift $2b$.
By \eqref{eq:cubemove} and \eqref{eq:cubetailone},
\[
 b T(5b)\le b T_Y(S_j,b)\le\tfrac14 D_Y(S_j)^2
                    \le U^2 T(b)/b .
\]
This proves \eqref{eq:cubestep}, including when $T(b)=0$.

Apply the recurrence at $b/5^k$ for $1\le k\le m$.
Since $T(b/5^m)\le T(0)\le D_y(S_j)\le U$, we get
\[
 T(b)\le T(b/5^m)\prod_{k=1}^m\frac{5^{2k}U^2}{b^2},
\]
as claimed. For the exchanged block the displacement is at
most $U+54R_j=108R_j$ by Lemma~\ref{lem:cubetri}. This
proves \eqref{eq:cubethin} for $b\le H R_j$ by bounding
the tail by the displacement. Otherwise $b/6\ge54R_j$,
so \eqref{eq:cubemove} applied to both placements of the
permuted flag gives $T_y(S',b)\le T(5b/6)$. Taking $m=2$
gives
\[
 b^4 T_y(S',b)\le (6/5)^4 5^6 U^5
 =32400 U^5\le (8U)^5\le(H R_j)^5 .
\]
\end{proof}

\subsection{A subspace for each test}\label{sec:r16_subspace}
\sectionopening{In this subsection, we use Corollary~\ref{cor:polwindow}
to construct a neutral subspace. The lower bound
\eqref{eq:cubebigtest} and upper bound \eqref{eq:cubesmalltest}
give \eqref{eq:smallrequests}.}

Let $S\subseteq P$ be $h$ distinguished positions,
ordered, and set $B=\mathbb B_h$, $\rho=\mathbb B(P)$.
Retain the original positions for $y$ and move the
positions of $S$ to a new factor with index $B$,
obtaining $z$ on $W^{B\times\rho}$. Let $y_0=y^B$
on this power and put $Y=[z:y_0]_a$, $a>0$. Use
Corollary~\ref{cor:polwindow} with $x=y$ and
this $Y$, and denote the resulting subspace by
$X$. We claim
\begin{align}
 T_y(S,0)&\le 2a m_\tau(X)+2T_y(S,a),
                                             \label{eq:cubebigtest}\\
 2a m_f(X)&\le L+2T_y(U,0) .\label{eq:cubesmalltest}
\end{align}
For the second statement $U$ is an ordered set of
$k$ other positions disjoint from $S$, $I=\mathbb B_k$,
and $f$ on $I\times B$ satisfies
\[
                f_{U,S} y(t)\subseteq y(t-L)
                                  \qquad(L\ge0),
\]
where $f_{U,S}$ acts on the indicated positions
for each fixed choice of all other coordinates.

By \eqref{eq:polwindow} and the definition of $m_f$,
\[
       2a m_f(X)=\frac{1}{|I|\,|B|\,|\rho|}
           \int_\R e_{f^{[\rho]}}(Y(t)^I)\,dt.
\]
For subspaces $D,E$,
\begin{equation}\label{eq:cubeslip}
      e_f(D)\le e_f(E)+\operatorname{dist}(D,E).
\end{equation}
Indeed the triangle inequality for $e$ gives an
error $e(fD,fE)+e(E,D)$ bounded by
$e(D,E)+e(E,D)$. Here $f(D\cap E)\subseteq fD\cap fE$,
so rank exactness gives
\[
 e(fD,fE)\le r(fD)-r(f(D\cap E))
 =e(D,E)-e(D\cap\ker f,E)\le e(D,E).
\]
This includes singular maps.

For \eqref{eq:cubebigtest} take $I=B,f=\tau$.
With $z$ in place of $Y$ the normalized integral
is $T_y(S,0)$, since the permutation moves the
coordinates in $S$ to the additional factor $I$. By
\eqref{eq:cubeslip} the error is at most
$d_1(Y,z)=2T_y(S,a)$ by \eqref{eq:cubeclip}.

For \eqref{eq:cubesmalltest} first replace $Y(t)^I$
by $z(t)^I$, which can only increase the excess.
Indeed $f^{[\rho]}$ preserves both bounds
$y(t\pm a)^{I\times B}$ by scalar linearity.
For a linear map $g$ preserving $A\subseteq D$
we have
\[
        e_g((Z+A)\cap D)\le e_g(Z).
\]
Its image is contained in $(gZ+A)\cap D$.
Taking a common sum with $A$ and then a common
intersection with $D$ cannot increase the excess
of $gZ$ over $Z$. Indeed
$e(U+A,V+A)=e(U,V+A)\le e(U,V)$ by the sum formula,
and $e(U\cap D,V\cap D)=e(U\cap D,V)\le e(U,V)$
by the intersection formula. No equality of the image
of an intersection with the intersection of images is needed.

Now let $z'$ be the placement in which also
$U$ has been moved out into the additional factor $I$.
The normalized integral of the rank distance
from $z^I$ to $z'$ is $2T_y(U,0)$ because these
placements differ precisely at $U$. Use
\eqref{eq:cubeslip} again. At $z'$ the image
is contained at every level in $z'(t-L)$ by
the hypothesis on $f_{U,S}$. Indeed, fixing all unused
bits, including the original positions in $U\cup S$, identifies
the two new factors in order with the $U,S$ positions of $y$.
Thus the matrix sends the slice into the required shifted slice.
For $k=0$ the first factor has one element and $z'=z^I$.
Consequently the excess at $z'(t)$ is at most
$r(z'(t-L))-r(z'(t))$. Integrating on a sufficiently large
symmetric interval leaves a strip of width $L$ at each end,
with full rank on the left and zero on the right. Division by
$|I|\,|B|\,|\rho|$ gives $L$, proving the claims.

\paragraph{Fixing the constants.}
With $u=\sqrt{\log_5(128\cdot54^2/\lambda^2)}$ we have
\[
 \log_5(A_m/54)=\frac{m(m+1)+u^2}{2m-1}.
\]
This tends to infinity, so a minimizing integer $m$ exists.
Also $m(m+1)\ge2(2m-1)$ for every positive integer $m$,
whence $A=A_m\ge54\cdot25$ and $K_0=A+1\le2A$.
For comparison, taking $m'=\lceil u\rceil$ gives
$\log_5(A_{m'}/54)\le m'+2\le u+3$.
Thus $K_0\le108\cdot5^{u+3}$. Since
$\lambda^2=c^3/115200$, we have
$\log K_0=O(1+\sqrt{\log(1/c)})$ and hence
$K_0^2\ll_\eta c^{-\eta}$ for every $\eta>0$.
This proves the asserted dependence once the formula for
$\gamma$ is established.

For $j\ge17$ we have $j+1\le2^{j/4}$, first at $17$
and then by induction since $(j+2)/(j+1)\le19/18<2^{1/4}$.
For the stated $j_0$ we also have $38l/\lambda\le2^{j/4}$
for $j\ge j_0$. Multiplication gives
$19(j+1)l\le\lambda R_j/2$. In a test at level $j$
choose $J>j$. Put $h=2^j$ and $S$ the \emph{second}
block of length $h$. Use as the list $g_i$ the
matrices $(f_i)_{U_{k_i},S}$ for $k_i\le h$
and zero for $k_i>h$.

For the corresponding suitable flag $y$ put $R=R_j$,
$T(b)=T_y(S,b)$ and $a=K_0R$. The interchange $h_j$ has
shift $(j+1)l$, so \eqref{eq:cubedyadic} and the change of
flag bound give
\[
 D_y(S)\ge\lambda R-19(j+1)l\ge\lambda R/2.
\]
The total shift for the two placements is at most
$2(j+1)l\le R$. Therefore for $b>R$, by \eqref{eq:cubemove}
and Lemma~\ref{lem:cubethin} on the first block,
\[
 T(b)\le T_y(S_j,b-R)\le\frac{B_m R^{2m+1}}{(b-R)^{2m}}.
\]
Using $a-R=AR$ and $B_m/A^{2m-1}=\lambda^2/128$ yields
\[
 T(a)\le\frac{\lambda^2 R}{128A},\qquad
 \int_a^\infty T(b)\,db\le\frac{\lambda^2R^2}{128(2m-1)}.
\]
By \eqref{eq:cubedtwo} and equality of the two ordered tails,
\[
 \frac{\lambda^2 R^2}{16}\le\frac{D_y(S)^2}{4}
 =\int_0^\infty T(b)\,db\le K_0R T(0)+\frac{\lambda^2R^2}{128}.
\]
Thus $T(0)\ge7\lambda^2R/(128K_0)$ whereas
$2T(a)\le4\lambda^2R/(128K_0)$. By \eqref{eq:cubebigtest},
\[
 m_\tau(X)\ge\frac{T(0)-2T(a)}{2K_0R}
 \ge\frac{3\lambda^2}{256K_0^2}\ge\gamma .
\]
For $k_i\le h$ use
\eqref{eq:cubesmalltest} and \eqref{eq:cubeprefix}
to get
\[
      2K_0 R\,m_{f_i}(X)
           \le w_i+72l\sqrt{k_i}
           \le 2K_0\big(\log_2(i+2)+\sqrt{k_i}\big).
\]
Here $w_i\le6+2\log_2(i+1)\le8\log_2(i+2)$.
For $k_i>h$ use $m_{f_i}(X)\le1$. Thus in all cases
\begin{equation}\label{eq:logrequests}
 m_{f_i}(X)\le\frac{\log_2(i+2)+\sqrt{k_i}}{\sqrt h}.
\end{equation}
Since $\log_2(i+2)\le i+1\le r$, this proves
\eqref{eq:smallrequests} with the stated $\gamma$. The estimates for a suitable flag are independent
of $J$ once $J>j$.

\subsection{One scale for all the corners}\label{sec:r16_scale}
\sectionopening{In this subsection, we choose one scale at which
\eqref{eq:cuberows} holds for every subset of the first $n$
blocks. This completes the proof of Theorem~\ref{th:simcubes}.}

Suppose $n\ge1$. Put $s=\max(1,\lceil\log_2 n\rceil)$ and
$N=2^s$, so $n\le N\le2n$. Choose $0<\delta\le1/2$
with $2N\delta\le\epsilon$. Choose
$0<\theta\le\epsilon$ with $(1+2\theta)^2\le1+\delta$.
For each $0\le i\le J-s$ divide $S_{i+s}$ into
$N$ consecutive blocks of $2^i$ coordinates. Use an
additional list with the following permutation
matrices for each $i$, ordered by increasing $i$.
\begin{enumerate}
\item Interchange the first block with any of
the $N$ blocks, including the identity.
\item Order the $M_0=2^n$ elements of $\mathbb B_n$.
For the cycle through them in order and the transposition
of the first two, include $P_i(g)$ defined as follows.
Index the first $n$ blocks by $[n]\times[2^i]$, one block
per first index. For each fixed second index apply $g$
to the corresponding $n$-tuple of bits. Fix all other bits.
\end{enumerate}
The same definition for arbitrary $g$ gives
$P_i(g_1g_2)=P_i(g_1)P_i(g_2)$ by evaluation on each $n$-tuple.
Any adjacent transposition is conjugate to the listed one
by a power of the cycle. Expressing the inverse power by
a nonnegative power gives length at most $M_0+1$.
Sorting successively by adjacent inversions takes at most
$M_0(M_0-1)/2$ exchanges, since each removes one inversion.
Reversing these exchanges therefore expresses every permutation
by fewer than $M_0^3$ listed factors.

There are $F=N+2$ entries per scale. For an entry of index
$d<F(i+1)$ the shift is $w_d\le4(d+1)\le4F(i+1)$
since $2^d\ge d+1$. Shifts add under composition by successive
inclusion, so every $P_i(g)$ has shift at most $4M_0^3 F(i+1)$.
Choose $i_0$ so large that for every $i\ge i_0$,
\[
 17(i+1)l\le\lambda R_i/2,\qquad
 4M_0^3 F(i+1)\le\min(1,\theta\lambda/2)R_i .
\]
This choice precedes that of $J$ and the flag. By
\eqref{eq:cubedyadic}, the quantities $v_i=D_y(S_i)^2/R_i^2$
then lie in $[(\lambda/2)^2,(18l)^2]$ for $i_0\le i\le J$.

Set
\[
 p=1+\left\lfloor\delta^{-1}\log\big((36l/\lambda)^2\big)
          \right\rfloor .
\]
If $J\ge i_0+ps$, some $i=i_0+ks$ with $0\le k<p$
satisfies $v_{i+s}\ge(1-\delta)v_i$. Otherwise iteration
would give
\[
 v_{i_0+ps}<(1-\delta)^p(18l)^2
 \le e^{-p\delta}(18l)^2<(\lambda/2)^2 .
\]

Put $d_*=D_y(S_i)>0$ and write $B(U)$ for the
union of blocks indexed by $U$ at this scale.
The displacement of every single block is at most
$(1+2\theta)d_*$, since its interchange is an
involution with shift at most $\theta d_*$.
The displacement squared on the union of all
blocks is at least $N(1-\delta)d_*^2$ by the
choice of scale and $R_{i+s}^2=N R_i^2$. Hence
\begin{equation}\label{eq:cuberows}
       \left|D_y(B(U))^2/d_*^2-|U|\right|
                        \le 2N\delta\le\epsilon .
\end{equation}
Indeed add the upper bounds for the individual
blocks in $U$ by \eqref{eq:cubesub}. For the lower
bound subtract the analogous upper bound for the
complement from the lower bound for all blocks. Explicitly
the resulting lower bound after division by $d_*^2$ is
$N(1-\delta)-(N-|U|)(1+\delta)=|U|-(2N-|U|)\delta$.
Also the single-block tails satisfy
\eqref{eq:cubethin} by the shift bound $R_i$,
using the first assertion of Lemma~\ref{lem:cubethin}
on the original first block.

Take $\kappa=\mathbb B(P)\times\mathbb B(P)$,
$A_g=(P_i(g),P_i(g))$. This is a permutation
action by construction. Place $y$ in the first factor and
repeat it over the second to obtain $y_0$. For a subset $S$
of the first $n$ blocks put
\[
               y_S(t)=\tau_{B(S)}y_0(d_*t).
\]
This is a placement using the second factor on
$B(S)$, so the two placements for $S,T$ differ
exactly on $B(S\triangle T)$. Rescaling divides
the distance by $d_*$ and sends the tail at $b$
to the old tail at $b d_*$ divided by $d_*$,
by substitution. Thus \eqref{eq:cuberows} and
\eqref{eq:cubethin} give \eqref{eq:cubeside}
and \eqref{eq:cubetail} with $C=(2H/\lambda)^5$.
The steps remain neutral.

For the higher powers, an edge corresponds to a single block
$B$. It has displacement at most $54R_i+2R_i=56R_i$ by
comparison with the first block. For $u\ge4R_i$ the same
comparison and \eqref{eq:cubemove} give
\[
 T_y(B,u)\le T_y(S_i,u/2)
 \le 2^{2m}B_m R_i^{2m+1}/u^{2m}
\]
by Lemma~\ref{lem:cubethin}. For $0<u<4R_i$ the last bound
still holds since $56\cdot4^{2m}\le2^{2m}B_m$.
Set $u=bd_*$ and use $R_i/d_*\le2/\lambda$ to obtain the
asserted bound for an edge. For $r>0$ join the two vertices
by $r$ edges. The excess triangle inequality gives
$T_{x,z}(v+w)\le T_{x,y}(v)+T_{y,z}(w)$ by inserting
$y(t+w)$ in the integral. Assigning shift $b/r$ to each
edge gives the factor $r^{2m+1}$. For $r=0$ the tail vanishes
by nesting.

If $(g,g)\tau_S=\tau_T(g,g)$ on two vectors in $\mathbb B_n$,
applying this identity for each second index
gives $A_g\tau_{B(S)}=\tau_{B(T)}A_g$ on the
larger pair. Also $A_g y_0(t)\subseteq
y_0(t-\epsilon d_*)$ by the word in the two listed generators
and a permutation of the repetition index. Indeed the shift
for $P_i(g)$ is at most $\theta\lambda R_i/2\le\epsilon d_*$,
and the array action uses precomposition by the inverse on
each index. Consequently
\[
 A_g y_S(t)=\tau_{B(T)} A_g y_0(d_*t)
 \subseteq\tau_{B(T)}y_0(d_*(t-\epsilon))=y_T(t-\epsilon).
\]
This proves \eqref{eq:cubegate}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:simcubes}]
Let $q$ be one plus the number of tests, reserving the
extra list for the corners. Choose $J$ greater than every
requested level and satisfying the bound in
Proposition~\ref{prop:cubesupply}. For $n\ge1$ impose also
$J\ge i_0+ps$ as above. All these lower
bounds are known before choosing the system or the flags.
Now form all lists
for this $J$ and apply the proposition, whose threshold
is independent of their lengths and entries. For $n=0$ use
an empty additional list and take the one-step
flag at zero in one coordinate with trivial action.
There is just one vertex, whose positive-shift tail is zero,
and the gate inclusion follows from nesting.
The construction of each $X$ by
Corollary~\ref{cor:polwindow} keeps the common
system unchanged. Thus $\gamma,C,j_0$ are independent
of the number of tests, of $n$, of $\epsilon$ and of $K$.
\end{proof}

\section{A common limit of the matrix tests}
\label{sec:matrixlimit}

\sectionopening{In this section, we prove that the rank and degree
inequalities persist in the limit (Theorem~\ref{th:limmodels}).
Applying this to Theorem~\ref{th:simcubes}, we obtain a single
system for all the matrix tests in Corollary~\ref{cor:limrequests},
under the same Hypothesis~\ref{hyp:bitprice}.}

The family of all tests is countable. To
pass to a limit we must take some care with
heights. Even if a representative of $X$ realizes
the largest limiting degree, applying a lattice
operation to that representative need not preserve
this property. We give a limit argument using
only a special case of the inequality of Proposition~\ref{prop:twotilts}.
This avoids assuming convergence of the degrees
of subspaces obtained by intersection.

\subsection{A form of the inequality suitable for limits}\label{sec:r16_major}
\sectionopening{In this subsection, we replace the inequality of
Proposition~\ref{prop:twotilts} by the implication from
\eqref{eq:limmajor} to \eqref{eq:limtilts}.
Lemma~\ref{lem:limmajor} proves the converse, which allows us
to recover the proposition in the limiting system.}

For a modified degree $u$ in arity $k$ write
\[
          H_u(\mu)=\max_X\{u(X)+\mu r(X)\}.
\]
This is finite, nonnegative and $k$-Lipschitz,
by the earlier existence argument, the zero
subspace and $0\le r(X)\le k$. Consider two modified degrees
$u,t$ with disjointly supported pairs of tests,
in arities $k,n$. For finitely many $c_i\ge0$
and real $\alpha,p,a_i$ suppose
\begin{equation}\label{eq:limmajor}
      H_u(\mu)\le \alpha+p\mu+
                     \sum_i c_i(\mu-a_i)_+
                             \qquad(|\mu|\le L_t+1).
\end{equation}
In the systems of Theorem~\ref{th:farflag},
Proposition~\ref{prop:twotilts} gives
\begin{equation}\label{eq:limtilts}
      (u*t)(U)\le n\alpha+p\,t(W^n)+\sum_i c_i H_t(-a_i)
\end{equation}
for every finite-height $U$. Indeed for each
subdivision the constant and linear terms sum with
weights $p_j$ to the first two terms on the
right. Use \eqref{eq:sloperamp} for each positive
part.

\begin{lem}\label{lem:limmajor}
Conversely, \eqref{eq:limmajor} implying
\eqref{eq:limtilts} for all such data gives the
conclusion of Proposition~\ref{prop:twotilts} for
arbitrary $h$. Here the rank, degree and support
assumptions of an exact system suffice, without
any distinguished flags.

More precisely, write $S_*(u,t)$ for the supremum
of the finite sums in \S\ref{sec:r15_combined}. Then
\begin{equation}\label{eq:majorinf}
 S_*(u,t)=\inf_{\eqref{eq:limmajor}}
 \left(n\alpha+p\,t(W^n)+\sum_i c_i H_t(-a_i)\right).
\end{equation}
The infimum is unchanged if one requires $p=0$ and
$\sum_i c_i=k$. For two pairs of degrees of the same
respective arities, even in different systems, we have
\begin{equation}\label{eq:majorstable}
 |S_*(u,t)-S_*(u',t')|
 \le n\|H_u-H_{u'}\|_{\infty,[-B,B]}
    +k\|H_t-H_{t'}\|_{\infty,[-A,A]},
\end{equation}
where $A=\max(L_u,L_{u'})$ and $B=\max(L_t,L_{t'})$.
\end{lem}
\begin{proof}
For subdivisions $\mathcal P,\mathcal Q$ of $u,t$ write
$q_i,\nu_i$ and $p_j,\mu_j$ for the respective weights
and slopes. We use only the single-degree estimates here.
By \eqref{eq:sloperamp}, since $H_u(x)$ is the maximum
at parameter $-x$ in \S\ref{sec:r15_slopes},
\[
 0\le H_u(x)-\sum_i q_i(x+\nu_i)_+
       \le k\gamma/4\qquad(x\in\R)
\]
for mesh $\gamma$ of $\mathcal P$. Thus for fixed $\mathcal Q$
the supremum of $S(\mathcal P,\mathcal Q)$ over $\mathcal P$
is exactly $\sum_j p_j H_u(\mu_j)$, with error at most
$kn\gamma/4$ at the indicated mesh. Reversing roles gives
\[
 S_*(u,t)=\sup_{\mathcal Q}\sum_j p_j H_u(\mu_j)
         =\sup_{\mathcal P}\sum_i q_i H_t(\nu_i).
\]
These identities also define the same symmetric numerical
quantity when the two degrees belong to different systems.

For any majorant in \eqref{eq:limmajor}, evaluate it at
the $\mu_j$, multiply by $p_j$ and sum. The affine terms
give exactly $n\alpha+p\,t(W^n)$, regardless of the sign
of $p$. Each ramp with knot $a$ gives at most $H_t(-a)$
before multiplication by its nonnegative coefficient.
This proves the lower bound on the infimum. Conversely the
displayed mesh estimate supplies a majorant on the whole
line with $\alpha=k\gamma/4$, $p=0$, $c_i=q_i$ and
$a_i=-\nu_i$. Its value is
\[
 nk\gamma/4+\sum_i q_i H_t(\nu_i)
              \le nk\gamma/4+S_*(u,t).
\]
As $\sum_i q_i=k$, letting $\gamma$ tend to zero proves
both forms of \eqref{eq:majorinf}. In particular no
alignment of knots or uniqueness at ties is needed.

Under the stated implication we now have
$(u*t)(U)\le S_*(u,t)$. For the function $h$ of
Proposition~\ref{prop:twotilts} we have $H_u\le h$.
In the first supremum above one may restrict to arbitrarily
fine $\mathcal Q$: for each fixed $\mathcal P$ the sum
$S(\mathcal P,\mathcal Q)$ tends to $\sum_i q_i H_t(\nu_i)$
as the mesh of $\mathcal Q$ tends to zero. Hence the assumed
bound $M$ for all sufficiently fine subdivisions yields
$S_*(u,t)\le M$, even for discontinuous $h$.

Finally compare first $(u,t)$ with $(u',t)$ using the same
$\mathcal Q$ in the first supremum. All slopes are in
$[-B,B]$ and their weights sum to $n$. Then compare
$(u',t)$ with $(u',t')$ using the same subdivision of
$u'$ in the second supremum. Its slopes are in $[-A,A]$
with total weight $k$. This proves \eqref{eq:majorstable}.
\end{proof}

\subsection{Rank limits with all countable supports}\label{sec:r16_limits}
\sectionopening{In this subsection, we prove Theorem~\ref{th:limmodels}
by choosing representatives with disjoint supports and comparing
the maxima of modified degrees. We then pass from finite
families of tests to the countable family in
Corollary~\ref{cor:limrequests}.}

In this section keep $K$ and the ultrafilter of
the factorial scale fixed. By a system we now mean
the ranked $\mathcal B$-module with support action
and degree conditions of \S\ref{sec:condition}
at $\delta=0$, omitting the distinguished flags.
Include the product rank formula \eqref{eq:condrank}
and the implication \eqref{eq:limmajor}--\eqref{eq:limtilts}.
Require also the following approximation property.
For every permutation $g$ fixing a countable $R$
pointwise and every finite list of specified
subspaces, a single automorphism of $W$ with neutral
graph supported off $R$ can approximate the action
of $g$ on the whole list to any given accuracy.
This holds in \S\ref{sec:prodslopes} by using a
common finite support for the approximations.
No uniform bound on its size is needed.

\begin{thm}\label{th:limmodels}
Every sequence of these systems admits a limit
of the same kind along any nonprincipal ultrafilter
on the positive integers, with the following
properties.
\begin{enumerate}
\item Sequences of specified subspaces in fixed
arity with uniformly bounded heights define
specified subspaces in the limit. Finite operations
on these classes, including the fixed matrix
operations, and ranks are given by the respective
operations on representatives and limits of ranks.
Neutral subspaces pass to neutral subspaces.
\item The approximation property above holds
with equality on any given family of subspaces separable
in rank distance in each arity. The automorphism may depend
on the family. It simultaneously preserves every subspace
supported on $R$, as a subspace.
\item The conclusions for pairs of modified degrees, product degrees, corners and
quotient slopes of
\S\ref{sec:prodslopes} hold in the limit.
\end{enumerate}
\end{thm}

\begin{proof}
Apply Lemma~\ref{lem:limitmodule} with $\mathcal B$ fixed.
Write $\mathcal V$ for the new ultrafilter. Every sequence
of specified subspaces has a common countable support, by
taking the union over the positive integers. Thus the restriction
to supported representatives in Lemma~\ref{lem:condoptimal}
is automatic here. In arity $k$ the rank diameter is at most
$k$. Since the cofinite tails belong to $\mathcal V$ and have
empty intersection, Lemma~\ref{lem:r14_minimum} gives
\[
 H(X)=\min_{[X_m]=X}\lim_{\mathcal V}H_m(X_m).
\]
If this minimum is finite, set $X_m=0$ off the set where
$H_m(X_m)\le H(X)+1$ for a minimizing sequence. This changes
neither its class nor its limiting height. Conversely any
uniformly bounded sequence of heights gives a finite-height
class. By \eqref{eq:condlip}, $V_D$ has the same limit on
all representatives. Thus this one choice realizes the degree
$V_D-H$ at every fixed twist $D$, and arbitrary representatives
give \eqref{eq:bestrep}. In particular neutral sequences have
neutral classes by nonnegativity.

Retain the rank closure of these finite-height classes.
As in the proof of Lemma~\ref{lem:condoptimal}, the degree
inequality \eqref{eq:condfibre} passes using minimizing
representatives on its left and \eqref{eq:bestrep} on its
right. Its finite-height operations, including the fixed
matrix operations using their graphs, extend to the closure
by rank continuity. The realization gives the same operations
on any representatives, also for retained classes of infinite
height. This uses no assertion that an intersection of two
minimizing sequences is minimizing. Site permutations act
termwise and preserve the minimum since the inverse permutation
carries representatives back. The remaining degree identities
and the disjoint action condition pass by the same argument
as in Lemma~\ref{lem:condoptimal}, which uses no distinguished
flags for these assertions.

For the second assertion combine countable dense subsets
in the different arities into one list and choose representatives.
At index $m$ approximate the action of $g$ to
within $1/m$ on the first $m$ representatives,
or on all of them for a shorter list. The graphs
are neutral, with a common countable support
off $R$. Their limiting subspace is a graph
of an automorphism. Indeed both coordinate
projections are onto, and the intersections
with the coordinate axes are zero, by the
corresponding subspace identities. The graph
is $K$-linear by the scalar action. Images by
this graph are computed by repetitions,
intersections and projections, so the limiting
automorphism implements $g$ exactly on the list.

Both the automorphism and $g$ act isometrically on
subspaces, the former by rank exactness for the graph and
its inverse. Thus equality extends from the list to the
given family.

We next prove the disjoint product formula before using it
to analyze the action on $R$. In fact, given countably many
pairwise disjoint countable supports $S_i$, fix disjoint
countably infinite sets $D_i$ outside their union. Every
class supported on $S_i$ can be represented on $S_i\cup D_i$
at every index, retaining minimum height whenever applicable.
Indeed let $C$ be the union of supports of its chosen representatives.
Map $C\setminus S_i$ injectively into $D_i$ while fixing $S_i$,
then extend to a permutation of $\Omega$ since the complements
of both countable sets have cardinality $|\R|$. Applying this
single permutation at every index fixes the limiting class and
preserves each height. For countably many classes on $S_i$ one
may take the union of all their representative supports as $C$
and use the same permutation throughout. For a larger family
one may instead make individual choices, with no assertion
of exact relations at each index between independently moved
representatives.

In particular, representing two disjointly supported classes
in this way and taking limits of ranks of the repeated
intersections proves \eqref{eq:condrank}. Let $\Gamma$ be the
graph obtained above. For every $X$ supported on $R$,
\[
 r\big((X\times X)\cap\Gamma^{[2]}\big)
   =r(X\boxtimes\Gamma)=r(X)r(\Gamma)=r(X),
\]
where $\Gamma^{[2]}$ acts on the two columns coordinatewise.
Both column projections on this intersection are injective
and have image in $X$, hence are onto $X$ by strictness of
rank. This proves the simultaneous preservation assertion.

For the two pairs of tests defining the modified degrees,
use one permutation for each pair as above. Leave the
representatives of the target $U$ unchanged. The ranks of
its intersections with the moved tests still converge to
the prescribed ranks, since the tests represent the same
classes and intersection is continuous in rank distance.

Denote by $u_m,t_m$ the modified degrees in system $m$ with these
representatives of the test subspaces. Along the new
ultrafilter,
\[
                    H_{u_m}(\mu)\longrightarrow H_u(\mu)
\]
uniformly on compact intervals, and likewise
for $t$. In fact for a fixed $\mu$ choose a maximizer
in each system. The heights of these maximizers are uniformly bounded,
since the value at zero is zero, while all terms
other than the negative of the height are bounded
by \eqref{eq:condlip} and the arity bounds.
Their class is retained. Inequality
\eqref{eq:bestrep} therefore bounds the limiting
maximum above by the maximum in the limit.
Conversely choose a maximizing subspace in the
limit and representatives attaining the minimum
height. The degree at those representatives
converges to the limit degree, giving the reverse
bound. All rank terms converge for any representatives
of the test subspaces, even when they have infinite
height. Use a finite net and the common Lipschitz
constant to conclude uniformity.

The bounds $L_u,L_t$ depend only on the coefficients and
twists, so \eqref{eq:majorstable} gives
$S_*(u_m,t_m)\longrightarrow S_*(u,t)$. Take representatives
$U_m$ attaining the limiting degree of $U$, replacing them by
zero off a set in the ultrafilter if needed. Applying
\eqref{eq:limtilts} in each system and taking the infimum
by \eqref{eq:majorinf} gives
\[
 (u_m*t_m)(U_m)\le S_*(u_m,t_m).
\]
The left side converges to $(u*t)(U)$ by the choice of
representatives and convergence of the rank terms. Hence
$(u*t)(U)\le S_*(u,t)$, which implies \eqref{eq:limtilts}
for every majorant by \eqref{eq:majorinf}.
Apply Lemma~\ref{lem:limmajor} and
the arguments of Lemmas~\ref{lem:sloclip}
and~\ref{lem:sloapprox} and
Theorem~\ref{th:sloproduct}.
\end{proof}

One cannot in general replace the approximation
property by density of subspaces with finite
support in these limits. Indeed choose
distinct sites $s_1,s_2,\ldots$. At each site use
the two by two matrix units from
\S\ref{sec:prodslopes}, with diagonal sign
$D=E_{11}-E_{22}$ and interchange $P=E_{12}+E_{21}$.
For each $m$ take the neutral graph of the product
of the first $m$ signs. Its limit $X$ is the graph
of an automorphism. If $Y$ has finite support,
choose $s_j$ off that support. The interchange
at $s_j$ applied diagonally fixes $Y$, since
it and its inverse preserve $Y$. It takes $X$ to
the graph of the negative automorphism, since it
conjugates the product to its negative for $m\ge j$.
These two graphs intersect in zero by characteristic
zero and hence have distance two. Since the
interchange preserves distances,
$\operatorname{dist}(X,Y)\ge1$. This distance bound is
attained by the zero space.

In fact even the neutral graphs supported on this fixed
countable set need not be separable. For $A\subseteq\mathbb N_{>0}$
let $X_A$ be the limiting graph formed by using only the
signs with indices in $A$ up to $m$. For $A\ne B$ the two
automorphisms commute and their product is the involution
for $A\triangle B$, since these graph identities pass by
composition. Its two eigenspaces are complementary by the
projections $(1\pm X)/2$, where here $X$ denotes this
involution. They have equal rank because the interchange
at any index in $A\triangle B$ exchanges them. Projection
onto the first coordinate identifies $X_A\cap X_B$ with
the fixed space of the product, of rank $1/2$. Hence
$\operatorname{dist}(X_A,X_B)=1$. The disjoint open balls of
radius $1/3$ about these graphs rule out a countable dense set.

The constructions of \S\ref{sec:neutralcomplement}
continue to apply. In the proof of
Proposition~\ref{prop:polposition} one uses a
neutral automorphism implementing each permutation exactly
on the finite net by Theorem~\ref{th:limmodels}. Its inverse
therefore sends the moved tests back to the original ones,
with zero replacement error in \eqref{eq:polvariance}.
All images have countable support, which suffices
for the subsequent matrix-unit construction at a new site. The fixed
factorial kernel and chart identities still hold.

\begin{cor}\label{cor:limrequests}
Under Hypothesis~\ref{hyp:bitprice}, for each $K$ a single system satisfies
\eqref{eq:smallrequests} for all tests with
$j\ge j_0$, with the stronger bound \eqref{eq:logrequests}
and allowing rational entries. In particular there is
$\alpha>0$ such that for every $r\ge0$ and $\epsilon>0$,
for every $h=2^j$ with $j\ge j_0$ and
$\log_2(r+1)\le\epsilon\sqrt h$ the following holds.
For any $r$ rational matrices $f_i$ on
$\mathbb B_{k_i}\times\mathbb B_h$ with arbitrary
$k_i\ge0$, some neutral $X\subseteq W^{\mathbb B_h}$
satisfies
\[
     m_\tau(X)\ge\alpha,\qquad
     \alpha m_{f_i}(X)\le\epsilon+(k_i/h)^\alpha .
\]
\end{cor}
\begin{proof}
Multiplication by a nonzero integer leaves the image of
a $K$-subspace unchanged when applied to all entries of a
matrix, so clear denominators separately. Enumerate all
integer tests of levels $j\ge j_0$, including the empty
lists. This is a countable family since every test is
finite, even though its auxiliary arities are unbounded.
For a fixed test one subspace must work for its whole list.
Different tests may use different subspaces. Now
use Theorem~\ref{th:simcubes} at index $m$ for
the first $m$ tests, with any desired cube
size and positive error at that index. Apply
Theorem~\ref{th:limmodels}. Each test is
eventually present and its neutral solution
passes to a neutral solution, taking zero before its first
appearance. Indeed each fixed $m_f$ uses only ranks, products,
images and intersections and a constant denominator.
Thus the interchange lower bound and \eqref{eq:logrequests}
hold simultaneously for that list in the limit.
Take $\alpha=\min(\gamma,1/2)$. For $k_i\le h$ use
$\log_2(i+2)\le\log_2(r+1)$ and
$\sqrt{k_i/h}\le(k_i/h)^\alpha$ in \eqref{eq:logrequests}. For $k_i>h$ use
$m_{f_i}(X)\le1$.
\end{proof}

\section{Addition and limits of flags}
\label{sec:flagaddition}

\sectionopening{In this section, we prove completeness for flags of finite second moment
in Lemma~\ref{lem:flcomplete} and study convergence of moments
under passage to the limit in Lemma~\ref{lem:fllimit}. Lemma~\ref{lem:flex}
extends a finite family of opposite pairs to an additive
isometry, which we use in Theorem~\ref{th:exactcube}.}

The limits in \S\ref{sec:additivecube} start with
bounded flags and produce unbounded weights. We retain the
normalizations of \S\ref{sec:orthcopies}. Write $0$
for the flag with its only jump at zero, with value
the whole space for $t\le0$. For flags on a power $V$
of positive rank put $\overline r=r/r(V)$ and
$\overline m_x(A)=m_x(A)/r(V)$. Write $\overline m_x=\overline m_x(V)$.
Order flags by containment at every level. For $c>0$
define $(c x)(t)=x(t/c)$ and put $0x=0$. Write
$x[h](t)=x(t-h)$ for translation of weights.

\subsection{Finite second moments}\label{sec:r16_moments}
\sectionopening{In this subsection, we use truncation
\eqref{eq:fltrunc} to treat flags of finite second moment.
Lemma~\ref{lem:flcomplete} proves completeness for the distance
$d$ used to extend addition below.}

We allow decreasing, left continuous flags whose
ranks tend to the endpoint ranks at $\mp\infty$.
The tail $\overline r(x(t))$ describes a real weight
$U_x$ with
\[
                 \Pr(U_x\ge t)=\overline r(x(t)).
\]
One realization on $0<u<1$ with uniform measure
is $\sup\{t:\overline r(x(t))\ge u\}$, by left
continuity. We require $\mathbb E|U_x|^2<\infty$.
We have $\overline m_x=\mathbb E U_x$ by integrating
the positive and negative tails. The mean on any
specified $A$ converges absolutely, since the error
in subtracting the cutoff at negative levels is
bounded by $1-\overline r(x(t))$, and at positive
levels we can use $\overline r(x(t))$.

Truncate weights to $[-R,R]$ by setting the flag
full for $t\le-R$, zero for $t>R$, and retaining
$x(t)$ for $-R<t\le R$. Denote this by $x_R$.
Thus all weights below $-R$ join the atom at $-R$
and all those above $R$ join the atom at $R$.
One may also round the bounded weights down to a
finite grid of mesh at most $\eta$ containing the
two endpoints. This means using the flag at the
first grid point at least $t$ in the retained
interval. Two nondecreasing truncations or
roundings of the same weights have squared distance
equal to the mean squared difference of the two
scalar functions of $U_x$. Indeed their joint
upper tail at any two thresholds is the smaller
of the two marginal tails, since the steps are
nested. This follows first for step flags by
\eqref{eq:flagmetrics} and then by simultaneous
sampling.

In particular $x_R$ is Cauchy for $d$ as
$R\to\infty$. Define the distance for two flags
by the limit of the distances of their truncations.
Then
\begin{equation}\label{eq:fltrunc}
       d(x,x_R)^2=\mathbb E(|U_x|-R)_+^2,\qquad
       \|x\|^2=d(x,0)^2=\mathbb E U_x^2 .
\end{equation}
The pairing is defined by the limit, equivalently
by $\langle x,y\rangle=(\|x\|^2+\|y\|^2-d(x,y)^2)/2$.
It is homogeneous for nonnegative scalars in
each variable and symmetric, by finite sampling
and passage to the limit. Scalar translation and
positive rescaling preserve differences of weights
or rescale them respectively when applied to both
flags. These claims follow by approximating the
translated or rescaled flags with the corresponding
operations on finite weights, whose errors in $d$
are given by the scalar calculation above.

The triangle and quadrilateral inequalities pass
to these limits. For $b\ge0$ the formula for
$T_{x_R,y_R}(b)$ just restricts the integral in
\eqref{eq:tailxy} to $-R<t\le R-b$. Thus
\eqref{eq:cubedone}--\eqref{eq:cubetailone}
hold by increasing limits. The integrands are
measurable even without separability of the whole
rank space. Indeed, replacing each argument $v$ of
a flag by $2^{-n}\lfloor 2^n v\rfloor$ gives
countably valued measurable approximations converging
in rank by left continuity, and excess is continuous.
The restriction also gives $d(x_R,y_R)\le d(x,y)$.
In particular $d_1\le d$, and $d$ separates flags, by left
continuity. For all real $b$ comparison with
the two zero flags gives
\[
 T_{x,y}(b)\le(-b)_++d_1(x,0)+d_1(y,0).
\]
For fixed $b$ the tail $T_{x,y}(b)$ depends
continuously on the pair
since its change is bounded by the sum of the
$d_1$ distances. Also containment of flags is
closed, since $x\le y$ if and only if $T_{x,y}(0)=0$.
More generally
\begin{equation}\label{eq:flclosed}
   x(a)\cap y(b)\subseteq z(a+b)\ \text{for all }a,b
\end{equation}
is closed for convergence in $d$.

For the proof
write $\delta(A,B)=(e(A,B)+e(B,A))/r(V)$ for
normalized rank distance. For $u>0$ we have
\[
 \delta(x(t),y(t))\le
 \overline r(x(t-u))-\overline r(x(t+u))
                 +d(x,y)^2/u^2 .
\]
Indeed, in \eqref{eq:cubedtwo} use the summand
$T_{y,x}(b)$ on $t-u\le s\le s+b\le t$, where
$s$ is the integration variable in \eqref{eq:tailxy}.
There $e(y(s+b),x(s))\ge e(y(t),x(t-u))$ by nesting.
In $T_{x,y}(b)$ use $t\le s\le s+b\le t+u$,
where $e(x(s+b),y(s))\ge e(x(t+u),y(t))$.
Each triangle has area $u^2/2$. The two lower
bounds therefore sum to at most $r(V)d(x,y)^2/u^2$.
In the two directed excesses defining $\delta$,
insert $x(t-u)$ and $x(t+u)$, respectively in
the directions from and to $y(t)$. The excess
triangle inequality adds just the displayed rank
oscillation after normalization. Letting $y$ tend
to $x$ and then $u$ decrease to zero gives convergence
in rank at every continuity level of the limiting
rank. Continuity of intersection and closedness of
inclusion prove \eqref{eq:flclosed} at triples
of continuity levels. For arbitrary $a,b$ approach
both from below avoiding the countable sets of
discontinuities also at the sum, and use left
continuity.

\begin{lem}\label{lem:flcomplete}
The metric $d$ on flags with finite second moment
is complete. Flags with neutral steps form a closed
subset. Moreover $x_i\to x$ in $d$ precisely when
$\|x_i\|^2\to\|x\|^2$ and $x_i(t)\to x(t)$ in rank
for almost every $t$.
\end{lem}
\begin{proof}
Necessity follows from the preceding estimate,
countability of the rank jumps and the reverse
triangle inequality. Conversely, at each fixed $R$
bounded convergence gives $d_1((x_i)_R,x_R)\to0$,
since the integrand is bounded by one and supported
in $[-R,R]$. By \eqref{eq:flagmetrics} this implies
convergence in $d$, hence also of the truncated norms.
Now \eqref{eq:fltrunc} and
$(|v|-R)_+^2\le v^2-\min(v^2,R^2)$ give
\[
 \limsup_i d(x_i,(x_i)_R)^2
 \le \|x\|^2-\|x_R\|^2 .
\]
The right side tends to zero as $R\to\infty$,
so the triangle inequality proves sufficiency.

For completeness, take a subsequence of a Cauchy sequence $x_i$ with
summable successive distances. Since $d_1\le d$,
the steps are Cauchy in rank at almost every level
by integrating the sum of successive rank distances.
Take their limits there, a decreasing family on
a dense set. Take left limits to define $x$ on
all of $\R$. These exist by completeness of the
rank metric, since distance on nested subspaces
is rank difference. The resulting steps agree
with the limits almost everywhere, by monotonicity
of rank.

Norms are bounded by the triangle inequality.
The formula
\[
    \|x_i\|^2=2\int_{\R} t\big(\overline r(x_i(t))
                                  -\mathbf1_{t<0}\big)\,dt
\]
follows from the scalar weight formula. The
integrands are nonnegative, so the lower limit
inequality for integrals gives both the required
endpoint limits and a finite second moment for
$x$. Indeed a nonzero limiting defect at either
end would force divergence by comparison with
a positive multiple of $|t|$. With the endpoints
established, the scalar weight formula applies to
$x$ by integration of nonnegative functions.
Apply the same lower limit inequality to the
double integral in \eqref{eq:cubedtwo} expanded
using \eqref{eq:tailxy}. Outside a null set of
$(t,b)$ the steps converge both at $t$ and at
$t+b$, by translation invariance on each fixed
$b$ slice and Fubini's theorem. Thus for each
fixed $j$ we obtain
$d(x_j,x)\le\liminf_i d(x_j,x_i)$ along the
subsequence. The Cauchy property proves convergence
of the full sequence. Closedness of neutrality
follows from rank convergence at continuity levels
and then taking left limits.
\end{proof}

\subsection{Adding flags}\label{sec:r16_sum}
\sectionopening{In this subsection, we define addition by
\eqref{eq:flsum} and extend it by the estimate
\eqref{eq:flcontract}. The criterion \eqref{eq:flopposite}
will allow us to recognize opposite flags in the limit.}

For finite step flags $x,y$ with weight lists
$a_i,b_j$ respectively, in strictly increasing order,
put $X_i=x(a_i)$, $Y_j=y(b_j)$ and define
\begin{equation}\label{eq:flsum}
            (x+y)(t)=\sum_{a_i+b_j\ge t} X_i\cap Y_j .
\end{equation}
The sum of subspaces is taken in the ambient
power. This gives a commutative operation.
We will not assume associativity. The normalized
rank at $t$ equals the probability of $U+V\ge t$
for the joint jumps $U,V$ of \eqref{eq:flagmetrics}.
Indeed let $P_{ij}=X_i\cap Y_j$, using
zero for the next step past each last jump.
Add the $P_{ij}$ in decreasing order of $a_i+b_j$,
breaking ties arbitrarily. Each increase of rank
is at most
\[
        r(P_{ij})-r(P_{i+1,j})-r(P_{i,j+1})+r(P_{i+1,j+1})
\]
because the earlier sum already contains
$P_{i+1,j}+P_{i,j+1}$. The upper bounds sum to
$r(V_{\rm amb})$ for the ambient space $V_{\rm amb}$,
as does the actual increase. Thus every bound is
attained. The displayed value divided by the
ambient rank is exactly the joint mass.

Consequently
\begin{align}
   \overline m_{x+y}&=\overline m_x+\overline m_y,
                    &\|x+y\|^2&=\|x\|^2+2\langle x,y\rangle+\|y\|^2,
                                             \label{eq:flnorm}\\
   \overline m_{x+y}(A)&\ge\overline m_x(A)+\overline m_y(A),
                    &\langle x+y,z\rangle&\ge
                   \langle x,z\rangle+\langle y,z\rangle .
                                             \label{eq:flsuper}
\end{align}

Indeed on restricting the two flags to $A$ by
intersections, the sum defined on $A$ is contained
in the restriction of the sum. Compare the means
there, multiplying back by $\overline r(A)$.
Integrate this inequality at the steps of $z$,
using equality of the total means to cancel the
cutoffs. Explicitly, if $z$ has weights
$c_1<\cdots<c_k$, the joint mass formula gives
\[
 \langle x,z\rangle=c_1\overline m_x+
 \sum_{j=2}^k(c_j-c_{j-1})\overline m_x(z(c_j)).
\]
Indeed write each weight of $z$ as its minimum plus
the successive gaps up to that weight. Only the
coefficient of the total mean can be negative.
This proves the pairing inequality.

Addition is order preserving and commutes with
simultaneous nonnegative rescaling and with
translation of either argument, the latter translating
the sum by the same amount. Moreover
\begin{equation}\label{eq:flcontract}
              T_{x+z,y+z}(b)\le T_{x,y}(b),\qquad
                     d(x+z,y+z)\le d(x,y).
\end{equation}
At $b=0$ use
$(x\cap y)+z\le(x+z)\cap(y+z)$, with intersections
taken level by level. Indeed
$T_{x,y}(0)=\overline m_x-\overline m_{x\cap y}$.
Thus the mean of the intersection after adding $z$
is at least $\overline m_{x\cap y}+\overline m_z$,
whereas the first mean increases by exactly
$\overline m_z$. For general $b$ use
$T_{x,y}(b)=T_{x[-b],y}(0)$ and
$x[-b]+z=(x+z)[-b]$. Integrate both orders by
\eqref{eq:cubedtwo}. By commutativity and the
triangle inequality this also gives
\[
 d(x+z,y+w)\le d(x,y)+d(z,w).
\]

By Lemma~\ref{lem:flcomplete} and \eqref{eq:flcontract}
addition extends uniquely and continuously to
all flags of finite second moment. Flags with
neutral steps are closed under it. All the formulas
\eqref{eq:flnorm}--\eqref{eq:flcontract} hold by
continuity. The restricted means are continuous
since the absolute difference is bounded by $d_1$.
Order preservation follows by using the same
truncation and grid on ordered flags. The zero
flag is the identity, as for finite flags.
Any neutral automorphism preserves addition by
transporting the intersections and sums in
\eqref{eq:flsum} and preserving the distances
when the ambient ranks are equal.

The following inclusions hold for all flags of
finite second moment at every real $a,b$,
\begin{equation}\label{eq:flbounds}
       x(a)\cap y(b)\subseteq (x+y)(a+b)\subseteq x(a)+y(b).
\end{equation}
They hold directly for finite flags, since a pair
of weights summing to at least $a+b$ has at least
one weight above or at its respective threshold.
The limit argument in \eqref{eq:flclosed} applies
to both inclusions, since sums of subspaces, like
intersections, are continuous in the rank metric.

In fact for every real $t$ one has the exact formula
\begin{equation}\label{eq:flrationalcuts}
 (x+y)(t)=\bigcap_{q\in\mathbb Q}\big(x(q)+y(t-q)\big).
\end{equation}
We prove the greatest lower bound property directly.
Let $W$ be contained in each rational cut on the
right. For a finite rational grid
$q_0<\cdots<q_n$ of mesh at most $\eta$, put
$X_i=x(q_i)$ and $Y_i=y(t-q_i)$. Then
\[
 \bigcap_{i=0}^n(X_i+Y_i)=
 X_n+Y_0+\sum_{i=1}^n(X_{i-1}\cap Y_i).
\]
Indeed the intersection through index $i-1$ has
the form $X_{i-1}+B$ with $B\subseteq Y_i$.
Intersecting this with $X_i+Y_i$ gives
$B+X_i+(X_{i-1}\cap Y_i)$ by the modular law
twice, since $X_i\subseteq X_{i-1}$. This proves
the identity by induction starting with $B=Y_0$.
Every middle intersection lies in $(x+y)(t-\eta)$
by \eqref{eq:flbounds}. Hence the excess of $W$
over that step is at most $r(X_n)+r(Y_0)$.
With $\eta$ fixed send the endpoints to opposite
infinities. Both ranks tend to zero. Now let
$\eta$ decrease to zero and use left continuity.
This proves the reverse inclusion in
\eqref{eq:flrationalcuts}, the other following
from \eqref{eq:flbounds}.

The same argument proves for every flag $w$ that
\[
 x+y\le w\quad\Longleftrightarrow\quad
 x(a)\cap y(b)\subseteq w(a+b)\quad\text{for all }a,b .
\]
Indeed take $W=(x+y)(t)$ in the grid identity.
Under the condition on the right every middle
intersection lies in $w(t-\eta)$, and the same
endpoint estimate and left limit give $W\subseteq w(t)$.
The converse follows from \eqref{eq:flbounds}.
The shift by $\eta$ retains possible mass on the
line of exact equality of weights.
We will use in particular
\begin{equation}\label{eq:flopposite}
   x+y\le 0\quad\Longleftrightarrow\quad
             x(a)\cap y(b)=0\ \text{whenever }a+b>0 .
\end{equation}
This is the preceding equivalence for $w=0$,
which is full at level zero. Dually,
\eqref{eq:flrationalcuts} shows that $0\le x+y$
if and only if $x(a)+y(b)$ is full whenever
$a+b\le0$, with necessity by \eqref{eq:flbounds}.
It suffices to test $a+b<0$ by approaching $a$
from below and using left continuity.
If $x+y\le0$ and $\overline m_x+\overline m_y\ge0$,
then $x+y=0$ by \eqref{eq:flnorm}, since ordered
flags with equal mean have $d_1=0$. We call $x,y$
\emph{opposite} precisely when $x+y=0$.

\subsection{Passing flags and their moments to the limit}\label{sec:r16_fourth}
\sectionopening{In this subsection, we use the fourth moment bounds
\eqref{eq:flfour} and \eqref{eq:flfouradd} to control truncation
uniformly. Lemma~\ref{lem:fllimit} gives the limit formulas
needed in \S\ref{sec:additivecube}.}

For $p=4$ write $M_4(x)=\mathbb E U_x^4$. We
will use
\begin{align}
 M_4(x)&=12\int_0^\infty b^2
                 (T_{x,0}(b)+T_{0,x}(b))\,db,
                                            \label{eq:flfour}\\
 M_4(x+y)&\le 8\big(M_4(x)+M_4(y)\big).
                                            \label{eq:flfouradd}
\end{align}
For $b\ge0$, \eqref{eq:tailxy} gives
$T_{x,0}(b)=\mathbb E(U_x-b)_+$ and
$T_{0,x}(b)=\mathbb E(-U_x-b)_+$ by integrating
the upper and lower tails respectively. Since
$\int_0^u b^2(u-b)\,db=u^4/12$ for $u\ge0$,
Tonelli's theorem gives \eqref{eq:flfour} even
for infinite fourth moment. Continuity at each
fixed $b$ and Fatou's lemma give lower semicontinuity
under $d$-convergence. Thus the inequality follows by
approximating from finite flags where we use the
joint jumps and $|u+v|^4\le8(|u|^4+|v|^4)$.
First let the mesh tend to zero on a fixed bounded
interval, where fourth moments of the rounded weights
converge, and then let the truncation bounds tend
to infinity.

For $R>0$ put
\[
 S_R(x)=\mathbb E(U_x^2-R^2)_+
       =\|x\|^2-\|x_R\|^2 .
\]
This is continuous in $d$ by contraction under
truncation. We have
\begin{equation}\label{eq:flsquaretails}
 d(x,x_R)^2\le S_R(x)\le M_4(x)/R^2,\qquad
 S_{2R}(x+y)\le 2S_R(x)+2S_R(y).
\end{equation}
The first two bounds follow pointwise from
\eqref{eq:fltrunc}. For the last use
$((u+v)^2-4R^2)_+\le2(u^2-R^2)_++2(v^2-R^2)_+$
on the finite joint jumps and pass by continuity.
Write $\mathcal U'$ for the ultrafilter of
Theorem~\ref{th:limmodels} in this subsection.

\begin{lem}\label{lem:fllimit}
In Theorem~\ref{th:limmodels} suppose $x_m$ are
flags of fixed arity with neutral steps and
$\sup_m M_4(x_m)<\infty$. The levelwise classes
followed by left limits give a flag $x$ with
neutral steps in the limit system. Its mean, norm
and, with another such sequence, its pairing,
distance and each fixed tail are the corresponding
ultralimits. Moreover
\[
             M_4(x)\le\lim_{\mathcal U'} M_4(x_m).
\]
Neutral automorphisms given by their limiting
graphs transport these limiting flags to the
limits of the images. Addition passes to the limit.
All conclusions except the fourth moment assertion
hold already for sequences of finite second moment
satisfying, for each sequence separately,
\[
 \text{for every }\epsilon>0\text{ there exists }R>0
 \text{ with }\{m:S_R(x_m)\le\epsilon\}\in\mathcal U'.
\]
\end{lem}
\begin{proof}
By \eqref{eq:flsquaretails} the fourth moment
hypothesis implies the stated weaker condition.
Using that condition with $\epsilon=1$ gives
$\|x_m\|^2\le C=R^2+1$ on a set in $\mathcal U'$.
The pointwise classes $X(t)=[x_m(t)]$ form a
decreasing family with neutral steps by
Theorem~\ref{th:limmodels}(1). Take
$x(t)=\lim_{u\uparrow t}X(u)$ in rank distance,
which exists by completeness and the rank difference
formula for nested spaces. This gives a left
continuous family of neutral steps. Indeed its rank
is the left regularization of a decreasing function,
and the steps are nested. At a continuity level
of this new rank the inclusions
$x(t+h)\subseteq X(t)\subseteq x(t)$ for $h>0$
give $X(t)=x(t)$. For $L>0$ the ranks
$\overline r(X(L))$ and $1-\overline r(X(-L))$
are at most $C/L^2$ by the second moment bound.
Taking left limits gives the same bounds for $x$.

For two sequences choose $L$ with $\pm L$
continuity levels of both limiting ranks. Such
$L$ omit at most a countable set. Truncate to
$[-L,L]$ and round down on a common grid of mesh
at most $\eta$ with endpoints $\pm L$ and interior
points also at common continuity levels. The step
at $-L$ is forced full and the one at $L$ uses
the original closed upper tail. Thus the rounded
steps in the limit are exactly the classes of the
rounded steps. All finite joint masses converge
along $\mathcal U'$ by the rank formula for
intersections. This gives convergence of the
means, norms, distances and fixed tails for the
rounded flags, since the latter tails are finite
sums of the joint masses times $(u-v-b)_+$.
The distance error per flag is at most $\eta$,
so the triangle inequality and the $d_1$ estimates
give the same limits before rounding. Pairings
follow by polarization. Fourth moments on this
interval have rounding error at most $4L^3\eta$
by the mean value theorem.

In particular $\|x_L\|^2\le C$. Increasing $L$
through these choices gives a finite second moment
by monotone convergence, and likewise gives the
asserted fourth moment inequality when the fourth
moments are uniformly bounded. For any fixed
$\epsilon>0$ and all sufficiently large such $L$,
\eqref{eq:flsquaretails} and monotonicity in $L$
give $d(x_m,(x_m)_L)\le\sqrt\epsilon$ on a set
in $\mathcal U'$. Also $d(x,x_L)\to0$.
Thus the bounded interval limits give all the
claimed metric and mean limits, and again the
pairings by polarization. Transport by limiting
graphs commutes with taking pointwise classes by
finite operations and with taking left limits by
rank continuity.

Finally $x_m+y_m$ satisfies the same square tail
condition by \eqref{eq:flsquaretails}. Denote its
regularized limit by $w$ and its pointwise classes
by $W$. For $a'<a$ and $b'<b$ we have
\[
 x(a)\cap y(b)\subseteq X(a')\cap Y(b')
                      \subseteq W(a'+b'),
\]
by \eqref{eq:flbounds} on representatives, with
$Y$ defined as for $X$. Letting both thresholds
increase to $a,b$ gives containment in $w(a+b)$.
The order characterization following
\eqref{eq:flrationalcuts} gives $x+y\le w$.
Their total means agree by the proved mean limits
and \eqref{eq:flnorm}, so $x+y=w$.
\end{proof}

There is also a useful one-sided rule. If
\[
             \lim_{\mathcal U'} r(x_m(a)\cap y_m(b))=0
                       \quad\text{whenever }a+b>0 ,
\]
then the limit flags satisfy $x+y\le0$. Indeed
the intersections vanish at the level of pointwise
classes. For fixed $a+b>0$ choose slightly smaller
thresholds still having positive sum. The two
left-limit steps at $a,b$ are contained in the
respective pointwise classes at these smaller
thresholds. Use \eqref{eq:flopposite}.

\subsection{Extending an opposite family}\label{sec:r16_extension}
\sectionopening{In this subsection, we use superadditivity
\eqref{eq:flsuper} to prove Lemma~\ref{lem:flex}. For the
opposite pairs in that lemma the sum representing a vector is
independent of the chosen nonnegative linear combination.}

\begin{lem}\label{lem:flex}
Let $(v_i)$ span a real inner product space $E$
by finite linear combinations, with
opposites $v_{i'}=-v_i$. Let $w_i$ be flags of
finite second moment on a common power, with
\[
       w_i+w_{i'}=0,\qquad
       \langle w_i,w_j\rangle\ge(v_i,v_j).
\]
Then there is a unique map $q$ from $E$ to flags satisfying
\begin{align*}
 q(v_i)&=w_i, &q(u+v)&=q(u)+q(v),\\
 q(a u)&=a q(u)\quad(a\ge0),&
 \langle q(u),q(v)\rangle&=(u,v).
\end{align*}
Every expression for $v$ as a nonnegative combination
of the $v_i$ gives $q(v)$ in any order and with any
parenthesization. The map is isometric and for every
real $b$ satisfies
\begin{equation}\label{eq:fltailequality}
 T_{q(u),q(v)}(b)=T_{q(u-v),0}(b)=T_{0,q(v-u)}(b).
\end{equation}
If the $w_i$ have neutral steps then so do all the $q(v)$.
\end{lem}
\begin{proof}
For a vector $u$ consider flags $x$ satisfying
\[
                   \|x\|^2\le (u,u),\qquad
                   \langle x,w_i\rangle\ge(u,v_i)
                                      \quad\text{for all }i.
\]
In fact all the pairing inequalities are equalities
since the sum of the left sides for $i,i'$ is at
most $\langle x,w_i+w_{i'}\rangle=0$ by
\eqref{eq:flsuper}.

Applying this observation just to the pairing
inequalities, with $x=w_j$ and $u=v_j$, gives
$\langle w_j,w_i\rangle=(v_j,v_i)$ for all $i,j$.
In particular the norm bound holds for each $w_j$.

If $x$ satisfies the conditions for $u$ and $a\ge0$,
then \eqref{eq:flnorm} gives
\[
 \|x+a w_i\|^2=\|x\|^2+2a(u,v_i)+a^2(v_i,v_i)
                     \le (u+a v_i,u+a v_i).
\]
Superadditivity \eqref{eq:flsuper} gives the required
pairing lower bounds for $u+a v_i$. Starting at zero,
append one summand at a time, always adding to the
previous result. This constructs a flag for every
vector since a negative coefficient can be replaced
by a positive coefficient on the opposite generator.

Fix one such construction $y$ for $v=\sum_j a_jv_{i_j}$.
For any flag $x$ repeated superadditivity gives
$\langle x,y\rangle\ge\sum_j a_j\langle x,w_{i_j}\rangle$.
Consequently
\[
 d(x,y)^2\le\|x\|^2-(v,v)
       +2\sum_j a_j\big((v,v_{i_j})-\langle x,w_{i_j}\rangle\big).
\]
If $x$ satisfies the two conditions for $v$, the
right side is nonpositive. Thus $y$ is the unique
such flag, denoted by $q(v)$, and $q(v_i)=w_i$.

Taking $x=q(u)$ in the pairing lower bound gives
$\langle q(u),q(v)\rangle\ge(u,v)$. Starting instead
at $q(v)$, append a nonnegative representation of
$-v$ one summand at a time. The final flag has norm
zero. Pairing the successive sums with $q(u)$ gives
$0\ge\langle q(u),q(v)\rangle+(u,-v)$, proving equality.
In particular the distance formula makes $q$ isometric.

Now $q(u)+q(v)$ has squared norm $(u+v,u+v)$ by
\eqref{eq:flnorm}, and satisfies the pairing lower bounds
for $u+v$ by \eqref{eq:flsuper}. Uniqueness gives
additivity. Homogeneity of the pairing and norm gives
$q(a u)=a q(u)$ in the same way for $a\ge0$.
Induction on a parenthesized expression, applying
additivity at its last operation, proves the claim for
every grouping. Any other map with the stated properties
must agree on all these expressions. The construction
uses only operations preserving neutrality.

Finally adding $q(h)$ to both flags contracts each
ordered tail by \eqref{eq:flcontract}. Adding $q(-h)$
to the resulting pair restores the original pair by
additivity, so both contractions are equalities.
Take $h=-v$ and $h=-u$ to get \eqref{eq:fltailequality}.
\end{proof}

\section{Additive flags and permutations of binary coordinates}
\label{sec:additivecube}

\sectionopening{In this section, we pass from Theorem~\ref{th:simcubes}
to exact additive families, first on finite sets in
Theorem~\ref{th:exactcube}, then on all sites in
Theorem~\ref{th:globalcube}. We follow \emph{constantterm}
in passing to successive quotients of an invariant flag.
An upper bound for distances alone would allow all corners
to coincide. Inequality~\eqref{eq:meshmeet} rules this out by
controlling the intersections for opposite corners.}

Throughout this section and Section~\ref{sec:aligned} we fix a
number field $K$ and retain Hypothesis~\ref{hyp:bitprice}
as used in Theorem~\ref{th:simcubes}.

\subsection{The finite-dimensional assertion}\label{sec:r16_finite}
\sectionopening{In this subsection, we state Theorem~\ref{th:exactcube} and realize
the corners of each fixed face on one copy of $W$.
This normalization will be used in Lemma~\ref{lem:r16_radius}.}

For a finite set $P$ define $v_S\in\R^P$ by
\[
                v_S(i)=\mathbf1_{i\in S}-1/2.
\]
A \emph{local permutation on $I$}, for $I\subseteq P$,
is a permutation of $\mathbb B(I)$ extended to $\mathbb B(P)$
by the identity on the complementary coordinates.
For fixed $I$ these permutations form a subgroup.
We also call them gates in \eqref{eq:exgate}.
A permutation
$g$ of $\mathbb B(P)$ can also arise by permuting
positions, in the form $g x=x\circ\sigma$.

\begin{thm}\label{th:exactcube}
There is a system of \S\ref{sec:matrixlimit}
solving all the matrix tests of Corollary~\ref{cor:limrequests},
with the following data for every finite $P$.
There are a group action $g\mapsto A_g$ of all
permutations of $\mathbb B(P)$ by neutral
automorphisms of $W$, and flags $q(\xi)$ on $W$
with neutral steps indexed by $\xi\in\R^P$, such that
\begin{align}
  q(\xi+\zeta)&=q(\xi)+q(\zeta),\qquad
      q(a\xi)=a q(\xi)\quad(a\ge0),\label{eq:exadd}\\
  \langle q(\xi),q(\zeta)\rangle&=\sum_{i\in P}\xi_i\zeta_i,
                                            \label{eq:expair}\\
  M_4(q(a e_i))&\le(8+24C)a^4\qquad(a\in\R),
                                           \label{eq:exfour}\\
  A_g q(\xi)&=q(\xi)
     \quad\text{for gates on $I$ if $\xi$ is constant there},
                                             \label{eq:exgate}\\
  A_g q(\xi)&=q(\xi\circ\sigma)
     \quad\text{if $g x=x\circ\sigma$ for all $x$}.
                                             \label{eq:experm}
\end{align}
Here $e_i$ is the $i$-th coordinate vector and
$C$ is as in Theorem~\ref{th:simcubes}. No compatibility
of choices for distinct finite sets is required
at this point. In fact, writing $\|\xi\|_1=\sum_i|\xi_i|$,
we have the bound independent of $P$
\begin{equation}\label{eq:exfourall}
 M_4(q(\xi))\le
 \min\{8+24C,18(2C)^{2/3}\}\,\|\xi\|_1^4 .
\end{equation}
\end{thm}

\paragraph{A face on one copy of the module.}
For $P=\varnothing$ take the trivial action and
$q(0)=0$ in the eventual system. For the other
faces we use Hypothesis~\ref{hyp:bitprice} through
Theorem~\ref{th:simcubes}. In particular its
constant $C$ is independent of both the number
of tests and the size of the cube. Take the
systems indexed by $m$ in the proof of
Corollary~\ref{cor:limrequests}, using a cube on
$m$ positions with $\epsilon=\eta^2$, where
$\eta=\eta_m>0$ tends to zero and $\eta\le1/2$.
Fix $P$ of size $n\ge1$ and identify it with
the first $n$ positions for $m\ge n$. Restrict
the cube to subsets of those positions, with
each permutation of $\mathbb B(P)$ acting trivially
on the remaining coordinates. The identities
$(g,g)\tau_I=\tau_J(g,g)$ are preserved by this
extension, so \eqref{eq:cubeside}--\eqref{eq:cubegate}
hold on this face.

At each such stage choose one site outside the
supports of all steps at rational levels on this face.
Only countably many sites are excluded. At this site
use the matrix units of \S\ref{sec:r15_actions}
with index set $\kappa$. Fix $o\in\kappa$, put
$Q=E_{oo}W$ and use the neutral isomorphism
\[
 \phi:Q^\kappa\longrightarrow W,\qquad
 (z_i)\longmapsto\sum_i E_{io}z_i .
\]
Thus $r(Q)=1/|\kappa|$. For a step $X$ put
$F(X)=\phi(X\cap Q^\kappa)$. This operation
preserves intersections by injectivity, sends
the full space onto $W$ and preserves neutrality
by the graph description of images. For rational
steps $X,Y$, disjoint support gives
\[
 r(F(X)\cap F(Y))=r((X\cap Y)\cap Q^\kappa)
                 =r(X\cap Y)/|\kappa|.
\]
Indeed the middle space is $(X\cap Y)\boxtimes Q$
under the singleton coordinate identification,
so \eqref{eq:condrank} applies. This also gives
the individual ranks by taking $Y=X$. The formulas
extend to all levels by approaching from below
through rationals, since intersection with a fixed
space is rank continuous and $\phi$ preserves ranks
and intersections on its domain. Thus the images
are left continuous flags. Every normalized directed
excess is unchanged, so \eqref{eq:tailxy} and
\eqref{eq:cubedtwo} preserve the tails and distances.

Each coordinate permutation $A_g$ preserves
$Q^\kappa$, and $G_g=\phi A_g|_{Q^\kappa}\phi^{-1}$
defines a group action with neutral graphs by
composition. Since $G_gF(X)=F(A_gX)$, applying
$F$ to the inclusions transports \eqref{eq:cubegate}.
Write $x_I$ for the
flags and $G_g$ for this action, suppressing $m$.

\subsection{An invariant center}\label{sec:r16_radius}
\sectionopening{In this subsection, we choose a common invariant center $M$.
Lemma~\ref{lem:r16_radius} controls both the radii and
the defects that occur in \eqref{eq:meshchoice}.}

For bounded flags $x,y,M$ on $W$ put
\[
  B(x,y)=\tfrac12(x+y),\qquad
  \Delta(x,y;M)=\frac{d(x,M)^2+d(y,M)^2}2
                    -\frac{d(x,y)^2}4 .
\]
Here $r(W)=1$. Expanding by \eqref{eq:flnorm}
and using \eqref{eq:flsuper} gives
\begin{equation}\label{eq:flagmidbound}
              d(B(x,y),M)^2\le\Delta(x,y;M).
\end{equation}
Define $B_0=B(x_\varnothing,x_P)$ and
\[
                  M(t)=\sum_g G_g B_0(t),
\]
a sum of subspaces over the finite permutation
group of $\mathbb B(P)$. Finite sums of subspaces
are continuous in rank distance, so $M$ is left
continuous. It is bounded and neutral by the same
properties of the finitely many translates, and
each $G_g$ permutes the summands. Both
$\tau_\varnothing$ and $\tau_P$ commute with
every $(g,g)$. Hence the images under $G_g$ of
the two flags in $B_0$ are bounded above by their
translations by $\eta^2$, in flag order.
The two shifts add to $2\eta^2$ before rescaling
by $1/2$. Thus $G_g B_0\le B_0[\eta^2]$ for every
$g$, and the identity contributes $B_0$ itself.
Taking the levelwise sum gives
\begin{equation}\label{eq:midinside}
  B_0\le M\le B_0[\eta^2],\qquad
  x_\varnothing\cap x_P\le M\le
                         (x_\varnothing\vee x_P)[\eta^2].
\end{equation}
Here $\vee$ denotes levelwise sum of subspaces,
and the second pair uses \eqref{eq:flbounds}.

\begin{lem}\label{lem:r16_radius}
For $I^c=P\setminus I$ put $A_n=3/2+\sqrt{n+5/4}$.
Uniformly for $0<\eta\le1/2$,
\begin{align}
 -(A_n+1/2)\eta^2\le d(x_I,M)^2-n/4
                &\le A_n\eta^2,\label{eq:midradius}\\
  0\le\Delta(x_I,x_{I^c};M)&\le (A_n+1/4)\eta^2.
                                             \label{eq:middefsmall}
\end{align}
\end{lem}

\begin{proof}
Write $e=\eta^2$ and $s=d(x_I,B_0)$. Applying
\eqref{eq:flagmidbound} with target $x_I$ and
using \eqref{eq:cubeside} gives
\[
 s^2\le\frac{|I|+e+|I^c|+e}{2}-\frac{n-e}{4}
      =\frac n4+\frac54e .
\]
By \eqref{eq:midinside} the flags $M,B_0$ are
close with shift $e$, so $d(B_0,M)\le e$ by
\eqref{eq:cubecloseness}. Thus
\[
 d(x_I,M)^2\le(s+e)^2\le n/4+(5/4+2s+e)e
                         \le n/4+A_n e,
\]
since $2s\le\sqrt{n+5e}$ and $e\le1/4$.
Put $r_I=d(x_I,M)^2$. By \eqref{eq:flagmidbound}
and the opposite diagonal bound,
$r_I+r_{I^c}\ge d(x_I,x_{I^c})^2/2\ge(n-e)/2$.
Subtract the upper estimate for $r_{I^c}$ to get
the lower estimate for $r_I$. Using both upper
estimates in the definition of $\Delta$ gives
\eqref{eq:middefsmall}.
\end{proof}

\subsection{Controlling the change to successive quotients}\label{sec:r16_mesh}
\sectionopening{In this subsection, we choose one translate of the subdivision for
all opposite pairs. Lemma~\ref{lem:r16_meet} bounds the
intersection on the resulting direct sum of quotients. Its
right hand side tends to zero for every opposite pair
by \eqref{eq:meshchoice}.}

For a bounded flag $x$ put $F_{x,t}(A)=m_x(A)-t r(A)$.
It is maximized at $x(t)$. Indeed
\[
     F_{x,t}(A)=\int_\R
       \big(r(A\cap x(s))-\mathbf1_{s<t}r(A)\big)\,ds.
\]
For $s<t$ the integrand is nonpositive, and for
$s>t$ it is at most $r(x(s))$, with equality in
both bounds for $A=x(t)$. We also have
\begin{equation}\label{eq:meshgain}
  m_x(A)-m_x(L)\ge u(r(A)-r(L))
              \quad\text{if }L\subseteq A\subseteq L+x(u).
\end{equation}
In the integral for $F_{x,u}(A)-F_{x,u}(L)$
the integrand vanishes for $s<u$, since
$A=L+(A\cap x(s))$ then. It is nonnegative for
$s>u$.

For $B=B(x,y)$ define
\[
  D_{x,y}(t)=2F_{B,t}(B(t))-F_{x,t}(M(t))-F_{y,t}(M(t)).
\]
Here the center $M$ is fixed. By \eqref{eq:flsuper}
and maximality the first term dominates
$F_{x,t}(A)+F_{y,t}(A)$ for every $A$. Thus
$D_{x,y}$ is nonnegative and bounds the increase in
this sum from replacing $M(t)$ by any $A$.

Its integral is
\begin{equation}\label{eq:meshdefect}
                 \int_\R D_{x,y}(t)\,dt=\Delta(x,y;M).
\end{equation}
To compute the cutoffs, for bounded flags
$u,v$ on $W$ put
\[
 J_{u,v}(t)=F_{u,t}(v(t))-\mathbf1_{t<0}(\overline m_u-t).
\]
This vanishes outside a bounded interval because
$r(W)=1$. It is measurable by left continuity
and continuity of the restricted mean in its
subspace argument. Indeed if $u$ has weights in
$[-H,H]$, changing $A$ to $A'$ in $m_u(A)$
changes the value by at most $3H$ times their rank distance by
integrating over this interval. We have
\[
 \int_\R J_{u,v}(t)\,dt
       =\langle u,v\rangle-\tfrac12\|v\|^2 .
\]
For finite flags the integral of
$m_u(v(t))-\mathbf1_{t<0}\overline m_u$ is the
pairing, since a joint weight $(p,q)$ contributes
$p\int(\mathbf1_{t\le q}-\mathbf1_{t<0})\,dt=pq$
times its mass. The rank term uses
$\int t(\mathbf1_{t\le q}-\mathbf1_{t<0})\,dt=q^2/2$.
Round both flags on a common bounded interval
to pass to the general case. The steps converge
in rank outside the countable jump sets, and
the restricted means converge there by the preceding
bound and the $d_1$ bound for changing $u$.
The integrands are uniformly bounded on a common
compact interval and vanish elsewhere.
Since $2\overline m_B=\overline m_x+\overline m_y$,
\[
 D_{x,y}=2J_{B,B}-J_{x,M}-J_{y,M}.
\]
Its integral is therefore
$\|B\|^2-\langle x,M\rangle-\langle y,M\rangle+\|M\|^2$,
which gives \eqref{eq:meshdefect} by \eqref{eq:flnorm}.

Take $t_j=c_0+j\eta$, $j\in\mathbb Z$. There is
a choice of $c_0\in[0,\eta)$ with
\begin{equation}\label{eq:meshchoice}
     \sum_j\sum_{I\subseteq P}D_{x_I,x_{I^c}}(t_j)
        \le \eta^{-1}\sum_{I\subseteq P}\Delta(x_I,x_{I^c};M)
        \le 2^n(A_n+1/4)\eta.
\end{equation}
Indeed put $f(t)=\sum_{I\subseteq P}D_{x_I,x_{I^c}}(t)$.
This is nonnegative with bounded support. The identity
\[
 \int_0^\eta\sum_{j\in\mathbb Z} f(c+j\eta)\,dc
     =\sum_{j\in\mathbb Z}\int_{j\eta}^{(j+1)\eta} f(t)\,dt
     =\sum_{I\subseteq P}\Delta(x_I,x_{I^c};M)
\]
uses only finitely many nonzero terms. Choose $c_0$
where the sum is at most its average, and apply
\eqref{eq:middefsmall}. This single choice works
simultaneously because each summand is nonnegative.
One can even exclude the countably many residues
of rank jumps of $M$ and the corners, since strict
excess over the average almost everywhere is impossible.

There are only finitely many nontrivial intervals
of the chain
\[
      L_j=M(t_j)\subseteq U_j=M(t_j-\eta).
\]
Here $U_j=L_{j-1}$, so the weights of $M$
contributing to $U_j/L_j$ lie in $[t_j-\eta,t_j)$.
In particular an atom at $t_j$ belongs to the next
grade. Inside each $U_j$ take a neutral complement
$C_j$ of $L_j$, using Corollary~\ref{cor:poliso}. This
identifies $U_j/L_j$ with a neutral subspace.
The direct sum of these realizations has rank one
by telescoping, so by the same corollary we can
identify it with $W$ by a neutral isomorphism.

Put
\[
       Q_j(X)=((X\cap U_j)+L_j)/L_j,\qquad
       z(x)(a)=\bigoplus_j Q_j(x(a+t_j))
\]
under these identifications. The images are
specified by the projection along $L_j$, with
neutral graph, and preserve neutrality of steps.
Indeed the graph on $U_j$ is given by imposing
membership of the image in the complement and
of the difference in $L_j$. In particular $z(x)$
is a flag by nesting, continuity in rank and the
two end values. The $G_g$ act on the quotient
spaces since they preserve both endpoints. The
direct sum action transported to $W$ consists
of neutral automorphisms, denoted $A_g$. This
uses induced actions on the quotients, so no
invariance of the chosen complements is required.
Explicitly, with $\pi_j:U_j\to C_j$ the projection,
the action on $C_j$ is $\pi_j G_g|_{C_j}$.
In a product $\pi_j G_g\pi_j G_h|_{C_j}$ the inner
projection subtracts a vector in $L_j$, which
$G_g$ keeps in $L_j$ and the outer projection kills.
This proves the group law. The same calculation
gives $Q_j(G_g X)=\pi_j G_g Q_j(X)$ in $C_j$.
Thus $z$ intertwines the actions, preserves order
and commutes with translations.

\begin{lem}\label{lem:r16_meet}
For bounded flags $x,y$ and $a+b>0$ we have
\begin{equation}\label{eq:meshmeet}
        (a+b)\,r(z(x)(a)\cap z(y)(b))
                          \le \sum_j D_{x,y}(t_j).
\end{equation}
\end{lem}

\begin{proof}
In grade $j$ take the full inverse image in $U_j$
of the intersection of the two images, namely
\[
 A=\big(L_j+(x(a+t_j)\cap U_j)\big)
   \cap\big(L_j+(y(b+t_j)\cap U_j)\big).
\]
This formula allows distinct representatives of
the same coset in the two steps. Then $A$ contains $L_j$ and
is contained in both $L_j+x(a+t_j)$ and
$L_j+y(b+t_j)$. Applying \eqref{eq:meshgain} twice
shows that replacing $M(t_j)=L_j$ by $A$ increases
$F_{x,t_j}+F_{y,t_j}$ by at least
$(a+b)(r(A)-r(L_j))$. This last rank difference
is the rank of the intersection on that grade.
Apply the defining bound for $D_{x,y}$ and sum,
since intersection of the two direct sums is
componentwise. For $x=x_I$ and $y=x_{I^c}$,
\eqref{eq:meshchoice} gives in particular
\[
 r(z(x_I)(a)\cap z(x_{I^c})(b))
 \le \frac{2^{n-1}(A_n+1/4)\eta}{a+b}.
\]
Indeed $I$ and $I^c$ are distinct for $n\ge1$ and
give identical defects in the common sum.
\end{proof}

\subsection{Moments and tails after centering}\label{sec:r16_tails}
\sectionopening{In this subsection, we compute the first two moments and both tails
after passage to the quotients in \eqref{eq:meshsecond}
and \eqref{eq:meshtail}. This gives the uniform fourth
moment bound needed for Lemma~\ref{lem:fllimit}.}

For arbitrary $X,Y$,
\[
        \sum_j r(Q_j(X))=r(X),\qquad
        \sum_j e(Q_j(X),Q_j(Y))\le e(X,Y).
\]
The first formula follows by telescoping the
differences of ranks of intersections with $U_j,L_j$.
For the second use $Q_j(X\cap Y)\subseteq
Q_j(X)\cap Q_j(Y)$. In the tail integral for the
direct sum, change variables $s=t+t_j$ separately
in each grade before using the second inequality.
Explicitly, for any real $b$,
\[
 T_{z(x),z(y)}(b)=
 \int_\R\sum_j e\big(Q_j(x(s+b)),Q_j(y(s))\big)\,ds .
\]
Only finitely many grades contribute. We obtain
\begin{equation}\label{eq:meshcontract}
       T_{z(x),z(y)}(b)\le T_{x,y}(b),\qquad
       d(z(x),z(y))\le d(x,y)
\end{equation}
by \eqref{eq:cubedtwo}.

For a single flag the full distribution can be
described. Put $M_\eta(t)=M(t_j-\eta)$ for
$t_j-\eta<t\le t_j$. This rounds each value of
$M$ to the next strictly higher mesh point.
Indeed the preimage of $t_j$ in weight space is
$[t_j-\eta,t_j)$, so a weight already at $t_j$
moves to $t_{j+1}$. In particular
$M\le M_\eta\le M[\eta]$, whence
$d(M,M_\eta)\le\eta$ by \eqref{eq:cubecloseness}.
We claim that
\begin{align}
    \overline m_{z(x)}&=\overline m_x-\overline m_{M_\eta},
     &\|z(x)\|^2&=d(x,M_\eta)^2,\label{eq:meshsecond}\\
    T_{z(x),0}(b)&=T_{x,M_\eta}(b),
     &T_{0,z(x)}(b)&=T_{M_\eta,x}(b).\label{eq:meshtail}
\end{align}
Indeed the joint mass of the value $t_j$ of
$M_\eta$ and values of $x$ at least $u$ is
\[
      r(x(u)\cap U_j)-r(x(u)\cap L_j)
                                      =r(Q_j(x(u))).
\]
Denote by $\nu_j$ the measure with this closed
upper tail. It exists because $Q_j(x(u))$ is
decreasing and left continuous with endpoint
ranks $r(U_j)-r(L_j)$ and zero. The measure
$\sum_j\nu_j\otimes\delta_{t_j}$ has total mass one.
For $t_{k-1}<v\le t_k$ its mass on
$[u,\infty)\times[v,\infty)$ is
\[
 \sum_{j\ge k}\nu_j([u,\infty))
     =r(x(u)\cap U_k)=r(x(u)\cap M_\eta(v)),
\]
by telescoping. Thus it has the prescribed joint
tails. Write $(U,V)$ for the coordinate variables
under this law. We have
\[
 \Pr(U-V\ge a)=\sum_j\nu_j([a+t_j,\infty))=r(z(x)(a)).
\]
This proves the mean identity. In the integral
for $T_{x,M_\eta}(b)$ the excess is
$\Pr(U\ge t+b,V<t)$, whose integral is
$\mathbb E(U-V-b)_+$. Reversing the arguments
gives $\mathbb E(V-U-b)_+$. These are precisely
the two ordered tails against zero of $z(x)$,
for every real $b$. Integrating both orders over
$b\ge0$ gives the norm identity by \eqref{eq:cubedtwo}.

We now give a stage-independent bound. Write
$k=|I|$ and $\rho=\eta+\eta^2\le3/4$. For corners
at distance $r=|I\triangle J|$ in the cube,
\[
 T_{x_I,x_J}(b)\le r^5 C/b^4\qquad(b>0).
\]
For $r=0$ use nesting. Otherwise split the shift
equally along a shortest path of $r$ edges and
use \eqref{eq:cubetail}. At each step we use
$T_{x,y}(a+b)\le T_{x,w}(a)+T_{w,y}(b)$, obtained
by inserting $w(t+b)$ in \eqref{eq:tailxy}.
From \eqref{eq:midinside} we have
\[
  x_\varnothing\cap x_P\le M_\eta
                 \le(x_\varnothing\vee x_P)[\rho].
\]
By modularity $e(X,A\cap B)\le e(X,A)+e(X,B)$
and $e(A+B,X)\le e(A,X)+e(B,X)$. Consequently
for $b>\rho$, with $H_I=C(k^5+(n-k)^5)$,
\begin{align*}
 T_{x_I,M_\eta}(b)&\le
    \sum_{J\in\{\varnothing,P\}}T_{x_I,x_J}(b)\le H_I b^{-4},\\
 T_{M_\eta,x_I}(b)&\le
    \sum_{J\in\{\varnothing,P\}}T_{x_J,x_I}(b-\rho)
                       \le H_I(b-\rho)^{-4}.
\end{align*}
Only the second direction incurs the shift.
For $b\ge2$ their sum is at most $17H_I b^{-4}$.
For $0\le b\le2$ the sum is bounded by its value
at zero, namely $d_1(x_I,M_\eta)$, at most
$D_n=\sqrt{n/4+A_n/4}+1/2$ by \eqref{eq:midradius}
and the triangle inequality. Thus \eqref{eq:flfour}
and \eqref{eq:meshtail} give
\[
 M_4(z(x_I))\le12\left(D_n\int_0^2 b^2\,db+
                       17H_I\int_2^\infty b^{-2}\,db\right)
              =32D_n+102H_I .
\]

In fact every fixed absolute moment of order $p>1$
is uniformly bounded on this face. For an integer
$l$ with $2l>p-1$, the last bound in
Theorem~\ref{th:simcubes} gives the same two
tail estimates with exponent $2l$ and $H_I$
replaced by
$2^{2l}B_l(2/\lambda)^{2l+1}
(k^{2l+1}+(n-k)^{2l+1})$.
For $s\ge0$ use
$s^p=p(p-1)\int_0^\infty b^{p-2}(s-b)_+\,db$
and integrate with $s=|U-V|$. The integrand after
taking expectations is bounded by $D_n b^{p-2}$
near zero and by a constant times $b^{p-2-2l}$
at infinity. Both bounds are integrable in their
respective ranges.

\subsection{The exact family on a finite set}\label{sec:r16_exact}
\sectionopening{In this subsection, we prove Theorem~\ref{th:exactcube}. The
intersection estimate of Lemma~\ref{lem:r16_meet} and
the mean identity of \eqref{eq:meshsecond} determine
the sums of opposite corners in the limit.}

\begin{proof}[Proof of Theorem~\ref{th:exactcube}]
Use the limit of the same sequence of systems
for every $P$, as in Corollary~\ref{cor:limrequests}.
Specifically, at stage $m$ retain the first $m$
matrix tests together with the cube on $m$ positions.
The face construction only selects additional
subspaces and maps within that system, leaving the
test solutions unchanged. Take one nonprincipal
ultrafilter for this sequence. Each test then passes
as in the corollary. It suffices to construct the
face data once per cardinality and relabel by any
bijection with $P$. In arity $n=0$ take trivial data. For fixed
$n\ge1$ the preceding operations take place at
all stages $m\ge n$. The finitely many earlier
stages may use zero flags and the trivial action.
Let $w_I$ be the limit of $z(x_I)$ by
Lemma~\ref{lem:fllimit}, and let $A_g$ also denote
the automorphisms given by the limiting graphs.
Here the uniform bound from \S\ref{sec:r16_tails}
is needed only for the fixed $n$. Graph composition
uses intersection of the two graph conditions on
a triple of variables followed by projection onto
the first and third. Theorem~\ref{th:limmodels}(1)
therefore passes the composition identities and
the diagonal identity graph to the limit. In
particular the graphs for $g$ and $g^{-1}$ still
compose in both orders to the identity, so they
are graphs of inverse isomorphisms. Indeed the
two compositions give full domains, and two
values at one point must agree by composing
through the inverse relation.
From \eqref{eq:cubegate} and its analogue for
$g^{-1}$, the two flags $G_g x_I,x_J$ are close
with shift $\eta^2$ whenever
$(g,g)\tau_I=\tau_J(g,g)$. Denote the induced
action at stage $m$ by $A_{g,m}$. Equivariance,
\eqref{eq:meshcontract} and \eqref{eq:cubecloseness}
give
\[
 d(A_{g,m}z(x_I),z(x_J))
   =d(z(G_gx_I),z(x_J))\le d(G_gx_I,x_J)\le\eta_m^2 .
\]
By Lemma~\ref{lem:fllimit} this yields
\begin{equation}\label{eq:excorneract}
          A_g w_I=w_J
                     \qquad((g,g)\tau_I=\tau_J(g,g)).
\end{equation}

By \eqref{eq:meshsecond},
\[
 \big|\|z(x_I)\|-d(x_I,M)\big|
     \le d(M_\eta,M)\le\eta .
\]
Thus \eqref{eq:midradius} gives $\|w_I\|^2=n/4$. By \eqref{eq:meshcontract}
and the side bounds, $d(w_I,w_J)^2\le|I\triangle J|$.
Hence
\[
       \langle w_I,w_J\rangle\ge n/4-|I\triangle J|/2
                                                     =(v_I,v_J).
\]
Equations~\eqref{eq:meshmeet} and~\eqref{eq:meshchoice}
give zero intersection of the opposite steps at
any two levels of positive sum in the limit, by
the one-sided rule after Lemma~\ref{lem:fllimit}.
It follows that $w_I+w_{I^c}\le0$.

Also $d(B(x_I,x_{I^c}),M)=O_n(\eta)$ by
\eqref{eq:flagmidbound} and \eqref{eq:middefsmall}.
The absolute difference of means is at most the
distance. Thus
\[
 \begin{split}
    \big|\overline m_{z(x_I)}+\overline m_{z(x_{I^c})}\big|
       &=2\big|\overline m_{B(x_I,x_{I^c})}
                               -\overline m_{M_\eta}\big|\\
       &\le 2d(B(x_I,x_{I^c}),M)+2\eta\longrightarrow0 .
 \end{split}
\]
The limiting sums of opposite flags therefore
have zero mean, giving $w_I+w_{I^c}=0$.

Apply Lemma~\ref{lem:flex}. The $v_I$ span since
$v_{\{i\}}-v_\varnothing=e_i$, and $v_{I^c}=-v_I$.
We obtain $q$ satisfying \eqref{eq:exadd}
and \eqref{eq:expair} with $q(v_I)=w_I$.
The edge tail bound passes by \eqref{eq:meshcontract}
and Lemma~\ref{lem:fllimit}. For adjacent $I,J$
the two ordered tails for $q(v_I-v_J)$ against
zero equal the two ordered tails for $w_I,w_J$
by \eqref{eq:fltailequality}, hence are bounded
by $C/b^4$ for $b>0$.
Every signed coordinate vector is such a difference.
Let $S(b)$ be the sum of these two tails for one
signed coordinate vector. By \eqref{eq:cubedtwo}
and the norm identity, $\int_0^\infty S(b)\,db=1/2$.
Splitting \eqref{eq:flfour} at any $R>0$ gives
\[
 M_4(q(\pm e_i))
 \le 12R^2\int_0^R S(b)\,db+
           24C\int_R^\infty b^{-2}\,db
 \le 6R^2+24C/R .
\]
Take $R=1$ for \eqref{eq:exfour} after nonnegative
scaling, and $R=(2C)^{1/3}$ for the second constant
in \eqref{eq:exfourall}.

For arbitrary flags $x,y$ of finite fourth moment,
\[
 M_4(x+y)^{1/4}\le M_4(x)^{1/4}+M_4(y)^{1/4}.
\]
For finite steps this is the scalar $L^4$ triangle
inequality under the joint law of the two weights,
since the sum has their sum distribution. For general
flags first truncate both and then approximate on
finite grids. Let the mesh decrease to zero and
then the truncation radius tend to infinity. At
each passage the sums converge in $d$ by
\eqref{eq:flcontract}, their fourth moments are
lower semicontinuous by \eqref{eq:flfour}, and the
two individual moments converge by bounded and
monotone convergence, respectively. Applying this
inequality successively to the signed coordinate
expansion of $\xi$ proves \eqref{eq:exfourall}.

If $g$ is a local permutation on $I$, it commutes in the
diagonal action with every $\tau_S$ such that
$S$ contains $I$ or is disjoint from $I$. Indeed
on $I$ the two tuples are either interchanged in
their entirety or left fixed. In either case applying
$g$ to both tuples commutes with this operation.
Such $v_S$ span all the vectors constant on $I$,
by taking differences with $v_\varnothing$ for
the set $I$ and the individual positions outside
it. This family contains negatives, so \eqref{eq:excorneract}
and successive nonnegative combinations give
\eqref{eq:exgate}. If $g x=x\circ\sigma$, the
diagonal action intertwines $\tau_S$ with
$\tau_{\sigma^{-1}S}$ by evaluating at each
position. Since $v_{\sigma^{-1}S}=v_S\circ\sigma$,
\eqref{eq:experm} follows in the same way.
\end{proof}

\subsection{A simultaneous family at all sites}\label{sec:r16_sites}
\sectionopening{In this subsection, we realize the identities simultaneously by
Theorem~\ref{th:globalcube}. All the flag steps may be
supported on one countable set. Prescribing their
individual supports will require Theorem~\ref{th:aligned}.}

On $\mathbb B(\Omega)$ we use local permutations on
finite subsets of $\Omega$, extended by the identity
on the remaining coordinates. These form a group since
any two may be regarded as permutations on the union
of their two finite sets.

\begin{thm}\label{th:globalcube}
For a fixed number field $K$ the following data
exist in one system of \S\ref{sec:matrixlimit}.
\begin{enumerate}
\item All the neutral solutions of the matrix tests
in Corollary~\ref{cor:limrequests} can be chosen.
\item There are flags $q(\xi)$ with neutral steps
for $\xi\in\R^{(\Omega)}$ and an action $g\mapsto A_g$
of the group of local permutations by neutral automorphisms.
They satisfy \eqref{eq:exadd}--\eqref{eq:exfourall}
with finite coordinate sums and with finitary
permutations of positions. Every $q(\xi)$ has
mean zero and finite fourth moment.
\item The matrix actions of \S\ref{sec:prodslopes}
and finitary permutations implementing relabeling
of their sites can be chosen to preserve all the
steps $q(\xi)(t)$ and commute with all $A_g$.
More precisely take a countably infinite $S\subset\Omega$
and a bijection $\iota:\Omega\to\Omega\setminus S$.
For any partition $S=S_0\sqcup S_1$ into two infinite
sets, the flags and the graphs of local permutations
can be supported on $S_1$, the chosen solutions on $S_0$,
and the matrix actions and relabelings can be the
ones at the sites moved by $\iota$.
\end{enumerate}
\end{thm}

\begin{proof}
In the system of Theorem~\ref{th:exactcube} fix
the solutions of all matrix tests. At stage $m$ use
the finite set $P_m$ of binary words of length $m$.
Choose once an injection of the real sites into
infinite binary sequences, for example recording
which rationals in a fixed enumeration are below
the site. Let $h_m$ return the first $m$ digits.
It is eventually injective on every prescribed
finite subset of $\Omega$.

We can arrange the supports before taking any limits.
There are countably many rational matrix tests, so
the supports of their chosen solutions have countable
union. For each $P_m$ take supports of the finitely
many action graphs and of the steps at rational levels
for vectors with rational coordinates. Their union
over \emph{all} $m$ is again countable. It supports
all the flags at all these stages. Indeed any site
permutation fixing this union pointwise fixes the
flags for rational vectors by left continuity.
It acts isometrically by rank and intersection
preservation. Since \eqref{eq:expair} gives
$d(q(\xi),q(\zeta))=|\xi-\zeta|$, density gives
the same conclusion for real vectors.

Use one permutation to move the first union into
$S_0$ and another to move the second into $S_1$.
In each case an injection on the countable union
extends to a permutation since both complements
have cardinality $|\R|$. The two changes can be
made independently because no mixed relation
between the test solutions and the cube data is
required. The rational matrices are unchanged
by relabeling. The site action preserves degrees
and hence neutrality by \S\ref{sec:condition}.
It preserves the graph identities by subspace
operations and the flag sums by \eqref{eq:flsum}
and continuity. This uses only the action on
subspaces, even for permutations of infinite support.

For a finitely supported $\xi$ place its entries
at the corresponding positions $h_m(s)$ and zero elsewhere
once its support is separated. Before that take
the zero vector. For a local permutation on $I$, relabel the
coordinates by $h_m$ once $I$ is separated, extending
by the identity, and use the identity before that.
For any finite list of identities let $J$
contain all the coordinate supports involved,
including the finite sets defining the permutations.
Once $h_m$ is injective on $J$, extension by zero
from $J$ to $P_m$ along $h_m$ is linear and preserves
inner products and the $\ell^1$ norm. Relabeling
the permutations of $\mathbb B(J)$ and extending
by the identity outside $h_m(J)$ is a group
homomorphism. It agrees with the construction
using any smaller defining set, since on the
extra coordinates both maps are the identity.
Thus different choices of defining set agree
eventually, by taking their union. Constancy on
$I$ passes to constancy on $h_m(I)$, and composition
of a vector with a position permutation corresponds
to composition with its relabeling, including the
zero coordinates outside $h_m(J)$. This proves
every required identity at all sufficiently late
stages for this list.

Write $q_m(\xi)$ for the resulting flag. Even at
the early stages \eqref{eq:exfourall} gives
\[
 M_4(q_m(\xi))\le\min\{8+24C,18(2C)^{2/3}\}\,\|\xi\|_1^4 .
\]
Take one limit by Theorem~\ref{th:limmodels} and
Lemma~\ref{lem:fllimit}. Each individual identity
holds on a cofinite set, so we need no intersection
of infinitely many such sets. The matrix tests pass
by their finite rank formulas. Composition and
inverses pass by the graph argument of
\S\ref{sec:r16_exact}. Lemma~\ref{lem:fllimit}
passes addition, pairings, transport by these
graphs and the fourth moment bound. Positive
scaling passes by rescaling the levels before
taking left limits, and zero scaling is immediate.

There is already a bound on the means at stage $m$.
By permutation covariance all $2^m$ coordinate
flags of the finite family have one mean $b_m$.
Their sum has mean $2^m b_m$ and norm $2^{m/2}$
by \eqref{eq:flnorm} and \eqref{eq:expair}.
Since absolute mean is at most norm,
$|b_m|\le2^{-m/2}$. Opposite flags have opposite
means, so $|\overline m_{q_m(\xi)}|
\le 2^{-m/2}\|\xi\|_1$ by the signed coordinate
expansion. Convergence of means gives the assertion.

The respective supports $S_0,S_1$ pass to classes
and left limits since site permutations act termwise
and isometrically. For a finite $I$ disjoint from $S$
and $b\in\mathcal B_I$, the disjoint support condition
of \S\ref{sec:condition} gives $bq(\xi)(t)\subseteq
q(\xi)(t)$ and sends $(v,A_gv)$ into the same graph
by diagonal action. Thus $bA_gv=A_gbv$ for every $v$.
Place each kernel on the sites relabeled by $\iota$.
For a finitary permutation $\sigma$ use $u_{\tilde\sigma}$,
where $\tilde\sigma$ fixes $S$ pointwise and sends
$\iota(s)$ to $\iota(\sigma s)$. These elements have
finite support off $S$ and implement the required
relabeling by the original kernel relations.
\end{proof}

The support placement in this theorem separates
the local permutation and kernel actions. In particular it
does not assert that the flag for $e_s$ is
supported only at $s$, or that the action $A_g$
for a local permutation on $I$ has graph supported on $I$.
These stronger requirements concern the alignment
of the two site actions.

\section{Flags, local permutations and matrix tests on common sites}
\label{sec:aligned}

\sectionopening{In this section, we prove Theorem~\ref{th:aligned}
under the standing hypothesis of Section~\ref{sec:additivecube}.
Following \emph{constantterm}, we retain the projections
onto the flag steps and include a summable weighted sum of
ranks in the conditioning argument. We use the regular action
of finite symmetric groups to permute the sites. A copy of the
algebra of all neutral endomorphisms at each site preserves
the ranks in every matrix test by Lemma~\ref{lem:crigid}.
We will use this simultaneous realization in
Section~\ref{sec:regflags}.}

Write $\sigma_*\xi=\xi\circ\sigma^{-1}$ and let
$b_\sigma$ be the local permutation $x\mapsto x\circ\sigma^{-1}$
for a finitary permutation $\sigma$. Both actions
are on the left. Relabeling a local permutation $g$ gives
$b_\sigma g b_\sigma^{-1}$. The support of a
linear map will mean a support of its graph.

\begin{thm}\label{th:aligned}
There is a system as in \S\ref{sec:matrixlimit}
with the following properties.
\begin{enumerate}
\item There are flags $q(\xi)$ on $W$ with neutral
steps supported on $\operatorname{supp}\xi$, for
$\xi\in\R^{(\Omega)}$. They satisfy
\eqref{eq:exadd} and \eqref{eq:expair}, have
mean zero, and
\[
                  M_4(q(\xi))\le C_*|\xi|^4
\]
for some finite $C_*$ independent of $K$. The distribution of a sum
over disjoint supports is the convolution of
the separate laws.
\item The local permutations act by neutral automorphisms
$A_g$ with graph supported on $I$ for a local permutation on
$I$. They satisfy \eqref{eq:exgate} and
\eqref{eq:experm}. Site permutations act by
relabeling on the flag steps and graphs of local permutations.

\item At each site $s$ there is a family of neutral
subspaces supported on $\{s\}$ solving every matrix test
in \eqref{eq:smallrequests}. These families correspond
under relabeling. More generally every neutral
subspace in any power of the system of
Theorem~\ref{th:globalcube} can be represented
at $s$, preserving ranks, sums, intersections,
products and images and inverse images by
matrices over $K$.
\item The kernels in $\mathcal A$ commute with all
the local permutations and preserve all the flag steps. At
each site the representing projections in part
three in arity $m$ commute with the diagonal
actions of local permutations and kernels and preserve the
$m$-fold repetitions of all those steps, even
when the supports overlap.
\end{enumerate}
\end{thm}

The theorem leaves the one-site law unspecified. The
weights in Proposition~\ref{prop:alpenalty} will give
a fourth moment bound uniform in $K$.

\subsection{Graphs and rank comparison}\label{sec:r16_rigid}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:crigid} and apply
it to the dimension formula \eqref{eq:crequest}. We
also prove that adjoining neutral endomorphisms of
weak bound zero preserves \eqref{eq:condfibre}.}

Write $W_0$ for the module in Theorem~\ref{th:globalcube}.
Let $\mathcal C$ be the unital $K$-algebra of
$K$-linear endomorphisms of $W_0$ whose graphs are
neutral. The graph operations of
\S\ref{sec:neutralcomplement} prove closure under
composition, addition and scalar multiplication.
They also show that rectangular matrices over
$\mathcal C$ are exactly the neutral maps between
full powers. Use inclusions and projections for
the entries and addition of the component images for the
converse. For any such matrix $F$ let
$\rho(F)=r(\operatorname{im}F)$.

\begin{lem}\label{lem:crigid}
For rectangular matrices $F,G$ over $\mathcal C$,
\[
 \rho(F)\le\rho(G)
 \quad\Longleftrightarrow\quad F=LGR
 \quad\text{for some matrices }L,R\text{ over }\mathcal C .
\]
Let $\pi$ be a unital representation on a ranked
module $V$ with rank $r'$ and the operations and
rank identities for these matrices. Then
$r'(\operatorname{im}\pi(F))=r'(V)\rho(F)$.
In particular every such representation with
$r'(V)=1$ preserves all matrix ranks.
\end{lem}

\begin{proof}
Every neutral space $T$ has a neutral subspace
of each rank in $[0,r(T)]$. Indeed take the
diagonal action of $p_t$ of
\S\ref{sec:neutralcomplement} at a site outside
a support of $T$. It preserves $T$ and gives
its intersection with the corresponding power
of $Q_t$. This has rank $t\,r(T)$ by
\eqref{eq:condrank}. Thus by
Corollary~\ref{cor:poliso} neutral spaces of
ordered ranks admit a neutral split injection
from the smaller to the larger. Both maps extend
to the ambient powers by zero on neutral
complements.

Suppose $\rho(F)\le\rho(G)$ and write
$T=\operatorname{im}F$, $U=\operatorname{im}G$.
Choose a neutral injection $i:T\to U$ with
neutral retraction $p:U\to T$. The restriction
of $G$ to a neutral complement of its kernel
is an isomorphism onto $U$. Its inverse $s$
has neutral graph by exchanging the factors.
Take $R=siF$ and extend $p$ by zero to a map
$L$ from the target of $G$ into the target of $F$.
Then $LGR=piF=F$. Conversely, restricting $G$
to the image of $R$ and applying $L$ cannot
increase its image rank. This also covers zero
images, using zero maps.

Apply the comparison to $N$ diagonal copies
$F_N$ of $F$, of image rank $N\rho(F)$, and to
the identity matrices of sizes
$k=\lfloor N\rho(F)\rfloor$ and
$l=\lceil N\rho(F)\rceil$. Since $r(W_0)=1$,
$I_k$ factors through $F_N$, which factors through
$I_l$. Apply $\pi$ entrywise. Unitality preserves
identities and ranks add on products, so
\[
 k r'(V)\le N r'(\operatorname{im}\pi(F))\le l r'(V).
\]
The lower bound is automatic when $k=0$.
Divide by $N$ and let $N$ tend to infinity.
\end{proof}

For any neutral $T\subseteq W_0^m$ choose a
neutral projection $P_T$ onto it. In a unital
$K$-algebra representation by neutral operators
on a module of rank one, take the image of the
represented $P_T$. It
is neutral, and independent of the choice by
$P_TP'_T=P'_T$ and $P'_TP_T=P_T$. Containments
are preserved by the same criterion. Products
are preserved by diagonal blocks. If a matrix
$F$ over $\mathcal C$ carries $T$ into $U$, the
identity $P_U F P_T=F P_T$ passes as well.
Taking $U=FT$ gives equality for the image by
Lemma~\ref{lem:crigid} applied to $F P_T$. For
a preimage use
\[
                 F^{-1}U=\ker((1-P_U)F).
\]
Containment in this kernel after representation
is equality by its rank. Sums and intersections
follow by addition and the diagonal map. Moreover
in the notation of \S\ref{sec:simcubes},
\begin{equation}\label{eq:crequest}
      |I|\,|B|\,m_f(T)
               =\rho\big((1-P_T^I)fP_T^I\big)
\end{equation}
for $T$ in arity $|B|$ and $f$ over $K$. This
is rank exactness on $fT^I$ for $1-P_T^I$.
Indeed its kernel there is $fT^I\cap T^I$, so
the image has rank $e(fT^I,T^I)$. Here $P_T^I$
is the block diagonal repetition. Since a unital
$K$-algebra representation fixes the scalar entries
of $f$, the same computation in the target and
Lemma~\ref{lem:crigid} give identical normalized
test values.

We state two other graph facts. First, if the
graph of an endomorphism $a$ on $W_0$ is specified
and has a support disjoint from one for $X$,
then $a$ preserves $X$ by diagonal action. Indeed
$\Gamma_a\boxtimes X$ has rank $r(X)$ by
\eqref{eq:condrank}, and projects injectively
into $X$ on the source coordinates. Thus it projects onto
$X$. In particular two such endomorphisms with
disjoint graph supports commute, by applying the
first to the graph of the second.

Second, we can adjoin arbitrary members of
$\mathcal C$ as operators of weak bound zero
without losing \eqref{eq:condfibre}. Give products
the sum of the individual bounds, sums their
coordinatewise maximum, and allow increases
of a bound. Use any expression giving the
indicated bound. For the proof take a finite-height
$X\subseteq W_0^m$ with twists $D=(D_1,\ldots,D_m)$
and $a\in\mathcal C$. In the power with twists
$D'=(D,D_i)$ let
\[
 H=\{(x,y):y=ax_i\},\qquad Z=X\times W_0 .
\]
The graph of $a$ has rank one and degree zero
at zero twists. Translation gives degree
$\partial D_i$ at twists $(D_i,D_i)$.
By the product formula, writing $g=g_{D'}$,
\[
 g(H)=g_D(W_0^m),\quad
 g(Z)=g_D(X)+\partial D_i,\quad
 g(H+Z)=g_D(W_0^m)+\partial D_i .
\]
Indeed $H+Z$ is the whole power since $H$ projects
onto the source and $Z$ contains the last coordinate.
Supermodularity gives $g(H\cap Z)\ge g_D(X)$.
The original projection onto the source fits the
twists and is injective on $H\cap Z$ with image
$X$, giving the reverse inequality by
\eqref{eq:condfibre}. Thus adjoining $ax_i$ at
twist $D_i$ preserves the degree exactly.

For matrices fitting lists of twists in the sense of
\eqref{eq:fits}, expand each entry into a sum of products.
For each product adjoin a coordinate for each successive
partial product applied to the original vector component.
Its twist is the original twist plus the sum of the bounds
used so far. This uses the graph identity for a single
kernel or the preceding calculation for $a\in\mathcal C$.

The twist at the end of each product is at most the
prescribed target twist. The final matrix over $K$ therefore
fits the lists. It adds the appropriate components and
forgets the original and auxiliary coordinates. Until this
last map we have retained the original tuple. Hence the
kernel on the enlarged graph is exactly the enlarged
graph over the original kernel. Its degree too is unchanged.
This proves the kernel and image inequality.
To recover \eqref{eq:condfibre} without assuming
a graph identity for the enlarged algebra, first
apply this inequality to $x\mapsto(x,-fx)$ on
$X\cap f^{-1}Y$ and to the projection back.
Both maps fit the indicated twists, so the graph
has degree $g_D(X\cap f^{-1}Y)$. It is precisely
the kernel of $(x,y)\mapsto fx+y$ on $X\times Y$.
Applying the inequality to this last map gives
\eqref{eq:condfibre}. The graph operations
give all needed specified subspaces, preservation
of finite height and rank exactness by projection.
The argument also applies after rewriting any
finite expression as a sum of products, by the
rules for the bounds.

\subsection{The step projections}\label{sec:r16_proj}
\sectionopening{In this subsection, we use opposite flags to define projections
at every real level, including the atoms. Lemma~\ref{lem:r16_proj}
gives the commutation needed for \eqref{eq:alinf}.}

Temporarily write $x_\xi$ for the flags of
Theorem~\ref{th:globalcube}, and $A_g^0$ for
its local permutations. For a decreasing flag write
$x(t+)$ for the limit from above, which exists
by monotonicity of rank and completeness.

\begin{lem}\label{lem:r16_proj}
If $x=x_\xi,\ y=x_{-\xi}$ then
\begin{equation}\label{eq:alopp}
                      W_0=x(t)\oplus y((-t)+).
\end{equation}
The projections $E_{\xi,t}$ onto the first summands
along the second belong to $\mathcal C$ and commute
pairwise as $\xi,t$ vary.
\end{lem}

\begin{proof}
We have $x+y=0$. For $u>-t$ use
\eqref{eq:flopposite} and take the limit for
the intersection. For the sum use
$W_0=x(t-h)+y(-t+h)$ for $h>0$ by
\eqref{eq:flbounds}, then let $h$ decrease to
zero. The graph of $E_{\xi,t}$ consists of pairs
$(v,w)$ with $w\in x(t)$ and $v-w\in y((-t)+)$.
Both steps are neutral by closedness, so these
two linear conditions give a neutral graph.

For a subspace $Z$ define the nonnegative quantity
\[
 d_t(Z)=r(Z)-r(Z\cap x(t))-r(Z\cap y((-t)+)).
\]
Indeed the two intersections are disjoint by
\eqref{eq:alopp}. Their sum equals $Z$ precisely
when $d_t(Z)=0$, by strictness of rank on nested
subspaces. This is equivalent to $E_{\xi,t}Z\subseteq Z$,
since the two components of $v\in Z$ are
$E_{\xi,t}v$ and $v-E_{\xi,t}v$.

For every flag $z$ of finite second moment we claim
\begin{equation}\label{eq:alsplitdefect}
 \int_\R\int_\R d_t(z(u))\,dt\,du
      =-\langle x,z\rangle-\langle y,z\rangle .
\end{equation}
First, reflecting the variable in the restricted
mean of $y$ gives
\[
 \int_\R d_t(Z)\,dt=-m_x(Z)-m_y(Z).
\]
The two indicator cutoffs sum to one except at
zero, and replacing $y(-t)$ by its right limit
changes only countably many levels. Both restricted
mean integrals converge absolutely. The function
$t\mapsto y((-t)+)$ is left continuous in rank,
since the right limit of a monotone rank function
is right continuous and the steps are nested.
Thus $d_t(z(u))$ is measurable by approximating
both variables on dyadic grids from below.

Next truncate $z$ at $\pm R$. For $w=x,y$,
\[
 \langle w,z_R\rangle=
 \int_{-R}^R\big(m_w(z(u))-\mathbf1_{u<0}m_w(W_0)\big)\,du .
\]
For bounded $w$ this is the pairing integral in
the proof of \eqref{eq:meshdefect}. For general
$w$ truncate it as well and use continuity of the
pairing and the uniform $d_1$ estimate on restricted
means on this fixed interval. Adding the two
formulas cancels the cutoffs by \eqref{eq:flnorm}
since $x+y=0$. The integral of $d_t(z(u))$ over
$|u|\le R$ and all $t$ is therefore
$-\langle x,z_R\rangle-\langle y,z_R\rangle$.
Monotone convergence on the left and metric
convergence on the right prove \eqref{eq:alsplitdefect}.

Take $z=x_\eta$. The right side vanishes by
\eqref{eq:expair}. Hence for almost every $u$
the integrand vanishes for almost every $t$,
and then for every $t$ by left continuity.
For each $t$ left continuity in $u$ now gives
vanishing for all $u$. Thus $E_{\xi,t}$ preserves
each $x_\eta(u)$, and applying the same conclusion
to $-\eta$ and taking right limits gives preservation
of $x_{-\eta}((-u)+)$ as well. Indeed $d_t(Z)$
is continuous in $Z$ for fixed $t$. An operator
preserving both summands commutes with the projection
onto either along the other, proving the claim.
\end{proof}

For brevity put $E=E_{\xi,t}$ and $F=E_{\eta,u}$.
The following are identities of operators.
\begin{align}
  E^2&=E,\qquad EF=FE,\qquad E_{\xi,s}E=E\quad(s\le t),
                                             \label{eq:alprojs}\\
  E_{\xi+\eta,t+u}EF&=EF,\qquad E_{0,t}=\mathbf1_{t\le0}1,
                                             \label{eq:alinf}\\
  E_{-\xi,-t}(1-E)&=1-E,\qquad
          E_{a\xi,t}=E_{\xi,t/a}\quad(a>0).
                                             \label{eq:alsup}
\end{align}
For the first identity of \eqref{eq:alinf}, $EF$
has image $x_\xi(t)\cap x_\eta(u)$ by commutation.
This lies in $x_{\xi+\eta}(t+u)$ by \eqref{eq:flbounds}.
The other inclusion there gives the dual identity
$(1-E)(1-F)E_{\xi+\eta,t+u}=0$, since the product
of the two complementary projections kills the sum
of the two images. Nesting, the zero flag and positive
rescaling of both summands give the corresponding
relations in \eqref{eq:alprojs}--\eqref{eq:alsup}.

For the endpoint in \eqref{eq:alsup} put $P=E_{-\xi,-t}$.
The image of $1-E$ is $y((-t)+)\subseteq y(-t)$,
so $P(1-E)=1-E$. The possible difference between
$P$ and $1-E$ is exactly the projection $PE$ onto
the atom. Indeed $1-P$ projects onto $x(t+)$ by
\eqref{eq:alopp} with the signs reversed, so
\[
 E=(1-P)+PE,\qquad r(\operatorname{im}PE)
                    =r(x(t))-r(x(t+)).
\]
Here the two summands are commuting idempotents
whose product is zero. In particular the closed
opposite step can replace the open one in
\eqref{eq:alopp} exactly when there is no jump.

Also $A_g^0$
commutes with $E$ if $\xi$ is constant on a set
on which $g$ acts locally. Both summands are
invariant by \eqref{eq:exgate} for $\xi,-\xi$.
Conjugation by $A^0_{b_\sigma}$ sends $E$ to
$E_{\sigma_*\xi,t}$ by \eqref{eq:experm}.

\subsection{An algebra with site permutations}\label{sec:r16_regular}
\sectionopening{In this subsection, we construct the algebra $\mathcal R$ and
a system of zero error for it. The regular representation
retains the initial ranks of expressions in the local
permutations and projections of Lemma~\ref{lem:r16_proj}.
We use these ranks in Proposition~\ref{prop:alpenalty}.}

Use a new set of sites indexed by $\Omega$, distinct
from the original sites of $W_0$. Define
a unital $K$-algebra $\mathcal R_0$ by generators
and relations as follows.
\begin{enumerate}
\item Use $\mathcal A$ on the new sites and a
unital copy $\mathcal C_s$ of $\mathcal C$ at
each $s$. Require different copies to commute,
and all to commute with $\mathcal A$.
\item Include a representation $g\mapsto A_g$
of the group of local permutations by units and symbols
$E_{\xi,t}$. Impose \eqref{eq:alprojs}--\eqref{eq:alsup}
and the two permutation relations just proved, with
$A_g$ in place of $A_g^0$. Require the local permutations
and projections to commute with $\mathcal A$
and all the $\mathcal C_s$.
\end{enumerate}
Thus we start with formal expressions and impose
only the relations indicated, including the algebra
laws of the initial algebras. Assign the support $\{s\}$
to an operator of $\mathcal C_s$, $I$ to a local
permutation on $I$, and $\operatorname{supp}\xi$ to
$E_{\xi,t}$. Retain the prescribed supports of the
kernels of $\mathcal A$. Operators assigned disjoint
sets commute by the relations, since permutations
acting on disjoint sets of coordinates commute.

All permutations act by relabeling, an action
$\alpha$ by $K$-algebra automorphisms since the
relations are preserved. Form the crossed product
\[
          \mathcal R=\mathcal R_0\rtimes
                          \mathfrak S_{\rm fin}(\Omega).
\]
Its elements are finite sums of $aU_\sigma$ with
$a\in\mathcal R_0$ and multiplication
$(aU_\sigma)(bU_\tau)=a\alpha_\sigma(b)U_{\sigma\tau}$.

The support of $U_\sigma$ can be the set moved
by $\sigma$. Use $\mathcal R_I$ for the subalgebra
generated by operators assigned supports within $I$. The
disjoint commutations persist, since conjugation
by $U_\sigma$ is relabeling, also on the $U$'s.
Give the new generators outside $\mathcal A$
weak bound zero and use the expression rules
above. Every element has some bound, and bounds
are preserved by relabeling. As in
\S\ref{sec:condition}, injections act by matching
on finite sets of sites by finitary permutations. This is
well defined by matching the union from any two
expressions and using the automorphism for the
common extension.

There is a unital map from $\mathcal B$ sending
$[g]$ to $p_g^{-1}U_g$ and acting by the given
map on $\mathcal A$. Indeed the indicated units
commute with $\mathcal A$ since $p_g$ and $U_g$
induce the same conjugation there. With the left
action on indices $p_gp_h=p_{gh}$, and
\[
 (p_g^{-1}U_g)(p_h^{-1}U_h)
 =p_g^{-1}(p_gp_h^{-1}p_g^{-1})U_{gh}
 =p_{gh}^{-1}U_{gh}.
\]
Thus the commuting formal group in $\mathcal B$
has its specified multiplication. The map
preserves prescribed supports and weak bounds,
and sends $u_g$ to $U_g$.

\paragraph{A representation before adjoining the units.}
Choose the countable $S$ of
Theorem~\ref{th:globalcube}. In its complement
choose pairwise disjoint sets $D_*$ and $D_s$
for all $s\in\Omega$, each in bijection with
$\Omega$. This uses $|\R^2|=|\R|$, for instance
by interleaving binary digits with fixed expansions.
Choose bijections from $\Omega$ onto these sets.
Use the first to send the kernel algebra to $D_*$.
For the copy $\mathcal C_s$ move the graph of
each endomorphism by the injection to $D_s$.

This defines a representation since the graph
condition, addition and composition of maps are
given by products, scalar matrix operations,
intersections and equalities of subspaces. For
the graph condition use surjectivity of projection
to the source and zero intersection with its
kernel. The graphs remain neutral, and each
has a countable support within $D_s$. Finally
use $A_g^0,E_{\xi,t}$ on $S$. The disjoint
graph observation above proves all required
commutations. Denote this representation on
$W_0$ by $\pi$.

\paragraph{The regular action.}
For finite $H\subset\Omega$ take $G=\mathfrak S(H)$
acting trivially off $H$. On $W_H=W_0^G$ act
on the $h$-th coordinate by
\[
             \pi(\alpha_{h^{-1}}(a))
                       \qquad(a\in\mathcal R_0).
\]
Let $U_\sigma$ for $\sigma\in G$ act by
$(U_\sigma w)_h=w_{\sigma^{-1}h}$. Conjugating
the diagonal action by this permutation replaces
$h^{-1}$ by $h^{-1}\sigma$, as required. For
this stage alone assign the identity to the
remaining permutation symbols. This is a representation
of $\mathcal R_0\rtimes G$. We make no claim that
this assignment respects products of permutations
outside $G$. Every prescribed
finite collection of crossed product calculations
is correct for all sufficiently large $H$ under
inclusion.

Use all specified subspaces on the flattened
powers of $W_H$, repeating the twists over $G$
and dividing degrees and ranks by $|G|$. The
degree requirements of \S\ref{sec:condition}
at zero error, without any flags or support action,
hold for the indicated expressions. Indeed the
diagonal blocks fit by the graph argument for
$\mathcal C$, the permutation matrices and
inverses have weak bound zero, and expressions
can again be evaluated successively. The product
and translation identities and the estimates
\eqref{eq:condlip} keep the same constants after
normalization.

\paragraph{Stabilization of matrix ranks.}
In fact the normalized image rank of any fixed
rectangular matrix over $\mathcal R$ is eventually
constant. First, for a matrix $B$ over
$\mathcal R_0$ and a finitary $\tau$,
\begin{equation}\label{eq:alrankcov}
 r(\operatorname{im}\pi(\alpha_\tau B))
        =r(\operatorname{im}\pi(B)).
\end{equation}
Write $j_*,j_s$ for the chosen bijections onto
$D_*,D_s$. Permute the original sites by
\[
 j_*(i)\longmapsto j_*(\tau i),\qquad
 j_s(i)\longmapsto j_{\tau s}(i),
\]
fixing the remaining sites, in particular $S$.
This permutation acts on graphs and preserves
rank. It relabels the kernel entries and the
copies of $\mathcal C$ by $\tau$, fixing the
graphs of the local permutations and step
projections. For the latter use the two subspace
conditions defining the graph in Lemma~\ref{lem:r16_proj}.
Next conjugate the entries by $A^0_{b_\tau}$.
This commutes with the moved kernels and endomorphisms
by disjoint support, and effects precisely the
remaining relabeling on the gates and projections.
Both operations respect sums and products of maps
and preserve ranks of matrix images, the first
by the site action on subspaces and the second
by invertible changes on source and target powers.
This proves \eqref{eq:alrankcov} without needing
an operator on vectors for an infinite permutation.

Write the fixed matrix as $\sum_\sigma B_\sigma U_\sigma$
with finite summation, and let $L$ be the finite
subgroup generated by the displayed permutations.
Once $H$ contains all their moved sites, $L\le G$.
In the regular action the row $h$ receives from
column $\sigma^{-1}h$ the block
$\pi(\alpha_{h^{-1}} B_\sigma)$. Hence the right
cosets $Lr$ give independent blocks. On writing
$h=lr$, the block on $Lr$ is obtained from that
on $L$ by applying $\alpha_{r^{-1}}$ to all its
entries before $\pi$, since
$h^{-1}=r^{-1}l^{-1}$. By \eqref{eq:alrankcov}
each block has the same rank. Dividing their sum
by $|G|$ gives the rank of the block on $L$
divided by $|L|$, independent of $H$.

\paragraph{The limit and its supports.}
Take an ultrafilter on finite $H$ containing
each tail for inclusion. It is countably
incomplete by prescribing successively more
distinct sites. Use Lemma~\ref{lem:limitmodule}
with the free $K$-algebra on the generators before
imposing relations. The resulting action factors
through $\mathcal R$, since each relation acts
by zero on a tail and its image on the full
space therefore has rank zero. Take minimizing
representatives for heights among all representatives,
as in \eqref{eq:limminht} and \eqref{eq:bestrep}.
Indeed the normalized diameter in arity $k$ is at
most $k$, so Lemma~\ref{lem:r14_minimum} applies.
Volumes are independent of the representatives by
\eqref{eq:condlip}, so minimizing height maximizes
degree simultaneously for every fixed twist.
This gives the degree requirements at zero error
for all the matrices over $\mathcal R$. Indeed
for a given matrix choose its expressions giving
the required bounds. On representatives the two
terms on the right of \eqref{eq:condfibre} are
uniformly bounded above by \eqref{eq:condlip}
and nonnegativity of height. For minimizing representatives
of finite height their sum is bounded below, so
both $X\cap f^{-1}Y$ and $fX+Y$ have finite
limiting height. Replacing their representatives
by minimizing ones can only increase the right
side. This proves the limiting inequality. Products give equality of
degrees by using the two coordinate projections
as before. The other identities follow from the
volumes. In particular the graphs of all fixed
operators have finite height by taking their
bounds, and all operators of weak bound zero
have neutral graph.

At this point we restrict the specified subspaces.
This is essential. For example the subspace with
only the even-permutation coordinates allowed at
each stage has limiting rank $1/2$. Each fixed
transposition exchanges this class with the class
on the odd coordinates, so it cannot have a
countable support for the required action.

Retain the rank closure of the union, over
finite $I$, of the finite-height subspaces
preserved diagonally by $\mathcal R_J$ whenever
$J\cap I=\varnothing$. All graphs with prescribed supports
in $I$ qualify by commutation. The condition
is stable under the finite operations over $K$,
taking unions of the finite sets, hence the graph
presentations also give the required operations
over $\mathcal R$. The construction in
Proposition~\ref{prop:condstart}, with $U_g$
as units and with the bias conditions omitted,
now applies. Explicitly, on a retained subspace
before closure act by matching a permutation
on $I$ by a finitary one. The quotient of
two matches fixes $I$, hence its unit and
inverse preserve the subspace. Moreover, if $X$
qualifies for $I$, then $U_\sigma X$ qualifies for
$\sigma I$ by conjugation. Thus matching the second
permutation on the moved finite set proves the
action law. For a matrix operation include the
supports of its entries in the matched set as well.
It extends by isometry, preserving height since
on each limit it is approximated by finitary
matches on the successively larger finite sets
of the approximants. Apply lower semicontinuity
in both directions. Volumes are continuous.
The union of those finite sets supports the
limit and gives disjoint preservation by
continuity. For a different support move any
finite set off the union while fixing that
support, and conjugate back.

This gives a system for
$\mathcal R$ at zero error in the sense of
\S\ref{sec:condition}, with no distinguished
flag family. The final restriction keeps all
fixed matrix graphs and hence their images, so
the stabilized ranks above are unchanged.
In particular for matrices over $\mathcal R_0$
the subgroup $L$ is trivial and their ranks are
exactly those under $\pi$ on $W_0$. This applies
to every expression in the $E_{\xi,t}$ and the
local permutations before the conditioning below.

\subsection{Conditioning with a weighted sum of ranks}\label{sec:r16_rankweights}
\sectionopening{In this subsection, we extend the conditioning argument to
a countable sum in Proposition~\ref{prop:alpenalty}.
We then choose the weights to obtain both the positive
lower bound \eqref{eq:alapart} and the tail estimate
\eqref{eq:altails}.}

\begin{prop}\label{prop:alpenalty}
Suppose a system for $\mathcal R$ as above
has zero error. Fix operators $F_i\in\mathcal R$,
$i\ge0$, and $a_i\ge0$ with
\[
        P=\sum_{i\ge0}a_i r(\operatorname{im}F_i)<\infty .
\]
There exists such a system with weighted sum at most
$P$ in which the assertions \eqref{eq:condrank},
Proposition~\ref{prop:twotilts} and
Theorem~\ref{th:sloproduct} hold. It has a dense
family of subspaces of finite support and finite
height.
\end{prop}

\begin{proof}
We spell out the changes in
\S\S\ref{sec:condition}--\ref{sec:prodslopes}.
Take systems for $\mathcal R$ with errors $\delta$
as in \S\ref{sec:condition}, keeping just the
rank, degree and support requirements.
Proposition~\ref{prop:condpiece} applies with
the operators from $\mathcal R$, deleting all
requirements concerning flags or biases. Indeed
the relabeling by $e$ preserves weak bounds
and its image operators preserve both endpoints
by disjointness. The calculation with $T_E$ on
lifts, including the estimate $g_0^j\le\delta r_j$,
only used these properties, the degree requirements
and the rank identities. The formulas
\eqref{eq:cutrankavg}, \eqref{eq:cutcov} and
\eqref{eq:cutvariation} are unchanged.

Use the expressions from \S\ref{sec:extremalranks}
with the new operator graphs and no flag steps.
Give first priority to
\[
                J_0=-\sum_{i\ge0}a_i r(\operatorname{im}F_i),
\]
allowing $-\infty$ in competing systems. Use
the same order and objectives for the optimization indices.

In Lemma~\ref{lem:condoptimal} omit the
flag-height requirements. Explicitly, take
\[
 c_0=\inf_{0<d<1}\sup_{\delta<d} J_0 .
\]
The starting system with error zero is eligible
for every $d$, so $-P\le c_0\le0$. For every
$\epsilon>0$ we may therefore impose
$J_0>c_0-\epsilon$ together with any prescribed
positive upper bound on $\delta$. Conversely,
some positive upper bound on $\delta$ alone forces
$J_0\le c_0+\epsilon$. These assertions use only
finite values of the suprema, even if some
competitors have infinite penalty. At every later
index use the infimum of suprema over finite lists
of earlier strict lower bounds and bounds on
$\delta$. The same upper bounds as in the lemma
apply, and setting the current variable to zero
gives a nonnegative value without changing earlier
scores. Indeed $J_0$ depends only on the system,
and the other earlier scores cannot involve this
variable by the ordering by occurrences. For the realizing ultralimit, every
finite partial sum passes exactly because
every image is obtained from a fixed graph.

Thus the limiting weighted sum is at most the negative
of the first optimum by taking the supremum of
partial sums. This proves the requisite lower
bound on $J_0$ without interchanging the full
series with the limit. Since the realized system
has error zero, the converse upper bound just
proved gives $J_0=c_0$. In particular the weighted
rank sequences converge in $\ell^1$ along the
realizing ultrafilter. Indeed the total masses
converge to $-c_0$ by the two bounds and every
finite initial segment converges coordinatewise.
After choosing an initial segment with limiting
tail less than $\epsilon$, the approximating
tails are less than $2\epsilon$ on a set in the
ultrafilter. The error on the tails is bounded
by their sum. This conclusion concerns the
realizing family, not arbitrary competitors.
For all other objectives
the realizing argument is unchanged. Graphs
and optimization indices pass as classes, intersections and
inverse images respect inclusions, and
\eqref{eq:bestrep} gives the degree bound.
We again have \eqref{eq:linearmax} and uniqueness
at the shifted linear optimum. In particular
each realized expression has finite support by the
induction following \eqref{eq:linearmax}.

For any subdivision in arity $n$ in this realizing
system with $J_0=c_0$, let $F_{i,j}$ denote
the operator induced in interval $j$ after
relabeling $F_i$ by $e$ and repeating it over
the internal coordinate. We have
\[
           (\ker F_i)_j\subseteq\ker F_{i,j}.
\]
Indeed a representative killed before reduction
is killed after passing to the quotient. Thus
by \eqref{eq:cutrankavg},
\[
 \sum_j p_j r_j(\operatorname{im}F_{i,j})
      \le n-\sum_j p_j r_j((\ker F_i)_j)
      =n\,r(\operatorname{im}F_i).
\]
More precisely let
$h_{ij}=r_j(\ker F_{i,j})-r_j((\ker F_i)_j)\ge0$.
The difference between the right and left ends
of this inequality is $\sum_j p_jh_{ij}$. Summing
first over any finite initial segment with weights
$a_i$ bounds the sum of the corresponding interval
penalties, weighted by $p_j$, by $-nc_0$.
Since $p_j>0$ for every retained interval, each
penalty is finite. Passing to the increasing limit
in both nonnegative sums gives
\[
 \sum_j p_j(J_{0,j}-c_0)
      =\sum_j p_j\sum_i a_i h_{ij}\ge0 .
\]
Given $\varepsilon>0$, the upper bound
of Lemma~\ref{lem:condoptimal} gives $J_{0,j}-c_0\le
\varepsilon$ for all $j$ once the mesh is sufficiently
small. As $\sum_j p_j=n$, we obtain
\[
 \sum_j p_j|J_{0,j}-c_0|
 \le 2\sum_j p_j\max(J_{0,j}-c_0,0)
 \le 2n\varepsilon .
\]
This proves convergence for the first objective as
in \eqref{eq:scorelimit}. It also bounds the total
weighted kernel increase by $n\varepsilon$. In particular
for each $a_i>0$ and $\theta>0$ the probability of
$h_{ij}\ge\theta$ under weights $p_j/n$ is at most
$\varepsilon/(a_i\theta)$.

For a later objective, retention of earlier values
and small mesh give all the finitely many
upper-bound requirements with probability
tending to one. No flag-height estimate is needed.
The inclusion for expressions on passing to a quotient
uses the preservation of endpoints by disjoint
operators for graphs, and the identical lifting
argument for intersections and inverse images.
Hence \eqref{eq:variancegain} and both inductions
of Lemma~\ref{lem:condinduct} apply. In proving
independence of all expressions from the optimization indices, the
only initial cases now are zero and graphs,
with zero covariance for the latter by disjoint
preservation and projection to the source. The
closure argument using \eqref{eq:covfibre} and
the unique shifted maximizers gives the same
restriction to the rank closure of expressions as in
Theorem~\ref{th:condrank}. This keeps all graphs,
therefore also the entire first objective value, and
gives multiplicative ranks and the asserted
density. In the finite net argument of
\eqref{eq:shiftuniform}, small mesh and convergence of the objective values again suffice. This proves
Proposition~\ref{prop:twotilts} by its proof
there, and the remaining slope and product
arguments use just that inequality and the
rank and degree properties. This proves the
proposition.
\end{proof}

\paragraph{After multiplicativity has been established.}
In the resulting system one can sharpen the
quotient comparison to equality on every retained
interval, even for rectangular matrices $F$ over
$\mathcal R$. This observation is not used to
obtain multiplicativity. Let $F$ have $k$ source
and $l$ target coordinates and write $\widehat F$
for the relabeled map repeated on the internal
coordinate. For $D=A_j^o$ or $B_j^o$ we have
\[
 \widehat F(D^k)=(\operatorname{im}F)^e
                         \boxtimes D ,
\]
where the two factors occupy the disjoint sets
of sites given by $e,o$. Indeed containment follows
from preservation of $D$ and the image condition
on each column. The kernel on $D^k$ is
$(\ker F)^e\boxtimes D$ by the same column
description. Thus the image has rank
$(k-r(\ker F))r(D)$ by \eqref{eq:condrank},
equal to the rank of the right side. Consequently
\[
 \widehat F((A_j^o)^k)\cap(B_j^o)^l
       =\widehat F((B_j^o)^k).
\]
Passing to the quotient subtracts exactly the
second image rank from the first. The difference
is $p_j r(\operatorname{im}F)$, so normalization
gives $r_j(\operatorname{im}F_j)=r(\operatorname{im}F)$.
In particular every $h_{ij}$ vanishes there,
since \eqref{eq:cutcov} now gives
$r_j((\ker F_i)_j)=r(\ker F_i)$.

\paragraph{Choice of weights.}
Choose two distinct sites $a,b$. On $W_0$
the flag $x_{e_a-e_b}$ has mean zero and
second moment two. Put
$B=\min\{8+24C,18(2C)^{2/3}\}$ as in
\eqref{eq:exfourall}. In particular $B\ge1$ by
the unit second moment on an axis. The random
variable $D$ of the difference flag is symmetric:
interchanging the two sites takes this flag to
its opposite, and \eqref{eq:alopp} identifies the
opposite law with the reflected law. By
\eqref{eq:exfourall}, $\mathbb E D^4\le16B$.
Cauchy--Schwarz gives
\[
 1=\mathbb E(D^2-1)
 \le\mathbb E\big((D^2-1)\mathbf1_{|D|>1}\big)
 \le\sqrt{(16B-3)\Pr(|D|>1)} .
\]
Here $\mathbb E(D^2-1)^2=\mathbb E D^4-3$.
Hence at $t_*=1$ the step has rank at least
$\Pr(D>1)\ge\delta_0=1/(32B-6)$. Take
\begin{align*}
    F_0&=1-E_{e_a-e_b,t_*},\qquad a_0=1,\\
    F_{k+1}&=1-E_{e_a,-k^{1/4}}E_{-e_a,-k^{1/4}},
                 \qquad a_{k+1}=c>0\quad(k\ge0).
\end{align*}

In the initial system the first image rank is
at most $1-\delta_0$. All these ranks may be
computed on $W_0$ by \S\ref{sec:r16_regular}.
Write $U$ for the axis weight at $a$. For $h\ge0$
the two steps $x_{e_a}(-h),x_{-e_a}(-h)$ span
$W_0$ by \eqref{eq:alopp} and nesting. Their
intersection is the image of the product of
the commuting projections. By modularity and
reflection its codimension is
\[
 \Pr(U<-h)+\Pr(U>h)=\Pr(|U|>h).
\]
This counts neither endpoint, also when $h=0$.
Consequently
\[
 \sum_{k\ge0} r(\operatorname{im} F_{k+1})
   =\sum_{k\ge0}\Pr(|U|^4>k)
   =\mathbb E\lceil |U|^4\rceil\le 1+B .
\]
The middle equality counts the nonnegative integers
strictly below each value of $|U|^4$ and uses
monotone convergence. Choose
$c=\delta_0/(2(1+B))$, where $c$ here denotes only
the common weight of the tail terms. Both $B$ and
this weight are independent of $K$ since the
constant in Theorem~\ref{th:simcubes} depends only
on the exchange constant in Hypothesis~\ref{hyp:bitprice}.

The initial weighted sum is at most
$1-\delta_0+c(1+B)=1-\delta_0/2$.
Apply Proposition~\ref{prop:alpenalty}.
In the resulting system put
\[
 Y_\xi(t)=\operatorname{im}E_{\xi,t},\qquad
 R=r(Y_{e_a-e_b}(t_*)),\qquad
 L_s=\sum_{k\ge0} r\big(\operatorname{im}
 (1-E_{e_s,-k^{1/4}}E_{-e_s,-k^{1/4}})\big).
\]
The penalty is now $1-R+cL_a$. Relabeling gives
$L_s=L_a$ for every $s$, so
\begin{equation}\label{eq:aljointpenalty}
                   cL_s\le R-\delta_0/2 .
\end{equation}
Since $R\le1$ and the projection identities still
hold, this implies
\begin{align}
 r(Y_{e_a-e_b}(t_*))&\ge\delta_0/2,                         \label{eq:alapart}\\
 \sum_{k\ge0}
 \big(1-r(Y_{e_s}(-k^{1/4})\cap
                Y_{-e_s}(-k^{1/4}))\big)&\le1/c
                             \quad (s\in\Omega). \label{eq:altails}
\end{align}
Each step is neutral by the zero weak bound.
No assertion of exact transfer of the ranks of
the individual $E_{\xi,t}$ is necessary.

\subsection{Recovering the flags}\label{sec:r16_recover}
\sectionopening{In this subsection, we recover left continuous flags from
the images of the projections. Inequality~\eqref{eq:alord}
and reflection give additivity. We conclude the proof of
Theorem~\ref{th:aligned} by normalizing the variance.}

The $Y_\xi$ decrease by \eqref{eq:alprojs}.
For any increasing sequence $u_n\uparrow t$ with
$u_n<t$, the distance between two $Y_\xi(u_n)$
is the absolute difference of their ranks. Thus
they are Cauchy, and interleaving cofinal subsequences
gives a common limit $y_\xi(t)$. It is neutral and
supported on $\operatorname{supp}\xi$ by closedness.
For $s<t$ we have
\[
 Y_\xi(t)\subseteq y_\xi(t)\subseteq Y_\xi(s)
                  \subseteq y_\xi(s).
\]
Squeezing in rank shows that $y_\xi$ is left
continuous and has the same right limits as $Y_\xi$. Equations
\eqref{eq:alinf}--\eqref{eq:alsup} give
\begin{gather}
  Y_\xi(t)\cap Y_\eta(u)\subseteq Y_{\xi+\eta}(t+u),
       \qquad Y_0(t)=0(t),                          \label{eq:almeet}\\
  Y_\xi(t)+Y_{-\xi}(-t)=W,\qquad
  Y_{d\xi}(t)=Y_\xi(t/d)\quad(d>0).
                                                   \label{eq:aljoin}
\end{gather}

Here $0(t)$ denotes the step of the zero flag.
The intersection inclusion in the first line
uses commutation of projections, and the sum in
the second follows because the second space
contains the kernel of the first projection.
For $h\downarrow0$ apply the inclusion at
$t-h,u-h$ and take limits in rank distance.
Continuity of intersections and closedness of
inclusion give
\[
 y_\xi(t)\cap y_\eta(u)\subseteq y_{\xi+\eta}(t+u)
\]
even at a common jump. Positive scaling passes to
the limit since $(t-h)/d$ approaches $t/d$ from below. For the sum take the first threshold
to $t$ from below, so that the second approaches
$-t$ from above. This gives
\begin{equation}\label{eq:aldirect}
           W=y_\xi(t)\oplus y_{-\xi}((-t)+).
\end{equation}
Indeed the sum is full by continuity of sums.
For every $\epsilon>0$ the regularized intersection
at $t,-t+\epsilon$ lies in $y_0(\epsilon)=0$.
Letting $\epsilon\downarrow0$ proves directness.

For each sign of an axis, \eqref{eq:altails}
gives the full lower endpoint rank for $y$.
The upper endpoint rank is zero by
\eqref{eq:aldirect} for the other sign.
The two laws are reflections by that direct
sum formula, since the rank of the right limit
is the strict upper tail. Their fourth moments
are finite since
\[
      \mathbb E((-U)_+^4)
             \le\sum_{k\ge0}\Pr(U<-k^{1/4})
\]
and the probabilities are bounded by the
summands of \eqref{eq:altails}. The same conclusions
hold for arbitrary vectors. Indeed write $\xi$
as a sum of $l\ge1$ nonzero signed multiples
$\xi_i$ of coordinate vectors. Iterating the
intersection inclusion and using modularity gives
\[
            1-r(y_\xi(-t))\le
                  \sum_{i=1}^l(1-r(y_{\xi_i}(-t/l))) .
\]
This gives the lower endpoint and the fourth
moment on the negative half-line by integration.
Apply the argument also to $-\xi$ and use
\eqref{eq:aldirect}. For $\xi=0$ the assertion
holds directly.

We justify the step from intersections to addition
for unbounded flags. For any flags of finite
second moment,
\begin{equation}\label{eq:alord}
  x(a)\cap y(b)\subseteq z(a+b)\quad\text{for all }a,b
                         \quad\Longrightarrow\quad x+y\le z .
\end{equation}
This is the order criterion proved in
\S\ref{sec:r16_sum} immediately before
\eqref{eq:flopposite}, including the unbounded case.
Thus $y_\xi+y_\eta\le y_{\xi+\eta}$. The defect
\[
 \overline m_{y_{\xi+\eta}}-\overline m_{y_\xi}
                              -\overline m_{y_\eta}
\]
is nonnegative by \eqref{eq:flnorm} and changes
sign on replacing $(\xi,\eta)$ by $(-\xi,-\eta)$
by reflection. It vanishes, so the ordered flags
have zero $d_1$ distance and agree. This argument
does not require associativity of arbitrary flag sums.
Writing
$\mu_\xi$ for the mean of $y_\xi$, we have
$\mu_{\xi+\eta}=\mu_\xi+\mu_\eta$ and
$\mu_{d\xi}=d\mu_\xi$ also for negative $d$.
The flags
\[
                      z_\xi=y_\xi[-\mu_\xi]
\]
are centered, additive and homogeneous for
nonnegative scalars. Relabeling and the permutation
relations pass from the projections to all steps,
including the limits and these translations,
because the means are invariant under relabeling.

To see convolution, take disjointly supported
centered flags $x=z_\xi$, $y=z_\eta$. For every
$s,t$, their steps have arity one, so an array
in $x(s)\boxtimes y(t)$ is a single entry
belonging to both steps. Hence \eqref{eq:condrank}
gives
\[
 r(x(s)\cap y(t))=r(x(s))r(y(t)).
\]
Truncating and rounding down preserves this
identity since each new step is an old step, zero
or full. Taking differences in both indices gives
the product of the two jump masses, so by
\eqref{eq:flsum} the rounded flags have sum law
equal to the convolution of their laws. Couple
these scalar approximations by rounding independent
variables with the original two laws. As the
bounds tend to infinity and the mesh tends to
zero, the scalar sums converge almost surely.
The flag sums converge in $d$ by \eqref{eq:flcontract},
hence in law. Uniqueness of the weak limit proves
the claim. Iteration is legitimate because each
partial flag sum is the flag of the corresponding
partial vector sum and is supported on the union
of the sites used so far.

All centered axes have the same law. Write $v$
for their common variance and $m_4$ for their
common fourth moment. The reflected law gives
the same two quantities for the negative axes.
Consequently
\[
             \|z_\xi\|^2=v|\xi|^2 .
\]
We have $\mu_{e_a-e_b}=0$ by symmetry and
linearity. The law of $y_{e_a-e_b}$ is symmetric
by site interchange and reflection. Its closed
upper tail at one has mass at least $R$ because
the regularized step contains the original image.
Thus $2v\ge 2R$, counting the two disjoint tails
at $1$ and $-1$, and $v\ge R\ge\delta_0/2>0$.

Let $U'$ have the recovered uncentered axis law.
For $h\ge0$ the two raw images at $-h$ still span
$W$ by \eqref{eq:aljoin} and nesting. Their
codimensions sum to the codimension of their
intersection. Regularizing can only decrease
each codimension, so reflection gives
\[
 \mathbb E|U'|^4\le \sum_{k\ge0}\Pr(|U'|^4>k)
                 \le L_a\le (R-\delta_0/2)/c .
\]
For an independent copy $U''$, expanding the
fourth power after subtracting the common mean gives
\[
 2m_4+6v^2=\mathbb E|U'-U''|^4
               \le16\mathbb E|U'|^4 .
\]
It follows from \eqref{eq:aljointpenalty} that
\[
 \frac{m_4}{v^2}\le
 \frac{8(R-\delta_0/2)}{cR^2}-3
 \le\frac{4}{c\delta_0}-3 ,
\]
where the last inequality is $(R-\delta_0)^2\ge0$.
Put
$q(\xi)=v^{-1/2}z_\xi$. Equation \eqref{eq:flnorm}
and additivity give \eqref{eq:expair} by
polarization. By expanding the fourth power of
the sum of independent centered random variables we have
\[
 M_4(q(\xi))=\frac{m_4}{v^2}\sum_s\xi_s^4
                    +6\sum_{s<t}\xi_s^2\xi_t^2
      \le \max(3,m_4/v^2)|\xi|^4 .
\]
This gives $C_*=\max(3,4/(c\delta_0)-3)$.

An actual projection onto the step
$q(\xi)(t)$ is obtained from $E_{\xi,u}$ as
$u$ increases strictly to $\sqrt v\,t+\mu_\xi$.
Indeed the graphs are Cauchy. For $u<u'$ the
image rank of $E_{\xi,u}-E_{\xi,u'}$ equals
$r(Y_\xi(u))-r(Y_\xi(u'))$ by the two absorption
identities, and the distance of the graphs is
twice that rank by projection onto the source.
Their limit is the graph of an endomorphism,
since projection onto the source is onto and its
kernel has rank zero by continuity. The limit
is neutral and idempotent by closedness and
composition of graphs. Its image is the indicated
step. Its kernel is the right-limit summand
of \eqref{eq:aldirect} at the corresponding
threshold, by \eqref{eq:alsup}, nesting and the
equality of ranks in that formula. This distinction
from a raw projection matters at atoms. Indeed,
write $P^-,P^+$ for the operator limits from below
and above at a raw threshold $s$. The same Cauchy
argument works on both sides, and absorption gives
\[
 P^-E_{\xi,s}=E_{\xi,s},\qquad E_{\xi,s}P^+=P^+,
 \qquad P^-P^+=P^+ .
\]
All these projections commute by continuity.
Consequently $P^--P^+$ is idempotent with image
rank $r(y_\xi(s))-r(y_\xi(s+))$, exactly the
mass at $s$. At continuity points both limits
therefore equal $E_{\xi,s}$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:aligned}]
Use the map from $\mathcal B$ above to restrict
the operators, keeping the specified subspaces.
The site action, degree requirements and product
ranks hold by construction. The inequality for the two modified degrees
gives \eqref{eq:limmajor}--\eqref{eq:limtilts}
as in \S\ref{sec:matrixlimit}.

The approximation property follows by matching
on the finite supports of approximants to a finite
list, using the density of
Proposition~\ref{prop:alpenalty}. The implementing
$U_\sigma$ is neutral with graph supported on
the moved sites. The local permutations and projections have
their prescribed supports because all relations
are equivariant and their graphs are supported
on their prescribed sets. This proves the first two parts.
Use the representations of $\mathcal C$ at the
individual sites and \eqref{eq:crequest} for the
third. All representations use the same $P_T$
for a given $T$, so the resulting spaces correspond
under relabeling. Finally the commutations in
$\mathcal R_0$ give the assertions about actions
on the raw images, and hence on all steps by
continuity of image and intersection in rank
distance.
\end{proof}

We can keep the full $\mathcal R$ action in
this conclusion. In particular all matrices
of admissible size on any fixed finite set of
sites still act, with their original bounds on
degree changes. This observation will matter
when comparing the construction at different
number fields.
\section{Flags attached to partitions by binary coordinates}
\label{sec:regflags}

\sectionopening{In this section, we prove Theorem~\ref{th:regflags}
in the system of Theorem~\ref{th:aligned}, retaining
Hypothesis~\ref{hyp:bitprice}. Following \emph{constantterm},
we take the unique flag of smallest norm in a closed set
generated by midpoints. The lower bound for the growth of
its squared norm gives the normalization in
Section~\ref{sec:reggauss}.}

For finite $S,T\subset\Omega$ we say that a local permutation
$g$ of $\mathbb B(\Omega)$ carries the partition defined by
$S$ to that defined by $T$ if
\begin{equation}\label{eq:partcarry}
      x|_S=y|_S\quad\Longleftrightarrow\quad
                   (gx)|_T=(gy)|_T\qquad\text{for all }x,y .
\end{equation}
Since $g$ is bijective, the two partitions have equally
many parts, so $|S|=|T|$. Even when $S=T$, a permutation
satisfying \eqref{eq:partcarry} may act on a further finite
set of coordinates by a permutation depending on $x|_T$.
The invariance in \eqref{eq:exgate} alone does not imply
invariance under all such permutations.

\begin{thm}\label{th:regflags}
For every finite $T\subset\Omega$ there are
centered flags $V_T$ of finite second moment
with neutral steps supported on $T$, such that
\begin{enumerate}
 \item $A_g V_S=V_T$ whenever \eqref{eq:partcarry}
 holds, and relabeling sends $V_S$ to the flag
 for the relabeled set,
 \item $\|V_T\|^2=v_{|T|}$, where $0\le v_n\le n$
 and $v_{m+n}\ge v_m+v_n$,
 \item for $S\subseteq T$ and for disjoint $S,T$
 respectively,
 \begin{align}
     d(V_S,V_T)^2&\le v_{|T|}-v_{|S|},           \label{eq:reginc}\\
     d(V_S+V_T,V_{S\cup T})^2
          &\le v_{|S|+|T|}-v_{|S|}-v_{|T|},     \label{eq:regapprox}
 \end{align}
 \item the rate exists and satisfies
 \begin{equation}\label{eq:regrate}
                \frac1{14}\le\kappa
                     =\lim_{n\to\infty}\frac{v_n}n\le1 .
 \end{equation}
\end{enumerate}
Every kernel in $\mathcal A$ and every operator
in the copies $\mathcal C_s$ preserves every step
of these flags.
\end{thm}

\subsection{Two metric identities}\label{sec:r17_metrics}
\sectionopening{In this subsection, we extend the midpoint estimate
\eqref{eq:flagmidbound} to flags of finite second moment
and prove the continuity estimate \eqref{eq:reglip} used
to choose the sign in \eqref{eq:regxor}.}

Let $x,y$ have finite second moment. For $0\le t\le1$
put $b_t=(1-t)x+ty$ and $D=d(x,y)$. Positive
scaling multiplies the joint weights in the
corresponding variable, so the pairing is homogeneous
in each variable for nonnegative factors.
Thus \eqref{eq:flnorm} and \eqref{eq:flsuper} give
\begin{align}
 \|b_t\|^2&=(1-t)\|x\|^2+t\|y\|^2-t(1-t)D^2,
                                      \label{eq:regsegment}\\
 d(b_t,z)^2&\le (1-t)d(x,z)^2+t d(y,z)^2-t(1-t)D^2 .
                                      \label{eq:regsegmentbound}
\end{align}
Indeed, in the second expansion the pairing with $z$
is at least $(1-t)\langle x,z\rangle+t\langle y,z\rangle$.
Taking $z=x,y$ bounds the respective distances
by $tD,(1-t)D$. Both bounds are attained by the
triangle inequality. Substitution of $z=b_s$ now gives
$d(b_t,b_s)^2\le(t-s)^2D^2$, with equality by the
reverse triangle inequality at $x$. Moreover any point
at distances $tD,(1-t)D$ from $x,y$ equals $b_t$,
as insertion of that point for $z$ gives zero on the right.

In particular $b_{1/2}=B(x,y)$ satisfies
\eqref{eq:flagmidbound} without a boundedness
restriction. Its squared norm is
\begin{equation}\label{eq:regmid}
     \|B(x,y)\|^2=\tfrac12(\|x\|^2+\|y\|^2)
                                  -\tfrac14 d(x,y)^2 .
\end{equation}
We also have
\begin{equation}\label{eq:reglip}
   |\langle x,z\rangle-\langle y,z\rangle|
                           \le d(x,y)\,\|z\|.
\end{equation}
Indeed use $|d(x,tz)-d(y,tz)|\le d(x,y)$.
For $t>0$ this implies
\[
 \left|\frac{\|x\|^2-\|y\|^2}{2t}
          -\langle x,z\rangle+\langle y,z\rangle\right|
 \le d(x,y)\left(\|z\|+\frac{\|x\|+\|y\|}{2t}\right)
\]
by factoring the difference of squares and bounding
each distance through zero. Let $t$ tend to infinity.

\subsection{Choice of sign by addition modulo two}\label{sec:r17_sign}
\sectionopening{In this subsection, we prove \eqref{eq:regxor}.
The lower bound for the displacement of a coordinate
flag will give the positive lower bound in \eqref{eq:regrate}.}

For $i\ne s$ let $L_{is}$ replace $x_s$ by
$x_s+x_i\bmod 2$ and leave all other coordinates fixed.
Replacing $q(\xi)$ everywhere by $q(-\xi)$ preserves
Theorem~\ref{th:aligned}. Indeed negation preserves
supports, constancy on a set and scalar products,
and commutes with relabeling and nonnegative scaling.
It merely reindexes the steps in the preservation
conditions. Before choosing the sign put
\[
 \Delta_{is}(\xi)=d(A_{L_{is}}q(\xi),q(\xi)),\qquad
 \alpha_\pm=\Delta_{is}(\pm e_s).
\]
A relabeling taking one ordered pair of distinct
sites to another conjugates the two gates and carries
the target axis to the target axis. Since it preserves
distance, $\alpha_\pm$ are independent of the pair.

The displacement depends only on $a=\xi_s-\xi_i$:
\begin{equation}\label{eq:regdisplacement}
 \Delta_{is}(\xi)=
 \begin{cases}
   a\alpha_+&a\ge0,\\
   |a|\alpha_-&a<0 .
 \end{cases}
\end{equation}
To prove this let $\eta=\xi-a e_s$. The gate fixes
both $q(\eta)$ and $q(-\eta)$ by \eqref{eq:exgate}.
The action respects flag sums since it preserves
intersections and sums of steps in \eqref{eq:flsum}
and acts isometrically on limits. Thus adding
$q(\eta)$ to $q(a e_s)$ and its translate gives
$\Delta_{is}(\xi)\le\Delta_{is}(a e_s)$ by
\eqref{eq:exadd} and \eqref{eq:flcontract}. Starting
instead at $\xi$ and adding $q(-\eta)$ gives the
reverse inequality. Positive homogeneity proves
the formula, without cancelling arbitrary flag sums.

Take $w=q((e_s-e_i)/\sqrt2)$ and put
\[
 x=A_{L_{is}}w,\qquad y=A_{L_{is}L_{si}}w,\qquad
 z=A_{L_{is}L_{si}L_{is}}w .
\]
On the ordered pair of bits the successive operations
from right to left send $(u,v)$ to $(u,v+u)$, then
to $(v,v+u)$ and finally to $(v,u)$ modulo two.
Hence $z=q((e_i-e_s)/\sqrt2)$ by \eqref{eq:experm}
and $w+z=0$. All four flags have norm one.
Removing the common left factors by isometry and
using \eqref{eq:regdisplacement} gives
\[
 d(w,x)=d(y,z)=\sqrt2\,\alpha_+,\qquad
 d(x,y)=\sqrt2\,\alpha_- .
\]
Now $\langle w,y\rangle+\langle z,y\rangle\le0$
by \eqref{eq:flsuper}. Expanding the two outer
squared distances and using \eqref{eq:reglip} gives
\[
 2-2\alpha_+^2
    =\langle w,x\rangle+\langle z,y\rangle
    \le\langle w,x\rangle-\langle w,y\rangle
    \le d(x,y)=\sqrt2\,\alpha_- .
\]
Reversing the family interchanges the signs. Adding
the two inequalities and putting
$M=(\alpha_+^2+\alpha_-^2)/2$ gives
$4-4M\le\sqrt2(\alpha_++\alpha_-)\le2\sqrt{2M}$.
For $M<1/2$ the left side exceeds two and the right
side is below two. Thus $M\ge1/2$. Choose the
larger displacement as the positive one, once for
all ordered pairs. Then
\begin{equation}\label{eq:regxor}
        \alpha=d(A_{L_{is}}q(e_s),q(e_s))
                           \ge 1/\sqrt2 .
\end{equation}
We use this choice throughout. Write
$p_s=q(e_s)$, $p'_s=q(-e_s)$ and
$Q_T=q(\mathbf1_T)$.

\subsection{The flag of smallest norm}\label{sec:r17_shortest}
\sectionopening{In this subsection, we construct $V_T$ and use the
variational inequality \eqref{eq:regvar} to prove
\eqref{eq:reginc} and \eqref{eq:regapprox}. This also
proves existence of the limit in \eqref{eq:regrate}.}

For finite $T$, take as generators the flags
\[
        A_h Q_T,\qquad (hx)|_T=x|_T \quad\text{for all }x ,
\]
with $h$ a local permutation. Let $\mathcal H_T$ be
the closure in $d$ of all finite expressions
formed from these generators by taking midpoints.
It is closed under midpoints by \eqref{eq:flcontract}.
Every element is centered with neutral steps,
by the mean formula, completeness and closedness.
The steps remain invariant under the kernels
and the $\mathcal C_s$. This holds for generators
by Theorem~\ref{th:aligned}. It passes through
sums and intersections, hence through addition
of finite flags, and through limits by convergence
at continuity levels and left continuity.

The identity permutation supplies a generator even
for $T=\varnothing$. Set $m=\inf_{z\in\mathcal H_T}\|z\|^2$.
For any $x,y\in\mathcal H_T$, the midpoint belongs
to the hull and \eqref{eq:regmid} yields
\[
 d(x,y)^2\le 2(\|x\|^2-m)+2(\|y\|^2-m).
\]
Hence every minimizing sequence is Cauchy. By
Lemma~\ref{lem:flcomplete} and closedness it converges
in the hull. Continuity of distance to zero gives
a minimizer $V_T$, unique by the same estimate.

In fact $b_t$ belongs to the hull for all $x,y$
in it. Since $d(b_t,b_s)=|t-s|D$, the unique midpoint
of $b_s,b_t$ is $b_{(s+t)/2}$. This gives membership
at dyadic parameters by induction and then everywhere
by continuity, without associating sums of three flags.
For $x=V_T$, $y=z\in\mathcal H_T$ subtract $m$ in
\eqref{eq:regsegment} and divide by $t>0$. We obtain
$(1-t)d(V_T,z)^2\le\|z\|^2-m$. Letting $t$ decrease
to zero gives the quantitative estimate
\begin{equation}\label{eq:regsharp}
             d(V_T,z)^2\le\|z\|^2-\|V_T\|^2 .
\end{equation}
Expanding the left side gives equivalently
\begin{equation}\label{eq:regvar}
                   \langle z,V_T\rangle\ge\|V_T\|^2 .
\end{equation}
In particular a finite midpoint expression of squared
norm at most $m+\epsilon$ approximates $V_T$ within
$\sqrt\epsilon$, independently of the number of sites.

For a site permutation $\pi$, relabeling takes
$A_hQ_S$ to $A_{\pi h\pi^{-1}}Q_{\pi S}$, where
conjugation means relabeling the finitely many
coordinates of $h$. This follows from the graph
and step equivariance of Theorem~\ref{th:aligned}.
The relabeled gate fixes the coordinates in $\pi S$.
Using $\pi^{-1}$ gives equality of the two generator
families after transport. Since relabeling preserves
midpoints and distance to zero, it takes $\mathcal H_S$
onto $\mathcal H_{\pi S}$ and $V_S$ to $V_{\pi S}$.
In particular every permutation fixing $T$ pointwise
fixes every step of $V_T$. This is precisely support
on $T$, even though individual generators may involve
sites outside $T$.

Now let $g$ satisfy \eqref{eq:partcarry}. Precomposing
$g$ with any gate fixing the coordinates in $S$ preserves
this criterion, so it suffices to show that $A_gQ_S$
is a generator for $T$. Choose a finitary $\sigma$
carrying $S$ to $T$, by completing a bijection on
$S\cup T$. Then $A_{b_\sigma}Q_S=Q_T$ by
\eqref{eq:experm}, with $b_\sigma x=x\circ\sigma^{-1}$.
For $u\in\mathbb B(T)$ put
\[
 F(u)=(g b_\sigma^{-1}x)|_T\quad\text{for any }x
                                      \text{ with }x|_T=u.
\]
The forward implication of \eqref{eq:partcarry}
makes $F$ well defined and the reverse one makes
it injective. It is therefore a permutation of the
finite set $\mathbb B(T)$. Extend it by the identity
off $T$ to a gate $k$. Then $h=g b_\sigma^{-1}k^{-1}$
fixes the coordinates in $T$, and
\[
 A_gQ_S=A_h A_k A_{b_\sigma}Q_S=A_hQ_T
\]
since $\mathbf1_T$ is constant on $T$ and
\eqref{eq:exgate} applies to $k$. Applying the same
argument to $g^{-1}$ proves equality of the transported
generator sets. Thus $A_g V_S=V_T$ by uniqueness.
In particular this holds for $S=T$ even when $g$
acts on additional sites.

Put $v_{|T|}=\|V_T\|^2$. This is well defined
by symmetry and at most $\|Q_T\|^2=|T|$.
Two centered flags of disjoint supports have zero
pairing. Indeed \eqref{eq:condrank} factors the ranks
of intersections of their steps, since the array
has one entry. This remains true after
truncation and rounding, since all new steps are
old steps, zero or full. Taking rectangle differences
gives the product of the two jump masses. The pairing
of the finite flags is therefore the product of
their means. Letting the mesh tend to zero and the
truncation bounds to infinity proves the assertion
by \eqref{eq:reglip} and convergence of the means.
For $S\subseteq T$ any generator $A_hQ_T$ satisfies
\[
 \langle A_hQ_T,V_S\rangle
 =\langle Q_T,V_S\rangle
 \ge\langle Q_S,V_S\rangle+\langle Q_{T\setminus S},V_S\rangle
 \ge v_{|S|}.
\]
Indeed $h$ fixes the $S$ coordinates, so the partition
argument fixes $V_S$. Use \eqref{eq:exadd} and
\eqref{eq:flsuper}, then \eqref{eq:regvar} at $Q_S$
and disjointness for the other term. The lower bound
passes to midpoints by \eqref{eq:flsuper} and to limits
by \eqref{eq:reglip}. In particular
$\langle V_T,V_S\rangle\ge v_{|S|}$, proving
\eqref{eq:reginc} by expansion.

More generally, let $S_1,\ldots,S_l$ be pairwise
disjoint subsets of $T$, $l\ge1$, and form $Z$ by
adding the $V_{S_j}$ with any fixed parenthesization.
Then
\begin{equation}\label{eq:regblocks}
 d(Z,V_T)^2\le v_{|T|}-\sum_{j=1}^l v_{|S_j|}.
\end{equation}
At each addition the two summands are centered and
supported on disjoint unions of sites, since
relabeling commutes with addition and means add.
Their pairing vanishes, so \eqref{eq:flnorm} gives
$\|Z\|^2=\sum_j v_{|S_j|}$ by induction.
On the other hand \eqref{eq:flsuper} gives
$\langle Z,V_T\rangle\ge\sum_j\langle V_{S_j},V_T\rangle
\ge\sum_j v_{|S_j|}$. Expanding proves the claim.
Two blocks covering $T$ give \eqref{eq:regapprox}
and superadditivity of $v_n$.

Thus $v_n/n$ tends to its supremum $\kappa\le1$.
Indeed writing $n=jm+r$ with $0\le r<m$ gives
$v_n\ge jv_m$ for every fixed $m\ge1$, hence
$\liminf_n v_n/n\ge v_m/m$. In particular, for
partitions of nonempty $T$ into blocks of size at
least $m\ge1$, \eqref{eq:regblocks} gives
\[
 \frac{d(Z,V_T)^2}{|T|}\le
 \sup_{a\ge m}\left(\kappa-\frac{v_a}{a}\right)
 \longrightarrow0\qquad(m\to\infty)
\]
uniformly in the number of blocks and their grouping.

\subsection{A lower bound by iterated midpoints}\label{sec:r17_rate}
\sectionopening{In this subsection, we finish the proof of
Theorem~\ref{th:regflags}. We use the decreases in
\eqref{eq:regtree} twice, first for the norm of the
test flag and then for its distance to flags supported
off the block. Together these give the lower bound
$1/14$ in \eqref{eq:regrate}.}

Fix $s$, and for $i\ne s$ put
$z_i=A_{L_{is}}p_s$. Each $z_i$ is centered,
supported on $\{i,s\}$ and has norm one.
For $i,j,s$ distinct we claim $d(z_i,z_j)=\alpha$.
In fact
\[
      L_{js} L_{ji} L_{is}=L_{is}L_{ji}
\]
by addition modulo two. The permutation $L_{ji}$ fixes $p_s$.
Thus the isometry for $L_{js}L_{ji}$ takes
$p_s,z_i$ to $z_j,z_i$.

For an ordered sequence of $n=2^k$ distinct sites
with underlying set $T$ omitting $s$, write
$Z(T,s)$ for the flag obtained from the $z_i$
by taking midpoints of adjacent pairs and repeating
this process $k$ times. It is centered and
supported on $T\cup\{s\}$. For disjoint sequences
of the same length with common site $s$,
the two resulting flags have a common distance
$D_k$ by relabeling. The norm $N_k$ of a single
one also depends only on $k$. We have
\begin{equation}\label{eq:regtree}
 D_0=\alpha,\quad 2D_{k+1}^2\le D_k^2,\qquad
 N_0=1,\quad N_{k+1}^2=N_k^2-D_k^2/4 .
\end{equation}
The norm formula follows from \eqref{eq:regmid}.
For the distance take four disjoint sequences of
length $2^k$, giving flags $a,b,c,d'$ all at
mutual distance $D_k$. By \eqref{eq:flagmidbound}
the squared distances from $B(a,b)$ to $c,d'$
are at most $3D_k^2/4$. Using the same inequality
with the latter pair gives squared distance at
most $D_k^2/2$ between the two midpoints.

Each $z_i$ with $i\in T$ has pairing one with $Q_{T\cup\{s\}}$,
since $L_{is}$ fixes that flag. Thus $Z(T,s)$ has
pairing at least one with it. As
$Q_T=Q_{T\cup\{s\}}+p'_s$, we obtain
\begin{equation}\label{eq:regleaf}
         \langle Z(T,s),Q_T\rangle\ge1-N_k
\end{equation}
by \eqref{eq:flsuper} and \eqref{eq:reglip}.

Write $P_k=\langle Z(T,s),V_T\rangle$.
Changing the ordering of the sites or the choice
of $s\notin T$ does not change $P_k$, since
relabeling $T$ onto itself preserves $V_T$.
We claim
\begin{equation}\label{eq:regtreepair}
  1-N_k\le P_k,\qquad
  P_k^2\le v_n\left(D_k^2-\frac14
                              \sum_{j=k}^\infty D_j^2\right).
\end{equation}
For the first inequality take any finite midpoint
expression $H$ in the generators of $\mathcal H_T$.
Choose $s'$ outside $T$ and the union of the finite
sets on which its gates act. Each such $h$ commutes
with $L_{is'}$ for $i\in T$. Indeed $h$ acts on the
other coordinates independently of the $s'$ coordinate, and $h$
changes neither the coordinate $i$ nor the
coordinate $s'$. Also $A_h$ fixes $p_{s'}$ by \eqref{eq:exgate}.
Thus it fixes $Z(T,s')$. By \eqref{eq:regleaf} each
generator in $H$ pairs with $Z(T,s')$ to at least
$1-N_k$, so the same holds for $H$ by
\eqref{eq:flsuper}. Consequently
\[
 P_k\ge 1-N_k-N_k d(H,V_T)
\]
by \eqref{eq:reglip}. The right side is independent
of the auxiliary site. We may therefore approximate
$V_T$ even if the choice of $s'$ changes at every step.

For the upper bound fix $Z=Z(T,s)$. For each $m\ge k$
choose an ordered set $U$ of $2^m$ sites outside
$T\cup\{s\}$. We have
\begin{equation}\label{eq:regoutside}
 d(Z,Z(U,s))^2\le D_k^2-\frac14\sum_{j=k}^{m-1}D_j^2 .
\end{equation}
For $m=k$ this is equality. At the next height split
the new list into two consecutive halves. Both child
flags satisfy the preceding estimate, and their
mutual distance is $D_m$. Applying \eqref{eq:flagmidbound}
with reference point $Z$ subtracts $D_m^2/4$ from
the average of the two bounds, proving the induction.
The common site $s$ is outside $T$, so $Z(U,s)$ is
centered and supported off $T$. Its pairing with
$V_T$ is zero. Thus $|P_k|\le\sqrt{v_n}\,d(Z,Z(U,s))$
by \eqref{eq:reglip}. Squaring and letting $m$ increase
proves \eqref{eq:regtreepair}. Only the numerical
bounds need to converge.

By \eqref{eq:regtree}, $\delta_j=2^jD_j^2$ decreases
to some $\delta_*\ge0$. In particular
\[
 2\delta_*\le
  2^k\sum_{j=k}^\infty D_j^2
    =\sum_{r\ge0}2^{-r}\delta_{k+r}\le2\delta_k .
\]
Hence the parenthesis in \eqref{eq:regtreepair},
multiplied by $n=2^k$, tends to $\delta_*/2$.
On the other hand
\[
 \lim_k N_k^2=1-\tfrac14\sum_{j\ge0}D_j^2
       \le 1-\tfrac14(\alpha^2+\delta_*),
\]
using $D_0=\alpha$ and $\sum_{j\ge1}2^{-j}=1$.
Since $v_n/n\to\kappa$, we conclude
\[
 1\le\sqrt{1-(\alpha^2+\delta_*)/4}
             +\sqrt{\delta_*\kappa/2}
    \le\sqrt{(1-\alpha^2/4)(1+2\kappa)} .
\]
The last step is Cauchy--Schwarz for the vectors
with components $\sqrt{1-(\alpha^2+\delta_*)/4}$,
$\sqrt{\delta_*}/2$ and $1,\sqrt{2\kappa}$, respectively. By
\eqref{eq:regxor}, $1-\alpha^2/4\le7/8$, so
$1+2\kappa\ge8/7$. This proves \eqref{eq:regrate}
and completes the proof of Theorem~\ref{th:regflags}.

\section{The Gaussian limit for binary coordinate blocks}
\label{sec:reggauss}
\sectionopening{In this section, we prove Theorem~\ref{th:reggauss}
for the flags of Theorem~\ref{th:regflags}. We compare
each flag with a sum on disjoint blocks, then replace the
independent summands by normal variables of the same variance.
Section~\ref{sec:digitflags} uses this limit for a general
finite set of coordinate values.}

Let $G$ have the standard normal law, of density
$(2\pi)^{-1/2}\exp(-u^2/2)$ on $\R$. Its integral
is one by squaring the Gaussian integral and
using polar coordinates. Symmetry and integration
by parts give mean zero, second moment one and
fourth moment three. Independent centered normal
variables add to a centered normal variable with
the sum of the variances. Indeed independent
standard normal coordinates have rotationally
invariant joint density, so the law of a linear
form depends only on the length of its coefficient
vector. We include the zero variable when the
variance is zero.

\begin{thm}\label{th:reggauss}
Let $V_T$ be as in Theorem~\ref{th:regflags}.
For $n=|T|\ge1$ let $X_T$ have the law of
$(\kappa n)^{-1/2}V_T$. Then
\begin{equation}\label{eq:regfour}
           \mathbb E X_T^4\le C_*/\kappa^2 .
\end{equation}
For each fixed system and every continuous
$f:\R\to\R$ satisfying $|f(u)|\le C(1+u^4)$ for
some $C$, we have
\[
          \lim_{n\to\infty}\mathbb E f(X_T)
                                    =\mathbb E f(G).
\]
In particular $\mathbb E X_T^4\to3$, and the
upper tail at every real threshold converges to
the corresponding Gaussian upper tail.
\end{thm}

\begin{proof}
For $R\ge0$ let $\phi_R(u)=(|u|-R)_+^4$. This is
convex, being the composition of the absolute value
with a nondecreasing convex function. For finite
flags the joint jumps of $x,y$ have average with
the law of $B(x,y)$. Thus
\[
 \mathbb E\phi_R(U_{B(x,y)})
 \le\tfrac12\big(\mathbb E\phi_R(U_x)+\mathbb E\phi_R(U_y)\big).
\]
The functional $x\mapsto\mathbb E\phi_R(U_x)$ is
lower semicontinuous in $d$. Indeed truncate $\phi_R$
from above by a constant, use convergence in law
and then increase the constant. Approximate both
arguments by truncation and rounding as in
\eqref{eq:flfouradd}. On the right first refine
the grid on a bounded interval, then use monotone
convergence as the truncation bound increases.
This proves the inequality for general flags.

Let $H_n$ have the law of $Q_T/\sqrt n$, where division
denotes positive scaling. Every generator of
$\mathcal H_T$ has the law of $Q_T$, and scaling
commutes with midpoints. Induction and lower
semicontinuity on the closure give
\begin{equation}\label{eq:reghulltail}
 \mathbb E\phi_R(X_T)\le\mathbb E\phi_R(H_n/\sqrt\kappa).
\end{equation}
At $R=0$ this gives \eqref{eq:regfour} by
Theorem~\ref{th:aligned}. Another consequence of the
joint distribution formula is
\begin{equation}\label{eq:regtest}
  |\mathbb E f(U_x)-\mathbb E f(U_y)|
                 \le\operatorname{Lip}(f)\,d(x,y)
\end{equation}
for Lipschitz $f$. For finite flags use the
joint jumps and Cauchy--Schwarz. Truncation
and rounding converge in mean square for each
variable separately, giving the assertion.

For any integer $1\le b\le n$ put $m=\lfloor n/b\rfloor$.
Take $m$ disjoint subsets $S_i$ of $T$, each of size
$b$, and form $Z$ by successive addition of their
$V_{S_i}$. By \eqref{eq:regblocks},
\[
 \|Z\|^2=mv_b,\qquad d(V_T,Z)^2\le v_n-mv_b .
\]
The law is that of a sum of independent variables.
Indeed each partial sum is supported on the union
of its blocks, so the convolution proof in
\S\ref{sec:r16_recover} applies at every addition.

Take independent variables $Y_i$ with the laws
of $(\kappa n)^{-1/2} V_{S_i}$, and
independent centered normal variables $G_i$ of
variance $v_b/(\kappa n)$, independent also of
the $Y_i$. Replace the $Y_i$ one at a time
by $G_i$. For a compactly supported $C^3$ test,
condition on the other terms and expand to degree
two about their sum. The constant, linear and
quadratic contributions agree by the first two
moments. The total error in expectation is
therefore at most
\[
  \frac{\|f^{(3)}\|_\infty}{6}
                 \sum_{i=1}^m
                  \big(\mathbb E |Y_i|^3+\mathbb E |G_i|^3\big)
 \le A_f\sqrt{b/n},
\]
where $A_f=\|f^{(3)}\|_\infty(C_*^{3/4}+3^{3/4})/
(6\kappa^{3/2})$. Indeed the fourth moments are
at most $C_* b^2/(\kappa n)^2$ and $3b^2/(\kappa n)^2$
respectively, so apply H\"older and $mb\le n$.
The normal sum has law $\sigma G$ with
$\sigma=\sqrt{mv_b/(\kappa n)}\le1$ since
$\kappa=\sup_j v_j/j$. Using \eqref{eq:regtest}
and $\mathbb E|G|\le1$ gives
\begin{equation}\label{eq:regtesterror}
 |\mathbb E f(X_T)-\mathbb E f(G)|
 \le \|f'\|_\infty
 \left(\sqrt{\frac{v_n-mv_b}{\kappa n}}+1-\sigma\right)
 + A_f\sqrt{b/n}.
\end{equation}
For $b=\lfloor\sqrt n\rfloor$ we have $mb/n\to1$
and $v_b/b,v_n/n\to\kappa$. Thus the bound tends
to zero. Continuous compactly supported functions
are uniform limits of these tests by convolution
with the probability density proportional to
$(1-t^2)_+^4$ rescaled to a shrinking interval.

To include fourth powers we need control of the
tails beyond the bounded moment in \eqref{eq:regfour}.
By Theorem~\ref{th:aligned}, $H_n$ has the law of
$n^{-1/2}$ times a sum of $n$ independent copies of
the centered unit variance axis weight $U$. Thus
\[
 \mathbb E H_n^4
 =n^{-2}\big(n\mathbb E U^4+6\binom n2\big)
 =3+(\mathbb E U^4-3)/n .
\]
Only a single index repeated four times or two
pairs contribute. The same Taylor replacement
with summands $U/\sqrt n$ and normals of variance
$1/n$ gives error at most
$\|f^{(3)}\|_\infty(C_*^{3/4}+3^{3/4})/(6\sqrt n)$.
Thus $H_n$ also converges against continuous
compactly supported tests. Apply this to
$u\mapsto R^4-\min(u^4,R^4)$ and use the fourth
moment formula to get
\[
 \lim_n\mathbb E(H_n^4-R^4)_+
      =\mathbb E(G^4-R^4)_+\longrightarrow0
                  \qquad(R\to\infty).
\]
For $|u|>2R$ we have $u^4\le16\phi_R(u)$, and
$\phi_R(u)\le(u^4-R^4)_+$ everywhere. Hence
\eqref{eq:reghulltail} yields
\[
 \limsup_{n\to\infty}
 \mathbb E\big[X_T^4\mathbf1_{|X_T|>2R}\big]
 \le 16\kappa^{-2}\mathbb E(G^4-\kappa^2R^4)_+
 \longrightarrow0 .
\]
For $R\ge1$ insert a continuous cutoff between
zero and one, equal to one on $[-2R,2R]$ and
zero outside $[-4R,4R]$. The discarded expectation
is bounded by $2C$ times the corresponding fourth
moment tail for both $X_T$ and $G$. Taking $n$
to infinity and then $R$ to infinity proves the
claimed convergence.
Finally bound an upper-tail indicator between
continuous functions with a transition interval
shrinking to the threshold. The normal law has
no atom there.
\end{proof}

\section{Changes on small sets and the entropy bound}
\label{sec:rarereg}

\sectionopening{In this section, we give the finite probability
argument of \emph{constantterm} with an asymptotic error.
Lemma~\ref{lem:rarereg} allows us to pass from binary
coordinates to coordinates in an arbitrary finite set in
Section~\ref{sec:digitflags}. With exact additivity on
disjoint supports, Theorem~\ref{th:raentropy} bounds
distances in terms of conditional entropies.}

\subsection{Uniform factors}\label{sec:r17_uniform}
\sectionopening{In this subsection, we attach flags to equiprobable
partitions. We prove the equivariance and distance bounds
\eqref{eq:rapull} needed for Lemma~\ref{lem:rarereg}.}

Let $D$ be a finite set of cardinality $\ell\ge2$.
On $D^{\mathcal I}$, with $\mathcal I$ infinite, take the
coordinates to be independent and uniform. Every probability
below involves finitely many coordinates and is a ratio of
finite counts. A local permutation acts by a permutation of
$D^J$ for a finite $J\subset\mathcal I$ and fixes the other
coordinates. For $a\ge0$ integral, a \emph{uniform factor
of length $a$} is a function $r$ of finitely many coordinates
taking $\ell^a$ equiprobable values. Only its partition into
fibres matters. In particular a factor of length zero is constant.

Suppose the local permutations act on a space of flags
by isometries $A_g$, and we have a flag $B_T$ for each finite
$T\subset\mathcal I$. Assume
\begin{gather}
 A_g B_S=B_T\quad\text{whenever \eqref{eq:partcarry} holds},
                                           \label{eq:raacts}\\
 d(B_S,B_T)\le\sqrt{|T|-|S|}+E(|T|)
                    \quad(S\subseteq T),\qquad
                       E(n)=o(\sqrt n).    \label{eq:ranear}
\end{gather}
We take $E$ finite and nonnegative also at zero.
We assume the flag space is closed under midpoints
with \eqref{eq:flagmidbound}. For example in
the binary case take $B_T=V_T/\sqrt\kappa$,
meaning positive scaling. By \eqref{eq:reginc}
we can take
\[
              E(n)=\sqrt{2\max_{0\le j\le n}
                                     |v_j/\kappa-j|}.
\]

This has the required order by
\eqref{eq:regrate}, separating off finitely
many small $j$. In general the maximum of $E(j)$
for $j\le cN$ is $o(\sqrt N)$ for every fixed
$c>0$ by the same reasoning.

To a uniform factor $r$ of length $a$ associate a flag $B(r)$.
Choose a local permutation $g$ and $T$ of size $a$ such that
\[
                 r(x)=r(y)\quad\Longleftrightarrow\quad
                             (gx)|_T=(gy)|_T.
\]
Indeed on a finite set of $w$ coordinates determining
$r$, all the fibres have size $\ell^{w-a}$.
Match the fibres to the coordinate fibres for
$a$ of those coordinates by arbitrary bijections.
Define $B(r)=A_g^{-1}B_T$. For another choice
$h,U$ the permutation $hg^{-1}$ carries the
partition on $T$ to that on $U$, giving the
same flag by \eqref{eq:raacts}. In particular
\begin{equation}\label{eq:rapull}
   B(r\circ h)=A_h^{-1}B(r),\qquad
   d(B(r),B(r'))\le\sqrt{b-a}+E(b)
          \quad\text{if $r$ is a function of $r'$},
\end{equation}
where $r'$ has length $b$. Indeed each fibre
of $r$ consists of $\ell^{b-a}$ whole fibres
of $r'$, so the two can be realized by nested
coordinate sets using the same local permutation.
Explicitly on a common determining set of $w$ sites,
index each coarse value by $a$ symbols, and within
each coarse fibre index its fine values by another
$b-a$ symbols. The remaining $w-b$ symbols enumerate
points of each fine fibre. The combined indices give
the required permutation, including when an index is
empty. For the pullback identity the realizing
permutation for $r\circ h$ is $gh$, so the inverse
acts in the indicated order.

We will also use finite uniform sample sets of
size a power of $\ell$. Realize such a set by
a bijection with the tuples of the corresponding
length. Distances for a family of uniform factors are
unchanged under simultaneous pullback by a
uniform map of sample sets, meaning a map with
equal nonzero fibre sizes.

Indeed the two realizations of the smaller sample
set are uniform factors on a common finite coordinate set,
and a single permutation of the tuples on that set
matches them value by value. Use \eqref{eq:rapull}
for each composite. This permits changing the
sample set, adjoining independent coordinates or
using a different realization of the sample
without changing any distances.

\subsection{Replacing one factor on one event}\label{sec:r17_replace}
\sectionopening{In this subsection, we deduce \eqref{eq:raswitch}
from the midpoint inequality via \eqref{eq:rashort}.
This bounds the change in the flag when we replace a
factor by an independent copy at one value of an auxiliary
variable.}

Suppose $z(p)$ are flags indexed by an abelian group,
and translations are implemented by isometries
$\tau_p$ with $\tau_p z(q+p)=z(q)$ for every $q$.
Let $g_1,\ldots,g_L$ be group elements. Suppose
for every subset $P$ one has
\[
          d\left(y_0,z\left(\sum_{i\in P}g_i\right)\right)
                                   \le\rho
\]
with the same center $y_0$. For $m\ge1$ with
$m^2\le L$, some $i$ satisfies
\begin{equation}\label{eq:rashort}
                 d(z(0),z(mg_i))\le \tfrac72\rho .
\end{equation}
Indeed take $y_i=B(y_{i-1},\tau_{g_i}y_{i-1})$,
where $B$ with two arguments denotes midpoint,
and write $h_i=d(y_{i-1},\tau_{g_i}y_{i-1})$.
Set $R_i=\rho^2-\tfrac14\sum_{j\le i}h_j^2$
with $R_0=\rho^2$. After $i$ steps the squared
distance from $y_i$ to every $z(q)$ for a subset sum
of the remaining indices is at most $R_i$. Indeed
both $q$ and $q+g_i$ are sums available at the
previous step, and
\[
 d(\tau_{g_i}y_{i-1},z(q))=d(y_{i-1},z(q+g_i)).
\]
Apply \eqref{eq:flagmidbound}. The empty subset
gives $0\le d(y_i,z(0))^2\le R_i$.

We retain this decreasing radius when estimating
the displacement. Write $\tau=\tau_{g_i}$. The
point $\tau y_{i-1}$ is at distance $h_i/2$ from
both $y_i$ and $\tau y_i$, so $d(y_i,\tau y_i)\le h_i$.
Since $\tau^m z(mg_i)=z(0)$, the triangle inequality
through $y_i$ and its translates gives
\[
 d(z(0),z(mg_i))\le 2d(z(0),y_i)+d(y_i,\tau^m y_i)
                    \le 2\sqrt{R_i}+m h_i .
\]
This proves \eqref{eq:rashort} if $\rho=0$.
Otherwise set $x_i=R_i/\rho^2$ and $c=7/4$.
If all the displacements exceeded $2c\rho$, then
\[
 x_{i-1}-x_i=\frac{h_i^2}{4\rho^2}
           >\frac{(c-\sqrt{x_i})^2}{m^2}.
\]
The integrand below is increasing, so summing its
lower bounds on $[x_i,x_{i-1}]$ yields
\[
 1\le\frac{L}{m^2}
 <\int_0^1\frac{dx}{(c-\sqrt x)^2}
 =2\left(\frac43-\log\frac73\right)<1 .
\]
For the equality substitute $u=\sqrt x$. For the
last inequality use the natural logarithm and
$\log(7/3)=2\int_0^{2/5}(1-t^2)^{-1}\,dt
>2\int_0^{2/5}(1+t^2)\,dt>5/6$. This contradiction
proves \eqref{eq:rashort}.

Let $s$ be uniform on a set $S$ of size
$L=\ell^j$, with a chosen $o\in S$. Take
independent uniform tuples $u,v\in D^n$,
independent also of $s$. Let $\widetilde u$
be $u$ except that at $s=o$ it is $v$.
For any $m\ge1$ with $m^2\le L$, put
$b=\lfloor n/m\rfloor+1$. Then
\begin{equation}\label{eq:raswitch}
          d(B(u),B(\widetilde u))
                       \le \tfrac72\big(\sqrt{j+b}+E(j+n+b)\big) .
\end{equation}
Take a uniform tuple $x$ indexed by $\mathbb Z/K\mathbb Z$,
where $K=n+mb$, independent of $s$.
For $p\in(\mathbb Z/K\mathbb Z)^S$ use the
uniform factor and flag
\[
   r_p(s,x)=(x_{p(s)+i})_{0\le i<n},\qquad z(p)=B(r_p).
\]
For each fixed $s$ the interval uses $n$ distinct
coordinates since $n<K$, so its law is uniform.
Identify $S$ with $D^j$. The local permutation
$h_p(s,x)=(s,(x_{i+p(s)})_i)$ has inverse $h_{-p}$
and satisfies $r_q\circ h_p=r_{q+p}$. Thus
$\tau_p=A_{h_p}$ satisfies $\tau_p z(q+p)=z(q)$
by \eqref{eq:rapull}. Take $g_i$
to have entry $b$ at $i\in S$ and zero elsewhere.
For any subset sum $p$, the starting index $p(s)$
is either $0$ or $b$. Thus $r_p$ is a function of the
common factor $(s,x_0,\ldots,x_{n+b-1})$.
Its flag gives the center with the bound
inside parentheses in \eqref{eq:raswitch}
by \eqref{eq:rapull}.

Apply \eqref{eq:rashort}. The blocks starting at $0$
and $mb$ are disjoint since $mb>n$, hence are
independent uniform tuples. More precisely, for a
permutation $\pi$ of $S$ sending the selected index
to $o$, the map
\[
 (s,x)\longmapsto
 \big(\pi(s),(x_i)_{0\le i<n},(x_{mb+i})_{0\le i<n}\big)
\]
has constant fibre size $\ell^{K-2n}$. The two
factors $u,\widetilde u$ pull back to $r_0$ and
$r_{mg_i}$ for that index $i$. This proves
\eqref{eq:raswitch}, including $n=0$.

\subsection{Stability under small changes}\label{sec:r17_small}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:rarereg}
by grouping values and applying \eqref{eq:raswitch}.
The bound allows the two lengths to differ.}

\begin{lem}\label{lem:rarereg}
Consider a sequence of pairs of uniform factors $r,r'$
of lengths $a,b$ respectively, with $a,b=O(N)$
as $N\to\infty$. Suppose there are functions
$\phi$ of the second factor such that
\[
                  \Pr(r\ne\phi(r'))\to0 .
\]
Then eventually $a\le b$ and
\begin{equation}\label{eq:rastable}
               d(B(r),B(r'))\le\sqrt{b-a}+o(\sqrt N).
\end{equation}
This applies if, outside an event of probability
tending to zero, equality of the second values
implies equality of the first.
\end{lem}
\begin{proof}
We first treat equal lengths $n$ and a common
value set. Write $F=\{r\ne r'\}$ and $\eta=\Pr(F)$.
Take $L=\ell^j$, $m\ge1$ integral with $m^2\le L$,
and $D_0=\ell L$. Suppose $\eta\le1/(2L)$ and
$n\ge j+1$. We group the $\ell^n$ values into
$M=\ell^n/D_0$ classes of size $D_0$. Order them
by decreasing conditional probabilities
\[
 p_1\ge\cdots\ge p_{\ell^n},\qquad
 p_i=\Pr(F\mid r=u_i).
\]
Put $u_i$ into the class of $i$ modulo $M$.

Denote the resulting class map by $\psi$ and
write $w=\psi(r), w'=\psi(r')$, both of length
$k=n-j-1$. The largest conditional error given
$w$ is the average for the first class, and
\[
 \max_v\Pr(F\mid w=v)
 =\frac1{D_0}\sum_{h=0}^{D_0-1}p_{1+hM}
 \le\frac1{D_0}+\eta\le\frac1L .
\]
Indeed the first term in the sum is at most one,
and for $h\ge1$ the corresponding term is bounded
by the average of the preceding $M$ terms. Those
preceding blocks are disjoint. This allows error
of order $1/L$ before grouping.
Each fibre $\{w=v\}$ has size divisible by $L$, since the sample
size is a power of $\ell$ at least $\ell^n$ and $n-k=j+1$.
Since $\Pr(F\mid w=v)\le1/L$, we may partition each fibre
into $L$ equal parts so that the
first contains all its points of $F$. This gives
a uniform variable $s$ with $L$ choices, independent of $w$,
such that $F$ implies $s=o$. It is also independent
of $w'$. Indeed the two joint distributions with
$s$ agree for $s\ne o$, and their marginals in
the other coordinate are both uniform. They must
therefore agree for $s=o$ as well. Explicitly,
for each class $v$,
\[
 \Pr(w'=v,s=o)=\frac1M-\sum_{t\ne o}\Pr(w=v,s=t)
              =\frac1{ML}.
\]
We only require independence of $s$ from each
factor separately.

Identify the groups with tuples of length $k$.
Adjoin an independent uniform tuple of that length.
Replace both $w,w'$ by this tuple when $s=o$.
The resulting tuples coincide everywhere, so by
\eqref{eq:raswitch} and \eqref{eq:rapull},
\[
\begin{split}
 d(B(r),B(r'))\le{}&
       2\big(\sqrt{j+1}+E(n)\big)\\
       &+7\big(\sqrt{j+\lfloor k/m\rfloor+1}
             +E(j+k+\lfloor k/m\rfloor+1)\big).
\end{split}
\]
If $n<j+1$, comparison to the constant factor
gives $2(\sqrt n+E(n))$ instead. Put
$E^*(d)=\max_{0\le h\le d}E(h)$ over integer $h$.
For either case, whenever $\eta\le1/(2L)$ we have
\begin{equation}\label{eq:ragroup}
 d(B(r),B(r'))\le
 9\sqrt{j+1}+7\sqrt{n/m}+9E^*(2n).
\end{equation}
Indeed $j+k+\lfloor k/m\rfloor+1\le2n$ in the first case.

Now let $\delta=\Pr(r\ne\phi(r'))\le1/4$ for the
original lengths $a,b$. If $a>b$, the image of
$\phi$ covers at most $\ell^{b-a}\le1/2$ of the
uniform first law, which contradicts the agreement.
Thus $a\le b$. We take $\phi$ to have values in the
first alphabet, reassigning any outside values to
an arbitrary letter if needed. Balance $\phi$ by
moving points from overfull fibres to deficient
ones until each has $\ell^{b-a}$ points. If $J$
is the set of initially overfull letters, the
resulting map $\psi$ satisfies
\[
 \Pr(\psi(r')\ne\phi(r'))=
 \Pr(\phi(r')\in J)-\Pr(r\in J)\le\delta .
\]
Indeed only excess points move and $r'$ is uniform.
Thus $\psi(r')$ is uniform of length $a$ and differs
from $r$ with probability at most $2\delta$.

For $a\ge1$ choose $L=\ell^j$ to be the largest
power not exceeding $H=\min(a^2,1/(4\delta))$,
omitting the second entry when $\delta=0$. Then
$L>H/\ell$, $j\le2\log_\ell a$, and
$m=\lfloor\sqrt L\rfloor\ge\sqrt L/2$.
Apply \eqref{eq:ragroup} to $r,\psi(r')$ and
\eqref{eq:rapull} to $\psi(r'),r'$. Since
\[
 \sqrt{a/m}\le\sqrt2\,\ell^{1/4}\sqrt a\,H^{-1/4}
 \le\sqrt2\,\ell^{1/4}(1+\sqrt a\,(4\delta)^{1/4}),
\]
we get the finite estimate
\begin{equation}\label{eq:ramodulus}
 d(B(r),B(r'))\le\sqrt{b-a}+10E^*(2b)
   +O_\ell\big(\sqrt{\log(2+a)}+\sqrt a\,\delta^{1/4}\big).
\end{equation}
For $a=0$ use \eqref{eq:rapull} directly. With
$a,b=O(N)$ and $\delta\to0$, all terms after
$\sqrt{b-a}$ are $o(\sqrt N)$ by
\S\ref{sec:r17_uniform}. This proves \eqref{eq:rastable}.
For the last assertion define $\phi$ by
the given implication wherever possible on the
complement of the exceptional event and extend
arbitrarily.
\end{proof}

\subsection{Distances on independent copies}\label{sec:r17_independent}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:rapairs},
which reduces the distance for independent copies to
the distance for a single pair in Theorem~\ref{th:raentropy}.}

The flags within a given pair need not have
the same steps.

\begin{lem}\label{lem:rapairs}
In a system of \S\ref{sec:matrixlimit} let
$x_1,y_1$ and $x_2,y_2$ be two pairs of flags of
finite second moment on $W$, with disjoint countable
supports for the two pairs. Put
$\Delta_i=\overline m_{x_i}-\overline m_{y_i}$. Then
\begin{equation}\label{eq:rapairgeneral}
 d(x_1+x_2,y_1+y_2)^2
 =d(x_1,y_1)^2+d(x_2,y_2)^2+2\Delta_1\Delta_2 .
\end{equation}
In particular the squared distances add for centered
flags. We use only modularity and the product ranks
\eqref{eq:condrank} for disjoint supports.
\end{lem}

\begin{proof}
First take finite flags. For the first pair write
$X_i,Y_j$ for the steps in increasing order of
weights $a_i,b_j$, and put
\[
 P_{ij}=X_i\cap Y_j,\qquad
 P_{ij}^+=P_{i+1,j}+P_{i,j+1},\qquad
 p_{ij}=r(P_{ij})-r(P_{ij}^+).
\]
As usual the next step after the last is zero.
By modularity $p_{ij}$ is the joint jump mass,
as in \S\ref{sec:r16_sum}. Write $X'_k,Y'_l$
with weights $c_k,d_l$ for the second pair,
and define $Q_{kl},Q_{kl}^+,q_{kl}$ in the same
way. The two arrays of subspaces retain their
respective supports because relabeling preserves
sums and intersections.

For any upper set $A$ in the coordinatewise order
on the four indices we claim
\begin{equation}\label{eq:rauppergrid}
 r\left(\sum_{(i,j,k,l)\in A}P_{ij}\cap Q_{kl}\right)
 =\sum_{(i,j,k,l)\in A}p_{ij}q_{kl}.
\end{equation}
Add the terms of the full grid with larger indices
first, putting all of $A$ first. This is possible
by repeatedly removing a maximal element of $A$
and then doing the same for the rest. When adding
$P\cap Q$ at a given index, suppress its subscripts.
The preceding sum already contains
\[
                (P^+\cap Q)+(P\cap Q^+).
\]
Indeed intersection with $Q$ distributes over
the sum defining $P^+$ in this case. For any
two subspaces $U,V$ on the first support,
\[
 r((U\cap Q)+(V\cap Q))
 =(r(U)+r(V)-r(U\cap V))r(Q)
 =r((U+V)\cap Q)
\]
by \eqref{eq:condrank} in arity one. Inclusion
and equality of ranks give equality of spaces.
Apply this also with the roles reversed. Hence
the increase of rank is at most
\[
 r(P)r(Q)-r(P^+)r(Q)-r(P)r(Q^+)+r(P^+)r(Q^+)
 =p_{ij}q_{kl},
\]
since the two displayed predecessor spaces intersect
in $P^+\cap Q^+$. The actual increases sum to one,
as the grid contains $W$, and the upper bounds sum
to one by the two probability laws. Every bound is
therefore attained, proving \eqref{eq:rauppergrid}.

For thresholds $s,t$ take the upper sets
$A=\{a_i+c_k\ge s\}$ and $B=\{b_j+d_l\ge t\}$.
Their subspace sums are the steps of $x_1+x_2$
and $y_1+y_2$ respectively by \eqref{eq:flsum},
since the unused indices can be set to their first
values, where the steps are full. The sum of these
two spaces corresponds to $A\cup B$. Thus modularity
and \eqref{eq:rauppergrid} give the product measure
of $A\cap B$ for the rank of their intersection.
This identifies the joint jumps of the two sums
as the componentwise sum of two independent pairs
with masses $p_{ij},q_{kl}$. The squared distance
is the expectation of
$((a_i-b_j)+(c_k-d_l))^2$. Expanding gives
\eqref{eq:rapairgeneral}.

Finally truncate and round each flag as in
\S\ref{sec:r16_moments}. These operations preserve
the given supports, and the approximants converge
in $d$ with convergent means. The two sums converge
by \eqref{eq:flcontract}, proving the formula
without any simultaneous choice of complements.
\end{proof}

\subsection{An entropy bound for additive families}\label{sec:r17_entropy}
\sectionopening{In this subsection, we prove Theorem~\ref{th:raentropy}.
We apply Lemma~\ref{lem:rarereg} to many independent
copies and use Lemma~\ref{lem:rapairs} to recover
an inequality without an error term.}

Assume in addition that the action and flags
above are realized in a system of
\S\ref{sec:matrixlimit}. Suppose the local permutations act
by neutral automorphisms, each $B_T$ is centered
with neutral steps, and for disjoint sets
\begin{equation}\label{eq:raadd}
                   B_{S\cup T}=B_S+B_T .
\end{equation}
Suppose disjoint finite coordinate sets have disjoint
sets of supporting sites for the flags and graphs of
local permutations on the respective sets. For example,
one may assign a distinct site to each coordinate and
use the image of each coordinate set as a support for
all objects on it.

For a finite random variable $r$ define its
entropy to base $\ell$ by
\[
          H(r)=\mathbb E \log_\ell\frac1{p_r(r)},\qquad
                p_r(u)=\Pr(r=u).
\]
In this subsection $H$ denotes entropy. Put
$H(r\mid r')=H(r,r')-H(r')$, equivalently the
expected logarithm of $p_{r'}(r')/p_{r,r'}(r,r')$.

\begin{thm}\label{th:raentropy}
Under these additional assumptions,
\begin{equation}\label{eq:raentropy}
       d(B(r),B(r'))\le
             \sqrt{H(r\mid r')}+\sqrt{H(r'\mid r)}
\end{equation}
for any two uniform factors.
\end{thm}

\begin{proof}
Take the pair on $w\ge1$ coordinates and write $a,b$
for its lengths. Make $N$ copies on disjoint
sets of $w$ coordinates. The uniform factors
\[
 R=(r_1,\ldots,r_N),\qquad R'=(r'_1,\ldots,r'_N)
\]
have lengths $Na,Nb$ by independence. We claim
\begin{equation}\label{eq:racopies}
 d(B(R),B(R'))^2=N\,d(B(r),B(r'))^2 .
\end{equation}
For $r_i$ choose a realizing permutation $g_i$
and coordinate set $T_i$ within the $i$th copy.
The product of the $g_i$ and the union of the
$T_i$ realize $R$. Expand $B_{\cup_i T_i}$ by
successive uses of \eqref{eq:raadd}, with a fixed
order of addition. Apply the inverse product action
to this expression. It preserves addition, and
each $A_{g_j}$ fixes $B_{T_i}$ for $j\ne i$ by
\eqref{eq:raacts}. Thus $B(R)$ is the corresponding
sum of $B(r_i)$. Use the same order for $R'$.
Each pair of flags is centered and supported on
its copy's sites, since the steps are images under
automorphisms whose graphs have those supports.
Partial sums are centered and supported on the
union of the sites used. Lemma~\ref{lem:rapairs}
therefore adds the squared distances at each step.
The single-copy distances agree by simultaneous
pullback, proving \eqref{eq:racopies}.

If $r$ is a function of $r'$, so is $R$ of $R'$.
By \eqref{eq:rapull} and \eqref{eq:racopies},
\[
 d(B(r),B(r'))\le\sqrt{b-a}+E(Nb)/\sqrt N .
\]
Letting $N$ increase proves the nested bound with
zero error, also for $b=0$. In particular we may
take $E=0$ throughout \S\ref{sec:r17_small}
under the present additional hypotheses. This
step uses no entropy inequality.

Consider any fixed
finite list of uniform factors on the same $w$
coordinates, including the pair above. Let $F$
be their joint value, $h=H(F)$, and $R_i$ the
tuple of $N$ copies of the $i$th factor, whose
single-copy length is $a_i$. Every positive mass
of $F$ lies between $\ell^{-w}$ and $\ell^{-a_i}$,
so $a_i\le h\le w$. We construct one uniform
factor $Z$ on the $Nw$ coordinates such that
\begin{equation}\label{eq:racommon}
 \frac{d(B(R_i),B(Z))}{\sqrt N}
 \le\sqrt{h-a_i}
   +O_{\ell,w}\left((\log N/N)^{1/4}\right)
 \quad\text{for every }i .
\end{equation}
Here $\log$ without a subscript denotes the natural
logarithm and $N$ is sufficiently large.

Put $U=-\log_\ell p_F(F)$ and let $U_j$ be the
independent copies. Then $0\le U\le w$ and
$\mathbb E U=h$. For $0\le t\le1/w$ we have
$\mathbb E e^{t(U-h)}\le e^{t^2w^2}$, since
$e^x\le1+x+x^2$ for $|x|\le1$ by the exponential
series ($\sum_{k\ge2}1/k!\le1$). Put
$A=2w\sqrt{N\log N}$. Applying Markov's inequality
to the exponential with $t=A/(2Nw^2)$ gives
\[
 \Pr\left(\sum_{j=1}^N U_j>Nh+A\right)
 \le e^{-tA+Nt^2w^2}=1/N .
\]
The sum is the negative base-$\ell$ logarithm of
the joint mass of the $N$ outcomes. Thus all but
probability $1/N$ or less lies in at most
$\ell^{Nh+A}$ fibres of mass at least $\ell^{-Nh-A}$.

Set $l=\min(Nw,\lceil Nh+A+\log_\ell N\rceil)$.
If $l=Nw$ take $Z$ to record every coordinate.
Otherwise split each of the indicated fibres into
as many whole groups of $\ell^{Nw-l}$ points as
possible. The leftover probability in those fibres
is at most $\ell^{Nh+A-l}\le1/N$. The number of
points still ungrouped, including the unlikely
fibres, is divisible by the group size since the
total and every group already removed are divisible
by it. Group these points arbitrarily. The group
index $Z$ is uniform of length $l$, and on every
whole group from a likely fibre it determines the
entire joint tuple. Assign arbitrary recovered values
on the remaining groups. All these recovery maps together
fail with probability at most $2/N$.

Now $Na_i\le l$ and $l/N-h=O_{\ell,w}(\sqrt{\log N/N})$.
Apply \eqref{eq:ramodulus} with lengths $Na_i,l$,
error probability at most $2/N$ and $E=0$.
After division by $\sqrt N$ the error terms are
$O_{\ell,w}(\sqrt{\log N/N}+N^{-1/4})$, and
$\sqrt{l/N-a_i}\le\sqrt{h-a_i}+\sqrt{l/N-h}$.
This proves \eqref{eq:racommon} even if $h=a_i$.

For the original two factors use $F=(r,r')$.
Apply the triangle inequality through $B(Z)$,
divide by $\sqrt N$ and use \eqref{eq:racopies}
and \eqref{eq:racommon}. Letting $N$ tend to
infinity gives \eqref{eq:raentropy}, since
$h-a=H(r'\mid r)$ and $h-b=H(r\mid r')$.
\end{proof}

\section{Gaussian flags for a finite set of symbols}
\label{sec:digitflags}

\sectionopening{In this section, we pass from binary coordinates to
a finite set $D$ of arbitrary cardinality $\ell\ge2$.
Theorem~\ref{th:dgloose} gives Gaussian flags and the action of
local permutations. We first prove covariance for indicators.
To treat negative coefficients we modify the action by
\eqref{eq:dggrade}. Section~\ref{sec:sitedgauss} will then
give the prescribed supports of the operators.}

As in Theorem~\ref{th:aligned}, we retain
Hypothesis~\ref{hyp:bitprice} throughout this section and
Sections~\ref{sec:sitedgauss} and~\ref{sec:allactions}.

For an index set $\mathcal I$, a local permutation $g$ on
$D^{\mathcal I}$ acts by an arbitrary permutation of the
tuples on a finite subset and fixes the other coordinates.
For finitely supported real vectors $c,c'$ on $\mathcal I$,
say that $g$ relates $c$ to $c'$ if for every $t\in\R$
and all $x,y\in D^{\mathcal I}$,
\begin{equation}\label{eq:dgrel}
  x|_{\{c\ge t\}}=y|_{\{c\ge t\}}
  \quad\Longleftrightarrow\quad
   (gx)|_{\{c'\ge t\}}=(gy)|_{\{c'\ge t\}} .
\end{equation}
Here $\{c\ge t\}=\{i:c_i\ge t\}$, which may be
cofinite. On any finite set $J$ containing the
vector supports and a support of the local permutation, this
is equivalent to the same condition using all
the indicated sets intersected with $J$. Indeed
the local permutation acts on $J$ alone, and outside $J$
either both tests require agreement everywhere
or both are vacuous. For the restriction argument
extend both tuples by identical coordinates outside $J$.

\begin{thm}\label{th:dgloose}
For fixed $K$ there is a system of
\S\ref{sec:matrixlimit} in which solutions
of all the matrix tests in \eqref{eq:smallrequests}
exist, and for each $\ell\ge2$ there are
\begin{enumerate}
\item a family $q_\ell(c)$ of flags on $W$
with neutral steps, indexed by $\R^{(\mathbb N)}$,
additive and homogeneous for nonnegative scalars,
with Gaussian laws of mean zero and
variance $|c|^2$, and pairings
$\langle q_\ell(c),q_\ell(c')\rangle=(c,c')$,

\item an action $g\mapsto A_{\ell,g}$ of the
local permutations on $D^{\mathbb N}$ by neutral
automorphisms such that
\begin{equation}\label{eq:dgcov}
       A_{\ell,g}\,q_\ell(c)=q_\ell(c')
                   \quad\text{if $g$ relates $c$ to $c'$}.
\end{equation}
\end{enumerate}
There are pairwise disjoint countable sets
$P_{\ell,i}$ of sites such that $q_\ell(c)$
is supported on $\bigcup_{c_i\ne0}P_{\ell,i}$
and every $A_{\ell,g}$ is supported on
$\bigcup_i P_{\ell,i}$.
\end{thm}

The action here may involve sites belonging to coordinates
outside the support of $g$. This allows us to impose the
group law on the entire space, including the exceptional
set in the following construction.

\subsection{Identifying tuples with a subset of a binary power}\label{sec:r17_tuples}
\sectionopening{In this subsection, we prove the approximation \eqref{eq:dgcode}
and use Lemma~\ref{lem:rarereg} to deduce the transport
estimate \eqref{eq:dgmove}. The same exceptional set works
for the entire permutation group at each $m$.}

Start with Theorem~\ref{th:aligned} and the binary
flags of Theorem~\ref{th:regflags}. Use the error
$E$ given in \S\ref{sec:r17_uniform} for
$B_T=V_T/\sqrt\kappa$. We retain this error because
additivity at this stage is only approximate.
For each $m\ge1$ choose an integer $H\ge m$ such that
for all integers $N\ge H$,
\begin{equation}\label{eq:dgscale}
 E^*(2mN)+\sqrt{\log(2+mN)}\le\sqrt N/m .
\end{equation}
This is possible by fixing $m$ first and using
$E^*(d)=o(\sqrt d)$. We will choose $N\ge H$
and $r\ge1$ depending on $\ell,m$ such that
\begin{equation}\label{eq:dgcode}
                      1-m^{-7}\le\ell^r/2^N\le1.
\end{equation}
Put $\theta=H\log_2\ell$ and $M=\max(2,m^7)$.
Two of the $M+1$ fractional parts of
$0,\theta,\ldots,M\theta$ lie in the same one
of $M$ equal half-open subintervals of $[0,1)$.
Subtracting in increasing index order gives
$h=k_0\theta-N_0$ with $k_0>0$, $N_0$ integral
and $|h|\le1/M$. If $h\le0$, take $k=k_0,N=N_0$.
Otherwise put $l=\lfloor1/h\rfloor\ge1$ and take
$k=lk_0,N=lN_0+1$. Then $0\le1-lh<h$.
In either case $0\le N-k\theta\le m^{-7}$.
Thus $r=kH$ gives $N\ge r\ge H$, and
$2^{-u}\ge1-u$ for $u\ge0$ gives \eqref{eq:dgcode}.

Use disjoint
countably infinite sets $P_{\ell,i}^0$ of sites,
with a fixed enumeration of each, leaving room
for further disjoint countable sets. Use the
first $N$ coordinates in each set and choose an injection
$\rho:D^r\to\{0,1\}^N$, the same for every set at fixed
$\ell,m$. Write $T[m]$ for the union of the binary blocks
belonging to a finite set $T$ of indices, suppressing $\ell$.
Define
\[
      X_{m,T}=(\kappa N)^{-1/2}V_{T[m]} .
\]
These centered flags have neutral steps, are
supported on $T[m]$, and satisfy
\[
   M_4(X_{m,T})\le C_*|T|^2/\kappa^2,\qquad
   \|X_{m,T}\|^2=\frac{v_{N|T|}}{\kappa N}\longrightarrow |T|.
\]
For $T$ empty we use the zero flag. For disjoint
$S,T$, \eqref{eq:regapprox} gives
\begin{equation}\label{eq:dgplus}
     d(X_{m,S}+X_{m,T},X_{m,S\cup T})\longrightarrow0
\end{equation}
by dividing the estimate for the squared distance
by $\kappa N$ and using \eqref{eq:regrate}.
In fact for $|S|+|T|\le m$ the squared distance
is at most $E^*(2mN)^2/N\le m^{-2}$.
Indeed $v_j/\kappa\le j$ by superadditivity and
the limit, so only the two deficits of the
individual blocks contribute to this upper bound.
Each deficit is at most $E^*(2mN)^2/2$.

Take $J_m=\{0,\ldots,m-1\}$. For $g$ supported
on $J_m$ define a local permutation $G_m(g)$ on the
binary coordinates $J_m[m]$. On the subset
$\rho(D^r)^{J_m}$ use the conjugate by $\rho^{J_m}$
of the action of $g$ on each of the $r$ columns of
$(D^r)^{J_m}$. On the complement act by the identity.
Both subsets are invariant and independent of $g$.
On the first, composition is ordinary composition
in each column, and on the second every product is
the identity. In particular inverses are preserved.
Set $G_m(g)=1$ for local permutations not yet
supported on $J_m$. For any fixed finite list of
local permutations, all their supports eventually
lie in $J_m$. From then on $G_m$ is a homomorphism
on the subgroup they generate. No compatibility
between the identifications at different stages is required.

If $g$ carries the partition on $S$ to that on
$T$ in the sense of \eqref{eq:partcarry}, then
\begin{equation}\label{eq:dgmove}
          d(A_{G_m(g)}X_{m,S}, X_{m,T})\longrightarrow0.
\end{equation}
More precisely, take any $S,T\subseteq J_m$ and
any $g$ acting on $J_m$ with the indicated property.
Then $|S|=|T|$ by counting the parts. On the valid
set $\rho(D^r)^{J_m}$ the two maps
\[
            x\mapsto x|_{S[m]},\qquad
            x\mapsto (G_m(g)x)|_{T[m]}
\]
give the same partition. Indeed equality on the
first blocks means agreement of the recovered tuples
on $S$ in each column. This is equivalent to agreement
on $T$ in every transformed column, and hence to
equality on the second blocks. Here we use injectivity
of $\rho$ in both directions.

The exceptional probability is
$1-(\ell^r/2^N)^m\le m^{-6}$ by \eqref{eq:dgcode}.
The two maps are uniform binary factors of common
length $a=N|S|\le mN$ on the full sample space.
On the valid set the first is a function of the
second. Extend the function arbitrarily to any
remaining values. By \eqref{eq:rapull} their flags
are $\kappa^{-1/2}V_{S[m]}$ and
$A_{G_m(g)}^{-1}(\kappa^{-1/2}V_{T[m]})$.
Apply \eqref{eq:ramodulus} with alphabet size two
and divide by $\sqrt N$. For $m\ge2$ this gives
\begin{equation}\label{eq:dguniform}
 d(A_{G_m(g)}X_{m,S},X_{m,T})
 \ll\frac{E^*(2mN)+\sqrt{\log(2+mN)}}{\sqrt N}
       +\sqrt m\,(m^{-6})^{1/4}
 \ll \frac1m
\end{equation}
by \eqref{eq:dgscale}. The estimate is simultaneous
for all the indicated sets and permutations. In
particular it gives \eqref{eq:dgmove} for every
fixed partition relation. The rate refers to the
stage index $m$, with no upper bound on $N$.

\subsection{Opposite flags for single coordinates}\label{sec:r17_opposite}
\sectionopening{In this subsection, we first obtain \eqref{eq:dgpositive}
for indicators. Nested neutral complements give an opposite
on each axis, so Lemma~\ref{lem:flex} supplies the additive
family of Theorem~\ref{th:dgloose}.}

Fix one nonprincipal ultrafilter on the positive
integers and apply Theorem~\ref{th:limmodels} to the
constant sequence of ambient systems. The flags and
actions vary with $m$. We take their classes for every
$\ell$ in this same limit. Constant representatives
of neutral test solutions remain neutral, and the
fixed matrix operations and ranks computing each
test pass to the limit.

For fixed $\ell,g$ take the class of the graphs of
$A_{G_m(g)}$. Their heights are zero. Each projection
of this class onto one coordinate is full and the
intersection with either coordinate axis is zero,
because these are finite subspace operations on the
graphs. Thus the class is the graph of a bijection
$\tau_g$, neutral in both directions by interchanging
coordinates. Composition of graphs uses intersection
of the two conditions on consecutive coordinates of
a triple followed by projection onto the outer two.
Hence the eventual product identities pass to this
limit. This argument uses one cofinite set for each
fixed identity and never takes an intersection of
infinitely many such sets.

For fixed $\ell,T$, Lemma~\ref{lem:fllimit} applies
to $X_{m,T}$ by the fourth moment bound in
\S\ref{sec:r17_tuples}. Write $X_T$ for the resulting
flag. Each site permutation fixing $\bigcup_{i\in T}
P_{\ell,i}^0$ pointwise fixes all the representative
steps, hence also their classes and left limits.
Likewise the graph of $\tau_g$ is supported on
$\bigcup_i P_{\ell,i}^0$. The same lemma transports
addition, images by these automorphisms and distances.
Consequently \eqref{eq:dgplus} and \eqref{eq:dgmove}
give
\begin{equation}\label{eq:dgpositive}
        X_S+X_T=X_{S\cup T}\quad(S\cap T=\varnothing),
       \qquad \tau_g X_S=X_T\quad
                      \text{under \eqref{eq:partcarry}} .
\end{equation}
In particular $Y_i=X_{\{i\}}$ has standard normal
law. Indeed by Theorem~\ref{th:reggauss} the rank
of the class of the steps at any fixed $t$ is
$\Pr(G\ge t)$. Passing to the left limit does not
change that rank because the normal law has no atoms.
In fact $X_T$ has the law of $\sqrt{|T|}G$ by the
same argument for nonempty $T$, and $X_\varnothing=0$.

We construct an opposite for each
$Y_i$ within this same system. Let $Y$ be any
one of these flags. For rational $t$ choose
neutral complements $C(t)$ to $Y(t)$, nested
in increasing order. To do so enumerate the
rationals. Include artificial endpoints with
$Y(-\infty)=W,Y(+\infty)=0$ and complementary
spaces $0,W$.

At each insertion $a<t<b$ between successive
chosen levels, set $U=Y(a)\cap C(b)$. We have
\[
   W=C(a)\oplus U\oplus Y(b),\qquad
   C(b)=C(a)\oplus U,\qquad
   Y(t)=Y(b)\oplus(Y(t)\cap U).
\]
Indeed $C(a)\subseteq C(b)$, so splitting
$C(b)$ along $C(a)$ leaves $U$. Similarly
$Y(b)\subseteq Y(t)\subseteq Y(a)$, so splitting
$Y(t)$ along $Y(b)$ leaves $Y(t)\cap U$.
All these intersections are neutral. Choose a
neutral complement $L$ of $Y(t)\cap U$ in $U$
by Corollary~\ref{cor:poliso}. In this limit,
the polynomial construction of
Proposition~\ref{prop:polposition} needs product
ranks on disjoint supports, the fresh-site matrix
units, and simultaneous approximation of relabeling
on a finite net. The first two are retained by
the system of \S\ref{sec:r16_limits}, with the
same algebra $\mathcal B$. For the third use
Theorem~\ref{th:limmodels}(2) with empty fixed set.
Its neutral automorphism replaces the finitary
action in the evaluation factor, where only
neutrality, invertibility and the approximation
on the net were used. The iteration of
Theorem~\ref{th:polcommon} then uses rank completeness
and closedness of neutrality in this system.
Now $C(t)=C(a)\oplus L$ lies between $C(a)$ and
$C(b)$, and regrouping the three summands of $W$
gives $W=C(t)\oplus Y(t)$.
The ranks $1-r(Y(t))$ are continuous in $t$,
so nestedness and completeness extend $C(t)$
continuously in rank distance to the real line.
Indeed for rational $s<t$,
\[
 \operatorname{dist}(C(s),C(t))
 =r(Y(s))-r(Y(t))=\Pr(s\le G<t)
 \le (t-s)/\sqrt{2\pi}.
\]
The same distance holds for $Y(s),Y(t)$.
Continuity of sums and intersections preserves
the complement identities, and neutrality is closed.

Now $Z(t)=C(-t)$ is a neutral-step flag with the
reflected normal law. For $a+b>0$, $Y(a)\cap
Z(b)=0$ since $a>-b$. By \eqref{eq:flopposite}
and the means, $Y+Z=0$. We may arrange that
the opposite $Z_i$ of $Y_i$ is supported on
$P_{\ell,i}$ consisting of $P_{\ell,i}^0$ and
a fresh countably infinite set for this coordinate.
Choose all fresh sets pairwise disjoint and disjoint
from every original block. For each axis separately,
take the countable union of supports at rational
levels of its opposite and remove $P_{\ell,i}^0$.
Inject the remainder into its fresh set, prescribing
the identity on $P_{\ell,i}^0$. This partial bijection
extends to a site permutation since the complements
of its domain and image both have cardinality
$|\R|$. Apply it only to this opposite. It fixes
$Y_i$ and preserves neutrality and addition, so the
new pair is still opposite. Rational support passes
to every real level by continuity. No covariance of
these choices under $\tau_g$ has been used.

For fixed $\ell$, the flags $Y_i,Z_i$ on any
finite set of indices satisfy the hypotheses
of Lemma~\ref{lem:flex} for $e_i,-e_i$. Each
axis has norm one, opposite pairing is $-1$
by \eqref{eq:flnorm}, and pairings between
different indices are zero by support and
centering.

The resulting additive families agree on common
indices since every expression using just those
indices has the same value. Thus we get one
family $q(c)$ with the desired pairings, neutral
steps and support property. By convolution on
disjoint supports its laws are the required
Gaussians. We have $q(\mathbf1_T)=X_T$ by
\eqref{eq:dgpositive}. So far the action is
known to have the desired covariance for
indicator vectors. This does not yet imply
the assertion for negative coefficients.

\subsection{The action on the flag of a negative indicator}\label{sec:r17_negative}
\sectionopening{In this subsection, we prove \eqref{eq:dgcov} for all real
coefficients. The essential estimate is \eqref{eq:dgnear},
uniform in the finite permutation group even as $J_m$ grows.}

We change the action while keeping all its
already known transformations of the family.
For finite $J\subset\mathbb N$ take the group of
all local permutations on $J$. It fixes $q(\mathbf1_J)$ by
\eqref{eq:dgpositive}. Put $c_0=-\mathbf1_J$ and
$Y=q(c_0)$. For a real $t$ let $P$ be the
projection onto $Y(t)$ along $q(-c_0)((-t)+)$.
It has neutral graph and preserves every step
of every $q(c)$ by Lemma~\ref{lem:r16_proj}.
Indeed its proof uses only additivity, neutrality
of the steps and the pairing identities, which hold here.

For this group replace its operators $a_g=\tau_g$
by
\begin{equation}\label{eq:dggrade}
                  a'_g=P a_g P+(1-P)a_g(1-P).
\end{equation}
The kernel of $P$ is invariant under $a_g$ since it
is a right limit of steps of the fixed positive
flag. Thus $P a_g(1-P)=0$. In the ordered splitting
$\operatorname{im}P\oplus\ker P$ each $a_g$ is
lower block triangular. Its two diagonal blocks
therefore multiply separately, and \eqref{eq:dggrade}
defines a representation with inverse at $g^{-1}$.
Equivalently $a'_g=P a_g+a_g(1-P)$. Its graph is
neutral by composition, addition and subtraction
of neutral maps.

For any steps $U,V$ from the family, the inclusion
$a_g U\subseteq V$ implies $a'_g U\subseteq V$.
Indeed $P$ and $1-P$ preserve both steps, so each
summand in \eqref{eq:dggrade} has this property.
Applying the same argument to $g^{-1}$ preserves
equalities. The new representation fixes $Y(t)$
and retains all previous step transformations,
including invariance of the entire positive flag.
We can thus repeat the operation at any finite list
of levels. To see the result explicitly, write
$P_j$ for the projections at $t_1<\cdots<t_d$ and
put $P_0=1$, $P_{d+1}=0$. They commute and
$P_iP_j=P_{\max(i,j)}$ by nesting. Hence the maps
$D_j=P_j-P_{j+1}$, $0\le j\le d$, are pairwise
annihilating idempotents summing to one. The final
action is
\begin{equation}\label{eq:dgblocks}
             g\longmapsto\sum_{j=0}^d D_j a_g D_j .
\end{equation}
Indeed each operation deletes precisely the terms
$D_i a_g D_j$ lying on different sides of its cut.
Every pair of distinct indices is separated by
some cut. The graphs stay supported within
$\bigcup_i P_{\ell,i}$ since the defining steps of
the projections and the original graphs have this
support and all graph operations commute with
relabeling.

For $m\ge1$ take $J=J_m$. We give a common finite
list of levels for the whole group. The weight of
$Y$ has law $\sqrt m\,G$ with $G$ standard normal.
Set $M=\lceil12m^{3/2}\rceil$ and put
\[
 u_j=\frac{j}{M-j}\quad(0\le j<M),\qquad
 u_M=+\infty .
\]
Cut $Y$ at the levels $\pm\sqrt m\,u_j$ for $j<M$.
Use the flag $\widetilde Y$ obtained by rounding the
weight towards zero on these intervals. More precisely
on each half-open interval between consecutive cuts
include the left endpoint and use the endpoint of
smaller absolute value as the new weight. Use the
nearest finite endpoint on the two exterior intervals,
again including a finite left endpoint. This gives
a nondecreasing right continuous step function whose
nontrivial upper sets are closed rays starting at the
listed cuts. Thus $\widetilde Y$ uses only those steps.

For $u_j\le u\le u_{j+1}$ with $u$ finite,
\[
 \frac{u-u_j}{(1+u)(1+u_j)}
   =\frac{u}{1+u}-\frac jM\le\frac1M .
\]
Consequently the absolute rounding error at weight
$\sqrt m\,G$ is at most $\sqrt m(1+|G|)^2/M$,
including either endpoint convention. The common
weight coupling for monotone roundings in
\S\ref{sec:r16_moments} gives
\[
 d(Y,\widetilde Y)^2
 \le\frac{m}{M^2}\mathbb E(1+|G|)^4
 \le\frac{32m}{M^2}<\frac1{4m^2},
\]
using $(1+|G|)^4\le8(1+G^4)$.
Thus at most $2M-1$ cuts suffice. Let $\sigma_m(g)$
be \eqref{eq:dgblocks} for these cuts on the group
acting on $J_m$, and set it equal to the identity
outside that group. Every member of the group fixes
$\widetilde Y$, so isometry and the triangle inequality
give simultaneously
\begin{equation}\label{eq:dgnear}
     d\big(\sigma_m(g) q(-\mathbf1_{J_m}),
                             q(-\mathbf1_{J_m})\big)\le1/m .
\end{equation}

Suppose $g$ relates $c$ to $c'$. Choose a fixed
$L\ge0$ such that every entry of both vectors is
at least $-L$. Take $m$ large enough to contain
their supports and a support of $g$ in $J_m$.
The two nonnegative vectors
\[
                c+L\mathbf1_{J_m},\qquad
                c'+L\mathbf1_{J_m}
\]
are nonnegative combinations of matched indicators
with the same coefficients.

Indeed sort their combined distinct positive
levels, writing each vector as the sum of
its superlevel indicators with coefficients the
successive increments starting from zero.
At level $u>0$ the two sets are exactly the
superlevel sets at $u-L$ restricted to $J_m$,
so are matched by \eqref{eq:dgrel}. By
\eqref{eq:dgpositive} and its preservation
through the modification, $\sigma_m(g)$
transports the corresponding flags. Since
automorphisms preserve flag addition and positive
scaling, it transports the flag for the first
nonnegative vector to that for the second.
Add $Lq(-\mathbf1_{J_m})$ to recover the original
flags. Equations \eqref{eq:dgnear} and
\eqref{eq:flcontract} yield
\[
                d(\sigma_m(g)q(c),q(c'))\le L/m .
\]

Finally use Theorem~\ref{th:limmodels} once more,
with constant representatives for the flags
and with the new action graphs, simultaneously
for every $\ell$. As in \S\ref{sec:r17_opposite}, each fixed product
identity holds eventually and passes by graph
composition. For each fixed $c$, the constant
flag and all its images have fourth moment $3|c|^4$.
Lemma~\ref{lem:fllimit} therefore passes the last
distance estimate to the limit, where it is zero.
The shifted vectors on $J_m$ were used only in
the finite estimates, so no uniform moment bound
for them is required. The constant flags retain
their laws by their level ranks, and their supports
and those of the graphs pass by termwise relabeling. The limit gives \eqref{eq:dgcov}
and retains every neutral test solution. This
proves Theorem~\ref{th:dgloose}.

\section{Gaussian flags with prescribed supports}
\label{sec:sitedgauss}

\sectionopening{In this section, we prove Theorem~\ref{th:sitedgauss}
by combining the second conditioning argument of
\emph{constantterm} with the regular representation
of Section~\ref{sec:aligned}. A single weighted sum of
ranks suffices to determine the Gaussian laws for all
$\ell$. We pair opposite tails and use products
\eqref{eq:dgchain} on just two distinct sites. The
exact upper bound on the weighted sum then forces
equality for each pair.}

\begin{thm}\label{th:sitedgauss}
Fix $K$. One system of \S\ref{sec:matrixlimit}
has the following properties.
\begin{enumerate}
 \item For every $\ell\ge2$, both conclusions of
 Theorem~\ref{th:dgloose} hold with index set
 $\Omega$ in place of $\mathbb N$. The steps
 of $q_\ell(c)$ are supported on
 $\operatorname{supp}c$. A local permutation on $I$ has
 graph supported on $I$. Relabeling acts on
 these steps and graphs by relabeling their
 coordinate indices.
 \item For every uniform factor $r$ over $D$
 take $B_T=q_\ell(\mathbf1_T)$ in the definition
 of $B(r)$. Then \eqref{eq:raentropy} holds for
 every pair of such factors.
 \item For $\ell=2$ the flags and local permutations have all
 the properties in parts one and two of
 Theorem~\ref{th:aligned}, with fourth moment
 $3|c|^4$ for $q_2(c)$.
 \item Each site admits neutral solutions of
 every matrix test of \eqref{eq:smallrequests},
 supported on that site, corresponding under
 relabeling. The representing projections commute
 with the diagonal actions of all local permutations and
 kernels and preserve the repetitions of all
 the steps.

 \item The full action of $\mathcal A$ with
 the prescribed weak bounds is retained. Its
 operators commute with the local permutations and preserve
 every flag step. The local permutations for one value of $\ell$
 commute with the local permutations and preserve the steps
 for every other value of $\ell$.
\end{enumerate}
In particular for every $a\in\mathcal A$ and
every $D$ with $a\ll_{\mathcal U}D$, its graph
has finite height and satisfies
\begin{equation}\label{eq:dgsize}
                  g_{(0,D)}(\Gamma_a)=0 .
\end{equation}
\end{thm}

\subsection{The operator relations}\label{sec:r17_placements}
\sectionopening{In this subsection, we impose the projection and permutation
relations for all $\ell$ at once. We construct a system
to which Proposition~\ref{prop:alpenalty} applies by
placing the operators on successively larger finite
subsets of $\Omega$.}

Use the notation of \S\ref{sec:aligned}. Start
with $W_0$ now taken from Theorem~\ref{th:dgloose}
and take $\mathcal C$ to be its neutral
endomorphism algebra. For each $\ell$ use
$E_{\ell,c,t}$ for the projection given by
\eqref{eq:alopp} for $q_\ell(c)$, temporarily
with coordinate indices $\mathbb N$. Its graph
is supported on the union of the corresponding
sets $P_{\ell,i}$. The identities
\eqref{eq:alprojs}--\eqref{eq:alsup} hold for
each $\ell$ separately. When $g$ relates
$c$ to $c'$ we have
\begin{equation}\label{eq:dgabsorb}
       E_{\ell,c',t}A_{\ell,g}E_{\ell,c,t}
                       =A_{\ell,g}E_{\ell,c,t}
\end{equation}
by \eqref{eq:dgcov}, since the image of the right hand side
lies in the range of the leftmost projection. This
argument does not assert transport of its kernel,
which would require control of the opposite flag.
A local permutation disjoint from
$\operatorname{supp}c$ commutes with $E_{\ell,c,t}$.
Indeed it preserves all steps for $c$ and $-c$
since both coefficient vectors are constant
on its supporting set. Thus it preserves both summands
defining the projection.

For a finitary position permutation $\sigma$,
$b_\sigma$ carries the level partitions for both
$c$ and $-c$ to those for $\sigma_*c$ and $-\sigma_*c$,
respectively. Thus $A_{\ell,b_\sigma}$ transports
both summands of \eqref{eq:alopp}, including the
right limit, so conjugation relabels the projections. For distinct values of $\ell$ all the
operators commute across the two families by
disjoint graph supports and \eqref{eq:condrank}.

Form $\mathcal R_0,\mathcal R$ as in
\S\ref{sec:aligned}, with $\mathcal A$ and the
$\mathcal C_s$ as there. Include separate local permutation and
projection generators with coordinate indices $\Omega$
for each $\ell$. Require the group laws, the
displayed projection identities, \eqref{eq:dgabsorb},
commutation for disjoint supports and the stated
permutation conjugations. Also impose commutation
across distinct values of $\ell$, and commutation of
these families with $\mathcal A$ and the
$\mathcal C_s$. Give all these added generators
weak bound zero. Relabeling is an automorphism
of the relations, including \eqref{eq:dgabsorb}.
Use the same crossed product by the single group
of finitary site permutations. All the support,
algebra and bound assumptions of
Proposition~\ref{prop:alpenalty} apply. For
example an element $U_\sigma$ implements relabeling
of all values of $\ell$ at once.

\paragraph{Finite placements.}
We construct an initial system for
this algebra, including the projection ranks
needed below. The passage from $\mathbb N$ to
$\Omega$ needs a small change in the regular
representation. For each finite $H\subset\Omega$
choose an injection $\iota_H:H\to\mathbb N$.
Represent the families on $H$ by moving them
to those coordinates of $W_0$, extending vectors by
zero and local permutations by the identity on the remaining
positions. All prescribed relations on $H$ hold.
In particular the restriction observation after
\eqref{eq:dgrel} proves the required criterion
for the moved vectors and local permutations, even for
nonpositive thresholds.

Use the disjoint sets of sites $D_*,D_s$ of
\S\ref{sec:aligned} outside the countable
union of all $P_{\ell,i}$ to place the kernels
and the copies of $\mathcal C$. On
$W_0^{\mathfrak S(H)}$ use these choices after
relabeling by $h^{-1}$ in the $h$-th component,
and use left translation for $U_\sigma$ with
$\sigma\in\mathfrak S(H)$. Generators of the
permutation and projection families not supported on $H$,
and the placement and permutation symbols not yet
included, act by the identity. The action before
taking the limit is on formal expressions as
in \S\ref{sec:aligned}. Every fixed identity
holds eventually. Indeed a derivation of an
identity in the presented algebra uses only
finitely many relations, all on sites eventually
included in $H$. In particular for
$h\in\mathfrak S(H)$ the $h$-component of a placed
expression $B$ over $\mathcal R_0$ is
$\pi_H(\alpha_{h^{-1}}B)$, where $\pi_H$ denotes
the placement before taking the regular action.
The generators are evaluated on expressions with
the indicated sites, so this notation does not
require a homomorphism on the whole quotient at a
finite stage. The row $h$ of $U_\sigma$ has its only nonzero entry in
column $\sigma^{-1}h$. Thus conjugation replaces
$h^{-1}$ by $h^{-1}\sigma$, implementing the same
relabeling for every alphabet, the kernels and
the copies of $\mathcal C$.

\paragraph{Independence of the finite placement.}
Take a fixed rectangular matrix of expressions
$B$ over $\mathcal R_0$ with all assigned sites in
a finite set $I$. For $I\subseteq H$ and an injection
$f:I\to H$, write $\alpha_f B$ for relabeling
on $I$. Then
\begin{equation}\label{eq:dgplacement}
 r(\operatorname{im}\pi_H(\alpha_f B))
          =r(\operatorname{im}\pi_I(B)).
\end{equation}
To see this extend $f$ to a finitary site permutation
and apply the permutation of $D_*$ and the $D_s$
from the proof of \eqref{eq:alrankcov}. This acts
on graphs, fixes every $P_{\ell,i}$ pointwise and
performs exactly the required change on the kernel
and copy entries. On the positions in $\mathbb N$
extend the finite bijection
$\iota_I(i)\mapsto\iota_H(f(i))$ to a finitary
permutation $\nu$. In each of the finitely many
alphabets occurring in $B$ conjugate by
$A_{\ell,b_\nu}$. This relabels its projections
and gates and commutes with the entries for all
the other alphabets and the moved kernel and copy
entries. The product of these conjugations gives
the required change simultaneously on all entries.
Site relabeling of graphs preserves image rank,
as does a common change of coordinates on the
source and target powers. This proves
\eqref{eq:dgplacement} without compatible injections.

More generally write a fixed matrix over $\mathcal R$
as $\sum_\sigma B_\sigma U_\sigma$, including the
moved sites of the displayed permutations in $I$.
Let $L\le\mathfrak S(I)$ be the subgroup they
generate. In the regular action the rows and columns
split into right cosets $Lu$ of $L$ in $\mathfrak S(H)$.
In row $lu$ the term indexed by $\sigma$ has its only nonzero entry in
column $\sigma^{-1}lu$, with coefficient
$\pi_H(\alpha_{u^{-1}}\alpha_{l^{-1}} B_\sigma)$.
Thus the entire rectangular block on $Lu$ is the
placement by $f=u^{-1}|_I$ of one fixed matrix
of expressions indexed by $L$. Equation
\eqref{eq:dgplacement} makes its rank independent
of $u,H$. Dividing by $|\mathfrak S(H)|$ gives
the rank of this fixed block at $I$ divided by
$|L|$. In particular the normalized rank for $B$
over $\mathcal R_0$ is exactly the right side of
\eqref{eq:dgplacement}.

Now use the rank limit of \S\ref{sec:r16_regular}
on the free algebra. Repeated twists and division
of degrees and ranks by $|\mathfrak S(H)|$ preserve
the bounds there, since all added blocks are neutral
and the kernel bounds are unchanged. Every defining
relation vanishes on a tail, so the limiting action
descends to $\mathcal R$. The same minimizing
representatives for heights give zero error.
Every fixed matrix graph has finite height and is
preserved diagonally by operators supported off
its assigned sites, by commutation. Thus restriction
to the rank closure described in \S\ref{sec:r16_regular}
retains these graphs and their images. This proves
the hypotheses on the initial system for
Proposition~\ref{prop:alpenalty}. The rank calculation
so far uses product ranks only in $W_0$. It does
not assume their validity for the new site supports
before conditioning, or preservation of individual
matrix ranks through conditioning.

\subsection{Recovering Gaussian tails from products of projections}\label{sec:r17_powers}
\sectionopening{In this subsection, we recover the axis laws
\eqref{eq:dgaxis} from a quadratic inequality. The two
opposite subspaces span the ambient space. Their ranks
therefore have sum at least one, and the weighted sum
of their squares detects both excess and deviation from
the prescribed tails.}

Let $\Phi(t)=\Pr(G\ge t)$ for a standard normal $G$.
Enumerate the pairs $(\ell,t)$, $\ell\ge2$ and $t\in\mathbb Q$,
by $i\ge1$. For this pair put $p_i=\Phi(t)$,
$q_i=\Phi(-t)$. Both are positive and $p_i+q_i=1$
by symmetry and continuity. Fix distinct sites $s_1,s_2$.
For $\epsilon=\pm1$ take
\begin{equation}\label{eq:dgchain}
 F_{i,\epsilon}=E_{\ell,\epsilon e_{s_1},\epsilon t}
                 E_{\ell,\epsilon e_{s_2},\epsilon t}.
\end{equation}
Give $F_{i,+}$ weight $2^{-i}/p_i$ and $F_{i,-}$
weight $2^{-i}/q_i$.

In the initial system their image ranks are $p_i^2$
and $q_i^2$. Indeed, in every sufficiently large placement,
on each component the commuting projections have product
image equal to the intersection of their images. The
two old supports are disjoint, so \eqref{eq:condrank}
in $W_0$ gives the square of the corresponding tail.
The normalized rank in \eqref{eq:dgplacement}, passage
to the limit and restriction retaining the graphs give
the asserted ranks. Thus the initial weighted sum is
$\sum_{i\ge1}2^{-i}(p_i+q_i)=1$. This finite sum of
weighted ranks suffices for Proposition~\ref{prop:alpenalty}
even though the weights need not be bounded. Work henceforth
in the system it supplies, with weighted sum at most one
and product ranks for disjoint prescribed supports.

\begin{lem}\label{lem:r17_axis}
In the resulting system the image of
$E_{\ell,\epsilon e_s,t}$ has rank $\Phi(t)$ for all
$\ell\ge2$, $s\in\Omega$, $\epsilon=\pm1$ and $t\in\R$.
\end{lem}
\begin{proof}
At a site $s$ write $X_i,Y_i$ for the images at
$(e_s,t)$ and $(-e_s,-t)$ for the indexed $\ell$.
Their ranks $x_i,y_i$ are independent of $s$ by permutation
symmetry. By \eqref{eq:alsup} the second image contains
the kernel of the first projection. Hence $X_i+Y_i=W$
and $x_i+y_i-1=r(X_i\cap Y_i)\ge0$. At the two distinct
sites, \eqref{eq:alprojs} and \eqref{eq:condrank} give
product image ranks $x_i^2,y_i^2$. Consequently
\[
  \sum_{i\ge1}2^{-i}\left(\frac{x_i^2}{p_i}
                     +\frac{y_i^2}{q_i}\right)\le1.
\]
For each $i$ we have the identity
\[
 \frac{x_i^2}{p_i}+\frac{y_i^2}{q_i}-1
 =2r(X_i\cap Y_i)+\frac{(x_i-p_i)^2}{p_i}
                         +\frac{(y_i-q_i)^2}{q_i}.
\]
The right sides are nonnegative and their weighted sum
with weights $2^{-i}$ is at most zero. Thus $x_i=p_i$
and $y_i=q_i$ for every pair. Here the exact upper bound
one is essential: finiteness alone would
allow a deviation at one index.

Since $-t$ also runs through the rationals, both signs
are covered at every rational level. For rational $a<t<b$,
nesting in \eqref{eq:alprojs} bounds the rank at $t$
between $\Phi(b)$ and $\Phi(a)$ for either fixed sign.
Letting $a,b$ tend to $t$ gives
\begin{equation}\label{eq:dgaxis}
            r(\operatorname{im}E_{\ell,\epsilon e_s,t})
                          =\Phi(t)\qquad(t\in\R).
\end{equation}
The same bounds apply to both one-sided limits of
the image subspaces. By inclusion and equality of ranks
these limits coincide with the image at $t$.
\end{proof}

\subsection{The reconstructed Gaussian flags}\label{sec:r17_reconstruct}
\sectionopening{In this subsection, we pass from the one-dimensional
laws of Lemma~\ref{lem:r17_axis} to arbitrary finitely
supported vectors and complete the proof of
Theorem~\ref{th:sitedgauss}.}

Fix $\ell$ and abbreviate $E_{c,t}=E_{\ell,c,t}$ and
$Y_c(t)=\operatorname{im}E_{c,t}$. We first compute
the ranks of these images directly, before adding flags.
Write $c=\sum_{j=1}^k v_j$ with $v_j=b_j e_{s_j}$,
$b_j\ne0$ and the $s_j$ distinct, where $k\ge1$.
By \eqref{eq:alsup} and \eqref{eq:dgaxis},
$Y_{v_j}(a)$ has rank $\Pr(Z_j\ge a)$, where we take
independent real normals $Z_j$ of mean zero and variance
$b_j^2$ for comparison. Moreover
\[
 E_{-v_j,-a}=1-E_{v_j,a}.
\]
Indeed the opposite image contains the kernel and has
its rank by the two tail formulas. Commutation then
implies that the opposite projection kills the image
of $E_{v_j,a}$ and fixes its kernel.

For a box $B=\prod_j[a_j,d_j)$ with finite endpoints
$a_j<d_j$ form
\[
 P_B=\prod_j(E_{v_j,a_j}-E_{v_j,d_j}).
\]
Each difference is a projection by \eqref{eq:alprojs}.
Its image has rank $\Pr(a_j\le Z_j<d_j)$ by nesting
and is supported at $s_j$. Since these projections
commute, their product has image the intersection.
Repeated application of \eqref{eq:condrank} gives
$r(\operatorname{im}P_B)=\Pr((Z_j)_j\in B)$.
For disjoint boxes the products annihilate one another
by nesting in a separating coordinate. Hence the images
for any finite disjoint collection form a direct sum,
as one sees by applying each projection to a relation.
By the opposite projection formula each box image lies
in every $Y_{v_j}(a_j)$ and every $Y_{-v_j}(-d_j)$.
Iteration of \eqref{eq:almeet} therefore gives
\[
 \operatorname{im}P_B\subseteq
 Y_c\Big(\sum_j a_j\Big)\cap Y_{-c}\Big(-\sum_j d_j\Big).
\]

Partition $[-n,n)^k$ into boxes of side $2^{-n}$,
for integers $n\ge1$. Let $\mathcal K_1$ and $\mathcal K_2$
be the collections of these boxes with $\sum_j a_j>t$ and
with $\sum_j d_j<t$, respectively.
The boxes in $\mathcal K_1$ give a direct sum in $Y_c(t)$.
Those in $\mathcal K_2$ give a direct sum in $Y_{-c}(-t+h)$, with
$h=\min_{\mathcal K_2}(t-\sum_j d_j)$ if $\mathcal K_2\ne\varnothing$
and $h=1$ otherwise. This second sum meets $Y_c(t)$ trivially
by \eqref{eq:almeet} and $Y_0(h)=0$ for $h>0$.
Thus
\[
 \Pr\Big((Z_j)_j\in\bigcup\mathcal K_1\Big)\le r(Y_c(t))
 \le1-\Pr\Big((Z_j)_j\in\bigcup\mathcal K_2\Big).
\]
The two unions increase to the open half-spaces
$\sum_j z_j>t$ and $\sum_j z_j<t$, respectively,
since the error in either endpoint sum is at most
$k2^{-n}$ inside the cube. The scalar sum is normal
with variance $\sum_j b_j^2=|c|^2$, by multiplication
of characteristic functions, and has no atom at $t$.
Consequently
\[
                    r(Y_c(t))=\Phi(t/|c|).
\]

Nesting and continuity now give both one-sided limits
equal to $Y_c(t)$ in rank distance. For $c=0$ use the
zero flag of \eqref{eq:alinf}. Thus $q_\ell(c)(t)=Y_c(t)$
defines flags with all moments finite and zero means.
By \eqref{eq:almeet} and \eqref{eq:alord},
$q_\ell(c)+q_\ell(c')\le q_\ell(c+c')$. Their means
agree by \eqref{eq:flnorm}, so the ordered flags have
zero $d_1$ distance and agree. Scaling follows from
\eqref{eq:alsup} for positive scalars and the zero
flag for scalar zero. Polarizing by
\eqref{eq:flnorm} gives the pairing
$(|c+c'|^2-|c|^2-|c'|^2)/2=(c,c')$.

Equation \eqref{eq:dgabsorb} maps the first image
into the second under $A_{\ell,g}$. Substituting
$g^{-1}x,g^{-1}y$ into \eqref{eq:dgrel} gives the
reverse relation for $g^{-1}$, hence equality
\eqref{eq:dgcov}. Supports and relabeling pass from
graphs to images. For each projection of weak bound
zero, \eqref{eq:condfibre} on $W$ with target subspace
zero gives $0\le g_0(\ker E)+g_0(\operatorname{im}E)$.
Both terms are nonpositive by \eqref{eq:conddeg} at
zero error, so the steps are neutral.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:sitedgauss}]
Restriction of operators to $\mathcal B$ gives
a system of \S\ref{sec:matrixlimit} as at the
end of \S\ref{sec:aligned}. Keep also the
$\mathcal R$ action. For $B_T=q_\ell(\mathbf1_T)$
we have \eqref{eq:raacts} by \eqref{eq:dgcov}
and \eqref{eq:ranear} with $E=0$ by the pairing
identity. The hypotheses on supports hold using
the sites themselves, and \eqref{eq:raadd}
holds by additivity. Thus
Theorem~\ref{th:raentropy} applies. For the binary
case note that a local permutation on a set where $c$ is
constant preserves all its superlevel partitions,
and position permutations transport these
partitions by relabeling. This gives both earlier
permutation identities. The fourth moment assertion
is the Gaussian calculation.

Use Lemma~\ref{lem:crigid} for each algebra
$\mathcal C_s$ and \eqref{eq:crequest} for the
neutral tests, just as in \S\ref{sec:aligned}.
Commutation and preservation follow from the
relations of $\mathcal R_0$ and the description
by raw images. Finally the graph of $a:0\to D$ has finite height
by the system requirements. The column $(1,a)^{\mathsf T}$
from twist $0$ to $(0,D)$ and first projection back
restrict to mutually inverse maps between $W$ and
$\Gamma_a$. Applying \eqref{eq:condfibre} with target
subspace zero in each direction gives
$0=g_0(W)\le g_{(0,D)}(\Gamma_a)\le g_0(W)$,
proving \eqref{eq:dgsize}. At $D=0$ this also proves
neutrality of the local permutation graphs.
\end{proof}

All constants of \eqref{eq:smallrequests} in
this conclusion are those of Theorem~\ref{th:simcubes},
independent of the field. For any countably
infinite index set one can restrict the
construction along any injection into $\Omega$.
Extend local permutations by the identity on the other sites
and vectors by zero. Both \eqref{eq:dgrel} and
the entropy calculation are unchanged.

\section{Simultaneous matrix actions over all number fields}
\label{sec:allactions}

\sectionopening{In this section, we construct one system for all
number fields in Theorem~\ref{th:allactions}. The normalized
degree in \eqref{eq:fieldunit} is compatible with extension
of the ground field. We keep the factorial scale and its
ultrafilter $\mathcal U$ fixed as in Section~\ref{sec:infinitesites}.
Only the outer limit varies the number field.}

\subsection{The common divisor space}\label{sec:r17_places}
\sectionopening{In this subsection, we prove the change of normalization
\eqref{eq:fieldweights} and realize divisors as functions
on compatible places. Identity~\eqref{eq:fieldpart}
distinguishes the indicators from the normalized divisors
that occur in bounds on matrix entries.}

Fix an algebraic closure $\overline{\Q}$ of
$\Q$ and take the number fields inside it.
For an abstract number field choose any embedding
into this closure and use its image. All assertions
will hold simultaneously for all such embeddings,
with compatibility under composition. Write
$d_K=[K:\Q]$ and $\mathcal V_K$ for the finite
places and single infinite symbol of
\S\ref{sec:infinitesites}. Put
\[
      l_{K,v}=e(v/p)f(v/p)\quad (v\mid p<\infty),
                \qquad l_{K,\infty}=d_K .
\]
Here $e$ is the exponent in the factorization
of the extended prime ideal and $f$ is the
degree of the residue field extension. For
$K\subset F$ and $w$ above $v$ put
$h(w/v)=l_{F,w}/l_{K,v}$.

\begin{lem}\label{lem:r17_places}
For the sizes $w_{K,v}$ of Section~\ref{sec:infinitesites}
and every finite extension $F/K$ one has
\begin{equation}\label{eq:fieldweights}
  w_{F,w}(x)=w_{K,v}(x)^{h(w/v)}\quad(x\in K),
                   \qquad \sum_{w\mid v}h(w/v)=[F:K].
\end{equation}
\end{lem}

\begin{proof}
At a finite place the exponents in ideal
factorization multiply in towers by extending
the successive prime factorizations, and the
residue degrees multiply by the field degree
formula. Thus $h(w/v)=e(w/v)f(w/v)$.
Also $\operatorname{ord}_w(x)=e(w/v)
\operatorname{ord}_v(x)$ for $x\ne0$ and
$\Nm w=(\Nm v)^{f(w/v)}$, giving the first
identity, trivial at zero. The second is the
prime decomposition degree formula
\cite[Thm.~3.34, (10), pp.~59--60]{Milne}.
Here the base is the ring of integers of $K$,
a Dedekind domain by \cite[Thm.~3.29, p.~57]{Milne},
the extension is finite separable, and the
integral closure is the ring of integers of
$F$ by transitivity of integrality. The fractional
ideal factorizations used above are given by
\cite[Thm.~3.20, p.~53]{Milne}. At infinity
every embedding of $K$ into $\C$ extends to one
of $F$, by adjoining generators and choosing
roots of the successive minimal polynomials.
Hence the maximum modulus is unchanged and the
new exponent is $d_F$ instead of $d_K$. There
is only one infinite symbol, giving both assertions.
\end{proof}

Choose an increasing sequence $F_j$ of finite
extensions of $\Q$ in the closure with union
$\overline{\Q}$. For instance enumerate the
polynomials over $\Q$ and take the splitting
fields of successive finite lists. Thus every
number field lies in some $F_j$. Let $\mathcal P$
consist of the infinite symbol and all compatible
paths of finite places through the $F_j$. A
path above a place of $K$ always exists by
\eqref{eq:fieldweights}, extending successively
along the cofinal sequence and restricting at
the earlier levels. Restriction to $K$ is well
defined by taking any layer containing it.
Let $[K,v]$ denote the set of paths restricting
to $v$, using just the infinite symbol for
$v=\infty$.

For $D\in\mathcal D_K=\R^{(\mathcal V_K)}$ set
\[
      \Delta_{K,v}=\frac{\mathbf1_{[K,v]}}{l_{K,v}},
       \qquad \iota_K D=\sum_v D_v\Delta_{K,v}.
\]
Each $\iota_K$ is an injective lattice map
because the sets are disjoint and nonempty.
More explicitly, a path gives a place on every finite
subfield by restriction. Conversely a choice on all
finite subfields compatible with inclusions recovers
the path by evaluation on the $F_j$. These operations
are inverse since any finite collection of fields lies
in one layer. Thus the path description is independent
of the cofinal sequence. For an embedding $i:K\hookrightarrow
\overline{\Q}$ the cylinder of $v$ means $[i(K),i(v)]$,
transporting the prime ideal along $i$ and fixing the
infinite symbol. Isomorphisms preserve the prime
factorizations and residue fields and permute the sets
of complex embeddings by composition. Hence every size
and weight agrees with its transported value. For
$f:K\hookrightarrow F$ and $j:F\hookrightarrow\overline{\Q}$
we may therefore work with $j(f(K))\subset j(F)$.

For $K\subset F$ we have
\begin{equation}\label{eq:fieldrestrict}
       \iota_K D=\iota_F D^F,\qquad
          D^F_w=h(w/v)D_v\quad(w\mid v).
\end{equation}

The union $\mathcal D_\infty$ of these images
is therefore a vector lattice of functions,
with a positive degree functional
\[
        \partial(\iota_K D)=\frac1{d_K}\sum_v D_v .
\]
This is well defined by \eqref{eq:fieldweights},
using a common larger field to compare any
two descriptions. In particular
\begin{align}
   \partial\Delta_{K,v}&=1/d_K,\qquad
    \partial\mathbf1_{[K,v]}=l_{K,v}/d_K,       \label{eq:fieldunit}\\
   \mathbf1_{[K,v]}&=\sum_{w\mid v}\mathbf1_{[F,w]},
    \qquad
   \Delta_{K,v}=\sum_{w\mid v} h(w/v)\Delta_{F,w}.
                                                 \label{eq:fieldpart}
\end{align}
The indicators split with coefficient one.
The normalized divisors instead have coefficients $h(w/v)$,
since $\Delta_{K,v}$ divides the indicator by $l_{K,v}$
while $\Delta_{F,w}$ divides it on $[F,w]$ by $l_{F,w}$.

\paragraph{Descent of bounds.}
For $B\in\mathcal D_F$ define a divisor on $K$ by
\begin{equation}\label{eq:fielddesc}
 (L_{F/K} B)_v=\min_{w\mid v}\frac{B_w}{h(w/v)}.
\end{equation}
Each fibre is finite and nonempty, and only places below
the support of $B$ can contribute. The formula takes
the largest $D$ satisfying $D^F\le B$, since this
inequality says exactly that $D_v\le B_w/h(w/v)$
for every $w\mid v$. In particular $L_{F/K}(D^F)=D$,
and $B$ itself descends precisely when the ratios are
constant on each fibre. For a tower $K\subset F\subset M$
and $u\mid w\mid v$, cancellation of the local weights
gives $h(u/v)=h(u/w)h(w/v)$. Thus $(D^F)^M=D^M$ and
$L_{F/K}L_{M/F}=L_{M/K}$ by taking successive minima.

For $x\in K$ and $m>0$ this yields the exact equivalence
\[
 \bigl(\forall w,\ w_{F,w}(x)\le e^{mB_w}\bigr)
 \quad\Longleftrightarrow\quad
 \bigl(\forall v,\ w_{K,v}(x)\le e^{m(L_{F/K}B)_v}\bigr).
\]
Indeed take the positive $h(w/v)$-th root in each
inequality using \eqref{eq:fieldweights}, then minimize
over the fibre. This works also at $x=0$ and for signed
bounds. Applied entry by entry at each index it shows
that a simultaneous majorant over $F$ for matrices
defined over $K$ already supplies one over $K$ on
exactly the same set of indices.

\subsection{The common matrix algebra}\label{sec:r17_kernels}
\sectionopening{In this subsection, we use Lemma~\ref{lem:r17_places} to
compare admissible kernels and their weak bounds over
different fields. We then specify the matrix actions
used in Theorem~\ref{th:allactions}.}

Use $\mathcal A_K$ as defined in
\S\ref{sec:infinitesites}. For a field extension
the entrywise inclusion takes admissible kernels
to admissible kernels, with the majorant extended
as in \eqref{eq:fieldrestrict}, by the first part
of \eqref{eq:fieldweights}. In particular the
simultaneous bound at all places on a single set
of $\mathcal U$ stays simultaneous. The induced
map of algebras is injective by the equality
criterion on common finite supports. It commutes
with site relabeling. For arbitrary $B\in\mathcal D_F$ we have
\begin{equation}\label{eq:weakdesc}
  a^F\ll_{\mathcal U}B\quad\Longleftrightarrow\quad
  a\ll_{\mathcal U}L_{F/K}B .
\end{equation}
Indeed for fixed $v$ choose a minimizing $w$ in
\eqref{eq:fielddesc}. A threshold $c>(L_{F/K}B)_v$
then gives $h(w/v)c>B_w$, so the bound at $w$
implies the required one at $v$ on the same set
of indices by \eqref{eq:fieldweights}. Conversely,
for any $w\mid v$ and $c'>B_w$ use
$c'/h(w/v)>(L_{F/K}B)_v$. This argument never
intersects the sets of indices for infinitely many
places. In particular $a^F\ll_{\mathcal U}D^F$
is equivalent to $a\ll_{\mathcal U}D$.

A larger field of definition does not lower
the normalized degree of a bound.
Indeed, put $D=L_{F/K}B$. Then
\[
 \partial(\iota_F B)-\partial(\iota_K D)
   =\frac1{d_F}\sum_v\sum_{w\mid v}
                \bigl(B_w-h(w/v)D_v\bigr)\ge0
\]
by \eqref{eq:fieldweights}, with equality precisely for
$B=D^F$. Thus any weak bound, even one originally
given over a field incomparable with $K$, can first
be extended to the compositum and then replaced by a
bound over $K$ of no larger normalized degree. For
$0\ne a\in\mathcal A_K$ the infimum over all fields
is consequently $d_K^{-1}\sum_v\lambda_v(a)$ by
\eqref{eq:optweak56}. This does not require attainment.
For formal group ring elements the same descent of
bounds applies coefficient by coefficient with the
same $D$, since the group symbols are unchanged.

Write $\mathcal A_\infty$ for the union of
these algebras. Its kernels have representatives
over a fixed number field for each individual
kernel. No bound uniform over kernels on the
choice of this field is required. Define
$\mathcal B_\infty$ by adjoining the formal
permutations as in \S\ref{sec:condition}. Weak
bounds by $\mathcal D_\infty$ for these operators
and the condition \eqref{eq:fits} for matrices
are tested in any common field of definition
of the kernels and twists. The equivalence just
proved gives independence of the choice.

We insert matrices into kernels as follows.
On a finite set $I$ of sites, for each $n$ take
an injection
\[
              R_n:J_n\times C_n\lhook\joinrel\longrightarrow[m_n]^I .
\]
The set $C_n$ indexes copies. When both sets are
nonempty the injection forces them to be finite.
We use matrix multiplication only for finite
index sets. For a square
matrix $a_n$ on $J_n$ insert its entries on each
of these copies, setting all entries between
different copies and all unfilled entries to
zero. That is, the kernel on those sites
has value $(a_n)_{uv}$ at
$(R_n(u,c),R_n(v,c))$. Extend it to further sites
by the identity as before. Call this a chart $R$
and denote the inserted kernel by $R(a)$. The
injection ensures that there is at most one
value prescribed at any entry. This also covers
empty copy sets by the zero kernel. Admissibility
and every weak bound on $a$ give the same bounds
on $R(a)$ by inspection, even if $|J_n|$
is not a polynomial in $m_n$ at the indices
where there are no copies.

For fixed $R$ the kernels $R(a),R(b)$ agree along
$\mathcal U$ exactly when
\[
       \{n:C_n=\varnothing\ \text{or}\ a_n=b_n\}\in\mathcal U .
\]
Indeed a single copy recovers every matrix entry,
and adding identity coordinates preserves equality
in both directions. Extension of scalars commutes
with insertion since it preserves zero. Restricting
to a subset of indices gives the same kernel as
extending its matrix by zero in the omitted rows
and columns.

Addition is entrywise. For finite $J_n$ the product
between $R_n(u,c)$ and $R_n(v,c)$ sums only over
intermediate words $R_n(z,c)$, giving
$\sum_{z\in J_n}(a_n)_{uz}(b_n)_{zv}$. For any
other pair of words no intermediate word can link
both ends. Thus $R(a)R(b)=R(ab)$, and $R(1)$
projects onto the occupied words. A full chart gives
the global identity, including the scalar chart on
the empty site set. For charts $R,S$ on disjoint
site sets, take pairs of index sets and pairs of
copy sets. On the union, writing words as $(x,y)$,
the product entry from row $(x,y)$ to column
$(x',y')$ is
\[
  \sum_{z,w}R(a)_{xz}\mathbf1_{y=w}
               \mathbf1_{z=x'}S(b)_{wy'}
     = R(a)_{xx'}S(b)_{yy'} .
\]
This is the inserted tensor product, including when
either chart has no copies. The calculation uses
only the finite ambient word sets.

These identities give admissible kernels of the results
for admissible arguments by closure of the ambient
algebra. The bare product can fail
admissibility. Over $\Q$ take $C_n=\varnothing$
and two all-ones matrices of order $2^{m_n^2}$.
The factors admit majorant zero, but every product
entry has logarithmic size $m_n^2\log 2$ at infinity,
exceeding $m_n A_\infty$ eventually for every fixed
$A_\infty$. All inserted kernels in this example
are zero.

Finally a permutation $g$ of sites relabels the
chart by moving each word from $I$ to $gI$.
The definition of insertion then gives
$g_*R(a)=(gR)(a)$ entrywise. In the systems of
\S\ref{sec:r15_support} this equality transports
graphs by the specified permutation action. For
finitary $g$ the transport is conjugation by $u_g$.
Permutations fixing $I$ pointwise leave the graph
unchanged, giving support on $I$.

\subsection{Passage through the number field layers}\label{sec:r17_tower}
\sectionopening{In this subsection, we prove Theorem~\ref{th:allactions} by
normalizing degrees before taking the limit. The
implication from \eqref{eq:limmajor} to \eqref{eq:limtilts}
survives this normalization. The ranks of the projections
in Lemma~\ref{lem:r17_axis} are unchanged.}

By a system over all number fields we mean
the system of \S\ref{sec:matrixlimit} with
$\overline{\Q}$, $\mathcal D_\infty$ and
$\mathcal B_\infty$ as scalars, twists and
operators. Use the degree functional just defined
throughout, including in $L_D=\partial(\bigvee_i
|D_i|)$. The decomposition into places in
\eqref{eq:conddeg} is required in every common
field of definition of the twists, with its
individual summands mapped by $\iota_K$. This is
consistent on refinement by \eqref{eq:fieldrestrict}.

\begin{thm}\label{th:allactions}
Assume Hypothesis~\ref{hyp:bitprice}. There exists a system over all number fields
satisfying all the conclusions of
Theorem~\ref{th:sitedgauss} with the full algebra
$\mathcal A_\infty$. In particular, simultaneously
for every number field $K$, every chart $R$ and
every admissible $a$ over $K$ with weak bound $D$,
\[
               H(\Gamma_{R(a)})<\infty,\qquad
            g_{(0,\iota_K D)}(\Gamma_{R(a)})=0 .
\]
This action respects entrywise embeddings along
towers, and the divisors transform by
\eqref{eq:fieldpart}. For a fixed $K$, multiplying
all heights, volumes and divisor degrees by $d_K$
gives degree one for each $\Delta_{K,v}$.
The neutral subspaces and the rank statements
are unchanged. In the original normalization
\eqref{eq:condrank}, Proposition~\ref{prop:twotilts}
and Theorem~\ref{th:sloproduct} hold for the
common operators and twists. Neutral isomorphisms for packing
and neutral automorphisms realizing prescribed
site permutations on countably many subspaces
are available as in \S\S\ref{sec:prodslopes}
and~\ref{sec:matrixlimit}.
\end{thm}

\begin{proof}
At stage $j$ use Theorem~\ref{th:sitedgauss}
for $F_j$, and divide all heights, volumes
and divisor degrees by $d_j=d_{F_j}$, leaving
ranks unchanged. For a fixed finite list of
operators and twists, on a tail we have
all of them, including the chosen fields of
definition, at every stage. Use their representations
in $F_j$ as above. The normalized degree of each
twist, including any finite expression with
sums, scalar multiples, maxima and minima,
is then constant on that tail.

\paragraph{Rescaling the inequality for modified degrees.}
The rank, support and degree identities are
immediate at each rescaled stage. The
only scale issue in the inequality for modified degrees is
the fixed additional length one in the interval
of \eqref{eq:limmajor}. For modified degrees $u,t$ in
the new normalization write $\widetilde u=d_j u$,
$\widetilde t=d_j t$ in the old normalization,
multiplying the two rank coefficients in each modified
degree by $d_j$. Explicitly, keep the stage twist
$D$ and the tests $Z_b$ fixed and replace $(\lambda,w)$
by $(d_j\lambda,d_jw)$, since the old $g_D$ is $d_j$
times the new one. The same applies to $u$. The
degree of the coordinatewise maximum of the absolute
twists scales by $d_j$ too. Thus $L_{\widetilde t}=d_j L_t$
and by the maximum formula and \eqref{eq:twotilts},
\[
   H_{\widetilde u}(s)=d_jH_u(s/d_j),\qquad
   (\widetilde u*\widetilde t)(U)=d_j(u*t)(U).
\]
For $|s|\le L_{\widetilde t}+1$ we have
$|s/d_j|\le L_t+1$. Thus \eqref{eq:limmajor}
gives a majorant for $H_{\widetilde u}$ with
constant $d_j\alpha$, the same linear coefficient
and the same coefficients $c_i$ at $d_ja_i$, since
$d_j(s/d_j-a_i)_+=(s-d_ja_i)_+$. In \eqref{eq:limtilts}
each term on the right then acquires the same factor
$d_j$, in particular $H_{\widetilde t}(-d_ja_i)=d_jH_t(-a_i)$.
Dividing by $d_j$ proves the assertion after rescaling.

\paragraph{Realization.}
Use a nonprincipal ultrafilter on $j$ and the
free ring on the elements of $\mathcal B_\infty$,
using zero for any element not yet represented. Every fixed
finite ring identity and every fixed relabeling
identity holds eventually. Apply
Lemma~\ref{lem:limitmodule} to the specified
subspaces at these stages. The action factors
through $\mathcal B_\infty$ because the image
of a relation on the full space has limiting
rank zero. In particular the resulting module
is a vector space over $\overline{\Q}$, and
its specified subgroups are subspaces by the
same eventual scalar invariance. Here a generator
indexed by $b$ is interpreted at stage $j$ by its
image if $b\in\mathcal B_{F_j}$ and by zero otherwise.
These are actions of the free ring at every stage,
even though evaluation on the indexed elements need
not be additive before their fields occur. For a fixed
relation the finitely many coefficients and operators
belong to one layer. Its image on the full space is
then zero at every subsequent stage. This argument
applies separately to each relation in the same
realization. No common stage for all relations is
required.

Volumes at each fixed list of twists have
the uniform estimate \eqref{eq:condlip} on a
tail since the normalized $L_D$ is unchanged
on refinement. Take their limits and define
height by minimizing the limiting normalized
height as in \eqref{eq:limminht}. The diagonal
argument there applies, so finite sublevels are
closed, finite infima are attained and the degree
inequality \eqref{eq:bestrep} holds for every
fixed twist. The translation and diagonal volume
formulas pass because of \eqref{eq:fieldunit}
and preservation of minima. For the local sum
identity in \eqref{eq:conddeg} group the place
terms at stage $j$ by restriction to the given
field $K$. The sum of their contributions above
a given $v$ is exactly the volume with just
$D^{[v]}$ extended, by the same local sum
identity at that stage. This leaves only the
fixed finite support in $K$ in taking the limit.

For a fixed matrix $f:D\to E$, the finitely many
bounds in \eqref{eq:fits} hold on a tail by
\eqref{eq:weakdesc}. For finite-height $X,Y$ in
the source and target, choose representatives $X_j,Y_j$
attaining their limiting heights. Write $g^{(j)}$
for the normalized stage degrees, with twists extended
to the layer, and set
\[
 P_j=X_j\cap f_j^{-1}Y_j,\qquad Q_j=f_jX_j+Y_j .
\]
The stage inequality gives
\[
 g^{(j)}_D(X_j)+g^{(j)}_E(Y_j)
       \le g^{(j)}_D(P_j)+g^{(j)}_E(Q_j).
\]
Each term on the right is bounded above by its
arity times the corresponding $L_D$ or $L_E$.
Since the left side converges to $g_D(X)+g_E(Y)$,
each term on the right is also bounded below on
a set in the ultrafilter. Subtracting from the
bounded volumes gives bounded heights there. Thus
both resulting classes have finite height, and
\eqref{eq:bestrep} increases or preserves their
degrees on passing to the limit. This proves
\eqref{eq:condfibre} directly for both arguments,
without requiring the resulting representatives to
minimize height. Products of minimizing representatives
give $H(X\times Y)\le H(X)+H(Y)$. Projection to
the first factor at zero twists gives the reverse
inequality by the kernel and image bound, since the
kernel $0\times Y$ has the height of $Y$ by insertion
and deletion of zero coordinates.

For each fixed $a$ of weak bound $D$ let $G_j$ be
its stage graph. Applying the kernel and image bound
to the column $(1,a)^{\mathsf T}$ and first projection
as in \eqref{eq:dgsize} gives on a tail
\[
 0=g^{(j)}_{(0,D)}(G_j),\qquad
 0\le H_j(G_j)=V^{(j)}_{(0,D)}(G_j)
       \le L_{(0,D)}r(G_j)=L_{(0,D)} .
\]
Here $H_j,V^{(j)}$ are normalized, and the last bound
uses \eqref{eq:condlip} at zero. Thus the graph class
is retained. By \eqref{eq:bestrep} its degree is at
least zero. Applying first projection to the graph
in the limit bounds the degree above by $g_0(W)=0$.
This proves equality for every fixed bound on the
same graph. Every operator has some such bound by
admissibility and finite coefficientwise maxima.
The finite-height operations just proved extend
to the rank closure by continuity as in
Theorem~\ref{th:limmodels}.

\paragraph{Disjoint supports and maximization.}
All site actions pass termwise and all countable
unions of representative supports are countable.
The approximation argument of
Theorem~\ref{th:limmodels} gives a neutral
automorphism implementing any prescribed
permutation fixing a countable set, on any
given countable family, with graph supported off
the fixed set. Its graph and inverse are obtained
by taking limits of the stage graphs. The
neutral maps for packing use the matrix units
over $\Q$ already present. The disjoint action
requirement holds first off the union of the
representative supports by passage to the limit,
and then off any support by conjugation.

For \eqref{eq:condrank} and for the pairs of
test subspaces in \eqref{eq:limmajor}, use the disjoint
representatives of Theorem~\ref{th:limmodels}.
The same proof works here because it changes
representatives only by permutations. On any
compact interval of shifts, stage support
functions $H_{u_j}$ converge along the ultrafilter
uniformly to $H_u$. Indeed the estimates on the
normalized heights of stage maximizers there
depend just on the arities, $L_D$, the rank
coefficients and the interval. All are now fixed
on a tail. Their classes and \eqref{eq:bestrep}
give the upper bound at each shift, and minimizing
representatives of a limit maximizer give the
lower bound. The common Lipschitz estimate gives
uniformity. More explicitly, for $|\mu|\le R$ a
maximizer for $u_j$ shifted by $\mu$ has normalized
height at most $k(L_u+R)$, by comparison with zero
and \eqref{eq:condlip}. The same argument works for
$t_j$. Given \eqref{eq:limmajor} in the limit and
$\epsilon>0$, uniform convergence on $[-L_t-1,L_t+1]$
gives the stage majorant with $\alpha$ replaced by
$\alpha+\epsilon$ on a set in the ultrafilter.
For a finite-height $U$ choose representatives $U_j$
attaining its limiting height. In \eqref{eq:twotilts}
the degree then converges and the intersection ranks
converge for any representatives of the tests.
Taking limits of the stage conclusions yields
\[
 (u*t)(U)\le n(\alpha+\epsilon)+p\,t(W^n)
                         +\sum_i c_i H_t(-a_i),
\]
since the full space has height zero at every stage
and there are only finitely many knots. Letting
$\epsilon$ decrease to zero gives \eqref{eq:limtilts}. Lemma~\ref{lem:limmajor} and the
proof of Theorem~\ref{th:sloproduct} give the
assertions about products and slopes.

\paragraph{The additional families.}
At each stage choose the families in
Theorem~\ref{th:sitedgauss} simultaneously. For a fixed
site and matrix test take the class of the graphs
of the corresponding neutral projections. Do the
same for each local permutation. These classes have
height zero. The first projection of each graph is
onto and its vertical kernel is zero, since both
identities hold at each stage. Thus each class is
the graph of a map, linear over $\overline{\Q}$
by the eventual scalar action. Composition is obtained
by imposing two graph conditions on triples and
projecting away the middle coordinate. Consequently
idempotence, the group laws, commutations and
preservation of specified subspaces pass by finite
rank operations. For relations with any given kernel
it suffices to work on the tail where it is defined.
A permutation fixing the prescribed sites pointwise
fixes each representative there, hence also its
class. The same argument transports graphs between
relabeled sites. It gives the prescribed supports
without requiring them to be minimal.

For a test projection $P$ the image is neutral by
projection of its neutral graph and the kernel and
image inequality at zero twists. For each of the
fixed integer matrices $f$, including $\tau$, the
rank of $(1-P^I)fP^I$ is the limit of the corresponding
image ranks. The arities in \eqref{eq:crequest} depend
only on the test. Dividing by the fixed $|I|\,|B|$
therefore passes both inequalities of
\eqref{eq:smallrequests} with their original constants.

For each $\ell,c,t$ take the class of the steps
$q_{\ell,j}(c)(t)$ in the stage flags. These classes
are neutral, nested and supported on $\operatorname{supp}c$.
For $c\ne0$ their ranks are $\Phi(t/|c|)$ at every
stage. The rank distance between nested steps is
the difference of their ranks, so continuity and
the two endpoint limits give a flag directly.
For $c=0$ the classes are full at $t\le0$ and zero
at $t>0$. Denote the resulting flags by $q_\ell(c)$.
They have mean zero and fourth moment $3|c|^4$.
By \eqref{eq:flbounds} and stage additivity,
\[
 q_\ell(c)(s)\cap q_\ell(c')(t)
       \subseteq q_\ell(c+c')(s+t),
\]
since inclusion passes to classes. Now
\eqref{eq:alord} orders the sum below $q_\ell(c+c')$,
and equality of means gives equality as in
\S\ref{sec:r17_reconstruct}. Polarization gives the
pairing, and positive scaling passes levelwise.
The graph relations give \eqref{eq:dgcov} on every
step and all cross-family preservation assertions.
The argument applying Theorem~\ref{th:raentropy}
in \S\ref{sec:r17_reconstruct} now applies unchanged.

\paragraph{Returning to the field normalization.}
In fact the two product assertions persist when
all degrees, heights and volumes are multiplied by
any fixed $b>0$. Ranks and finite-height subspaces
are unchanged. Given modified degrees $u',t'$ in
the new units, divide their rank coefficients by $b$
in the old units, keeping twists and tests fixed.
This gives $u'=bu$, $t'=bt$, $L_{t'}=bL_t$ and
$H_{u'}(bs)=bH_u(s)$. For a majorant $h'$ in
Proposition~\ref{prop:twotilts} define on $|s|\le L_t+1$
\[
 h(s)=
 \begin{cases}
   h'(bs)/b,& |s|\le L_t,\\
   H_u(s),& |s|>L_t .
 \end{cases}
\]
This majorizes $H_u$ on the whole interval. No
continuity at the join is required. Every subdivision
of $t$ has $|\mu_j|\le L_t$ by
Lemma~\ref{lem:r15_slopes}, even for a coarse mesh.
Scaling all grid points by $b$ preserves the maximizing
subspaces because $t'(X)-bsr(X)=b(t(X)-sr(X))$.
It gives a subdivision of $t'$ with the same $p_j$,
slopes $b\mu_j$ and mesh $b\delta$. Thus if the
bound $M'$ holds at meshes below $\delta'$ in the
new units, then
\[
             \sum_j p_j h(\mu_j)
             =b^{-1}\sum_j p_j h'(b\mu_j)\le M'/b
                 \qquad(\delta<\delta'/b).
\]
Applying the proposition in the old units and
multiplying by $b$ gives the result since
$(u'*t')(U)=b(u*t)(U)$. The identities
\eqref{eq:sloproduct} and \eqref{eq:slocorner}
scale term by term. For the last assertion of
Theorem~\ref{th:sloproduct}, divide both proposed
slope bounds in \eqref{eq:slofirst} and
\eqref{eq:slosecond} by the scale factor, apply
the old inequality and multiply back. Finally
$b=d_K$ restores $d_K\partial\Delta_{K,v}=1$
by \eqref{eq:fieldunit}, preserving neutrality
and the vanishing graph degrees.
\end{proof}

This limit involves no choice of transition maps
between the modules for different number fields.
It is the operators and twists, together with
their finite relations, that are compatible on
tails. In particular the construction does not
yet allow arbitrary sequences of entries in
number fields growing with the factorial index.

\paperpart{Reductions and the idele class group}\label{part:reductions}

\section{Lengths of images and the distance at a divisor}
\label{sec:divlength}

\sectionopening{In this section, we compare images at a divisor
by taking degrees of graphs. Proposition~\ref{prop:divdistance}
gives a pseudometric and Proposition~\ref{prop:divdepth} compares
different depths. We will realize these distances by reduction
in Section~\ref{sec:reduct}.}

We assume \eqref{eq:conddeg}--\eqref{eq:condlip} with zero
error, the graph and product identities, density of the
finite-height family and continuity of the rank operations.
We use \eqref{eq:condfibre} only for permitted matrices.
These include integer matrices $f$ whenever $D_i\le E_k$
for each $f_{ki}\ne0$. The common system of
Theorem~\ref{th:allactions} supplies these hypotheses under
Hypothesis~\ref{hyp:bitprice}.

Write $A\ge0$ for a divisor, $a=\partial A$,
and repeat a single twist on each constant block of
the indicated arity. For a
matrix $f:0\to0$ put
\begin{equation}\label{eq:divlength}
     \ell_A(f;X)=-V_{(0,-A)}(J_fX),\qquad
     J_fX=\{(x,fx):x\in X\}.
\end{equation}
Thus all integer matrices are allowed. A simultaneous site
permutation on the graph and the operators preserves the length.
Block sums of maps on products give sums of
lengths, by permuting coordinates and using
additivity on products. For $X,Y$ of the same
arity and $a>0$ define
\begin{equation}\label{eq:divdist}
        q_A(X,Y)=\frac{\ell_A(+,X\times Y)}a,
      \qquad d_A(X,Y)=2q_A(X,Y)-r(X)-r(Y).
\end{equation}
In \eqref{eq:divdist} the map is $(x,y)\mapsto x+y$.
All these functions are continuous in the
subspace arguments in the original rank metric.
Indeed $J_f$ preserves ranks and intersections
by first projection, hence rank distances.
Equation~\eqref{eq:condlip} with $L_{(0,-A)}=a$
gives
\[
 |\ell_A(f;X)-\ell_A(f;Y)|\le a\operatorname{dist}(X,Y).
\]
Rank distances add on products, which gives the
remaining continuity assertions.

\subsection{Bounds from projection}\label{sec:r18_projection}
\sectionopening{In this subsection, we bound the difference between
$a\,r(fX)$ and the length of the image by a difference
of heights. Lemma~\ref{lem:divdefect} bounds even the sum
of these differences for pairwise disjoint divisors. We
apply it to addition in Proposition~\ref{prop:divdistance}.}

\begin{lem}\label{lem:divdefect}
Length is increasing in $X$ for inclusion, and
\[
           0\le\ell_A(f;X)\le a\,r(fX).
\]
If $H(X)<\infty$, we also have
\begin{equation}\label{eq:divdefect}
  a\,r(fX)-\ell_A(f;X)
   \le H(X)-H(X\cap\ker f)-H(fX).
\end{equation}
For finitely many pairwise disjoint nonnegative
divisors $A_i$, the \emph{sum} of the left sides
with $A=A_i$ satisfies the same upper bound.
Here disjoint means $A_i\wedge A_j=0$ for $i\ne j$.
\end{lem}

\begin{proof}
For finite-height subspaces use the increasing
difference of the volumes at $(0,0)$ and
$(0,-A)$ under inclusion, proved after
\eqref{eq:condfibre}. This gives monotonicity
and nonnegativity. For the upper bound use
$J_fX\subseteq X\times fX$. On the product
the difference is $a\,r(fX)$ by additivity and
translation by $-A$ on the second factor. To pass
to arbitrary $X\subseteq Y$, choose finite-height
approximations $X_j,Y_j$ and use
$X_j\cap Y_j\subseteq Y_j$. The intersections
have finite height and converge to $X\cap Y=X$.
The image ranks converge as well, since
$r(fX)=r(X)-r(X\cap\ker f)$.

For \eqref{eq:divdefect}, the graph has height
$H(X)$ by \eqref{eq:inftwist} at zero twists.
Project it to the image with twist $-A$, starting
at $(0,-A)$. The kernel is $(X\cap\ker f)\times0$.
The degree inequality is
\[
     -H(X)-\ell_A(f;X)
       \le -H(X\cap\ker f)-H(fX)-a\,r(fX).
\]
Finally \eqref{eq:conddeg} gives
$\ell_{\sum_i A_i}(f;X)=\sum_i\ell_{A_i}(f;X)$
by grouping disjoint places in a common field
of definition. Applying the single inequality
to the sum proves the last assertion.
\end{proof}

For $0\le A\le B$, comparing the volumes of $J_fX$
and $X\times fX$ at $(0,-A)$ and $(0,-B)$ gives
\begin{equation}\label{eq:divincrement}
  0\le\ell_B(f;X)-\ell_A(f;X)\le
                            \partial(B-A)r(fX).
\end{equation}
In particular the defect on the left of
\eqref{eq:divdefect} increases with $A$.

\paragraph{Uniform approximation without a height assumption.}
Write $D_A(f;X)=a\,r(fX)-\ell_A(f;X)$.
For $X\subseteq Y$ both terms increase by amounts
in $[0,a(r(Y)-r(X))]$. For the rank term this
follows by subtracting the ranks of the kernels,
and for the length it follows by monotonicity and
the preceding Lipschitz estimate. Taking the
difference and then passing through $X\cap Y$
for a general pair gives
\[
 |D_A(f;X)-D_A(f;Y)|\le a\operatorname{dist}(X,Y).
\]
Thus for any $X$ and any finite-height $Y$ in
the same power, Lemma~\ref{lem:divdefect} gives
\begin{equation}\label{eq:divuniform}
 0\le D_A(f;X)\le a\operatorname{dist}(X,Y)+H(Y).
\end{equation}
In particular $\ell_A(f;X)/a$ tends to $r(fX)$
as $a\to\infty$, uniformly over all permitted
$f:0\to0$ on this source and all such divisors.
Indeed choose $Y$ first to make the distance small,
then take $a$ large compared with $H(Y)$. This
estimate never subtracts infinite heights.

There is also a conclusion at bounded depth. Given
$\epsilon>0$, choose $Y$ with
$\operatorname{dist}(X,Y)<\epsilon/2$. In any
pairwise disjoint family of positive-degree divisors
$A_i$, the indices for which
$D_{A_i}(f;X)\ge\epsilon\partial A_i$ satisfy
\[
 \sum_{\text{such }i}\partial A_i\le 2H(Y)/\epsilon .
\]
Indeed on each finite subcollection of these indices
the corresponding defects at $Y$ are at least
$\epsilon\partial A_i/2$ and sum to at most $H(Y)$
by the lemma. Take the supremum over finite
subcollections. In particular, along any disjoint
sequence with degrees bounded below by a positive
constant the normalized defects tend to zero
for each fixed $f$.

The length has the following invariance. If $T:0\to0$ and $S:0\to0$ satisfy $STx=x$
on $X$, then
\[
              \ell_A(fS;TX)=\ell_A(f;X).
\]
Indeed on the two graphs use $(T,I)$ and $(S,I)$
acting blockwise at twists $(0,-A)$ and at
zero. When the heights are finite the degrees
are equal in each comparison, by the kernel
inequality in both directions. For general $X$
approximate it inside $\ker(ST-I)$ by intersecting
finite-height approximants with that kernel.
The same argument on the target permits replacing
$f$ by $Tf$ if $ST$ acts identically on $fX$,
now approximating inside $\ker((ST-I)f)$.

\subsection{Submodularity for a finite family of images}\label{sec:r18_submodularity}
\sectionopening{In this subsection, we prove \eqref{eq:divsubmod} by
supermodularity of degree. Applying it to three identity
maps gives the triangle inequality in
Proposition~\ref{prop:divdistance}.}

For a finite family of maps $f_i:0\to0$ to a common target
and subspaces $X_i$ of the respective sources put
\[
       L(B)=\ell_A\left((x_i)\longmapsto
             \sum_{i\in B} f_i x_i\,\bigg\vert\,
                            \prod_{i\in B} X_i\right),
\]
where the vertical bar specifies the domain
and $L(\varnothing)=0$. This function is
increasing and satisfies
\begin{equation}\label{eq:divsubmod}
       L(B)+L(C)\ge L(B\cup C)+L(B\cap C).
\end{equation}

For each subset $B$ use the same ambient product, taking
the zero subspace in all positions outside $B$. This leaves
the length unchanged by the preceding invariance, applied
to the coordinate inclusion and projection. Use the common
graph map $J:(x_i)\mapsto((x_i),\sum_i f_i x_i)$.
The resulting products have intersections and
sums corresponding to intersection and union
of index sets. The same holds for their images
under $J$, by injectivity. Monotonicity follows
as before. For $X_i$ of finite height the degree
at $(0,-A)$ of the graph for $B$ is exactly
\[
                     -\sum_{i\in B}H(X_i)-L(B).
\]
The height sum counts each index with the same
multiplicity in $(B,C)$ and in $(B\cup C,B\cap C)$.
Substitution into the supermodular degree inequality
therefore gives \eqref{eq:divsubmod}, with the sign
reversed by the minus sign on $L$. For arbitrary
$X_i$ take finite-height approximants $X_{i,j}$.
The error for each subset is at most
$a\sum_i\operatorname{dist}(X_i,X_{i,j})$ by
the length estimate after \eqref{eq:divdist}.
This tends to zero simultaneously for all subsets.

\begin{prop}\label{prop:divdistance}
For $a>0$ the function $d_A$ is a pseudometric,
invariant under site permutations and additive
on products. It satisfies
\begin{equation}\label{eq:divdistbound}
    |r(X)-r(Y)|\le d_A(X,Y)\le\operatorname{dist}(X,Y).
\end{equation}
It agrees with $\operatorname{dist}$ on the
neutral family. For $X,Y$ of finite height,
\begin{equation}\label{eq:divdistloss}
 \begin{split}
 \frac a2\big(\operatorname{dist}(X,Y)-d_A(X,Y)\big)
 \le {}& H(X)+H(Y)\\
       &{}-H(X\cap Y)-H(X+Y).
 \end{split}
\end{equation}
This bound again applies to the sum of the
left sides over any finite family of disjoint
divisors of positive degree.
\end{prop}

\begin{proof}
A singleton with $f_i=I$ has length $a\,r(X_i)$,
by projection to the second coordinate from
the diagonal and the upper bound of
Lemma~\ref{lem:divdefect}. Explicitly the projection
and its inverse on that diagonal fit the twists
$(0,-A)$ and $-A$. This argument extends by
density. Consequently
\[
      \max(r(X),r(Y))\le q_A(X,Y)\le r(X+Y).
\]
This proves \eqref{eq:divdistbound}, hence
also vanishing on the diagonal. Interchanging the two
factors gives symmetry. Block additivity and site
invariance were noted after \eqref{eq:divlength}.
Take $X,Y,Z$ with identity maps and abbreviate
$L(\{i,j\})$ by $L_{ij}$, and similarly for other
subsets. The triangle inequality has the exact
decomposition
\[
 \begin{aligned}
 \frac a2\big(d_A(X,Y)+d_A(Y,Z)-d_A(X,Z)\big)
 &=L_{12}+L_{23}-L_{13}-L_2\\
 &=(L_{12}+L_{23}-L_{123}-L_2)
                         +(L_{123}-L_{13}).
 \end{aligned}
\]
Here $L_2=a\,r(Y)$. The first parenthesis is
nonnegative by \eqref{eq:divsubmod} and the second
by monotonicity. Hence equality holds exactly when
both vanish. For the last
assertions apply \eqref{eq:divdefect} to addition. Indeed
\[
 \frac a2\big(\operatorname{dist}(X,Y)-d_A(X,Y)\big)
 =a\,r(X+Y)-\ell_A(+,X\times Y).
\]
The kernel on the product is the anti-diagonal
of $X\cap Y$ and has its height by projection
and the inverse inclusion with zero twists.
The resulting upper bound is zero for neutral
$X,Y$ since all heights are nonnegative.
\end{proof}

By the triangle inequality and \eqref{eq:divdistbound},
$d_A$ is $1$-Lipschitz for the sum of the two rank
metrics. On every inclusion chain it agrees with
the rank distance, since there the upper and lower
bounds coincide.

\paragraph{Uniform recovery of rank distance.}
Let $\mathcal T$ be a nonempty totally bounded family
in the rank metric in a fixed arity. For $\epsilon>0$
take a finite nonempty list $U_1,\ldots,U_N$ of
finite-height subspaces within distance $\epsilon/8$
of which every member of $\mathcal T$ lies. Such a
list exists by taking an $\epsilon/16$-net and
approximating its members by density. Write
\[
 B_{ij}=H(U_i)+H(U_j)-H(U_i\cap U_j)-H(U_i+U_j)
 \qquad(i<j).
\]
These numbers are nonnegative by \eqref{eq:divdistloss}.
Put $E_A(X,Y)=\operatorname{dist}(X,Y)-d_A(X,Y)$.
The two Lipschitz bounds give
\[
 0\le\sup_{X,Y\in\mathcal T} E_A(X,Y)
 \le \epsilon/2+\max_{i,j}E_A(U_i,U_j)
 \le \epsilon/2+\frac{2}{a}\sum_{i<j}B_{ij}.
\]
Indeed moving both arguments introduces an error of at most
$2(\epsilon/8+\epsilon/8)$, and diagonal errors
are zero. Thus $d_A$ tends uniformly to rank
distance on $\mathcal T^2$ as $\partial A\to\infty$,
including along any ray $tA$ of positive degree.

For a pairwise disjoint family $(A_\nu)$ of
positive-degree divisors one also has
\begin{equation}\label{eq:divcompact}
 \sum_{\nu:\ \sup_{\mathcal T^2}E_{A_\nu}\ge\epsilon}
              \partial A_\nu
      \le \frac4\epsilon\sum_{i<j} B_{ij}.
\end{equation}
In fact each indicated index has a pair $i<j$
with error at least $\epsilon/2$. Charge its degree
to one such pair. For each pair the disjoint form
of \eqref{eq:divdistloss} bounds the sum of assigned
degrees by $4B_{ij}/\epsilon$, first for finite lists
and then by taking their supremum. In particular the
convergence is uniform on $\mathcal T^2$ along every
disjoint sequence whose degrees are bounded below
by a positive constant. No height bound on
$\mathcal T$ is needed.

\subsection{Changing depth}\label{sec:r18_depth}

\sectionopening{In this subsection, we prove the convexity
in Proposition~\ref{prop:divdepth} and compare the
normalizations over different fields in \eqref{eq:divscaling}.
The comparison will also apply on the scale of
Section~\ref{sec:stretch}.}

First, for twists $D,E$ of equal arity and
arbitrary $Z$,
\begin{equation}\label{eq:divvoltwist}
      |V_D(Z)-V_E(Z)|\le r(Z)\,\partial
                                  \bigvee_i|D_i-E_i|.
\end{equation}
Indeed, with $B=\bigvee_i|D_i-E_i|$ one has
$E-B\mathbf1\le D\le E+B\mathbf1$. Use monotonicity and
translation of volumes, passing by density
from finite height.

Suppose now that for every $i$ the divisors
$D_i,E_i$ are comparable, with either order
allowed at each $i$. Then
\begin{equation}\label{eq:divmeet}
    V_D(Z)+V_E(Z)\le V_{D\wedge E}(Z)+V_{D\vee E}(Z).
\end{equation}
For finite height apply the kernel inequality to
addition on $Z\times Z$ from $(D,E)$ to
$D\vee E$. Its kernel is the anti-diagonal.
This has degree $g_{D\wedge E}(Z)$, since
$x\mapsto(x,-x)$ fits from $D\wedge E$ and an
inverse on the image selects, with the appropriate
sign, a coordinate with smaller twist at each
$i$. Cancel the two copies of the height and
use density. In our field system \eqref{eq:divmeet}
even holds without comparability, by applying it
at each individual place of a common field and
adding.

\begin{prop}\label{prop:divdepth}
For $A\ge0$, $t\mapsto\ell_{tA}(f;X)$ is convex
on $[0,\infty)$. For $a>0$ and $0<s\le t$,
\[
    \frac{\ell_{sA}(f;X)}{s a}
             \le \frac{\ell_{tA}(f;X)}{t a},
         \qquad d_{sA}(X,Y)\le d_{tA}(X,Y).
\]
\end{prop}

\begin{proof}
Put $F(t)=V_{(0,-tA)}(J_fX)$. For $0\le h\le t$
use \eqref{eq:divmeet} at
\[
         D=(0,-(t+h)A),\qquad E=(-hA,-tA).
\]
The two blocks are comparable in opposite orders.
Their join is $(0,-tA)$ and their meet is
$(-hA,-(t+h)A)$. By translation the value at
$E$ is $F(t-h)-ha\,r(X)$, and the value at
the meet is $F(t)-ha\,r(X)$, since $r(J_fX)=r(X)$.
The translations therefore cancel, leaving
$F(t+h)+F(t-h)\le2F(t)$.
Continuity by \eqref{eq:divvoltwist} and dyadic
subdivision give concavity of $F$. Its negative
is the asserted length, which vanishes at zero.
The secant slopes from zero thus increase, giving
both comparisons.
\end{proof}

The change of distance with depth also has a
uniform upper bound. For $0<s\le t$ and $a>0$,
\begin{equation}\label{eq:divmodulus}
 0\le d_{tA}(X,Y)-d_{sA}(X,Y)
 \le (1-s/t)\big(\operatorname{dist}(X,Y)-d_{sA}(X,Y)\big).
\end{equation}
Indeed \eqref{eq:divincrement} for addition says that
$ta\,r(X+Y)-\ell_{tA}(+,X\times Y)$ increases with $t$.
This is $ta(\operatorname{dist}(X,Y)-d_{tA}(X,Y))/2$.
Comparing with its value at $s$ and rearranging gives
the upper bound. In particular for subspaces of arity
$k$ the increase is at most $k\log(t/s)$, since
$\operatorname{dist}(X,Y)=r(X+Y)-r(X\cap Y)\le k$
and $1-s/t\le\log(t/s)$.

In the normalization of Theorem~\ref{th:allactions}
with divisor degrees multiplied by $d_K$, the
height is $H_K=d_KH$, so $H\le H_K$ with the
same finite-height family. Lengths multiply
by $d_K$ as well, leaving $d_A$ unchanged.
Writing $d^{(K)}$ for the resulting local
distance, we obtain for every $t>0$
\begin{equation}\label{eq:divscaling}
      d_{t\mathbf1_{[K,v]}}(X,Y)
        =d_{t l_{K,v}\Delta_{K,v}}(X,Y)
        \le d^{(K)}_{t d_K\Delta_{K,v}}(X,Y).
\end{equation}
Here $0<l_{K,v}\le d_K$ by
\eqref{eq:fieldweights} over $\Q$. Thus a
single depth factor suffices for all places
of a given field, including ramified places.

\paragraph{Exact refinement over a field extension.}
For pairwise disjoint divisors $A_i\ge0$ of positive
degrees $a_i$ in a nonempty finite list, put $B=\sum_i A_i$.
Then
\[
       (\partial B)d_B(X,Y)=\sum_i a_i d_{A_i}(X,Y).
\]
Indeed the lengths for addition sum by the disjoint
volume identity in Lemma~\ref{lem:divdefect}, first
for finite-height arguments and then by continuity.
The rank terms in \eqref{eq:divdist} have total
coefficient $-\sum_i a_i=-\partial B$ on both sides.

For $F/K$ of degree $m$ and $t>0$, suppress $X,Y$
and write $h_w=h(w/v)$. Equations
\eqref{eq:fieldunit} and \eqref{eq:fieldpart} give
\begin{equation}\label{eq:divrefine}
 \begin{aligned}
 d_{t\Delta_{K,v}}
   &=\sum_{w\mid v}\frac{h_w}{m}\,
                      d_{t h_w\Delta_{F,w}},\\
 d_{t\mathbf1_{[K,v]}}
   &=\sum_{w\mid v}\frac{h_w}{m}\,
                      d_{t\mathbf1_{[F,w]}} .
 \end{aligned}
\end{equation}
For the first line the component degree is $t h_w/d_F$
out of $t/d_K$. For the second it is $t l_{F,w}/d_F$
out of $t l_{K,v}/d_K$. Both ratios are $h_w/m$.
Thus the same weights apply, but the extra factor in
the depth occurs only for the normalized divisors.
For example if there is just one place above $v$, the
first line multiplies depth by $m$ and the second
preserves it. If all $h_w=1$, both lines are ordinary
averages at unchanged depth. For general splitting,
$1\le h_w\le m$ gives the two bounds
\[
 \sum_{w\mid v}\frac{h_w}{m}d_{t\Delta_{F,w}}
 \le d_{t\Delta_{K,v}}
 \le \sum_{w\mid v}\frac{h_w}{m}d_{tm\Delta_{F,w}}
\]
by Proposition~\ref{prop:divdepth}. In a tower the
weights and depth factors compose by multiplication
of local and global degrees.

\section{A varying logarithmic scale}
\label{sec:stretch}

\sectionopening{In this section, we allow the number of indices and
the logarithms of the sizes of entries to grow at different
rates. Theorem~\ref{th:stretchexact} constructs the corresponding
system for use in Section~\ref{sec:reduct}.
Corollary~\ref{cor:strneutral} identifies the original rank
structure with a neutral family when the ratio of the scales
tends to infinity.}

We retain Hypothesis~\ref{hyp:bitprice} for the application
of Theorem~\ref{th:allactions}. Fix positive integers $e_j$
and a nonprincipal ultrafilter $\mathcal V$ on the
positive integers. On pairs $(j,n)$ put
\[
    \mathcal W=\mathcal V\otimes\mathcal U,
       \qquad b_{j,n}=m_n=n!,\qquad N_{j,n}=e_jm_n .
\]
Thus $S\in\mathcal W$ if and only if
$\{j:\{n:(j,n)\in S\}\in\mathcal U\}\in\mathcal V$. Here and below
\emph{almost all} for an ultrafilter means on a
member of it. We have $b\le N$, $b\to\infty$,
$N\le b^2$ along $\mathcal W$, since for
\emph{each} $j$ we have $e_j\le n!$ on a tail.
In particular any fixed power of $N$ is bounded
by a fixed power of $b$ there. For each fixed
$d$ and $\eta>0$ we have $N^d\le\exp(\eta N)$
eventually, by $\log N=o(N)$. Every fixed
positive integer divides $b$ eventually.

In the chart construction use the sets $[b]^I$
as before. In \eqref{eq:infadm} and
\eqref{eq:infweak} use the exponent scale $N$
and ultrafilter $\mathcal W$. The algebra and
weak-bound rules from \S\ref{sec:allactions}
apply unchanged, since $\log b=o(N)$. As before
a fixed field of definition suffices for each
kernel. Denote the new operator algebra, including
the formal permutations, by $\mathcal B^*$.

\subsection{Divisor sequences and permitted maps}\label{sec:r18_sequences}
\sectionopening{In this subsection, we define the divisors in \eqref{eq:strdiv}
and the permitted maps in \eqref{eq:strpermitted}.
Lemma~\ref{lem:strweak} shows how the weak bounds at the
new scale give such maps. This permits the degree comparison
in Theorem~\ref{th:stretchexact}.}

Use the vector lattice
\begin{equation}\label{eq:strdiv}
 \begin{split}
 \mathcal D^*
     &=\left\{(D_j)\in\mathcal D_\infty^{\mathbb N}:
        \text{ for some }C,\ \partial|D_j|\le Ce_j
                   \text{ for $\mathcal V$-almost all }j\right\},\\
 \partial^*D&=\lim_{\mathcal V}\frac{\partial D_j}{e_j},
                   \qquad \widehat A=(e_j A)_j
                         \quad(A\in\mathcal D_\infty).
 \end{split}
\end{equation}
All operations and equality in $\mathcal D^*$
are coordinatewise. Equivalently its elements
are functions on $\mathbb N\times\mathcal P$.
The triangle inequality and $|D\vee E|\le
|D|+|E|$ give closure. The degree is linear and
nonnegative on nonnegative elements. Projection
to each term preserves the vector lattice
operations and the projections together separate
the elements. The map $A\mapsto\widehat A$
preserves the vector lattice operations and
the degree.

We will require additivity of volumes for every
fixed finite disjoint splitting. Two tuples $D,E$ of
twists are disjoint when
$(\bigvee_i |D_i|)\wedge(\bigvee_k|E_k|)=0$.
On $\widehat{\mathcal D_\infty}$ this includes
\eqref{eq:conddeg} over every common field.
On general sequences no such sum over the
\emph{fixed} places of a number field is implied.
For example, with distinct rational primes $p_j$
the divisor $(e_j\Delta_{\Q,p_j})_j$ has degree
one, even though its restriction to any fixed
rational prime has degree zero. A positive divisor
supported at just one index also has degree zero.

Choose representatives of an operator and fix the first
index $j$. This gives a sequence on the original factorial
scale, called the slice at $j$. A simultaneous bound
$A$ as in \eqref{eq:infadm} on the new scale
is exactly the simultaneous bound $e_j A$ on
$\mathcal V$-almost all slices. Thus we have
operators $f_j$ on those slices, taking zero on
the exceptional set if necessary. Any two choices
agree along $\mathcal V$ by the definition
of $\mathcal W$. Use the same notation for
matrices, slicing every coefficient of each
formal permutation.

For tuples $D,E$ in $\mathcal D^*$ call $f:D\to E$
permitted if for each $\eta>0$ there is
$B\ge0$ in $\mathcal D^*$, $\partial^*B\le\eta$,
such that
\begin{equation}\label{eq:strpermitted}
      f_j:D_j\longrightarrow E_j+B_j\mathbf1
               \qquad\text{for $\mathcal V$-almost all }j .
\end{equation}
On the right use the old rule \eqref{eq:fits}.
This includes the integer matrices with ordered
twists at all nonzero entries, taking $B=0$.
For composition, choose the two error divisors $B,B'$
with degrees at most $\eta/2$ each. Translating the
second pair of twists by $B$ gives the bound $B+B'$ for
the composite. The same sum suffices for the addition
of two maps between the same twists.

\begin{lem}\label{lem:strweak}
For arbitrary twists in $\mathcal D^*$, permission is
equivalent to \eqref{eq:strpermitted} with one
$B\ge0$ of degree $\partial^*B=0$. For lists $D,E$
over $\mathcal D_\infty$ we have the sharper equivalence
\begin{equation}\label{eq:strweakequiv}
 f:D\to E\ \text{for the weak bounds on scale }N
 \quad\Longleftrightarrow\quad
 f:\widehat D\to\widehat E\ \text{is permitted}.
\end{equation}
\end{lem}

\begin{proof}
For each $k\ge1$ take an error $B^{(k)}$ of degree
at most $1/k$. On a set $S_k\in\mathcal V$ the
slice comparison holds with that error and
$\partial B^{(k)}_j/e_j\le2/k$. For each $j$ choose
the largest $k\le j$ with $j\in S_k$, putting
$B_j=B^{(k)}_j$ there and $B_j=0$ if there is no
choice. For each fixed $l$ the chosen index is
at least $l$ on $S_l\cap\{j\ge l\}$. Thus the
comparison holds on a member of $\mathcal V$ and
$\partial B_j/e_j$ tends to zero along $\mathcal V$.
This gives a single $B$ as claimed. The converse
uses this same $B$ at every accuracy.

For the forward implication in \eqref{eq:strweakequiv}
work first with one kernel, with simultaneous
bound $A$ and weak bound $C$. Choose a common
field of definition. For $\epsilon>0$ put
$B'=(A-C)\vee0$. The bound $C+\epsilon B'$
is a simultaneous bound. Indeed outside the
finite support of $B'$ the bound $A$ suffices.
On its support the thresholds are strictly above
the corresponding entries of $C$, so the weak
estimates hold simultaneously on intersecting
finitely many members of $\mathcal W$. Thus the
slices admit weak bounds $e_j(C+\epsilon B')$
for $\mathcal V$-almost all $j$. For the matrix,
use $C=E_k-D_i$ for each coefficient of a
permutation in the entry $ki$, and take $B$
to be the hat of $\epsilon$ times the sum of
the resulting $B'$ over the finite family.
It has degree at most $\eta$ for small enough
$\epsilon$. This proves \eqref{eq:strpermitted}.
The exceptional sets may depend on $\epsilon$.

Conversely take a single error of degree zero.
Fix a coefficient kernel of the entry in row $k$,
column $i$, and put $C=E_k-D_i$. Choose a fixed
number field $K$ for this kernel and the twists.
For each relevant $j$ take an extension $F_j/K$
over which $B_j$ is defined and write
$P_j=L_{F_j/K}B_j$. By \eqref{eq:weakdesc}
the slice has weak bound $e_j C+P_j$ over $K$,
since the common summand $e_j C$ pulls out of
the fibre minimum. Moreover for every $v$,
\[
 0\le (P_j)_v/e_j
 \le d_K\,\partial(\iota_K P_j)/e_j
 \le d_K\,\partial B_j/e_j
 \longrightarrow 0\quad\text{along }\mathcal V .
\]
The first upper bound uses positivity and the
second uses the degree comparison following
\eqref{eq:weakdesc}. In particular the field degree
on the right is fixed even when the $F_j$ grow.
Given $c>C_v$, for $\mathcal V$-almost all $j$ we
have $e_j c>e_j C_v+(P_j)_v$. The slice bound
then applies for $\mathcal U$-almost all $n$ at
threshold $e_j c$, with exponent $m_n e_j c=N_{j,n}c$.
This is exactly the desired weak estimate along
$\mathcal W$. Applying it to each coefficient
proves the reverse implication.
\end{proof}

The single error cannot in general be replaced by
the zero sequence. Over $\Q$ take $e_j=j$ and
the scalar kernel $2^{m_n}$ on the empty site set.
It has simultaneous bound $(\log 2)\Delta_{\Q,\infty}$
and weak bound zero on scale $N$, since its normalized
logarithmic size at infinity is $(\log 2)/j$ and all
finite sizes are at most one. On each individual
slice the normalized logarithmic size at infinity
is $\log 2$, so no slice has weak bound zero.
The constant error $B_j=(\log 2)\Delta_{\Q,\infty}$
has $\partial^*B=0$ and suffices on every slice.

\subsection{Rank limits on the new scale}\label{sec:r18_scaledlimit}
\sectionopening{In this subsection, we prove Theorem~\ref{th:stretchexact}
by dividing heights, volumes and degrees by $e_j$.
The approximation criterion \eqref{eq:strapprox}
also gives the embedding in Corollary~\ref{cor:strneutral}.}

Use a system of Theorem~\ref{th:allactions}
at each $j$. For sequences of specified subspaces
in fixed arity identify sequences at rank
distance tending to zero along $\mathcal V$.
Call a sequence $(X_j)$ approximable if for
each $\epsilon>0$ there is a finite $C$ such
that for $\mathcal V$-almost all $j$ one can
find $Z$ with
\begin{equation}\label{eq:strapprox}
        \operatorname{dist}(Z,X_j)\le\epsilon,
                  \qquad H_j(Z)/e_j\le C .
\end{equation}
Here $C$ may depend on $\epsilon$.

\begin{thm}\label{th:stretchexact}
Under Hypothesis~\ref{hyp:bitprice} there is a complete
ranked system with operators
$\mathcal B^*$ and divisors \eqref{eq:strdiv}
whose specified subspaces are precisely the
classes of approximable sequences. It has all
the assertions of Theorem~\ref{th:allactions},
using \eqref{eq:strpermitted} for degree
comparisons and the finite disjoint sum rule
above for volumes. Use $\widehat{\Delta_{K,v}}$
for the divisor of a place on this scale.
In particular \eqref{eq:divscaling} holds with
hats on both divisors.

Ranks, site actions and finite subspace
operations are computed on representatives
with the sliced operators, taking the limit
of numerical ranks. For $X=[X_j]$ we have
\begin{equation}\label{eq:strvol}
      V_D(X)=\lim_{\mathcal V}V^{\,j}_{D_j}(X_j)/e_j ,
     \qquad D\text{ any fixed list in }\mathcal D^* .
\end{equation}
For finite $C$, the inequality $H(X)\le C$
holds if and only if for every $\epsilon>0$,
\eqref{eq:strapprox} holds with bound $C+\epsilon$
on a member of $\mathcal V$. In this case there
are representatives of finite height at every
index with $H_j(X_j)/e_j\to H(X)$ along
$\mathcal V$.
\end{thm}

\begin{proof}
At index $j$ divide heights, volumes and
divisor degrees by $e_j$. By the argument of
\S\ref{sec:allactions} with $e_j$ in place of
$d_j$ the implication
\eqref{eq:limmajor}--\eqref{eq:limtilts}
is preserved by this rescaling.

\paragraph{The module, volumes and heights.}
As in Theorem~\ref{th:allactions} apply
Lemma~\ref{lem:limitmodule} to the free ring
on the elements of $\mathcal B^*$, using their slices.
All finite identities hold along $\mathcal V$
by slicing. Thus the same rank-zero argument
gives a module over $\mathcal B^*$ with the
required $\overline{\Q}$-subspaces. First
work with the whole rank limit. For each fixed
$D$, the Lipschitz constants
\[
      L^{\,j}_{D_j}=\partial\big(\bigvee_i
                       |(D_j)_i|\big)/e_j
          \ \longrightarrow\ L_D=\partial^*
                                  \big(\bigvee_i|D_i|\big)
\]
converge along $\mathcal V$. They are therefore
bounded on a member of it. By \eqref{eq:condlip}
and the value at zero this gives a well-defined
limit in \eqref{eq:strvol}, Lipschitz with
constant $L_D$. Translation, products, the
diagonal identity, \eqref{eq:divvoltwist} and
every finite disjoint splitting pass termwise.
For the last assertion, at each $j$ the finitely many
divisors have a common field of definition, which may
depend on $j$. Since disjointness holds coordinatewise,
the supports in this field are disjoint, so \eqref{eq:conddeg}
separates the contributions before passage to the limit.

In the full rank limit put
\[
 H(X)=\inf_{[Z_j]=X}\lim_{\mathcal V} H_j(Z_j)/e_j
                      \quad\text{in }[0,\infty].
\]
Lemma~\ref{lem:r14_minimum} applies because the
rank diameter is at most the arity and the cofinite
tails prove countable incompleteness. Here one can
also compute the exact distance to every height
sublevel. For $C\ge0$ finite, set
\[
 \mathcal F_C=\{Z:H(Z)\le C\},\qquad
 \rho_k(X)=\lim_{\mathcal V}
 \inf_{H_j(Z)/e_j\le C+1/k}\operatorname{dist}(X_j,Z)
                    \qquad(k\ge1).
\]
The stage sets contain zero. The functions $\rho_k$
are independent of the representative by the triangle
inequality, are $1$-Lipschitz and increase with $k$.
We claim
\begin{equation}\label{eq:strclosest}
      \min_{Z\in\mathcal F_C}\operatorname{dist}(X,Z)
                         =\sup_{k\ge1}\rho_k(X).
\end{equation}
Indeed for each $Z\in\mathcal F_C$ and each $k$,
some representative has limiting normalized height
strictly below $C+1/k$. It bounds $\rho_k(X)$ from
above by $\operatorname{dist}(X,Z)$.

Conversely put $r_*=\sup_k\rho_k(X)$. For each $k$
there is a set $S_k\in\mathcal V$ on which one can
choose a stage subspace of normalized height at most
$C+1/k$ and distance at most $r_*+1/k$ from $X_j$.
Indeed first bound the stage infimum by $r_*+1/(2k)$,
then approximate it within $1/(2k)$. At index $j$
use such a choice $Z_j$ for the largest $k\le j$
with $j\in S_k$, or zero when none exists.
On $S_l\cap\{j\ge l\}$ the selected index is at
least $l$, so $Z=[Z_j]$ has $H(Z)\le C$ and
$\operatorname{dist}(X,Z)\le r_*$. This proves
\eqref{eq:strclosest}, including attainment, without
compactness of the stage sublevels.

In particular $\mathcal F_C$ is the zero set of the
supremum in \eqref{eq:strclosest} and hence closed.
The criterion in the theorem is exactly the vanishing
of this supremum. In one direction take
$\epsilon\downarrow0$ with $\epsilon<1/k$ for each
fixed $k$. In the other use the preceding choices
with $r_*=0$ and $1/k<\epsilon$. For $C=H(X)<\infty$
the selected $Z_j$ have finite height everywhere,
represent $X$, and their limiting normalized height
equals $C$ by the defining infimum. For $C<0$ both
sides of the criterion are false.

Finally the retained family is
$\overline{\bigcup_{C\ge0}\mathcal F_C}$.
Indeed \eqref{eq:strapprox} gives a class at distance
at most $\epsilon$ and height at most the corresponding
$C$ by choosing the indicated approximants and zero
elsewhere. Conversely choose a finite-height class
at distance less than $\epsilon/2$ and use its
minimizing representative. On a member of $\mathcal V$
its normalized height is bounded by its limiting height
plus one and its distance from $X_j$ is below
$\epsilon$. This proves the claimed characterization
of approximability, including independence of the
representative. The family is complete as a closed
subset of the complete rank limit.

\paragraph{The degree comparison.}
For $f:D\to E$ permitted and finite-height
$X,Y$, take representatives attaining their
heights. Use the single error $B$ of degree zero
from Lemma~\ref{lem:strweak} and the comparison
\eqref{eq:condfibre} on the set in
\eqref{eq:strpermitted} with the increased
target twist. All quantities below are normalized.
On a member of $\mathcal V$ the two degrees on the
right are bounded above by the volume estimates and
their sum is bounded below by the sum of the two
degrees on the left. Consequently both degrees on the
right are bounded below there. The corresponding heights
are bounded above, giving two classes of finite height. With $B$
as in \eqref{eq:strpermitted}, minimization
of heights and \eqref{eq:strvol} give
\[
   g_D(X)+g_{E+B\mathbf1}(Y)
        \le g_D(X\cap f^{-1}Y)+g_{E+B\mathbf1}(fX+Y).
\]
The excess allowed on the right after removing
the two translations is
$\partial^* B\, (r(fX+Y)-r(Y))=0$. This proves
\eqref{eq:condfibre} for the original twists.

Every fixed matrix admits some comparison
$0\to \widehat C$ by taking common majorants
and Lemma~\ref{lem:strweak}. For a finite-height
$X$ take $Y=0$ in the comparison to obtain finite
height of $fX$ and $X\cap\ker f$. Taking the
whole source for $X$ gives finite height of
$f^{-1}Y$ for every finite-height $Y$. Taking
$f=1$ at zero twists gives closure under sums
and intersections. In particular graph formation
is available by applying the column $(1,f)^{\mathsf T}$
to the source.
Products have finite height at most the sum
by taking product representatives. The reverse
bound follows by projecting a product onto
one factor in the degree inequality and
identifying the kernel with the other factor
by coordinate maps in both directions.
Continuity of the rank operations gives closure
on the entire retained family. This proves
all the required height and volume properties.
In particular a stretched chart with weak
bound $D$ has its graph represented by the
slice graphs and of degree zero for twists
$(0,\widehat{\iota_K D})$, by
Lemma~\ref{lem:strweak} and the graph identity.
All the chart equations hold by entrywise
slicing and remain compatible under field
embeddings.

\paragraph{Site actions, matrix tests and modified degrees.}
Every sequence has a common countable support by
taking a countable union. Thus the permutation
actions, the disjoint action requirement, the
neutral automorphisms for countably many
prescriptions and the choice of representatives
on disjoint supports work exactly as in
Theorems~\ref{th:limmodels} and~\ref{th:allactions}.
More explicitly let two groups of tests have disjoint
countable supports $S,T$ in the limit. Choose disjoint
countably infinite sets $S',T'$ outside $S\cup T$.
For the first group take the union $C$ of its
representative supports over all stages and tests
in this group, here a finite or countable list.
Fix $S$ pointwise and inject $C\setminus S$ into $S'$.
This extends to a permutation because both complements
have cardinality $|\R|$. Use this one permutation at
every stage. It fixes each limiting class and preserves
every normalized height. Treat the second group
independently using $T,T'$. The new stage supports
are disjoint. Taking ranks of repeated intersections
gives \eqref{eq:condrank}. For modified degrees we move
only the tests. Intersections with an unchanged target
still represent the same limiting intersections by
rank continuity.
Packing is available from the same rational
matrix units as before, since $b=m_n$. The
simultaneous test projections and Gaussian
flags pass as in Theorem~\ref{th:allactions}.
Their height zero is preserved by division by
$e_j$, their laws and all finite graph identities
are unchanged, and the same uniform fourth moment
and rank estimates apply.

In the comparison \eqref{eq:limmajor} use the
twists at index $j$ from the given sequences and
disjoint representatives for the test subspaces. The
numbers $L_{t_j}$ in the rescaled units converge
to $L_t$, since the degree of the maximum of
the absolute values of the twists converges,
and the rank coefficients are fixed. The proof
of Theorem~\ref{th:limmodels} gives uniform
convergence of $H_{u_j}$ to $H_u$ along
$\mathcal V$ on compact intervals. Indeed the
rescaled heights of maximizers at bounded shifts
are bounded on a member of $\mathcal V$ by the
arity and volume estimates, so their classes
are retained. Minimization of height gives the
upper bound for the limiting maximum, and
representatives attaining the height of a limit
maximizer give the lower bound. The same holds
for $t$.

Write $P$ for the right side of
\eqref{eq:limmajor}, viewed on the real line,
and let $k$ be the arity of $u$. Projecting
$[-L_{t_j}-1,L_{t_j}+1]$ onto $[-L_t-1,L_t+1]$
moves a point $\mu$ by at most $|L_{t_j}-L_t|$.
If $\nu$ is the projected point then
\[
 H_u(\mu)\le H_u(\nu)+k|\mu-\nu|
 \le P(\mu)+\Big(k+|p|+\sum_i c_i\Big)|\mu-\nu|.
\]
Here each positive part has Lipschitz constant one.
For $|L_{t_j}-L_t|\le1$ the moving interval is
contained in $[-L_t-2,L_t+2]$. Thus a sufficient
increase in the constant $\alpha$ at stage $j$ is
\[
      \sup_{|\mu|\le L_t+2}|H_{u_j}(\mu)-H_u(\mu)|
       +\left(k+|p|+\sum_i c_i\right)|L_{t_j}-L_t|
\]
for $\mathcal V$-almost all $j$. This error
tends to zero. Apply \eqref{eq:limtilts} with
that error and representatives attaining the
height of the target. The only additional term
on the right is the error times the fixed arity
of $t$. All its terms now pass
to the limit by \eqref{eq:strvol}, convergence
of the ranks and convergence at the finitely
many knots. Lemma~\ref{lem:limmajor} and
the proof of Theorem~\ref{th:sloproduct}
give the comparisons for modified degrees and slopes.
Finally \S\ref{sec:divlength} applies, and
the hat operation preserves both
\eqref{eq:fieldunit} and \eqref{eq:fieldpart}.
\end{proof}

\paragraph{Distances on varying slices.}
Let $A=(A_j)\in\mathcal D^*$ be nonnegative with
$a=\partial^*A>0$. For any retained pair $X=[X_j]$,
$Y=[Y_j]$ of equal arity we have
\begin{equation}\label{eq:strdist}
 d_A(X,Y)=\lim_{\mathcal V}d^{\,j}_{A_j}(X_j,Y_j),
\end{equation}
where the superscript denotes the original system
at $j$. The right side may be set to zero wherever
$\partial A_j=0$, since $\partial A_j/e_j>a/2$
on a member of $\mathcal V$. Indeed the graph of
addition on the product is computed on representatives.
By \eqref{eq:strvol} its length is the limit of the
slice lengths divided by $e_j$. Dividing by the
limit of $\partial A_j/e_j$ and using convergence
of ranks gives \eqref{eq:strdist}. This does not
require minimizing representatives.

\begin{cor}\label{cor:strneutral}
Suppose $e_j\to\infty$ along $\mathcal V$, and
use the same system at every index. The constant
sequences give an isometric embedding of the
entire original rank structure into the neutral
family of the stretched system, respecting
the finite operations and site actions. The
original operators act by their constant slices.
All the distances $d_A$ of positive degree
on this embedded structure are the original
rank distance.
\end{cor}

\begin{proof}
For $H(X)<\infty$ the rescaled heights of its
constant representatives tend to zero. For
arbitrary $X$ approximate in rank by finite-height
subspaces. The constant sequence is approximable,
and has height zero by closedness. Rank
isometry and compatibility of the subspace
operations follow at once on representatives.
An original simultaneous bound $C$ gives the
stretched simultaneous bound $C\vee0$ on
constant slices, and also every positive
multiple of $C\vee0$ since $e_j\to\infty$.
In particular the constant slices have weak
bound zero. Equality and composition of their
operators are computed in the original systems.
Apply Proposition~\ref{prop:divdistance} to
the neutral image. Equivalently, for every $A$
as in \eqref{eq:strdist}, $\partial A_j$ tends
to infinity along $\mathcal V$ because
$\partial A_j/e_j\to a>0$. The uniform recovery
argument of \S\ref{sec:r18_submodularity} gives
the same rank distance in \eqref{eq:strdist},
uniformly on each totally bounded family of
original subspaces.
\end{proof}

If the positive integers $e_j$
do not tend to infinity along $\mathcal V$, a finite
set of values occurs on a member of $\mathcal V$,
so exactly one value $b$ occurs on such a member.
With a common original system write $\bar X$ for
the class of the constant sequence. These classes
are still approximable by density and $e_j\ge1$.
In this case, for every original $X$ and every
$D\ge0$ of positive degree,
\[
       H(\bar X)=H_{\rm orig}(X)/b,\qquad
       d_{\widehat D}(\bar X,\bar Y)=d^{\rm orig}_{bD}(X,Y).
\]
Indeed any representative of $\bar X$ converges
in rank along $\mathcal V$ to $X$. If its limiting
original height were strictly below $H_{\rm orig}(X)$,
a finite closed height sublevel excluding $X$ would
contain the representative on a member of $\mathcal V$,
which is impossible. The constant representative
attains the reverse bound, including for infinite
height. The distance formula follows from
\eqref{eq:strdist} on the set where $e_j=b$.

For later simultaneous choices, if $T_1,T_2,\ldots$
are any countably many finite thresholds, one
may use
\[
       e_j=j!\left(1+\left\lceil
                           \max(0,T_1,\ldots,T_j)\right\rceil\right).
\]
Each threshold is eventually exceeded and each
fixed positive integer eventually divides $e_j$.
All the preceding proofs allow this choice, no
matter how fast the thresholds grow.

\section{Reduction at finite depth by two twists}
\label{sec:reduct}

\sectionopening{In this section, we realize the lengths of
Section~\ref{sec:divlength} as ranks in Theorem~\ref{th:redtwist}.
Following \emph{constantterm}, we use presentations with
two possible twists. Corollary~\ref{cor:redmixed} computes
the effect of a disjoint factor on the distance, and
Section~\ref{sec:redmaps} studies the reduction of maps.}

Retain Hypothesis~\ref{hyp:bitprice}. Work in the system
of Theorem~\ref{th:allactions} or Theorem~\ref{th:stretchexact},
writing $\partial$ for the current divisor degree. We
may also multiply degrees, volumes and heights
by the same positive constant. Fix $A\ge0$ with
$a=\partial A>0$. In this section matrices of
\emph{scalars} have entries in $\overline{\Q}$.
All fit from zero twists to zero twists. More
generally we can use such a matrix from $D$
to $E$ if $D_i\le E_k$ at all nonzero entries
$ki$. We will use this sufficient condition
for the matrices in the presentations.

For a collection of specified subspaces in a
ranked vector space, its \emph{generated family}
is the smallest family containing them, zero
and the full spaces, closed under products,
sums, intersections, scalar matrix images
and inverse images, and rank limits. For a
set $S$ of sites, being supported in $S$
means having some countable support contained
in $S$. Our theorem concerns a reduction
$\rho$ on the specified subspaces. No map on
individual vectors is required.

\begin{thm}\label{th:redtwist}
There are a complete ranked vector space $W_A$
over $\overline{\Q}$ with ranks $r_A$ and a
map $\rho$ on specified subspaces of $W$ to
specified subspaces of $W_A$ in the same arities
with the following properties.
\begin{enumerate}
\item The map preserves order, ranks, zero, full
spaces and products. For scalar matrices $f$,
\begin{equation}\label{eq:redtwist}
        f\rho X\subseteq\rho(fX),\qquad
              a\,r_A(f\rho X)=\ell_A(f;X).
\end{equation}
Consequently
$\operatorname{dist}(\rho X,\rho Y)=d_A(X,Y)$.
\item Site permutations act on the specified
subspaces by rank-preserving automorphisms of
these operations, compatibly with $\rho$.
For $Z$ in the family generated by all $\rho X$
with $X$ supported in $S$, and any $Y$ supported
in the complement,
\begin{equation}\label{eq:redmixed}
               r_A(Z\boxtimes\rho Y)=r_A(Z)\,r(Y).
\end{equation}
In particular for $X,Y$ with disjoint supports,
\[
            \rho(X\boxtimes Y)=\rho X\boxtimes\rho Y .
\]
\end{enumerate}
The target can be taken to be generated by
the $\rho X$. In \eqref{eq:redmixed} the second
factor must in general be a direct image under
$\rho$, even for disjoint supports.
\end{thm}

\subsection{Subspaces defined by presentations}\label{sec:r18_presentation}
\sectionopening{In this subsection, we realize presentations as subspaces
of powers of a single vector space. The inclusion criterion
\eqref{eq:redwitness} will make the rank in \eqref{eq:redrankP}
independent of the presentation.}

We first work with subspaces of finite height.
A pair $(X,D)$ consists of such an $X\subseteq
W^k$ and a tuple $D$ of $k$ twists, each either
$0$ or $-A$. For $C=(T,F)$ another pair write
$\mathcal L_C(X,D)$ for restrictions to $T$
of scalar matrices $S$ satisfying
\[
         ST\subseteq X,\qquad
         F_i\le D_j \quad\text{whenever }S_{ji}\ne0 .
\]

This is a vector space, and these maps compose,
since every nonzero entry of a composite has
a nonzero contributing product. Put
\[
         M_C=\mathcal L_C(W,0)/\mathcal L_C(W,-A),
            \qquad M=\bigoplus_C M_C .
\]
There is only a set of pairs, using initial
segments of the positive integers as coordinates.
To describe the quotient explicitly let $l$ be the
arity of $T$, put $I_-=\{i:F_i=-A\}$ and write
\[
 N_T=\{u\in\overline{\Q}^{1\times l}:T\subseteq\ker u\},
 \qquad R_-=\{u\in\overline{\Q}^{1\times l}:
                          u_i=0\text{ for }i\notin I_-\}.
\]
Restriction of rows to $T$ induces an isomorphism
\begin{equation}\label{eq:redrows}
 M_C\simeq\overline{\Q}^{1\times l}/(N_T+R_-).
\end{equation}
Indeed every row fits into twist zero. Since
$A\ge0$ and $\partial A>0$, a row fits into
$-A$ precisely when it belongs to $R_-$. A row
agrees on $T$ with such a row exactly when their
difference belongs to $N_T$. Thus $M_C$ is finite
dimensional even when $T$ is infinite dimensional.
For example if $T$ is the diagonal in $W^2$ and
$F=(0,-A)$, then $M_C=0$ because the first coordinate
agrees on $T$ with the second. Simply deleting the
second coordinate would miss this relation.

A presentation $P=(X,D,f)$ with $f$ a scalar
matrix of size $m\times k$ specifies a subspace of $M^m$.
In the $C$-component take the image
of $\mathcal L_C(X,D)$ by $S\mapsto fS$ followed
by passage to $M_C^m$. Take the direct sum of
these images and denote it also by $P$. The map
is defined because $f$ fits from $D$ to zero,
and changing the matrix for a given restriction
does not change its composite on $T$. In particular
only the positions of the negative twists matter
to the construction of $M$ and its presented subspaces.
For fixed $W$ and fixed finite-height family, replacing
$A$ by another nonnegative divisor of positive degree
and matching these positions preserves all the
allowed matrix patterns and all the quotients
\eqref{eq:redrows}. The numerical rank introduced
below can still depend on $A$.

For $Q=(Y,E,g)$ with the same target arity we
obtain a precise inclusion criterion
\begin{equation}\label{eq:redwitness}
  P\subseteq Q\quad\Longleftrightarrow\quad
  \begin{cases}
   \text{there is }S\in\mathcal L_{(X,D)}(Y,E)\\
   \text{with }f|_X-gS\in
              \mathcal L_{(X,D)}(W^m,-A).
  \end{cases}
\end{equation}
Indeed the identity on $X$ gives a tuple in the
$(X,D)$-component of $P$ represented by $f|_X$.
If $P\subseteq Q$, that tuple lifts through $g$
by some $S$ as displayed. Equality of the two
tuples means that each difference row agrees on
$X$ with a row fitting into $-A$, by
\eqref{eq:redrows}. Stacking the latter rows gives
the required correction. Conversely any tuple in
the $C$-component of $P$ is represented by $fR$
with $R\in\mathcal L_C(X,D)$. Then $SR$ lifts into
$(Y,E)$ and $(f|_X-gS)R$ fits into the constant
twist $-A$ by composition, proving inclusion on
every component. This criterion concerns actual
subspaces of $M^m$, before identification at rank
distance zero. The correction
$f|_X-gS$ must admit a representative whose target twist
is $-A$ in each coordinate. An arbitrary correction on
$X$ need not do so.

Zero and the full space have presentations with zero
domain and with $(W^m,0,I)$, respectively. Products of
presentations use products of domains,
concatenated twists and direct sums of the matrices.
Scalar matrix images use postcomposition, so a sum
uses the map $(x,y)\mapsto fx+gy$ on $X\times Y$.
For the intersection take
\begin{equation}\label{eq:redmeet}
 \begin{gathered}
    U=\{(x,y,z):x\in X,\ y\in Y,\ z=fx-gy\},\\
            (U,(D,E,-A),(x,y,z)\mapsto fx).
 \end{gathered}
\end{equation}
In detail, two lifts $R:T\to X$ and $S:T\to Y$
represent the same tuple precisely when there is
a matrix $H$ fitting from $F$ to $-A$ such that
$Ht=fRt-gSt$ for every $t\in T$. Stacking
$R,S,H$ then gives a lift to $U$ at the displayed
twists. Conversely the three blocks of such a
lift give the two representatives and their
correction. The equality for $H$ is required
only on $T$. For the inverse image of $Q$
under a scalar matrix $f$, take $X$ full
with twist zero in this display and project onto
$x$. An arbitrary element of $M_C^k$ has a
representative of twist zero, so this gives
the exact inverse image. All these statements
hold componentwise and hence on the direct
sums, since only finitely many components
are used for each tuple. The new domains have
finite height by closure under scalar matrices
and the lattice operations. In particular $U$
is a graph over $X\times Y$ at zero twists, so
$H(U)<\infty$. We do not require the map
$(f,-g)$ to fit from $(D,E)$ into $-A$.

The component description also realizes site
permutations on $M$ itself. For a permutation
$\sigma$ we have $N_{\sigma T}=N_T$, since
the condition $uT=0$ is invariant under relabeling
for scalar $u$. Thus the identity on rows induces
an isomorphism $M_{(T,F)}\to M_{(\sigma T,F)}$.
Their direct sum defines an action, since these
identifications compose. It sends $P$ to
$(\sigma X,D,f)$ because $ST\subseteq X$ is
equivalent to $S(\sigma T)\subseteq\sigma X$.
In particular every support of $X$ supports the
presented subspace. This action on the initial
direct sum will only be needed on subspaces
after passage to rank classes.

\subsection{The rank of a presentation}\label{sec:r18_rank}
\sectionopening{In this subsection, we show that \eqref{eq:redrankP}
depends only on the subspace of $M^m$ and satisfies
rank-nullity and modularity. These are the identities
needed for Lemma~\ref{lem:limitmodule}.}

Set
\begin{equation}\label{eq:redrankP}
             \lambda(P)=g_D(X)-g_{(D,-A)}(J_fX).
\end{equation}
The first term is $g_{(D,0)}(J_fX)$ since the
block column $x\mapsto(x,fx)$
fits from $D$ to $(D,0)$ and first projection
fits back. Here each $D_i\le0$. Thus $\lambda(P)$ is nonnegative
and increases on enlarging $X$ with $D,f$ fixed,
by the increasing volume difference after
\eqref{eq:condfibre}. It adds on products.

Suppose $P\subseteq Q$. Choose matrices
representing $S$ and $h=f|_X-gS$ from
\eqref{eq:redwitness}. On the graph used to
compute $\lambda(P+Q)$ in the sum presentation
make the change
\[
              (x,y,z)\longmapsto (x,y+Sx,z-hx).
\]
Both directions fit at $(D,E,-A)$ because the
inverse replaces $S,h$ by $-S,-h$. For $z=fx+gy$
one has $z-hx=g(y+Sx)$ and $y+Sx\in Y$.
Conversely given $x\in X$ and $y'\in Y$, use
$y=y'-Sx$ to recover a preimage of $(x,y',gy')$.
Thus the new graph is $X\times J_gY$. Applying
the kernel inequality to the two inverse maps
gives equality of graph degrees. The value on
the sum presentation is therefore
\[
 g_D(X)+g_E(Y)-\big(g_D(X)+g_{(E,-A)}(J_gY)\big)
       =\lambda(Q).
\]
This computation compares the displayed presentations
before we know independence of presentation. Using
$X\times0\subseteq X\times Y$ in the same sum
presentation gives $\lambda(P)\le\lambda(Q)$.
Indeed the zero factor contributes degree zero.
Applying this in both directions shows that
$\lambda$ depends only on the specified subspace.
In this proof all matrix equalities for $h$
are needed only on $X$.

The zero presentation has value zero. Let $T$ be
any rectangular scalar matrix with $m$ columns.
Present $P\cap\ker T$ by $J_{Tf}X$ with twists
$(D,-A)$ and map $(x,Tfx)\mapsto fx$. Indeed a
lift $R$ of an argument represents an element killed
by $T$ precisely when $TfR$ admits a representative
at twist $-A$ on the testing subspace. Adjoining
that representative gives the extra graph coordinate,
and projection recovers the original lift. In the
sum below the term $g_{(D,-A)}(J_{Tf}X)$ occurs
with opposite signs, so
\[
 \begin{split}
   \lambda(TP)+\lambda(P\cap\ker T)
        &=g_D(X)-g_{(D,-A,-A)}
                         \big(\{(x,Tfx,fx):x\in X\}\big)\\
        &=\lambda(P).
 \end{split}
\]
The second equality drops the $Tfx$ coordinate
since it can be restored from $fx$ at the same
twist. This gives rank-nullity. In particular a map
injective on $P$ preserves its value. Apply this
to the anti-diagonal embedding of $P\cap Q$,
whose image is the kernel of addition on $P\times Q$.
Rank-nullity for addition and product additivity give
\[
       \lambda(P)+\lambda(Q)=\lambda(P+Q)+\lambda(P\cap Q).
\]

\paragraph{Dependence on the depth.}
Fix the positions with negative twist and write $B$
for projection onto these coordinates, using the
zero map if there are none. Write $Gx=(Bx,fx)$.
For each $A$ the value in \eqref{eq:redrankP} satisfies
\begin{equation}\label{eq:redincrement}
       \lambda_A(P)=\ell_A(G;X)-\ell_A(B;X).
\end{equation}
Indeed $x\mapsto(x,Bx)$ takes $X$ at $D$ to
$J_BX$ at $(0,-A)$. It fits because $B$ depends
only on negative coordinates. An inverse on the image
recovers those coordinates from the second block and
the others from the first. Thus $g_D(X)$ equals
$g_{(0,-A)}(J_BX)$. Keeping the additional $fx$
coordinate at $-A$ throughout gives
$g_{(D,-A)}(J_fX)=g_{(0,-A,-A)}(J_GX)$.
At zero twists both graphs have height $H(X)$,
so subtraction proves the formula.

By rank-nullity for projection $GX\to BX$,
$r(GX)-r(BX)=r(f(X\cap\ker B))$. Hence
\begin{equation}\label{eq:reddeptherror}
 \left|\frac{\lambda_A(P)}a-r(f(X\cap\ker B))\right|
                      \le \frac{H(X)}a .
\end{equation}
Indeed the signed error multiplied by $a$ is
$D_A(B;X)-D_A(G;X)$ in the notation of
\S\ref{sec:r18_projection}. Both defects lie in
$[0,H(X)]$ by Lemma~\ref{lem:divdefect}. Thus for
neutral $X$ there is equality of the two ranks at
every positive degree. For general finite-height
$X$ the normalized ranks converge to the displayed
image rank as $a\to\infty$, uniformly in the scalar
matrix and the choice of negative coordinates.

\subsection{Completion and specialization}\label{sec:r18_completion}
\sectionopening{In this subsection, we normalize the rank and complete the
family of presentations. Formula~\eqref{eq:redgen} gives
generation by direct images and \eqref{eq:redtwist}
gives continuity of reduction.}

For $P=(X,0,I)$ formula \eqref{eq:redrankP}
gives $\lambda(P)=a\,r(X)$ by the diagonal
calculation of Proposition~\ref{prop:divdistance}.
Thus $\lambda/a$ is normalized on the full
space, and vanishes on zero by taking a zero
domain. We have proved the hypotheses of
Lemma~\ref{lem:limitmodule} before separation
and completeness. Apply it to the constant
family of these vector spaces with any
nonprincipal ultrafilter on the positive integers.
Take in the result the rank closure of the
diagonal classes of the presentations. This is
a complete family. Indeed the constant classes
have pseudodistance before separation
\[
 \frac{\lambda(P+Q)-\lambda(P\cap Q)}a ,
\]
and their images in the realization have precisely
this distance. Each scalar matrix image or inverse
image is nonexpanding, as are sum and intersection
in each argument, by the rank comparisons in
Lemma~\ref{lem:limitmodule}. Products add distances.
Thus these operations descend through distance zero
and preserve the closure. The rank is $1$-Lipschitz
and extends from $\lambda/a$ on the constant classes.
In particular the resulting ranked family up to
isometry is independent of the auxiliary ultrafilter,
since the identification on the dense classes extends
uniquely in both directions.
We denote it by $W_A$, using the same notation
for a presentation and its resulting class.

\begin{prop}\label{prop:c79}
Write $[P]$ for the class of a presentation in $W_A$.
For presentations of equal arity,
\begin{equation}\label{eq:c79order}
 [P]\subseteq[Q]\quad\Longleftrightarrow\quad
 \lambda(P+Q)=\lambda(Q)
 \quad\Longleftrightarrow\quad
 \lambda(P\cap Q)=\lambda(P).
\end{equation}
If $[P_i]\to U$ and $[Q_i]\to V$ in rank distance, then
$U\subseteq V$ exactly when
$\lambda(P_i+Q_i)-\lambda(Q_i)\to0$.
In general inclusion of classes need not admit a representation
as in \eqref{eq:redwitness}.
\end{prop}
\begin{proof}
The distance between the nested spaces $[Q]$ and
$[P]+[Q]$ is their rank difference
$(\lambda(P+Q)-\lambda(Q))/a$. It vanishes precisely for
inclusion by separation. Modularity gives the other test.
For sequences use continuity of addition and distance.

For the last assertion work at the factorial scale with the
two by two matrix units of \S\ref{sec:r15_actions}. Write
$U_i=E_{ii}W$ for $i=1,2$. They have rank $1/2$ and intersect
in zero. Set
\[
 X=\{(x,E_{21}x):x\in U_1\},\qquad
 D=(0,-A),\qquad f(x,y)=x,\qquad P=(X,D,f).
\]
The matrix units have weak bound zero. Applying the
kernel and image inequality to $E_{11}$ on $W$
gives $H(U_1)=0$ by nonnegativity. The graph
identity for $E_{21}$ at zero twists then gives
$H(X)=0$. In the component
$C=(X,D)$ the identity lift gives the class of $f|_X$.
A scalar row from $D$ to $-A$ must have first entry zero
since $a>0$. If the class vanished, we would have
$x=cE_{21}x$ on $U_1$ for some scalar $c$, impossible since
the two sides belong to disjoint summands and $U_1\ne0$.
Thus $P$ is nonzero in $M$. In fact
\eqref{eq:redrows} has $N_X=0$ here, since
$E_{21}$ is injective on $U_1$ and its image is
disjoint from $U_1$. The quotient leaves one
scalar dimension in this component.

On the other hand, the map
$(x,y)\mapsto(x,y,E_{12}y)$ carries $X$ onto $J_fX$
since $E_{12}E_{21}x=x$ on $U_1$. It fits from $D$ to
$(D,-A)$ because the second and last twists coincide.
The inverse projection fits as well. The two degree
inequalities give equality, hence $\lambda(P)=0$ and
$[P]=0$. Here the degree comparison allows the operator
$E_{12}$, whereas the criterion uses scalar rows over
$\overline{\Q}$. Taking $Q=0$ proves the assertion.
\end{proof}

The completed family is generated by the
\[
                      \rho X=(X,0,I)
                             \qquad(H(X)<\infty).
\]
In fact for $P=(X,D,f)$ let $B$ be the coordinate
projection onto the coordinates with twist $-A$.
Then
\begin{equation}\label{eq:redgen}
                    P=f(\rho X\cap\ker B).
\end{equation}
In each component an element of $\rho X$ has
a lift into $X$ with all twists zero. Its $B$
coordinates vanish in the component quotient
exactly if their maps on the subspace $T$ of $C=(T,F)$
can also be represented with twist $-A$.
Use those representatives on these coordinates,
keeping the others unchanged. The restricted
map into $X$ is unchanged, giving precisely
a lift at $D$. This proves \eqref{eq:redgen}
before completion and hence afterwards. Every limit of
presentation classes is therefore in the generated family by
rank closure. Conversely the completed family contains the
displayed generators and is closed under all these operations.

For $X$ of finite height the presentations show directly
that $\rho$ preserves order, zero, full spaces and products.
The inclusion
in \eqref{eq:redtwist} follows by lifting
and composing with $f$. The rank identity follows
from \eqref{eq:redrankP} with $D=0$ since
$H(J_fX)=H(X)$. Apply the formula to addition
on $X\times Y$. Using modularity gives
\[
        \operatorname{dist}(\rho X,\rho Y)
                         =d_A(X,Y)\le\operatorname{dist}(X,Y)
\]
by Proposition~\ref{prop:divdistance}. Thus
$\rho$ extends uniquely to the full original
family. The assertions just proved pass by
continuity and density, approximating nested
subspaces by intersections of approximants
as in Lemma~\ref{lem:divdefect}. This proves
part~1.

Site permutations on presentations move $X$,
keeping $D,f$ unchanged. The criterion
\eqref{eq:redwitness} is unchanged on simultaneously
moving $X,Y$ because the matrices are scalar
and equality of two restricted maps is a kernel
inclusion. Hence the action is well defined
on the subspaces of $M$, respects their
operations and preserves $\lambda$. By \eqref{eq:c79order}
it preserves inclusion and equality of classes in both
directions, using the inverse permutation for the converse.
It extends isometrically to their rank closure, with the
claimed compatibility. Each presentation has
a countable support and so does every limit,
by taking a countable union.

\paragraph{Error for a finite expression.}
A consequence of part~1 is a uniform bound in which
the intermediate heights cancel. Let $U$ be the value
of a finite expression formed from finite-height
subspaces $X_1,\ldots,X_N$ by products, sums,
intersections, scalar matrix images and inverse
images. Count each occurrence of a leaf separately.
Let $U_A$ be the value of the same expression on
$\rho X_i$. For any finite family of pairwise
disjoint nonnegative divisors of positive degree,
write $\rho_A$ for reduction at $A$. Then
\begin{equation}\label{eq:redexpr}
 \sum_A (\partial A)\operatorname{dist}(U_A,\rho_A U)
                  \le \sum_{i=1}^N H(X_i)-H(U).
\end{equation}
Only distances within each individual target are
taken here.

First consider a single operation with its arguments
reduced exactly. Products have zero error and additive
height. For an image $fX$, inclusion in \eqref{eq:redtwist}
shows that the error times $\partial A$ is the defect
in \eqref{eq:divdefect}. Its sum is at most
$H(X)-H(fX)$ after dropping the kernel height.
For a sum $X+Y$ the error is the rank difference
between $\rho_A(X+Y)$ and $\rho_A X+\rho_A Y$.
For an intersection the inclusion goes the other
way and modularity gives exactly the same error.
By \eqref{eq:divdistloss} the weighted sum in either
case is at most
\[
       H(X)+H(Y)-H(X+Y)-H(X\cap Y).
\]
Thus it is bounded by the sum of the heights of the arguments
minus the height of the result in both cases.

Each operation just considered is nonexpanding
for the sum of the distances of the arguments. By the triangle
inequality the error at a node is at most the sum
of the errors of its arguments plus the error of
that operation on the exact reductions. Multiplying
by $\partial A$, summing over $A$ and then over
nodes cancels every intermediate height. This proves
\eqref{eq:redexpr} for these operations. Finally
replace $f^{-1}Y$ by the first projection of
$\Gamma_f\cap(W^k\times Y)$ for a scalar matrix
with $k$ columns. The added leaves have height zero
and reduce exactly to the corresponding full space
and graph. Indeed $\Gamma_f$ is the image of the
full source by the scalar column $x\mapsto(x,fx)$,
so the graph identity and the image estimate give
both assertions. The replacement is therefore valid
in both systems without increasing the bound.

In particular a single divisor gives a rank error
at most $(\sum_i H(X_i)-H(U))/a$. On neutral arguments
every such expression specializes exactly.

\subsection{The mixed product formula}\label{sec:r18_mixed}
\sectionopening{In this subsection, we prove \eqref{eq:redmixed} by applying
the degree formula \eqref{eq:slocorner} to a graph inside
a product. The second factor is a direct image under
$\rho$, a restriction examined in
Section~\ref{sec:r18_direct}.}

We prove \eqref{eq:redmixed} for any $Z$ with
a countable support disjoint from one of $Y$.
First let $Z=P=(X,D,f)$ as above with $X$ of
finite height supported off $Y\subseteq W^l$,
also of finite height. Write $m$ for the target arity
of $f$. Put
\[
 \begin{gathered}
    s=r(Y),\quad h=g_0(Y),\quad
    F=g_D(X),\quad G=g_{(D,-A)}(J_fX),\\
              B=X\times W^m,\quad B'=J_fX .
 \end{gathered}
\]
In $W_A^{m\times l}$ compute the value of
$P^{[1]}+(\rho Y)^{[2]}$. The first degree in
\eqref{eq:redrankP} for the sum presentation
is $lF+mh$. Its second degree is that of the
graph with variables $x\in X^{[1]}$, $y\in Y^{[2]}$
and $z=fx+y$, with $f$ acting on columns. The
twists are $D$ on each column of $x$, zero on
$y$ and $-A$ on $z$. Drop $y$. This preserves
the degree since the inverse restores $z-fx$
at twist zero and the twists on $x$ and $z$ are
nonpositive. More explicitly the new domain consists
of the pairs with $x\in X^{[1]}$ and $z-fx\in Y^{[2]}$.
Projection and this inverse are scalar matrices fitting
the respective twists on the full ambient powers.
Their restricted kernels are zero, so the degree
inequalities in opposite directions give equality.

The resulting subspace in $(x,z)$ is precisely
\[
               C=B'\boxtimes W^l+B\boxtimes Y.
\]
Indeed $(x,z)=(x,fx)+(0,z-fx)$ gives one
inclusion. For the other, from $(x,z)\in
B\boxtimes Y$ we get $z-fx\in Y^{[2]}$ since for
each $i$ the difference $z_{i,\bullet}-\sum_j f_{ij}x_{j,\bullet}$
belongs to $Y$. On the first summand the difference vanishes.

The pairs $B'\subseteq B$, $Y\subseteq W^l$
have disjoint supports since $f$ is scalar.
The degree of $B$ is $F-ma$ by translation
on the second block. First projection identifies
$B'$ with $X$ for ranks, so $r(B)-r(B')=m$.
The two summands of $C$ intersect in $B'\boxtimes Y$.
Their degree sum minus the degree of the intersection
equals $g(C)$ by \eqref{eq:slocorner}. This equality
uses the disjoint pairs, since supermodularity alone
would give only a lower bound on $g(C)$. Use this identity
and \eqref{eq:sloproduct} with twists $(D,-A)$
in the first direction and zero in the second.
We get
\[
 \begin{split}
  g(C)&=lG+\big(s(F-ma)+r(B)h\big)
                   -\big(sG+r(B')h\big)\\
      &=lG+s(F-ma-G)+mh .
 \end{split}
\]
Subtracting from $lF+mh$ gives
\[
     a\,r_A(P^{[1]}+(\rho Y)^{[2]})
                   =(l-s)(F-G)+msa .
\]
Since $r_A(P^{[1]})=l\,r_A(P)$ and
$r_A((\rho Y)^{[2]})=ms$, modularity gives
\[
 r_A(P\boxtimes\rho Y)=l\,r_A(P)+ms
         -(l-s)(F-G)/a-ms=s\,r_A(P),
\]
where $F-G=a\,r_A(P)$. This proves \eqref{eq:redmixed}
for these factors.

For general $Z,Y$ of disjoint countable supports,
approximate $Z$ by presentations and $Y$ by
subspaces of finite height. The union of the
supports of the presentation domains is countable,
as is that of the approximants of $Y$. Move
the parts outside their respective limit supports
to two disjoint fresh countable sets, by separate
permutations fixing the corresponding limit
support pointwise. The distances to $Z$ and $Y$
are unchanged, and the two approximating families
now have disjoint supports. This proves the
formula by continuity. Every member of the
family generated from $S$ has some countable
support contained in $S$, by the operations
and countable unions. Finally $X\boxtimes Y$ lies in each of the repeated
spaces $X^{[1]},Y^{[2]}$. By order, products and coordinate
permutations, its reduction lies in both $(\rho X)^{[1]}$
and $(\rho Y)^{[2]}$. For disjoint supports the reduced
source has rank $r(X)r(Y)$ by \eqref{eq:condrank} and rank
preservation. The intersection of the two targets has the
same rank by \eqref{eq:redmixed} with $Z=\rho X$. The
inclusion is therefore equality. This uses no general
preservation of intersections under reduction.

\paragraph{An error bound for the second factor.}
Fix $Z$ in the reduced space of arity $m$ and put
$p=r_A(Z)$. For a reduced subspace $R$ of arity $l$
define
\[
     C_Z(R)=r_A(Z\boxtimes R)-p\,r_A(R).
\]
If $R\subseteq R'$, set $u=r_A(R')-r_A(R)$.
On intersecting the nested repetitions $R^{[2]}$
and $(R')^{[2]}$ with $Z^{[1]}$, the rank increase
lies between zero and $mu$ by modularity. Hence
\[
     -pu\le C_Z(R')-C_Z(R)\le(m-p)u .
\]
Passing through the intersection of two arbitrary
subspaces gives a Lipschitz constant $\max(p,m-p)$.
For every original $Y$ supported off a support of
$Z$, \eqref{eq:redmixed} gives $C_Z(\rho Y)=0$, so
\begin{equation}\label{eq:redmixerror}
 |C_Z(R)|\le \max(p,m-p)\operatorname{dist}(R,\rho Y).
\end{equation}
The mixed formula thus extends to the rank closure
of these direct images.

In particular take a finite expression as in
\eqref{eq:redexpr}, with all original arguments supported
in a set $S$. For each divisor $A$ in that formula
choose any reduced $Z_A$ of a fixed arity $m$ supported
in the complement. The original value $U$ is supported
in $S$ by equivariance. Applying \eqref{eq:redmixerror}
with $R=U_A$ and $Y=U$, and using $0\le r_A(Z_A)\le m$,
gives
\[
  \sum_A (\partial A)
     \left|r_A(Z_A\boxtimes U_A)-r_A(Z_A)r_A(U_A)\right|
     \le m\left(\sum_i H(X_i)-H(U)\right).
\]
This controls the failure of multiplicativity for a
second factor built by a fixed finite expression.
The first factors may vary independently with $A$.
\subsection{The direct image hypothesis}\label{sec:r18_direct}
\sectionopening{In this subsection, we show that \eqref{eq:redmixed} can
fail when both factors are allowed to lie in the generated
family, even with empty supports. We then deduce
Corollary~\ref{cor:redmixed} for a direct image.}

We finish the proof of Theorem~\ref{th:redtwist}
by an example in the system at the factorial
scale. Take $A=\Delta_{\Q,\infty}$, $a=1$ and
$0<t<1$. On the empty set of sites use the
scalar kernels
\[
     b_n=2^{-\lfloor t m_n/\log2\rfloor},\qquad b_n^{-1},
       \qquad B=t(\Delta_{\Q,2}-A).
\]
They are admissible with weak bounds $B,-B$
respectively. Indeed the two logarithmic sizes
divided by $m_n$ for $b_n$ are
$\lfloor t m_n/\log2\rfloor\log2/m_n$ at $2$
and its negative at infinity, and all other
finite logarithmic sizes vanish. They give
inverse operators $b,b^{-1}$. For a simultaneous
majorant of $b$ take $t\Delta_{\Q,2}$ and for its
inverse take $tA$. These follow from the upper
bound on the floor. The kernel $b$ is a sequence
of scalars, so it need not act as a single scalar
in $\overline{\Q}$. Its graph has finite height
as the image of $W$ under the column $x\mapsto(x,bx)$
fitting from $0$ to $(0,B)$.

For $X=\{(x,bx):x\in W\}$ use $D=(0,-A)$
and $f(x,y)=x$. This presentation $P$ has
empty support. To compute \eqref{eq:redrankP}
replace $bx$ by $x$ at twist $-A-B$ instead
of $-A$. This preserves both degrees, since
$b^{-1}$ and $b$ fit in the two directions.
The resulting repeated coordinates have degree equal
to the degree of the minimum of their twists.
Indeed the repetition at zero twists has height
zero. At each place project to a coordinate
of minimum twist and use repetition as the
inverse on the image. Add by the place formula.
In fact $-A-B=-(1-t)A-t\Delta_{\Q,2}$. Hence
\[
   g_D(X)=\partial(0\wedge(-A-B))=-1,\qquad
   g_{(D,-A)}(J_fX)
     =\partial(0\wedge(-A-B)\wedge(-A))=-1-t .
\]

Thus $r_A(P)=t$. The presentation lies in
the family generated from the empty set by
\eqref{eq:redgen}, yet $P\boxtimes P=P$ in
arity one, of rank $t\ne t^2$. In fact for
every $Y\subseteq W$ in the original family
the mixed product formula gives
\[
     \operatorname{dist}(P,\rho Y)
           =t+r(Y)-2t\,r(Y)\ge\min(t,1-t).
\]
Taking $Y=0$ or $Y=W$ attains the smaller
distance. For $Z=R=P$ the left side of
\eqref{eq:redmixerror} is $t(1-t)$, which equals
$\max(t,1-t)\min(t,1-t)$. Thus the coefficient
in that estimate is sharp in arity one, and the
direct images alone need not be dense in the
generated family. This proves the last
assertion of Theorem~\ref{th:redtwist}.

\paragraph{A nested family with empty support.}
Write $P_t$ for this example, $b_t$ for the kernel
and $B_t=t(\Delta_{\Q,2}-A)$. These choices in
the same system satisfy
\begin{equation}\label{eq:redchain}
 P_s\subseteq P_t,\qquad
 \operatorname{dist}(P_s,P_t)=t-s
                   \qquad(0\le s\le t\le1),
\end{equation}
where $P_0=0$ and $P_1=W_A$. For $0<s<t<1$
take the presentation with domain
\[
        X_{s,t}=\{(x,b_sx,b_tx):x\in W\},
\]
twists $(0,-A,-A)$ and value $x$. Its domain has
finite height by the same column argument. Forgetting
either of the last two coordinates gives a representation
in \eqref{eq:redwitness} with zero correction, so the
presented class lies in $P_s\cap P_t$. For its first
degree in \eqref{eq:redrankP} the repeated coordinates
have twists $0,-A-B_s,-A-B_t$ after applying the two
inverses. The minimum is $-(1-s)$ at infinity and
$-t$ at $2$, giving degree $-(1-s)-t$. For the second
degree the additional twist $-A$ changes only the
minimum at infinity, giving $-1-t$. The class therefore
has rank $s=r_A(P_s)$. Separation gives equality with
$P_s$, proving nesting. The endpoint inclusions are
automatic and the distance is the difference of ranks.

The coefficient in \eqref{eq:redmixerror} is sharp
also for every positive arity $m$ and $0<p<m$.
Take $t=p/m$, let $Z$ be the product of $m$ copies
of $P_t$, and take $R=P_t$. Then $Z\boxtimes R=Z$
because the row conditions already hold. Hence
$C_Z(R)=mt(1-t)$. Choosing a nearest direct image
among zero and the full space gives precisely
$\max(p,m-p)\min(t,1-t)=mt(1-t)$ on the right.

\begin{prop}\label{prop:c78}
Fix a direct reduction $R=\rho Y$ and a countable support
of $Y$. For reduced spaces $U,V$ of the same arity supported
off this set, taking the array product with $R$ preserves
sums and intersections and satisfies
\[
 \operatorname{dist}(U\boxtimes R,V\boxtimes R)
       =r(Y)\operatorname{dist}(U,V).
\]
For a scalar matrix $f$ with source arity $k$ acting in the
first direction, the image and inverse image rules are
\begin{align}
 f(U\boxtimes R)&=(fU)\boxtimes R,\label{eq:c78map}\\
 (f^{-1}V)\boxtimes R
   &= f^{-1}(V\boxtimes R)\cap R^{[2]} .\label{eq:c78pull}
\end{align}
Here $U$ has arity $k$ in the first rule, $V$ has the target
arity in the second, and $R^{[2]}$ imposes membership in $R$
on each of the $k$ rows.
\end{prop}
\begin{proof}
For intersections the assertion follows by imposing both
column conditions and the common row condition. Apply
\eqref{eq:redmixed} to the two spaces and their intersection
to obtain the distance formula. The sum of the two products
lies in $(U+V)\boxtimes R$, and modularity gives its rank
as $r(Y)(r_A(U)+r_A(V)-r_A(U\cap V))$, the full target rank.

The image in \eqref{eq:c78map} is contained in the right
side since linear combinations of rows in $R$ remain in $R$.
The kernel on the left is $(U\cap\ker f)\boxtimes R$ by
the column equations. Hence the image rank is
\[
 r(Y)\big(r_A(U)-r_A(U\cap\ker f)\big)=r(Y)r_A(fU),
\]
again the full rank by \eqref{eq:redmixed}. The support
condition persists since the scalar operations are equivariant.
For \eqref{eq:c78pull}, once the input rows belong to $R$,
the output rows do as well, leaving just the requirement
that each input column belong to $f^{-1}V$.
In fact, if $R$ has arity $l$ and $f$ has ordinary
scalar rank $d$, omitting the row condition increases
the rank by exactly
\[
                       (k-d)(l-r_A(R)).
\]
To see this, change the input basis so that the
last $k-d$ axes span $\ker f$ over the scalar field.
This invertible row operation preserves the condition
that all rows lie in $R$. The first $d$ columns of
the transformed matrix have a scalar left inverse.
Thus whenever the output rows lie in $R$, so do the
first $d$ input rows. The last $k-d$ rows do not
affect the output, so the two inverse images differ
only in having those independent rows unrestricted
or in $R$. Product additivity gives the formula.
The row condition is redundant exactly when $f$
is injective over the scalars or $R$ is full.
\end{proof}

\begin{cor}\label{cor:redmixed}
For $X,X'$ both supported off a common support
of $Y$,
\[
      d_A(X\boxtimes Y,X'\boxtimes Y)
                       =d_A(X,X')\,r(Y).
\]
\end{cor}
\begin{proof}
Take supports so that the union of the first
two is disjoint from the third. Reduce both
products using Theorem~\ref{th:redtwist}. The
intersection of the two reduced products is
$(\rho X\cap\rho X')\boxtimes\rho Y$ by the
definition using repeated arrays. Compute
its rank by \eqref{eq:redmixed}, then use the
rank formula for distance.
\end{proof}

\section{Descent of maps at a place}
\label{sec:redmaps}

\sectionopening{In this section, we determine when specialization
takes a graph to a graph. Propositions~\ref{prop:redalgebra}
and~\ref{prop:redpoles} give the algebraic and degree criteria.
Corollary~\ref{cor:redblock} applies them to integral matrices.
We will use \eqref{eq:redtwodefects} in Theorem~\ref{th:markpartition}.}

Fix $A\ge0$ of degree $a=\partial A>0$ and write
$\rho=\rho_A$ as in Theorem~\ref{th:redtwist}. An additive map $u$
of powers of $W$ with specified graph $R_u$
\emph{reduces} if $\rho R_u$ is the graph of a
map $u_A$ on the whole corresponding power
of $W_A$. This reduction is unique. It is
linear over $\overline{\Q}$ since its graph
is a subspace. We use the same convention
for the original maps, which are also linear
when their graphs are specified. Scalar matrices
reduce to the same matrices, by applying
\eqref{eq:redtwist} to $x\mapsto(x,ux)$
and using equality of ranks.

\begin{lem}\label{lem:redrestrict}
Suppose $T$ is a scalar matrix and
$T\rho X=\rho(TX)$. For any specified $Y$
we have
\[
     \rho(X\cap\ker T)=\rho X\cap\ker T,\qquad
       \rho(X\cap T^{-1}Y)\subseteq\rho X\cap T^{-1}\rho Y .
\]
The excess rank on the right in the second inclusion is
\[
 r_A(\rho(TX)\cap\rho Y)-r(TX\cap Y).
\]
In particular there is equality if $Y\subseteq TX$. For every $X\cap\ker T\subseteq X'\subseteq X$
one has $T\rho X'=\rho(TX')$.
\end{lem}

\begin{proof}
For the inclusion use order and \eqref{eq:redtwist}.
The images under $T$ on the two sides are $TX\cap Y$
before reduction on the left and $\rho(TX)\cap\rho Y$
on the right. Both kernel ranks equal $r(X)-r(TX)$
at these respective stages by the hypothesis on $T$.
Since reduction preserves ranks, subtraction gives
the formula. For $Y\subseteq TX$ both image ranks
equal $r(Y)$, giving equality also for $Y=0$.
For the final assertion use
\[
       \rho(X\cap\ker T)\subseteq\rho X'\cap\ker T
                             \subseteq\rho X\cap\ker T
\]
with equality at the ends. Subtract kernel
ranks from domain ranks and use the inclusion
in \eqref{eq:redtwist}.
\end{proof}

For $u:W^k\to W^m$ with specified graph, write
\[
 p_A(u)=r_A\big(\rho R_u\cap(0\times W_A^m)\big)
       =k-r_A(\pi_1\rho R_u).
\]
Indeed $r_A(\rho R_u)=k$ and $\pi_1$ projects onto the source coordinates.

\begin{prop}\label{prop:redalgebra}
If $R_u$ is a specified graph, $u$ reduces
if and only if the first projection of
$\rho R_u$ is full. In this case $uX\subseteq Y$
implies $u_A\rho X\subseteq\rho Y$ for specified
$X,Y$. Reducing maps is compatible with direct
sums, composition, addition, scalar multiplication
and coordinate rearrangements. Even without reduction of the
maps, for each operation with compatible dimensions we have
\begin{equation}\label{eq:redvertical}
\begin{aligned}
 p_A(u\oplus v)&=p_A(u)+p_A(v),\\
 p_A(vu)&\le p_A(u)+p_A(v),\\
 p_A(u+v)&\le p_A(u)+p_A(v).
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
Domain and graph have the same rank before
reduction and keep their ranks. Thus surjectivity
of the first projection forces injectivity
by rank-nullity. By Lemma~\ref{lem:redrestrict}
the intersection of $\rho R_u$ with the inverse
image of $\rho X$ under the first projection is
$\rho$ of the original restricted graph. The
second projection of this subspace lies in
$\rho(uX)$ by \eqref{eq:redtwist}, proving
the assertion on inclusions.

Products and coordinate permutations preserve the description
of a direct sum of graphs. Indeed for permutations apply
\eqref{eq:redtwist} also to the inverse. Thus the vertical
subspaces form a direct sum, proving the first formula and
compatibility for reducing maps.

For composition form the specified subspace
\[
 L=\{(x,y,z):(x,y)\in R_u,\ (y,z)\in R_v\}.
\]
It has rank $k$ by projection onto $x$. The three pair
projections of $\rho L$ lie respectively in $\rho R_u$,
$\rho R_v$ and $\rho R_{vu}$ for the pairs $(x,y),(y,z),(x,z)$
by \eqref{eq:redtwist}. In particular the $x$-projection
has rank at most $k-p_A(vu)$. Its kernel $K$ in $\rho L$
therefore has rank at least $p_A(vu)$. Project $K$ onto
$y$. The image lies in the vertical subspace of $\rho R_u$
with its zero coordinate suppressed. The kernel consists of
triples $(0,0,z)$ with $(0,z)\in\rho R_v$, possibly subject
to further restrictions. Hence
$r_A(K)\le p_A(u)+p_A(v)$, proving the second formula.
When both maps reduce, $K=0$ and the $x$-projection is full.
Then $y=u_Ax$ and $z=v_Ay$ on $\rho L$, so $\rho R_{vu}$
contains the graph of $v_Au_A$ and equals it by rank.

Finally $u+v=\Sigma(u\oplus v)\Delta$, where $\Delta$
is the diagonal map and $\Sigma$ the addition map.
Both scalar matrices have zero vertical rank and reduce to
themselves. The preceding formulas give the last inequality
and compatibility with addition. The same reasoning applies
to scalar multiplication and rearrangements.
\end{proof}

\subsection{When the graph reduces}\label{sec:r18_graph}
\sectionopening{In this subsection, we express both projection ranks by
volumes in \eqref{eq:redprojs}. This gives a criterion
for reduction and for vanishing after reduction in
Proposition~\ref{prop:redpoles}.}

For any specified $R\subseteq W^k\times W^m$
with projections $\pi_1,\pi_2$,
\begin{equation}\label{eq:redprojs}
 \begin{split}
       a\,r_A(\pi_1\rho R)&=-V_{(-A,0)}(R),\\
       a\,r_A(\pi_2\rho R)&=-V_{(0,-A)}(R).
 \end{split}
\end{equation}
For the first equality, the graph consists of
$(x,y,x)$ with $(x,y)\in R$. At twists $(0,0,-A)$
delete the first coordinate to obtain $(y,x)$ at twists
$(0,-A)$. The inverse on this image copies the last
coordinate from twist $-A$ to twist zero, which is permitted
since $-A\le0$. Thus the degrees agree by
\eqref{eq:condfibre} in both directions. The same argument
works at zero twists. Subtraction gives
$\ell_A(\pi_1;R)=-V_{(-A,0)}(R)$ by \eqref{eq:divlength}
for $R$ of finite height, hence for every $R$ by continuity
and density. Apply \eqref{eq:redtwist}. Interchanging the
factors proves the second equality.

For a finite-height graph $R=R_u$ put
\[
 F(B)=g_{(0,B)}(R),\qquad q_A(u)=r_A(\pi_2\rho R).
\]
For every $C\ge0$ disjoint from $A$ one has
\begin{equation}\label{eq:reddegreegaps}
 a\,p_A(u)=F(C+A)-F(C),\qquad
 a\,q_A(u)=F(C)-F(C-A).
\end{equation}
Indeed the disjoint sum rule for volumes in
\eqref{eq:conddeg} and Theorem~\ref{th:stretchexact}
cancels the $C$ contribution in each difference, also
for the signed twist $-A$. At $C=0$ the second identity
is \eqref{eq:redprojs}. For the first use translation by $A$
on all coordinates to obtain
$V_{(0,A)}(R)=V_{(-A,0)}(R)+ak$, then apply
\eqref{eq:redprojs}. Thus equality of the first two degrees
$F(C+A),F(C)$ characterizes reduction. Equality of
$F(C),F(C-A)$ characterizes reduction to zero, since a
rank-$k$ subspace with zero second projection is the full
horizontal subspace. In particular $p_A(u)\le q_A(u)$
by projecting the vertical subspace injectively to the target.

\begin{prop}\label{prop:redpoles}
Suppose $U\ge0$ and $U\wedge A=0$. Let
$R=R_u$ have finite height. For source and target twist
lists $D,E$ with $D_i\ge -U$, put
$b=g_D(W^k)-g_{(D,E)}(R)$. Then
\begin{enumerate}
\item If every $E_j\le U$, then $a\,p_A(u)\le b$.
In particular if $g_{(0,U)}(R)=0$ then $u$ reduces.
\item If every $E_j\le U-A$, then
$a\,(p_A(u)+q_A(u))\le b$.
In particular if $g_{(0,U-A)}(R)=0$ then $u$ reduces
to zero.
\end{enumerate}
\end{prop}
\begin{proof}
Projection to the source is injective on $R$ with full
image, so \eqref{eq:condfibre} gives $b\ge0$ for all twists.
In particular $F(B)\le0$. Lowering $D$ to the constant
list $-U$ can only decrease $b$. Indeed the degree change
from $(-U,E)$ to $(D,E)$ on $R$ is at most the change on
$W^k\times W^m$ by the comparison following
\eqref{eq:condfibre}. The latter is $g_D(W^k)-g_{-U}(W^k)$
by product additivity. Raising $E$ to its stated upper
bound also decreases $b$ weakly by monotonicity.
Translate both lists by $U$. The two rank-$k$ degrees
increase equally, leaving the difference unchanged.
Consequently $b\ge-F(2U)$ in the first case and
$b\ge-F(2U-A)$ in the second. Since $2U$ is disjoint
from $A$, adding the nonpositive $F(2U+A)$ to these
lower bounds gives exactly the asserted estimates by
\eqref{eq:reddegreegaps}. Taking $D=0$ and the indicated
constant target lists gives the two special cases.
\end{proof}

\subsection{Integral block matrices}\label{sec:r18_blocks}
\sectionopening{In this subsection, we translate the graph criterion into
a divisibility condition in Corollary~\ref{cor:redblock}.
The estimates \eqref{eq:redimageheight} and
\eqref{eq:redbinomial} will control the interpolation
matrices of Sections~\ref{sec:markjets} and~\ref{sec:markfractions}.}

Use the normalization for $K$ in which
$\partial\Delta_{K,v}=1$, with hats understood
on the stretched scale. Thus $H_K$ and the degree functional
use the same factor $d_K$ relative to \eqref{eq:fieldunit}.
This change of units leaves the entry sizes unchanged.
Let $N$ be
the logarithmic scale, either $m_n=n!$ or
$e_jm_n$. Fix the chart on one site consisting
of all $m_n$ indices. A rectangular block matrix
$B$ with $k$ source and $s$ target blocks has
ordinary size $s m_n$ by $k m_n$ at each index.
Use the admissible chart action of its entries
viewed as $s k$ square blocks to obtain
$u_B:W^k\to W^s$. This respects rectangular
multiplication and linear combinations on the
same chart by the identities of
\S\ref{sec:allactions}.

\begin{cor}\label{cor:redblock}
Let $v$ be a finite place and $\delta>0$.
For an admissible block matrix $B$, integrality
of all its entries at $v$ on a member of the
ultrafilter implies that $u_B$ reduces at
$A=\delta\Delta_{K,v}$. If for all entries $x$
on such a member we have
\[
               \operatorname{ord}_v x\ge c N,\qquad
             c\ge0,\qquad \delta\le c\log\Nm v ,
\]
then the reduced map is zero. Use order
$+\infty$ at zero. Consequently two integral
admissible matrices whose difference satisfies
this divisibility have equal reductions. More generally, for
$\lambda=0$ or $\lambda=\delta$ suppose that for each
$\epsilon>0$ on a member of the ultrafilter all entries satisfy
\[
 (\log\Nm v)\operatorname{ord}_v x\ge(\lambda-\epsilon)N.
\]
Then $u_B$ reduces for $\lambda=0$ and reduces to zero for
$\lambda=\delta$.
\end{cor}
\begin{proof}
The entry size is $w_v(x)=(\Nm v)^{-\operatorname{ord}_v x}$,
with $w_v(0)=0$. Thus the last condition is exactly
\eqref{eq:infweak} at $v$ with exponent $-\lambda$ on
scale $N$. In particular the two initial hypotheses suffice,
even at $\delta=c\log\Nm v$. Choose a common nonnegative
simultaneous bound for the finitely many blocks over $K$,
and let $U$ be the divisor obtained by setting its $v$
coefficient to zero. Then $U\wedge A=0$. At every other
place keep the original bound. This proves permission
\[
 u_B:0\longrightarrow U-\lambda\Delta_{K,v}
\]
by \eqref{eq:fits} on the factorial scale and
\eqref{eq:strweakequiv} on the stretched scale.
The weak comparison allows the ultrafilter member to
depend on $\epsilon$, so no countable intersection is used.
The graph identity \eqref{eq:inftwist} as deduced from
\eqref{eq:condfibre} gives degree zero at these source and
target twists. Proposition~\ref{prop:redpoles} now applies.
For the difference of two matrices use admissibility under
subtraction and Proposition~\ref{prop:redalgebra}.
\end{proof}

Here are two estimates for constructing such matrices.
Write $I=\operatorname{im}u_B$ and $L=\ker u_B$. If the
entries are algebraic integers in $K$ with maximum modulus
at all embeddings at most $\exp(bN)$ for some $b\ge0$ on a
member of the ultrafilter, then
\begin{equation}\label{eq:redimageheight}
 H_K(I)+H_K(L)\le r(I)d_K b\le \min(k,s)d_K b .
\end{equation}
Indeed all finite sizes are at most one and the infinite
size is the $d_K$-th power of the maximum modulus. Hence
$u_B:0\to D$ is permitted with $D=d_K b\Delta_{K,\infty}$.
Apply \eqref{eq:condfibre} to the full source and zero
target subspace. Translation on the image gives
\[
 0\le g_0(L)+g_D(I)=-H_K(L)-H_K(I)+r(I)d_K b .
\]
This also bounds each height separately by nonnegativity.

More generally, for a fixed finite set of
$c\in K$ the entries
\begin{equation}\label{eq:redbinomial}
          (-1)^j\binom rt c^e,\qquad
                  0\le r,e\le C N ,
\end{equation}
with $j,r,t,e$ nonnegative integers and $C\ge0$
have a common admissibility bound. Indeed the
infinite size is at most
$(2^r\max(1,\max_\sigma|\sigma c|)^e)^{d_K}$.
At finite $v$ we can use $\max(1,w_v(c))^e$
since the binomial coefficient is integral.
Explicitly one can take the maximum over the chosen $c$
of the following exponents at the respective places,
\[
 C d_K\log\big(2\max(1,\max_\sigma|\sigma c|)\big),
 \qquad C\log\max(1,w_v(c)).
\]
The latter vanishes away from the finitely many denominator
primes. These bounds hold simultaneously regardless of the
number of entries.

\subsection{The change in intersection rank under reduction}\label{sec:r18_defects}
\sectionopening{In this subsection, we bound the increase in intersection
rank, first over disjoint divisors in \eqref{eq:reddefsum},
then after a projection in Lemma~\ref{lem:r18_defects}.}

For $A$ as above and $X,Y$ of the same arity
define
\[
        \delta_A(X,Y)=r_A(\rho X\cap\rho Y)-r(X\cap Y).
\]
This is nonnegative since $\rho$ preserves
order and ranks. Modularity gives
\begin{equation}\label{eq:reddefect}
    2\delta_A(X,Y)=\operatorname{dist}(X,Y)-d_A(X,Y).
\end{equation}
Consequently $\delta_{tA}(X,Y)$ decreases for
$t>0$ by Proposition~\ref{prop:divdepth}. If
$X,Y$ have finite height and $A_i$ are finitely
many pairwise disjoint nonnegative divisors
of positive degree, Proposition~\ref{prop:divdistance}
gives
\begin{equation}\label{eq:reddefsum}
    \sum_i \partial A_i\,\delta_{A_i}(X,Y)
       \le H(X)+H(Y)-H(X\cap Y)-H(X+Y).
\end{equation}
For an automorphism $u$ such that $u,u^{-1}$
both reduce, $\delta_A(uX,uY)=\delta_A(X,Y)$.
Indeed by Proposition~\ref{prop:redalgebra}
both reductions are inverse, so inclusions
$u_A\rho X\subseteq\rho(uX)$ and their analogues
for $Y$ are equalities. Ranks are invariant
by the graph isomorphisms.

\begin{lem}\label{lem:r18_defects}
Let $T$ be a scalar matrix, $Y'=Y\cap\ker T$,
$S=X\cap Y$ and $Z_A=\rho_A X\cap\rho_A Y$.
Put $h_A=r(TS)-r_A(T\rho_A S)$. Then
\[
  \operatorname{dist}\big(TZ_A,\rho_A(TS)\big)
             \le\delta_A(X,Y)+h_A .
\]
If $T\rho_A Y=\rho_A(TY)$, in particular if $H(Y)=0$, then
\begin{equation}\label{eq:redtwodefects}
        \operatorname{dist}\big(TZ_A,\rho_A(TS)\big)
                  \le\delta_A(X,Y)+\delta_A(X,Y').
\end{equation}
For $X,Y$ of finite height and the divisors of
\eqref{eq:reddefsum}, without any condition on $T\rho_{A_i}Y$,
\begin{equation}\label{eq:redprojectedsum}
\begin{aligned}
 &\sum_i \partial A_i\,
       \operatorname{dist}\big(TZ_{A_i},\rho_{A_i}(TS)\big)\\
 &\qquad\le H(X)+H(Y)-H(X+Y)-H(S\cap\ker T)-H(TS).
\end{aligned}
\end{equation}
\end{lem}

\begin{proof}
Write $\rho=\rho_A$. Both $TZ_A$ and $\rho(TS)$ contain
$T\rho S$, by order and \eqref{eq:redtwist}. The rank
increase from $T\rho S$ to $TZ_A$ is at most the increase
from $\rho S$ to $Z_A$ by rank-nullity, hence at most
$\delta_A(X,Y)$. The increase to $\rho(TS)$ is exactly
$h_A$. The triangle inequality gives the first bound.

When $H(Y)=0$, \eqref{eq:divdefect} on $Y$ has nonpositive
right side, so \eqref{eq:redtwist} gives $T\rho Y=\rho(TY)$
by equality of ranks. Under this image equality,
Lemma~\ref{lem:redrestrict} gives
$Z_A\cap\ker T=\rho X\cap\rho Y'$. Thus
\[
 h_A=r_A(\rho S\cap\ker T)-r(S\cap\ker T)
     \le r_A(\rho X\cap\rho Y')-r(X\cap Y')=\delta_A(X,Y'),
\]
which proves \eqref{eq:redtwodefects}.

Finally, by \eqref{eq:redtwist} and the disjoint sum
in Lemma~\ref{lem:divdefect} applied to $T$ on $S$,
\[
 \sum_i \partial A_i\,h_{A_i}
   =\sum_i\big(\partial A_i\,r(TS)-\ell_{A_i}(T;S)\big)
   \le H(S)-H(S\cap\ker T)-H(TS).
\]
Adding \eqref{eq:reddefsum} cancels $H(S)$ and proves
\eqref{eq:redprojectedsum}.
\end{proof}

In particular if $B$ satisfies the hypotheses
of \eqref{eq:redimageheight}, $X=\operatorname{im}u_B$
and $Y$ is neutral, then for any finite set $S_0$
of finite places and $\delta_v>0$,
\begin{equation}\label{eq:redblocksum}
      \sum_{v\in S_0}\delta_v\,
              \delta_{\delta_v\Delta_{K,v}}(X,Y)
                         \le r(X)d_K b-H_K(\ker u_B).
\end{equation}
This follows from \eqref{eq:redimageheight} and \eqref{eq:reddefsum}
in the degree-one normalization for the places
of $K$. The same upper bound holds if each intersection
defect on the left is replaced by
$\operatorname{dist}(TZ_A,\rho_A(TS))$ with
$A=\delta_v\Delta_{K,v}$ and one fixed $T$, by
\eqref{eq:redprojectedsum} and nonnegativity of heights.

\section{Sections on a line with finitely many conditions}
\label{sec:markjets}

\sectionopening{In this section, we give the polynomial
interpolation argument of \emph{constantterm}.
Lemma~\ref{lem:jetbounds} proves admissibility of the
interpolation and division maps. Proposition~\ref{prop:markstable}
bounds the effect of changing the local conditions, and
Lemma~\ref{lem:jetdiff} constructs differential operators
with prescribed action at a point. We use them in
Proposition~\ref{prop:marklayer}.}

We work before rescaling in the system of
Theorem~\ref{th:allactions}, under Hypothesis~\ref{hyp:bitprice}.
Fix a number field $K$ and use the normalization $H_K$,
so $\partial\Delta_{K,v}=1$. Put $N=n!$ and fix a site $s$
for the block matrices of Section~\ref{sec:redmaps}.

\subsection{Polynomial coordinates}\label{sec:r18_polys}
\sectionopening{In this subsection, we realize the polynomial identities
of Lemma~\ref{lem:jetbounds} by admissible matrices.
The explicit inverses will give exact images for the
induced maps on powers of $W$.}

For fixed integer $D\ge0$ interpret the space
of polynomials
\[
             \mathcal P_D=K[z]_{<DN}
\]
in blocks of $N$ consecutive coefficients, in
increasing degree, starting at zero. Here
$\mathcal P_D$ is a family indexed by $n$.
A linear map of such families given by admissible
matrices acts between $W^D$ and the corresponding
target power. We use the same notation for
the induced map. In particular taking a whole
block is the corresponding projection, since
the full one-site chart has identity operator.
Identities between composed linear maps are
verified on the finite polynomials before
taking the actions. Each inverse or exact
image statement is proved by explicit
admissible maps. We do not assert that the
action preserves ranks of arbitrary finite
matrices.

Use the jet notation
\[
       J_{b,m}f=f(b+t)\bmod t^{mN},\qquad
       J^\xi_{b,m}f=f(b+\xi t)\bmod t^{mN}
                         \quad(\xi\in K^\times).
\]
Thus a jet of $m$ blocks retains the first $mN$
coefficients of the local expansion. These
operators and changes between the full coefficient
systems at different origins and nonzero scales
are admissible by the binomial theorem and
\eqref{eq:redbinomial}, also with the inverse
scale.

\begin{lem}\label{lem:jetbounds}
With fixed points, scales and block counts, the
following operations have admissible matrices.
\begin{enumerate}
\item Truncated multiplication by products of
factors $(z-b)^{uN}$ for fixed integers $u\ge0$,
and multiplication of local jets by these factors
or their inverses at a point different from $b$.
The same holds for factors $c^{uN}$, $c\ne0$.
\item For distinct points $b_i$ and nonnegative
integers $m_i$ of sum $D$, interpolation from
the jets $J_{b_i,m_i}$ to $\mathcal P_D$.
\item Division, with remainder, by
$P=\prod_i(z-b_i)^{m_iN}$ on any fixed number
of source blocks. On polynomials with zero jets
of the indicated lengths this is exact division.
\end{enumerate}
Write $J_B$ for the joint jet map on $\mathcal P_B$,
$I$ for interpolation and $Q_B$ for the quotient map.
For $B\ge D$ we have mutually inverse admissible maps
\begin{equation}\label{eq:jetsplit}
 \begin{aligned}
 \mathcal P_B&\longrightarrow
     \Big(\prod_i K[t]_{<m_iN}\Big)\times\mathcal P_{B-D},
       & f&\longmapsto(J_B f,Q_B f),\\
 && (y,q)&\longmapsto I y+Pq
 \end{aligned}
\end{equation}
where the second row describes the inverse. For $B<D$,
$J_B$ has an admissible left inverse. These identities
hold also on powers of $W$ and, outside a fixed finite
set of finite places, on powers of $W_A$ at every
$A=\delta\Delta_{K,v}$ with $\delta>0$.
\end{lem}

\begin{proof}
For $u>0$, the coefficient of $t^j$ in
$(c+\xi t)^{-uN}$ for $c\ne0$ is
\[
    (-1)^j\binom{uN+j-1}{j}c^{-uN}(\xi/c)^j.
\]
For $u=0$ the series is one. All needed exponents
and upper binomial arguments are $O(N)$.
The bounds of \eqref{eq:redbinomial} apply,
since each entry requires only a fixed number
of such factors. We may sum polynomially many
terms with a common bound or terms taken from
a fixed finite number of admissible families.
This uses the ultrametric inequality at finite
places and $\log N=o(N)$ for the extra number
of terms at infinity. This proves part~1,
also for ordinary multiplication into a space
large enough to retain the whole product.

For part~2 omit any $m_i=0$. Put
$P_i=\prod_{j\ne i}(z-b_j)^{m_jN}$.
At $b_i$ multiply the prescribed jet by the
jet of $P_i^{-1}$ and take its unique polynomial
representative of degree less than $m_iN$ in
$z-b_i$. Multiply it by $P_i$ and sum over $i$.
Each summand has degree at most
$(D-m_i)N+m_iN-1=DN-1$. Its jet at $b_i$ is
the prescribed one since the constant term of $P_i(b_i+t)$
is nonzero, and its other jets vanish. A difference with
all jets zero is divisible by every $(z-b_i)^{m_iN}$,
hence by their product $P$ by pairwise coprimality.
The degree bound makes the difference zero. For $D=0$
both spaces are zero and $P=1$. All maps are admissible by part~1
and the changes of origin.

For part~3 let the dividend have $B$ blocks.
When $B>D$, interpolation gives the remainder
of $D$ blocks. For the quotient reverse the
coefficients of the dividend using $z^{BN-1}f(1/z)$
and divide by
\[
             z^{DN}P(1/z)=\prod_i(1-b_i z)^{m_iN}
                       \pmod {z^{(B-D)N}} .
\]
More precisely let $\mathcal R_h f=z^{hN-1}f(1/z)$
for $h>0$, reversing all coefficients including any
padding. If $f=Pq+r$ with $\deg r<DN$, then
\[
 \mathcal R_B f=(z^{DN}P(1/z))\mathcal R_{B-D}q
                  +z^{BN-1}r(1/z).
\]
The last term is divisible by $z^{(B-D)N}$, including
when $r=0$. The reversed divisor has constant term one.
For $b_i\ne0$ its inverse factors have coefficients
$\binom{m_iN+j-1}{j}b_i^j$ for $m_i>0$, and a factor
with $b_i=0$ is simply one. Thus truncation followed by
$\mathcal R_{B-D}$ recovers $q$ admissibly.

When $B\le D$ take the entire dividend as
remainder, padding with zeros, and quotient
zero. If its jets vanish the dividend is zero by
interpolation applied to the padding. This also
covers the empty dividend. For $B<D$ interpolate and keep
the first $B$ blocks to obtain a left inverse. For $B\ge D$
the remainder is $I J_B f$, and conversely $I y+Pq$ has jets
$y$ and quotient $q$ by the degree bound on $I y$.
This proves both identities in \eqref{eq:jetsplit}, with
the first summand padded to $B$ blocks. They pass to the
actions by the block multiplication rule. In particular
the joint kernel for $B\ge D$ is exactly the image of
multiplication by $P$ from $W^{B-D}$.

For the last assertion take a finite place where the points
are integral, all differences of distinct points are units,
and the nonzero scales and scalar factors used in part~1
are units. Only finitely many places are excluded for fixed
data. The formulas above have integral entries there for
every $N$. In particular the reversed division uses no
inverse of $b_i$, and the only denominators in the unscaled
interpolation come from point differences. Reversals and
padding have entries zero or one. Corollary~\ref{cor:redblock}
and Proposition~\ref{prop:redalgebra} therefore transfer
the inverse identities to the reduced maps for every
positive depth. This proves exactness directly for those
maps without assuming that reduction preserves kernels.
\end{proof}

\subsection{Local conditions and ranks of sections}\label{sec:r18_conditions}
\sectionopening{In this subsection, we compute the rank in \eqref{eq:markrank}
by interpolation and the sum in \eqref{eq:marksum}
by division at an unmarked point. The latter formula
gives the comparison in Proposition~\ref{prop:markstable}.}

Let $T\subseteq K$ be finite and $r_0=|T|$.
At $b\in T$ assign a neutral specified
subspace $M_b\subseteq W$ supported off $s$.
Extend by $M_b=W$ elsewhere. Write
$U=\{b\in T:M_b=W\}$ and $u_0=|U|$.
We call the points of $U$ unmarked and those of
$T\setminus U$ marked. A specified subspace
$Z\subseteq W$ supported off $s$ is preserved by
each block at $s$.
Thus every rectangular matrix of admissible
blocks takes $Z^i$ into $Z^j$ in the appropriate
arities. This holds for all the matrices of
Lemma~\ref{lem:jetbounds} and their inverses
when given. For $m,D\ge0$ define
\[
  \mathcal S_D=\{x\in W^D:J_{b,m}x\in M_b^m
                                      \ (b\in T)\},
              \qquad E_a(D)=J_{a,1}\mathcal S_{D+1}.
\]
We suppress the marks and $m$ when fixed.
All the subspaces have finite height by closure
of that family. The $E_a(D)$ increase with
$D$, by padding with zeros.

If $D<m$, then
\[
 \mathcal S_{D+1}=\Big(\bigcap_{b\in T}M_b\Big)^{D+1},
 \qquad E_a(D)=\bigcap_{b\in T}M_b .
\]
Indeed the first $D+1$ blocks at $b$ recover all coefficients
by an admissible change of origin, so every coefficient block
belongs to $M_b$. Conversely the jet matrices preserve powers
of the intersection. To attain any value there, use it as the
first block at $a$, pad by zeros and change back to the original
origin. An empty intersection means $W$.
For $D\ge m(r_0-u_0)$ we have
\begin{equation}\label{eq:markrank}
       r(\mathcal S_D)=D-m\sum_{b\in T}(1-r(M_b)),
              \qquad E_a(D)=W\quad\text{if }M_a=W .
\end{equation}
Indeed prescribe all jets at marked points by
interpolation, producing a right inverse to
their joint evaluation. Take the inverse image
of the product of the marks, with the remaining
rank in the kernel. To obtain the second formula
prescribe the additional block at $a$, using
the same interpolation with all marked jets
zero.

For $M_a=W$ we have without any size restriction
\begin{equation}\label{eq:marksum}
                \sum_{j=0}^{D-1}r(E_a(j))=r(\mathcal S_D).
\end{equation}
Multiplication by $(z-a)^N$ identifies
$\mathcal S_j$ with the kernel on
$\mathcal S_{j+1}$ of $J_{a,1}$. Indeed use
division at $a$, and at every marked point
the multiplying factor is a unit of the truncated
series ring, with both operations preserving
the corresponding powers of the mark.
Hence $r(E_a(j))=r(\mathcal S_{j+1})-r(\mathcal S_j)$.
Summing from $\mathcal S_0=0$ proves the formula, including
the empty sum.

\begin{prop}\label{prop:markstable}
For a second assignment $M'$ with $M'_a=M_a=W$,
take $T$ large enough to include both sets of points and
write $E'_a(j)$ for the second sequence. Write
$\operatorname{exc}(X,Y)=r(X)-r(X\cap Y)$.
Then
\begin{equation}\label{eq:markchange}
   \sum_{j<D}\operatorname{exc}(E_a(j),E'_a(j))
          \le m\sum_{b\in T}\operatorname{exc}(M_b,M'_b).
\end{equation}

Adding the inequality with $M$ and $M'$ interchanged gives the analogous
bound with rank distances. Also for any specified
$Z$ supported off $s$,
\begin{equation}\label{eq:markconstant}
    \sum_{j<D}\operatorname{exc}(Z,E_a(j))
                    \le m\sum_{b\in T}\operatorname{exc}(Z,M_b).
\end{equation}
Let $E^\cap_a(j)$ denote the values for the joint marks
$M_b\cap M'_b$. Then the exact loss in \eqref{eq:markchange}
over the full sequence is given by
\begin{equation}\label{eq:markjoint}
\begin{aligned}
 m\sum_{b\in T}\operatorname{exc}(M_b,M'_b)
   &=\sum_{j\ge0}\operatorname{exc}(E_a(j),E'_a(j))\\
   &\quad+\sum_{j\ge0}
   \big[r(E_a(j)\cap E'_a(j))-r(E^\cap_a(j))\big].
\end{aligned}
\end{equation}
Both sums stop before $m$ times the number of points marked
in at least one assignment. In particular the bound is attained
at and beyond this cutoff for pointwise nested assignments
$M'_b\subseteq M_b$ for all $b$.
\end{prop}

\begin{proof}
For any specified
$Z$ supported off $s$ restrict the coefficients to $Z^D$,
writing $\mathcal S_D(Z)=Z^D\cap\mathcal S_D$ and
$E_{a,Z}(j)=J_{a,1}\mathcal S_{j+1}(Z)$. Multiplication
and division at $a$ preserve powers of $Z$, so the proof of
\eqref{eq:marksum} gives
\[
 \sum_{j<D}r(E_{a,Z}(j))=r(\mathcal S_D(Z)).
\]
Put $h=m(r_0-u_0)$. For $D\ge h$ the splitting
\eqref{eq:jetsplit} at the marked points restricts in both
directions to powers of $Z$. It identifies $\mathcal S_D(Z)$
with the product of $Z^{D-h}$ and the $(Z\cap M_b)^m$
over marked $b$. The inverse matrices preserve ranks on
these subspaces by rank-nullity. Thus
\[
 \sum_{j<D}\big[r(Z)-r(E_{a,Z}(j))\big]
       =m\sum_{b\in T}\operatorname{exc}(Z,M_b)
                       \qquad(D\ge h).
\]
All summands are nonnegative, so the partial sums for
$D<h$ satisfy the same upper bound. Since
$E_{a,Z}(j)\subseteq Z\cap E_a(j)$, this proves
\eqref{eq:markconstant}, even for $Z$ of infinite height.

For the joint marks, neutrality follows from supermodularity
of the zero-twist degree and nonnegativity of heights.
The off-site condition is preserved by intersection.
Apply the last sum identity with $Z=W$ to the joint marks
and subtract the same identity for $M$ at the common cutoff.
This gives
\[
 \sum_{j\ge0}\big[r(E_a(j))-r(E^\cap_a(j))\big]
      =m\sum_{b\in T}\operatorname{exc}(M_b,M'_b),
\]
since all three value spaces equal $W$ from the cutoff
onward by \eqref{eq:markrank}. Insert the intermediate
space $E_a(j)\cap E'_a(j)$, which contains $E^\cap_a(j)$,
to obtain \eqref{eq:markjoint} and hence \eqref{eq:markchange}.
Under the stated nesting both intermediate and joint spaces
equal $E'_a(j)$.
\end{proof}

The second sum in \eqref{eq:markjoint} can be positive.
Take $m>0$ and distinct $a,b,c$, with only $b$ marked by
zero in the first assignment and only $c$ marked by zero in
the second. Both value sequences are zero for $j<m$ and
full thereafter. The joint sections must be divisible by
$(z-b)^{mN}(z-c)^{mN}$, so their values first become full
at $j=2m$ by Lemma~\ref{lem:jetbounds} and \eqref{eq:markrank}.
Thus the entire right side of \eqref{eq:markchange} is lost.

\subsection{Differential operators with a degree bound}\label{sec:r18_diff}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:jetdiff} using
the coefficients of $f(z+y)$ in powers of $y$. The
lower triangular condition allows truncation of the
Taylor expansion at exactly the prescribed order.
We deduce the dilation estimate \eqref{eq:jetdilate}.}

We prescribe a transformation of the first
blocks at one unmarked point, keeping the
conditions at the other points. For a positive integer $k$ put $R=kN$.
A matrix $C$ on the first $k$ blocks is lower
triangular here in the \emph{ordinary coefficient}
order. Thus $C_{ij}=0$ for $j>i$ with $0\le i,j<R$.
The entries can depend on $n$.

\begin{lem}\label{lem:jetdiff}
Let $a\in U$ and let $C$ be any admissible
lower triangular matrix of this size.
There is a map by admissible blocks
\[
                 \mathcal S_D\longrightarrow
                                      \mathcal S_{D+k r_0}
\]
which gives $C J_{a,k}f$ as the new $k$-block
jet at $a$ and zero $k$-block jets at every
other point of $T$.
\end{lem}

\begin{proof}
Write $f^{[q]}$ for the coefficient of $y^q$
in $f(z+y)$. Thus on $z^j$ this derivative
gives $\binom jq z^{j-q}$ for $q\le j$, zero
otherwise. For $0\le q<R$ choose $P_q$ of
degree $<r_0 R$ with zero jets of length $R$
at points of $T$ other than $a$ and with
\begin{equation}\label{eq:jetdiagdiff}
      P_q(a+t)\equiv
          \sum_{j=0}^q\sum_{i=j}^{R-1}
             C_{ij}\binom qj (-t)^{q-j}t^i
                                      \pmod {t^R}.
\end{equation}
Use interpolation as above. Define
\[
                \mathcal T f=\sum_{q=0}^{R-1} P_q f^{[q]} .
\]
It has degree $<(D+k r_0)N$.

Expand $f(a+y)$ at $a+t$ and compare the
coefficient of $y^j$. This gives
\[
      f^{[j]}(a)=\sum_{q\ge j}\binom qj
                        (-t)^{q-j} f^{[q]}(a+t).
\]
On multiplying by $t^i$ with $i\ge j$, all terms
with $q\ge R$ vanish modulo $t^R$. Substitution
into \eqref{eq:jetdiagdiff} proves the required
identity for the new jet at $a$. More explicitly the
coefficient of $t^i$ there is
$\sum_{j=0}^i C_{ij} f^{[j]}(a)$.
The inequality $i\ge j$ also shows that the prescribed
residue of $P_q$ is divisible by $t^q$. All other
$k$-block jets vanish by construction. At a
marked point $b$ we need the entire $m$-block
condition, even when $m>k$. In local coordinates
a coefficient of index $j$ becomes a term of
order at least $j-q+R$ under $P_q f^{[q]}$
if $j\ge q$, and gives zero if $j<q$. Since $q<R$,
no coefficient with $j\ge mN$ can contribute modulo
$(z-b)^{mN}$. The new jet therefore depends linearly
only on the original $m$-block jet.

All the matrices just used are admissible,
uniformly in $q<R$. In \eqref{eq:jetdiagdiff}
the binomial coefficients are bounded by $2^R$
at the embeddings and by one at the finite
places. Interpolation has the uniform bounds
of Lemma~\ref{lem:jetbounds}. Translation of
the $P_q$ to any of the fixed centers is also
admissible. The ordinary coefficient matrices of
the derivatives up to order $R-1$ involve
binomial coefficients with upper argument at
most $\max(D,m)N$ for the two uses above.
The sums in these formulas have polynomially
many terms. Thus both the global map and each
induced endomorphism of the local jets are admissible.
The latter preserve $M_b^m$ by the
support condition. All the jet equations now
hold for the induced action, proving the lemma.
\end{proof}

When no value is prescribed at the other unmarked points,
we can lower the degree bound. Write
$h=r_0-u_0=|T\setminus U|$. If $h\ge1$, the same jet at $a$
can be realized by a map
\begin{equation}\label{eq:jetlocalcost}
                \mathcal S_D\longrightarrow\mathcal S_{D+kh}.
\end{equation}
Indeed set $G(z)=\prod_{b\in T\setminus U}(z-b)$ and let
$B_q(t)$ be the polynomial on the right of \eqref{eq:jetdiagdiff}.
Take $L_q(t)$ to be the representative of degree $<R$ of
$B_q(t)G(a+t)^{-q}$ modulo $t^R$, and replace $P_q(z)$ by
\[
                   G(z)^q L_q(z-a).
\]
This has the same residue at $a$. At each marked $b$ it
vanishes to order at least $q$, which suffices since
differentiation of order $q$ lowers orders by at most $q$.
Consequently the induced map on the $m$-block jet still
preserves $M_b^m$. Each nonzero term has degree at most
\[
 DN-1-q+hq+R-1\le DN-1+h(R-1)<(D+kh)N .
\]
For admissibility, the inverse factors of $G(a+t)^q$
for $q>0$ have coefficients
$(-1)^i\binom{q+i-1}{i}(a-b)^{-q-i}$ for $i<R$.
The upper arguments and exponents are bounded by $2R$,
and the number of factors is fixed. Thus the same
bounds as above apply uniformly, including the trivial
inverse for $q=0$.

Two consequences will be used. First fix
$0\le j<k$. For $f\in\mathcal S_D$, block $j$
of $C J_{a,k} f$ belongs to $E_a(D+k r_0)$.
Indeed apply Lemma~\ref{lem:jetdiff} with $C$
followed by the projection retaining block $j$
in its original position and setting all other
components to zero. Divide the resulting polynomial by
$(z-a)^{jN}$. This is exact by the vanished
lower blocks, preserves the conditions at all
marked points and brings the desired block to
the first position. In fact when $h\ge1$,
\eqref{eq:jetlocalcost} followed by this division gives
membership in $E_a(D+kh-j-1)$, since the quotient has
$D+kh-j$ blocks and $j<k$.

Second, an affine change $z\mapsto b+cz$
with $c\ne0$ transports sections isomorphically
to the system with marks $M'_x=M_{b+cx}$.
This follows by the change of variables and
its inverse with the diagonal changes of scale
on the jets. Thus the section ranks are the
same. For $c=1$ we have $E'_0(D)=E_b(D)$.
For $b=0$ and $0\in U$ we obtain
\begin{equation}\label{eq:jetdilate}
         E'_0(D)\subseteq E_0(D+h)\subseteq E_0(D+r_0).
\end{equation}
Indeed for $h\ge1$ apply \eqref{eq:jetlocalcost} at $0$
with input bound $D+1$, $k=1$ and the admissible diagonal
$c^j$ for $0\le j<N$. This realizes precisely the jet of
$f(cz)$ from the original section $f$ while remaining in
the original system. Monotonicity gives the last inclusion.
For $h=0$ all these spaces are full. Applying the result
to $c^{-1}$ also gives $E_0(D)\subseteq E'_0(D+h)$.

\section{Partial fractions and values of small total height}
\label{sec:markfractions}

\sectionopening{In this section, we express the section spaces
by partial fractions. Proposition~\ref{prop:marklayer}
compares a projection of the resulting space with the
values at the unmarked points. In Theorem~\ref{th:marklow}
we choose a single projection for all those points and
bound the sum of the heights of its successive images.}

Retain $T,U,M_b$, the section spaces $\mathcal S_D$
and values $E_a(D)$ of Section~\ref{sec:markjets}.
Fix $\xi\in K^\times$ and integers $0\le\alpha\le m$.

\subsection{The coefficient matrix}\label{sec:r18_fractions}
\sectionopening{In this subsection, we derive \eqref{eq:markcauchy}
from the expansion of each summand at every point of $T$.
The triangular transformations of the jets then give
both inclusions in Proposition~\ref{prop:marklayer}.}

At index $n$ use $N=n!$ and $L=\alpha N$.
The matrix $C_\xi$ maps $\alpha r_0$ blocks to $m r_0$
blocks, each of length $N$. Its entries are indexed by
$(a,i)$ and $(b,j)$ for $a,b\in T$, $0\le i<mN$ and
$0\le j<L$. They are given by
\begin{equation}\label{eq:markcauchy}
 (C_\xi)_{a i,b j}=
 \begin{cases}
       \mathbf1_{i=j},& a=b,\\
       0,&a\ne b,\ i<L,\\
       \displaystyle(-1)^{i-L}\binom{i-j-1}{i-L}
             \left(\frac{\xi}{a-b}\right)^{i-j},
                          &a\ne b,\ i\ge L.
 \end{cases}
\end{equation}
This is admissible by \eqref{eq:redbinomial}.
Write $\mathcal F_\xi(\alpha)$ for the image
on the full domain. Its rank is $\alpha r_0$
since projection to the first $\alpha$ blocks
at each point recovers the source vector.

For $a\in T$ put
\[
    P_a(z)=\prod_{c\in T\setminus\{a\}}(z-c)^L,\qquad
    \mathcal J_a f=\frac{f(a+\xi t)}{P_a(a+\xi t)}
                                         \pmod {t^{mN}} .
\]
Then $\mathcal F_\xi(\alpha)$ is precisely the
joint image of $\mathcal P_{\alpha r_0}$ under
these maps, interpreted as operators on blocks.
In fact the change of variables to numerators is
\[
       f(z)=\sum_{b\in T}\sum_{j<L}
                   x_{b j} P_b(z)((z-b)/\xi)^j .
\]
It is admissible by Lemma~\ref{lem:jetbounds}.
At $a=b$ its contribution to $\mathcal J_a f$
from column $bj$ is $t^j$. At $a\ne b$ it is
\[
      t^L\left(\frac{\xi}{a-b}\right)^{L-j}
                  \big(1+\xi t/(a-b)\big)^{j-L},
\]
so for $i\ge L$ we take term $i-L$ of the negative
binomial series. Its sign is $(-1)^{i-L}$ and its
upper binomial index is $(L-j)+(i-L)-1=i-j-1$.
The two exponents of $\xi/(a-b)$ add to $i-j$,
giving \eqref{eq:markcauchy}. Conversely
the first $L$ coefficients of all $\mathcal J_a f$
give the inverse change. Indeed they recover
each $x_{aj}$, so the two square matrices of
order $\alpha r_0 N$ are inverse. Both are
admissible and hence still inverse on the
blocks. In particular the joint map on numerators
is injective. These statements include the
zero domain when $\alpha=0$ or $T=\varnothing$.

Let $0\le l\le m$. In the target impose the
following neutral product condition $\mathcal O_l$.
At each marked $b$ take $M_b^m$. At each unmarked
$a$ set the first $l$ blocks to zero, leaving
the rest free. Write
\[
        S_{\alpha,l}=\mathcal F_\xi(\alpha)\cap\mathcal O_l,
       \qquad D_0=(\alpha r_0-lu_0)_+ .
\]
For $l+k\le m$ write $T_{l,k}$ for the projection
at the unmarked points to blocks $l$ through
$l+k-1$, numbering from zero. Then
$\mathcal O_l\cap\ker T_{l,k}=\mathcal O_{l+k}$.

\begin{prop}\label{prop:marklayer}
We have
\[
                    r(S_{\alpha,l})=r(\mathcal S_{D_0}).
\]
For $k\ge1$, $l+k\le m$ we have
\begin{equation}\label{eq:marklayer}
     \prod_{a\in U} E_a(D)^k
          \ \subseteq\ T_{l,k} S_{\alpha,l}
          \ \subseteq\ \prod_{a\in U} E_a(D_0+k r_0)^k,
\end{equation}
where the first inclusion requires $D\ge0$ and
$D+k r_0+l u_0<\alpha r_0$. In fact
\begin{equation}\label{eq:markwindowrank}
 r(T_{l,k} S_{\alpha,l})=
 r(\mathcal S_{D_0})-r(\mathcal S_{(D_0-ku_0)_+}).
\end{equation}
If $h=r_0-u_0\ge1$, one has the finer bounds
\begin{equation}\label{eq:markwindowbounds}
 \prod_{a\in U}\prod_{j<k}E_a(d_j)
 \ \subseteq\ T_{l,k} S_{\alpha,l}\ \subseteq\
 \prod_{a\in U}\prod_{j<k}E_a\big(D_0+(j+1)(h-1)\big),
\end{equation}
where $d_j=D_0-1-k(u_0-1)-j-(k-j)h$ and a negative
index denotes the zero space.
\end{prop}

\begin{proof}
The conditions at marked points are exactly
$J_{b,m}f\in M_b^m$ because scale change and
multiplication by a unit at $b$ are invertible
admissible maps on the jet, preserving powers
of the mark in both directions. At unmarked
points the zero conditions are equivalent to
divisibility of the numerator by
\[
                       P_U(z)=\prod_{a\in U}(z-a)^{lN}.
\]
Indeed use Lemma~\ref{lem:jetbounds} on the
first $l$ blocks at all those points.

Writing $f=P_U g$ therefore identifies
$S_{\alpha,l}$ isomorphically with
$\mathcal S_{D_0}$. The division and its inverse
are admissible and the product is a unit at
each marked point. If the bound on the
numerator is at most the degree of $P_U$,
the space is zero. This proves the rank formula for
$S_{\alpha,l}$. Its kernel under $T_{l,k}$ is precisely
$S_{\alpha,l+k}$. Subtracting ranks gives
\eqref{eq:markwindowrank}. In particular with no marks
the image rank is $\min(D_0,ku_0)$.

For $a\in U$, subtracting the initial $lN$
zeros in the expansion means that the $k$ blocks
read by the projection are obtained from the
coefficients modulo $t^{kN}$ of
\[
       \xi^{lN}\,
       \frac{\prod_{c\in U\setminus\{a\}}(a+\xi t-c)^{lN}}
                       {P_a(a+\xi t)}\,g(a+\xi t).
\]
They are thus $C_a J_{a,k}g$ for an invertible
lower triangular $C_a$, admissible together
with its inverse, by Lemma~\ref{lem:jetbounds}.
The first consequence of Lemma~\ref{lem:jetdiff}
gives the upper inclusion.

For the lower inclusion fix a single coordinate,
at $a$ in block $j$, $0\le j<k$. Take $w\in E_a(D)$
from the first jet block of some section in
$\mathcal S_{D+1}$. On the first $k$ blocks
at $a$ use the matrix sending the first block
to block $j$ with every other component zero.
Follow by $C_a^{-1}$. This composite is admissible
lower triangular. Lemma~\ref{lem:jetdiff} gives
a new section in $\mathcal S_{D+1+k r_0}$,
hence in $\mathcal S_{D_0}$ by padding, whose
projection has precisely $w$ in the chosen
coordinate and zero elsewhere. This uses the
vanishing jets at all other unmarked points.
Now add such sections for all the desired coordinates.

For \eqref{eq:markwindowbounds} take $h\ge1$. Block $j$
only uses the first $j+1$ input blocks by triangularity.
Apply the extraction following \eqref{eq:jetlocalcost}
with $k$ there replaced by $j+1$. This gives the upper
index $D_0+(j+1)h-j-1$.

For the lower bound fix $a,j$ with $d_j\ge0$. Put
\[
 H_a(z)=\prod_{c\in U\setminus\{a\}}(z-c)^{kN},
 \qquad g(z)=(z-a)^{jN}H_a(z)p(z).
\]
Multiplication by these factors preserves every marked
condition and kills the required jets at all other unmarked
points. At $a$, the first $j$ output blocks vanish.
On the remaining $k-j$ blocks the map from $J_{a,k-j}p$
to the output is invertible lower triangular. Indeed
multiplication by the jet of $H_a(a+t)$ is invertible,
the power $t^{jN}$ shifts by $j$ blocks, and $C_a$
restricts to an automorphism of the subspace with those
initial blocks zero. Its inverse preserves that subspace
as well. These matrices and inverses are admissible by
Lemma~\ref{lem:jetbounds} and coordinate restriction.

Given $w\in E_a(d_j)$, choose a section in
$\mathcal S_{d_j+1}$ with first block $w$ at $a$.
Retain only its first block in the jet of length $k-j$
blocks and follow this projection by the preceding inverse.
Apply \eqref{eq:jetlocalcost} to this lower triangular
transformation to obtain $p$. The resulting $g$ has just
the desired output $w$ in position $(a,j)$, and uses at most
\[
       d_j+1+(k-j)h+j+k(u_0-1)=D_0
\]
blocks. Summation gives the whole product on the left.
\end{proof}

\subsection{Radius and height}\label{sec:r18_height}
\sectionopening{In this subsection, we bound the height of the image of
\eqref{eq:markcauchy} by the sizes of the ratios
$\xi/(a-b)$. Theorem~\ref{th:marklow} uses this bound
before taking separate projections at the points of $U$.}

Call $\xi$ a radius for $T$ of size $R\ge0$
if for all $a\ne b$ in $T$
\begin{equation}\label{eq:markrad}
        \frac{\xi}{a-b}\in\mathcal O_K,\qquad
        \max_{\sigma:K\hookrightarrow\C}
             \left|\sigma\left(\frac{\xi}{a-b}\right)\right|
                                    \le e^R/2 .
\end{equation}
The entries in \eqref{eq:markcauchy} are then
integral. For the last case there, the ordinary
absolute value at any embedding is at most
$2^{i-j}(e^R/2)^{i-j}\le e^{R m N}$.
The other cases give the same bound. Hence
\eqref{eq:redimageheight} gives
\begin{equation}\label{eq:markht}
     H_K(S_{\alpha,l})\le H_K(\mathcal F_\xi(\alpha))
                                \le d_K R m\alpha r_0 .
\end{equation}
The first inequality uses supermodularity
of the zero-twist degree and neutrality of
$\mathcal O_l$.

A sharper estimate uses the identity rows in the matrix.
For $0\le\alpha\le m$ put
\[
 b_m(\alpha)=\alpha(m-\alpha)+\min(\alpha,m-\alpha).
\]
Then
\begin{equation}\label{eq:markweightedheight}
 H_K(\mathcal F_\xi(\alpha))\le d_K R r_0\, b_m(\alpha).
\end{equation}
Indeed after permuting rows the image is the graph over
the first $\alpha$ blocks at each point of the map to
the remaining blocks. Write $t=m-\alpha$ and
$P=d_K R\Delta_{K,\infty}$. Give source block $v<\alpha$
twist $(v-t)P$ and target block $\alpha\le u<m$ twist
$(u+1-t)P$ at every point. The map is permitted by
\eqref{eq:fits}, since for entries in these blocks
$i-j\le(u+1-v)N$ and the bound before \eqref{eq:markht}
is $e^{R(i-j)}$ at every embedding for a nonzero entry.
The graph degree at the concatenated twists equals the
full source degree by \eqref{eq:inftwist}.

Replace all negative twists by zero. This can only increase
the graph degree. Its increase from zero twists to these
nonnegative twists is bounded by the corresponding increase
on the full ambient space, by the comparison following
\eqref{eq:condfibre}. Subtracting the original full source
degree therefore bounds the height by
\[
 d_K R r_0\left(\sum_{v=0}^{\alpha-1}(t-v)_+
             +\sum_{u=\alpha}^{m-1}(u+1-t)_+\right).
\]
For $\alpha\le t$ the sums are $\alpha t-\alpha(\alpha-1)/2$
and $\alpha(\alpha+1)/2$. For $\alpha\ge t$ they are
$t(t+1)/2$ and $t\alpha-t(t-1)/2$. This proves
\eqref{eq:markweightedheight}, including the two endpoints.

For later use set $V_a(i)=E_a(i r_0)$.
\begin{thm}\label{th:marklow}
If \eqref{eq:markrad} holds, there are subspaces
$B_{a,i}$ of finite height for $a\in U$, $0\le i<m$
with
\begin{align}
   V_a(i)&\subseteq B_{a,i}\subseteq V_a(i+3),
       & \sum_{i<m}\operatorname{dist}(B_{a,i},V_a(i))&\le3,
                                          \label{eq:marknear}\\
       \sum_{a\in U}\sum_{i<m} H_K(B_{a,i})
           &\le \tfrac12 d_K R m(m-1)r_0 . \label{eq:marksmall}
\end{align}
For $m\ge2$ the right side of \eqref{eq:marksmall}
can be replaced by
\begin{equation}\label{eq:marksmallsharp}
 d_K R r_0\left(\frac{m^2-1}{6}
             +\frac{\lfloor m^2/4\rfloor}{m}-1\right).
\end{equation}
\end{thm}

\begin{proof}
Assume $m\ge1$ and $U\ne\varnothing$, the other
cases being empty. Apply the degree inequality
at zero twists to the maps $T_{l,1}$ on
$S_{\alpha,l}$. Their kernels are
$S_{\alpha,l+1}$, so summing over $0\le l<m$
and dropping the nonnegative terminal height gives
\[
 \sum_{l<m}H_K(T_{l,1}S_{\alpha,l})
 \le H_K(S_{\alpha,0})\le d_K R r_0\, b_m(\alpha)
\]
by neutrality of $\mathcal O_0$ and \eqref{eq:markweightedheight}.
Only $\alpha\ge2$ will be used. Sum for $2\le\alpha<m$
and average over $l$ to obtain a single $0\le l<m$ with
\[
 \sum_{2\le\alpha<m}H_K(T_{l,1}S_{\alpha,l})
 \le \frac{d_K R r_0}{m}\sum_{2\le\alpha<m} b_m(\alpha).
\]
This is at most the bound in \eqref{eq:marksmall} since
$b_m(\alpha)\le m\alpha$ for integral $\alpha\ge0$ in range.
For $m\ge2$ the sum of $\alpha(m-\alpha)$ over $0\le\alpha<m$
is $m(m^2-1)/6$. Summing $\min(\alpha,m-\alpha)$ on either
side of $m/2$ gives $\lfloor m^2/4\rfloor$. Removing the
terms at zero and one subtracts $m$, giving
\eqref{eq:marksmallsharp}. For $m=1,2$ the average is zero.

Put $q=\lfloor lu_0/r_0\rfloor+2$.
For $i+q<m$ apply \eqref{eq:marklayer} with
$\alpha=i+q$, $k=1$, $D=i r_0$. Since
$1<q-lu_0/r_0\le2$, the projected subspace
is between $\prod_{a\in U}V_a(i)$ and
$\prod_{a\in U}V_a(i+3)$. Order its coordinates
arbitrarily. Take the first coordinate image,
then the second on the kernel of the first,
and so on. Each image $B_{a,i}$ is between the
indicated bounds because the lower product is
contained in the subspace. The sum of the image
heights is at most the initial projected height
by successive kernel inequalities.

When $i+q\ge m$, take $B_{a,i}=W$. Indeed
$(i+3)r_0\ge m r_0-lu_0\ge m(r_0-u_0)$,
so $V_a(i+3)=W$ by \eqref{eq:markrank}.
These choices have height zero. Summing the remaining
heights proves \eqref{eq:marksmall} since the
indices $i+q<m$ are distinct and $q\ge2$. This also proves
\eqref{eq:marksmallsharp} when $m\ge2$. Finally the sum
of the distances for a given $a$ is bounded by
$\sum_{i<m}(r(V_a(i+3))-r(V_a(i)))\le3$,
by cancellation and the bound one on each rank.
For indices outside $a\in U$, $0\le i<m$ one may
set $B_{a,i}=W$.
\end{proof}

Each $V_a(i)$ has finite height. The content of
Theorem~\ref{th:marklow} is the bound on the
\emph{sum}, linear in $r_0$, obtained by projecting
one common layer for all points and all
$\alpha$ before taking the coordinate images.

\section{Separating clusters at a finite place}
\label{sec:markcluster}

\sectionopening{In this section, we compare the partial fractions
of Section~\ref{sec:markfractions} with those obtained separately
on each congruence class. Lemma~\ref{lem:markdist} bounds the
rank distance after reduction. Proposition~\ref{prop:markweighted}
sums the comparison over finite places, and
Theorem~\ref{th:markpartition} gives the estimate for values
that we will apply to adelic boxes.}

Assume $T\ne\varnothing$, $m\ge1$ and
\eqref{eq:markrad}. At a finite place $v$ write
$\mathfrak p_v$ for the prime ideal and $q_v=\Nm v$. Choose $\nu\in\Z$ with
$\operatorname{ord}_v\xi\ge\nu$ and partition
$T$ into the classes $B$ of
\[
              b\sim c\quad\Longleftrightarrow\quad
                        \operatorname{ord}_v(b-c)\ge\nu .
\]
This is an equivalence relation by the valuation
inequality. Denote the number of classes by $J$,
and the class of $b$ by $B(b)$. On each $B$
keep the marks at its points and set all the
other marks to $W$. Use a superscript $B$ for
the resulting constructions, $r_B=|B|$,
$u_B=|B\cap U|$, with $r_0=|T|$ and
$u_0=|U|$ as before. In particular
$V^B_a(i)=E^B_a(i r_B)$. Products over the
classes are understood to be rearranged into
the original order of the points.

\subsection{A truncated expansion}\label{sec:r18_truncate}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:markdist}
by expanding around one center in each class. The
truncated matrix factors through a space of rank at
most $J\eta$. A choice of scale within each class makes
both factors integral at $v$ and gives a smaller rank
bound when the classes are more widely separated.}

For $\eta>0$ set $A=\eta\log q_v\,\Delta_{K,v}$
and $\rho=\rho_A$ as in Theorem~\ref{th:redtwist}.
The height and degree here and below are
normalized for $K$.

\begin{lem}\label{lem:markdist}
For $0\le\alpha\le m$,
\begin{equation}\label{eq:markdist}
  \operatorname{dist}\left(\rho\mathcal F_\xi(\alpha),
                   \prod_B\rho\mathcal F^B_\xi(\alpha)\right)
                              \le 2J\eta .
\end{equation}
More precisely, for $J>1$ choose $z_B\in B$ and set
\[
 d_B=\min\big(\{\operatorname{ord}_v\xi\}\cup
       \{\operatorname{ord}_v(b-z_B):b\in B\setminus\{z_B\}\}\big),
 \qquad
 g_B=d_B-\max_{a\notin B}\operatorname{ord}_v(a-z_B).
\]
Then $g_B\ge1$ and the right side of \eqref{eq:markdist}
can be replaced by $2\eta\sum_B 1/g_B$.
\end{lem}
\begin{proof}
For $J=1$ the two spaces coincide. Otherwise $d_B\ge\nu$
and the exterior orders are strictly less than $\nu$.
Choose $\lambda_B\in K^\times$ attaining the minimum,
using $\xi$ or one of the nonzero differences.

First consider, for $\theta>0$, a projection onto the first
$\lfloor\theta N\rfloor$ coordinates out of
$\lceil\theta\rceil N$ at the fixed site,
taken as an endomorphism by padding with zeros.
Its image before reduction has rank $\theta$.
Indeed for every fixed positive integer $b$,
eventually $b\mid N$. In each whole block the
$b$ disjoint projections of size $N/b$ give
a direct sum decomposition, with equal ranks
by conjugating by permutation matrices on that
site. The ranks are therefore $1/b$.
Across the whole blocks the desired projection
includes the first $\lfloor b\theta\rfloor$ pieces
and is included in the first $\lceil b\theta\rceil$
pieces. These are relations of admissible
matrices on a member of the ultrafilter. Let
$b\to\infty$.

Let $C=C_\xi$ and $C^0$ its block diagonal
part for this partition, namely the direct
sum of the corresponding matrices on $B$.
Put $L=\alpha N$ and in class $B$ use
$H=H_B=\lfloor\eta N/g_B\rfloor$. The only possibly
nonzero entries of $C-C^0$ are for $b\in B$,
$a\notin B$, $i=L+j$ and column index
$L-1-s$ with $j,s\ge0$. Write $z=z_B$. By
\eqref{eq:markcauchy} each such entry is
\[
         (-1)^j\binom{j+s}{j}
                       \left(\frac{\xi}{a-b}\right)^{j+s+1}.
\]
It equals
\begin{equation}\label{eq:markmulti}
    \sum_{0\le t<H}
     (-1)^j\binom{j+t}{j}
          \left(\frac{\xi}{a-z}\right)^{j+t+1}
     \binom{t}{s}\left(\frac{b-z}{\xi}\right)^{t-s}
            \pmod{\mathfrak p_v^{\,g_B(H+1)}}
\end{equation}
in the local ring, interpreting terms with
$t<s$ as zero. To see this, put
$x=(b-z)/(a-z)$ and $y=\xi/(a-z)$. Both
have order at least $g_B$. Expand
$y^{j+s+1}(1-x)^{-j-s-1}$ up to terms in
$x^{\max(H-s,0)}$. The binomial identity
\[
        \binom{j+s}{j}\binom{j+t}{t-s}
                         =\binom{j+t}{j}\binom ts
\]
gives the displayed sum. The omitted part
has order at least
$g_B(j+s+1+\max(H-s,0))\ge g_B(H+1)$,
since the integral binomial expansion truncated
modulo $x^d$ is an inverse to $(1-x)^{j+s+1}$
there. This also covers the empty sum.

For $s\le t$ rewrite the summand as the product
\begin{equation}\label{eq:markintegralmoments}
 \underbrace{(-1)^j\binom{j+t}{j}
       \left(\frac{\xi}{a-z}\right)^{j+1}
       \left(\frac{\lambda_B}{a-z}\right)^t}_{\text{row factor}}
 \quad
 \underbrace{\binom ts\left(\frac{b-z}{\lambda_B}\right)^{t-s}
       \left(\frac{\xi}{\lambda_B}\right)^s}_{\text{column factor}} .
\end{equation}
The powers of $\lambda_B$ cancel. Each ratio is integral
at $v$ by the definition of $d_B$, even when $d_B<0$.
The intermediate indices are $(B,t)$ for $0\le t<H_B$.
Set the row factor to zero if $a\in B$ or $i<L$,
and the column factor to zero unless $b\in B$ and $s\le t$.
Pad the intermediate coordinates to $\lceil\eta/g_B\rceil N$
per class. The two matrices are admissible by
\eqref{eq:redbinomial}, since the ratios belong to a fixed
finite set and all exponents and binomial indices are $O(N)$.
Their product $P$ factors through the direct sum of the
projections above with $\theta=\eta/g_B$. Consequently
$r(\operatorname{im}P)\le\eta\sum_B1/g_B$ by rank-nullity.

The matrices $C,C^0,P$ are integral at $v$ and the entries
of $C-C^0-P$ in columns from $B$ have order at least
$g_B(H_B+1)>\eta N$. Corollary~\ref{cor:redblock} gives
$P_A=C_A-C^0_A$. Proposition~\ref{prop:redalgebra} gives
$\operatorname{im}P_A\subseteq\rho(\operatorname{im}P)$.
The common left inverse extracting the initial $\alpha$
blocks remains a left inverse after reduction. Thus
$C_A,C^0_A$ are injective and their images equal the
reductions of the respective images by inclusion and rank.
The latter reduction for $C^0$ is the product in
\eqref{eq:markdist} by compatibility with products.
If $C_A x=C^0_A y$, applying the common left inverse
forces $x=y$. Hence the intersection is exactly
$C_A(\ker P_A)$. Both images have rank $\alpha r_0$,
so their distance equals $2r_A(\operatorname{im}P_A)$.
This proves both bounds.
\end{proof}

\subsection{The rank change at one partition}\label{sec:r18_change}
\sectionopening{In this subsection, we use the class radii in
\eqref{eq:markclusterhyp} to bound the increase in
intersection rank. Lemma~\ref{lem:markloss} compares
the resulting defects at different depths. Its proof
uses the invariance of the defects under a change
of radius by a local unit.}

For $0\le\alpha,l\le m$ put
\[
 \begin{split}
    R(\alpha,l)&=r(\mathcal S_{(\alpha r_0-lu_0)_+}),\\
    L_v(\alpha,l)&=\sum_B R^B(\alpha,l)-R(\alpha,l),\\
    Z_A(\alpha,l)&=\rho_A\mathcal F_\xi(\alpha)
                                  \cap\rho_A\mathcal O_l,\qquad
    D_A(\alpha,l)=r_A(Z_A(\alpha,l))-R(\alpha,l).
 \end{split}
\]
Here $R(\alpha,l)=r(S_{\alpha,l})$ by
Proposition~\ref{prop:marklayer}. The letter $R$
without arguments denotes the radius bound.
Thus $D_A\ge0$ is the defect in
\eqref{eq:reddefect}. The notation $L_v$
also depends on the partition threshold $\nu$.
At any depth on $v$, the defect is unchanged
on replacing $\xi$ by any $\xi'$ of the same
order at $v$. Indeed with $\lambda=\xi'/\xi$,
the coordinate rescaling $x_{a i}\mapsto
\lambda^i x_{a i}$ takes the image for $\xi$
to that for $\xi'$ by \eqref{eq:markcauchy},
using the same rescaling on the source vector.
Explicitly, write $U_d(\lambda)$ for the diagonal
$\lambda^i$ on each point's $dN$ coordinates. Then
\[
 U_m(\lambda)C_\xi=C_{\xi'}U_\alpha(\lambda)
\]
since a nonzero entry in position $i,j$ changes
by $\lambda^{i-j}$. Both $U_m(\lambda)$ and its inverse
preserve the initial zero blocks and the powers of each
mark, the latter by support off the matrix site.
The matrices and inverses are admissible
by \eqref{eq:redbinomial} and integral at $v$.
The invariance following \eqref{eq:reddefsum}
applies. The same holds within each cluster, so the
radius may be changed separately in each cluster rank
defect. The distance comparison below keeps both spaces
in the same coordinates.

Choose $h,s_0>0$. Suppose
\begin{equation}\label{eq:markclusterhyp}
   r_B\ge s_0,\qquad
   \text{each $B$ has a radius $\xi_B$ of size
          $h^2s_0\log q_v$ with }
         \operatorname{ord}_v\xi_B=\operatorname{ord}_v\xi .
\end{equation}
The radius condition on $B$ uses only
differences inside $B$. Write
$A_h=h m s_0\log q_v\,\Delta_{K,v}$. For
any $h'>0$ put
\[
 \begin{split}
   F_{h'}(\alpha,l)&=\operatorname{dist}
       \left(Z_{A_{h'}}(\alpha,l),
                         \prod_B Z^B_{A_{h'}}(\alpha,l)\right),\\
   \mathcal E_{h'}(\alpha,l)&=D_{A_{h'}}(\alpha,l)+
                           \sum_B D^B_{A_{h'}}(\alpha,l).
 \end{split}
\]
These use the common radius $\xi$.
The quantity $\mathcal E_{h'}$ is a sum of rank defects,
distinct from the step subspaces $E_a(D)$.

\begin{lem}\label{lem:markloss}
Under the preceding hypotheses and for $h'\ge h$ we have
\begin{align}
     F_{h'}(\alpha,l)&\le 2h' m r_0,                \label{eq:markfar}\\
 -(2m+d_K\alpha)h r_0
              &\le L_v(\alpha,l)
                        \le D_{A_h}(\alpha,l)+2hm r_0,\label{eq:markloss}\\
    \mathcal E_{h'}(\alpha,l)&\le L_v(\alpha,l)
                              +(2m+2d_K\alpha)h r_0 . \label{eq:markdef}
\end{align}
More precisely, suppress $\alpha,l$ and put
\[
 \beta=m s_0\sum_B g_B^{-1},\qquad
 \gamma=\frac{d_K h^2 r_0}{m}b_m(\alpha),
\]
using Lemma~\ref{lem:markdist} and taking $\beta=0$
for one class. For every $t>0$,
\begin{equation}\label{eq:markdirected}
 \begin{aligned}
 F_t&\le 2\beta t,\qquad
  D_{A_t}-\gamma/t-\beta t\le L_v\le D_{A_t}+\beta t,\\
 \mathcal E_{h'}&\le L_v+\beta t+2\gamma/t
                               \qquad(0<t\le h').
 \end{aligned}
\end{equation}
In particular $L_v\ge-2\sqrt{\beta\gamma}$.
\end{lem}

\begin{proof}
Fix depth $A_t$ and write $X,Y$ for the two reduced
fraction spaces in \eqref{eq:markdist}. Their ranks are
both $\alpha r_0$, so each directed excess equals half
the distance and is at most $\beta t$ by
Lemma~\ref{lem:markdist} with $\eta=tms_0$.
Intersecting with $M=\rho_{A_t}\mathcal O_l$ contracts
each excess separately. Indeed
\[
 \operatorname{exc}(X\cap M,Y\cap M)
 =\operatorname{exc}(X\cap M,Y)
 \le\operatorname{exc}(X,Y)
\]
by modularity, and likewise in reverse. The products
defining $\mathcal O_l$ agree across the partition and
reduction preserves products. Thus the sum of these
two new excesses is $F_t$, while their difference is
\[
 D_{A_t}-\sum_B D^B_{A_t}-L_v .
\]
The sum is at most $2\beta t$ and the absolute difference
is at most $\beta t$.

Now replace $\xi$ by $\xi_B$ in each cluster defect.
By \eqref{eq:reddefsum}, neutrality and
\eqref{eq:markweightedheight},
\[
 t m s_0\log q_v\,D^B_{A_t}
  \le d_K h^2s_0\log q_v\,r_B b_m(\alpha).
\]
Consequently $0\le\sum_B D^B_{A_t}\le\gamma/t$,
giving the two bounds for $L_v$. For $t\le h'$ every
defect at $A_{h'}$ is at most its value at $A_t$ by
\eqref{eq:reddefect} and Proposition~\ref{prop:divdepth}.
Thus $\mathcal E_{h'}\le D_{A_t}+\gamma/t$, proving
\eqref{eq:markdirected}. Dropping $D_{A_t}\ge0$ in
the lower bound and taking the infimum of
$\beta t+\gamma/t$ gives the square-root bound,
by $t=\sqrt{\gamma/\beta}$ for positive parameters
and a one-sided limit otherwise.

Finally $\beta\le m s_0J\le mr_0$ and
$\gamma\le d_K h^2r_0\alpha$ since $b_m(\alpha)\le m\alpha$.
Use $t=h'$ for $F_{h'}$ and $t=h$ for the other two
estimates. These imply \eqref{eq:markfar}--\eqref{eq:markdef}
even with $2m$ replaced by $m$ in \eqref{eq:markloss}
and \eqref{eq:markdef}.
\end{proof}

\subsection{An average over the blocks}\label{sec:r18_mean}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:markweighted}
by summing \eqref{eq:markloss} for a fixed pair of
subspaces over disjoint divisors. The normalization
is chosen for use in Theorem~\ref{th:markpartition}.}

Fix positive integers $g,k$ with $m=gk$. Use
the normalized count
\[
          \mathcal C(T)=
             \frac{\sum_{\alpha=0}^{m-1}\sum_{j=0}^g
                                R(\alpha,jk)}
                              {m^2(g+1)r_0},
       \qquad
          \mathcal D_v=\sum_B\frac{r_B}{r_0}\mathcal C(B)
                                             -\mathcal C(T).
\]
The count lies in $[0,(m-1)/(2m)]$ since
$R(\alpha,l)\le\alpha r_0$. Write $\langle\cdot\rangle$
for the uniform average over $0\le\alpha<m$ and $0\le j\le g$.
Cancelling $r_B$ in the class terms gives
\[
 x_v(\alpha,j)=\frac{L_v(\alpha,jk)}{mr_0},
 \qquad \mathcal D_v=\langle x_v\rangle.
\]
Define
\[
 \kappa_v=\frac1{r_0}\sum_B\frac1{g_B},
 \qquad c_m=\left\langle\frac{b_m(\alpha)}{m^2}\right\rangle
       =\frac{m^2-1}{6m^2}+\frac{\lfloor m^2/4\rfloor}{m^3}.
\]
Use the gaps of Lemma~\ref{lem:markdist} and set $\kappa_v=0$
for one class. The formula for $c_m$ follows by the two sums
in the proof of Theorem~\ref{th:marklow}, including the
term at $\alpha=1$ when present. In particular
$c_m\le(m-1)/(2m)$ since $b_m(\alpha)\le m\alpha$.

\begin{prop}\label{prop:markweighted}
Let $S$ be any finite set of finite places for
which \eqref{eq:markclusterhyp} holds with the
same $h$, using possibly different $\nu_v$
and $s_v=s_0(v)$. Then
\begin{align}
       \mathcal D_v&\ge
             -\left(2+\frac{d_K(m-1)}{2m}\right)h ,
                                                 \label{eq:markdrop}\\
     \sum_{v\in S} h s_v\log q_v\,(\mathcal D_v-2h)
                  &\le d_K R\,\frac{m-1}{2m}.     \label{eq:markweight}
\end{align}
In fact for arbitrary $\tau_v>0$ one has
\begin{equation}\label{eq:markvariableweight}
 \sum_{v\in S}\log q_v\,\tau_v
          (\mathcal D_v-\kappa_v\tau_v)\le d_K R c_m .
\end{equation}
There is also a quadratic bound, writing $x_+=\max(x,0)$,
\begin{equation}\label{eq:markquadratic}
 \sum_{\substack{v\in S\\\kappa_v>0}}
       \frac{\log q_v}{\kappa_v}(\mathcal D_v)_+^2
 \le \sum_{\substack{v\in S\\\kappa_v>0}}
       \frac{\log q_v}{\kappa_v}\langle(x_v)_+^2\rangle
 \le 4d_K R c_m .
\end{equation}
These last two bounds only require the common radius
\eqref{eq:markrad} and the partitions of
\S\ref{sec:markcluster} with $\nu_v\le\operatorname{ord}_v\xi$.
They do not require the separate class radii or minimum
class sizes in \eqref{eq:markclusterhyp}.
\end{prop}

\begin{proof}
Fix $\alpha,j$. For each $v$ take
$A(v)=\tau_v m\log q_v\,\Delta_{K,v}$. The upper bound
in \eqref{eq:markdirected} uses only the common intersection
comparison, before changing radii. Explicitly the difference
of the two intersected ranks has absolute value at most
$\tau_v m\sum_B1/g_B$ by Lemma~\ref{lem:markdist}
and contraction of directed excesses. Dropping the nonnegative
class defects yields
\[
 x_v(\alpha,j)\le \frac{D_{A(v)}(\alpha,jk)}{mr_0}
                       +\kappa_v\tau_v .
\]
For one class $x_v=0$ directly. The pair
$\mathcal F_\xi(\alpha),\mathcal O_{jk}$ is fixed across
the places. Its second member is neutral, and the divisors
$A(v)$ are disjoint with degrees $m\tau_v\log q_v$.
Equations \eqref{eq:reddefsum} and \eqref{eq:markweightedheight}
therefore give
\begin{equation}\label{eq:markpairweight}
 \sum_{v\in S}\log q_v\,\tau_v(x_v-\kappa_v\tau_v)
 \le \frac{\sum_{v\in S}\partial A(v)\,D_{A(v)}(\alpha,jk)}
           {m^2r_0}
 \le d_K R\,\frac{b_m(\alpha)}{m^2}.
\end{equation}
Averaging with fixed $\tau_v$ proves \eqref{eq:markvariableweight}.
Alternatively for this pair alone retain the places with
$x_v>0$ and choose $\tau_v=x_v/(2\kappa_v)$ there.
Their $\kappa_v$ are positive. Substituting and then
averaging gives the second inequality in
\eqref{eq:markquadratic}. The first follows from
$(\langle x_v\rangle)_+\le\langle(x_v)_+\rangle$
and Cauchy--Schwarz.

Under \eqref{eq:markclusterhyp}, $s_v\kappa_v\le1$.
Taking $\tau_v=h s_v$ in \eqref{eq:markvariableweight}
thus proves \eqref{eq:markweight} even with $2h$ replaced
by $h$. For the lower bound, divide the lower estimate
in \eqref{eq:markdirected} at $t=h$ by $mr_0$, discard
the nonnegative global defect and average. This gives
\[
 \mathcal D_v\ge-h(s_v\kappa_v+d_K c_m),
\]
which implies \eqref{eq:markdrop}.
\end{proof}

At $l=0$ the lower bound in \eqref{eq:markloss}
also gives the unaveraged comparison
\[
    r(\mathcal S_{\alpha r_0})\le
        \sum_B r(\mathcal S^B_{\alpha r_B})
                                  +(2+d_K)h m r_0
            \qquad(0\le\alpha\le m).
\]

\subsection{From counts to distances between values}\label{sec:r18_values}
\sectionopening{In this subsection, we prove Theorem~\ref{th:markpartition}.
One common shift allows us to use \eqref{eq:marklayer}
both on $T$ and on every class. The two defects of
Lemma~\ref{lem:r18_defects} occur at adjacent levels
$l$ and $l+k$, so each enters the sum at most twice.}

\begin{thm}\label{th:markpartition}
Assume \eqref{eq:markclusterhyp} and suppose
the proportions of unmarked points satisfy
\[
               |u_B/r_B-u_0/r_0|\le 1/g
                                  \qquad\text{for every }B.
\]
Then for every $h'\ge h$ one has
\begin{equation}\label{eq:markcong}
 \begin{split}
   &\sum_{a\in U}\frac1m\sum_{i<m}
             d_{A_{h'}}(V_a(i),V^{B(a)}_a(i))\\
   &\quad\le r_0\left(
          \frac{10}g+2h'
            +2(g+1)\big(\mathcal D_v+(2+d_K)h\big)\right).
 \end{split}
\end{equation}
More generally, retain \eqref{eq:markclusterhyp} but allow
arbitrary proportions $\theta=u_0/r_0$ and $\theta_B=u_B/r_B$.
In \eqref{eq:markcong} one can replace $10/g$ by
\begin{equation}\label{eq:markoffset}
 \frac{(4k+2)u_0}{mr_0}
 +\frac{1}{gmr_0}\sum_{j<g}\sum_B u_B
     \left|\lfloor jk\theta\rfloor-\lfloor jk\theta_B\rfloor\right|.
\end{equation}
In particular the original proportion hypothesis allows $7/g$.
\end{thm}

\begin{proof}
Fix $l=jk$, $0\le j<g$. Use a common numerator index
$\alpha=i+b$ for $0\le i<m$, where
\[
 b=\lfloor l\theta\rfloor+k+1,\qquad
 e_B=\lfloor l\theta\rfloor-\lfloor l\theta_B\rfloor .
\]
Compare index $i$ on $T$ with index $i+e_B$ on $B$.
Extend each increasing sequence $V_a$ by zero at negative
indices. In either system write $p$ for its proportion,
$n$ for its value index and $r$ for its number of points.
Then
\[
 \alpha=n+\lfloor lp\rfloor+k+1,\qquad
 n+k<\alpha-lp\le n+k+1 .
\]
Write $w=2k+1$. For $\alpha<m$ we obtain in the notation
of the system in question
\begin{equation}\label{eq:markcommon}
 \prod_{a\ {\rm unmarked}} V_a(n)^k
       \subseteq T_{l,k} S_{\alpha,l}
       \subseteq\prod_{a\ {\rm unmarked}} V_a(n+w)^k .
\end{equation}
For $n\ge0$ use the strict lower inequality in
\eqref{eq:marklayer} with $D=nr$, and for $n<0$ the
lower product is zero. If $\alpha-lp\le0$ the section
space is zero. Otherwise the upper index in
\eqref{eq:marklayer} is $(\alpha-lp+k)r\le(n+w)r$.

Put $A=A_{h'}$ and $G_a(n)=r(V_a(n+w))-r(V_a(n))$,
with the corresponding notation on a class. By order,
products and rank preservation, \eqref{eq:markcommon}
and \eqref{eq:redtwodefects} give on $T$
\[
 \begin{split}
   &\operatorname{dist}\left(
            T_{l,k} Z_A(\alpha,l),\prod_{a\in U}
                                        (\rho_A V_a(i))^k\right)\\
   &\quad\le D_A(\alpha,l)+D_A(\alpha,l+k)
                                        +k\sum_{a\in U}G_a(i).
 \end{split}
\]
On $B$ the same estimate uses $i+e_B$ in place of $i$.
In applying \eqref{eq:redtwodefects} the two
conditions are $\mathcal O_l$ and
$\mathcal O_l\cap\ker T_{l,k}=\mathcal O_{l+k}$.
In the reduced system we have
\[
          Z_A(\alpha,l)\cap\ker T_{l,k}=Z_A(\alpha,l+k)
\]
by the kernel identity in the proof of that
estimate.

For a scalar matrix $T_*$ and specified $X,Y$
in a ranked space one has
\[
 \operatorname{dist}(T_*X,T_*Y)
   \le\operatorname{dist}(X,Y)
           -\operatorname{dist}(X\cap\ker T_*,Y\cap\ker T_*).
\]
Indeed $T_*X\cap T_*Y$ contains $T_*(X\cap Y)$,
so subtract twice the rank of the latter from
the sum of the image ranks and apply rank-nullity.
Apply this to the two subspaces defining
$F_{h'}(\alpha,l)$ with $T_*=T_{l,k}$. Under
the identification by clusters this projection
is the corresponding product of projections.

Consequently the distance between the two
projected solution spaces is at most
$F_{h'}(\alpha,l)-F_{h'}(\alpha,l+k)$, a
nonnegative difference. The triangle inequality,
including the preceding estimate for each cluster,
therefore gives
\begin{align*}
 &k\sum_B\sum_{a\in B\cap U}d_A(V_a(i),V^B_a(i+e_B))\\
 &\quad\le k\sum_B\sum_{a\in B\cap U}\big(G_a(i)+G^B_a(i+e_B)\big)
       +F_{h'}(\alpha,l)-F_{h'}(\alpha,l+k)\\
 &\hspace{55mm}{}+ \mathcal E_{h'}(\alpha,l)+\mathcal E_{h'}(\alpha,l+k).
\end{align*}
If $\alpha\ge m$ the same inequality holds with only
the gap terms. Indeed $n+w=\alpha-\lfloor lp\rfloor+k
\ge m(1-p)$ in each system, so both upper values are
full by \eqref{eq:markrank}. Compare via the full space.

For any increasing sequence of subspaces of rank at most
one, the sum over any finite interval of the rank differences
at a forward shift $w$ is at most $w$, by cancellation.
Thus summing over $i<m$ contributes at most $2kwu_0$ for the gaps.
To restore the original class indices, use the triangle
inequality and
\[
 \sum_{i<m}d_A(V^B_a(i+e_B),V^B_a(i))\le |e_B|.
\]
Indeed nested spaces remain nested with unchanged ranks
after reduction, so the same cancellation applies in either
direction. The additional error is $k\sum_B u_B|e_B|$.
The remaining terms are nonnegative in the indicated pairs
and use distinct $\alpha$ for fixed $l$, so we may sum
these over all $0\le\alpha<m$.
Now sum over $0\le j<g$, $l=jk$. The $F_{h'}$
differences telescope, leaving a total at most
$2h' m^2 r_0$ by \eqref{eq:markfar}. Each
$\mathcal E_{h'}(\alpha,jk)$ occurs at most twice, and
by \eqref{eq:markdef}
\[
 \sum_{\alpha<m}\sum_{j=0}^g \mathcal E_{h'}(\alpha,jk)
        \le m^2(g+1)r_0\big(\mathcal D_v+(2+d_K)h\big).
\]

On the left each distance now occurs with coefficient
$gk=m$. Dividing by $m^2$ gives the claimed replacement
\eqref{eq:markoffset}, since $2gkw/m^2=(4k+2)/m$.
If $|\theta-\theta_B|\le1/g$, then
$l|\theta-\theta_B|\le k$ and hence $|e_B|\le k$
because $k$ is an integer. As $\sum_B u_B=u_0\le r_0$,
\eqref{eq:markoffset} is at most $(5k+2)/m\le7/g$.
This proves \eqref{eq:markcong}.
\end{proof}

Thus one may use the common constant
$C=\max(10,2+d_K)$ in the following weaker
form of these conclusions. At $l=0$ the rank per
point for $T$ exceeds the weighted average of the ranks
per point for the classes by at most $Chm$. The normalized
count difference satisfies
$\mathcal D_v+Ch\ge0$, and
\[
  \sum_{v\in S}h s_v\log q_v\,(\mathcal D_v-Ch)
                       \le C R .
\]
The right side of \eqref{eq:markcong} can be
replaced by $C r_0(g^{-1}+h'+g(\mathcal D_v+Ch))$.
Indeed $2(g+1)\le4g$ and the last parenthesis
is nonnegative by \eqref{eq:markdrop}. The same
constant suffices in \eqref{eq:marknear}
and \eqref{eq:marksmall} with bounds $C$
and $C R m^2 r_0$, respectively.

\section{Idele classes and bounded products of prime powers}
\label{sec:boundedprime}

\sectionopening{In this section, we prove Theorem~\ref{th:ideleprime}.
For any neighborhood of the identity in the idele class group,
a bounded number of prime powers suffices for approximation
at large positive length. The bound is independent of the
finite set of excluded places. This order of choices will
allow us to apply Theorem~\ref{th:markpartition} to adelic
boxes in Section~\ref{sec:adcountlimit}.}

\subsection{Conventions and a lattice bound}\label{sec:r19_idele}
\sectionopening{In this subsection, we fix the absolute values and measures
and prove Lemma~\ref{lem:idelelattice}. Its lattice bound
gives compactness of the norm-one idele class group and
will also yield the counting estimates in
Lemma~\ref{lem:adcounts}.}

Continue with the number field $K$ of degree
$d=d_K$. Write $\mathcal O=\mathcal O_K$ and
\[
      K_\infty=\R^{r_1}\times\C^{r_2},\qquad
      d=r_1+2r_2 .
\]
Use one embedding from each complex pair.
For $z_\infty\in K_\infty$ put
$\|z_\infty\|=\max_w |z_w|$ with ordinary
absolute values, and
$|z_\infty|_*=\prod_w |z_w|^{d_w}$ with
$d_w=1$ at real places and $2$ at complex
places. We use ordinary Lebesgue measure with
two real coordinates per complex coordinate.
For finite $v$ let $K_v$ be the completion,
$\mathcal O_v$ its ring of integers, $\varpi_v$
a uniformizer and $q_v=\Nm v$. Use
$|x_v|_v=q_v^{-\operatorname{ord}_v x_v}$.
Thus a nonzero principal element has product
of absolute values one.

For the product formula with exactly these
exponents see \cite[Thms.~7.14--7.15,
pp.~111--112]{Milne}. For a nonzero fractional
ideal $\mathfrak a$ put
$N\mathfrak a=\prod_v q_v^{\operatorname{ord}_v\mathfrak a}$.
Viewed additively in $K_\infty$, $\mathfrak a$
is a full lattice of covolume
\begin{equation}\label{eq:idelecovol}
    c_K N\mathfrak a,\qquad
        c_K=2^{-r_2}|\operatorname{disc}K|^{1/2}.
\end{equation}
This is \cite[Prop.~4.26, p.~79]{Milne}
for integral ideals, with the above Lebesgue
measure. The ideal norm equals the additive
index by \cite[definition preceding Prop.~4.2 and
Prop.~4.2(a), p.~69]{Milne}.
For the fractional case clear denominators by
a positive integer $b$. Both sides scale by
$b^d$, by ordinary change of variables and
\eqref{eq:fieldweights}.

Write $\widehat{\mathcal O}=\prod_{v<\infty}\mathcal O_v$.
We use the adeles $\mathbb A_K$ and ideles
$\mathbb A_K^\times$ in their restricted product
topologies, with local factors $\mathcal O_v$
and $\mathcal O_v^\times$ respectively outside
finite sets. In particular the maximal unit
product $\widehat{\mathcal O}^{\,\times}$ is
open in the finite ideles. Each $\mathcal O_v$
is compact. Indeed the quotients
modulo $\varpi_v^j$ are $\mathcal O/\mathfrak p_v^j$
for $j\ge1$. Indeed $K$ is dense in its
completion and the elements of $K$ with
nonnegative order form the localization at
$\mathfrak p_v$.

For the latter assertion the denominator ideal
$\{b\in\mathcal O:bx\in\mathcal O\}$ of such
an element $x$ has zero exponent at $v$, by
ideal factorization, so contains a denominator
outside $\mathfrak p_v$. These denominators
are invertible modulo $\mathfrak p_v^j$.
The quotients have $q_v^j$ elements, giving
total boundedness. Completeness proves compactness.
This also gives compactness for the local units,
which are closed. The countable products of
these compact metric spaces are compact by
diagonal subsequences.

Put
\[
   |x|=|x_\infty|_*\prod_{v<\infty}|x_v|_v,\qquad
   C_K=\mathbb A_K^\times/K^\times,\qquad
       \lambda(x)=-\log|x| .
\]
Use square brackets for idele classes when
needed. The length $\lambda$ descends to $C_K$.
For the prime idele $\pi_v$ with entry $\varpi_v$
at $v$ and one elsewhere we have
$\lambda(\pi_v)=\log q_v$. For an integer $b\ge1$
write
\[
   U(b)=\{u:u_\infty=1,\ u_f\in\widehat{\mathcal O}^{\,\times},
                   \ u_f-1\in b\widehat{\mathcal O}\}.
\]
Here subscript $f$ denotes all finite coordinates.
These are compact subgroups. We also use the
notation for their images in $C_K$.

\begin{lem}\label{lem:idelelattice}
For an idele $x$ put
$\mathfrak a(x)=\prod_v\mathfrak p_v^{-\operatorname{ord}_v x_v}$
over the finite places. Then
$\Lambda_x=x_\infty\mathfrak a(x)$ in $K_\infty$
has covolume $c_K|x|$. There is a constant
$C_0\ge1$, depending only on $K$, with the following
properties.

\begin{enumerate}
\item There exists $\beta\in K^\times$ with
$x_f\beta\in\widehat{\mathcal O}$ and
$\|x_\infty\beta\|\le C_0|x|^{1/d}$. In this
choice $0\le\operatorname{ord}_v(x_v\beta)$
for all finite $v$, with equality if $q_v>C_0^d$.
\item The lattice $\Lambda_x$ has a fundamental parallelepiped
based at zero of diameter $\le C_0|x|^{1/d}$.
Every nonzero vector of $\Lambda_x$ has norm at least
$|x|^{1/d}$.
\item The kernel of $\lambda$ on $C_K$ is compact.
\end{enumerate}
\end{lem}
\begin{proof}
The determinant of multiplication by $x_\infty$
in real coordinates has absolute value
$|x_\infty|_*$. Also
$N\mathfrak a(x)=\prod_{v<\infty}|x_v|_v$,
giving the covolume by \eqref{eq:idelecovol}.
The ball of radius $r$ in the maximum norm is a product
of real intervals and complex discs, of volume
$2^{r_1}\pi^{r_2}r^d$. Choose $c\ge1$ so that this
volume at $r=c/2$ exceeds $c_K$. Dilate it by $|x|^{1/d}$. Some two
distinct points of the resulting ball differ by a lattice vector.
Indeed the integral of the multiplicity of the ball modulo
the lattice over a fundamental parallelepiped equals the
volume of the ball, which exceeds the covolume.
The difference has the form $x_\infty\beta$
with $\beta\in\mathfrak a(x)\setminus\{0\}$,
giving the desired bound with $c$. It satisfies
\[
       1\le\prod_{v<\infty}q_v^{\operatorname{ord}_v(x_v\beta)}
             =|x_\infty\beta|_*/|x|\le c^d .
\]
This gives the valuation assertion. The lower inequality
holds for every nonzero $\beta\in\mathfrak a(x)$, so
$\|x_\infty\beta\|^d\ge |x_\infty\beta|_*\ge|x|$.

For the chosen short vector form the integral ideal
$\mathfrak c=(\beta)\mathfrak a(x)^{-1}$. Its exponents
are precisely $\operatorname{ord}_v(x_v\beta)$, so
$N\mathfrak c\le c^d$. There are only finitely many such
ideals. Indeed each contains $(N\mathfrak c)\mathcal O$
since its additive quotient has order $N\mathfrak c$,
and each of the resulting finite quotients has only finitely
many subgroups. Choose a lattice basis of $\mathfrak c^{-1}$
for each possibility. The identity
\[
             \Lambda_x=(x_\infty\beta)\mathfrak c^{-1}
\]
shows that the corresponding basis multiplied by
$x_\infty\beta$ generates the whole lattice. Multiplication
in the maximum norm has operator norm at most $c|x|^{1/d}$
here. Taking $C_0$ to be $c$ times the maximum of one and
the finitely many basis parallelepiped diameters proves
the second assertion.

When $|x|=1$, the ideal $\mathfrak c$ fixes all finite
valuations of $x_f\beta$. Thus the finite components lie
in finitely many translates of the compact unit product.
At each infinite place $w$ we have
\[
 1\le |x_\infty\beta|_*
       \le |x_w\beta|^{d_w}c^{d-d_w},
 \qquad |x_w\beta|\le c .
\]
These closed annuli are compact in the multiplicative
groups. Intersect their product and the indicated finite
translates with the norm-one condition, closed by continuity
of the norm on the restricted product. This compact set maps
onto the kernel of $\lambda$, proving the last assertion.
\end{proof}

The idele class group is Hausdorff. In fact
$K^\times$ is a discrete closed subgroup.
An element with unit finite coordinates lies
in $\mathcal O$ and is isolated in the infinite
coordinates by \eqref{eq:idelecovol}. This
isolates the identity, hence every point of
the subgroup. To see closedness take a symmetric
identity neighborhood with square meeting the
subgroup only at one. Each translate contains
at most one subgroup element and thus cannot
contain any other point of the closure.
Quotienting further by $U(b)$ also gives a
Hausdorff group since the subgroup is compact.

\subsection{Characters on a fixed finite level}\label{sec:r19_characters}
\sectionopening{In this subsection, we prove separation by characters
on the norm-one subgroup in Lemma~\ref{lem:idelechar} and
density of the subgroup generated by primes outside any
fixed finite set containing the places dividing the level
in Lemma~\ref{lem:ideleout}. We use both results in
Theorem~\ref{th:ideleprime}.}

Let $G=C_K/U(b)$ and $A=\ker(\lambda:G\to\R)$.
The positive real scalar $e^{-t/d}$ at every
infinite place and units one at the finite
places gives a continuous section of length
$t$, so $G\simeq A\times\R$.

\begin{lem}\label{lem:idelechar}
Continuous characters of $A$ into the unit
circle separate points. For any identity
neighborhood $W_0$ in $A$ there is a real
trigonometric polynomial $P$ on $A$, a finite
linear combination of characters, whose constant
coefficient is positive and which is nonpositive
outside $W_0$.
\end{lem}
\begin{proof}
The image $A_0$ of the connected archimedean
norm-one group, with positive components at
the real places and trivial finite part, is open
in $A$. Its preimage in the norm-one ideles
contains the product of that archimedean group
with the finite unit subgroup of level $b$,
open there. Since $A$ is compact by
Lemma~\ref{lem:idelelattice}, $A_0$ is also
closed, compact and of finite index.

Writing logarithms of the moduli with their
one linear relation, and real lifts of the
complex arguments, gives an open surjection
$\R^{d-1}\to A_0$. Openness follows from
openness of the exponential charts and of
the quotient map on multiplying the finite
coordinates by the unit subgroup of level $b$.
Its kernel is discrete. Near zero in these
coordinates a principal element times such a
unit has integral unit finite coordinates, so
the principal element is one if its infinite
coordinates are sufficiently close to one.
The lifted arguments then vanish near zero.
The kernel spans $\R^{d-1}$ since otherwise
a nonzero real linear form killing it would
map the compact $A_0$ onto $\R$.

Choose a real basis in the kernel. Its integer
span has finite index there, by discreteness
and reduction into a bounded fundamental
parallelepiped. In these coordinates the kernel
is therefore between $\Z^{d-1}$ and
$b'^{-1}\Z^{d-1}$ for some integer $b'>0$.
It has an integral basis of full rank, by
projecting to the first coordinate, choosing a
lift of the positive generator and inducting
on the subgroup with first coordinate zero.
Thus $A_0$ is a torus, including the possible
zero-dimensional case, and its coordinate
characters separate points.

A character on $A_0$ extends to $A$ by adjoining
one coset at a time. For an element $u$ of
order $n$ modulo the current subgroup choose
an $n$th root of the value assigned to $u^n$.
Assigning this root to $u$ gives a well-defined
character on the enlarged subgroup by division
of exponents by $n$, continuous since the cosets
are open. The same elementary argument starting
from a cyclic subgroup of the finite quotient
$A/A_0$ separates nonidentity cosets. This
proves separation on $A$.

We can bound the number of characters needed using only
the torus coordinates and the finite index $f=[A:A_0]$.
For each nonidentity coset choose a quotient character
detecting it and average the first $n$ powers of that
character, starting with power zero, where $n$ is its
order. The geometric sum is the indicator of its kernel.
Multiplying these averages gives $\mathbf1_{A_0}$, with
nonnegative coefficients and constant coefficient at least
$f^{-(f-1)}$ since $n\le f$. For $f=1$ take the empty
product. There are at most $f$ distinct quotient characters
in this expansion. Indeed distinct characters are orthogonal
for the uniform average over the finite quotient, since
translation by an element on which their ratio is nontrivial
forces the average of the ratio to vanish.

Shrink $W_0$ to an open neighborhood and extend the $d-1$
coordinate characters of $A_0$ to characters $\chi_i$ of $A$.
On $A_0$ the product
\[
 B(x)=\prod_{i=1}^{d-1}|(1+\chi_i(x))/2|^2
\]
equals one only at the identity. Hence on $A_0\setminus W_0$
it is bounded by $c<1$ by compactness, taking $c=0$ for
the empty set. For $n\ge1$ set
\[
             P=\mathbf1_{A_0}(B^n-c^n).
\]
On $A_0$ only the term with all coordinate exponents zero
can be constant, since the coordinates vary independently.
Consequently the constant coefficient on $A$ is that of
$\mathbf1_{A_0}$ times
$(4^{-n}\binom{2n}{n})^{d-1}-c^n$. This is positive for
large $n$ since the central binomial coefficient is at least
$4^n/(2n+1)$. The polynomial has the required sign and
uses at most $f(2n+1)^{d-1}$ distinct characters, including
the constant. This also covers $d=1$.
\end{proof}

\begin{lem}\label{lem:ideleout}
For any finite set $S$ of finite places including
those dividing $b$, the classes of the $\pi_v$,
$v\notin S$, generate a dense subgroup of $G$.
In fact, fix any $w\notin S$. Products with integral
exponents at $w$ and nonnegative exponents at the other
allowed places are already dense.
\end{lem}
\begin{proof}
Fix an idele $x$. Let $F$ consist of $S$ and the finite
places other than $w$ where $x_v$ is not a unit. For
$v\in F$ choose $n_v\ge1$ so large that
\[
 \beta\in x_v^{-1}+\mathfrak p_v^{n_v}\mathcal O_v
 \quad\Longrightarrow\quad
 x_v\beta\in\mathcal O_v^\times,\quad
 x_v\beta-1\in b\mathcal O_v .
\]
Indeed take $n_v+\operatorname{ord}_v x_v\ge
\max(1,\operatorname{ord}_v b)$. A simultaneous solution
$\beta_0\in K$ integral outside $F$ exists. Choose a positive
integer $D$ clearing the denominators of all $x_v^{-1}$
at $F$. For $v\in F$ prescribe the numerator $D\beta_0$
to be congruent to $D x_v^{-1}$ modulo
$\mathfrak p_v^{n_v+\operatorname{ord}_v D}$. At each
other prime dividing $D$ prescribe zero modulo
$\mathfrak p_v^{\operatorname{ord}_v D}$. These conditions
on an integral numerator are soluble by the local quotient
description in \S\ref{sec:r19_idele} and the Chinese
remainder theorem \cite[Thm.~1.14, p.~20]{Milne},
since the prime powers are pairwise coprime.

Put $\mathfrak a=\prod_{v\in F}\mathfrak p_v^{n_v}$.
For any $M\ge0$ we may add to $\beta_0$ an element of
$\mathfrak a\mathfrak p_w^{-M}$ without changing the
specified congruences or integrality outside $F\cup\{w\}$.
By Lemma~\ref{lem:idelelattice} this lattice has a
fundamental parallelepiped of diameter at most
$C_0(N\mathfrak a)^{1/d}q_w^{-M/d}$, using an idele
with infinite components one and finite valuations the
negatives of the ideal exponents. Thus we can choose
$\beta$ in this coset arbitrarily close to $x_\infty^{-1}$
at infinity, in particular nonzero.

Now $e_v=\operatorname{ord}_v(x_v\beta)$ vanishes on $S$
and is nonnegative away from $w$. Only finitely many
$e_v$ are nonzero. The idele $x\beta\prod_{v\notin S}
\pi_v^{-e_v}$ has finite part in the level subgroup,
since every prime dividing $b$ lies in $S$. Its infinite
part is as close to one as desired. This proves the
density assertion in the quotient.
\end{proof}

\subsection{Approximation by a bounded number of prime powers}\label{sec:r19_primepowers}
\sectionopening{In this subsection, we prove Theorem~\ref{th:ideleprime}.
We first use two independent lengths and a finite set
of characters to obtain approximation with integral
exponents. Compactness modulo the powers of one prime
then gives nonnegative exponents at sufficiently large length.}

\begin{thm}\label{th:ideleprime}
For every identity neighborhood $V$ in $C_K$
there is an integer $B\ge1$ such that for
every finite set $S$ of finite places there
are $v_1,\ldots,v_j\notin S$, $j\le B$, and
$L$ with the following property. Every
$y\in C_K$ with $\lambda(y)\ge L$ has
\begin{equation}\label{eq:ideleprime}
       y\prod_{i=1}^j[\pi_{v_i}]^{-n_i}\in V
                       \qquad(n_i\in\Z_{\ge0}
                                   \text{ suitably chosen}).
\end{equation}
The $v_i$ can be taken over distinct rational primes.
Outside a finite set depending only on $V$ and $K$, any
$v_1\notin S$ may be prescribed. The remaining places,
$L$ and a common upper bound for $n_2,\ldots,n_j$ may
depend on $S$ and $v_1$, independently of $y$. We do
not require residue degree one.
\end{thm}

\begin{proof}
Use the restricted product topology to choose
$b$ and an open identity neighborhood $V_1$
in $G=C_K/U(b)$ whose full inverse image lies
in $V$. Indeed one may start with an open
archimedean neighborhood times a finite unit
subgroup of sufficiently large level and
take its image. Shrink $V_1$ so that $|\lambda|<1$ there.
Choose $P$ as in Lemma~\ref{lem:idelechar} for
$W_0=V_1\cap A$, and let $r$ be the number of distinct
nontrivial characters with nonzero coefficient in $P$.
With $f=[A:A_0]$ and the power $n\ge1$ from that proof, take
\begin{equation}\label{eq:ideleprimecount}
 B=2+\min\left\{r,\ d-1+\sum_{s=0}^{d-1}
 \left\lfloor\log_2\bigl(f(s!\,n^s)^s\bigr)\right\rfloor\right\}.
\end{equation}
All these choices depend only on $V$ and $K$.
Now fix $S$ and enlarge it to include the places dividing $b$.

In $G$ take two allowed prime classes $p_1,p_2$
above distinct rational primes, starting with any prescribed
$v_1$ outside the enlarged set. Their lengths
have irrational ratio, by unique factorization
since the norms are powers of distinct primes.
The closed subgroup $H$ they generate has
length image all of $\R$. Indeed the image is
closed under projection from $A\times\R$ since
$A$ is compact, and the integer combinations
of the two lengths are dense.

For the density, taking many multiples of the
second length modulo the first yields nonzero
differences arbitrarily close to a multiple of
the first. Multiples of arbitrarily small
positive differences approximate every real
number. Consequently $G=AH$ and
\[
                         G/H\simeq A/(A\cap H)
\]
topologically, by the continuous bijection from
the compact group on the right to the Hausdorff
group on the left.

Let $\Omega_H$ consist of the nontrivial characters in $P$
trivial on $A\cap H$. If it is nonempty, choose $\chi\in\Omega_H$.
The displayed isomorphism extends $\chi$ to a nontrivial
character of $G$ trivial on $H$. By Lemma~\ref{lem:ideleout}
some allowed prime class $p$ has value different from one,
even after excluding all places over the rational primes
already used. Enlarge $H$ to the closed subgroup $H_1$
generated by $H$ and $p$. Writing $p=ah$ with $a\in A$ and
$h\in H$ gives $a\in A\cap H_1$ and $\chi(a)\ne1$.
Thus $\Omega_{H_1}\subsetneq\Omega_H$. Repeating this
procedure terminates after at most $r$ additions at a
subgroup $H'$ with $\Omega_{H'}$ empty.

For the second bound in \eqref{eq:ideleprimecount}, the groups
$\Gamma_H=\langle\Omega_H\rangle$ also decrease strictly at
each addition, since every element of $\Gamma_{H_1}$ is trivial
on $a$. Restriction to $A_0$ gives integer frequency vectors in
$\Z^{d-1}$, with kernel of size at most $f$ by the quotient
character bound in Lemma~\ref{lem:idelechar}. Each generator
has coordinates of absolute value at most $n$. The dimension
$s$ of the rational span drops at most $d-1$ times.

During a run of constant dimension $s$ the span is fixed.
In the last group of the run choose $s$ generators with
independent restrictions and project to $s$ coordinates
giving a minor of absolute determinant $D>0$. This projection
is injective on the common span. We have $D\le s!\,n^s$
by expansion, and the projected last group contains $D\Z^s$
by the adjugate identity. For $s=0$ use $D=1$. Hence the
index of the last group in the first is at most $fD^s$.
Indeed there are at most $D^s$ image cosets, and after
adjustment by the last group two elements in the same image
coset differ by a kernel element. Each strict inclusion has
index at least two. Multiplying indices within each run and
counting the dimension drops separately gives $j\le B$.

Each coset of $A\cap H'$ in $A$ meets $W_0$.
For each of the $r$ nontrivial characters choose
an element of $A\cap H'$ on which its value
differs from one. Average $P$ on the coset by
multiplying a fixed representative by independent
powers $0,\ldots,M-1$ of these elements. For
each nontrivial term one geometric average tends
to zero and the others are bounded by one.
The mean thus tends to the positive constant
coefficient. At some point $P>0$.
Since $G=AH'$ this proves $G=V_1H'$.

It remains to make the exponents nonnegative.
The quotient by $p_1^\Z$ is compact since
$A\times[0,\lambda(p_1)]$ maps onto it, and
$p_1^\Z$ is closed by its lengths. In this
quotient the closed semigroup generated by
the images of $p_2,\ldots,p_j$ contains their
inverses. In fact powers of any element have
a convergent subsequence by lifting to this
compact set of representatives. Take the
subsequence with gaps tending to infinity.
Powers with the gap exponents tend to one,
and reducing the exponents by one gives the
inverse in the closure. Thus the words with
nonnegative exponents in the remaining primes
are dense in the image of $H'$, which is closed
because its inverse image is $H'$.

Since $V_1$ is open, translates of its image by such
products cover the quotient. Choose a finite set $\mathcal F$
of these products giving a cover. Each $y\in G$ has the form
$y=wv p_1^n$ with $w\in\mathcal F$, $v\in V_1$ and $n\in\Z$.
Take $L=2+\max_{w\in\mathcal F}\lambda(w)$. For
$\lambda(y)\ge L$ we have
\[
 n\lambda(p_1)=\lambda(y)-\lambda(w)-\lambda(v)>0.
\]
Thus $n>0$, and lifting to $C_K$ proves \eqref{eq:ideleprime}.
Fixing one word for each $w\in\mathcal F$ bounds all the other
exponents by the maximum word length in this finite list.
\end{proof}

In Theorem~\ref{th:adlimit} the error of approximation
will be bounded for each distinct prime independently
of its exponent. We may first make that error small
relative to $1/B$ and then exclude the finitely many
places at which the estimate fails.

\section{Finite marked sets from adelic boxes}
\label{sec:adelbox}

\sectionopening{In this section, we associate a finite marked set
to each pair $(x,z)$ in \eqref{eq:adbox}. Lemma~\ref{lem:adcounts}
controls its cardinality under a change of $x$.
Proposition~\ref{prop:adradius} gives a radius independent
of $z$. These results will allow us to compare different
powers of one prime by \eqref{eq:markclusterhyp}.}

Use the notation of Section~\ref{sec:boundedprime}. For the marks,
we work in the system of Section~\ref{sec:markjets} with its
fixed site $s$, retaining Hypothesis~\ref{hyp:bitprice}
from Theorem~\ref{th:allactions}. Put
\[
 \mathcal B_\infty=\{z_\infty:\|z_\infty\|\le1\},
 \quad \mathcal B=\mathcal B_\infty\times\widehat{\mathcal O},
 \quad \kappa=\frac{\operatorname{vol}(\mathcal B_\infty)}{c_K}.
\]
Here $\operatorname{vol}(\mathcal B_\infty)=2^{r_1}\pi^{r_2}$.
For an idele $x$ and $z\in\mathcal B$ consider the set
\begin{equation}\label{eq:adbox}
 T(x,z)=\{a\in K:z+xa\in\mathcal B\}
       =\{a\in\mathfrak a(x):\|z_\infty+x_\infty a\|\le1\}.
\end{equation}
It contains zero. All these sets for fixed $x$
are contained in a common finite set, by the
lattice property and $\|x_\infty a\|\le 2$.

\subsection{Integration and change of origin}\label{sec:r19_origin}
\sectionopening{In this subsection, we define the integral over $\mathcal B$
for functions of finite level and prove the change of origin
formula \eqref{eq:admean}. This identity gives the exact
average over congruence classes in \eqref{eq:addrop}.}

At finite level $b\ge1$ use the mean over
$\widehat{\mathcal O}/b\widehat{\mathcal O}$
and normalized Lebesgue measure on $\mathcal B_\infty$.
Denote this integral by $\int_{\mathcal B}\cdot\,d\mu$.
The quotient has $b^d$ elements by the local
description above and the Chinese remainder
theorem. Pullback to any multiple of $b$ preserves
the integral by equal fiber sizes, so this
convention works simultaneously for all levels.
We use step functions, meaning functions of
finite image on $\mathcal B$, depending at
finite places only on some such residue and
with measurable fibers at infinity.

Write $n(x,z)=|T(x,z)|$. For a complex step function $F$ put
\[
 (E_xF)(z)=\frac1{n(x,z)}\sum_{a\in T(x,z)}F(z+xa).
\]
This is a step function of the same level. Indeed the sum
ranges over a fixed finite list after inserting membership
indicators. For $a\in\mathfrak a(x)$ the domain
$D_a=\{z:a\in T(x,z)\}$ is the product of the intersection
of two closed archimedean balls with $\widehat{\mathcal O}$.
On this domain the shift translates the infinite coordinates
and permutes the finite residues. The denominator is positive
since $0\in T(x,z)$.

\begin{lem}\label{lem:adorigin}
For step functions $F,H$ we have
\[
 \int_{\mathcal B} \overline H E_xF\,d\mu
    =\int_{\mathcal B}\overline{E_xH}F\,d\mu,\qquad E_x^2=E_x.
\]
In particular
\begin{equation}\label{eq:admean}
 \int_{\mathcal B}
     \frac1{n(x,z)}\sum_{a\in T(x,z)}F(z+xa)\,d\mu(z)
          =\int_{\mathcal B} F(z)\,d\mu(z).
\end{equation}
If $y=x\pi_v^j$ with $j\ge0$ and $v\nmid b$, then on
functions of level $b$ we have pointwise
\begin{equation}\label{eq:adtower}
               E_yE_x=E_xE_y=E_y .
\end{equation}
\end{lem}
\begin{proof}
Work at a common multiple of the levels for the integral.
The map $z'=z+xa$ carries $D_a$ bijectively onto $D_{-a}$
and preserves the restricted measures by the translations
just described. Since $T(x,z')=T(x,z)-a$, the denominators
agree. Thus the term for $a$ on the left becomes the term
for $-a$ on the right. The same equality of sets makes
$E_xF$ constant under each such shift, proving idempotence.
Taking $H=1$ proves \eqref{eq:admean}.

For \eqref{eq:adtower} keep precisely level $b$. For
$c\in\mathfrak a(x)$ we have $c\in\mathfrak a(y)$ and
$xc,yc$ agree at infinity and modulo $b$ at finite places.
Hence $c\in T(x,z)$ implies $c\in T(y,z)$ and
$E_yF(z+xc)=E_yF(z+yc)=E_yF(z)$. This proves $E_xE_y=E_y$.
For the reverse order partition $T(y,z)$ by cosets of
$\mathfrak a(x)$. For each $a\in T(y,z)$ its part is
\[
 (a+\mathfrak a(x))\cap T(y,z)=a+T(x,z+ya)
\]
by the same agreement at infinity and integrality at finite
places. Thus $E_xF(z+ya)$ equals the mean of $F(z+yu)$ over
$u$ in this part. Summing over $a$ repeats that mean exactly
as many times as the size of the part. Division by $n(y,z)$
gives $E_yF(z)$, including when $j=0$.
\end{proof}

\subsection{Marking functions}\label{sec:r19_marks}
\sectionopening{In this subsection, we impose the boundary condition
\eqref{eq:adjump} on the marking function. It controls changes
of the marks in Lemma~\ref{lem:adcounts}.}

A \emph{marking function} $Y$ on $\mathcal B$ is a step function
of level $b$ with values in the neutral specified
subspaces of $W$ supported off $s$, such that
\begin{equation}\label{eq:adunmarked}
              Y(z)=W\ \Longleftrightarrow\
                              \|z_\infty\|>1/2 .
\end{equation}
We impose a regularity condition. At any fixed
residue $\tau$ modulo $b$ let $J_\tau(\eta)$
be the set of $w\in\mathcal B_\infty$ for which
some $w'\in\mathcal B_\infty$ with
$\|w'-w\|\le\eta$ has
$Y(w',\tau)\ne Y(w,\tau)$. We require, in
Lebesgue outer measure,
\begin{equation}\label{eq:adjump}
               \operatorname{vol}^* J_\tau(\eta)=O_Y(\eta)
                       \qquad(\eta\downarrow0).
\end{equation}

This is equivalent to the corresponding estimate
averaged over the residues since they are finite
in number. For example a function cut out at each
residue by a fixed finite family of real affine
half spaces and concentric balls has the required
regularity. The possible jumps lie in finitely
many slabs of width $O(\eta)$ or radial shells
of that width, giving the assertion by slicing
or scaling volume.

On $T(x,z)$ put $M_a=Y(z+xa)$, taking $M_a=W$
off the set as before. In addition to the
cardinality $n(x,z)$ write
$u(x,z)=\#\{a\in T(x,z):M_a=W\}$.
With $x$ fixed all membership indicators and
marks vary as step functions of $z$, by the
finite set of possible points and translation.
So do any quantities constructed from these
finite data, including the subspaces in
\S\ref{sec:markjets} and their ranks. No
measurability condition on the space of all
subspaces is needed.

\subsection{Uniform counts and changes of representative}\label{sec:r19_counts}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:adcounts}
by counting lattice points at each residue separately.
We use its uniformity in $z$ to compare the marked
sets for nearby idele classes in Corollary~\ref{cor:adequi}.}

\begin{lem}\label{lem:adcounts}
Uniformly for $z\in\mathcal B$, as $|x|\to0$,
\begin{align}
   n(x,z)&=\frac{\kappa}{|x|}
                     (1+O_K(|x|^{1/d})),\label{eq:adcount}\\
   \frac{u(x,z)}{n(x,z)}&=1-2^{-d}+O_K(|x|^{1/d}).
                                                    \label{eq:adratio}
\end{align}
Write $\tau(w)$ for the residue of $w_f$ modulo $b$.
Uniformly for every complex function $\Phi$ of the residue
and mark with $|\Phi|\le1$, put $F(w)=\Phi(\tau(w),Y(w))$.
Then
\begin{equation}\label{eq:admarklaw}
 \left|E_xF(z)-\int_{\mathcal B}F\,d\mu\right|
                   \ll_{K,Y}|x|^{1/d}.
\end{equation}
Suppose $u$ is an idele with
$u_f\in\widehat{\mathcal O}^{\,\times}$,
$u_f-1\in b\widehat{\mathcal O}$ and
$\|u_\infty-1\|\le\delta\le1/2$.
Allow also $z'\in\mathcal B$ with $\tau(z')=\tau(z)$ and
$\|z'_\infty-z_\infty\|\le\delta$. Count one exception for
each point of $T(x,z)\cup T(ux,z')$ if membership or mark
changes between these two marked sets. If $e$ is their number, then
\begin{equation}\label{eq:adexcept}
     \frac{e}{\min(n(x,z),n(ux,z'))}
              \ll_{K,Y}\delta+|x|^{1/d}.
\end{equation}
\end{lem}

\begin{proof}
For a lattice coset of covolume $D_0$ admitting
a fundamental parallelepiped based at zero of
diameter $\le\rho$, the number of its points
in a bounded set $E$ times $D_0$ is at most
the outer volume of its closed $\rho$-neighborhood.
It is at least the volume of the part of $E$
at distance greater than $\rho$ from its complement.
Indeed translate the half-open fundamental parallelepiped to
each point in $E$. These cells are disjoint, and every
point at distance greater than $\rho$ from the complement
lies in a cell whose base point belongs to $E$.

With $\rho=C_0|x|^{1/d}$ apply this to
$z_\infty+\Lambda_x$, using
Lemma~\ref{lem:idelelattice}. A ball of fixed
positive radius has shell volume $O_K(\rho)$
for radii $1,1/2$ by homogeneity in real dimension
$d$. The counts for these two balls, with
covolume $c_K|x|$, give \eqref{eq:adcount}
and \eqref{eq:adratio} by \eqref{eq:adunmarked}.
For residue restrictions,
\[
  \mathfrak a(x)/b\mathfrak a(x)
       \ \longrightarrow\ \widehat{\mathcal O}/b\widehat{\mathcal O},
         \qquad a\longmapsto x_f a
\]
is bijective. Valuations give the kernel before
taking the quotient. The domain has $b^d$ elements
by scaling a lattice basis and the target has the same
size by \S\ref{sec:r19_origin}. Fixing the residue of $z_f+x_fa$
therefore gives one coset of $b\Lambda_x$
with covolume $b^dc_K|x|$ and diameter bound
$\rho_b=bC_0|x|^{1/d}$.

At each residue $\tau$ extend $w\mapsto\Phi(\tau,Y(w,\tau))$
by zero outside $\mathcal B_\infty$, writing $F_\tau$ for
the result. Replace it on each half-open cell of the
corresponding coset by its value at the base point.
A discrepancy at $w$ requires either
$|\|w\|-1|\le\rho_b$ or $w\in J_\tau(\rho_b)$, since the
base point is within $\rho_b$ of $w$. The discrepancy is
at most two, so its integral in absolute value is
$O_{K,Y}(\rho_b)$ by \eqref{eq:adjump}, even using outer
volume for the jump set. Integrating the cell values,
averaging over the $b^d$ residues and dividing by the
volume of $\mathcal B_\infty$ gives
\[
 \frac{|x|}{\kappa}\sum_{a\in T(x,z)}F(z+xa)
     =\int_{\mathcal B}F\,d\mu+O_{K,Y}(\rho_b).
\]
Now \eqref{eq:adcount} proves \eqref{eq:admarklaw}.

For the exception estimate, finite integrality
is the same for $x$ and $ux$, and the residues
are unchanged since $z'_f-z_f$ and $(u_f-1)x_fa$
both belong to $b\widehat{\mathcal O}$ for $a\in\mathfrak a(x)$. For a member of either set
$\|x_\infty a\|\le4$ since every coordinate
of $u_\infty$ has absolute value at least $1/2$.
Thus the archimedean location changes by at
most $\delta+4\delta=5\delta$, including the change of origin. At residue $\tau$ every exceptional
location in the original coordinates lies in
the shell $|\|w\|-1|\le5\delta$ or in
$J_\tau(5\delta)$. A point of $\mathcal B_\infty$
at distance less than $2\rho_b$ from $J_\tau(5\delta)$
belongs to $J_\tau(5\delta+2\rho_b)$. Indeed its mark
must differ from at least one of the two distinct marks
in the definition of $J_\tau(5\delta)$. A point outside
the ball at such a distance belongs to the enlarged shell.
Consequently the closed $\rho_b$-neighborhood of the
exceptional locations lies in the union of this enlarged
jump set and the shell of width $5\delta+2\rho_b$.
The lattice bound and \eqref{eq:adjump} now give
$O_{K,Y}((\delta+\rho_b)/|x|)$ exceptions after
summing over residues. Here $b$ is fixed with $Y$. For $\delta$ bounded
away from zero the trivial count suffices.
Finally $2^{-d}|x|\le|ux|\le(3/2)^d|x|$.
This proves \eqref{eq:adexcept}.
\end{proof}

\subsection{A common radius at all translates}\label{sec:r19_radii}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:adradius}
by bounding the exponents of the ideals dividing differences
of points. The equality of valuations in \eqref{eq:adordeq}
will let us use a common local order for every class.}

\begin{prop}\label{prop:adradius}
For $|x|\le1$ there exist $\xi_x\in K^\times$
that are radii as in \eqref{eq:markrad} for
$T(x,z)$ for all $z$, of size $R_*/|x|$
for a constant $R_*\ge1$ depending only on $K$.
They satisfy
\begin{align}
 \operatorname{ord}_v\xi_x &\ge-\operatorname{ord}_v x_v
                                            \label{eq:adord}\\
 \operatorname{ord}_v\xi_{x\pi_v^j}
          &=\operatorname{ord}_v\xi_x
                              \qquad(q_v>C_0^d,\ j\ge0).
                                            \label{eq:adordeq}
\end{align}
\end{prop}

\begin{proof}
Set $D=2^d/|x|$ and write
\[
   l_v(D)=\lfloor\log_{q_v}D\rfloor,\qquad
   \mathfrak l(D)=\prod_v\mathfrak p_v^{l_v(D)},\qquad
   l(D)=\prod_v\pi_v^{l_v(D)}.
\]
The products have finite support and
\begin{equation}\label{eq:adlcm}
 \log N\mathfrak l(D)
    =\sum_{q_v^i\le D,\ i\ge1}\log q_v
    \le d\sum_{p^i\le D,\ i\ge1}\log p
    \le 4d(\log 2)D ,
\end{equation}
where $p$ denotes rational primes. Indeed for
$q_v=p^{f_v}$ use $\sum_{v\mid p} f_v\le d$.
For the second estimate the sum over $n<p^i\le2n$
is at most $\log\binom{2n}{n}$ for every positive
integer $n$. Counting prime factors of factorials
by counting multiples of successive powers gives
a contribution $\lfloor2n/p^i\rfloor-2\lfloor n/p^i\rfloor$
at each power, nonnegative throughout and one
on this interval. Bound the logarithm by
$2n\log 2$ and sum to the first power of two
at least $D$.

Apply Lemma~\ref{lem:idelelattice} to $x/l(D)$
and take its $\beta$ for $\xi_x$. This gives
\begin{align*}
 \operatorname{ord}_v(x_v\xi_x)&\ge l_v(D)
                        &&\text{with equality for }q_v>C_0^d,\\
        \|x_\infty\xi_x\|&\le
             C_0(|x|N\mathfrak l(D))^{1/d}.
\end{align*}
This proves \eqref{eq:adord}. At every place of equality
the order of $\xi_x$ is forced, independently of the choice
of short vector. Indeed $|x\pi_v^j|=|x|q_v^{-j}$ and
\[
 l_v(Dq_v^j)-\operatorname{ord}_v(x_v\varpi_v^j)
   = l_v(D)+j-\operatorname{ord}_v x_v-j
   = l_v(D)-\operatorname{ord}_v x_v .
\]
When $q_v>C_0^d$ equality holds for both ideles, proving
\eqref{eq:adordeq} even at the endpoints of the floor intervals.

If $a,b\in T(x,z)$ are distinct, put $c=a-b$.
Then $x_f c$ is integral and
$\|x_\infty c\|\le 2$. Consequently
\[
      1\le\prod_v q_v^{\operatorname{ord}_v(x_v c)}
          = |x_\infty c|_*/|x|\le D .
\]
Each exponent is at most $l_v(D)$, proving
integrality of $\xi_x/c$. Moreover
$|(x_\infty c)_w|\ge |x|/2^{d-1}$ since all
the remaining factors in the archimedean product,
counted with multiplicity, are at most two.
It follows from \eqref{eq:adlcm} that
\[
    2\max_\sigma|\sigma(\xi_x/c)|
        \le D C_0(|x|N\mathfrak l(D))^{1/d}
        \le \exp(R_*/|x|).
\]
For example one can take
$R_*=2^d(1+\log C_0+4\log 2)$ using $\log D\le D$.
\end{proof}

\begin{cor}\label{cor:adprescribed}
For each integer $t\ge0$ there are $t+1$ families of radii
as in Proposition~\ref{prop:adradius}, of size at most
$R_{K,t}/|x|$, each satisfying \eqref{eq:adord}.
For any set of at most $t$ finite places one family satisfies
the equality in \eqref{eq:adordeq} at all those places for
every $|x|\le1$ and $j\ge0$, without a lower bound on $q_v$.
\end{cor}
\begin{proof}
We construct families with pairwise disjoint finite exceptional
sets. Start with the proposition and the set $q_v\le C_0^d$.
Given the earlier sets, let $M$ be the product of the distinct
rational primes beneath their union. If the union is empty we
can reuse the first family. Otherwise put $w=x/l(D)$ and require
\[
  \xi_x\in\mathfrak a(w),\qquad w_f\xi_x\equiv1
                      \pmod{M\widehat{\mathcal O}}.
\]
By the residue bijection in Lemma~\ref{lem:adcounts} this
specifies one coset modulo $M\mathfrak a(w)$ and excludes
zero. Take the base point of the cell containing zero in
the associated translate of $M\Lambda_w$. Its preimage
$\xi_x$ satisfies $\|w_\infty\xi_x\|\le MC_0|w|^{1/d}$.
The integral ideal with exponents
$\operatorname{ord}_v(w_v\xi_x)$ therefore has norm
$|w_\infty\xi_x|_*/|w|\le(MC_0)^d$. Its exponents vanish
at every $v\mid M$ by construction. Thus the only possible
exceptions to the forced order are
\[
                 v\nmid M,\qquad q_v\le(MC_0)^d.
\]
This finite set misses all earlier sets. The radius proof
applies unchanged with $MC_0$ in place of $C_0$.
Taking the maximum size constant after $t+1$ families gives
a bound depending only on $K,t$. At most $t$ of the disjoint
sets meet the prescribed places.
\end{proof}

The simultaneous estimates below use the original single
family outside its fixed exceptional set, since the number
of places there need not be bounded.

\subsection{Congruence classes at a finite place}\label{sec:r19_classes}
\sectionopening{In this subsection, we identify each class with a translate
of the marked set in \eqref{eq:adclass}. We verify
\eqref{eq:markclusterhyp} uniformly in the exponent of the
prime, as required for \eqref{eq:adprimecount}.}

Write $\rho_K=\kappa/2$. Fix $h>0$ and set
$y=x\pi_v^j$ with $j\ge0$. In $T(y,z)$ form
classes for $\nu=-\operatorname{ord}_v x_v$
as in \S\ref{sec:markcluster}. If $v\nmid b$,
the class containing $a$ with its marks is
the translate by $a$ of the marked set
\begin{equation}\label{eq:adclass}
                    T(x,z+ya).
\end{equation}
Indeed the classes are the nonempty intersections with
cosets of $\mathfrak a(x)$ in
$\mathfrak a(y)=\mathfrak p_v^{-j}\mathfrak a(x)$.
For two points of $T(y,z)$ the difference $c$ already
satisfies integrality of $x_wc$ at every finite $w\ne v$,
and the remaining condition is
$\operatorname{ord}_v c\ge\nu$. Thus $a+c$ is in the class
of $a$ precisely when $c\in\mathfrak a(x)$ and
$\|z_\infty+y_\infty a+x_\infty c\|\le1$.
This proves the set identity in both directions. The mark
at $a+c$ uses $z+ya+yc$ instead of $z+ya+xc$. These agree
at infinity and away from $v$, and their difference at $v$
is $(\varpi_v^j-1)x_vc\in\mathcal O_v=b\mathcal O_v$.
Thus the marks agree as well.

There is $\theta(h)\in(0,1]$ depending only on
$K,h$ such that if $|x|\le\theta(h)$, then for
all $z$ and all the classes $B$
\begin{equation}\label{eq:adfits}
    s_0=\rho_K/|x|\le r_B,\qquad
   \left|\frac{u_B}{r_B}
              -\frac{u(y,z)}{n(y,z)}\right|\le h .
\end{equation}
In fact, for $C_0|x|^{1/d}\le1$ every one of the $q_v^j$
cosets occurs. The index is the ratio of the covolumes
$c_K|x|$ and $c_K|y|$. For a representative $a_0$ the
possible infinite coordinates form
$z_\infty+y_\infty a_0+\Lambda_x$. The cell containing
zero in this translate has its base point in the closed
unit ball, so the coset contributes. This includes $j=0$.

Take the threshold in \eqref{eq:adcount} with relative
error at most $1/2$, and in \eqref{eq:adratio} with absolute
error at most $h/2$. Apply both estimates at $x$ with
origin $z+ya$ for each class and at $y$ with origin $z$,
using $|y|=q_v^{-j}|x|$. This proves \eqref{eq:adfits}.
In particular the class weights satisfy
\begin{equation}\label{eq:adclassweight}
 \sum_B\left|\frac{r_B}{n(y,z)}-q_v^{-j}\right|
          \ll_K |x|^{1/d}.
\end{equation}
Indeed the quotient of the two counts is $q_v^{-j}$
times a ratio of factors $1+O_K(|x|^{1/d})$ with denominator
at least $1/2$. Summation cancels $q_v^{-j}$.
The exact weights remain in use in \eqref{eq:addrop}.

Shrink $\theta(h)$ further to be at most
$\min(C_0^{-d},h\rho_K)$. Then $hms_0\ge m\ge1$
for every positive integer $m$, so the comparison depth
in units of $\log q_v\,\Delta_{K,v}$ is at least one.
For
\[
   v\nmid b,\qquad q_v>C_0^d,\qquad
          \log q_v\ge R_*/(h^2\rho_K),
\]
use $\xi_y$ on $T(y,z)$ and $\xi_x$ on all
the classes. By \eqref{eq:adord}--\eqref{eq:adordeq}
they have the same order at $v$, at least $\nu$.
The class radius has size at most
$h^2 s_0\log q_v$ by the last lower bound.
Thus \eqref{eq:markclusterhyp} holds simultaneously
for all $j,z$ and all positive integers $m$.
In particular the smallness requirement on
$|x|$ is independent of $Y$. Only the excluded places
depend on the level $b$ of the marking function.

\section{Convergence of the averaged count}
\label{sec:adcountlimit}

\sectionopening{In this section, we prove Theorem~\ref{th:adlimit}.
We combine the comparison of nearby idele classes in
Corollary~\ref{cor:adequi} with the estimate
\eqref{eq:adprimecount} for prime powers. The bound in
Theorem~\ref{th:ideleprime} is independent of the set of
excluded places.}

Fix a marking function $Y$ as in Section~\ref{sec:adelbox}.
For $m=gk$, $g,k$ positive
integers, take $\mathcal C$ as in
\S\ref{sec:markcluster} and put
\[
     C_{g,k}(x)=\int_{\mathcal B}
                          \mathcal C(T(x,z))\,d\mu(z).
\]
We continue to include the marks in specifying
a set. For $m\ge1$, $0\le i<m$ define also
\[
  P_{m,i}(x,z)=
     \begin{cases}
     V_0(i)&\text{on } \mathcal R
                      =\{z\in\mathcal B:\|z_\infty\|>1/2\},\\
     0&\text{on }\mathcal B\setminus\mathcal R ,
     \end{cases}
\]
where $V_0(i)=E_0(i n(x,z))$ uses the marks
of $T(x,z)$ and the integer $m$. The set
$\mathcal R$ has measure $1-2^{-d}$. Both
integrands, the normalized count and each value,
are step functions in the sense of
\S\ref{sec:adelbox}.

\subsection{Variation of the marked sets}\label{sec:r19_variation}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:advariation}
by comparing the section ranks and summing their increments.
Corollary~\ref{cor:adequi} then gives estimates uniform in
the integers $g,k$.}

\begin{lem}\label{lem:advariation}
Consider two nonempty marked sets $T,T'$.
Let $e$ be the number of points where membership
or mark differs, and set $\delta=e/\min(r_0,r'_0)$.
Then
\begin{align}
 |\mathcal C(T)-\mathcal C(T')|&\le \tfrac52\delta ,
                                      \label{eq:advarcount}\\
 \frac1m\sum_{i<m}\operatorname{dist}
            (V_a(i),V'_a(i))&\le 2\delta+\frac2m
                        \qquad(a\in U\cap U').
                                      \label{eq:advarval}
\end{align}
\end{lem}

\begin{proof}
A single rank distance between subspaces of
$W$ is at most one, by subtracting the rank
of the intersection from that of the sum.
At the same $D$ the two section ranks differ
by at most $me$. Indeed imposing the joint
conditions decreases the rank by at most $m$ per changed mark
on either side. Each increase of $D$ by one
changes rank by at most one by \eqref{eq:marksum},
using an auxiliary unmarked point outside the
two sets. Before taking the positive part,
each point contributes $0$, $\alpha$ or $\alpha-l$ to
$\alpha r_0-lu_0$ according as it is absent, marked or
unmarked. The diameter of these three numbers is
$\max(\alpha,l)\le m$. Hence the two indices differ
by at most $me$, also after taking positive parts.
Thus $R(\alpha,l)$ changes by at most $2me$.

Write $r=r_0$, $r'=r'_0$, interchanging the sets so that
$r\le r'$. Normalize both rank sums first with denominator
$m^2(g+1)r'$. Their difference in absolute value is at most
$2e/r'$ since there are $m(g+1)$ terms. Restoring the
first denominator contributes $(1-r/r')\mathcal C(T)$, at most
$e/(2r')$ by $\mathcal C(T)\le(m-1)/(2m)$. This proves
\eqref{eq:advarcount}.

For \eqref{eq:advarval} compare $E_a(ir)$ and $E'_a(ir')$
through $E_a(j)$ and $E'_a(j)$, averaging over integers
$ir\le j<(i+1)r$. Summed over $0\le i<m$, the middle
distances contribute at most
\[
 \frac1r\sum_{j<mr}\operatorname{dist}(E_a(j),E'_a(j))
 \le\frac mr\sum_{b\in T\cup T'}\operatorname{dist}(M_b,M'_b)
 \le m\delta
\]
by adding both directions of \eqref{eq:markchange}, with
missing marks extended by $W$. The first distances contribute at
most one in total by telescoping the rank increments on
the intervals $[ir,(i+1)r]$.

For the last distances set
$L=\max(1,\lceil(m-1)(r'-r)/r\rceil)$. Both $j$ and $ir'$
lie in $[ir,(i+L)r]$. By nesting, the distance between
the corresponding primed spaces is at most
$p_{i+L}-p_i$, where $p_i$ denotes the rank of $E'_a(ir)$.
The sum over $i<m$ is at most $L$ by telescoping in each
residue class modulo $L$, since $0\le p_i\le1$. Thus the
mean distance is at most
\[
 \frac{m\delta+1+L}{m}\le 2\delta+\frac2m.
\]
\end{proof}

\begin{cor}\label{cor:adequi}
The count $C_{g,k}$ descends to $C_K$. Given
$\epsilon>0$, there are a neighborhood $V$
of one in $C_K$ containing the image of $U(b)$
and a number $\theta>0$, depending only on
$K,Y,\epsilon$, such that if $|x|\le\theta$
and $[x'/x]\in V$, then for every $g,k$ and
$m=gk$,
\begin{align}
  |C_{g,k}(x')-C_{g,k}(x)|&\le\epsilon ,
                                         \label{eq:adcont}\\
  \frac1m\sum_{i<m}\operatorname{dist}
      (P_{m,i}(x',z),P_{m,i}(x,z))
                    &\le \epsilon+4/m
                          \qquad(z\in\mathcal B).
                                         \label{eq:advalcont}
\end{align}
\end{cor}

\begin{proof}
For $x'=cx$, $c\in K^\times$, the system for
$x'$ is the pullback under $a\mapsto ca$.
The section ranks are unchanged by the affine
change of \S\ref{sec:markjets}, and neither
the cardinality nor the number of unmarked
points changes. On $\mathcal R$ the inclusion
\eqref{eq:jetdilate} and the inverse inclusion
with the systems interchanged each contribute at most
one in the sum of directed excesses. For instance
$V'_0(i)\subseteq V_0(i+1)$ bounds its excess
over $V_0(i)$ by the rank increment at $i$.

Thus the mean distance is at most $2/m$.
For general $x'$ choose $V$ to be the image of
the open set of $u$ in Lemma~\ref{lem:adcounts}
with strict archimedean bound for a sufficiently
small positive $\delta$. Then $x'=cux$. First
compare $x$ and $ux$. Choose $\delta$ and
$\theta$ small enough that the right side of
\eqref{eq:adexcept}, including the implied
constant, is $\le\epsilon/4$. Apply
Lemma~\ref{lem:advariation} with common unmarked
point zero on $\mathcal R$, using vanishing
on its complement. Now apply the principal
comparison just proved and integrate the count
bound. Explicitly, the count error is at most
$5\epsilon/8$, and the mean distance is at most
$\epsilon/2+2/m+2/m$. These choices work for all
positive $g,k$ since \eqref{eq:adexcept} is independent of them.
\end{proof}

\subsection{Prime powers and a weighted estimate}\label{sec:r19_weighted}
\sectionopening{In this subsection, we apply the change of origin formula
\eqref{eq:admean} to obtain \eqref{eq:adprimecount}.
For a finite set of places the simultaneous comparison
of Proposition~\ref{prop:markweighted} gives
\eqref{eq:adprimeweight}.}

Use $C=\max(10,2+d)$.
For $h>0$ take $\theta(h)$ and the allowed places
from the end of \S\ref{sec:adelbox}. For
$|x|\le\theta(h)$, $v$ allowed and $j\ge0$,
put $y=x\pi_v^j$. Then
\begin{equation}\label{eq:adprimecount}
                    C_{g,k}(y)\le C_{g,k}(x)+Ch .
\end{equation}
Indeed
\begin{equation}\label{eq:addrop}
     \int_{\mathcal B} \mathcal D_v(T(y,z))\,d\mu(z)
                                   =C_{g,k}(x)-C_{g,k}(y).
\end{equation}
Put $F_x(z)=\mathcal C(T(x,z))$, retaining all marks.
The parts in the proof of \eqref{eq:adtower} are exactly
the classes here, since only the integrality condition at
$v$ changes. For each $a$ in a class $B$, \eqref{eq:adclass}
and translation invariance give $F_x(z+ya)=\mathcal C(B)$.
Consequently
\[
 \mathcal D_v(T(y,z))=
 \sum_B\frac{|B|}{n(y,z)}\mathcal C(B)-F_y(z)
 =E_yF_x(z)-F_y(z).
\]
Integrating by \eqref{eq:admean} proves \eqref{eq:addrop}.
Now \eqref{eq:markdrop} gives \eqref{eq:adprimecount}.

There is also the following joint estimate.
Fix $y$ with $|y|\le1$. For any finite set
$S$ of allowed places with $|y/\pi_v|\le\theta(h)$
for each $v\in S$,
\begin{equation}\label{eq:adprimeweight}
 h\rho_K\sum_{v\in S}\frac{\log q_v}{q_v}
       \left(C_{g,k}(y/\pi_v)-C_{g,k}(y)-2h\right)
                 \le \frac{d(m-1)}{2m}R_* .
\end{equation}
In fact the same inequality holds with $2h$ replaced
by $h$ and the right side replaced by $dR_*c_m$.
Use the common radius $\xi_y$ of size $R_*/|y|$.
In \eqref{eq:markvariableweight} take
$\tau_v=h s_v$ with $s_v=\rho_K/(q_v|y|)$.
Since $\kappa_v s_v\le1$, multiplying by $|y|$,
integrating and applying \eqref{eq:addrop} gives the
strengthening. Here $c_m\le(m-1)/(2m)$.
The upper bound remains valid with $Ch$ replacing $2h$
and $C R_*$ on the right.

\begin{prop}\label{prop:adpowerbudget}
For $|y|\le1$ put
\[
 H_y=\left(\frac1{|y|}\int_{\mathcal B}
                \frac{d\mu(z)}{n(y,z)}\right)^{-1},
 \qquad
 D_{v,j}=C_{g,k}(y/\pi_v^j)-C_{g,k}(y).
\]
Then $H_y=\kappa(1+O_K(|y|^{1/d}))$ as $|y|\to0$, and
\begin{equation}\label{eq:adpowerbudget}
 H_y\sum_{v\nmid b}\log q_v
   \max_{\substack{j\ge1\\ q_v^j|y|\le 2^d}}
          \frac{(D_{v,j})_+^2}{q_v^j}
       \le 4d R_* c_m ,
\end{equation}
with an empty maximum interpreted as zero. This requires
no lower bound on $q_v$ or smallness condition on
$|y/\pi_v^j|$ beyond the displayed cutoff.
\end{prop}
\begin{proof}
The asymptotic follows by taking reciprocals in the uniform
estimate \eqref{eq:adcount} and integrating. There are only
finitely many pairs in the maxima. Choose one exponent
$j_v$ at each place with a nonempty maximum and write
$Q_v=q_v^{j_v}$, $x_v^*=y/\pi_v^{j_v}$. The cutoff ensures
\[
 \operatorname{ord}_v\xi_y
 \ge l_v(2^d/|y|)-\operatorname{ord}_v y_v
 \ge j_v-\operatorname{ord}_v y_v
 =-\operatorname{ord}_v (x_v^*)_v
\]
by the construction in Proposition~\ref{prop:adradius}.
This suffices for \eqref{eq:markvariableweight}, which
does not use separate class radii. By the coset description
in \S\ref{sec:r19_classes} at most $Q_v$ classes occur,
even if some cosets are empty. Since each gap is at least
one, $\kappa_v\le Q_v/n(y,z)$, also for a single class.

For constants $t_v>0$ substitute
$\tau_v=t_v/(Q_v|y|)$ in \eqref{eq:markvariableweight},
replacing $\kappa_v$ by its upper bound. Multiply by $|y|$
and integrate. The identity \eqref{eq:addrop} uses only
$v\nmid b$ and the translated marked classes, so it still
applies. We obtain
\[
 \sum_v\frac{\log q_v}{Q_v}
      \left(t_vD_{v,j_v}-\frac{t_v^2}{H_y}\right)
          \le dR_*c_m .
\]
Omit places with nonpositive difference and take
$t_v=H_yD_{v,j_v}/2$ at the others. Choosing a maximizing
exponent separately at each place proves
\eqref{eq:adpowerbudget}. Only one depth per place is
used, as required for the disjoint divisors in
\eqref{eq:markpairweight}.
\end{proof}

\subsection{The limit as the idele norm tends to zero}\label{sec:r19_limit}
\sectionopening{In this subsection, we prove Theorem~\ref{th:adlimit}.
We choose the number of primes before fixing the error
per prime in \eqref{eq:adprimecount}. The norm threshold
for convergence may depend on $g$ and $k$.}

\begin{thm}\label{th:adlimit}
For fixed $Y,g,k$ the limit
$\lim_{|x|\to0} C_{g,k}(x)$ exists, with $x$
ranging over all ideles of $K$. More precisely, for each
$\epsilon>0$ there are $a>0$ and $L\ge1$, independent of
$g,k$, such that for $f=C_{g,k}$,
\begin{equation}\label{eq:adorder}
 |x_0|\le a,\quad |x|\le e^{-L}|x_0|
       \quad\Longrightarrow\quad f(x)\le f(x_0)+\epsilon .
\end{equation}
\end{thm}
\begin{proof}
Write $f=C_{g,k}$ and fix $\epsilon>0$.
Choose $V,\theta_0$ by Corollary~\ref{cor:adequi}
with tolerance $\epsilon/3$, shrinking $V$
to have $|\lambda|<1$ there. Choose $B$ by
Theorem~\ref{th:ideleprime} for this $V$, then
$h>0$ with $BCh\le\epsilon/3$. Now exclude
the finite set of places disallowed for $h$
and $Y$. Take $L$ from Theorem~\ref{th:ideleprime} for
these exclusions, increasing it to at least one, and put
$a=e^{-1}\min(\theta_0,\theta(h))$. Under the two norm
conditions in \eqref{eq:adorder}, $\lambda([x/x_0])\ge L$.
Applying \eqref{eq:ideleprime} and dividing $x$ by the
resulting product gives
\[
       x=w\prod_{i=1}^j\pi_{v_i}^{n_i},
          \qquad [w/x_0]\in V,\qquad j\le B
\]
with allowed places and nonnegative exponents.
Then $f(w)\le f(x_0)+\epsilon/3$, and
$|w|\le e|x_0|\le\theta(h)$. Each multiplication
by a prime power can only decrease the norm, so
\eqref{eq:adprimecount} applies at each step. Hence
$f(x)\le f(x_0)+\epsilon/3+BCh$, proving \eqref{eq:adorder}.

For any bounded function satisfying \eqref{eq:adorder}
for every tolerance, choose $|x_0|\le a$ with
$f(x_0)\le\inf_{|w|\le a} f(w)+\epsilon$.
The set is nonempty by scaling at infinity. The oscillation
on $|x|\le e^{-L}|x_0|$ is then at most $2\epsilon$.
This proves existence of the limit by completeness of $\R$.
The choice of $x_0$ may depend on $g,k$.
\end{proof}

\begin{cor}\label{cor:adexchange}
Fix $Y$ and a free ultrafilter $\mathcal U$ on the positive
integers. For any sequence $f_i=C_{g_i,k_i}$ write
$\ell_i=\lim_{|x|\to0}f_i(x)$ and $F(x)=\lim_{\mathcal U}f_i(x)$.
Then
\begin{equation}\label{eq:adexchange}
           \lim_{\mathcal U}\ell_i\le\lim_{|x|\to0}F(x).
\end{equation}
Equality for every such sequence is equivalent to uniform
convergence in $g,k$ in Theorem~\ref{th:adlimit}.
\end{cor}
\begin{proof}
All values lie in $[0,1/2]$. The common $a,L$ let us pass
\eqref{eq:adorder} to $F$ pointwise, so its limit exists by
the same oscillation argument. Letting $|x|\to0$ first for
each $f_i$ gives $\ell_i\le f_i(x_0)+\epsilon$ for every
$|x_0|\le a$. Taking the ultralimit, then letting $|x_0|\to0$
and finally $\epsilon\to0$ proves \eqref{eq:adexchange}.

Uniform convergence gives equality by passing the common
error bound to the ultralimit. Conversely, failure of
uniform convergence gives $\eta>0$, a sequence $f_i$ and
$|x_i|\to0$ with $|f_i(x_i)-\ell_i|\ge\eta$.
The preceding bound with $\epsilon=\eta/3$ forces
$f_i(x_i)\ge\ell_i+\eta$ eventually. For any fixed
$|x_0|\le a$ we eventually have $|x_i|\le e^{-L}|x_0|$,
so $f_i(x_0)\ge\ell_i+2\eta/3$. Taking the ultralimit
and then the norm limit gives strict inequality.
\end{proof}

Only existence of the limit of $F$ will be needed.
No interchange of the two limits is assumed.

\section{Value comparison and height at finite scale}
\label{sec:advalues}

\sectionopening{In this section, we compare the values of
Section~\ref{sec:adcountlimit} after reduction in
Proposition~\ref{prop:adcong}. A common choice of approximating
subspaces in Proposition~\ref{prop:adlow} then gives
Corollary~\ref{cor:adliouville}, which bounds the original
distance in terms of the reduced distance.}

We retain the system of Theorem~\ref{th:allactions} under
Hypothesis~\ref{hyp:bitprice} for the constructions through
Section~\ref{sec:adtest}. For now we compare the subspaces
coordinate by coordinate. Put
$d_0=\operatorname{dist}$, and use $d_A$ for the
distance of Proposition~\ref{prop:divdistance}
at any effective divisor $A$ of positive degree
in the normalization for $K$. For two tuples
$P,Q$ of $m$ step functions write
\begin{equation}\label{eq:admeandist}
     \mathfrak d_A(P,Q)=
            \int_{\mathcal B}\frac1m\sum_{i<m}
                           d_A(P_i(z),Q_i(z))\,d\mu(z).
\end{equation}
It is a pseudometric with $\mathfrak d_A\le
\mathfrak d_0$. Write $P_m(x)$ for the tuple
from \S\ref{sec:adcountlimit}.

\subsection{Comparison after reduction}\label{sec:r19_congruence}
\sectionopening{In this subsection, we use Theorem~\ref{th:markpartition}
to deduce Proposition~\ref{prop:adcong}. Its bound under
\eqref{eq:adloss} is uniform in the exponent of the prime
power. The subsequent use of Theorem~\ref{th:adlimit}
requires fixed $g,k$.}

\begin{prop}\label{prop:adcong}
Put $C_1=8+7(1-2^{-d})+2/\rho_K$. For every $g\ge1$
there is a bound $b_g>0$ depending only on
$K,g$ such that for any marking function $Y$ and all
but finitely many places $v$ depending on
$K,g,Y$, the following holds. Suppose $m=gk$
with $k\ge1$, $|x|\le b_g$, $y=x\pi_v^j$
with $j\ge0$, and
\begin{equation}\label{eq:adloss}
             C_{g,k}(x)-C_{g,k}(y)\le 1/g^2 .
\end{equation}
Then for every $t\ge1/g$,
\begin{equation}\label{eq:adcong}
   \mathfrak d_A(P_m(y),P_m(x))\le C_1 t,\qquad
          A=\frac{t m}{|x|}\log q_v\,\Delta_{K,v}.
\end{equation}

In particular, once $Y,g$ and the finite
exceptional set have been fixed, for every
positive multiple $m$ of $g$ this estimate
holds for all sufficiently small $|x|$,
uniformly in $v$ outside the set, $j$ and $t$.
\end{prop}

\begin{proof}
Take
\[
        h_g=\min\big(1/(C g^2),1/(g\rho_K)\big),
        \qquad b_g=\theta(h_g),
\]
with $C$ as in \S\ref{sec:adcountlimit}.
Use the allowed places of \S\ref{sec:adelbox}
for $h_g$. Apply \eqref{eq:admean} at $y$
to the integrand of \eqref{eq:admeandist}.
For $a\in T(y,z)$ and $z'=z+ya$ we have
$z'\in\mathcal R$ exactly at the unmarked
points $a$. At these points
\[
       P_{m,i}(y,z')=V_a(i),\qquad
       P_{m,i}(x,z')=V^{B(a)}_a(i),
\]
where the right sides use $T(y,z)$ and its
classes. The first equality is translation
of the full system by the change of origin,
the second uses \eqref{eq:adclass}. Both are
exact for jets under translation. Off
$\mathcal R$ both left sides vanish.
Thus after this averaging the integrand is
exactly the left side of \eqref{eq:markcong}
divided by $n(y,z)$, with $h=h_g$,
$h'=t/\rho_K\ge h_g$. Indeed this choice gives
$A_{h'}=A$ and \eqref{eq:adfits} supplies
the required unmarked proportions since
$h_g\le1/g$.

We retain the proportion of unmarked points in
\eqref{eq:markoffset}. Each floor difference there is at
most $k$ since the two arguments differ by at most $k$
and $k$ is integral. For index zero the difference vanishes.
Thus \eqref{eq:markoffset} is at most
\[
 \left(\frac{4k+2}{m}+\frac{(g-1)k}{gm}\right)
             \frac{u(y,z)}{n(y,z)}.
\]
The mean of this last ratio is exactly $1-2^{-d}$ by
\eqref{eq:admean} applied to $\mathbf1_{\mathcal R}$.
Put
\[
 B_{g,k}(t)=(1-2^{-d})\frac{5k+2-k/g}{m}
                  +2t/\rho_K+2(g+1)(2+d)h_g .
\]
Integrating \eqref{eq:markcong} with this refined offset
and using \eqref{eq:addrop} gives, before imposing
\eqref{eq:adloss},
\begin{equation}\label{eq:adcongexact}
 \mathfrak d_A(P_m(y),P_m(x))
   \le B_{g,k}(t)+2(g+1)\big(C_{g,k}(x)-C_{g,k}(y)\big).
\end{equation}
Under \eqref{eq:adloss}, since $(2+d)h_g\le g^{-2}$,
this is at most
\[
 \frac{7(1-2^{-d})}{g}+\frac{2t}{\rho_K}
                +\frac{4(g+1)}{g^2}\le C_1t
\]
by $t\ge1/g$. This proves \eqref{eq:adcong}.
Finally fix $Y,g,k$. By Theorem~\ref{th:adlimit}, for
sufficiently small $|x|$ the two counts at $x$ and
$y$ differ from the same limit by at most $1/(2g^2)$
each, since $|y|\le|x|$. This proves \eqref{eq:adloss}
without changing the exceptional set. The threshold for
$|x|$ in this last step may depend on $k$.
\end{proof}

\begin{cor}\label{cor:adcongmax}
Fix $g,k,Y$ and $|y|\le b_g$. At each place allowed
in Proposition~\ref{prop:adcong} and for each $j\ge1$
with $q_v^j|y|\le b_g$, put $x=y/\pi_v^j$ and
\[
 E_{v,j}=\sup_{t\ge1/g}
   \big(\mathfrak d_{A(t)}(P_m(y),P_m(x))-B_{g,k}(t)\big)_+ ,
 \qquad A(t)=\frac{tm\log q_v}{|x|}\Delta_{K,v}.
\]
With $H_y$ as in Proposition~\ref{prop:adpowerbudget},
\[
 H_y\sum_{v\ \mathrm{allowed}}\log q_v
     \max_{\substack{j\ge1\\q_v^j|y|\le b_g}}
          \frac{E_{v,j}^2}{q_v^j}
       \le 16(g+1)^2 dR_*c_m ,
\]
where an empty maximum is zero.
\end{cor}
\begin{proof}
The right side of \eqref{eq:adcongexact} after subtracting
$B_{g,k}(t)$ is independent of $t$. Hence
$E_{v,j}\le 2(g+1)(D_{v,j})_+$ in the notation of
Proposition~\ref{prop:adpowerbudget}. Since $b_g\le1$ and
all allowed places are prime to $b$, squaring and applying
\eqref{eq:adpowerbudget} proves the assertion.
\end{proof}

\subsection{Mean height of the approximating subspaces}\label{sec:r19_average}
\sectionopening{In this subsection, we choose approximants of least total
height among finitely many candidates. The change of
origin in \eqref{eq:admean} yields \eqref{eq:adheight},
and we deduce Corollary~\ref{cor:adliouville}.}

\begin{prop}\label{prop:adlow}
For $m\ge1$, $|x|\le1$ there is a tuple $Q$
of $m$ step functions with finite-height values
such that for all $z\in\mathcal B$,
\begin{align}
 \frac1m\sum_{i<m}\operatorname{dist}
        (P_{m,i}(x,z),Q_i(z)) &\le 3/m ,
                                               \label{eq:adlow}\\
       \int_{\mathcal B}\frac1m\sum_{i<m} H_K(Q_i(z))\,d\mu(z)
                    &\le \frac{d R_*(m-1)}{2|x|}.
                                               \label{eq:adheight}
\end{align}
In fact $Q$ can be chosen increasing in $i$, zero off
$\mathcal R$, and satisfying on $\mathcal R$
\[
 P_{m,i}(x,z)\subseteq Q_i(z)\subseteq P_{m,i+3}(x,z),
\]
where we extend $P_{m,i}$ by $W$ on $\mathcal R$ for
$i\ge m$. The right side of \eqref{eq:adheight} can be
replaced by $dR_*L_m/|x|$, with
$L_1=0$ and $L_m=m c_m-1/m$ for $m\ge2$.
\end{prop}

\begin{proof}
For fixed $x$ there are only finitely many
marked systems $T(x,z)$. For each choose the
$B_{a,i}$ of Theorem~\ref{th:marklow} with
$\xi_x$ and $R=R_*/|x|$. Form a finite set
of candidate tuples by taking
$(B_{a,i})_{i<m}$ for every unmarked $a$ of
every system and including also the zero tuple.

First make each candidate increasing. For adjacent entries
$X,Y$ replace the pair by $X\cap Y,X+Y$. Total height
does not increase by \eqref{eq:divdistloss} and
\eqref{eq:divdistbound}. The lower and upper bounds in
\eqref{eq:marknear} are both increasing, so the intersection
still contains the earlier lower bound and the sum lies
in the later upper bound. The other two inclusions follow
from $X\cap Y\subseteq X$ and $Y\subseteq X+Y$.
Doing this for successive pairs from left to right puts the sum of all entries last,
with every other entry contained in it. Repeat on the shorter
prefix, which stays inside that sum. Induction gives a
nested tuple without requiring distributivity.

At $z\in\mathcal R$ choose a candidate of least total height
subject to the displayed inclusions, breaking ties by a
fixed ordering. The candidate for $a=0$ works, since
$V_0(i)=W$ for $i\ge m$ by \eqref{eq:markrank}. Off
$\mathcal R$ choose zero. This is a step function because
the region and the finitely many given values determine
the choice. Summing the rank differences between the two
bounds telescopes to at most three, proving \eqref{eq:adlow}.

Apply \eqref{eq:admean} to the mean of the
selected heights. In the right coordinates
$z'=z+xa$ at any unmarked point of the system
for $z$, the nested candidate obtained from
$(B_{a,i})_{i<m}$ is admissible for the selection
at $z'$. Indeed $P_{m,i}(x,z')=V_a(i)$ by
translation, and \eqref{eq:marknear} applies.
At marked points the zero tuple suffices.
Consequently for each $z$ the average over
$T(x,z)$ of the selected mean height at $z+xa$
is at most
\[
         \frac{1}{m n(x,z)}
          \sum_{a\in U}\sum_{i<m}H_K(B_{a,i})
                \le \frac{d R_*(m-1)}{2|x|}
\]
by \eqref{eq:marksmall}, proving \eqref{eq:adheight}.
For $m\ge2$, substituting \eqref{eq:marksmallsharp}
before division by $m n(x,z)$ gives the stated improvement
since its parenthesis equals $m^2c_m-1$.
\end{proof}

\begin{cor}\label{cor:adliouville}
If $|x'|=|x|\le1$ and $A$ is effective of
positive degree $a$ in the $K$ normalization,
\begin{equation}\label{eq:adliouville}
 \mathfrak d_0(P_m(x'),P_m(x))
   \le \mathfrak d_A(P_m(x'),P_m(x))+
           \frac{12}{m}+\frac{2dR_*(m-1)}{|x|a}.
\end{equation}
More generally let $|x|,|x'|\le1$ and take any finite
family of pairwise disjoint effective divisors $A_s$ of
positive degrees $a_s$. Write
$D_A=\mathfrak d_A(P_m(x'),P_m(x))$ and $p=1-2^{-d}$.
Then
\begin{equation}\label{eq:admultiloss}
 \sum_s a_s\left(D_0-D_{A_s}-\frac{12p}{m}\right)_+
   \le 2d R_*L_m\left(\frac1{|x|}+\frac1{|x'|}\right).
\end{equation}
\end{cor}

\begin{proof}
Choose the same two approximating tuples $Q',Q$ for
all divisors. They agree with the original tuples on
$\mathcal B\setminus\mathcal R$, of measure $1-p$. By \eqref{eq:adlow}
and \eqref{eq:divdistbound} replacing both tuples changes
each mean distance by at most $6p/m$. Thus each positive
part on the left of \eqref{eq:admultiloss} is bounded by
$\mathfrak d_0(Q',Q)-\mathfrak d_{A_s}(Q',Q)$, which is
nonnegative. Apply the disjoint family form of
\eqref{eq:divdistloss} at each coordinate and point,
discard the two subtracted nonnegative heights, then
average. Twice the sum of the two mean heights gives
the asserted bound. The singleton case with equal norms,
$p\le1$ and $L_m\le(m-1)/2$ gives \eqref{eq:adliouville}.
\end{proof}

In particular take $A=(m\log q_v/(g|x|))
\Delta_{K,v}$ as in \eqref{eq:adcong} with
$t=1/g$. The last term is at most
$2dR_*g/\log q_v$, uniformly in $x,m$.
Thus a prime of very large norm can be used
even when $|x|$ ranges over a fixed interval
bounded away from zero.

\section{Degree-one primes and separation at small norms}
\label{sec:adapart}

\sectionopening{In this section, we pass from a fixed interval of
idele norms to all sufficiently small norms in
Theorem~\ref{th:adapart}. We first prove the Mertens
estimate of Lemma~\ref{lem:admertens} by counting
divisibility conditions in the lattices of
Section~\ref{sec:boundedprime}. The error is independent
of the position of the interval of logarithmic norms.}

\begin{lem}\label{lem:admertens}
For all $X\ge1$ one has
\begin{equation}\label{eq:admertens}
     \sum_{\substack{q_v\le X\\f_v=1}}
                    \frac{\log q_v}{q_v}=\log X+O_K(1),
\end{equation}
where $f_v$ is the residue degree over $\Q$.
In particular there is $M_K$ such that for
all $L,w\ge0$
\[
 \sum_{\substack{L<\log q_v\le L+w\\f_v=1}}
        \frac{\log q_v}{q_v}\ge w-M_K .
\]
\end{lem}

\begin{proof}
We count in a translated ball so that no archimedean
coordinate can approach zero. For $|x|=X^{-1}$ set
\[
 \mathcal E(x)=\{c\in\mathfrak a(x):
             \|x_\infty c-3/4\|\le1/4\},
 \qquad A=\kappa 4^{-d},\quad B=\kappa d C_0(1/4+C_0)^{d-1}.
\]
Here $3/4$ denotes the diagonal scalar. Such $x$ exist by
scaling at infinity. For every $X\ge1$ we have
\begin{equation}\label{eq:adE}
      \left|\#\mathcal E(x)-A X\right|\le B X^{1-1/d}.
\end{equation}
Indeed the cells of $\Lambda_x$ based inside the ball
have volume $c_K/X$ each. By Lemma~\ref{lem:idelelattice}
their union is contained in the ball with radius
$1/4+C_0X^{-1/d}$ and covers the open ball with radius
$(1/4-C_0X^{-1/d})_+$. The volume at radius $r$ is
$c_K\kappa r^d$. Bounding the derivative of $r^d$ on
$[0,1/4+C_0]$ proves \eqref{eq:adE}, even when the inner
ball is empty.

Each $c\in\mathcal E(x)$ is nonzero, with absolute value of
each coordinate of $x_\infty c$ between $1/2$ and $1$.
Consequently
\begin{equation}\label{eq:adlogsmall}
 0\le-\log|x_\infty c|_*\le d\log 2,\qquad
 1\le \prod_v q_v^{\operatorname{ord}_v(x_v c)}
                   =X|x_\infty c|_*\le X .
\end{equation}
The last equality uses the product formula. The condition
$\operatorname{ord}_v(x_v c)\ge j$ cuts out exactly
$\mathcal E(x/\pi_v^j)$ since the infinite coordinates do
not change. Taking logarithms and summing gives
\[
 \sum_{q_v^j\le X,\ j\ge1}\log q_v\,\#\mathcal E(x/\pi_v^j)
       =\#\mathcal E(x)\log X+
                 \sum_{c\in\mathcal E(x)}\log |x_\infty c|_* .
\]
The right side differs from $AX\log X$ by at most
$X(Bd/e+(A+B)d\log 2)$ since $X^{-1/d}\log X\le d/e$.

On the left insert \eqref{eq:adE} at norm $q_v^j/X$.
For $X/2^{l+1}<q_v^j\le X/2^l$ the total absolute error is
at most $B2^{(l+1)(1-1/d)}4d(\log 2)X/2^l$ by
\eqref{eq:adlcm}. Sum the geometric series over $l\ge0$.
After division by $AX$ we obtain
\[
 \left|\sum_{q_v^j\le X,\ j\ge1}\frac{\log q_v}{q_v^j}
                -\log X\right|\le
 E_K:=\frac{Bd/e+(A+B)d\log 2}{A}
       +\frac{4Bd(\log 2)2^{1-1/d}}{A(1-2^{-1/d})}.
\]
For each rational prime $p$ the discarded terms $jf_v\ge2$
over $p$ contribute at most
\[
 \sum_{v\mid p} f_v(\log p)\sum_{n\ge2}p^{-n}
\le 2d(\log p)/p^2.
\]
Their total is at most $4d$ by
$\log n\le\sqrt n$ and $\sum_{n\ge2}n^{-3/2}\le2$.
This proves \eqref{eq:admertens}. Subtracting at the two
endpoints contributes $2E_K$ for the full sum and at most $4d$
for the discarded terms in the interval itself. Thus
$M_K=2E_K+4d$ works independently of both endpoints.
\end{proof}

\subsection{From a bounded range to the limit}\label{sec:r19_transfer}
\sectionopening{In this subsection, we prove Theorem~\ref{th:adapart} under
the separation assumption \eqref{eq:admesosep}. We
will verify that assumption in Theorem~\ref{th:adtest}.
For the passage to small norms it is essential to choose
the interval before choosing the marking function.}

Fix a norm-one idele $u$ with $[u]\ne1$.
Suppose there are $c_0,b_0>0$ such that for
every $0<a<b_0$ one can choose a marking function
$Y$ for which all
sufficiently large $m$ satisfy
\begin{equation}\label{eq:admesosep}
   \frac1m\sum_{i<m}\operatorname{dist}
        (P_{m,i}(ux,z),P_{m,i}(x,z))\ge c_0
       \quad(a\le|x|\le b_0,\ z\in\mathcal R).
\end{equation}
In particular $c_0,b_0$ are fixed before $a$.
We will use only the integrated consequence,
so it suffices throughout to have
$\mathfrak d_0(P_m(ux),P_m(x))\ge(1-2^{-d})c_0$
on the indicated range.

\begin{thm}\label{th:adapart}
Under this separation hypothesis there are a
single marking function $Y$, a constant $c>0$ and a positive
integer $g$ such that for every sufficiently large
multiple $m$ of $g$,
\begin{equation}\label{eq:adapart}
            \mathfrak d_0(P_m(uy),P_m(y))\ge c
              \qquad\text{for all sufficiently small }|y|.
\end{equation}
One positive norm threshold works simultaneously
for all such $m$. In fact any
$0<c<(1-2^{-d})c_0$ is admissible, with $g$ and $Y$
chosen after $c$.
\end{thm}

\begin{proof}
Fix such a $c$, put $4\eta=(1-2^{-d})c_0-c$ and
choose $g$ so large that $C_1/g\le\eta$.
Choose $t\ge0$ and $w>0$ with
\begin{equation}\label{eq:adtw}
        e^{-t}\le\min(b_0,b_g),
        \qquad w>M_K+\frac{4dR_*g^4}{\rho_K}.
\end{equation}
This choice precedes the marking function since $b_g$
is independent of it. Take $Y$ for $a=e^{-(t+w)}$.
Fix $m=gk$ sufficiently large that the separation inequality
holds and $12/m\le\eta$.

Take $|y|$ small and consider all degree-one places in
\[
          S=\{v:f_v=1,\ \lambda(y)-t-w<\log q_v
                                         \le\lambda(y)-t\}.
\]
Require the lower endpoint to be positive and above the
logarithmic norms of all excluded places in
Proposition~\ref{prop:adcong} for $g,Y$, including those
dividing $b$. Also require $2dR_*g/\log q_v\le\eta$
on $S$ and $H_y,H_{uy}\ge\rho_K$. These conditions hold
for all sufficiently small $|y|$, independently of $m$,
by finiteness of the exclusions and
Proposition~\ref{prop:adpowerbudget} since $|u|=1$
and $\rho_K=\kappa/2$. For $v\in S$ we have
\[
             x_v^*=y/\pi_v,\qquad
                  a<|x_v^*|=q_v|y|\le e^{-t}.
\]

For $z=1,u$ discard the places in $S$ at which
$D_z(v)=C_{g,k}(z x_v^*)-C_{g,k}(zy)>g^{-2}$.
For each $z$ separately, \eqref{eq:adpowerbudget} applies
with exponent one since $q_v|zy|\le b_g\le1$. Thus
\[
 \sum_{\substack{v\in S\\D_z(v)>g^{-2}}}
      \frac{\log q_v}{q_v}
 \le \frac{4dR_*c_m g^4}{H_{zy}}
 \le \frac{2dR_*g^4}{\rho_K}.
\]
By Lemma~\ref{lem:admertens} the places remaining after
both deletions have total weight at least
\[
        w-M_K-4dR_*g^4/\rho_K>0 .
\]
Choose any remaining $v$. Both comparisons now satisfy
\eqref{eq:adloss} at this same place.

Write $x=x_v^*$ for this place and set
$A=(m\log q_v/(g|x|))\Delta_{K,v}$.
For $z=1,u$, Proposition~\ref{prop:adcong}
at $zx$ with $j=1$ gives
\[
               \mathfrak d_A(P_m(zy),P_m(zx))
                            \le C_1/g\le\eta .
\]
The divisor is identical in these two uses.
By the integrated separation inequality and
Corollary~\ref{cor:adliouville},
\[
       c+4\eta\le\mathfrak d_0(P_m(ux),P_m(x))
           \le\mathfrak d_A(P_m(ux),P_m(x))+2\eta .
\]
The triangle inequality with this same divisor gives
\[
 \mathfrak d_0(P_m(uy),P_m(y))
 \ge\mathfrak d_A(P_m(uy),P_m(y))
 \ge c+4\eta-2\eta-\eta-\eta=c .
\]
The selected place may depend on $m$ and $y$.
All restrictions on $|y|$, however, depend only on
$K,Y,g,t,w,\eta$. Thus one norm threshold works for
every indicated $m$.
\end{proof}

In this proof \eqref{eq:adloss} is proved at the
selected place. The last assertion of
Proposition~\ref{prop:adcong} alone would give a
threshold depending on $m$ and $Y$.

\section{A strict inequality for the values at marked sets}
\label{sec:strictmarked}

\sectionopening{In this section, we give a sufficient condition
for \eqref{eq:admesosep}. Following \emph{constantterm},
we show in Lemma~\ref{lem:adshort} that separated marks
force a deficit in the ranks of sections of small degree.
Proposition~\ref{prop:adsepcrit} converts this deficit into
a distance estimate by using the quadratic bound
\eqref{eq:adquad} for a Gaussian flag.}

\subsection{A short range of degrees}\label{sec:r19_short}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:adshort} by
partitioning the marked points into classes of bounded
size. Each class contains at least two points, so the
intersection of their marks gives a strict improvement
on the rank bound $1/2$.}

Write $T^-=T\setminus U$ and $n^-=|T^-|$ in
the setting of \S\ref{sec:markjets}. Deleting
unmarked points leaves the sections $\mathcal S_D$
at each fixed $D$ unchanged.

\begin{lem}\label{lem:adshort}
There are $L\ge2$ integral and $b_*>0$ depending
only on $K$ such that the following holds for
every marking function, $|x|\le b_*$, $z\in\mathcal B$ and
$T=T(x,z)$. Suppose all marks at $T^-$ have
rank $1/2$ and
\begin{equation}\label{eq:admarkfar}
       \operatorname{dist}(M_a,M_b)\ge1/4
                       \quad(a,b\in T^-,\ a\ne b).
\end{equation}
Then $n^->0$ and for every $m\ge L$, with
$D=\lfloor m/L\rfloor n^-$, we have
\begin{equation}\label{eq:adshort}
        D\ge\frac{m n^-}{2L},\qquad
             r(\mathcal S_D)\le (1/2-1/16)D .
\end{equation}
More precisely, without either the rank or separation
assumption, for every $1\le J\le D$ one has
\begin{equation}\label{eq:adshortprofile}
 \frac{r(\mathcal S_J)}{J}\le
 \max_{\substack{a,b\in T^-\\a\ne b}}r(M_a\cap M_b)
          +\frac{A_K}{\sqrt{\log(1/|x|)}} ,
\end{equation}
where $A_K$ is independent of the marks, $m$ and $z$.
\end{lem}

\begin{proof}
For all sufficiently small $|w|$, uniformly
in $z'\in\mathcal B$,
\[
 2\le\#\{c\in K:z'+wc\in\mathcal B,\ 
      \|z'_\infty+w_\infty c\|\le1/2\}\le2\kappa/|w|
\]
by \eqref{eq:adcount} and \eqref{eq:adratio}. Choose $b\in(0,1]$
so this holds for $|w|\le b$. Put
$r=M_K+1$ with $M_K\ge0$ from
Lemma~\ref{lem:admertens}, and take an integer
$L\ge\max(2,2\kappa e^r/b)$. For all sufficiently
small $|x|$ there is a finite place $v$ with
\[
      be^{-r}<q_v|x|\le b,\qquad
      q_v>C_0^d,\qquad
      \log q_v\ge\tfrac12\log(1/|x|)>0 .
\]
Indeed use the interval of length $r$ ending
at $\log(b/|x|)$ and take $|x|$ small enough
for the last two inequalities to hold throughout.
We may impose $|x|\le b$ as well.

Write $w=x/\pi_v$. Partition $T^-$ by the
order threshold $-\operatorname{ord}_v w_v$.
As in \eqref{eq:adclass}, for $a\in T^-$ the
class $B$ of $a$ consists of the points
$a+c$ where $z'=z+xa$ and $z'+wc$ satisfies
the half-radius condition just used. This
uses only the locus \eqref{eq:adunmarked}. Indeed
$w$ differs from $x$ only at $v$, where $w_v c$
is integral by the class condition. The archimedean
inequality is unchanged, regardless of the value of
the marking function on the finite residues. Thus
$v$ need not be prime to its level.

Thus $2\le|B|\le L$ for every class, and the same
half-radius count at $x$ gives $n^-\ge2$.
Use $\xi_x$ on $T^-$ and $\xi_w$ on each class.
Proposition~\ref{prop:adradius} gives equal orders at $v$,
at least $-\operatorname{ord}_v w_v$. Since
$R_*/|w|\le R_*e^r/b$, we have \eqref{eq:markclusterhyp}
with
\[
             s_0=2,\qquad h^2=\frac{R_*e^r}{2b\log q_v}.
\]

Write $\alpha=\lfloor m/L\rfloor$. Since $\alpha|B|\le m$,
the jet description in \S\ref{sec:markjets} gives
\[
 r(\mathcal S^B_{\alpha|B|})=
      \alpha|B|\,r\left(\bigcap_{a\in B} M_a\right).
\]
Use \eqref{eq:markdirected} at $l=0$ on $T^-$.
Its parameters satisfy $\beta\le mn^-$ and
$\gamma\le d h^2n^-\alpha$. The lower bound
$L_v\ge-2\sqrt{\beta\gamma}$ therefore gives
\[
 \frac{r(\mathcal S_D)}{D}
 \le\sum_B\frac{|B|}{n^-}r\left(\bigcap_{a\in B} M_a\right)
       +2h\sqrt{dm/\alpha}.
\]
Here the comparison uses all positive depths as proved
in Lemma~\ref{lem:markloss}. It requires no lower bound
on $hm$. Since $\alpha\ge m/(2L)$ and each class contains
a pair, this proves \eqref{eq:adshortprofile} at $D$ with
$A_K=2\sqrt{2Ld R_*e^r/b}$. At an auxiliary point outside
$T^-$, \eqref{eq:marksum} expresses $r(\mathcal S_J)/J$
as the average of the first $J$ terms of an increasing
sequence of ranks. Each such average for $J\le D$ is at
most the average at $D$.

Under the original hypotheses the rank of the intersection of two distinct marks is
$(1-\operatorname{dist}(M_a,M_b))/2\le3/8$ by modularity.
Choose $b_*<1$ sufficiently small for the preceding
conditions and $A_K/\sqrt{\log(1/b_*)}\le1/16$.
Then \eqref{eq:adshort} follows.
\end{proof}

\subsection{Restricted means of flags}\label{sec:r19_restricted}
\sectionopening{In this subsection, we bound the variation of a restricted
mean in \eqref{eq:admeancont}, prove the Gaussian
inequality \eqref{eq:adquad}, and compare the sums
of restricted means on values and marks in
\eqref{eq:adtestsum}.}

Recall from \S\ref{sec:flagaddition} that on
$W$ of rank one we use
\[
       m_Q(Z)=\int_\R
       \big(r(Q(t)\cap Z)-\mathbf1_{t\le0}r(Z)\big)\,dt .
\]
A centered flag has $m_Q(W)=0$. We will use
three observations about finite second moments.

\begin{lem}\label{lem:r19_cont}
For a flag $Q$ of finite second moment and specified
subspaces $Z,Z'$ of $W$,
\begin{equation}\label{eq:admeancont}
     |m_Q(Z)-m_Q(Z')|\le
                 \|Q\|\sqrt{\operatorname{dist}(Z,Z')} .
\end{equation}
\end{lem}
\begin{proof}
For $U\subseteq Z$, the difference of tails
$r(Q(t)\cap Z)-r(Q(t)\cap U)$ is decreasing.
Its drop over any interval is nonnegative
by the rank inequality for intersecting nested
subspaces with $U$, and at most the drop
of $r(Q(t))$ by the same inequality with $Z$.
By left continuity and the endpoint values
it is thus the upper tail of a positive measure
of mass $r(Z)-r(U)$ dominated by the
law of $Q$. Indeed the tail and its difference
from the full tail are both upper tails by
the quantile construction in
\S\ref{sec:flagaddition}, after normalizing
nonzero masses. Its first moment is
$m_Q(Z)-m_Q(U)$ by the integral formula.
Take $U=Z\cap Z'$ and denote the two resulting measures
by $\mu,\nu$ and the law by $P$. Put
$\Delta=r(Z)-r(Z')$ and $\delta=\operatorname{dist}(Z,Z')$.
Thus $\mu-\nu$ has mass $\Delta$ and $\mu+\nu$ has mass
$\delta$. For every real simple function $f$ on a finite
measurable partition, give each part $I$ of positive
$P$-mass the value
$w_I=(\mu(I)-\nu(I))/P(I)$ and use zero elsewhere.
Since $0\le\mu,\nu\le P$, we have $|w_I|\le1$ and
\[
 \int w\,dP=\Delta,\qquad
 \int w^2\,dP\le\int |w|\,dP\le\delta .
\]
Consequently
\[
 \left|\int f\,d(\mu-\nu)-\Delta\int f\,dP\right|
 =\left|\int f(w-\Delta)\,dP\right|
 \le\left(\int f^2\,dP\right)^{1/2}\sqrt{\delta-\Delta^2}.
\]
Clipping the identity function at $\pm n$ and rounding
toward zero in multiples of $1/n$ gives simple functions
converging in $L^2(P)$ by dominated convergence, hence
also in $L^1(\mu+\nu)$. This proves the stronger bound
\[
 |m_Q(Z)-m_Q(Z')-\Delta m_Q(W)|
                 \le\|Q\|\sqrt{\delta-\Delta^2}.
\]
For \eqref{eq:admeancont} itself use $w$ in place of
$w-\Delta$ in Cauchy--Schwarz and pass to the same limit.
\end{proof}

Suppose now that $H$ has standard normal law. Put
\[
          \Phi=m_H(H(0))=\int_0^\infty r(H(t))\,dt
                            =1/\sqrt{2\pi}.
\]
The last equality is the integral of the positive
part of a standard normal variable, by integrating
$x e^{-x^2/2}$ from zero. Then
\begin{equation}\label{eq:adquad}
           m_H(Z)\le
               \Phi-\tfrac12(r(Z)-1/2)^2 .
\end{equation}

More precisely, set $a=\operatorname{exc}(H(0),Z)$
and $b=\operatorname{exc}(Z,H(0))$. We have
\begin{equation}\label{eq:adquadflag}
 \Phi-m_H(Z)\ge\frac{a^2+b^2}{2\Phi}
 =\frac{\operatorname{dist}(H(0),Z)^2+(r(Z)-1/2)^2}{4\Phi}.
\end{equation}
Indeed the loss at $t>0$ is $\operatorname{exc}(H(t),Z)$,
at least $(a-\Phi t)_+$ since the rank of $H(0)$ falls
by at most $\Phi t$ and the intersection can only shrink.
At $t<0$ the loss is $\operatorname{exc}(Z,H(t))$,
at least $(b-\Phi|t|)_+$ since the intersection increases by
at most the rank gained by the flag. Both estimates use
the normal density bound $\Phi$. Integrating these two
triangles gives the inequality. The equality follows from
$a+b=\operatorname{dist}(H(0),Z)$ and $a-b=1/2-r(Z)$.
Since $a^2+b^2\ge(a-b)^2$ and $\Phi<1$, this implies
\eqref{eq:adquad}.

Finally, for a centered flag $Q$ with steps
supported off $s$, and $a\in U$,
\begin{equation}\label{eq:adtestsum}
    \sum_{j<m n^-}m_Q(E_a(j))\ \ge\
                       m\sum_{b\in T^-} m_Q(M_b).
\end{equation}
Indeed for every $Z$ the integral
\[
      \int_\R \left(\operatorname{exc}(Q(t),Z)
                    -\mathbf1_{t\le0}(1-r(Z))\right)\,dt
            =-m_Q(Z)
\]
is the difference of two convergent mean
integrals. Apply \eqref{eq:markconstant} with
$D=m n^-$ and test subspace $Q(t)$. The terms
at unmarked points vanish. The cutoff terms
agree on both sides since by
\eqref{eq:markrank} and \eqref{eq:marksum}
\[
        \sum_{j<m n^-}(1-r(E_a(j)))=
                            m\sum_{b\in T^-}(1-r(M_b)).
\]
Integration proves \eqref{eq:adtestsum}. In fact the
difference of its two sides is the integral of the
nonnegative function
\[
  m\sum_{b\in T^-}\operatorname{exc}(Q(t),M_b)
       -\sum_{j<m n^-}\operatorname{exc}(Q(t),E_a(j)).
\]
The cutoff cancellation justifies integrating this
difference even when the two sums are not separately
integrable.

\subsection{A sufficient condition for separation of two families of marks}\label{sec:r19_criterion}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:adsepcrit}.
The rank deficit from Lemma~\ref{lem:adshort} gives a
difference of restricted means. Lemma~\ref{lem:r19_cont}
then allows us to replace the full sequences by values
at multiples of the respective cardinalities.}

Fix
\begin{equation}\label{eq:adgain}
       p=2^{-d},\quad \beta=\frac1{512\Phi(2L-1)},\quad
       \delta=\frac{p\beta}{16},\quad
            G=\frac{p\beta}{2},\quad B=d+1 .
\end{equation}
By \eqref{eq:adratio} choose $0<b_0\le b_*$
so that for all marking functions and $|x|\le b_0$
we have $|n^-/n(x,z)-p|\le\delta$ uniformly
in $z$.

\begin{prop}\label{prop:adsepcrit}
For a marking function $Y$, let $T,T'$ be the marked sets
at $x,ux$ respectively and the same $z\in\mathcal R$,
where $|u|=1$ and $|x|\le b_0$.
Suppose the following conditions hold.
\begin{enumerate}
 \item All marks at $(T')^-$ have rank $1/2$
 and satisfy \eqref{eq:admarkfar}.
 \item There are centered flags $Q,R$ supported
 off $s$ with $\|Q\|^2,\|R\|^2\le B$ such that
 $H=Q+R$ has standard normal law, and
 \begin{equation}\label{eq:adflagtest}
        m_Q(M_a)\ge\Phi-\delta\quad(a\in T^-),
        \qquad m_R(M'_b)\ge-\delta\quad(b\in(T')^-).
 \end{equation}
\end{enumerate}
Then the inequality in \eqref{eq:admesosep}
holds at $x,z$ with $c_0=G^2/(4B)$ for every
$m\ge\max(L,2\sqrt B/G)$.
\end{prop}

\begin{proof}
Use the common unmarked point $0$, writing
$E(j)=E_0(j)$ and $E'(j)=E'_0(j)$ for the
steps, $n,n'$ for the sizes and $p_1,p_2$
for the marked proportions. For the primed
system put $N'=m|(T')^-|$. By
Lemma~\ref{lem:adshort} and \eqref{eq:marksum}
there is $D$ between $N'/(2L)$ and $N'$
with
\[
     \sum_{j<D}\big(1/2-r(E'(j))\big)\ge D/16 .
\]
Write $e_j=1/2-r(E'(j))$. The full sum of the $e_j$
over $j<N'$ is zero by \eqref{eq:marksum} and
\eqref{eq:markrank}, since every primed mark on $(T')^-$
has rank $1/2$. Thus $D<N'$ and the complementary sum
is at most $-D/16$. Cauchy--Schwarz on the two intervals gives
\[
 \sum_{j<N'} e_j^2\ge\frac{D^2}{256}
        \left(\frac1D+\frac1{N'-D}\right)
      \ge\frac{N'}{256(2L-1)}.
\]
By \eqref{eq:adquadflag}, the loss $\Phi-m_H(E'(j))$
is at least $e_j^2/(2\Phi)$ since rank distance dominates
absolute rank difference. Hence \eqref{eq:flsuper} gives
\[
    \sum_{j<N'}(m_Q(E'(j))+m_R(E'(j)))
                           \le N'(\Phi-\beta).
\]
By \eqref{eq:adtestsum} for $R$ the second
sum alone is at least $-\delta N'$. At
$j\ge N'$ the steps are full by
\eqref{eq:markrank}, with zero restricted
mean. The same full-step property and
\eqref{eq:adtestsum} for $Q$ in the first
system now give
\begin{align*}
     \frac{1}{mn}\sum_{j<mn}m_Q(E(j))&\ge p_1(\Phi-\delta),\\
     \frac{1}{mn'}\sum_{j<mn'}m_Q(E'(j))&\le
                                      p_2(\Phi-\beta+\delta).
\end{align*}
The difference of the means is at least
\[
 p_2\beta+(p_1-p_2)\Phi-(p_1+p_2)\delta
 \ge p\beta-(\beta+4)\delta\ge G ,
\]
using $|p_i-p|\le\delta$, $0<\Phi<1$ and $\beta\le1$.

We can sample each nested sequence at block starts with
error at most $\sqrt B/(2m)$ in its mean. Indeed let $P$
be the law of $Q$ and let $\mu_j$ be the measure with
upper tail $r(Q(t)\cap E(j))$. By the proof of
Lemma~\ref{lem:r19_cont}, these measures increase with
$j$, are dominated by $P$ and have first moments $m_Q(E(j))$.
Thus
\[
 0\le \nu=\frac1n\sum_{i<m}\sum_{in\le j<(i+1)n}
                   (\mu_j-\mu_{in})
 \le\sum_{i<m}(\mu_{(i+1)n}-\mu_{in})\le P .
\]
The full mean minus the sampled mean is $m^{-1}\int t\,d\nu$.
As $Q$ is centered, each of the positive and negative parts
of the identity has integral $\tfrac12\int|t|\,dP\le\sqrt B/2$
against $P$. This proves the asserted error, and the same
argument with $n'$ applies to the primed sequence.
Since $\sqrt B/m\le G/2$, we obtain
\[
  \frac G2\le\frac1m\sum_{i<m}
      \big(m_Q(P_{m,i}(x,z))-m_Q(P_{m,i}(ux,z))\big).
\]
Another use of \eqref{eq:admeancont} and
Cauchy--Schwarz, followed by squaring, proves
the assertion.
\end{proof}

The flags in Proposition~\ref{prop:adsepcrit}
may depend on $x,z$. The marking function must work
simultaneously at all these points.

\section{Constructing marks from uniform factors}
\label{sec:unifmarks}

\sectionopening{In this section, we construct the two flags
of Proposition~\ref{prop:adsepcrit} from uniform factors.
Lemma~\ref{lem:adreg} uses Theorem~\ref{th:raentropy}
to control the effect of rounding in Section~\ref{sec:adtest}.
The error bound depends only on the number of possible
differences and the size of the field.}

Let $\ell$ be a prime. Use the system of
Theorem~\ref{th:allactions}, with the flags of
Theorem~\ref{th:sitedgauss}, before rescaling.
Take a uniform coordinate $r\in\mathbb F_\ell$ and
an independent uniform tuple $\omega\in\mathbb F_\ell^P$
for a finite set $P$. Use distinct sites off $s$ for all
these coordinates.
For any function $f$ of $\omega$ to $\mathbb F_\ell$,
put
\begin{equation}\label{eq:adreg}
        b_f=r+f(\omega),\qquad Y_f=B(b_f)(0).
\end{equation}
Here $B(\cdot)$ is the flag for a uniform factor from
\S\ref{sec:rarereg}. It is well defined since
$b_f$ is uniform. Its law is standard normal,
and $Y_f$ is neutral of rank $1/2$, supported
off $s$. Indeed the permutation adding
$f(\omega)$ to the first coordinate realizes the
factor, and both this local permutation and the first
coordinate flag are supported off $s$.

We use the following elementary realization
several times. A tuple of $l$ uniform factors with
joint law uniform on $\mathbb F_\ell^l$
can be made the first $l$ coordinates in a
single permutation of these tuples. All
fibers have the same size, so this follows
by matching each fiber bijectively to the
corresponding coordinate fiber.
In these coordinates every uniform factor in the
tuple has the flag of its coordinate by
\eqref{eq:rapull}. The same is true for any
subtuple viewed as one uniform factor.

\begin{lem}\label{lem:adreg}
The following assertions hold uniformly in
$P$ and $f$.
\begin{enumerate}
\item If $g(\omega)$ is uniform on $\mathbb F_\ell$,
then
\begin{equation}\label{eq:adregfar}
                  \operatorname{dist}(Y_f,Y_{f+g})=1/2 .
\end{equation}
\item If $f-f'$ takes at most $J$ values,
$J\ge1$, then
\begin{equation}\label{eq:adregnear}
             \operatorname{dist}(Y_f,Y_{f'})
        \le (16\Phi^2 H(f-f'))^{1/3}
        \le (16\Phi^2\log_\ell J)^{1/3},
\end{equation}
where $H$ denotes entropy to base $\ell$.
\item If $(g_L,g_R)$ is a function of $\omega$
uniform on $\mathbb F_\ell^d\times\mathbb F_\ell^d$,
there are centered flags $Q,R$ supported off
$s$ with $\|Q\|^2=d+1$, $\|R\|^2=d$ and
$Q+R=B(b_f)$ such that for \emph{every}
$h:\mathbb F_\ell^d\to\mathbb F_\ell$,
\begin{equation}\label{eq:adregcharge}
       m_Q(Y_{f+h(g_L)})\ge\Phi,\qquad
       m_R(Y_{f+h(g_R)})=0.
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
The uniform factor $b_f$ is independent of $\omega$
since $r$ is uniform even conditional on $\omega$.
In the first assertion $b_f,b_f+g$ are therefore
jointly uniform. In the simultaneous coordinate
realization their flags lie on disjoint sites.
Their zero steps intersect in rank $1/4$ by
multiplicativity, proving \eqref{eq:adregfar}.

Put $U=f-f'$. Each of $b_f,b_{f'}$ is independent of
$U$ by conditioning on $\omega$. Given $b_{f'}$, the
conditional law of $b_f$ is a translate of the law of
$U$, and the reverse conditional law is a translate of
the law of $-U$. Thus both conditional entropies equal
$H(U)\le\log_\ell J$, the inequality following by concavity
of the logarithm applied to the reciprocals of the positive
probabilities. For $X=B(b_f)$ and $X'=B(b_{f'})$,
Theorem~\ref{th:sitedgauss}(2) gives $d(X,X')^2\le4H(U)$.

We claim for any such pair of standard normal flags that
\begin{equation}\label{eq:admedian}
      \operatorname{dist}(X(0),X'(0))^3
                         \le 4\Phi^2 d(X,X')^2 .
\end{equation}
Truncate at $\pm N$ and round down on a common grid of
mesh $1/N$ containing zero as in \S\ref{sec:r16_moments}.
The zero steps do not change. In the joint distribution
of the two rounded weights $A,A'$ constructed in the proof
of \eqref{eq:flagmetrics}, the events
$\{A\ge0>A'\}$ and $\{A'\ge0>A\}$ each have probability
$p=\operatorname{dist}(X(0),X'(0))/2$. Indeed both
nonnegative tails have mass $1/2$ and their joint mass
is the rank of the intersection of the zero steps.

Fix either event $E$. For $0\le t<N$ we have
$\Pr(E,\ |A|\le t)\le\Phi(t+1/N)$, since the prescribed
sign restricts the original normal marginal to a one-sided
interval of length at most $t+1/N$. The same holds for
$A'$. Integrating the tail on $0\le t\le p/\Phi$ for
$N>p/\Phi$ gives
\[
 \mathbb E(\mathbf1_E|A|)\ge
       \int_0^{p/\Phi}(p-\Phi(t+1/N))_+\,dt
                     \longrightarrow p^2/(2\Phi).
\]
On $E$ the absolute difference equals $|A|+|A'|$.
For $p>0$ Cauchy--Schwarz thus gives a lower limit of
$p^3/\Phi^2$ for $\mathbb E(\mathbf1_E(A-A')^2)$.
Adding the two disjoint contributions and passing to
the limit in the squared flag distance proves
\eqref{eq:admedian}, which is immediate for $p=0$.
This gives \eqref{eq:adregnear}.

For the last assertion realize $(b_f,g_L,g_R)$
in simultaneous coordinates, denoted by $0,L,R_0$
with sizes $1,d,d$. In these coordinates take
\[
      Q=q_\ell(\mathbf1_{\{0\}\cup L}),\qquad
      R=q_\ell(-\mathbf1_L).
\]
Pull the flags back by the same local permutation to obtain
the stated pair on the original tuples. Their
support, laws and sum follow from
Theorem~\ref{th:sitedgauss}, additivity and
invariance under a simultaneous change of
coordinates. In particular the negative
coefficients here are used inside the additive
family $q_\ell$.

In the simultaneous coordinates $Q$ is the
flag of the whole tuple $(b_f,g_L)$. This has
the same partition as $(b_f+h(g_L),g_L)$.
By realizing the latter tuple as coordinates
and using the addition formula for disjoint
coordinate sets,
\[
             Q=B(b_f+h(g_L))+B(g_L).
\]
The second summand has zero mean on
$Y_{f+h(g_L)}$. In the latter coordinates each
of its steps intersects this space in the
product of the two ranks, and its mean is
zero. For the first summand the restricted
mean is $\Phi$ by \eqref{eq:adquad} and its
preceding identity. Thus \eqref{eq:flsuper}
gives the first bound. In the original
simultaneous coordinates $R$ uses only $L$,
and $Y_{f+h(g_R)}$ uses only $\{0\}\cup R_0$.
The same product of ranks argument gives the
second bound. All assertions pass back to
the initial coordinates because a neutral
isomorphism preserves the restricted means
and commutes with flag addition.
\end{proof}

After fixing $J$ we may choose the prime $\ell$
arbitrarily large. The estimate \eqref{eq:adregnear}
does not depend on the number of auxiliary coordinates.

\section{One marking function for an entire interval of norms}
\label{sec:adtest}

\sectionopening{In this section, we prove Theorem~\ref{th:adtest}
by choosing a finite family of additive characters.
Lemma~\ref{lem:adcharacter} makes the auxiliary coordinates
exactly uniform while approximating the character values
within $1/\ell$. We then apply Theorem~\ref{th:adapart}
to obtain separation at all sufficiently small norms.}

\subsection{A finite family of additive characters}\label{sec:r19_chars}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:adcharacter}.
For each point of a compact set we first approximate a
finite grid in a torus. We then combine the local
choices by summing independent characters. At each
point one summand suffices for exact uniformity.}

Use the circle $\mathbb T=\R/\Z$ with distance
modulo one, denoted by $\|\cdot\|_{\mathbb T}$.
Let $\Psi$ be the group of additive characters
$\psi:\mathbb A_K\to\mathbb T$ that are sums
of a real linear form at the archimedean places
modulo one and finitely many continuous local
characters trivial on some open additive
subgroup at the respective finite places.
These are continuous. They separate points
of $\mathbb A_K$. At infinity this is immediate
by linear forms. At a finite place, to detect
a nonzero $a\in K_v$, choose $j$ with
$a\notin\varpi_v^j\mathcal O_v$. In the discrete
quotient by this open subgroup define a nonzero
character on the cyclic subgroup generated by
the image of $a$. Extend to the entire quotient
by successively including the finite subgroups
$\varpi_v^{-l}\mathcal O_v/\varpi_v^j\mathcal O_v$
for large $l$. At each step the extension is by
extraction of roots as in the proof of
Lemma~\ref{lem:idelechar}.

For $a\in\mathbb F_\ell$ write $[a]_\ell=a/\ell$
modulo one using any integer lift. For
$\theta\in\mathbb T$ write
\[
            D_\ell(\theta)=
                 \lfloor\ell\theta+1/2\rfloor\bmod\ell,
\]
again independent of the lift. The distance
from $\theta$ to $[D_\ell(\theta)]_\ell$ is
at most $1/(2\ell)$.

\begin{lem}\label{lem:adcharacter}
Let $D$ be compact and
$w_1,\ldots,w_l:D\to\mathbb A_K$ continuous,
where for each $x\in D$ the $w_i(x)$ have no
nontrivial integral relation. For every prime
$\ell$ there are a finite $P$ and a family
$\psi_\omega\in\Psi$, $\omega\in\mathbb F_\ell^P$,
such that for every $x\in D$ there is a map
$g_x:\mathbb F_\ell^P\to\mathbb F_\ell^l$ of
uniform law with
\begin{equation}\label{eq:adcharacter}
      \left\|\psi_\omega(w_i(x))
              -[g_x(\omega)_i]_\ell\right\|_{\mathbb T}
                \le 1/\ell\qquad(\omega,\ 1\le i\le l).
\end{equation}
One can take $x\mapsto g_x$ Borel. In fact, for fixed $\ell$
it suffices to exclude nonzero relations of sup norm at most
$n$, where $n$ is any positive integer satisfying
$\cos^{2n}(\pi/(2\ell))<(2n+1)^{-l}$.
\end{lem}

\begin{proof}
Fix $x$ and let $H\subset\mathbb T^l$ be the subgroup of
values $(\psi(w_i(x)))_i$ for $\psi\in\Psi$. For each
$h\in\Z^l$ with $0<\|h\|_\infty\le n$ we can choose
$t_h\in H$ with $h\cdot t_h\ne0$ in $\mathbb T$ by separating
$\sum_i h_iw_i(x)$ from zero. Given $a\in\mathbb T^l$, put
$c=\cos^2(\pi/(2\ell))<1$. The trigonometric polynomial
\[
        \prod_{i=1}^l\cos^{2n}(\pi(t_i-a_i))-c^n
\]
has frequencies of sup norm at most $n$ by the binomial
expansion. It is nonpositive whenever some
$\|t_i-a_i\|_{\mathbb T}\ge1/(2\ell)$.
The constant coefficient of each cosine power is
$4^{-n}\binom{2n}{n}\ge1/(2n+1)$, since the central
binomial coefficient is the largest. Thus the constant
coefficient of the polynomial is at least
$(2n+1)^{-l}-c^n>0$ by choice of $n$, possible by exponential
decay. Average at $\sum_h m_h t_h$ with independent $m_h$
uniform on $\{0,\ldots,M-1\}$. At frequency $h\ne0$ the
absolute mean of the exponential is at most
$2/(M|1-\exp(2\pi i h\cdot t_h)|)$ by summing first in $m_h$.
The limiting average is therefore positive, so $H$ meets
the open box of radius $1/(2\ell)$ about $a$. With unrestricted
independence this gives density by taking arbitrarily large $\ell$.

Choose one character for each point of the
$\ell^l$-grid giving all distances strictly
less than $1/(2\ell)$ from that point.
The same family works in a neighborhood of $x$,
by continuity. By compactness choose finitely
many such neighborhoods covering $D$, with
families $\psi_{j,a}$ indexed by
$a\in\mathbb F_\ell^l$ in family $j$. Take
$\omega=(a_1,\ldots,a_k)$ to be independent
uniform blocks of $l$ coordinates for these $k$
families, and put
\[
                         \psi_\omega=\sum_{j=1}^k\psi_{j,a_j}.
\]
For $D$ empty the claim is vacuous. Otherwise take $P$ of
size $kl$ and choose the first covering index $i_0=i_0(x)$.
Set
\[
 g_x(\omega)=a_{i_0}+
 \left(D_\ell\left(\sum_{j\ne i_0}\psi_{j,a_j}(w_i(x))\right)\right)_{i=1}^l .
\]
This is Borel in $x$ since the first-index sets are Borel and
rounding is Borel. For each fixed choice of the other blocks
this is a translation in $a_{i_0}$, so every point has exactly
$\ell^{(k-1)l}$ preimages. Since $a\mapsto[a]_\ell$ is additive,
the grid approximation and the rounding each contribute at most
$1/(2\ell)$ per coordinate, proving \eqref{eq:adcharacter}.
\end{proof}
\subsection{Construction and separation}\label{sec:r19_separate}
\sectionopening{In this subsection, we use Lemma~\ref{lem:adreg} to
verify the hypotheses of Proposition~\ref{prop:adsepcrit}
uniformly on the prescribed interval. Theorem~\ref{th:adtest}
and Corollary~\ref{cor:r19_separate} distinguish every
nonidentity norm-one class. The latter conclusion will
be used in Section~\ref{sec:thetamap}.}

\begin{thm}\label{th:adtest}
For every $u$ of norm one with nontrivial class,
\eqref{eq:admesosep} holds with the constants
of Proposition~\ref{prop:adsepcrit}. In fact
$c_0,b_0$ and the lower bound on $m$ there
depend only on $K$. The marking function may depend on
$u$ and the lower norm bound $a$.
\end{thm}

\begin{proof}
Fix $0<a<b_0$. There is a compact set $D$
of idele representatives for the classes with
norm in $[a,b_0]$, by the compact set in
Lemma~\ref{lem:idelelattice} multiplied by the
continuous length section on the appropriate
closed interval. Thus each $x$ in this range
has the form $x=w c$ with $w\in D$ and
$c\in K^\times$.

There is a finite set $F\subset K$ containing
zero such that
\begin{equation}\label{eq:adfinite}
    c t\in F \quad\text{if }t\in T(x,z)
                  \ \text{or }t\in T(ux,z)
                  \qquad(z\in\mathcal B).
\end{equation}
Indeed, for $w'\in D\cup uD$ the orders of its
finite entries take only finitely many patterns,
since the finite unit product is open and the
set is compact. Thus $(w')_f c t$ integral
confines $ct$ to one of finitely many fractional
ideals. The condition $\|w'_\infty ct\|\le2$
bounds all the embeddings uniformly by
compactness. The lattice property gives
finiteness.

Choose a rational basis $b_1,\ldots,b_d$ of
$K$, divided by a common integer so that
every $v\in F$ is an integral combination
$v=\sum_i n_i(v)b_i$. Fix an integer $k\ge1$
with $\sum_i|n_i(v)|\le k$ on $F$.
Choose a prime $\ell>2k$ so large that with
$J=2\lfloor k/2\rfloor+3$,
\begin{equation}\label{eq:adregtol}
      \eta=(16\Phi^2\log_\ell J)^{1/3}
                     \le\min(1/8,\delta^2/B).
\end{equation}
Here $\delta,B$ are as in \eqref{eq:adgain}.

Apply Lemma~\ref{lem:adcharacter} on $D$ to
the $2d$ maps
\[
                 w\longmapsto w b_i,\qquad
                 w\longmapsto u w b_i .
\]
An integer relation would give $A+u A'=0$
with $A,A'\in K$ after canceling the idele
$w$. If $A'\ne0$ this makes $u$ principal,
and otherwise $A=0$. Thus independence of
the basis supplies the hypothesis. Use the construction with
open boxes of radius $1/(4k\ell)$, replacing the cosine
constant there by $\cos^2(\pi/(4k\ell))$ and choosing $n$
accordingly. Only the grid approximation changes. The other
blocks still contribute at most $1/(2\ell)$ by rounding, so the
uniform vector now has coordinate errors at most
$(1/2+1/(4k))/\ell$.

With the family of characters so obtained take
$f_z(\omega)=D_\ell(\psi_\omega(z))$ on all
adeles. On $\mathcal B$ use the marking function
\begin{equation}\label{eq:adytest}
        Y(z)=
         \begin{cases}
             Y_{f_z}&\text{if }\|z_\infty\|\le1/2,\\
             W&\text{otherwise}.
         \end{cases}
\end{equation}
The ranks and support in \eqref{eq:adreg}
give \eqref{eq:adunmarked} and the support
and neutrality conditions. There is a common
integer level $b$ for all the characters at
finite integral arguments. Indeed only finitely
many places occur. For each such $v$ choose $j_v\ge0$
so every local summand at $v$ kills $\varpi_v^{j_v}\mathcal O_v$.
Take $b=\prod_p p^{e_p}$ over the underlying rational primes,
with $e_p=\max_{v\mid p}\lceil j_v/v(p)\rceil$ using normalized
integer valuations and $j_v=0$ at unused places. Then
$b\mathcal O_v$ lies in every required kernel. At each residue
the values $f_z(\omega)$ are roundings of affine linear
forms modulo $\ell$. On the bounded box the
nonconstant ones have only finitely many
possible jump hyperplanes and constant ones
give no jumps. Thus $Y$ is a step function
satisfying \eqref{eq:adjump}, including the
possible jump at radius $1/2$.

For fixed $w\in D$ write the uniform vector in
\eqref{eq:adcharacter} as $(g_L,g_R)$ in the order of
the two families of $d$ maps. For
$v\in F$ put
\[
                h_v(y)=\sum_i n_i(v)y_i
                         \qquad(y\in\mathbb F_\ell^d).
\]
The functions $h_v$ are distinct linear forms
since $\ell>2k$. We claim, for every $z$, that
\begin{align}
 \operatorname{dist}(Y_{f_{z+wv}},Y_{f_z+h_v(g_L)})
                                    &\le\eta,\label{eq:adleft}\\
 \operatorname{dist}(Y_{f_{z+uwv}},Y_{f_z+h_v(g_R)})
                                    &\le\eta.\label{eq:adright}
\end{align}
In the first case, for each $\omega$,
$\psi_\omega(wv)$ is within $(k/2+1/4)/\ell$ of
$[h_v(g_L(\omega))]_\ell$ by additivity, the refined
\eqref{eq:adcharacter} and $\sum_i|n_i(v)|\le k$.
Rounding at $z$ and $z+wv$ adds at most $1/\ell$.
Thus the least absolute integer representative of
$f_{z+wv}(\omega)-f_z(\omega)-h_v(g_L(\omega))$
has absolute value at most
$\lfloor k/2+5/4\rfloor=\lfloor k/2\rfloor+1$.
There are at most $J$ such residues, so \eqref{eq:adregnear}
applies. Replacing $w b_i$ by $uw b_i$ and $g_L$ by $g_R$
gives the same estimate with the same $\psi_\omega$.

Take $x=wc$ as above and $z\in\mathcal R$.
The actual marks at marked points $t$ are
the first entries of the distances on the
left of \eqref{eq:adleft} or \eqref{eq:adright}
with $v=ct$, by \eqref{eq:adfinite} and
\eqref{eq:adytest}. For two distinct $v,v'$
the difference $(h_v-h_{v'})(g_R)$ is uniform
since the form is nonzero. Hence the two
corresponding second entries in \eqref{eq:adright}
have distance $1/2$ by \eqref{eq:adregfar}.
The two actual marks therefore have distance
at least $1/2-2\eta\ge1/4$.

Use the flags $Q,R$ of Lemma~\ref{lem:adreg}
for $f=f_z$ and the given $g_L,g_R$. They are
the same for every $v$. By \eqref{eq:adregcharge},
\eqref{eq:admeancont} and \eqref{eq:adregtol},
the bounds \eqref{eq:adflagtest} hold with
loss at most $\sqrt{B\eta}\le\delta$.
Indeed the reference means are at least $\Phi$ on the left
and exactly zero on the right. The two squared norms are
$d+1$ and $d$, and the sum of the flags is $B(b_{f_z})$
of standard normal law. Thus Proposition~\ref{prop:adsepcrit}
applies for every $m\ge\max(L,2\sqrt B/G)$, independently of
the level $b$ and the choices of representatives.
\end{proof}

\begin{cor}\label{cor:r19_separate}
In the system of Theorem~\ref{th:allactions} there are
$c>0$ and an integer $g\ge1$ depending only on $K$ with
the following property. For each norm-one $u$ with $[u]\ne1$
there exist a marking function $Y$ and $\epsilon_u>0$
such that for every sufficiently large multiple $m$ of $g$
and all $|x|<\epsilon_u$,
\[
                 \mathfrak d_0(P_m(ux),P_m(x))\ge c.
\]
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:adapart} using Theorem~\ref{th:adtest}.
In fact any $0<c<(1-2^{-d})c_0$ fixed in terms of $K$
works. In the proof of Theorem~\ref{th:adapart} we may fix
$g$ with $4C_1/g\le (1-2^{-d})c_0-c$ before choosing $u$.
The interval in \eqref{eq:adtw} is then also independent of $u$. The marking function and the finite set of
excluded places may depend on $u$, so the resulting
norm threshold may also depend on $u$.
\end{proof}

\section{A theta map on the idele class group}
\label{sec:thetamap}

\sectionopening{In this section, we realize the mean distances
of Section~\ref{sec:advalues} by subspaces of $W$. First
we treat finitely many tuples of step functions in
Corollary~\ref{cor:thetasample}. Then Theorem~\ref{th:theta}
gives a theta map on the whole idele class group for each
member of a prescribed countable family of marking functions.
We use these maps in Section~\ref{sec:adfaithful}.}

We retain Hypothesis~\ref{hyp:bitprice} for the realization
in Theorem~\ref{th:allactions} and its rescaling in
Theorem~\ref{th:stretchexact}.

\subsection{Averaging subspaces at a common site}\label{sec:r20_averaging}
\sectionopening{In this subsection, we prove the exact averaging identities
of Lemma~\ref{lem:thetaavg}. Rational approximation of
the probabilities then gives Corollary~\ref{cor:thetasample},
with the same error bound at every divisor.}

\begin{lem}\label{lem:thetaavg}
In either system of Theorem~\ref{th:allactions}
or Theorem~\ref{th:stretchexact}, for every
integer $l\ge1$ there is a map $F_l$ from
tuples of $l$ specified subspaces of $W$ to
one such subspace with
\begin{align}
        H(F_l(X))&=\frac1l\sum_{i=1}^l H(X_i)
                   &&\text{if all }H(X_i)<\infty,\label{eq:thetaavght}\\
 d_A(F_l(X),F_l(Y))&=\frac1l\sum_{i=1}^l d_A(X_i,Y_i)
                       &&\text{for all }X,Y .\label{eq:thetaavgdist}
\end{align}
The assertions hold also in the $K$ normalization.
The second assertion includes $A=0$ and every
effective $A$ of positive degree.
\end{lem}

\begin{proof}
Fix a site $o$ for the matrix units
$E_{ij}$, $1\le i,j\le l$, of
\S\ref{sec:prodslopes}. These still have weak
bound zero at the stretched scale by their
constant slices. Put $U=E_{11}W$. It is neutral
of rank $1/l$. The maps
\[
          (u_i)\longmapsto\sum_i E_{i1}u_i,
            \qquad w\longmapsto(E_{1i}w)_i
\]
are inverse on $U^l$ and $W$, respectively.

First move the subspaces off $o$. Fix an injection
$\iota:\Omega\to\Omega\setminus\{o\}$. For
each specified $Z$ choose a countable support
and move it according to $\iota$ by a permutation.
Write $\widetilde Z$ for the result. This move
can be realized on any two subspaces by one
permutation. Indeed extend the prescription
on the union of their supports to a bijection
of sites, possible since both complements have
the cardinality of $\Omega$. Two permutations
agreeing on a support give the same image.
Thus the move preserves all heights and all
$d_A$ by invariance.

Form $\prod_i(\widetilde X_i\cap U)$ and use
the first of the displayed maps to define
$F_l(X)$. The intersection is the product
$\widetilde X_i\boxtimes U$ in arity one.
By \eqref{eq:sloproduct} at zero twists and
neutrality of $U$, its height for $H(X_i)<\infty$
is $H(X_i)/l$. By Corollary~\ref{cor:redmixed}
the distances shrink by the same factor
$1/l$ under intersection with $U$. For $A=0$
this follows from \eqref{eq:condrank} applied
also to the intersection of the two subspaces.
Heights and distances add over the product.

Write $S:U^l\to W$ for the summation map and $T$ for
its inverse. For any specified $V\subseteq U^l$ we have
$r(SV)=r(V)$ by the rank formula for a map with zero
kernel. Moreover $S(V\cap V')=SV\cap SV'$ by injectivity.
Thus the preceding computation already gives
\eqref{eq:thetaavgdist} at $A=0$ without a height restriction.
For finite-height $V$, at any common twist $D$, the kernel
inequality of Theorem~\ref{th:infinitesites} gives
\[
 \deg_{(D,\ldots,D)}V\le\deg_D(SV)
      \le\deg_{(D,\ldots,D)}T(SV)=\deg_{(D,\ldots,D)}V.
\]
Indeed both matrices have weak bound zero and their
restrictions have zero kernel. They therefore preserve heights.
The length for addition in \eqref{eq:divdist} is also
preserved: apply the same
maps simultaneously on the two summands at
twist zero and on their sum at twist $-A$.
On the graph of addition these give inverse
maps, preserving degree at these twists and
also at all zero twists. Subtract to get
volume equality in \eqref{eq:divlength}.

This proves both identities for tuples of finite height.
For arbitrary tuples approximate each subspace in rank
by ones of finite height. All the operations
used in $F_l$ are rank continuous, including
the initial move by the simultaneous permutation
property. More directly, the identity at $A=0$ makes
$F_l$ an isometry for the mean rank distance.
Equation~\eqref{eq:divdistbound}
gives continuity of all distances in question.
\end{proof}

\begin{cor}\label{cor:thetasample}
For finitely many tuples $Q^\alpha=(Q^\alpha_i)_{i<m}$
of step functions with finite-height values,
and $\epsilon>0$, one can find subspaces
$Z^\alpha\subseteq W$ such that
\begin{align*}
  \left|H_K(Z^\alpha)-
       \int_{\mathcal B}\frac1m\sum_{i<m}H_K(Q^\alpha_i(z))\,d\mu(z)
                    \right|&\le\epsilon,\\
  \left|d_A(Z^\alpha,Z^\beta)
          -\mathfrak d_A(Q^\alpha,Q^\beta)\right|&\le\epsilon
\end{align*}
simultaneously for all pairs and all $A$ as
in Lemma~\ref{lem:thetaavg}.
\end{cor}
\begin{proof}
Partition $\mathcal B\times\{0,\ldots,m-1\}$
by the joint values of the tuples. Give the
second factor uniform probability. This finite partition can
be computed at a common multiple of all residue levels.
Refining that level leaves each joint probability unchanged,
since every residue splits into equally many residues of
equal mass. Write $p_1,\ldots,p_N$ for the positive probabilities
and $H_{\max}$ for the largest height in the $K$ normalization.

Choose any integer $l\ge1$ with $4l\epsilon\ge
N\max(1,H_{\max})$. Write $lp_j=b_j+t_j$ with $b_j$ integral
and $0\le t_j<1$. Increase $b_j$ by one at the
$r=\sum_j t_j=l-\sum_j b_j$ largest remainders, breaking ties
arbitrarily, and call the resulting integers $n_j$. Their sum
is $l$. The selected remainders sum to at least $r^2/N$
since their average is at least the overall average when
$r>0$. Consequently
\[
 \sum_j(n_j/l-p_j)_+\le \frac{r(N-r)}{Nl}\le\frac{N}{4l}.
\]
The negative mass has the same size. Thus the error in
averaging any function on the parts is bounded by its
oscillation times $N/(4l)$, by subtracting its minimum.

For each $\alpha$ repeat its value on part $j$ exactly $n_j$
times in the same order for all $\alpha$, and apply $F_l$.
By \eqref{eq:thetaavght} and \eqref{eq:thetaavgdist} the
resulting heights and distances are precisely the rounded
averages. Their respective oscillations on the parts are at
most $H_{\max}$ and $1$ by nonnegativity of height and
\eqref{eq:divdistbound}. The rounding is independent of $A$.
\end{proof}

\subsection{The simultaneous choice of scales}\label{sec:r20_scales}
\sectionopening{In this subsection, we construct all the maps of
Theorem~\ref{th:theta} with a common sequence of scales.
The uniform estimate in \eqref{eq:thetastage} allows us
to take divisors depending on the index when passing
to \eqref{eq:thetalimit}.}

For a marking function $Y$ of level $b$, call a map
$A:C_K\to\{\text{specified subspaces of }W\}$
in the stretched system a \emph{theta map}
at this level if
\begin{enumerate}
\item it is invariant by $U(b)$ and uniformly
continuous in rank distance, in the sense that
\[
  \lim_{u\to1}\ \sup_{x\in C_K}
          \operatorname{dist}(A(xu),A(x))=0 ,
\]
\item for constants $C_2,C_3$ it satisfies
\begin{equation}\label{eq:thetaheight}
                        H_K(A(x))\le C_2 e^{\lambda(x)},
\end{equation}
and for each $t>0$ and all but finitely many
finite places $v$,
\begin{equation}\label{eq:thetared}
 \begin{split}
        d_D(A(x[\pi_v]^l),A(x))&\le C_3 t,
           \qquad D=t e^{\lambda(x)}\log q_v\,\widehat{\Delta_{K,v}}\\
        &\hspace{15mm}(x\in C_K,\ l\in\Z_{\ge0}).
 \end{split}
\end{equation}
\end{enumerate}
Use the degree-$1$ normalization on
$\widehat{\Delta_{K,v}}$ for this field.
The prime exception in \eqref{eq:thetared} may
depend on $t$ and the map, and is independent
of $x,l$.

\begin{thm}\label{th:theta}
Fix a system of Theorem~\ref{th:allactions} before
rescaling and use it at every index. For any countable
family of pairs $(K,Y)$ of number fields and marking
functions in this system, there are positive
integer thresholds $E_j$ such that every
choice $e_j\ge E_j$ in Theorem~\ref{th:stretchexact}
gives, simultaneously, theta maps $A_Y$ at
the respective levels with
\[
                      C_2=d_K R_*/2,\qquad C_3=C_1
\]
in \eqref{eq:thetaheight}--\eqref{eq:thetared}.
If $Y$ has been chosen for $u$ as in
Theorem~\ref{th:adapart}, then
\begin{equation}\label{eq:thetaapart}
         \operatorname{dist}(A_Y([u]),A_Y(1))\ge c.
\end{equation}
Moreover, for this same marking function the inequality
with $c/2$ holds on an open neighborhood of
$[u]$ chosen independently of the other pairs
and of the eventual choice of scales and ultrafilter.
\end{thm}

\begin{proof}
Use $m_j=j!$ and enumerate the pairs. At index $j$
take the first $j$ pairs, or all of them if fewer.
For each such pair and each positive
integer $g\le j$, $g\mid m_j$, use the last
assertion of Proposition~\ref{prop:adcong}
at $m=m_j$. Take $0<\sigma_j\le1$ small enough
that all these finitely many conclusions apply
to every idele of norm $\le\sigma_j$ in the
respective fields. The prime exceptions of
each conclusion still depend only on $K,Y,g$.
Decrease $\sigma_j$ further to be at most the thresholds
$\theta$ in Corollary~\ref{cor:adequi} for tolerance $1/j$
for these same finitely many pairs.
Choose $E_j$ with $j m_j/E_j\le\sigma_j$.
Thus $e_j\ge E_j$ gives
\[
               m_j/e_j\longrightarrow 0,\qquad
                  j m_j/e_j\le\sigma_j .
\]

Fix one pair $(K,Y)$ with level $b$. For each
$j$ let $w_j$ be the idele with all finite
entries one and constant positive real infinite
entries $(m_j/e_j)^{1/d}$. Thus $|w_j|=m_j/e_j$.
We first construct finite-range maps
$Z_j$ on $C_K$ into the original system.
For fixed ideles $x,x'$ write
\[
      M_j(A;x,x')=
         \mathfrak d_A(P_{m_j}(xw_j),P_{m_j}(x'w_j)).
\]
We require, for every such pair,
\begin{equation}\label{eq:thetastage}
 \begin{split}
 \limsup_j H_K(Z_j([x]))/e_j&\le dR_*/(2|x|),\\
 \sup_A\big|d_A(Z_j([x]),Z_j([x']))
          - M_j(A;x,x')\big|&\longrightarrow 0 .
 \end{split}
\end{equation}
The supremum includes zero and all effective
divisors of positive degree in the original
system.

Indeed in $C_K/U(b)$ the subsets
$1/j\le |x|\le j$ are compact and this group
has a countable basis at one by the torus
description of \S\ref{sec:boundedprime}.
Take a decreasing symmetric open neighborhood basis there.
At stage $j$ after inclusion of the pair, shrink its $j$th
member so its inverse image lies in the neighborhood for
tolerance $1/j$ just used and $|\lambda|<1/j$ there.
This is possible since $U(b)$ is compact and contained in
the interior of that neighborhood. Indeed finitely many
translates of identity neighborhoods cover $U(b)$ with
their doubles still inside the interior, so multiplying
$U(b)$ by the intersection of these identity neighborhoods
stays inside it. For each $j$ choose a finite cover of the
indicated compact set by translates of the resulting
neighborhood centered in the set. Lift one center for each
translate to an idele, and at each class in
the set choose the center of a translate
containing its image, using the identity
outside the set. This defines a finite-range
function $r_j$ of the class with
\[
          [r_j([x])/x]\longrightarrow1\pmod{U(b)},
               \qquad |r_j([x])|\longrightarrow |x|
\]
for each fixed $x$.

For each idele $r$ in this finite range with
$|r w_j|\le1$ take the tuple $Q^r$ given by
Proposition~\ref{prop:adlow} at $r w_j$, $m_j$.
For the other centers take the zero tuple.
Apply Corollary~\ref{cor:thetasample} to all
these tuples with error $1/j$, and set $Z_j([x])=Z^r$
for $r=r_j([x])$.
For every $x$ in the indicated range after inclusion,
$|r w_j|,|x w_j|\le\sigma_j$ and $|x|/|r|\le e^{1/j}$, so
\[
        H_K(Z_j([x]))\le
               \frac{dR_*(m_j-1)e_j}{2|r|m_j}+\frac1j ,
\]
proving the first part of \eqref{eq:thetastage}.
In the same range \eqref{eq:adlow} and \eqref{eq:advalcont}
give
\[
 \mathfrak d_0(Q^r,P_{m_j}(xw_j))
 \le 3/m_j+1/j+4/m_j .
\]
All distances after reduction are bounded by rank distance.
Thus for $1/j\le |x|,|x'|\le j$ the triangle inequality
and the single sampling error $1/j$ bound the supremum in
\eqref{eq:thetastage} by $3/j+14/m_j$ uniformly, even
when both representatives vary with $j$.
This proves the second assertion.

Take $A_Y([x])$ to be the class of
$(Z_j([x]))_j$ in the stretched system.
Theorem~\ref{th:stretchexact} and the height
bound of \eqref{eq:thetastage} give membership
and \eqref{eq:thetaheight}. For any fixed
effective divisor $D$ of positive degree in
the original system one has
\begin{equation}\label{eq:thetalimit}
       d_{\widehat D}(A_Y([x]),A_Y([x']))=
             \lim_{\mathcal V} M_j(e_jD;x,x').
\end{equation}
Indeed the graph of addition on the product
on the left is represented by the corresponding
graphs at the indices $j$. Apply \eqref{eq:strvol}
to the twists $(0,-\widehat D)$ on this graph.
In \eqref{eq:divlength}--\eqref{eq:divdist}
the factor $1/e_j$ converts the quotient by
the degree of $\widehat D$ to the quotient
by the original degree of $e_jD$.
Ranks pass to the limit and
\eqref{eq:thetastage} supplies the required
replacement of the distances at index $j$. The
volumes are those of the actual graph
representatives, which need not
minimize height. For $D=0$ the formula holds
by the rank distance alone.

More generally, let $D^*=(D_j)$ be any effective divisor in
\eqref{eq:strdiv} with $a=\partial^*D^*>0$. Then
\[
 d_{D^*}(A_Y([x]),A_Y([x']))=
       \lim_{\mathcal V} M_j(D_j;x,x'),
\]
where we assign zero to the terms with $\partial D_j=0$.
Indeed $\partial D_j/e_j>a/2$ on a member of $\mathcal V$.
There the scaled addition length divided by $\partial D_j/e_j$
is exactly the original quotient $q_{D_j}$.
By \eqref{eq:strvol} the numerator converges along $\mathcal V$
to the stretched length, and the denominator tends to $a$.
Subtracting the two ranks from twice this quotient gives the
claim by the uniform estimate above. The division uses $a>0$.

Taking $D=0$ and using \eqref{eq:advalcont}
gives uniform continuity and invariance under
$U(b)$. Indeed for a given tolerance $\epsilon$
the neighborhood there works for all pairs
$x,x'$ in the sense $[x'/x]\in V$, since for
each fixed $x$ the norm $|x w_j|$ tends to
zero. The same neighborhood therefore works after
taking the limit for all $x$, even though the index
from which the norm bound holds may depend on $x$.
For \eqref{eq:thetaapart} use \eqref{eq:adapart}
with $y=w_j$. Every fixed integer eventually divides
$m_j$, and the norm threshold is independent of $m_j$.
In particular this applies to the marking functions
of Corollary~\ref{cor:r19_separate}.
Apply the same continuity bound with tolerance
$c/2$ to get the stated neighborhood.

Finally fix $t>0$ and choose $g$ with $1/g\le t$.
Use the exceptional places of
Proposition~\ref{prop:adcong} for $g,K,Y$.
At any other $v$, fix $x$ and $l\ge0$ and take
$x'=x\pi_v^l$. For all sufficiently large $j$
the pair $(K,Y)$ and the integer $g$ are included
in the choice of $\sigma_j$, and $|x|\le j$.
Consequently $|xw_j|\le\sigma_j$ and we can
apply \eqref{eq:adcong} with depth
\[
      \frac{t m_j}{|xw_j|}\log q_v\,\Delta_{K,v}
              =e_j\frac{t}{|x|}\log q_v\,\Delta_{K,v}.
\]
Use \eqref{eq:thetalimit} to obtain
\eqref{eq:thetared}. This proves all the claims.
\end{proof}

\section{Degree-one primes on the idele class group}
\label{sec:adangular}

\sectionopening{In this section, we prove the angular distribution
of degree-one primes in Theorem~\ref{th:adangular}. We first
sum smooth weights in each ideal class. We then prove the
nonvanishing needed to apply Lemma~\ref{lem:taub}. The limit
is uniform in the compact coordinate of the translating class.
Corollary~\ref{cor:adwindows} gives the corresponding estimate
on intervals of arbitrary length.}

This section does not use Hypothesis~\ref{hyp:bitprice}.

For an integer $b\ge1$ put
\[
           G_b=C_K/U(b),\qquad A_b=\ker(\lambda|_{G_b}).
\]
Use $G_b=A_b\times\R$ as in
\S\ref{sec:boundedprime}. Write $p_b(x)$ for
the first coordinate of $x\in C_K$ under this
projection. Use uniform probability $d\alpha$
on $A_b$, defined by equal probabilities on
the finitely many cosets of its open connected
torus and ordinary uniform probability in
torus coordinates on each coset. This is
translation invariant. In particular it is
independent of the coordinates and is taken
to the analogous probability by any continuous
surjective homomorphism between these groups.
Indeed, if two invariant probabilities are
given, integrating $f(xy)$ in both orders shows
that the integrals agree for all continuous
$f$. The same argument gives uniqueness on
any compact quotient with the pushed-forward
probability.

\begin{thm}\label{th:adangular}
Let $F$ be continuous of compact support on
$G_b$, with complex values. As $\lambda(z)\to
+\infty$ in $C_K$ one has
\begin{equation}\label{eq:adangular}
   \sum_{f_v=1}\frac{\log q_v}{q_v}
             F\big([\pi_v]z^{-1}\bmod U(b)\big)
       \longrightarrow
           \int_{\R}\int_{A_b}F(\alpha,t)\,d\alpha\,dt .
\end{equation}
In particular the convergence is uniform in
the compact coordinate of $z$. One may change
or discard any fixed finite set of primes.
\end{thm}

\subsection{A smooth partition by units}\label{sec:r20_units}
\sectionopening{In this subsection, we choose representatives prime to $b$
and construct the partition of unity \eqref{eq:adunitpartition}.
It lets us sum over generators of fractional ideals in
Lemma~\ref{lem:adidealsum} with total weight one per unit orbit.}

The ordinary ideal classes of $K$ are finite.
Indeed $C_K$ maps continuously onto the group
of fractional ideals modulo principal ideals,
given the discrete topology, by the finite
orders of the idele entries. The archimedean
factor can vary to achieve norm one, so this
is already the image of the compact kernel
of $\lambda$. In each class take an integral
representative $\mathfrak r$ prime to $b$.
Indeed take an integral ideal $I$ in the inverse class,
clearing denominators if necessary. For each $\mathfrak p\mid b$
choose a nonzero class in $I/\mathfrak p I$, possible since
the index is $N\mathfrak p$ by \eqref{eq:idelecovol}.
Obtain a simultaneous lift $\alpha\in I$ by multiplying the
individual lifts by Chinese remainder idempotents modulo
$\prod_{\mathfrak p\mid b}\mathfrak p$ and adding. For $b=1$
take any nonzero $\alpha\in I$. Then $\mathfrak r=(\alpha)I^{-1}$
is integral and prime to $b$ since $\alpha\notin\mathfrak p I$
at every prescribed prime.

Put $U_\infty^1=\{w\in K_\infty^\times:|w|_*=1\}$
and $\Gamma=\mathcal O^\times$ in this group.
It is a closed discrete subgroup by the additive
lattice property. It has compact quotient.
In fact $U_\infty^1$ maps into $A_1$ with
image the kernel of the ideal class map and
kernel $\Gamma$. The image assertion follows
by removing principal orders and all finite
units. This map is open onto its image, since
one can multiply an open set by all finite
units before taking the quotient. Thus
$U_\infty^1/\Gamma$ is the indicated closed
subgroup of the compact $A_1$.

Choose a nonnegative smooth function $\psi$
of compact support on $U_\infty^1$ with
\begin{equation}\label{eq:adunitpartition}
                \sum_{\epsilon\in\Gamma}
                       \psi(\epsilon w)=1 .
\end{equation}

Write $s=r_1+r_2$. Let $L(w)$ consist of the first $s-1$
entries of $(d_i\log|w_i|)_i$, whose sum before deletion is
zero. This map onto $\R^{s-1}$ has compact inverse images of
compact sets since all moduli then stay bounded above and
away from zero. Thus $\Lambda=L(\Gamma)$ meets bounded sets
in finitely many points. The kernel on $\Gamma$ is finite,
hence consists of roots of unity, and every root of unity
belongs to the kernel. Write $w_K$ for its order. The quotient
$\R^{s-1}/\Lambda$ is compact as a continuous image of
$U_\infty^1/\Gamma$.

Let $P$ consist of points at least as close to zero as to any
other point of $\Lambda$. It is bounded since the images of
expanding open balls cover the compact quotient. Every point
has a nearest lattice point by local finiteness, and ties lie
on countably many bisector hyperplanes. Thus the translates
of $P$ tile up to null sets. Put $\mathcal R_K=\operatorname{vol}(P)$
in these deleted coordinates. For a smooth nonnegative compactly
supported $\rho$ of integral one set
\[
     \psi(w)=w_K^{-1}\int_P\rho(L(w)-y)\,dy .
\]
One can normalize $\exp(-1/(1-|y|^2))$ on the open unit ball,
extended by zero. In dimension zero use mass one and $\rho=1$.
Differentiation under the integral gives smoothness, and the
support lies over the compact set $P+\operatorname{supp}\rho$.
Each lattice vector has $w_K$ unit lifts, so summing over units
cancels the denominator and integrates over all translates of
$P$, proving \eqref{eq:adunitpartition}.

In particular for continuous compactly supported $\phi$ on
$(0,\infty)$ we have
\[
 \int_{K_\infty^\times}\phi(|v|_*)\psi(v/|v|_*^{1/d})\,dv
 =\frac{2^{r_1}\pi^{r_2}\mathcal R_K}{w_K}
                       \int_0^\infty\phi(t)\,dt .
\]
Indeed in variables $y_i=d_i\log|v_i|$ integration over signs
and angles gives $2^{r_1}\pi^{r_2}\exp(\sum_i y_i)\,dy$,
since each complex radius contributes $2\pi r\,dr$.
Replacing the last variable by $\log t=\sum_i y_i$ and
subtracting $(d_i/d)\log t$ from each preceding variable
has absolute Jacobian one. The preceding variables now give
$L(v/t^{1/d})$, in which the convolution integrates to
$\mathcal R_K/w_K$, and $t\,d\log t=dt$.

\subsection{Summation in an ideal class}\label{sec:r20_ideal}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:adidealsum} by
Fourier expansion on a lattice. The three factors of
\eqref{eq:admain} account for the ordinary ideal classes,
the finite residues and the archimedean character.}

Let $\chi$ be a continuous character of $A_b$
into the unit circle. Extend it to $C_K$ by
$p_b$, so it is trivial on the positive scalar
section of length. Denote by $\chi_\infty$
its archimedean restriction and by $\chi_f$
the restriction to $\widehat{\mathcal O}^{\,\times}$.
The latter factors through
$(\mathcal O/b\mathcal O)^\times$ by the
definition of $U(b)$ and the local identifications.
When $b=1$ the latter group is trivial.
The archimedean character is smooth. In local
logarithm and argument coordinates this follows
by taking a continuous argument near the identity.
In a small ball that argument is additive for
small sums, hence linear by rational subdivision
and continuity. Translation gives smoothness
on all components.

For $\mathfrak a$ integral prime to $b$ define
\[
        \chi(\mathfrak a)=\chi([\pi_{\mathfrak a}]),\qquad
        \pi_{\mathfrak a}=\prod_v\pi_v^{\operatorname{ord}_v
                                               \mathfrak a}.
\]
The units off $b$ are invisible, so the
definition is independent of the local
uniformizers.

\begin{lem}\label{lem:adidealsum}
For each smooth function $\phi$ of compact
support in $(0,\infty)$ and every $N>0$,
as $X\to+\infty$ one has
\begin{equation}\label{eq:adidealsum}
    \sum_{(\mathfrak a,b)=1}
        \chi(\mathfrak a)\phi(N\mathfrak a/X)
        = c_{\chi,\phi}X+O_{K,b,\chi,\phi,N}(X^{-N}).
\end{equation}
Here and below the sum is over nonzero integral
ideals. Writing $h_K$ for the ordinary class number, we have
\[
 c_{\chi,\phi}=\mathbf 1_{\chi=1}
 \frac{2^{r_1}(2\pi)^{r_2}h_K\mathcal R_K}
 {w_K\sqrt{|\operatorname{disc}K|}}
 \prod_{v\mid b}(1-q_v^{-1})\int_0^\infty\phi(t)\,dt .
\]
In particular it is positive for $\chi=1$ and nonnegative
nonzero $\phi$. For each integer $k>d$ the remainder is also
\[
 O_{K,\phi,\chi_\infty,k}\big(X(b/X^{1/d})^k\big),
\]
uniformly in $b$ and the finite character with fixed
archimedean restriction.
\end{lem}

\begin{proof}
Use a class representative $\mathfrak r$
as above. In this class write
$\mathfrak a=\alpha\mathfrak r$. The parameters
are nonzero $\alpha\in\mathfrak r^{-1}$ with
unit residue modulo $b$, taken up to multiplication
by $\Gamma$. The residue map on
$\mathfrak r^{-1}$ is given by reduction at the places above
$b$, where $\mathfrak r^{-1}$ is locally the unit ideal.
Its kernel is $b\mathfrak r^{-1}$ since the valuations elsewhere
are unchanged by multiplication by $b$. It is onto since
$\mathcal O\subseteq\mathfrak r^{-1}$. We have
\[
   N\mathfrak a=|\alpha_\infty|_* N\mathfrak r,
   \qquad
   \chi(\mathfrak a)=\chi(\mathfrak r)
             \chi_\infty(\alpha_\infty)^{-1}
             \chi_f(\alpha\bmod b)^{-1}.
\]
Indeed $\alpha\pi_{\mathfrak r}/\pi_{\mathfrak a}$
has unit finite entries, equal to $\alpha$
at the places over $b$, and the principal
idele $\alpha$ is invisible.

For $v\in K_\infty^\times$ put
$\widetilde v=v/|v|_*^{1/d}$ and
\[
             f(v)=\chi_\infty(v)^{-1}\,
                      \phi(|v|_*)\psi(\widetilde v).
\]
It extends by zero to a smooth compactly
supported function on the real vector space
$K_\infty$. Indeed its support stays in the
product of a compact subset of $U_\infty^1$
and a compact interval of positive dilations.
By \eqref{eq:adunitpartition} the class
contribution equals
\begin{equation}\label{eq:adlatticesum}
     \chi(\mathfrak r)
       \sum_{\tau\in(\mathcal O/b\mathcal O)^\times}
           \chi_f(\tau)^{-1}
       \sum_{\alpha\in\tau+b\mathfrak r^{-1}}
                     f(\alpha_\infty/T),\qquad
                 T=(X/N\mathfrak r)^{1/d}.
\end{equation}
We use any integral lift of $\tau$.
Each unit orbit has been counted with weight
one since the product of the character factors
is unchanged on the orbit and the dilation is
invisible to $\chi_\infty$. The value at zero
vanishes.

For a fixed full lattice $\Lambda$ of covolume
$D_0$ in $\R^d$ and any translate $y+\Lambda$,
\[
       \sum_{z\in y+\Lambda} f(z/T)
          = \frac{T^d}{D_0}\int f(v)\,dv+O_{f,\Lambda,M}(T^{-M})
                  \qquad(M>0).
\]
To prove it, periodize
$f(\cdot/T)$ over the lattice. Its Fourier
coefficient at $\xi$ in the dual lattice
$\{\xi:\xi\cdot\Lambda\subset\Z\}$ equals
\[
          \frac{T^d}{D_0}\int f(v)\ee(-T\xi\cdot v)\,dv
\]
by integration over a fundamental parallelepiped.

Integrating by parts $k>M+d$ times in a
largest coordinate of $\xi\ne0$ bounds the
absolute value by $O(T^d(T|\xi|)^{-k})$.
This sums to $O(T^{-M})$ by using a basis
to compare the dual lattice with $\Z^d$.
The series equals the periodization. After
a linear change to the unit torus, convolution
with products of the kernels
$m^{-1}|\sum_{j=0}^{m-1}\ee(jt)|^2$ converges
uniformly to every continuous function, since
the factors have integral one and vanish
uniformly in the limit outside any neighborhood
of zero. Thus Fourier coefficients determine
such functions. This proves the formula.

By \eqref{eq:idelecovol} the lattice in
\eqref{eq:adlatticesum} has covolume
$b^dc_K/N\mathfrak r$. Hence the main term
after summing over classes is
\begin{equation}\label{eq:admain}
          \frac{X}{b^d c_K}
          \left(\sum_{\mathfrak r}\chi(\mathfrak r)\right)
          \left(\sum_\tau\chi_f(\tau)^{-1}\right)
                         \int f(v)\,dv .
\end{equation}
For fixed $b$ take $M>dN$. For uniformity in $b$,
put $\Lambda_{\mathfrak r}=(N\mathfrak r)^{1/d}\mathfrak r^{-1}$.
These lattices have bases given by matrices of bounded norm
and bounded inverse norm in terms of $K$. Indeed fix one
ideal $I$ in each class and write $\mathfrak r=\gamma I$.
Multiplying $\gamma$ by a unit we can arrange
$L(\widetilde{\gamma_\infty})\in P$ by the tiling above.
Then $\Lambda_{\mathfrak r}=\widetilde{\gamma_\infty}^{-1}
(NI)^{1/d}I^{-1}$, and multiplication by this normalized
inverse and its inverse have bounded norms by compactness
of $L^{-1}(P)$. This proves the basis assertion.

The lattice of summation is $b(N\mathfrak r)^{-1/d}
\Lambda_{\mathfrak r}$. Thus the frequencies in the Fourier
integral after dilation by $T$ are $(X^{1/d}/b)\xi$ for
$\xi\in\Lambda_{\mathfrak r}^{\vee}$, the Euclidean dual.
The basis bound gives $\sum_{\xi\ne0}|\xi|^{-k}\ll_{K,k}1$
on this dual for $k>d$. Integrating by parts as above now
bounds the nonconstant contribution for each translate by
$O_{K,\phi,\chi_\infty,k}((X/b^d)(b/X^{1/d})^k)$.
There are at most $h_K b^d$ translates with weights of
modulus one, giving the stated uniform bound.
If $\chi_f$ is nontrivial, the finite sum over
$\tau$ vanishes by translation. Otherwise
$\chi_\infty$ is trivial on $\Gamma$, by the
principal idele identity.

In this latter case let $w\in U_\infty^1$.
The integral of $f$ is unchanged on replacing
$\psi(\widetilde v)$ by $\psi(w\widetilde v)$.
Indeed insert $\sum_{\epsilon\in\Gamma}
\psi(\epsilon w\widetilde v)=1$, then in
each term change variables $v\mapsto\epsilon v$.
The Jacobian has absolute value one, both
character and radial factor are unchanged,
and the remaining translates of
$\psi(\widetilde v)$ sum to one. Only finitely
many terms occur on the relevant compact sets.
But by changing variables $v\mapsto wv$, the
new integral equals $\chi_\infty(w)$ times
the original integral. Thus the original
vanishes unless $\chi_\infty$ is trivial on
$U_\infty^1$, in which case it is trivial
everywhere since it is trivial on the positive
scalar section.

When both local restrictions are trivial,
$\chi$ factors through the ordinary class
group since principal ideles, finite units and
the archimedean group are in its kernel.
A nontrivial character now gives zero in the
sum over $\mathfrak r$, again by translation.
For $\chi=1$ the first sum in \eqref{eq:admain} is $h_K$.
In the second, the proportion of units modulo $b$ is
$\prod_{v\mid b}(1-q_v^{-1})$ by the Chinese remainder theorem,
since at each prime power the nonunits are the kernel of
reduction to the residue field. Substitution of the integral
from \S\ref{sec:r20_units} and $c_K$ from \eqref{eq:idelecovol}
gives the displayed coefficient, also for $b=1$ by the empty
product convention.
\end{proof}

\subsection{The boundary of the Euler product}\label{sec:r20_boundary}
\sectionopening{In this subsection, we deduce meromorphic continuation
from Lemma~\ref{lem:adidealsum}. The positivity argument
in Lemma~\ref{lem:adboundary} treats separately a possible
zero at one for a nontrivial quadratic character.}

For $\Re s>1$ set
\[
        L_b(s,\chi)=\sum_{(\mathfrak a,b)=1}
                \frac{\chi(\mathfrak a)}{(N\mathfrak a)^s}
             =\prod_{v\nmid b}\big(1-\chi([\pi_v])q_v^{-s}\big)^{-1},
        \qquad Z_b(s)=L_b(s,1).
\]
Both expressions converge absolutely by
comparison with $\zeta(\Re s)^d$, since at
most $d$ places lie over any rational prime.
The equality follows by ideal factorization.

\begin{lem}\label{lem:adboundary}
These functions are entire except for a simple
pole of $Z_b$ at one with residue
\[
 \kappa_{K,b}=
 \frac{2^{r_1}(2\pi)^{r_2}h_K\mathcal R_K}
      {w_K\sqrt{|\operatorname{disc}K|}}\prod_{v\mid b}(1-q_v^{-1}).
\]
They have no zeros on $\Re s=1$, and $L_b(1,\chi)>0$
for every nontrivial quadratic $\chi$. Thus
\[
 -\frac{L_b'}{L_b}(s,\chi)-\frac{\mathbf1_{\chi=1}}{s-1}
\]
extends holomorphically across each point of this line.
\end{lem}

\begin{proof}
For $\Re s>1$ integrate the left side of
\eqref{eq:adidealsum} against $X^{-s}dX/X$ on
the positive real line. The result is
\[
        L_b(s,\chi)\int_0^\infty\phi(t)t^s\,\frac{dt}t
\]
by $t=N\mathfrak a/X$ and absolute convergence.
Before integration the sum vanishes for small
$X$. Subtract $c_{\chi,\phi} X$ for $X\ge1$.
On a strip $|\Re s|\le B$ the $j$th differentiated integrand
of the remainder on $X\ge1$ is bounded, relative to $dX/X$,
by a constant times $X^{-2}(\log X)^j$, taking $N=B+2$
in \eqref{eq:adidealsum}. The part below one is supported
away from zero and is bounded there by a finite sum.
Thus the remainder has an entire transform. The subtracted
term contributes $c_{\chi,\phi}/(s-1)$.
At any prescribed point one can make the
Mellin integral of $\phi$ nonzero there, by
taking a nonnegative nonzero smooth function
supported sufficiently near $1$ that $t^s$
has positive real part on its support.
Division gives the asserted continuation,
since the cross-products for any two choices
agree first for $\Re s>1$ and hence everywhere.
At one the Mellin integral equals $\int_0^\infty\phi(t)\,dt$.
For a nonnegative nonzero test function this is positive,
and dividing the coefficient in Lemma~\ref{lem:adidealsum}
by this integral gives exactly $\kappa_{K,b}>0$.

For real $\sigma>1,\tau\in\R$ the inequality
$3+4\cos t+\cos(2t)=2(1+\cos t)^2\ge0$ in
the logarithms of the Euler products gives
\[
      Z_b(\sigma)^3
      |L_b(\sigma+i\tau,\chi)|^4
      |L_b(\sigma+2i\tau,\chi^2)|\ge1 .
\]
Indeed for each power $j$ take $t$ an argument
of $(\chi([\pi_v])q_v^{-i\tau})^j$ and multiply
by $q_v^{-j\sigma}/j$. The same places are omitted in all
three products even if $\chi^2$ has smaller conductor.
For a zero of order $r\ge1$ at $1+i\tau$ the product is
$O((\sigma-1)^{4r-3})$ as $\sigma\downarrow1$ unless the
last factor has a pole, contradicting the lower bound
in the absence of such a pole. This leaves $\tau=0$ and a nontrivial
quadratic $\chi$.

In that case a zero at one would make
$Z_b(s)L_b(s,\chi)$ entire. Its Dirichlet
coefficients $a_n$ are nonnegative, since
the local factors of the product are
$(1-q_v^{-s})^{-2}$ or $(1-q_v^{-2s})^{-1}$.
In both cases every even power has coefficient at least one.
Thus $a_n$ dominates the number of ideals prime to $b$
whose squared norm is $n$, by multiplying the local series
and grouping by norm. The Taylor series of the supposed
entire product at $2$, evaluated at $1/2$, would give a
finite value for
\[
 \sum_{j\ge0}\sum_{n\ge1}\frac{a_n}{n^2}
       \frac{((3/2)\log n)^j}{j!}
 =\sum_{n\ge1}\frac{a_n}{\sqrt n}
 \ \ge\sum_{(\mathfrak a,b)=1}\frac1{N\mathfrak a}=\infty .
\]
Indeed the last sum dominates $Z_b(\sigma)$ for all real
$\sigma>1$, which is unbounded by the pole already proved.
Differentiation at $2$ is justified by absolute convergence
strictly to its left, and the interchange uses nonnegativity.
This contradiction excludes the zero. Each quadratic Euler
factor is positive on the real axis to the right of one,
so continuity and nonvanishing give strict positivity at one.
Finally, near one write $Z_b(s)=(s-1)^{-1}u(s)$ with
$u(1)=\kappa_{K,b}$. The regular part of its negative
logarithmic derivative is $-u'/u$, proving the last claim.
\end{proof}

\subsection{Translated prime sums}\label{sec:r20_primes}
\sectionopening{In this subsection, we apply Lemma~\ref{lem:taub} to
\eqref{eq:adprimelaplace} and prove Theorem~\ref{th:adangular}.
After deriving Corollary~\ref{cor:adwindows}, we extend
the limit to the quotients used in
Section~\ref{sec:adfaithful}.}

\begin{proof}[Proof of Theorem~\ref{th:adangular}]
First restrict to $v\nmid b$. Put
\[
        \nu_\chi=\sum_{\substack{f_v=1\\v\nmid b}}
                \frac{\log q_v}{q_v}\chi([\pi_v])\,
                         \delta_{\log q_v},
\]
with $\delta_t$ denoting a unit point mass at
$t$. For $\Re s>1$ the logarithmic derivative
gives
\begin{equation}\label{eq:adprimelaplace}
       \int e^{-(s-1)y}\,d\nu_\chi(y)
             =-\frac{L_b'}{L_b}(s,\chi)-E(s),
\end{equation}
where $E(s)$ is holomorphic for $\Re s>1/2$.
Indeed the omitted terms are
\[
 E(s)=\sum_{\substack{v\nmid b,\ j\ge1\\ jf_v\ge2}}
           \chi([\pi_v])^j(\log q_v) q_v^{-js}.
\]
For $\Re s\ge\sigma>1/2$ the terms over a rational prime
$p$ have sum of absolute values at most
\[
 \sum_{v\mid p} f_v\log p\,
       \frac{p^{-2\sigma}}{1-p^{-\sigma}}
 \le \frac{d\log p}{(1-2^{-\sigma})p^{2\sigma}} .
\]
Here $jf_v\ge2$ supplies the first power $p^{-2\sigma}$
and each further term multiplies the bound by at most $p^{-\sigma}$.
We used $\sum_{v\mid p}f_v\le d$ since the sum weighted
by ramification indices equals $d$. The resulting series
converges locally uniformly.
Thus the Laplace transform at $z=s-1$ extends across
every point of $\Re z=0$ after subtraction of
$\mathbf1_{\chi=1}/z$ by Lemma~\ref{lem:adboundary}.

The measures are supported on $[0,\infty)$ and their
Laplace transforms converge absolutely for $\Re z>0$.
By Lemma~\ref{lem:taub} applied to $\nu_1$ we have
$\nu_1([T,T+l))\to l$ for every fixed $l>0$.
Since $|\nu_\chi|\le\nu_1$, the variation hypothesis
of that lemma holds with constant one for $\nu_\chi$.
A second application gives the interval limit with
coefficient $\mathbf1_{\chi=1}$. For every continuous
compactly supported $f$ on $\R$ we obtain
\begin{equation}\label{eq:adangtest}
        \int f(y-T)\,d\nu_\chi(y)
                  \longrightarrow\mathbf1_{\chi=1}
                       \int_\R f(t)\,dt\qquad(T\to+\infty).
\end{equation}

Indeed approximate $f$ uniformly by step functions on
a fixed compact interval containing its support in its
interior. The positive case gives a uniform bound on
the mass of the translated interval. For
$F(\alpha,t)=\chi(\alpha) f(t)$ this proves
\eqref{eq:adangular} by taking $T=\lambda(z)$
and multiplying by $\chi(z)^{-1}$. Indeed a
nontrivial character has integral zero by
translation, and the multiplier has modulus
one.

To approximate an arbitrary $F$, given a small
open identity neighborhood $V$ in $A_b$, write $A_0$ for
the identity component and $h=[A_b:A_0]$. Use the polynomial
$B$ from the proof of Lemma~\ref{lem:idelechar} with the
component restriction
\[
 K_n=\frac{\mathbf1_{A_0}B^n}
 {h^{-1}(4^{-n}\binom{2n}{n})^{d-1}} .
\]
The denominator is the integral of the numerator by integration
on the torus $A_0$, and $\mathbf1_{A_0}$ is itself a finite
sum of characters as proved there. The restriction matters
since $B$ can equal one on other components. Thus $K_n$ is
nonnegative of integral one, and its mass outside $V$ is at
most $h(2n+1)^{d-1}c^n$ with $0\le c<1$ bounding $B$ on
$A_0\setminus V$. For $d=1$ this gives exactly the normalized
point mass at the identity as a density on the finite group.
Convolve $F$ with $K_n$ in the compact variable.
Taking $V$ small and then $n$ large gives
uniform approximation by continuity on the
compact range of support. These convolutions
are finite sums of the preceding type with
support in a common compact interval in the
second variable, by expansion of the polynomial
and translation of the angular integral.
The same translated interval mass bound controls
the error in the translated sums uniformly.
Each fixed omitted place eventually misses
the support. This proves the theorem.
\end{proof}

\begin{cor}\label{cor:adwindows}
For every $\epsilon>0$ and all sufficiently
large real $L$, uniformly for $w\ge0$,
\begin{equation}\label{eq:adwindows}
    \left|\sum_{\substack{L<\log q_v\le L+w\\ f_v=1}}
            \frac{\log q_v}{q_v}-w\right|
                       \le\epsilon(w+1).
\end{equation}
More generally, fix a Borel set $E\subset A_b$ with boundary
of measure zero. Restricting the sum to
$p_b([\pi_v])\in\alpha E$ and replacing $w$ in the main term
by $w\operatorname{vol}(E)$ gives the same error bound
uniformly in $\alpha\in A_b$ and $w\ge0$, with threshold
allowed to depend on $E,b$. In particular degree-one primes
occur in $(X,cX]$ in norm for all sufficiently large $X$
and every fixed $c>1$.
\end{cor}

\begin{proof}
Take $z$ with coordinates $(\alpha,L)$ in $G_b$ and test
against $\mathbf1_E\mathbf1_{(0,w]}$ for fixed $w>0$.
Sandwich the second factor between nonnegative continuous
piecewise linear cutoffs with arbitrarily small integral gap.
For the first factor use the continuous bounds
$\min(1,n\,\operatorname{dist}(\cdot,E^c))$ and
$\max(0,1-n\,\operatorname{dist}(\cdot,E))$ in a compatible
metric, taking constant bounds for the empty or full set.
Their integrals converge to the same value by the boundary
condition. Thus \eqref{eq:adangular} gives convergence to
$w\operatorname{vol}(E)$ uniformly in $\alpha$, including
the original assertion for $E=A_b$. The sum vanishes for
$w=0$. On $0\le w\le1$
monotonicity and a finite mesh make the error
uniformly at most $\epsilon$, by using mesh
size smaller than $\epsilon/2$ and error
$\epsilon/2$ at its endpoints. Split a longer
interval into successive unit intervals and
a final interval of length less than one.
For the existence assertion use $w=\log c$
and $\epsilon<w/(w+1)$.
\end{proof}

Theorem~\ref{th:adangular} extends also to
$F$ continuous of compact support on the whole
of $C_K$, with the following integral convention.
On $U(1)$ average first functions constant on
cosets of $U(b)$, using the uniform measure on
the finite quotient. These averages are
consistent under divisibility by equal fiber
sizes and extend by uniform approximation to
all continuous functions, since the subgroups
$U(b)$ form a neighborhood basis in $U(1)$.
Indeed the original finite unit product embeds
in $C_K$ by compactness and the fact that a
principal idele equal to one at infinity is
one. The same construction works for averages
over $U(b)$ using levels divisible by $b$.

Average $F$ over translates by $U(j!)$.
This produces a continuous function on
$G_{j!}$ converging uniformly to $F$ on
pullback, since the support lies in a fixed
compact interval of the length and its full
inverse image in $C_K$ is compact. For every
$G_b$-function the integral on the right of
\eqref{eq:adangular} is unchanged on pullback
to a finer level by the probability identity
above. The integrals of the approximants thus
converge, defining the integral of $F$ with
norm-one mass one and length measure $dt$.
Using the same bound on translated compact
intervals gives the corresponding limit.

In particular the assertions pass to quotients
by any closed subgroup of the norm-one classes,
with integral given by pullback, since the
preimage of a compact set is closed with
bounded length and so compact. For a quotient
of $G_b$ they also hold for indicators of
bounded sets with measure-zero boundary.
Indeed the quotient is metrizable, as can be
seen by using a translation-invariant metric
on $A_b$ and minimizing distance over the
compact subgroup, together with ordinary
distance on the real line. To obtain such
a metric one can use flat distance truncated
at one inside the torus cosets and distance
one between distinct cosets. Approximate the
indicator from above by continuous functions
equal to one on the closure and zero outside
shrinking neighborhoods, using distance to
the closure. Use distance to the complement
for lower approximations. Both integrals
converge to the measure of the set by the
boundary hypothesis.

\section{A quotient with faithful translation action}
\label{sec:adfaithful}

\sectionopening{In this section, we use the theta maps of
Theorem~\ref{th:theta} to construct a faithful map on a
quotient of $C_K$ in Theorem~\ref{th:adfaithful}. The
translated prime sums of Theorem~\ref{th:adangular} then
exclude periods of nonzero length in Corollary~\ref{cor:adperiod}.}

We retain Hypothesis~\ref{hyp:bitprice} for the realization
of Theorem~\ref{th:allactions} and its rescaling in
Theorem~\ref{th:stretchexact}. On a group with length $\lambda$
we call a map $A$ \emph{faithful} if $\lambda(u)=0$ and
$A(xu)=A(x)$ for all $x$ imply $u=1$. We prove injectivity separately
in Theorem~\ref{th:trheight}.

\begin{thm}\label{th:adfaithful}
For each number field $K$ and positive integer
$N$ there exist a compact subgroup $S$ of the
norm-one classes, a quotient $q:C_K\to Z=C_K/S$
and a nonconstant, uniformly continuous,
faithful map
\[
         A: Z\longrightarrow
                 \{\text{specified subspaces of }W\}
\]
in the stretched system such that
\begin{enumerate}
 \item For some multiple $b$ of $N$,
 $U(b)\subseteq S\subseteq U(N)$. The group
 $Z$ is the product of the length line with a
 finite extension of a torus. For $K=\Q$ the
 length kernel is finite.
 \item For all $z\in Z$,
 $H_K(A(z))\le(d_K R_*/2)e^{\lambda(z)}$.
 For every $t>0$, all but finitely many $v$
 satisfy, with $p_v=q([\pi_v])$,
 \begin{equation}\label{eq:adfaithful}
      d_{t e^{\lambda(z)}\log q_v\,\widehat{\Delta_{K,v}}}
               (A(zp_v^j),A(z))\le C_1t
                   \quad(z\in Z,\ j\in\Z_{\ge1}).
 \end{equation}
 \item The elements $p_v$ are multiplicatively
 independent and have lengths $\log q_v$.
 The degree-one places satisfy
 \eqref{eq:adangular} with the integral and
 translations on $Z$.
\end{enumerate}

These choices are possible simultaneously in one
stretched system for any countable family of pairs $(K,N)$,
using the divisors of Theorem~\ref{th:stretchexact}.
This includes all number fields inside a fixed algebraic
closure of $\Q$, since the algebraic numbers form a
countable set and each number field has a finite basis.
For fixed $K$ the choices for all levels can be made with
$S_M\subseteq S_N$ whenever $N\mid M$. Writing $Z_N=C_K/S_N$,
the natural maps $Z_M\to Z_N$ then have finite kernel,
preserve the length and carry each prime class to the
corresponding prime class for fixed uniformizers. Moreover
\[
                   C_K\simeq\varprojlim_{N\mid M} Z_N
\]
as topological groups, with levels ordered by divisibility.
\end{thm}

\begin{proof}
In the compact kernel $A_N$ of $G_N$ take an
identity neighborhood $V$ containing no
nontrivial subgroup. Indeed take a box
$(-1/4,1/4)^{d-1}$ in the open torus, modulo
the coordinate lattices in a basis. An element
with a nonzero coordinate in that box has some
multiple outside, by adding it until its absolute
value first reaches $1/4$. This includes the
zero-dimensional case with the singleton box.

Fix a norm-one nonidentity class $u_0$. For
example take $-1$ at one finite place and
one everywhere else. It cannot be principal
since its infinite coordinates would force
the principal element to be one. Consider the
compact set in $C_K$
\[
      E=\{u_0\}\ \cup\
           \{u:\lambda(u)=0,\ p_N(u)\notin V\}.
\]
For each $u\in E$ choose a marking function $Y_u$
by Corollary~\ref{cor:r19_separate}. The choice of a
neighborhood on which it separates classes precedes
the choice of scales. Indeed let $V_u$ be the neighborhood
in Corollary~\ref{cor:adequi} for $Y_u$ and tolerance $c/2$.
By Theorem~\ref{th:theta}, for the maps constructed there
from any family including this function we have
\[
 \operatorname{dist}(A_{Y_u}(w),A_{Y_u}(1))\ge c/2
                      \qquad (w\in uV_u).
\]
Here we may shrink $V_u$ to an open neighborhood.
Take a finite subcover of $E$ by these translates.

Include all positive levels for each field in the family.
Make this finite choice separately at each level, writing
$\mathcal Y_N$ for the list obtained at $N$. Apply
Theorem~\ref{th:theta} once to the resulting countable
family, retaining the same map for each occurrence of a
given marking function at its chosen level. For fixed $(K,N)$
write $Y_1,\ldots,Y_l$ for the concatenation of the lists
$\mathcal Y_a$ for $a\mid N$, including $\mathcal Y_N$ itself.
Since $u_0\in E$, we have $l\ge1$.
With the map of Lemma~\ref{lem:thetaavg} set
\[
 T(x)=F_l\big(A_{Y_1}(x),\ldots,A_{Y_l}(x)\big).
\]
Equations \eqref{eq:thetaavght} and \eqref{eq:thetaavgdist}
preserve the bounds for heights and distances, since
we may take the union of finitely many exceptional sets
of primes for each $t$. Take $b$ to be a common multiple
of $N$ and the levels of $Y_1,\ldots,Y_l$. The map is invariant by
$U(b)$, and for all $u\in E$ at least one term in the
mean of the rank distances is at least $c/2$. Hence
$\operatorname{dist}(T(u),T(1))\ge c/(2l)>0$.

Put
\[
       S=\{u:\lambda(u)=0,\ T(xu)=T(x)
                                   \text{ for all }x\in C_K\}.
\]
This is a closed subgroup by continuity, and
contains $U(b)$. Its image in $A_N$ is contained
in $V$ by construction, so that image is trivial
and $S\subseteq U(N)$. Define $A(q(x))=T(x)$.
This is well defined, faithful by the definition
of $S$, and nonconstant by $u_0$. It is uniformly
continuous since the image of every identity
neighborhood is an identity neighborhood,
and the inequalities descend at once.

The quotient $S/U(b)$ is finite since
$U(N)/U(b)$ is finite. The image of the open
torus in $A_b/(S/U(b))$ is therefore an open
torus. Indeed its description as a quotient
of $\R^{d-1}$ is by a lattice containing the
original lattice with finite index, which
again has a basis by the argument in
Lemma~\ref{lem:idelechar}. This proves the
group assertion.

We can use the sum of an invariant bounded
metric on the compact kernel as above and
ordinary distance on the length line.
This is a translation-invariant proper metric,
making $\lambda$ $1$-Lipschitz and the real
section isometric.

Finally any finite product
$\prod_v[\pi_v]^{n_v}$ in $S$ belongs to
$U(N)$ and is represented by the product of
a principal idele and an element of $U(N)$.
At infinity this forces the principal multiplier
to be one, so all valuations $n_v$ vanish.
The lengths descend, and the assertion on
translated prime sums follows from Theorem~\ref{th:adangular}.
Indeed $Z$ is a quotient of $G_b$ by the finite group $S/U(b)$.
The pullback of a continuous compactly supported function
is compactly supported, and the invariant probability on
$A_b$ maps to the invariant probability on the length kernel
of $Z$.

For compatibility, denote the preceding $T,S,q$ by
$T_N,S_N,q_N$ and take $b_N$ to be the least common multiple
of $N$ and all levels in its concatenated list. By
\eqref{eq:thetaavgdist} at zero, $T_N(xu)=T_N(x)$ holds
exactly when every entry of its list agrees at $xu$ and $x$,
since the distances are nonnegative and separate points.
Thus $S_N$ is the intersection of the norm-one period
subgroups of all maps in this list. For $N\mid M$ the list
at $M$ contains that at $N$, giving $S_M\subseteq S_N$.
The kernel $S_N/S_M$ is finite since it is a subgroup of
the finite quotient $U(1)/S_M$, itself a quotient of
$U(1)/U(b_M)$. Length and prime classes are preserved
by the quotient formula $q_M(x)\mapsto q_N(x)$.

The joint kernel is trivial since the $U(N)$ have trivial
intersection in the embedded finite unit group. For a
compatible family $(z_N)$ all lengths coincide. The closed
fibers $q_N^{-1}(z_N)$ lie in the same compact length slice
and have the finite intersection property by passing to a
common multiple. Thus there is a unique common lift.
On the norm-one subgroup the resulting continuous bijection
onto the inverse limit of the compact kernels is a homeomorphism
by compactness and Hausdorffness. The common real section
splits length continuously at every level, so adjoining this
real factor proves the topological assertion on the full group.
This compatibility concerns the quotient groups. The maps
to subspaces use different finite averages at different levels.
\end{proof}

\begin{cor}\label{cor:adperiod}
In fact the map of Theorem~\ref{th:adfaithful}
has no nonidentity translation period, of any
length. Also every continuous circle character
of $C_K$ factors through such a $Z$.
\end{cor}

\begin{proof}
If $u$ were a period of positive length, every
$A(z)$ would equal $A(zu^{-j})$ for all
$j\ge1$. The height bound and nonnegativity of
height force every value to be neutral. For
two such values every positive-depth distance
equals rank distance by Proposition~\ref{prop:divdistance}.
Thus \eqref{eq:adfaithful} implies that for
each $\epsilon>0$,
\[
     \operatorname{dist}(A(zp_v),A(z))\le\epsilon
                      \quad\text{for every }z
\]
outside a finite set of places. Here take
$t\le\epsilon/C_1$.

For any $w\in Z$ there is a sequence of
degree-one primes $v_i$ and positive integers
$n_i\to\infty$ with
$p_{v_i}u^{-n_i}\to w$. Indeed in each
successively smaller ball about $w$ take a
nonnegative continuous function supported
there with positive integral, for example
a positive part of radius minus distance.
Use the translated limit at $u^{n_i}$,
choosing $n_i$ sufficiently large at each step.
Their prime norms tend to infinity by lengths. For fixed
$z$ we therefore have
\[
 \operatorname{dist}(A(zw),A(z))
 =\lim_i \operatorname{dist}(A(zp_{v_i}u^{-n_i}),A(z))
 =\lim_i \operatorname{dist}(A(zp_{v_i}),A(z))=0.
\]
This contradicts nonconstancy. A negative-length period is
excluded by inversion, and faithfulness
excludes the remaining nonidentity periods.

For a continuous character, an identity
neighborhood maps into the arc of arguments
strictly between $-\pi/2$ and $\pi/2$. This
neighborhood contains $U(N)$ for some $N$
by the restricted product topology. Since
the arc contains no nontrivial subgroup, the
character kills $U(N)$, hence $S$, and descends
continuously by the quotient topology.
\end{proof}

The prime comparison also has a normalization
common to all fields. In
\eqref{eq:adfaithful} replace
$\widehat{\Delta_{K,v}}$ by
$\widehat{\mathbf1_{[K,v]}}$ and use the
original degree before multiplication by
$d_K$. Then $C_1t$ on the right may be replaced
by $C_1d_K t$ by \eqref{eq:divscaling} at the
stretched scale, applying \eqref{eq:adfaithful}
with $d_K t$. This retains a single exception
set for every fixed $K,N,t$, independent of
$z$ and the exponent.

\section{Translation, injectivity and a lower height bound}
\label{sec:adtranslation}

\sectionopening{In this section, we prove Theorem~\ref{th:trheight}.
Following \emph{constantterm}, we compare the distances
from a fixed subspace to $B(z)$ and to $B(y)$ as
$\lambda(y)\to-\infty$. Summability of the changes
under reduction for the fixed pair leaves only the
moving pair to estimate in Lemma~\ref{lem:trnegative}.
We then use a neutral diagonal to prove translation
invariance of distances.}

Let $Z$ be the group in Theorem~\ref{th:adfaithful}.
In the $K$ normalization write
\[
       D_v=\widehat{\Delta_{K,v}},\qquad
       w_v=\frac{\log q_v}{q_v}.
\]
The divisors $D_v$ are disjoint of degree one.
In what follows one could also use any proper
metric abelian group with an invariant metric
and length as above, with such divisors and
prime points satisfying the translated limit
of that theorem. We use degree-one primes.

Consider any uniformly continuous map
$B:Z\to\{\text{specified subspaces of }W^l\}$
for a fixed arity $l$, with
\begin{equation}\label{eq:trgrowth}
                  H_K(B(z))\le C e^{\lambda(z)}
\end{equation}
and the following property. For every
$\epsilon>0$ there is $h>0$ such that outside
a finite set of primes, simultaneously in $z$,
\begin{equation}\label{eq:trback}
         d_{h e^{\lambda(z)}w_v D_v}
                   (B(z),B(z/p_v))\le\epsilon .
\end{equation}
One may decrease $h$ by Proposition~\ref{prop:divdepth}.
For a map $A$ of Theorem~\ref{th:adfaithful}
this holds by \eqref{eq:adfaithful} at $z/p_v$
since $e^{\lambda(z/p_v)}=e^{\lambda(z)}/q_v$.

\begin{lem}\label{lem:trnegative}
For every specified $X\subseteq W^l$ one has
\[
 \lim_{\lambda(y)\to-\infty}\operatorname{dist}(B(y),X)
 =\sup_{u\in Z}\operatorname{dist}(B(u),X).
\]
Convergence is uniform for $X$ in any rank-compact family.
For every $\epsilon>0$ there is $c>0$ such
that for every fixed $z$ and every fixed
finite-height $X\subseteq W^l$,
\begin{equation}\label{eq:trnegative}
 \limsup_{\lambda(y)\to-\infty}
   |\operatorname{dist}(B(z),X)-\operatorname{dist}(B(y),X)|
             \le\epsilon+\frac{H_K(X)}{c e^{\lambda(z)}} .
\end{equation}
\end{lem}

\begin{proof}
Choose $h$ for \eqref{eq:trback} with tolerance
$\epsilon/2$. Take a relatively compact identity
neighborhood $V$ on which multiplying any
point by an element of $V^{-1}$ changes its
$B$-value by at most $\epsilon/2$. Choose a
continuous function supported in $V$, between
zero and one, with positive integral, using
a small ball about the identity. By
\eqref{eq:adangular} there is $\eta>0$ such
that for all sufficiently negative $\lambda(y)$,
\[
      S_y=\{v:f_v=1,\ p_v\in(z/y)V\}
                  \qquad\text{satisfies}\qquad
                         \sum_{v\in S_y}w_v\ge\eta .
\]
Here $\eta$ can be half the integral, independent
of $z,X$. Each $S_y$ is finite and eventually
avoids every fixed finite set, since its prime
lengths are within a bounded distance of
$\lambda(z)-\lambda(y)$.

Put $a_v=h e^{\lambda(z)}w_v$. Then for such
$y$ and each $v\in S_y$,
\[
           d_{a_vD_v}(B(z),B(y))\le\epsilon
\]
by \eqref{eq:trback}, \eqref{eq:divdistbound}
and $z/p_v\in yV^{-1}$. For any finite-height
$U$ put
\[
       L_v(U)=a_v\big(\operatorname{dist}(U,X)
                                      -d_{a_vD_v}(U,X)\big).
\]
By \eqref{eq:divdistbound} these numbers are nonnegative.
For each finite set $S$ of places, \eqref{eq:divdistloss}
and the disjointness of the $D_v$ give
\[
    \sum_{v\in S}L_v(U)\le 2\big(H_K(U)+H_K(X)\big).
\]
Taking the supremum over $S$ proves summability.
For $U=B(z)$ the series is fixed and $S_y$ eventually
misses any prescribed finite set. For $U=B(y)$ apply
\eqref{eq:trgrowth} directly. Thus
\[
     \sum_{v\in S_y}L_v(B(z))=o(1),
     \qquad
     \sum_{v\in S_y}L_v(B(y))\le
                   2C e^{\lambda(y)}+2H_K(X).
\]
Keep the signs of the two losses. Write
$D_X(u)=\operatorname{dist}(B(u),X)$ and
$M_y=\sum_{v\in S_y}a_v\ge h\eta e^{\lambda(z)}$.
Subtracting the two reduced distances to $X$ at each $v$
and using their triangle inequality gives
\[
 \left| M_y(D_X(z)-D_X(y))-
       \sum_{v\in S_y}\big(L_v(B(z))-L_v(B(y))\big)\right|
       \le\epsilon M_y .
\]
In particular the upper bound on $D_X(z)-D_X(y)$ needs only
the fixed summable series, since the moving loss is subtracted.
The reverse bound uses the estimate for the moving loss. Thus
\[
 D_X(z)-\epsilon\le\liminf_{\lambda(y)\to-\infty}D_X(y)
 \le\limsup_{\lambda(y)\to-\infty}D_X(y)
 \le D_X(z)+\epsilon+\frac{2H_K(X)}{h\eta e^{\lambda(z)}} .
\]
This proves \eqref{eq:trnegative} with $c=h\eta/2$.
In the first inequality let $\epsilon$ decrease to zero for
each fixed $z$, then take the supremum over $z$. Since every
$D_X(y)$ is bounded by that supremum, this proves the limit
for finite-height $X$.

Both $X\mapsto D_X(y)$ and $X\mapsto\sup_u D_X(u)$ are
$1$-Lipschitz in rank distance by the triangle inequality.
The supremum is finite since the ambient rank is $l$.
For a rank-compact family and $\delta>0$ take a finite
$\delta$-net of finite-height subspaces by density and
compactness. Once the error at every net point is below
$\delta$, the error throughout the family is below $3\delta$.
Singletons give the assertion for arbitrary specified $X$.
\end{proof}

\begin{cor}\label{cor:trneutral}
For neutral $X\subseteq W^l$, the three quantities
\[
 \operatorname{dist}(B(z),X),\qquad r(B(z)),\qquad r(B(z)\cap X)
\]
are independent of $z$.
\end{cor}
\begin{proof}
Since $H_K(X)=0$, the lemma bounds the difference between
$\operatorname{dist}(B(z),X)$ and its supremum over $z$
by every $\epsilon>0$.
Taking $X=0$ gives constancy of rank, and
the intersection formula for distance gives
the remaining claim.
\end{proof}

\begin{lem}\label{lem:r20_products}
Let $k\ge1$ and let $B_i$, $1\le i\le k$, be uniformly continuous and satisfy
\eqref{eq:trgrowth} and \eqref{eq:trback}
on the same group, for the same divisors and
primes. For site permutations $\sigma_i$ and
points $z_i$ the product
\begin{equation}\label{eq:trprod}
                  B(z)=\prod_i \sigma_i B_i(z_i z)
\end{equation}
is uniformly continuous and satisfies both conditions.
For every fixed neutral $Y$ of the same arity,
$r(B(z)\cap Y)$ is independent of $z$.
\end{lem}
\begin{proof}
The assertion on continuity follows from additivity
of rank distance on products. If $C_i$ is the height
constant for $B_i$, the corresponding constant for
$B$ is $\sum_i C_i e^{\lambda(z_i)}$ by additivity of heights.
For \eqref{eq:trback} take the parameter $h_i$
for tolerance $\epsilon/k$ on each factor,
then take $h=\min_i h_i e^{\lambda(z_i)}$.
Outside the union of the finitely many exceptional sets,
$h e^{\lambda(z)} w_v\le h_i e^{\lambda(z_i z)}w_v$
for each $i$. Thus Proposition~\ref{prop:divdepth} bounds
each distance at the common depth by $\epsilon/k$.
Permutation invariance and additivity on products give
the required sum bound.
Now apply Corollary~\ref{cor:trneutral} to the product.
No disjointness of the supports of the factors was used.
\end{proof}

\begin{thm}\label{th:trheight}
For any nonconstant uniformly continuous $B$
satisfying \eqref{eq:trgrowth} and
\eqref{eq:trback}, one has
\begin{equation}\label{eq:trtranslate}
       \operatorname{dist}(B(zu),B(z'u))=
            \operatorname{dist}(B(z),B(z'))
                 \qquad (z,z',u\in Z).
\end{equation}
Put $\Delta=\sup_{x,y}\operatorname{dist}(B(x),B(y))$.
For every $\epsilon>0$ with $c$ as in Lemma~\ref{lem:trnegative},
\[
 H_K(X)\ge c e^{\lambda(z)}
   \big(\Delta-2\operatorname{dist}(X,B(z))-\epsilon\big)_+ .
\]
In particular there exists $a>0$ such that
\begin{equation}\label{eq:trheights}
      \operatorname{dist}(X,B(z))<a
                \quad\Longrightarrow\quad
                   H_K(X)\ge a e^{\lambda(z)} .
\end{equation}
If $B$ is faithful it is a uniform embedding with closed
image. In particular this holds for the map in
Theorem~\ref{th:adfaithful} with its stated constants.
\end{thm}

\begin{proof}
Apply Lemma~\ref{lem:r20_products} to $B(zu)\times B(z'u)$
as a function of $u$, taking the neutral diagonal as the
fixed subspace. This diagonal is neutral as the graph of
the identity on the full power at zero twists by
\eqref{eq:inftwist}. Its intersection with the product consists
of $(x,x)$ for $x\in B(zu)\cap B(z'u)$. Projection and
repetition identify the two spaces, so their ranks agree.
Constancy of this rank
and constancy of the separate ranks prove
\eqref{eq:trtranslate}.

Translate the first point to $z$. This permutes the second points, so $\sup_u\operatorname{dist}(B(u),B(z))=\Delta$
for every $z$. For finite-height $X$, put $r=\operatorname{dist}(X,B(z))$.
The triangle inequality and both assertions of
Lemma~\ref{lem:trnegative} give
\[
 \Delta-r\le \sup_u\operatorname{dist}(B(u),X)
 \le r+\epsilon+\frac{H_K(X)}{c e^{\lambda(z)}} .
\]
Rearrangement and nonnegativity give the claimed estimate,
which is automatic for infinite height. Since $0<\Delta\le l$,
take $\epsilon=\Delta/4$ and $a=(\Delta/4)\min(1,c)$ to get
\eqref{eq:trheights}. In particular $H_K(B(z))>0$ everywhere.

If $B(z)=B(z')$, then \eqref{eq:trtranslate}
makes $z'/z$ a period. If its length is
nonzero, one direction of its powers carries
$z$ to points of arbitrarily negative length
without changing the value, contradicting
\eqref{eq:trgrowth} and strict positivity.
Thus faithfulness gives $z=z'$.

Finally set $D(u)=\operatorname{dist}(B(u),B(1))$.
Lemma~\ref{lem:trnegative} at $X=B(1)$ gives $D(u)\to\Delta$
as $\lambda(u)\to-\infty$. Since $D(u^{-1})=D(u)$ by
\eqref{eq:trtranslate}, this holds also at positive infinity.
For any open identity neighborhood $V$, choose $R$ so that
$D\ge\Delta/2$ when $|\lambda|>R$. On the compact set
$\{|\lambda|\le R\}\setminus V$ the continuous $D$ is strictly
positive by injectivity and has a positive minimum if the
set is nonempty. Thus sufficiently small distance between
$B(x)$ and $B(y)$ forces $x/y\in V$, uniformly in $x,y$.
This proves uniform continuity of the inverse. Every convergent
sequence in the image therefore has Cauchy preimages, which
converge by properness of the invariant metric on $Z$.
Continuity of $B$ proves closedness.
\end{proof}

For a map into subspaces of $W$ as in
Theorem~\ref{th:adfaithful}, write $r_*$ for
its constant rank. We have $0<r_*<1$ by
nonconstancy. For distinct points $x,y$,
\[
     \operatorname{exc}(A(x),A(y))
               =\tfrac12\operatorname{dist}(A(x),A(y))>0.
\]
The conclusion uses the rank-one ambient
space, so that rank zero and rank one would
each determine the subspace uniquely.

\section{Ray coordinates and generators of the prime ideals}
\label{sec:adchart}

\sectionopening{In this section, we choose coordinates on the
quotient in Theorem~\ref{th:adfaithful}. We determine the
sign of the archimedean logarithms in \eqref{eq:raylog}
and prove Lemma~\ref{lem:r20_generator}. The lemma gives
the generators in \eqref{eq:rayroots}, \eqref{eq:raymu}
and \eqref{eq:rayprimegen} with prescribed infinite
components and finite congruences.}

For a finite place $v$ of a number field
$K\subset\overline{\Q}$ set, in the common
degree normalization,
\[
  P_{K,v}=\widehat{\Delta_{K,v}},\qquad
  E_{K,v}=\widehat{\mathbf1_{[K,v]}}
                       =l_{K,v} P_{K,v},\qquad d=[K:\Q].
\]
Thus $P_{K,v}$ has degree $1/d$ and $dP_{K,v}$
has degree one. Each family is disjoint, and
for every rational prime $p$,
\begin{equation}\label{eq:rayparts}
      P_{\Q,p}=\sum_{v\mid p} E_{K,v}
          =\sum_{v\mid p} e(v/p)\frac{\log q_v}{\log p} P_{K,v}.
\end{equation}
Indeed $\log q_v/\log p=f(v/p)$, so the coefficient
$h(v/p)$ in \eqref{eq:fieldpart} equals $e(v/p)f(v/p)$.
By \eqref{eq:fieldweights} these coefficients sum to $d$,
giving total degree one in the common normalization.
For all but finitely many $p$ every $e(v/p)$ equals one.
Indeed if some exponent $e=e(v/p)$ exceeds one, choose
a nonzero class in $\mathfrak p_v^{e-1}/\mathfrak p_v^e$
and take zero in the other factors of $\mathcal O/p\mathcal O$
under the Chinese remainder isomorphism. The resulting
element $x$ is nonzero with $x^2=0$. For every $y$ in this
ring multiplication by $xy$ has square zero, hence trace
zero. The matrices of multiplication in an integral basis
reduce modulo $p$ to those on the quotient. Thus $x$ is in
the radical of the reduced trace pairing, so $p$ divides
the nonzero discriminant of $K$.

Let $\mathfrak n_0\ne0$ be an integral ideal
specifying a level. One may take a nonzero
integral $\mathfrak n\subseteq\mathfrak n_0$
such that $\mathfrak n\mathfrak d_K$ is
principal, where $\mathfrak d_K$ is the
different. Indeed the trace dual of
$\mathcal O$ is a fractional ideal containing
$\mathcal O$, by inverting the nonsingular
trace matrix in an integral basis. Its
inverse $\mathfrak d_K$ is therefore integral.
Take any nonzero $\alpha\in
\mathfrak n_0\mathfrak d_K$ and set
$\mathfrak n=(\alpha)\mathfrak d_K^{-1}$.
For $K=\Q$ no enlargement of the level
is needed.

Use the map $A$ and quotient $q:C_K\to Z$
of Theorem~\ref{th:adfaithful} at the integer
$N=|\mathcal O/\mathfrak n|$. Then $N\mathcal O\subseteq
\mathfrak n$ because $N$ kills the additive quotient.
Put $\mathcal A(x)=A(q(x))$. By
Theorem~\ref{th:trheight}, every period of
$\mathcal A$ lies in $U(N)$. The map has some
finite level $b$ divisible by $N$, and its
height in common units satisfies
$H(\mathcal A(x))\le(R_*/2)e^{\lambda(x)}$.
The estimate \eqref{eq:adfaithful} holds for
the degree-one divisors $dP_{K,v}$ in common
units with constant $C_1d$, since the distances
are invariant under the change of the degree
normalization and one applies that estimate
with parameter $dt$.

\subsection{A choice of logarithms}\label{sec:r20_logs}
\sectionopening{In this subsection, we identify the connected component of
$Z$ using the exponential map and then split off the
finite component group in \eqref{eq:raychart}.
Lemma~\ref{lem:r20_generator} translates membership
in the connected component, with a specified logarithm,
into a formula for an ideal generator.}

Use the real vector space $K_\infty$ of
\S\ref{sec:boundedprime} and write
\[
       \operatorname{tr}_\infty x=\sum_w d_w\Re x_w .
\]
Let $\exp_\infty$ denote coordinatewise
exponentiation, and put
\[
 \mathcal E(x)=q([(\exp_\infty(-x),1_f)]),\qquad
              \lambda(\mathcal E(x))=\operatorname{tr}_\infty x .
\]
The minus sign is essential since length is
negative log norm. This is a homomorphism of
additive groups into the multiplicatively
written $Z$.

The image of the trace-zero hyperplane under
$\mathcal E$ is the connected identity component
of the compact length kernel. Its kernel there
is a full lattice. Indeed for $G_b$ these are
exactly the covering and lattice in
Lemma~\ref{lem:idelechar}. The further quotient
is by a finite group, which enlarges the
lattice by a finite index. The image stays a
connected open subgroup, hence is the identity
component since each coset is also open.
Choose an integral basis for that lattice.
With $d'=d-1$ this gives a real linear
isomorphism
\begin{equation}\label{eq:raylog}
    L:\R\times\R^{d'}\longrightarrow K_\infty,
       \qquad L(t,0)_w=t/d,\qquad
                  \operatorname{tr}_\infty L(t,y)=t ,
\end{equation}
sending the standard basis of the second factor
to the chosen basis. The resulting
$j(t,\overline y)=\mathcal E(L(t,y))$
is an open embedding of
$\R\times\mathbb T^{d'}$ with image the identity
component of $Z$.

\begin{lem}\label{lem:r20_generator}
Let $\mathfrak a$ be a nonzero integral ideal prime to $N$.
If $x\in K_\infty$ satisfies
\begin{equation}\label{eq:rayprincipal}
                 q([\pi_{\mathfrak a}])=\mathcal E(x),
\end{equation}
then for a unique $\alpha\in\mathcal O$
\begin{equation}\label{eq:raygenerator}
        (\alpha)=\mathfrak a,\quad
        \alpha\equiv1\pmod{\mathfrak n},\quad
        \alpha_\infty=\exp_\infty(x).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{eq:rayprincipal} and $\ker q\subseteq U(N)$,
there are $\alpha\in K^\times$ and a finite unit idele
$\varepsilon\in U(N)$ such that
\[
      \pi_{\mathfrak a}(\exp_\infty(x),1_f)
                     =\alpha\varepsilon .
\]
At infinity $\varepsilon_\infty=1$, giving the claimed
sign and value of $\alpha_\infty$. At each finite place
$\operatorname{ord}_v\alpha=\operatorname{ord}_v\mathfrak a$,
so $\alpha$ is integral and generates $\mathfrak a$.
At $v\mid N$ the left side has component one and hence
$\alpha=\varepsilon_v^{-1}\equiv1\bmod N\mathcal O_v$.
Together these congruences give $\alpha-1\in N\mathcal O
\subseteq\mathfrak n$. The specified infinite value determines
$\alpha$ since even one field embedding is injective.
In particular $\alpha$ is positive at every real place and
$\operatorname{tr}_\infty x=\log N\mathfrak a$ by taking
lengths in \eqref{eq:rayprincipal}.
\end{proof}

The converse for a prescribed $x$ involves the actual period
subgroup. Identify $\ker q$ with a subgroup of the finite
unit ideles via the embedding of $U(1)$, and write
$H_b$ for its image in $(\mathcal O/b\mathcal O)^\times$.
Since $U(b)\subseteq\ker q$, a finite unit idele represents
an element of $\ker q$ exactly when its residue belongs to $H_b$.
Suppose $\mathfrak a$ is prime to $b$. Then
\eqref{eq:rayprincipal} holds if and only if $\mathfrak a$
has a generator $\alpha$ with $\alpha_\infty=\exp_\infty(x)$
and $\alpha\bmod b\in H_b$. Indeed dividing the left side of
the displayed idele identity in the proof by such a generator
gives a finite unit idele of residue $\alpha^{-1}\bmod b$,
and $H_b$ is closed under inversion. The same calculation
gives necessity. For primes dividing $b$ but not $N$ the
original forward implication still applies to ideals prime
to $N$, even when the generator is not a unit modulo $b$.

Taking $\mathfrak a=\mathcal O$ and $x=L(0,k)$ for
$k\in\Z^{d'}$ in Lemma~\ref{lem:r20_generator} gives
\[
        \exp_\infty(L(0,k))=\alpha_\infty
           \quad\text{for a unit }\alpha\equiv1\pmod{\mathfrak n},
               \qquad k\in\Z^{d'} .
\]

The quotient $C$ of $Z$ by the image of $j$
is finite abelian. It admits the following ideal description.
Send a fractional ideal prime to $b$ to the component of
$q([\pi_{\mathfrak a}])$, allowing negative prime exponents.
This homomorphism is independent of the uniformizers since
units away from $b$ belong to $U(b)$. It is onto by
Lemma~\ref{lem:ideleout} applied to $G_b$ and the continuous
surjection to the finite discrete group $C$. Its kernel
consists precisely of ideals generated by totally positive
elements whose residue belongs to $H_b$, using local unit
residues above $b$. Indeed the preceding idele calculation
works unchanged for negative valuations away from $b$, and
existence of an archimedean logarithm is equivalent to
positivity at all real places. This describes $C$ as a
quotient of the narrow ray class group modulo $b$ with all
real places included, since generators of residue one
satisfy the kernel condition.

Write
\[
                    C=\prod_{i=1}^a\Z/n_i\Z .
\]
Here $a=0$ is allowed. For the decomposition,
for each prime dividing $|C|$ choose an element of maximal
prime-power order for that prime. The product
of these elements has order the exponent of
the group since their orders are coprime and
the group is abelian.

Indeed every prime-power part of an element's
order occurs as the order of a power of the
element. A faithful character of the cyclic
subgroup generated by the product extends to
$C$ by the root argument of
Lemma~\ref{lem:idelechar}. Its image is still
the same root group by the exponent bound.
Thus the kernel is a direct complement, and
induction proves the decomposition.

There is a section $\iota:C\to Z$ which is a
homomorphism. Lift the $i$th coordinate generator
and correct its length to zero by $j(t,0)$.
Its $n_i$th power belongs to the open torus
at length zero. Divide the lift by an $n_i$th
root of that power in the torus. The new lift
has $n_i$th power one, as required. Thus
\begin{equation}\label{eq:raychart}
    (t,\theta,c)\longmapsto j(t,\theta)\iota(c)
\end{equation}
identifies $\R\times\mathbb T^{d'}\times C$
with $Z$ as a topological group. This follows
from the direct decomposition and openness on
each coset. The probability on the length
kernel is ordinary probability on the torus
times uniform probability on $C$, by invariance
and uniqueness.

\subsection{Prime coordinates}\label{sec:r20_primecoords}
\sectionopening{In this subsection, we apply Theorem~\ref{th:adangular} to
each component of \eqref{eq:raychart}. We then choose
auxiliary primes whose components cancel the finite
part of a given prime, and apply Lemma~\ref{lem:r20_generator}
with the resulting sum of logarithms.}

For each prime $v$ choose the unique
$y_v\in[-1/2,1/2)^{d'}$ and $c_v\in C$ with
\[
       p_v=j(\log q_v,\overline y_v)\iota(c_v),
                 \qquad x_v=L(\log q_v,y_v).
\]
Let $c_{v,i}$ denote the representative of
the $i$th coordinate of $c_v$ in
$\{0,\ldots,n_i-1\}$.

For each $c\in C$ and continuous compactly
supported $f$ on $\R\times\mathbb T^{d'}$,
\begin{equation}\label{eq:raydist}
       \lim_{T\to\infty}
         \sum_{\substack{f_v=1\\ c_v=c}}
               \frac{\log q_v}{q_v}f(\log q_v-T,\overline y_v)
               = \frac1{\prod_i n_i}
                    \int_{\R\times\mathbb T^{d'}} f .
\end{equation}
Use the same function times the indicator of
the specified component in \eqref{eq:adangular}
on $Z$, translating by $j(T,0)$. The indicator
is continuous since the components are open.
For a nonnegative $f$ with positive integral the limit
is strictly positive. Every fixed finite set of primes
eventually contributes zero because the real support is
bounded. Thus every component contains infinitely many
degree-one prime classes, even after any finite deletion.

Choose distinct degree-one primes $v_0,v_1,\ldots,v_a$
outside the discriminant and $N$ with
$c_{v_i}=-e_i$ for $1\le i\le a$, and
$c_{v_0}=\sum_{i=1}^a e_i$, where $e_i$ are the
coordinate generators of $C$. Even if components
coincide the primes can be chosen successively.
We may even avoid $b$ and choose distinct underlying
rational primes, since each earlier rational prime excludes
only finitely many places. When $a=0$ there is still one
choice $v_0$ in the identity component, and the family
$(\alpha_i)_{1\le i\le a}$ below is empty.
For these primes the rational prime $q_{v_i}$
does not lie in $\mathfrak p_{v_i}^2$, by
nonramification. Equations
\eqref{eq:rayprincipal}--\eqref{eq:raygenerator}
give elements $\alpha_i$ for $i\ge1$ and
$\mu$ in $\mathcal O$ satisfying
\begin{align}
      (\alpha_i)&=\mathfrak p_{v_i}^{n_i},&
      (\alpha_i)_\infty&=\exp_\infty(n_i x_{v_i}),\label{eq:rayroots}\\
      (\mu)&=\prod_{i=0}^a\mathfrak p_{v_i},&
      \mu_\infty&=\exp_\infty\left(\sum_{i=0}^a x_{v_i}\right).
                                                    \label{eq:raymu}
\end{align}

All these elements are congruent to one modulo
$\mathfrak n$. Indeed $n_i c_{v_i}=0$ and the
sum of all the indicated component indices is
zero. A logarithm for $\mu$ in the coordinates
of \eqref{eq:raylog} is
$L^{-1}(\sum_{i=0}^a x_{v_i})$.

For every degree-one $v$ outside the discriminant,
$N$ and the primes of $\mu$ we likewise obtain
$\gamma_v\in\mathcal O$ with
\begin{equation}\label{eq:rayprimegen}
 \begin{split}
       (\gamma_v)&=\mathfrak p_v
                     \prod_{i=1}^a\mathfrak p_{v_i}^{c_{v,i}},
               \qquad \gamma_v\equiv1\pmod{\mathfrak n},\\
       (\gamma_v)_\infty&=
           \exp_\infty\left(x_v+\sum_{i=1}^a c_{v,i}x_{v_i}\right).
 \end{split}
\end{equation}
Indeed $c_v+\sum_{i=1}^a c_{v,i}c_{v_i}=0$, so
\[
   p_v\prod_{i=1}^a p_{v_i}^{c_{v,i}}
     =\mathcal E\left(x_v+\sum_{i=1}^a c_{v,i}x_{v_i}\right).
\]
Apply Lemma~\ref{lem:r20_generator} with the logarithm
on the right. The fixed real lifts of the torus coordinates
specify the archimedean value and hence remove the ambiguity
of multiplication by a unit. The excluded places form
a finite set, so \eqref{eq:raydist} still holds on the set
where \eqref{eq:rayprimegen} was asserted. There
$\mu\notin\mathfrak p_v$ by \eqref{eq:raymu} and
$q_v\notin\mathfrak p_v^2$ by unramifiedness.

The same construction gives an exact product formula.
For a nonzero integral ideal $I$ prime to $N$, take the
coordinates $y_I,c_I$ of $q([\pi_I])$ in the same half-open
ranges, with the fixed uniformizers, and set
$x_I=L(\log NI,y_I)$, where $NI$ denotes the ideal norm.
Since $c_I-\sum_i c_{I,i}e_i=0$, Lemma~\ref{lem:r20_generator}
gives a unique generator $\gamma_I$ of
$I\prod_i\mathfrak p_{v_i}^{c_{I,i}}$ congruent to one modulo
$\mathfrak n$ with infinite value
$\exp_\infty(x_I+\sum_i c_{I,i}x_{v_i})$.
This agrees with $\gamma_v$ for $I=\mathfrak p_v$ above.
For two such ideals $I,J$ put
\[
 k=y_I+y_J-y_{IJ},\qquad
 m_i=(c_{I,i}+c_{J,i}-c_{IJ,i})/n_i.
\]
The group law gives $k\in\{-1,0,1\}^{d'}$ and
$m_i\in\{0,1\}$ by the chosen ranges. With $u_k$ the unit
of infinite value $\exp_\infty L(0,k)$ from
\S\ref{sec:r20_logs}, we obtain
\[
              \gamma_I\gamma_J
                  =u_k\,\gamma_{IJ}\prod_i\alpha_i^{m_i}.
\]
Indeed the sum of the two logarithms on the left
minus the logarithm for $\gamma_{IJ}$ is
$L(0,k)+\sum_i m_i n_i x_{v_i}$ by multiplicativity of
the norm. Exponentiation and injectivity of the infinite
embedding give the equality. Moreover for every infinite
place $w$,
\[
 |(\gamma_I)_w|\asymp (NI)^{1/d}
\]
in ordinary modulus.
Indeed the real part of the logarithm differs from
$(\log NI)/d$ by a bounded amount since the turns lie in
a bounded box and the auxiliary exponents in finite sets.
The constants depend only on the fixed chart and auxiliary
choices.

These formulas are compatible with transport from
a field embedded into $\overline{\Q}$ to its image.
The field isomorphism preserves absolute norms
and transports the local orders and hence
the completions. It identifies the principal
elements and the congruence unit products.
At a finite place a change of uniformizer
only contributes a unit there, invisible in
$Z$ off the fixed level $b$. With uniformly
transported choices the formulas hold at every
place at which they were asserted.

\paperpart{Sections, orders and height bounds}\label{part:sections}

\section{Simultaneous translations of linear conditions}
\label{sec:trlinear}

\sectionopening{In this section, we prove that linear operations on
translated families preserve constancy of rank and the prime
congruences (Proposition~\ref{prop:trlinear}). In particular, the
summands in the construction of Theorem~\ref{th:trdescend}
need not be independent.}

In the argument of \emph{constantterm}, one must distinguish
the constancy of rank in characteristic zero from the possible
increase in the rank of an intersection after reduction.
We work with the ranked spaces and divisors of
\S\ref{sec:adtranslation}. As in Theorem~\ref{th:adfaithful},
their realization by Theorems~\ref{th:allactions}
and~\ref{th:stretchexact} retains Hypothesis~\ref{hyp:bitprice}.
The deductions below use the stated properties of these spaces.

Work on the common group $Z$ of
\S\ref{sec:adtranslation}. Allow any collection
of uniformly continuous maps $A_i$ in fixed
finite arities satisfying \eqref{eq:trgrowth}
and \eqref{eq:adfaithful}, with constants
depending on $i$. Throughout, scalar matrices
are over $\overline{\Q}$. An expression in
$z\in Z$ is formed in finitely many steps
from
\[
                  \sigma A_i(u z),\quad u\in Z,
                  \qquad\text{and fixed neutral subspaces}
\]
by products, intersections, sums, scalar
matrix images and inverse images. Here
$\sigma$ is any site permutation.

\begin{prop}\label{prop:trlinear}
For each expression $E$, $r(E(z))$ is independent of $z$.
Each expression is uniformly continuous, and
there are finite constants $C_E,L_E$ such that
\begin{align}
       H_K(E(z))&\le C_E e^{\lambda(z)},\\
 d_{h e^{\lambda(z)}\log q_v\,D_v}
     (E(z),E(zp_v^j))&\le L_E h
                     \quad(z\in Z,\ j\ge1).
           \label{eq:trlinear}
\end{align}
In the second line for each $h>0$ a finite
exceptional set of places is allowed, independent
of $z,j$.
\end{prop}

\begin{proof}
Every expression can be written
\begin{equation}\label{eq:trnormal}
                    E(z)=T(P(z)\cap Y),
\end{equation}
where $P$ is a product of the moving generators
and some full spaces, $Y$ is neutral and $T$
is a scalar matrix. Indeed a constant neutral
space is obtained by taking $P$ full,
$Y$ the given subspace and $T$ the identity. Products correspond
to block diagonal matrices on distinct variables, images to
composition and sums to addition on a product. To intersect
two images, impose
\[
             T_1x_1=T_2x_2,\qquad x_i\in P_i(z)\cap Y_i,
\]
and apply $(T_1,0)$. For the inverse image under $S$,
adjoin a free variable $w$, impose $Sw=Tx$ and project onto $w$.
In each case we intersect a neutral subspace with the kernel of
a scalar matrix, which preserves neutrality. Site permutations
commute with the operations and hence may be applied first.

For each generator, \eqref{eq:adfaithful} at $z/p_v$ with $j=1$
implies \eqref{eq:trback} directly, since
$e^{\lambda(z/p_v)}=e^{\lambda(z)}/q_v$.
Lemma~\ref{lem:r20_products} therefore gives \eqref{eq:trgrowth}
and \eqref{eq:trback} for $P$ in \eqref{eq:trnormal}, allowing
constant full factors in \eqref{eq:trprod}. Thus
\[
 r(E(z))=r(P(z)\cap Y)-r(P(z)\cap(Y\cap\ker T))
\]
is constant by Corollary~\ref{cor:trneutral}.
This applies also to $P(z)\cap Y$.
For the heights use the inequality in
\eqref{eq:reddefsum} with $Y$ neutral
and \eqref{eq:divdefect} for $T$, giving
\[
     H_K(E(z))\le H_K(P(z)\cap Y)\le H_K(P(z)).
\]
Uniform continuity follows from contraction of
intersections with a fixed subspace and of scalar
images in rank distance. Indeed for $U\subseteq V$ both
$r(V\cap Y)-r(U\cap Y)$ and $r(TV)-r(TU)$ are bounded by
$r(V)-r(U)$ by modularity and rank-nullity, respectively.
Apply these bounds to the inclusions of the intersection of
two subspaces into each of them.

The product $P$ satisfies \eqref{eq:trlinear}
by additivity on products. For a generator
shifted by $u$, use $h e^{-\lambda(u)}$ as
parameter at $uz$, so its new constant is
the old one times $e^{-\lambda(u)}$. The depth
and height are invariant under site permutations.

Consider the step from $P$ to its intersection
with $Y$. We prove a stronger comparison for arbitrary
$z,z'\in Z$ and effective $D$ of positive degree. Put
\[
     X=P(z),\quad X'=P(z'),\quad
     R=X\cap Y,\quad R'=X'\cap Y,\quad a=\partial_K D.
\]
Here $\partial_K$ is the degree in the $K$
normalization. Write $\rho$ for reduction at
$D$. We have
$\rho(X'\cap Y)\subseteq\rho X'\cap\rho Y$.
In the initial position the rank difference
for the corresponding inclusion is
$\delta_D(X,Y)\le (H_K(X)-H_K(R))/a$ by \eqref{eq:reddefsum}.
It follows that
\[
 \operatorname{exc}(\rho(X'\cap Y),\rho(X\cap Y))
                     \le \tfrac12 d_D(X',X)+\delta_D(X,Y).
\]
Indeed for any $U,V,W'$ the identity
$\operatorname{exc}(U,W')=r(U)-r(U\cap W')$ gives
\[
 \operatorname{exc}(U,W')\le
 \operatorname{exc}(U,V)+r(U\cap V)-r(U\cap V\cap W')
 \le\operatorname{exc}(U,V)+\operatorname{exc}(V,W')
\]
by modularity. Take $V=\rho X\cap\rho Y$ between the two
subspaces in the preceding estimate. The first excess is bounded
by $\operatorname{exc}(\rho X',\rho X)=d_D(X',X)/2$.
Indeed enlarging the second space decreases excess, and the
excess of $\rho X'\cap\rho Y$ over $\rho X\cap\rho Y$
equals its excess over $\rho X$, at most that of $\rho X'$.
Here the equality with half the distance uses the equal ranks
of $X,X'$. The second excess equals
$\delta_D(X,Y)$. Since reduction preserves rank and the two
intersections before reduction have equal rank, their distance
after reduction is twice the displayed excess.

For the image step use the opposite direction. Put
$\beta_D(R)=r_D(\rho(TR))-r_D(T\rho R)\ge0$ by
\eqref{eq:redtwist}. Since $T\rho R'\subseteq\rho(TR')$,
\[
 \operatorname{exc}(\rho(TR),\rho(TR'))
 \le\beta_D(R)+\operatorname{exc}(T\rho R,T\rho R')
 \le\beta_D(R)+\tfrac12 d_D(R,R').
\]
Indeed $T(\rho R\cap\rho R')$ lies in both images, so
rank-nullity bounds their directed excess by that of
$\rho R$ over $\rho R'$. The latter spaces have equal ranks,
as do $\rho(TR),\rho(TR')$. Combining both steps gives
\[
 d_D(E(z),E(z'))\le d_D(P(z),P(z'))
            +2\big(\delta_D(X,Y)+\beta_D(R)\big).
\]
Neither defect on the right depends on $z'$.

For any finite family of pairwise disjoint effective divisors
$D_i$ of positive degrees $a_i$ and any points $z_i'$ we obtain
\[
 \sum_i a_i\big(d_{D_i}(E(z),E(z_i'))-
                    d_{D_i}(P(z),P(z_i'))\big)_+
 \le 2\big(H_K(P(z))-H_K(E(z))\big).
\]
Indeed \eqref{eq:reddefsum} bounds the weighted sum of the
intersection defects by $H_K(X)-H_K(R)$, since $Y$ is neutral.
By \eqref{eq:redtwist} and \eqref{eq:divdefect} the weighted
sum of the image defects is at most $H_K(R)-H_K(TR)$.
The intermediate height cancels.

Take a single $D=h e^{\lambda(z)}\log q_v\,D_v$ and $z'=zp_v^j$.
If $L_P$ is the product constant, the resulting estimate outside
the exceptional set for $P$ is
\[
 d_D(E(z),E(zp_v^j))\le L_P h+\frac{2C_P}{h\log q_v}.
\]
Thus one may take $C_E=C_P$ and $L_E=L_P+\eta$ for any fixed
$\eta>0$, excluding additionally the finitely many places with
$\log q_v<2C_P/(\eta h^2)$. The exclusion is independent of
$z$ and $j$.
\end{proof}

Let $\mathcal F$ be the closure in each arity
of the values of expressions at the identity.
On the dense subfamily the rule
\[
                        \tau_u E(1)=E(u)
\]
is well defined and isometric. Indeed the
distance of any two expressions is constant
by the proposition applied also to their
intersection. Replacing $z$ by $uz$ in an
expression again gives an expression, so we
have a group action which preserves the
operations and commutes with site permutations.
It extends uniquely by continuity to
$\mathcal F$, since the operations are
continuous in rank distance. For inverse
images one may use the free-variable
description above. Each orbit map is uniformly
continuous by uniform approximation by the
orbit maps of expressions, using the isometry.
All neutral spaces are fixed. No uniform height
or linear congruence bounds are asserted on
the closure.

\section{An injective map on the rational length line}
\label{sec:trdescend}

\sectionopening{In this section, we descend the map of
Theorem~\ref{th:adfaithful} for $\Q$ to the length line.
Lemma~\ref{lem:trtensor} gives the strict separation needed in
Theorem~\ref{th:trdescend}, whose map we use again in
\S\ref{sec:fieldcurve}.}

We retain Hypothesis~\ref{hyp:bitprice} for the realization
of the stretched system. The following identity uses only the
rank formula on disjoint supports.

\begin{lem}\label{lem:trtensor}
Suppose that for each $i$ in a nonempty finite
set $I$ we have two specified subspaces $X_i,Y_i$
of $W$ supported in a set $S_i$, where the
$S_i$ are pairwise disjoint. Then
\begin{equation}\label{eq:trexctensor}
    \operatorname{exc}\left(\bigcap_{i\in I} X_i,
                              \sum_{i\in I}Y_i\right)
                 =\prod_{i\in I}\operatorname{exc}(X_i,Y_i).
\end{equation}
\end{lem}
\begin{proof}
Write $X,Y$ for subspaces supported in one
set and $V,U$ for subspaces supported in a
disjoint set. By \eqref{eq:condrank},
$r(X\cap V)=r(X)r(V)$ and the same formula
holds for any such pair. In particular
\[
                 X\cap(Y+U)=(X\cap Y)+(X\cap U).
\]
Indeed inclusion from the right is automatic,
and the left rank is
\[
   r(X)+r(Y+U)-r(X+Y+U)
      =r(X\cap Y)+\big(r(X)-r(X\cap Y)\big)r(U),
\]
which is the rank of the right side since
$r(X\cap Y\cap U)=r(X\cap Y)r(U)$. Sums and intersections
are supported on the union of the two supports.

Consequently
\begin{align*}
 X\cap V\cap(Y+U)
    &=X\cap V\cap\big((X\cap Y)+U\big)\\
    &=X\cap\big((V\cap X\cap Y)+(V\cap U)\big)\\
    &=(X\cap V\cap Y)+(X\cap V\cap U).
\end{align*}
The first line uses the proved identity twice,
the second uses it with the support sets
reversed, and the third uses modularity.
Subtracting ranks from $r(X)r(V)$ gives
\[
      \operatorname{exc}(X\cap V,Y+U)
                 =\operatorname{exc}(X,Y)\operatorname{exc}(V,U).
\]
This proves the lemma by induction.
\end{proof}

\begin{thm}\label{th:trdescend}
With the same stretched system and rational
prime divisors $P_{\Q,p}$ as in
\S\ref{sec:adchart}, there is a uniformly
continuous injection
\[
          B:\R\longrightarrow
                      \{\text{specified subspaces of }W\}
\]
and constants $a,C,L>0$ satisfying
\begin{align}
            a e^t\le H(B(t))&\le C e^t,\\
 d_{h e^t\log p\,P_{\Q,p}}(B(t),B(t+j\log p))
                     &\le Lh \qquad(t\in\R,\ j\ge1).
                   \label{eq:trdescend}
\end{align}
In the second line each $h>0$ has a finite
exceptional set of primes independent of
$t,j$. Moreover $\operatorname{dist}(B(t+s),B(t'+s))=
\operatorname{dist}(B(t),B(t'))$ for all $s,t,t'\in\R$. The injection is a
uniform embedding with closed image.
\end{thm}

\begin{proof}
Use Theorem~\ref{th:adfaithful} with $K=\Q$,
$N=1$, and write $Z=\R\times G$ with $G$
finite. Take a countable dense subset of $Z$.
The countable union of supports for the values
there is a common support for the entire map
$A$, since every permutation fixing this union
pointwise fixes all values by continuity. By
permutations $\sigma_i$, $i\in G$, move the
support to pairwise disjoint copies, as in
Lemma~\ref{lem:thetaavg}. Set
\[
      M_g(t)=\bigcap_{i\in G}\sigma_i A(t,g),
                  \qquad B(t)=\sum_{g\in G}M_g(t).
\]
The expression on $Z$ given by
\[
             (t,u)\longmapsto
                  \sum_{g\in G}\bigcap_{i\in G}\sigma_i A(t,gu)
\]
is precisely $B(t)$, since multiplication by
$u$ permutes the summands. Proposition~\ref{prop:trlinear}
and its proof give uniform continuity, the
upper height bound, translation invariance
of distance and \eqref{eq:trdescend}. Indeed
the length of the prime element is $\log p$
and the second component of its $j$-th power
disappears in the sum.

For $s\ne t$ we have
\[
        M_1(t)\subseteq B(t),\qquad
                   B(s)\subseteq\sum_{i\in G}\sigma_i A(s,i).
\]
The second inclusion follows by retaining just the factor
$i=g$ in $M_g(s)$. Excess increases with its first argument
and decreases with its second, by modularity. Thus
Lemma~\ref{lem:trtensor} and invariance under permutations give
\[
 \operatorname{exc}(B(t),B(s))
       \ \ge\ \prod_{i\in G}
           \operatorname{exc}(A(t,1),A(s,i))>0 .
\]
Indeed $A$ is faithful and hence injective by
Theorem~\ref{th:trheight}. Its values have the same rank by
Proposition~\ref{prop:trlinear}, so every factor is positive.
This proves injectivity of $B$.

In fact the construction preserves the quotient metric up
to fixed factors. Write $n=|G|$, $r_0=r(A(0,1))$, and put
\[
 d_i=\operatorname{dist}(A(t,1),A(s,i)),\qquad
 d_*=\min_{i\in G}d_i.
\]
Let $\delta$ be the least distance between distinct $A(0,i)$,
taking $\delta=1$ if $n=1$. Then
\[
 (\delta/4)^{n-1}d_*\le\operatorname{dist}(B(t),B(s))
                 \le n^2 r_0^{n-1}d_* .
\]
Indeed the $A(s,i)$ have mutual distances at least $\delta$
by translation invariance. Apart from a minimizing index $i_0$,
each $d_i$ is at least $\delta/2$, since $d_i+d_*\ge\delta$.
The product bound above gives the lower estimate because
$B(t),B(s)$ have equal ranks and the excess in each factor
is $d_i/2$.

For the upper estimate pair $M_g(t)$ with $M_{gi_0}(s)$.
Each has rank $r_0^n$ by \eqref{eq:condrank}, and their
intersection has rank $(r_0-d_*/2)^n$ by applying the same
formula to the $n$ copies of $A(t,g)\cap A(s,gi_0)$.
Their distance is therefore at most $n r_0^{n-1}d_*$ by
factoring the difference of powers. Summing these bounds
suffices since taking sums is the image under the addition
matrix of the product, a contraction in rank distance.
In particular a small distance between $B(t)$ and $B(s)$
forces $d_*$ small. Uniform continuity of the inverse of
$A$ by Theorem~\ref{th:trheight} and the Lipschitz property
of length then force $|t-s|$ small, uniformly in $t,s$.
Completeness of $\R$ gives closedness of the image.

For the lower height bound apply Theorem~\ref{th:trheight}
to the nonconstant map $(t,u)\mapsto B(t)$ on $Z$.
For \eqref{eq:trback} use \eqref{eq:trdescend} at $t-\log p$
with $j=1$ and $Lh\le\epsilon$. The depth there is
$h e^t(\log p)P_{\Q,p}/p$, which is exactly the
required depth since $w_p=(\log p)/p$.
Taking $X=B(t)$ in \eqref{eq:trheights} gives the assertion.
\end{proof}

More generally the same formula on $Z$, with
$G$ any finite subgroup of its length kernel,
uses the translates $A(zg)$ and separates
distinct cosets modulo $G$. In particular no
extension of a translation to the entire
ambient ranked space is needed for this descent.

\section{Conjugation detected by one marked line}
\label{sec:trfield}

\sectionopening{In this section, we show that moving the points
of a marked set by a nonidentity automorphism can change its
value spaces by a positive mean distance
(Theorem~\ref{th:trfield}). This separates the Galois
coordinates in Theorem~\ref{th:fieldcurve}.}

Let $K/\Q$ be finite Galois and $G=\operatorname{Gal}(K/\Q)$.
For the realization of Theorem~\ref{th:allactions} we retain
Hypothesis~\ref{hyp:bitprice}. Use the system before stretching in
\S\ref{sec:markjets}. For a marked set $T$
in $K$ with $0\in U$ write
\[
                V_m^T(i)=E_0(i r_0),\qquad r_0=|T|,
\]
using multiplicity $m$ and the given marks.
For $\eta\in G$ use $\eta T$ to denote the
set of $\eta b$ with mark at $\eta b$ equal
to the original $M_b$. We move the points
and retain the subspaces. In particular no
Galois action on the ranked space is assumed.

Fix positive integers $m_j$ such that each
fixed positive integer eventually divides
$m_j$, and use a nonprincipal ultrafilter
$\mathcal V$ on the indices. Thus $m_j\to\infty$.
We prove the separation assertion of \emph{constantterm}
using the same finite family of marking functions as in
Theorem~\ref{th:adfaithful}.

\begin{thm}\label{th:trfield}
For each $\eta\ne1$ in $G$ there is one finite
marked set $T$ as above, with $0$ unmarked,
such that
\begin{equation}\label{eq:trfield}
 \lim_{\mathcal V}\frac1{m_j}\sum_{i<m_j}
     \operatorname{dist}(V_{m_j}^{T}(i),V_{m_j}^{\eta T}(i))
                        >0.
\end{equation}
\end{thm}

\subsection{The count at a fixed idele}\label{sec:r21_idele}

\sectionopening{In this subsection, we pass to the ultralimit at a fixed idele.
We deduce \eqref{eq:trfixed} from Proposition~\ref{prop:adcong}
for the comparison in \S\ref{sec:r21_paths}.}

For a marking function $Y$ and a positive integer $g$ put
\[
       F_{Y,g}(x)=
          \lim_{\mathcal V} C^Y_{g,m_j/g}(x).
\]
Here $g\mid m_j$ for all sufficiently large $j$. The integral is over the whole probability box $\mathcal B$,
including its inner half in archimedean radius. Thus
$0\le C^Y_{g,m_j/g}\le(m_j-1)/(2m_j)$ by the bound used in
\S\ref{sec:r19_variation}. Only the value tuple is set to zero
off $\mathcal R$. By Corollary~\ref{cor:adexchange} the function
$F_{Y,g}$ on $C_K$ has a limit as $|x|\to0$. Assigning
any positive integer to the second index at the finitely
many exceptional $j$ leaves the ultralimit unchanged.

Consequently, for each $Y,g$ there is $a_0>0$
such that for all $|x|<a_0$, for every $v$
outside the finite exceptions of
Proposition~\ref{prop:adcong} and every $l\ge1$,
\begin{equation}\label{eq:trfixed}
 \lim_{\mathcal V}
 \mathfrak d_{D_j}\big(P_{m_j}^Y(x),P_{m_j}^Y(x\pi_v^l)\big)
                        \le C_1/g,
 \qquad D_j=\frac{m_j\log q_v}{g|x|}\Delta_{K,v}.
\end{equation}
Indeed take $a_0\le b_g$ so small that the
oscillation of $F_{Y,g}$ is at most $1/(2g^2)$.
Fix $x,v,l$ in the stated range. Since $|x\pi_v^l|\le|x|$,
the limiting difference of the two counts is at most
$1/(2g^2)<1/g^2$. In fact, take any finite list of admissible comparisons
$(Y,x,v,l)$ for the same $g$, allowing different marking
functions with their respective thresholds and exceptions.
Intersect the set where $g\mid m_j$ with the sets where each of
the finitely many counts differs from its ultralimit by less
than $1/(4g^2)$. This intersection belongs to $\mathcal V$.
On it every count loss is less than $1/g^2$, so
Proposition~\ref{prop:adcong} with $k=m_j/g$ gives simultaneously
\[
 \mathfrak d_{sD_j}\big(P_{m_j}^Y(x),P_{m_j}^Y(x\pi_v^l)\big)
       \le s C_1/g\qquad(s\ge1).
\]
Indeed $t=s/g$ gives $sD_j$ for the corresponding triple.
Symmetry permits the displayed order, and \eqref{eq:admeandist}
already divides by $m_j$. Taking $s=1$ and passing to the
ultralimit proves \eqref{eq:trfixed}. In particular one can
include a transformed test $Y^\eta$ in the list without
identifying its count with that of $Y$. The set of indices
may depend on the list.

\subsection{Two paths to a common endpoint}\label{sec:r21_paths}

\sectionopening{In this subsection, we prove Theorem~\ref{th:trfield} by applying
\eqref{eq:trfixed} twice at the same place. Conjugation makes
the two comparisons end at the same idele, contrary to
\eqref{eq:trfixedapart} if separation fails.}

\begin{proof}[Proof of Theorem~\ref{th:trfield}]
Fix a symmetric identity neighborhood $V$
in $A_1$ containing no nontrivial subgroup,
as in the proof of Theorem~\ref{th:adfaithful}
at level one. Its proof gives a finite family of marking
functions and a constant $c>0$ such that for each norm-one
$u$ whose image lies outside $V$, some member $Y$ satisfies
\begin{equation}\label{eq:trfixedapart}
        \lim_{\mathcal V}\mathfrak d_0
          \big(P^Y_{m_j}(ux),P^Y_{m_j}(x)\big)\ge c
                       \quad\text{for all small enough } |x|.
\end{equation}
Indeed for each center use \eqref{eq:adapart}.
Its required divisibility holds eventually,
and the norm threshold there can be fixed
independently of sufficiently large multiples.
Use \eqref{eq:advalcont} to allow a neighborhood
of the center, reducing the lower bound by
a factor two in the limit, then take the
minimum over a finite subcover.

For each such $Y$ also consider the marking function
\[
                 Y^\eta(z)=Y(\eta^{-1}z).
\]
Here $\eta$ acts on all completions by transport
of places. The action at infinity permutes
the factors, possibly conjugating complex
coordinates, and at finite level it permutes
the residues. It preserves norms, $\mathcal B$,
$\mathcal R$, the measure $\mu$ and the jump
bound \eqref{eq:adjump}. For every $x,z$,
\[
       T(\eta x,\eta z)=\eta T(x,z),
        \qquad Y^\eta(\eta z+(\eta x)\eta b)=Y(z+xb)
                                             \quad(b\in T(x,z)).
\]

Suppose \eqref{eq:trfield} fails for every
marked set with zero unmarked. Write
\[
     Q_m(x,z)=P_m^{Y^\eta}(\eta x,\eta z).
\]
For each fixed $x$ only finitely many marked
sets occur as $z$ varies, by \S\ref{sec:adelbox}.
On $\mathcal R$ they have zero unmarked.
Off $\mathcal R$ both families of value spaces vanish. Thus
\begin{equation}\label{eq:trzero}
        \lim_{\mathcal V} \mathfrak d_0
                  (P^Y_{m_j}(x),Q_{m_j}(x))=0.
\end{equation}
Indeed the integral is bounded by the measure of $\mathcal R$
times the maximum of the mean distances over the finitely many
marked sets. Each mean tends to zero along $\mathcal V$.

Choose $g$ so large that $2C_1/g<c/3$.
Choose a degree-one place $v$ with $w=\eta^{-1}v\ne v$,
outside the exceptional places of \eqref{eq:trfixed}
for all the marking functions and their transforms.
Avoid also the rational primes dividing their
levels, and require $2dR_*g/\log q_v<c/3$.
This is possible by \eqref{eq:admertens}.
Indeed choose $\alpha\in\mathcal O$ with
$\eta\alpha\ne\alpha$, clearing a denominator
if necessary. For any degree-one $v$ fixed
by $\eta$, its residue field is prime, so
$\eta\alpha-\alpha\in\mathfrak p_v$. Only finitely many prime
ideals divide this nonzero difference.

Since $q_w=q_v$, the idele $\pi_v/\pi_w$
has norm one. Its image in $A_1$ is nontrivial
directly from the definition of the quotient. A principal
multiplier would have to be one at infinity, hence one
in $K$, which is impossible at $v$.
Some positive power
\[
                      u=(\pi_v/\pi_w)^l
\]
therefore has image outside $V$, by symmetry
of $V$ and the subgroup property. Fix a corresponding
marking function $Y$ as in \eqref{eq:trfixedapart}. Choose
one $x$ with $|x|\le1$ sufficiently small
for that estimate and for \eqref{eq:trfixed}
at $x,\eta(ux)$ for $Y,Y^\eta$ respectively.
Put
\[
                      y=x\pi_v^l=ux\pi_w^l .
\]
Apply \eqref{eq:trfixed} at $x$ and at $\eta(ux)$,
both times at the place $v$. In the second
application put $a=\eta(ux)\pi_v^l$. Then
$\eta y=a e$ with $e=(\eta\pi_w/\pi_v)^l$ a unit at $v$
and one elsewhere. For $z'\in\mathcal B$ and $b\in K$,
the $v$-component of $z'+ab$ is integral exactly when
$a_v b$ is integral, equivalently when the $v$-component
of $z'+aeb$ is integral. All other components agree.
Thus $T(a,z')=T(\eta y,z')$. On this set the two arguments
of $Y^\eta$ also agree at infinity and modulo its level,
since that level is a unit at $v$. The marked sets coincide
pointwise, including at the boundary of the box.
Both applications use $\Delta_{K,v}$ and
$|\eta(ux)|=|x|$, so their divisors $D_j$ agree.
Only the integration variable is transported below.
No action on the reduction spaces is required.

Changing the integration variable by $\eta$
in the second application gives
\[
 \lim_{\mathcal V}\mathfrak d_{D_j}
                (Q_{m_j}(ux),Q_{m_j}(y))\le C_1/g .
\]
Write
$P=P^Y_{m_j}$, $Q=Q_{m_j}$ and
$E_j(t)=\mathfrak d_0(P(t),Q(t))$.
On the common set of indices from \S\ref{sec:r21_idele},
the triangle inequality along
$P(ux),Q(ux),Q(y),P(y),P(x)$ gives
\[
 \mathfrak d_{D_j}(P(ux),P(x))
 \le E_j(ux)+C_1/g+E_j(y)+C_1/g,
\]
since $\mathfrak d_{D_j}\le\mathfrak d_0$.
In the $K$ normalization $\Delta_{K,v}$ has degree one,
so \eqref{eq:adliouville} at $ux,x$ adds at most
\[
 \frac{12}{m_j}+
 \frac{2dR_*g}{\log q_v}\left(1-\frac1{m_j}\right).
\]
In particular, even without \eqref{eq:trzero},
\eqref{eq:trfixedapart} forces at least one of $E_j(ux),E_j(y)$
to have ultralimit greater than $c/6$, since the two comparison
errors and the limiting height loss together are less than $2c/3$.
Under \eqref{eq:trzero} both errors tend to zero along $\mathcal V$,
so we obtain
\[
   \lim_{\mathcal V}\mathfrak d_0
          (P^Y_{m_j}(ux),P^Y_{m_j}(x))
          \le 2C_1/g+2dR_*g/\log q_v<c.
\]
This contradicts \eqref{eq:trfixedapart},
proving the theorem.
\end{proof}

\section{Coefficient extraction and the Frobenius inequality}
\label{sec:cartier}

\sectionopening{In this section, we prove the Frobenius inequality
of Proposition~\ref{prop:carfrobenius} by separating polynomial
coefficients into residue classes modulo $p$, following
\emph{constantterm}. The two rank estimates will be used in
Theorems~\ref{th:carcount} and~\ref{th:carstep}.}

The calculation with polynomials is local. We assume no action
of Frobenius on the ranked space. For the realization of the
rank and reduction operations in Theorem~\ref{th:allactions}
we continue to assume Hypothesis~\ref{hyp:bitprice}.

Keep $K,G$ as in \S\ref{sec:trfield}. For a
rational prime $p$, a finite place $v\mid p$
and $F\in G$ we use the arithmetic convention
\begin{equation}\label{eq:carfrob}
           F\alpha\equiv\alpha^p\pmod{\mathfrak p_v}
                       \quad(\alpha\in\mathcal O).
\end{equation}
We assume only this congruence for the given triple $p,v,F$.
In particular the exponent is $p$, even for $q_v>p$.
Write
$\mathcal S^T_D(m)$ for the sections of
\S\ref{sec:markjets} and $E^T_m(D)$ for
their value space $E_0(D)$, so that
$E^T_m(D)=J_{0,1}\mathcal S^T_{D+1}(m)$.
Put $s^T_m(D)=r(\mathcal S^T_D(m))$.
Assume $0\in U$ and denote $|T|$ by $R$.
Allow throughout all the conjugate marked
sets of a single $T$. We can omit a fixed
finite set of rational primes so that every
point $b$ of every set is integral at $v$
and its denominator is prime to $p$. In
fact multiply them all by a single positive
integer $h$ to get algebraic integers and exclude
$p\mid h$. Both $h$ and $h^p$ are then local units.
Since $Fh=h$, dividing the congruence for $hb$
by the congruence for $h$ in \eqref{eq:carfrob} gives
\[
                         Fb\equiv b^p\pmod{\mathfrak p_v}
\]
in the local ring.

\subsection{A reduced space of sections}\label{sec:r21_reduced}

\sectionopening{In this subsection, we construct a subspace containing both the
reduced sections at $FT$ and each component extracted at $T$.
Lemma~\ref{lem:carreduced} retains the height term needed in
Proposition~\ref{prop:carfrobenius}.}

In the $K$ normalization take $A=\delta\Delta_{K,v}$
with $\delta>0$, and denote reduction by $\rho$.
For integers $D,m,k\ge1$ let $M=p(m+k)$,
$T'=FT$. For $0\le r<p$ use the coefficient
maps
\[
 C_r f(z)=\sum_{i\ge0} f_{pi+r}z^i,\qquad
 U_r f(z)=z^r f(z^p),\qquad f(z)=\sum_i f_i z^i.
\]
With $N=n!$ as in \S\ref{sec:markjets},
the map $(C_r)_r$ takes $\mathcal P_{pD}$
isomorphically to $\mathcal P_D^p$ with
inverse $(f_r)_r\mapsto\sum_r U_r f_r$.
These are admissible permutation matrices
for fixed $p,D$. Let
\[
             \mathcal L=(C_r)_r\mathcal S^T_{pD}(M).
\]
Thus $r(\mathcal L)=s^T_M(pD)$. Write $J$
for the joint map $(J_{c,m})_{c\in T'}$
on $\mathcal P_D$ and $\Gamma_J$ for its graph.

There is a constant $C_T$ working also for
all conjugates such that
\begin{equation}\label{eq:cargraph}
          H_K(\mathcal S^{T'}_D(m))
             \le H_K(\Gamma_J)\le C_T D^2.
\end{equation}
Indeed each nonzero entry is of the form
$\binom ab c^{a-b}$ with $b\le a<DN$.
At the infinite places its modulus is at most
$(2\max(1,\max_\sigma|\sigma c|))^{DN}$,
and at finite $w$ its size is at most
$\max(1,w_{K,w}(c))^{DN}$.

Consequently $J$ has an effective simultaneous
bound $D B$ with $B$ independent of $m,D$,
as in \eqref{eq:redbinomial}. Its graph has
degree zero at twists $(0,DB)$ by
\eqref{eq:inftwist}. Moving every twist to
$DB$ can only increase the degree, which is
then $-H_K(\Gamma_J)+D^2\partial_K B$ by
common translation and rank $D$. This proves
the second inequality. Intersect the graph
with the neutral constraint
\[
          Y=W^D\times\prod_{c\in T'}(M'_c)^m,
                       \qquad M'_{Fb}=M_b .
\]
By \eqref{eq:reddefsum} the height does not
increase. Projecting onto the first factor gives
the first inequality by \eqref{eq:divdefect}.

\begin{lem}\label{lem:carreduced}
If $0<\delta\le k\log q_v$, there is a
specified subspace $S\subseteq W_A^D$
satisfying
\begin{align*}
    \rho\mathcal S^{T'}_D(m)&\subseteq S,\qquad
                          \rho\mathcal L\subseteq S^p,\\
                r_A(S)&\le s^{T'}_m(D)
             +\frac{C_T D^2-H_K(\mathcal S^{T'}_D(m))}{\delta}.
\end{align*}
\end{lem}
\begin{proof}
By Corollary~\ref{cor:redblock}, $J$ reduces,
since all its entries are integral at $v$.
Take $S$ to be the projection of
$\rho\Gamma_J\cap\rho Y$ to $W_A^D$. Since $\rho\Gamma_J$
is the graph of the reduced map, this projection is injective
on the intersection. Its image consists of those polynomials
whose reduced jets at each $c$ lie in $(\rho M'_c)^m$.
The first inclusion follows by Proposition~\ref{prop:redalgebra}.
The rank bound follows from \eqref{eq:reddefsum}
for $\Gamma_J,Y$, by \eqref{eq:cargraph}.
Here we have retained the subtracted height
$H_K(\Gamma_J\cap Y)$, which dominates the
height of its projection $\mathcal S^{T'}_D(m)$.

Fix $b\in T$, $c=Fb$. On $\mathcal P_{pD}$
put
\[
             H_b f(z)= f(z)-(J_{b,M} f)(z-b),
\]
evaluating the jet polynomial at $z-b$.
If $M>pD$, the jet recovers the whole polynomial and $H_b=0$.
Otherwise both terms have degree $<pDN$. Consider the matrices
\begin{equation}\label{eq:carerr}
              J_{c,m} C_r H_b U_s:
                        \mathcal P_D\longrightarrow\mathcal P_m
                   \qquad(0\le r,s<p).
\end{equation}
They are admissible by the preceding formulas
and Lemma~\ref{lem:jetbounds}. We claim that
all their entries have order at least $kN$
at $v$.

For the monomial $z^a$, $0\le a<DN$, expand
$z^{pa+s}$ at $b$ and subtract the terms of degree $<MN$
in $z-b$. This gives
\[
 H_b U_s(z^a)=(z-b)^{p(m+k)N}Q(z),\qquad Q\in\mathcal O_{K,v}[z],
\]
since $b$ is integral at $v$. In the same ring write
\[
           (z-b)^p=z^p-c+E(z),\qquad
                    E(z)\equiv0\pmod{\mathfrak p_v}.
\]
Indeed the residue field has characteristic $p$ and
$c\equiv b^p$ there. Put $L=(m+k)N$. Collecting exponents
modulo $p$ gives $C_r(h(z^p)f(z))=h(z)C_r f(z)$, whence
\[
 C_r H_b U_s(z^a)=
 \sum_{t=0}^{L}\binom Lt (z-c)^{L-t} C_r(E^t Q)(z).
\]
Every coefficient of $C_r(E^t Q)(c+z)$ lies in
$\mathfrak p_v^t$ locally, since extraction selects coefficients
and translation by $c$ uses integral binomial coefficients and
powers of the integral element $c$. Only $t\ge L-i$ can
contribute to the coefficient of $z^i$ after translating the
displayed sum by $c$. Thus for $0\le i<mN$ the entry in
jet row $i$ has order at least
\[
                      L-i\ge kN+1 .
\]
In particular the first $j$ blocks of rows, $1\le j\le m$,
reduce to zero even at depth $(m+k-j)\log q_v$ by
Corollary~\ref{cor:redblock}. For the entire matrix we use
$j=m$. This estimate uses only one factor of $\mathfrak p_v$
per error factor and works also at ramified places satisfying
\eqref{eq:carfrob}.

On the tuple $f_s=C_s f$, $f\in\mathcal S^T_{pD}(M)$,
we have
\[
   J_{c,m} f_r-\sum_{s=0}^{p-1} J_{c,m} C_r H_b U_s f_s
                      =J_{c,m} C_r (1-H_b) f\ \in\ (M'_c)^m .
\]
Indeed the right side is obtained from $J_{b,M}f\in M_b^M$
by admissible blocks acting at the polynomial site alone.
The support of $M_b=M'_c$ omits this site, so these blocks
preserve the indicated condition. By Corollary~\ref{cor:redblock}
the matrices \eqref{eq:carerr} reduce to zero.
Consequently the left side, viewed as a map
on the tuple, reduces to the reduced jet on
component $r$. Proposition~\ref{prop:redalgebra}
gives the required membership in
$(\rho M'_c)^m$ for every tuple in $\rho\mathcal L$.
This proves the second inclusion.
\end{proof}

\subsection{Comparison of first blocks}\label{sec:r21_firstblocks}

\sectionopening{In this subsection, we compare the first $j$ coefficient blocks
before and after reduction. Proposition~\ref{prop:carfrobenius}
bounds the excess of value spaces, while \eqref{eq:carcount}
bounds the section ranks in \S\ref{sec:carcount}.}

\begin{prop}\label{prop:carfrobenius}
Let $j\ge1$, $E\ge0$ be integers with
$E+jR<D$ and assume $0<\delta\le k\log q_v$.
With
\[
       X=E^{T'}_m(E),\qquad
       Z=E^T_M\big(p(D+jR)\big)
\]
one has
\begin{equation}\label{eq:carfrobenius}
  j\,\operatorname{exc}(\rho X,\rho Z)+
       \frac{s^T_M(pD)}{p}
             \le s^{T'}_m(D)+\frac{C_T D^2}{\delta}.
\end{equation}
\end{prop}

\begin{proof}
Let $\pi$ project onto the first $j$ blocks.
There are two inclusions before reduction,
\begin{equation}\label{eq:carjets}
           X^j\subseteq\pi\mathcal S^{T'}_D(m),\qquad
                   \pi^p\mathcal L\subseteq (Z^j)^p,
\end{equation}
where $\pi^p$ acts separately on the $p$
components. For the first inclusion take a section of size
$E+1$ with given initial block in $X$. Apply Lemma~\ref{lem:jetdiff}
at zero with $k=j$ in that lemma and with the lower triangular
matrix sending $(x_0,\ldots,x_{j-1})$ to the tuple having $x_0$
in a prescribed position and zero elsewhere. The resulting
section has size at most $E+1+jR\le D$. Summing over the $j$
positions proves the inclusion.

For the second inclusion fix $r<p$ and
$i<j$. Block $i$ of $C_r f$ consists of
the coefficients of $f$ with indices
$p(iN+l)+r$, $0\le l<N$. On the first $pj$
blocks of $f$ send each selected coefficient to position
$(pj-1)N+l$ and set all other coefficients of that jet to zero.
This is lower triangular since the difference
of the indices is
\[
          p(j-1-i)N+(p-1)(N-l)-r\ge0 .
\]
Indeed $N-l\ge1$ and $r\le p-1$, with equality in the
index comparison possible at $i=j-1$, $l=N-1$, $r=p-1$.
The matrix is admissible, with entries zero or one.
The first consequence of Lemma~\ref{lem:jetdiff}
therefore puts this single resulting block
in $E^T_M(pD+pjR)$, proving \eqref{eq:carjets}.

Put $P=\mathcal S^{T'}_D(m)$ and take $S$
from Lemma~\ref{lem:carreduced}. Since
$\pi\rho P\subseteq\pi S$ and
$(\rho X)^j\subseteq\rho(\pi P)$,
\begin{align*}
   \operatorname{exc}\big((\rho X)^j,\pi S\big)
       &\le r_A(\rho(\pi P))-r_A(\pi\rho P)\\
       &\le \frac{H_K(P)-H_K(P\cap\ker\pi)-H_K(\pi P)}{\delta}
\end{align*}
by \eqref{eq:redtwist} and \eqref{eq:divdefect}. Indeed
$\pi\rho P$ lies in both $\pi S$ and $\rho(\pi P)$, and its
rank is $\ell_A(\pi;P)/\delta$. Also
$\pi^p\rho\mathcal L\subseteq((\rho Z)^j)^p$
by \eqref{eq:redtwist} and \eqref{eq:carjets}.
Since $\rho\mathcal L\subseteq S^p$
and its projection lies in $((\rho Z)^j)^p$, we may replace
the second argument of the excess below by the smaller
$\pi^p\rho\mathcal L$. The resulting rank difference is at
most $r_A(S^p)-r_A(\rho\mathcal L)$ by rank-nullity. Thus
\[
   \operatorname{exc}\big((\pi S)^p,((\rho Z)^j)^p\big)
                   \le p\,r_A(S)-s^T_M(pD).
\]
Apply the triangle inequality for excess through $(\pi S)^p$.
By additivity on products, division by $p$ gives
\[
 j\,\operatorname{exc}(\rho X,\rho Z)
 \le \frac{H_K(P)-H_K(P\cap\ker\pi)-H_K(\pi P)}{\delta}
       +r_A(S)-s^T_M(pD)/p.
\]
Inserting the estimate of Lemma~\ref{lem:carreduced} cancels
$H_K(P)/\delta$. Moving the two remaining height terms to
the left adds the nonnegative quantity
$(H_K(P\cap\ker\pi)+H_K(\pi P))/\delta$ to the left side of
\eqref{eq:carfrobenius}, proving the assertion with this improvement.
\end{proof}

There is also a smaller choice of target when
$h=|T\setminus U|\ge1$. In this case it suffices to assume
$E+jh<D$ and one may take
\[
                   Z=E^T_M\big(p(D+j(h-1))\big).
\]
Indeed $T'$ has the same number of marked points.
For the first inclusion in \eqref{eq:carjets} use
\eqref{eq:jetlocalcost} to reach size $E+1+jh\le D$.
For the second, the same construction with $pj$ blocks requires
$pjh$ extra blocks. Only the last block of this jet can
be nonzero. Division by $z^{(pj-1)N}$ therefore leaves at most
$pD+pjh-(pj-1)$ blocks and preserves the marked conditions
since zero is unmarked. Taking the initial value subtracts
one from this size index, giving the stated target. The rank
argument, including both height terms, is unchanged.

In particular, without using the projections,
the inclusion $\rho\mathcal L\subseteq S^p$
alone gives
\begin{equation}\label{eq:carcount}
 \frac{s^T_{p(m+k)}(pD)}p\le
              s^{FT}_m(D)+\frac{C_T D^2}{\delta}
                          \qquad(D\ge1).
\end{equation}
No degree-one condition on $v$ was used
in these estimates. The $p$ in extraction
is the rational prime, even when $q_v>p$.

\section{Limiting section ranks and congruence of value spaces}
\label{sec:carcount}

\sectionopening{In this section, we prove that the normalized section
ranks of all conjugate marked sets have the same limit
(Theorem~\ref{th:carcount}). We use this limit in
Theorem~\ref{th:carstep} to compare reduced value spaces at
multiplicities $m$ and $pm$. Corollary~\ref{cor:carmean} gives the mean
distance estimate needed in \S\ref{sec:fieldcurve}.}

For the subspace assertions we keep the hypotheses of
\S\ref{sec:cartier}, including Hypothesis~\ref{hyp:bitprice} in the
construction of the ambient system. Lemma~\ref{lem:cargenerate}
is independent of those hypotheses.

\subsection{Which Frobenius elements are needed}\label{sec:r21_generate}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cargenerate} by counting degree-one places in an intermediate field. For Theorem~\ref{th:carcount} we need no density estimate for an individual conjugacy class.}

\begin{lem}\label{lem:cargenerate}
Outside a finite set of rational primes,
at each $v\mid p$ there is a unique $F_v\in G$
satisfying \eqref{eq:carfrob}. It is the
identity for $f_v=1$. For each finite deletion
of rational primes the remaining such elements
generate $G$. In fact those elements occurring
over infinitely many rational primes already
generate $G$. More precisely, for fixed $c>1$ and every
proper subgroup $H<G$,
\[
 \sum_{\substack{X<p\le cX\\ \exists v\mid p:\ F_v\notin H}}
          \frac{\log p}{p}\ \ge\ \tfrac12\log c-o(1)
                   \qquad(X\to\infty),
\]
uniformly in $H$. Here we use all places over each prime.
\end{lem}
\begin{proof}
Choose an integral primitive element $\alpha$
of $K$. The $d$
embeddings into $\overline{\Q}$ are distinct
by separability and have image $K$ by normality.
Their number follows by adjoining finitely
many generators successively, since at each
step an embedding extends once for each distinct
root of the transformed minimal polynomial.
Choose a rational linear combination of a basis
on which their values are pairwise distinct.
Indeed the product of their pairwise differences
as linear forms is a nonzero polynomial, which
cannot vanish on all rational tuples by induction
on the number of variables. Clear denominators
to obtain $\alpha$. Its minimal polynomial
has at least $d$ roots and degree at most $d$,
proving primitivity. There is a nonzero integer
$B$ with $B\mathcal O\subseteq\Z[\alpha]$ by
the full lattice property.

Omit primes dividing $B$ or the discriminant
of the minimal polynomial. Modulo $\mathfrak p_v$
the roots $\sigma\alpha$, $\sigma\in G$, are
distinct, and $\alpha^p$ is one of these roots
modulo $\mathfrak p_v$. This defines $F_v$
uniquely and gives \eqref{eq:carfrob}, first
for $\Z[\alpha]$ and then for $\mathcal O$
by clearing $B$. The degree-one case follows
since the residue field is then prime.

Fix a proper subgroup $H$ and call a prime good for $H$
if it avoids the exclusions above and every $F_v$ over it
belongs to $H$. Some coefficient $\beta$ of
\[
                   \prod_{\sigma\in H}(X-\sigma\alpha)
\]
lies outside $\Q$, since an element of $G$
outside $H$ changes the set of roots. Every
coefficient is fixed by $H$, so $L=\Q(\beta)$
has degree $d'>1$ and is fixed pointwise by
all $F_v$ over good primes. Every place $w$ of $L$
over a good $p$ extends to a $v$ of $K$
by \eqref{eq:fieldweights}. Each integer of
$L$ is therefore congruent to its $p$-th power
modulo $w$. Its residue field has at most
$p$ elements by the root bound for $X^p-X$,
so $f_w=1$. After excluding the discriminant
as in \S\ref{sec:adchart}, there are exactly
$d'$ such places over each $p$ by the degree
formula. Thus for sufficiently large $X$,
\[
 d'\sum_{\substack{X<p\le cX\\p\ \mathrm{good\ for}\ H}}
       \frac{\log p}{p}
 \le \sum_{\substack{w\ \mathrm{in}\ L,\ f_w=1\\X<q_w\le cX}}
            \frac{\log q_w}{q_w}
 =\log c+o(1)
\]
by \eqref{eq:adwindows} with initial point $\log X$ and width
$\log c$. Subtract the bound for the good primes from the
corresponding sum for $\Q$. This gives the claimed lower
bound, even with $1-1/d'$ in place of $1/2$. There are only
finitely many subgroups and we fix one $\beta$ for each,
so the thresholds and errors can be taken uniformly.

Consequently the elements over each sufficiently large
interval $(X,cX]$ generate $G$, since otherwise their own
subgroup contradicts the positive lower bound. Any finite
deletion misses all sufficiently large intervals of this form.
Since $G$ is finite, elements occurring over only finitely many
rational primes may all be discarded at once. For generation
alone one may also use \eqref{eq:admertens} for $L$ and $\Q$
up to $X$, which gives weight at least
$(1-1/d')\log X-O_L(1)$ outside the good primes.
\end{proof}

\subsection{Convergence of counts}\label{sec:r21_counts}
\sectionopening{In this subsection, we prove Theorem~\ref{th:carcount}. Degree-one places give convergence for a fixed marked set, and Lemma~\ref{lem:cargenerate} identifies the limits for its conjugates.}

For $m\ge1$ and real $a\ge0$ put
\[
     f^T_m(a)=\frac{s^T_m(\lfloor am\rfloor)}m,\qquad
               B^T_m(a)=E^T_m(\lfloor am\rfloor).
\]
By \eqref{eq:marksum},
$0\le s^T_m(D+1)-s^T_m(D)\le1$ for $D\ge0$. For integers
$l\ge0$ one has
\begin{equation}\label{eq:carthick}
 s^T_m(D)-lR\le s^T_{m+l}(D)\le s^T_m(D),
          \qquad E^T_{m+l}(D)\subseteq E^T_m(D).
\end{equation}
Indeed extending the jets imposes at most
$lR$ blocks of additional conditions. At each $b$ the $l$
new blocks must belong to $M_b^l$, so the codimension
is at most $l\sum_{b\in T}(1-r(M_b))$ by rank-nullity.

\begin{thm}\label{th:carcount}
The functions $f^{\sigma T}_m$ converge,
uniformly on $[0,\infty)$ and simultaneously for all
$\sigma\in G$, to one nondecreasing convex $1$-Lipschitz
function $f^T$. Write $B=\sum_{b\in T}(1-r(M_b))$ and
let $I_m^{\sigma T}$ interpolate $f_m^{\sigma T}$ linearly
on the grid $m^{-1}\Z_{\ge0}$. For each $\sigma$,
\[
 f^T(a)=\inf_{m\ge1}\big(I_m^{\sigma T}(a)+B/m\big).
\]
\end{thm}
\begin{proof}
Take $h>0$, $k=\lceil hm\rceil$ and
$\delta=hm\log p$. Thus $\delta\le k\log q_v$.
For $D=\lfloor am\rfloor\ge1$ use
\eqref{eq:carcount} and \eqref{eq:carthick}
at $pD$ with added jet length $pk$. More explicitly,
\[
 s_m^{FT}(D)\ge
 \frac{s_{pm}^T(pD)-pkR}{p}-\frac{C_T D^2}{\delta}.
\]
Increasing the argument $pD$ to $\lfloor apm\rfloor$ increases the
rank by less than $p$. Dividing by $m$ and using $k\le hm+1$ gives
\begin{equation}\label{eq:carcountstep}
 f^T_{pm}(a)\le f^{FT}_m(a)+hR+
           \frac{R+1}{m}+\frac{C_T a^2}{h\log p}.
\end{equation}
The inequality holds for $D=0$ as well
since the left side is then at most $1/m$.

Fix $a$ and any $c>1$. For each fixed $m$
and every sufficiently large integer $b$ use
Corollary~\ref{cor:adwindows} to find a
degree-one place of norm $p$ with
\[
                   b/(cm)<p\le b/m .
\]
All excluded rational primes can be avoided.
Now $F=1$ works and $pm\le b$. By
\eqref{eq:carthick} and the increment bound,
\[
        f^T_b(a)\le\frac{pm}{b}f^T_{pm}(a)
                        +a(1-pm/b)+1/b.
\]
Taking the upper limit over $b$ with $m$
fixed gives
\[
       \limsup_{b\to\infty} f^T_b(a)
                  \le f^T_m(a)+hR+\frac{R+1}m+a(1-1/c).
\]
The upper limit is finite since $0\le f_b^T(a)\le a$.
The prime tends to infinity with $b$ for fixed $m,c$,
so the last term of \eqref{eq:carcountstep} has disappeared
for every fixed $h>0$. Take the lower limit over $m$, then
let $h\downarrow0$, $c\downarrow1$. This proves pointwise
convergence for each marked set.

For any $F$ occurring over infinitely many
rational primes, let $p$ tend to infinity
along such primes in \eqref{eq:carcountstep}
with $m$ fixed, then let $m\to\infty$ and
$h\downarrow0$. Thus $f^T(a)\le f^{FT}(a)$.
Apply the same argument around the finite
cycle of $F$ to obtain equality. By
Lemma~\ref{lem:cargenerate} this identifies
all the limits.

The bound on the increments gives
\[
 |f^T_m(a)-f^T_m(b)|\le |a-b|+1/m.
\]
It proves the Lipschitz assertion in the
limit and gives uniform convergence on bounded
intervals by a finite mesh. There are only
finitely many sets in the orbit. Finally
interpolate the values at multiples of $1/m$
linearly. The successive slopes are the ranks
of $E^T_m(i)$ by \eqref{eq:marksum}, and are
nondecreasing. The interpolants are convex
and differ from the given functions by at
most $1/m$. Passing to the limit in the
convexity inequality proves convexity of $f^T$.
For $a\ge R$, \eqref{eq:markrank} gives
$f_m^{\sigma T}(a)=\lfloor am\rfloor/m-B$, so the limiting
function there is $a-B$ and the error is at most $1/m$.
This extends uniform convergence to the entire half-line.

Finally fix $m$ and a grid point $a=D/m$ with $D\ge1$.
Use degree-one primes tending to infinity, now with $k=1$
and $\delta=\log p$. Adding $p$ jet blocks requires at most
$pB$ by the codimension estimate above. Hence
\eqref{eq:carcount} with $F=1$ gives
\[
 f_{pm}^{\sigma T}(D/m)
 \le \frac{s_{p(m+1)}^{\sigma T}(pD)+pB}{pm}
 \le f_m^{\sigma T}(D/m)+\frac Bm+\frac{C_T D^2}{m\log p}.
\]
Letting $p$ tend to infinity gives the upper bound at every
grid point, including zero by direct evaluation. Convexity
bounds $f^T$ between consecutive grid points by the chord
joining its endpoint values, hence by $I_m^{\sigma T}+B/m$.
These upper bounds converge to $f^T$, proving the infimum
formula.
\end{proof}

\subsection{A uniform congruence}\label{sec:r21_congruence}
\sectionopening{In this subsection, we bound the excess in one direction after a small shift of $a$ (Theorem~\ref{th:carstep}). Equality of mean ranks then gives a symmetric estimate at the original argument (Corollary~\ref{cor:carmean}).}

\begin{thm}\label{th:carstep}
For every $0<\epsilon<1$ there are $h>0$ and
thresholds $p_0,m_0$ such that, whenever
$p>p_0$, $m>m_0$, $v\mid p$ and $F$ satisfies
\eqref{eq:carfrob}, one has
\begin{equation}\label{eq:carstep}
   \operatorname{exc}\big(\rho B_m^{FT}(a),
                            \rho B_{pm}^T(a+\epsilon)\big)
                \le\epsilon\qquad (0\le a\le R),
\end{equation}
where $\rho$ is reduction at
$A=hm\log p\,\Delta_{K,v}$. This holds also
with $T$ replaced by any conjugate.
\end{thm}
\begin{proof}
Take $\eta=\epsilon/(8R)$, $j=\lceil\eta m\rceil$,
$E=\lfloor am\rfloor$ and $D=E+jR+1$. Here $R\ge1$ since $0\in T$.
Thus $E+jR<D$ and $D+jR\le am+\epsilon m/4+2R+1$.
Uniformly for $0\le a\le R$ and all sufficiently large $m$,
\[
          D+jR\le (a+\epsilon)m,\qquad D/m\le R+1.
\]
Take $h>0$ so small that $hR<\epsilon\eta/4$
and use $k=\lceil hm\rceil$, $\delta=hm\log p$.
In \eqref{eq:carfrobenius} the second value
space in the excess is contained in
$B_{pm}^T(a+\epsilon)$ by \eqref{eq:carthick}
and the degree bound. Reduction preserves
inclusion. Thus, writing $e$ for the left
side of \eqref{eq:carstep}, we obtain

\begin{align*}
 \eta e&\le f^{FT}_m(D/m)- f^T_{pm}(D/m)
           +\frac{kR}m+\frac{C_T (R+1)^2}{h\log p}.
\end{align*}
Indeed $j/m\ge\eta$, and replacing $s^T_{p(m+k)}(pD)$ by
$s^T_{pm}(pD)$ contributes at most $pkR/(pm)$ by \eqref{eq:carthick}.
By Theorem~\ref{th:carcount} choose one threshold beyond
which every conjugate count differs from $f^T$ by less
than $\epsilon\eta/8$ on the whole half-line. Both $m$ and
$pm$ exceed this threshold as soon as $m$ does. Hence the
difference of counts at the moving argument $D/m$ has absolute
value less than $\epsilon\eta/4$, independently of $p,v,F,a$. Also
$kR/m\le hR+R/m<\epsilon\eta/2$ for large $m$.
Choose $p_0$ for the last term to be less
than $\epsilon\eta/4$, increasing it also
to accommodate the finite exclusions.
\end{proof}

Averaging \eqref{eq:carstep} gives a symmetric
estimate. Put
\[
       b_T=1-\frac1R\sum_{b\in T}(1-r(M_b)).
\]
For all $m\ge1$ the exact mean rank is
\begin{equation}\label{eq:carmean}
         \frac1R\int_0^R r(B_m^T(a))\,da
             =\frac{s^T_m(mR)}{mR}=b_T
\end{equation}
by \eqref{eq:marksum} and \eqref{eq:markrank}.
This holds also after reduction and for each
conjugate. All these integrals are finite
sums of step values with interval weights.

\begin{cor}\label{cor:carmean}
Under the hypotheses of Theorem~\ref{th:carstep}, let
$H=|T\setminus U|$ be the number of marked points. Then
\[
       \frac1R\int_0^R
             d_A(B_m^{FT}(a),B_{pm}^T(a))\,da
                 \le 2\epsilon H/R\le 2\epsilon .
\]
\end{cor}
\begin{proof}
For $U=\rho B_m^{FT}(a)$ and $V(a)=\rho B_{pm}^T(a)$ we have
\[
 \operatorname{exc}(U,V(a))
 \le \operatorname{exc}(U,V(a+\epsilon))+r(V(a+\epsilon))-r(V(a)).
\]
Indeed the rank identity for the sum and intersection of
$U\cap V(a+\epsilon)$ and $V(a)$ bounds the increase of the
intersection rank by $r(V(a+\epsilon))-r(V(a))$.
For $a<1$ the two original spaces equal the intersection of
all marks by the calculation preceding \eqref{eq:markrank}.
For $a\ge H$ both are full by \eqref{eq:markrank}.
Thus if $H\le1$ the distance vanishes everywhere. Otherwise
we need only integrate the excess on $[1,H)$. The shifted
excess contributes at most $\epsilon(H-1)$ by
\eqref{eq:carstep}, and the rank difference contributes
\[
 \int_H^{H+\epsilon}r(V(t))\,dt-
 \int_1^{1+\epsilon}r(V(t))\,dt\le\epsilon .
\]
The reduced distance equals
$2\operatorname{exc}(U,V(a))+r(V(a))-r(U)$.
Integrating, the last two terms cancel by \eqref{eq:carmean}.
Dividing the resulting bound by $R$ proves the claim.
\end{proof}

There is also an unshifted pointwise comparison. Fix
$a\in(0,R)$ where $f^T$ is differentiable. Given $\tau>0$,
one can choose $h>0$ and independent thresholds for $p,m$
so that the same distance at $a$ is less than $\tau$ for
all admissible triples and conjugates. Indeed the right slope
of $I_n^{\sigma T}$ at $t$ equals $r(B_n^{\sigma T}(t))$.
For $0<\epsilon<u<a$ and $t=a,a+\epsilon$, convexity
bounds this slope below and above respectively by
\[
 \frac{I_n^{\sigma T}(a)-I_n^{\sigma T}(a-u)}u,\qquad
 \frac{I_n^{\sigma T}(a+2u)-I_n^{\sigma T}(a+u)}u .
\]
Choose $u$ so the corresponding slopes of $f^T$ differ by
less than $\tau/12$, then take $\epsilon<\min(u,1,\tau/8)$
and use Theorem~\ref{th:carstep}. By uniform convergence,
increasing the multiplicity threshold puts all three ranks
$r(U),r(V(a)),r(V(a+\epsilon))$ in a common interval of
length less than $\tau/6$. Reduction preserves ranks.
The excess inequality and distance identity above now give
a bound of $2\epsilon+3\tau/6<\tau$.

\section{Simultaneous arithmetic data on the stretched scale}
\label{sec:fieldcurve}

\sectionopening{In this section, we construct the separating maps of
Theorem~\ref{th:fieldcurve} in the same system as the idele maps and
the rational map. We follow the arithmetic construction of
\emph{constantterm}. In \S\ref{sec:fieldaction} we use the congruences
of these maps to define a right action.}

We retain the hypotheses of \S\ref{sec:carcount} and use
Theorem~\ref{th:stretchexact} for the passage to the stretched system.
The choices of separating maps for different fields need not be compatible.

\begin{thm}\label{th:fieldcurve}
Take all finite Galois subfields $K$ of
$\overline{\Q}$ and put $G_K=\operatorname{Gal}(K/\Q)$.
The stretched system in Theorems~\ref{th:adfaithful}
and~\ref{th:trdescend} may be chosen to have
also the following property. For each $K$ and
$\gamma\ne1$ in $G_K$ there is a map
\[
       A:\R\times G_K\longrightarrow
                          \{\text{specified subspaces of }W\}
\]
with $A(0,\gamma)\ne A(0,1)$, satisfying for
some $C$ and all $s,t\in\R$, $\sigma\in G_K$,
\begin{align}
           H(A(t,\sigma))&\le C e^t, \label{eq:fieldht}\\
 \operatorname{dist}(A(t,\sigma),A(s,\sigma))
                   &\le 2(1-e^{-|t-s|}). \label{eq:fieldcont}
\end{align}
For each $\epsilon>0$ there is $h>0$ such that
for all sufficiently large rational primes $p$,
every $v\mid p$, every $F$ satisfying
\eqref{eq:carfrob} and all $t,\sigma$,
\begin{equation}\label{eq:fieldcong}
       d_{h e^t \log p\, E_{K,v}}
                    (A(t+\log p,\sigma F),A(t,\sigma))
                     \le\epsilon .
\end{equation}
Here $H$ is in the common normalization, and
$E_{K,v}$ is as in \eqref{eq:rayparts}.
\end{thm}

\subsection{A common interval for all multiplicities}\label{sec:r21_multiplicity}
\sectionopening{In this subsection, we compare two multiplicities on a single interval and approximate the resulting spaces by spaces of controlled height. Both estimates enter the proof of Theorem~\ref{th:fieldcurve}.}

For functions on $[0,R)$ write
$\langle\,\cdot\,\rangle$ for normalized Lebesgue
integration.
\begin{lem}\label{lem:r21_multiplicity}
For $m'\ge m\ge1$ the mean distance between $B_{m'}^T$ and
$B_m^T$ is at most $2(1-b_T)(1-m/m')$, with $b_T$ as in
\eqref{eq:carmean}.
\end{lem}
\begin{proof}
In the notation of \S\ref{sec:carcount},
\[
       B_{m'}^T(a)\subseteq B_m^T(a m'/m)
\]
by \eqref{eq:carthick}. Since $B_m^T$ is
increasing, this implies
\begin{align*}
 \left\langle\operatorname{exc}(B_{m'}^T(a),B_m^T(a))\right\rangle
 &\le\left\langle r(B_m^T(a m'/m))-r(B_m^T(a))\right\rangle\\
 &=(1-b_T)(1-m/m').
\end{align*}
Indeed the two indices in the inclusion are identical since
$\lfloor m(a m'/m)\rfloor=\lfloor m'a\rfloor$.
After changing variables, the first mean rank on the right
is $(m/m')b_T+1-m/m'$, since the space is full from $R$
onward by \eqref{eq:markrank}. The two unscaled mean ranks
are equal by \eqref{eq:carmean}, so the two directions of
excess have equal integrals. Adding them gives
\begin{equation}\label{eq:fieldcontfinite}
   \left\langle\operatorname{dist}(B_{m'}^T(a),B_m^T(a))\right\rangle
                 \le2(1-b_T)(1-m/m')\le2(1-m/m').
\end{equation}
\end{proof}

Choose a nonzero integer $\xi$ clearing all
the denominators of $1/(a-b)$ for pairs of
distinct points in each conjugate configuration.
Choosing a sufficiently large $R_1$ gives
\eqref{eq:markrad} with size $R_1$ for all
of them. For each $T$ in this finite family
and $m\ge1$ let $Q^T_m$ have constant value
$B_{0,i}$ from Theorem~\ref{th:marklow} on
$[iR/m,(i+1)R/m)$. Thus

\begin{align}
        \langle H_K(Q_m^T)\rangle
              &\le \tfrac16 d_K R_1 R (m+3/2), \label{eq:fieldlow}\\
 \left\langle\operatorname{dist}(B_m^T,Q_m^T)\right\rangle
              &\le 3(1-r(V_m^T(0)))/m . \label{eq:fieldnear}
\end{align}
For $m=1$ the height vanishes by \eqref{eq:marksmall}.
Otherwise retain the point zero alone in \eqref{eq:marksmallsharp}
and divide by $m$. Since $\lfloor m^2/4\rfloor/m^2\le1/4$,
this gives the first bound.
On interval $i$ one has $iR\le\lfloor am\rfloor<(i+1)R$.
Thus both spaces lie between $V_m^T(i)$ and $V_m^T(i+3)$
by monotonicity and \eqref{eq:marknear}. Their distance is
the rank of their sum minus that of their intersection, so
it is bounded by the difference of the two enclosing ranks.
Summing these differences cancels all but the last three
ranks minus the first three, counting overlapping terms on
both sides when $m<3$. This proves \eqref{eq:fieldnear}.
For the left endpoint values alone the same argument uses
$i+1$ and gives mean error at most $1/m$.

\subsection{Construction and limit}\label{sec:r21_stretch}
\sectionopening{In this subsection, we prove Theorem~\ref{th:fieldcurve} by averaging on a common subdivision. The choice $T_\sigma=\sigma^{-1}T$ accounts for right multiplication by Frobenius in \eqref{eq:fieldcong}.}

\begin{proof}[Proof of Theorem~\ref{th:fieldcurve}]
Use the original system at every step
and choose the positive integers $e_j$ to
exceed the simultaneous thresholds for the
idele maps and to be divisible by $j!$.
Fix $K,\gamma$ as in the theorem. Use
Theorem~\ref{th:trfield} at $m_j=e_j$ with
$\eta=\gamma^{-1}$ to find $T$. Put
\[
     T_\sigma=\sigma^{-1}T,\qquad
     m_j(t)=\lceil e^t e_j\rceil,\qquad
     L_j= R\cdot\big(\lceil e^j e_j\rceil\big)! .
\]
For $|t|\le j$, the $L_j$ equal subintervals
of $[0,R)$ refine all the intervals of
constancy just used for $B_{m_j(t)}^{T_\sigma}$
and $Q_{m_j(t)}^{T_\sigma}$. In fact each
$m_j(t)R$ divides $L_j$. With $m=m_j(t)$, the endpoints
$i/m$ and $iR/m$ have subdivision indices $iL_j/(mR)$
and $iL_j/m$ respectively. Both are integers.
Thus, although $t$ ranges over an interval, only finitely many
multiplicities occur at step $j$. Use the same map $F_{L_j}$ of
Lemma~\ref{lem:thetaavg} for every sequence at this step.

Define $Z_j(t,\sigma)$ as its value on the
sequence of values of $Q_{m_j(t)}^{T_\sigma}$
on these subintervals, in order. Put it zero
for $|t|>j$. Define $A(t,\sigma)$ to
be the class of this sequence in
Theorem~\ref{th:stretchexact}. The exact mean
height rule and \eqref{eq:fieldlow} show
membership in that system and
\eqref{eq:fieldht}, since $m_j(t)/e_j\to e^t$.
More explicitly, in the common normalization
\[
 \frac{H(Z_j(t,\sigma))}{e_j}
 \le \frac{R_1 R}{6}\frac{m_j(t)+3/2}{e_j},
\]
since $H_K=d_K H$. Hence one may take $C=R_1R/6$.
The upper bound passes to the limit by the height criterion
of Theorem~\ref{th:stretchexact}.

For any fixed $s,t,\sigma,\tau$ and any original
divisor $D$ effective of positive degree, or
$D=0$, we have
\begin{align}
 &d_{\widehat D}(A(s,\sigma),A(t,\tau))\notag\\
 &=\lim_{\mathcal V}\left\langle
       d_{e_jD}\big(B_{m_j(s)}^{T_\sigma}(a),
                    B_{m_j(t)}^{T_\tau}(a)\big)\right\rangle .
            \label{eq:fieldmetric}
\end{align}
Indeed apply \eqref{eq:strvol} to the graph
of addition as in \eqref{eq:thetalimit}, or
use rank convergence for $D=0$. At each
sufficiently large step we have the exact
mean metric for the $Q$ functions. Replacing
them by $B$ changes the mean by at most
$3/m_j(s)+3/m_j(t)$ by \eqref{eq:fieldnear}, since reduction
does not increase distance.
For $s\le t$ the ratio $m_j(s)/m_j(t)$ tends to $e^{s-t}$.
Formula \eqref{eq:fieldcontfinite} therefore gives
\eqref{eq:fieldcont} even with coefficient $2(1-b_T)$,
since conjugation retains the marks.

At $s=t=0$, $\sigma=1,\tau=\gamma$ and $D=0$,
the right side of \eqref{eq:fieldmetric} is
positive. Indeed on each of the $e_j$ intervals
of length $R/e_j$, replacing each $B$ by its
left endpoint value changes the mean distance by at most $2/e_j$.
The resulting limit is
precisely \eqref{eq:trfield}.

For \eqref{eq:fieldcong}, choose $0<\epsilon'<1$
with $2\epsilon'\le\epsilon$. Let $h_0$ be
given by Theorem~\ref{th:carstep} for
$\epsilon'$, and put $h=h_0/d_K$. Take any
prime above its threshold, with $v,F$ as
stated, and fix $t,\sigma$. In
\eqref{eq:fieldmetric} use the two arguments
in \eqref{eq:fieldcong} and take
\[
                 D=h e^t\log p\, l_{K,v}\Delta_{K,v}.
\]
The hat of this divisor is exactly the one
in \eqref{eq:fieldcong}. Write $m=m_j(t)$.
Since $0\le pm-m_j(t+\log p)<p$, replacing $m_j(t+\log p)$ by
$pm$ changes the mean distance by at most $2(p-1)/(pm)$ by
\eqref{eq:fieldcontfinite}. This tends to zero. Moreover
\[
       e_jD\le h_0 m\log p\,\Delta_{K,v},
         \qquad F T_{\sigma F}=T_\sigma .
\]
Here $l_{K,v}\le d_K$ by the degree formula,
and the second identity uses
$(\sigma F)^{-1}=F^{-1}\sigma^{-1}$.

Thus Proposition~\ref{prop:divdepth} and
Corollary~\ref{cor:carmean} applied to
$T_{\sigma F}$ give a bound $2\epsilon'$ after the
multiplicity replacement, for all sufficiently large $j$.
The comparison is on a single ray, so it uses only monotonicity
in the positive scalar multiplying $\Delta_{K,v}$. Taking the
ultralimit removes the replacement error and proves
\eqref{eq:fieldcong}.

In fact one may take $h=h_0$ after excluding ramified primes.
Indeed the proof of Theorem~\ref{th:carstep} works at
$\delta=h_0m\log q_v$ with the same $k=\lceil h_0m\rceil$,
since $\delta\le k\log q_v$ and the height error only decreases
when $\log p$ in its denominator is replaced by $\log q_v$.
Corollary~\ref{cor:carmean} then holds at this depth as well.
For unramified $p$, \eqref{eq:rayparts} gives
$l_{K,v}\log p=\log q_v$, so the required inequality becomes
$e_j h_0 e^t\log q_v\le h_0m\log q_v$, exactly the ceiling bound. The lower bound on $j$
may depend on the fixed arguments. The
threshold for $p$ was chosen before them.
The same construction applies independently
for every $K,\gamma$ without changing the
ambient system or any prime divisor.
\end{proof}

In fact divisibility of the stretch scales
is unnecessary here if $e_j\to\infty$.
Take $r_j$ maximal with $r_j!\le\sqrt{e_j}$
and put $e'_j=r_j!\lfloor e_j/r_j!\rfloor$.
Then $r_j\to\infty$, $e'_j/e_j\to1$, and
each fixed positive integer eventually
divides $e'_j$. Choose $T$ in \eqref{eq:trfield}
using $e'_j$. Evaluate the mean distance at
$e_j$ by first comparing the two $B$ functions
at $e'_j$, which changes it by at most
$4(1-e'_j/e_j)$ by \eqref{eq:fieldcontfinite}.
Replacing the functions there by left endpoint
values changes the mean by at most another $2/e'_j$. Thus
the same strict separation holds. All other
steps use only the size of $e_j$.

Enumerate the algebraic numbers
and take the nested finite Galois fields
$K_n$ generated by all conjugates of the
first $n$. They exhaust $\overline{\Q}$.
The divisors $E_{K_n,v}$ have positive degree,
are disjoint at each fixed $n$ and refine
the rational divisors. If $K_n\subseteq K_m$,
the sum over $w\mid v$ of $E_{K_m,w}$ equals
$E_{K_n,v}$ by the characteristic function
description in \S\ref{sec:adchart}. Thus we
have simultaneously
\begin{enumerate}
\item the rational length map with congruences
for all positive powers,
\item the separating maps of
Theorem~\ref{th:fieldcurve} for each nonidentity
element at every level of this tower,
\item the maps of Theorem~\ref{th:adfaithful}
and the coordinates of \S\ref{sec:adchart} at
all finite levels of all number fields.
\end{enumerate}
There is no compatibility requirement on
choices of separating maps in the theorem.
In particular \eqref{eq:fieldcong} describes
their prescribed behavior after reduction.
It does not show that an abstract period
at a rational prime determines the arithmetic
Frobenius of the tower.

\section{One choice of Frobenius per rational prime}
\label{sec:choicefrob}

\sectionopening{In this section, we show that one arbitrary choice of
arithmetic Frobenius above each sufficiently large prime generates
every finite Galois quotient (Proposition~\ref{prop:carone}).
Lemma~\ref{lem:carlift} supplies compatible choices along a path of
places. Corollary~\ref{cor:caronto} gives a criterion for surjectivity
onto $\R\times G_\Q$.}

Lemma~\ref{lem:cargenerate} allowed all places above each prime.
To remove this freedom we use Kronecker's prime-counting argument
in the form used by \emph{constantterm}.

\begin{prop}\label{prop:carone}
Let $K/\Q$ be finite Galois, $G=G_K$, and
$H<G$ a proper subgroup. Let $\mathcal E$
be the set of rational primes $p$ such that
no $F\in H$ satisfies \eqref{eq:carfrob} at
any $v\mid p$. Then
\begin{equation}\label{eq:carone}
         \sum_{\substack{p\le X\\p\in\mathcal E}}
                   \frac{\log p}{p}
            \ge \frac1{[G:H]}\log X-O_K(1).
\end{equation}
For fixed $c>1$ the sum over $X<p\le cX$ in $\mathcal E$
is at least $(\log c)/[G:H]-o(1)$.
In particular, choose one $v\mid p$ and one corresponding $F_v$
for each sufficiently large rational prime $p$. The chosen elements
generate $G$ even after deleting any set of primes whose sum of
$(\log p)/p$ up to $X$ is $o(\log X)$. Even the choices
in $(X,cX]$ alone generate $G$ for all sufficiently large $X$,
uniformly over deletions of weight at most $\theta\log c$
in that interval for any fixed $0\le\theta<1/|G|$.
\end{prop}
\begin{proof}
Take the field $L=\Q(\beta)$ constructed
in Lemma~\ref{lem:cargenerate}. Its integers
are fixed by $H$, and two embeddings
$\iota,\iota':L\to K$ have distinct values
at the integral element $\beta$, by construction.
Set $n=[L:\Q]\ge2$. Each embedding of $L$ extends to
an element of $G$ by adjoining generators and using normality.
Since restriction to $L$ is constant on each coset $gH$,
$n\le [G:H]$. Form the field
$J=\Q(\iota\beta,\iota'\beta)\subseteq K$ and let $b_p$ and
$a_p$ count degree-one places over $p$ in $L$ and $J$ respectively.
If $p\notin\mathcal E$, choose $v\mid p$ with a Frobenius in
$H$. Its restriction to $L$ has residue degree one by the
argument of Lemma~\ref{lem:cargenerate}, so $b_p\ge1$.

Each degree-one place of $J$ gives an ordered pair of
degree-one places of $L$ by pulling back its residue map
$\mathcal O_J\to\mathbf F_p$ along $\iota,\iota'$. Both
maps are onto by restriction to $\Z$, and their values at
$\beta$ differ outside the primes below the divisors of
$\iota\beta-\iota'\beta$. Distinct maps to the prime field
have distinct kernels since its only automorphism is the
identity. Moreover the pair determines the original residue
map for all sufficiently large $p$. Its components determine
the values on $\Z[\iota\beta,\iota'\beta]$, which contains a
nonzero integer multiple of $\mathcal O_J$ since monomials in
the generators span $J$ over $\Q$. Exclude the prime divisors
of that integer. Thus $a_p\le b_p(b_p-1)$.

When $b_p>0$, the bound $b_p\le n$ gives $a_p/n\le b_p-1$.
When $b_p=0$, we have $p\in\mathcal E$ and $a_p=0$.
Consequently outside the finite exclusions
\[
                 \mathbf1_{\mathcal E}(p)\ge 1-b_p+a_p/n .
\]
Sum with weight $(\log p)/p$. By \eqref{eq:admertens} for
$\Q,L,J$ the first two main terms cancel, leaving
$(\log X)/n-O_K(1)$ up to $X$. Over $(X,cX]$ the same argument
with \eqref{eq:adwindows} leaves $(\log c)/n-o(1)$.
Both bounds are uniform in $H$ since we fix the auxiliary
fields once for each of finitely many subgroups. If the
remaining choices generated a proper subgroup $H$, every prime
in $\mathcal E$ in the range of choices would have to be
deleted. Both deletion assertions follow since $1/n\ge1/|G|$.
\end{proof}

Choices over the whole tower require existence
also over ramified primes, where the lift need
not be unique.

\begin{lem}\label{lem:carlift}
For every rational prime $p$ and every $v$
above it in a finite Galois extension $K$
there is an element $F\in G_K$ satisfying
\eqref{eq:carfrob}. Every such element fixes
$v$. On any compatible path of places above
$p$ in the tower $(K_n)$ of \S\ref{sec:fieldcurve}
there is one $\sigma\in
G_\Q=\operatorname{Gal}(\overline{\Q}/\Q)$
satisfying this condition at every level
by restriction.
\end{lem}
\begin{proof}
Take a nonzero generator of the multiplicative
group of the residue field at $v$. In a finite abelian group of exponent $l$ there
is an element of order $l$, by taking the maximal
prime-power parts of element orders and multiplying
the resulting elements of coprime orders. In
a field the root bound for $X^l-1$ then forces
the multiplicative group to have order exactly
$l$. By the Chinese remainder theorem choose
$\alpha\in\mathcal O_K$ reducing to this generator
at $v$ and to zero at every other place above $p$.
The polynomial $\prod_{\tau\in G_K}(X-\tau\alpha)$
has integral rational coefficients. Indeed they
are algebraic integers fixed by $G_K$, hence
rational since every conjugation of a subfield
extends by adjoining generators to an embedding
of $K$ into $\overline{\Q}$ and $K$ is normal.
As in Lemma~\ref{lem:cargenerate}, modulo
$\mathfrak p_v$ some $F\alpha$ equals
$\alpha^p$. In particular $F\alpha$ is nonzero
there, forcing $F^{-1}v=v$ by the construction
of $\alpha$. Its residue action thus agrees
with the $p$-th power on a generator and at
zero, as required. Conversely \eqref{eq:carfrob}
implies $F^{-1}\mathfrak p_v=\mathfrak p_v$
by checking membership in the ideal.

For a path $(v_n)$ choose one such element at each level.
A subsequence of
the choices has constant restrictions at
the first level, a further subsequence at
the second, and so on. The diagonal sequence
has eventually constant restrictions at each
fixed level. They still satisfy the congruences
because the prime ideals contract along the
path. The compatible restrictions define an
automorphism on the union, as do their inverses.
\end{proof}

Endow $G_\Q$ with the topology of agreement
on finite levels. It is metrizable, for example
by distance $2^{-n}$ at first disagreement at
level $n$ and zero for equality. The same
diagonal argument proves compactness. The
projections to the $G_{K_n}$ are onto, by
successive extension of embeddings and
normality. Call a $\sigma$ supplied by
Lemma~\ref{lem:carlift} an arithmetic Frobenius
at $p$. This agrees with requiring
$\sigma x\equiv x^p$ at one prime of the
ring of all algebraic integers for every such
$x$. Indeed the union of the ideals along
a path is prime, by checking each sum, product
and ideal condition at one sufficiently high
level. Conversely a prime over $p$ contracts
to just such a path.

\begin{cor}\label{cor:caronto}
Let $Z$ be a topological group with a
continuous homomorphism $\lambda:Z\to\R$
having compact kernel and a continuous
homomorphic section $u:\R\to Z$. Let
$\Phi:Z\to\R\times G_\Q$ be a continuous
homomorphism with first coordinate $\lambda$.
Suppose that for each $n$ and for every
sufficiently large prime $p$ some element
of $Z$ has second coordinate under $\Phi$
agreeing at level $n$ with some arithmetic
Frobenius at $p$. Then $\Phi$ is surjective.
\end{cor}

\begin{proof}
The second coordinate of $\Phi(u(t))$ is the
identity, since its restriction at each level
is a continuous map from a connected space
to a discrete group and is the identity at
zero. Thus the image of the second coordinate
on all of $Z$ is already its image on the
compact kernel, by replacing $z$ by
$z u(-\lambda(z))$. This compact subgroup
surjects onto each $G_{K_n}$ by
Proposition~\ref{prop:carone}. Hence it is
dense, and closed by compactness. This gives
all second coordinates at length zero, and
multiplication by the section gives any length.
\end{proof}

Corollary~\ref{cor:caronto} does not presume
that a period has a prescribed Frobenius
coordinate. It requires agreement at each
fixed finite level for at least one choice
at every sufficiently large prime. The
corresponding assertion for all periods
requires additional control.

\section{All powers and a right action on the generated family}
\label{sec:fieldaction}

\sectionopening{In this section, we construct a faithful right action
on the family generated by the arithmetic maps
(Theorem~\ref{th:fieldaction}). Proposition~\ref{prop:fieldpowers}
gives one depth for every positive power of Frobenius.
Lemma~\ref{lem:fieldneutral} then allows us to compare distances
between translates. We use Corollary~\ref{cor:fieldfixed} in
\S\ref{sec:fieldinv}.}

We work throughout in the system of Theorem~\ref{th:fieldcurve},
under the same hypotheses.

\subsection{All powers at a common depth}\label{sec:r21_powers}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:fieldpowers} by extracting the coefficients in all residue classes modulo $p^l$ in a single application of the argument of \S\ref{sec:cartier}.}

\begin{prop}\label{prop:fieldpowers}
For the maps constructed in the proof of
Theorem~\ref{th:fieldcurve}, given $\epsilon>0$ there are $h>0$ and $p_0$
such that for each $p>p_0$, $v\mid p$,
$F$ satisfying \eqref{eq:carfrob} and all
$t,\sigma$ and $l\ge1$,
\begin{equation}\label{eq:fieldpowers}
        d_{h e^t\log p\,E_{K,v}}
              (A(t+l\log p,\sigma F^l),A(t,\sigma))
                           \le\epsilon .
\end{equation}
\end{prop}
\begin{proof}
Put $q=p^l$. By Lemma~\ref{lem:carlift},
$F$ preserves $v$. Thus $F^l b\equiv b^q$
modulo $\mathfrak p_v$ for every point $b$
in every conjugate set, outside the same
denominators. With $c=F^l b$ the polynomial
$(z-b)^q-(z^q-c)$ has coefficients in the
maximal ideal of the local ring, by iterating
the $p$-th power in the residue field.

Take $q$ residue classes in the definitions of $C_r,U_s$ in
\S\ref{sec:cartier} and put $M=q(m+k)$. Set $E=(z-b)^q-(z^q-c)$.
In the expansion of $((z^q-c)+E)^{(m+k)N}$, each term either
contains $E^{kN}$ or is divisible by $(z^q-c)^{mN}$. The former
terms vanish modulo $\mathfrak p_v^{kN}$. On the latter use
$C_r(g(z^q)f)=g(z)C_r(f)$, so that the jet $J_{c,m}$ after
extraction vanishes. Thus the same depth $\delta\le k\log q_v$
is allowed in Lemma~\ref{lem:carreduced}. Here $q_v$ remains the
residue cardinality, independent of $l$.

For each fixed $q$ the coefficient permutations are admissible.
The lower triangular matrix used in \eqref{eq:carjets} moves a
coefficient by $q(j-1-i)N+(q-1)(N-l')-r\ge0$ for
$0\le l'<N$, $0\le r<q$, $i<j$.
The jet graph is taken at a conjugate
of $T$, with the very same $C_T$. Thus
\eqref{eq:carfrobenius} holds with $q$ in
place of $p$ in the block counts and divisor
of the section rank, and $T'=F^lT$.

Use $k=\lceil h_0m\rceil$ and
$\delta=h_0m\log p$. In the proof of
Theorem~\ref{th:carstep} the additional codimension
is at most $qkR$, which after division by $qm$ contributes at most
$kR/m$. The difference
of normalized counts now has arguments
$m,qm$ and is uniformly small by
Theorem~\ref{th:carcount}, since $qm\ge m$.
The remaining error has denominator
$h_0\log p$. Thus all thresholds there and
in Corollary~\ref{cor:carmean} work independently
of $l$, with arguments $B_m^{F^l T},B_{qm}^T$.

Finally in \eqref{eq:fieldmetric} use
$F^l T_{\sigma F^l}=T_\sigma$ and $h=h_0/d_K$
as before. The ratio $m_j(t+l\log p)/(q m_j(t))$
tends to one for each fixed $p,l,t$, since the numerator differs
from the denominator by less than $q$. The index $j$ from which both
lengths lie in $[-j,j]$ may depend on $p,l,t$. We take the limit
separately for each such triple with $h$ and the prime threshold
already fixed, which proves \eqref{eq:fieldpowers}.
\end{proof}

\subsection{A finite level and its divisors}\label{sec:r21_divisors}
\sectionopening{In this subsection, we pass the congruences to a common finite Galois extension by \eqref{eq:fieldsplit}. We then prove Lemma~\ref{lem:fieldneutral} using the divergent prime sums of Proposition~\ref{prop:carone}.}

Take a finite Galois extension $K/\Q$ of
degree $d$ with $G=G_K$. We use the product
group $\R\times G$ with additive first coordinate.
A family $P(t,\sigma)$ in fixed arity will
be used with the following three properties.
\begin{enumerate}
\item It is uniformly continuous in $t$
uniformly in $\sigma$.
\item It has height $H(P(t,\sigma))\le C e^t$
for some $C$.
\item It satisfies \eqref{eq:fieldpowers} in
place of $A$, with some $h>0$ and threshold
for each $\epsilon>0$.
\end{enumerate}
The third property allows a decrease in $h$
by Proposition~\ref{prop:divdepth}. The maps
of Theorem~\ref{th:fieldcurve} for all Galois
subfields $K'$ of $K$, pulled back along
restriction on the group, have these properties.
So does the map $B$ of Theorem~\ref{th:trdescend}
pulled back by the length projection.

Indeed for disjoint positive-degree divisors
$D_i$ in the arithmetic system and their sum
$D$ we have
\begin{equation}\label{eq:fieldsplit}
          \partial D\, d_D(X,Y)
                    =\sum_i\partial D_i\, d_{D_i}(X,Y)
\end{equation}
by \eqref{eq:divdist} and additivity on disjoint
twists in Theorem~\ref{th:stretchexact}.
Here and below a sum of divisors in such
a formula is finite.

For $w$ a place of $K'$ above $p$ and $b>0$, take
$D_v=b E_{K,v}$ for $v\mid w$. Their sum is $b E_{K',w}$
by \S\ref{sec:fieldcurve}. Retaining a single term on the right of
\eqref{eq:fieldsplit} gives
\[
           d_{b E_{K,v}}\le d\, d_{b E_{K',w}}\qquad(b>0)
\]
on all pairs, since $\partial E_{K,v}\ge1/d$
and $\partial E_{K',w}\le1$. Restriction takes
\eqref{eq:carfrob} to the corresponding
condition at $w$. Use this comparison with
tolerance $\epsilon/d$ on the smaller field.
It includes $K'=\Q$, for which the linear
estimate of \eqref{eq:trdescend} suffices.

The three properties persist under products,
site permutations, fixed neutral factors and
\emph{left} shifts $P(t+b,\tau\sigma)$.
For a shift the constants for height and
depth are multiplied by $e^b$, by using the
old depth parameter at $t+b$. For products
sum the height bounds, split the tolerance
among the factors and take the smallest
resulting depth parameter. In particular
no disjointness is required of the supports
of these factors.

\begin{lem}\label{lem:fieldneutral}
If $P$ has the three properties, then for
every fixed neutral subspace $Y$ of the same
arity, $\operatorname{dist}(P(t,\sigma),Y)$
is independent of $(t,\sigma)$.
\end{lem}
\begin{proof}
Fix $\sigma$. At all sufficiently large
degree-one places we have $F_v=1$. In the
$K$ normalization $E_{K,v}=P_{K,v}$ has
degree one at these places by \eqref{eq:rayparts}
outside the discriminant.

The third property at $(t-\log p,\sigma)$
gives \eqref{eq:trback} on the length line.
The prime limit used there is the length
projection of \eqref{eq:adangular}, with
the degree-one places counted individually.
The height in the new normalization is at
most $dC e^t$. Thus the proof of
Corollary~\ref{cor:trneutral} applies to
$t\mapsto P(t,\sigma)$, proving independence
of $t$.

Call $F\in G$ recurrent here if
\[
                 \sum_{v:\ F_v=F}\frac{\log p}{p}=\infty,
                          \qquad p=p(v)
\]
where we use the unique choices beyond the
finite exclusions of Lemma~\ref{lem:cargenerate}.
The recurrent elements generate $G$.
Otherwise take the subgroup generated by
them in Proposition~\ref{prop:carone}.
At every prime missed by this subgroup,
outside the exclusions, one can choose
a place with nonrecurrent Frobenius.
The weight of all these primes is finite,
contrary to \eqref{eq:carone}.

Fix a recurrent $F$, $t,\sigma$, and put
\[
       X=P(t,\sigma),\qquad X_v=P(t-\log p,\sigma F^{-1}).
\]
Take the depth parameter $h$ of the third
property for tolerance $\epsilon>0$. Then
for the indicated places and all sufficiently
large $p$,
\[
      d_{D_v}(X,X_v)\le\epsilon,\qquad
          D_v=h e^t\frac{\log p}{p} E_{K,v}.
\]
In the common degree convention the $D_v$ are pairwise disjoint
and $\partial D_v\ge (h e^t/d)(\log p)/p$, so
$\sum_{v:\ F_v=F}\partial D_v=\infty$ since $F$ is recurrent.

By \eqref{eq:divdistloss},
\[
  \sum_{v:\ F_v=F}\partial D_v
       \big(\operatorname{dist}(X,Y)-d_{D_v}(X,Y)\big)
                                    \le 2H(X).
\]
Hence along a sequence with $p\to\infty$
the individual differences tend to zero.
For the moving pair we have separately
\[
   0\le\operatorname{dist}(X_v,Y)-d_{D_v}(X_v,Y)
        \le\frac{2H(X_v)}{\partial D_v}
        \le\frac{2Cd}{h\log p}.
\]
The triangle inequality at $D_v$ now compares
the two ordinary distances up to $\epsilon$
in the limit. Since the distance for the
moving pair depends only on $\sigma F^{-1}$,
we have proved
\[
    \big|\operatorname{dist}(P(t,\sigma),Y)-
         \operatorname{dist}(P(t,\sigma F^{-1}),Y)\big|
                                \le\epsilon .
\]
Take $\epsilon\downarrow0$ and use generation.
\end{proof}

\subsection{The action}\label{sec:r21_action}
\sectionopening{In this subsection, we prove that translating all generators on the right preserves distances between finite expressions (Theorem~\ref{th:fieldaction}). For invariant elements we then descend the congruence to rational primes (Corollary~\ref{cor:fieldfixed}).}

Let $\mathcal L$ now denote the closed generated
family in each arity obtained from the neutral
spaces, all values of the rational map $B$
and of the maps in Theorem~\ref{th:fieldcurve},
including all their site permutations. Here
generation uses the operations of
\S\ref{sec:trlinear}. We can also include
any other families having the three properties
at some finite Galois level. Use
$\mathcal L_{\mathrm{fin}}$ for generation
without rank limits. Write $\mathcal K$ for
the closed family using just the neutral
spaces and the rational map with its site
permutations.

\begin{thm}\label{th:fieldaction}
There is a unique continuous right action
$X\mapsto X\cdot u$ of $\R\times G_\Q$ on
$\mathcal L$ by isometries preserving the
finite operations and commuting with site
permutations, fixing the neutral spaces and
with
\begin{align*}
     B(t)\cdot(s,\tau)&=B(t+s),\\
     A(t,\sigma)\cdot(s,\tau)&=
                A(t+s,\sigma\cdot\tau|_K)
\end{align*}
for every generating family at level $K$.
It is faithful. Each finite expression has
an orbit map satisfying the three properties
at a sufficiently high finite level.
In particular
\[
                \mathcal K\subseteq\mathcal L^{G_\Q}.
\]
\end{thm}
\begin{proof}
Evaluate each finite expression with the
displayed simultaneous substitutions for
$u=(s,\tau)$. Choose a common finite Galois
level $K$ for the generators in the expression,
by taking their compositum, and write
$z=(s,\tau|_K)$. In \eqref{eq:trnormal} its
form is $T(P(z)\cap Y)$ with $P$ having the
three properties by the product and left
shift observations. For every neutral $Y'$ the rank of
$P(z)\cap Y'$ is constant. Indeed,
\[
 2r(P(z)\cap Y')=r(P(z))+r(Y')-\operatorname{dist}(P(z),Y'),
\]
and Lemma~\ref{lem:fieldneutral} applies to $Y'$ and to zero.

The rank-nullity proof following
\eqref{eq:trnormal} therefore gives constant
rank of the expression, including of each
intersection of two expressions. It follows
that the substitutions are well defined on
the values at the identity and are isometries.
They preserve the operations and satisfy the
right action law since the substitutions do
on the generators. Inverse substitutions
give surjectivity.

For the third property of an expression
repeat the two excess estimates of
Proposition~\ref{prop:trlinear}. The initial
height divided by the degree of
$h e^s\log p\,E_{K,v}$ is at most
$d C_P/(h\log p)$. To attain tolerance
$\epsilon$, first choose $h$ for $P$ at
tolerance $\epsilon/16$, then increase the
prime threshold until this height ratio is
at most $\epsilon/16$. At each of the two
steps the distance is at most twice the
previous distance plus twice this ratio.
The resulting bound is at most
$10\epsilon/16$. The height and continuity
claims follow as in that proposition.

The action extends uniquely by isometry
to the rank closure, preserving the indicated
operations and site permutations. Each orbit
is continuous as a uniform limit of continuous
orbit maps factoring through finite Galois
levels. Joint continuity follows from
isometry by the triangle inequality.
Faithfulness follows on the first coordinate
from injectivity of $B$. An element at length
zero nontrivial on $K$ moves $A(0,1)$ for
the corresponding separating family in
Theorem~\ref{th:fieldcurve}. They detect
every nonidentity element of $G_\Q$.
The assertion about $\mathcal K$ follows
from its generators.
\end{proof}

\begin{cor}\label{cor:fieldfixed}
Let $X\in\mathcal L^{G_\Q}$ and put
$X_t=X\cdot(t,1)$. Then $t\mapsto X_t$ is
uniformly continuous and for every $\epsilon>0$
the following hold.
\begin{enumerate}
\item There is $C$ such that for each $t$
some $Y_t$ satisfies
$\operatorname{dist}(Y_t,X_t)\le\epsilon$
and $H(Y_t)\le C e^t$.
\item There are $h>0$ and $p_0$ with
\begin{equation}\label{eq:fieldfixed}
       d_{h e^t\log p\,P_{\Q,p}}(X_{t+l\log p},X_t)
        \le\epsilon\qquad (p>p_0,\ t\in\R,\ l\ge1).
\end{equation}
\end{enumerate}
\end{cor}
\begin{proof}
The uniform continuity follows from continuity
at zero and isometry. Choose an expression
$Y\in\mathcal L_{\mathrm{fin}}$ within
$\epsilon/4$ of $X$ and take $Y_t=Y\cdot(t,1)$.
Use the height bound of Theorem~\ref{th:fieldaction}.
For its congruence use tolerance $\epsilon/2$
at a common finite level $K$. For each $v\mid p$
above the threshold choose a lift $\tau_v$
of $F_v$ by Lemma~\ref{lem:carlift}. We have
\[
 d_{h e^t\log p\,E_{K,v}}
      (Y\cdot(t+l\log p,\tau_v^l),Y_t)\le\epsilon/2.
\]
For any $\tau_v$ the point $X\cdot(t+l\log p,\tau_v^l)$ equals
$X_{t+l\log p}$ by invariance. By isometry the two ordinary
distances from the approximants to $X_{t+l\log p}$ and $X_t$ are
each at most $\epsilon/4$. Reduction can only decrease these
distances. After replacement, both arguments are independent of $v$.
Taking the degree-weighted mean over $v\mid p$ in
\eqref{eq:fieldsplit} gives \eqref{eq:fieldfixed} by \eqref{eq:rayparts}.
\end{proof}

The proof of Corollary~\ref{cor:fieldfixed} uses no
invariance of the approximating expression $Y$. In general
the error of summing an approximation over
a finite orbit can grow with its size.
The action has been constructed only on the
specified family, with no claim of extension
to all the ambient subspaces. To conclude
that the family is a cover of the rational
one, one still needs
$\mathcal L^{G_\Q}\subseteq\mathcal K$.
Corollary~\ref{cor:fieldfixed} specifies the
rational approximation and congruence
conditions available for this step.

\section{Approximating invariant subspaces}
\label{sec:fieldinv}

\sectionopening{In this section, we prove that the approximants of
Corollary~\ref{cor:fieldfixed} can be chosen invariant.
Lemma~\ref{lem:fieldbest} and Proposition~\ref{prop:fieldinv}
reduce the reverse inclusion $\mathcal L^{G_\Q}\subseteq\mathcal K$
to the two rank bounds in \eqref{eq:fieldinv}.}

The lattice argument is independent of the construction of the
action. For its application here and in the following sections
we retain the hypotheses of Theorem~\ref{th:fieldaction}, including
Hypothesis~\ref{hyp:bitprice} for the realization of the ranked system.

\begin{lem}\label{lem:fieldbest}
Suppose a finite group $G$ acts isometrically
on a lattice $\mathcal A$ of specified
subspaces of a fixed arity, preserving sums
and intersections. Suppose $X$ is any
specified subspace of that arity such that
$\operatorname{dist}(X,Y)$ is constant on
each orbit of $Y\in\mathcal A$. If
$\mathcal A$ is nonempty then
\[
       \inf_{Z\in\mathcal A^G}\operatorname{dist}(X,Z)
                  =\inf_{Y\in\mathcal A}\operatorname{dist}(X,Y).
\]
\end{lem}
\begin{proof}
Write $d(Y)=\operatorname{dist}(X,Y)$.
By modularity applied to the two intersections
with $X$, and the inclusion
\[
         (X\cap Y)+(X\cap Z)\subseteq X\cap(Y+Z),
\]
we have
\[
          d(Y+Z)+d(Y\cap Z)\le d(Y)+d(Z).
\]
Indeed use $d(Y)=r(X)+r(Y)-2r(X\cap Y)$,
and cancel the ranks of $Y,Z$ by modularity.

Write $\delta$ for the infimum over $\mathcal A$, enumerate
$G=\{g_1,\ldots,g_N\}$ and choose $Y$ with
$d(Y)\le\delta+\epsilon/N$ for a given $\epsilon>0$.
For $S_j=\sum_{i\le j}g_iY$ and $j\ge2$ we obtain
\[
 d(S_j)-d(S_{j-1})\le d(g_jY)-d(S_{j-1}\cap g_jY)
                 \le d(Y)-\delta\le\epsilon/N,
\]
since the intersection belongs to $\mathcal A$ and $d$ is
constant on the orbit. Thus $S_N$ is fixed and
$d(S_N)\le\delta+\epsilon$. The reverse inequality follows
from $\mathcal A^G\subseteq\mathcal A$.
\end{proof}

\begin{prop}\label{prop:fieldinv}
The invariant finite expressions are dense
in $\mathcal L^{G_\Q}$ in every arity. Each
such expression $Y$ has a rational orbit
$Y_t=Y\cdot(t,1)$ satisfying $H(Y_t)\le C_Y e^t$
and \eqref{eq:fieldfixed} for every $\epsilon>0$
with $h,p_0$ allowed to depend on $Y,\epsilon$.
\end{prop}
\begin{proof}
Given $X\in\mathcal L^{G_\Q}$ and $\eta>0$
choose an expression within $\eta/2$ and
fix a finite level $K$ containing all its
fields. In the arity of $X$, take $\mathcal A$
to consist of all finite expressions through
this level, including the rational generators, their site
permutations and all neutral subspaces. This is a lattice.
By Theorem~\ref{th:fieldaction} the action on it factors through
$G_K$, since this holds on each generator. As the action is
isometric and fixes $X$, distance to $X$ is constant on every orbit.
The infimum over this lattice is at most $\eta/2$. By
Lemma~\ref{lem:fieldbest} the same is true on its fixed sublattice,
so we can choose an invariant expression within $\eta$ of $X$.

For any such $Y$, Theorem~\ref{th:fieldaction} gives the height bound
and the congruence at each $v\mid p$. Invariance removes the
Galois coordinate from both arguments. Summing with weights
$\partial E_{K,v}$ by \eqref{eq:fieldsplit} gives
\eqref{eq:fieldfixed}.
\end{proof}

Consequently the reverse fixed-family
inclusion reduces to the following concrete
question. Given such an invariant expression
$Y$ and $\eta>0$, can one construct a rational
expression $U$ of the same arity from $B$,
its site permutations and neutral spaces, with
\begin{equation}\label{eq:fieldinv}
         r(U)\le r(Y)+\eta,\qquad
                \operatorname{exc}(Y,U)\le\eta?
\end{equation}
Indeed
\[
 \operatorname{dist}(Y,U)=2\operatorname{exc}(Y,U)+r(U)-r(Y)
                         \le3\eta
\]
under these inequalities. Conversely a distance of at most $\eta$
bounds both the excess and the absolute rank difference by $\eta$.
The equivalence follows by Proposition~\ref{prop:fieldinv} and
the definition of $\mathcal K$ as a rank closure.

\section{Prime specialization at arbitrarily small depth}
\label{sec:fieldspecial}

\sectionopening{In this section, we let the depth decrease to zero
at a fixed prime before letting the prime tend to infinity.
Theorem~\ref{th:fieldspecial} gives uniform distance estimates for
all powers of Frobenius. Corollary~\ref{cor:fieldperiod} determines
the finite Galois component of any period satisfying
\eqref{eq:fieldperiodtest}.}

For an effective divisor $E$ of positive degree
in our stretched system put
\[
              d_{E,+}(X,Y)=\lim_{a\downarrow0}d_{aE}(X,Y).
\]
This exists by Proposition~\ref{prop:divdepth}.
It is a pseudometric bounded by rank distance,
invariant under separate positive rescaling
of the divisor. We keep $d_0$ for ordinary rank
distance and do not identify it with this
limit. The sum rule \eqref{eq:fieldsplit}
passes to $d_{E,+}$. At a fixed finite level
$K/\Q$ as in \S\ref{sec:fieldaction} abbreviate
$d_{E_{K,v},+}$ to $d_{v,+}$.

\begin{thm}\label{th:fieldspecial}
Suppose $X,Y\in\mathcal L_{\mathrm{fin}}$
of equal arity are expressions at level $K$.
Write $X(t,\sigma),Y(t,\sigma)$ for their
translates by $(t,\sigma)\in\R\times G_K$.
Then as $p\to\infty$, uniformly for $v\mid p$
and all $t,\sigma$,
\begin{equation}\label{eq:fieldunram}
   d_{v,+}(X(t,\sigma),Y(t,\sigma))
                   \longrightarrow\operatorname{dist}(X,Y).
\end{equation}
In addition, uniformly for all these arguments
and all $l\in\Z$,
\begin{equation}\label{eq:fieldperiod}
 d_{v,+}(X(t+l\log p,\sigma F_v^l),X(t,\sigma))
                    \longrightarrow 0 .
\end{equation}
\end{thm}

\begin{proof}
Take a tolerance $\eta>0$ in the third property
of \S\ref{sec:fieldaction} for both $X$ and
$Y$, using a common $h>0$. For $p$ above the
resulting threshold and $l\ge1$, set
\[
       u=(t,\sigma),\qquad
       u_l=(t-l\log p,\sigma F_v^{-l}),\qquad
       D_l=h e^t p^{-l}\log p\, E_{K,v}.
\]
We have $d_{D_l}(X(u),X(u_l))\le\eta$ and
the same for $Y$. Passing to smaller depths
in these individual inequalities proves
\eqref{eq:fieldperiod} for negative shifts.
Positive shifts follow by changing the initial
point, and the zero shift is automatic.

By isometry of the action the moving pair
has the same ordinary distance as the original
pair. Write $d=[K:\Q]$. From
\eqref{eq:divdistloss} we obtain
\begin{align*}
 0&\le\operatorname{dist}(X,Y)-d_{D_l}(X(u),Y(u))\\
  &\le2\eta+\frac{2(H(X(u_l))+H(Y(u_l)))}{\partial D_l}
   \le 2\eta+\frac{2d(C_X+C_Y)}{h\log p}.
\end{align*}
Indeed the triangle inequality contributes $2\eta$ on replacing
the two arguments by $X(u_l),Y(u_l)$. Their heights are bounded
by $C_X e^t p^{-l}$ and $C_Y e^t p^{-l}$, while
$\partial D_l\ge h e^t p^{-l}(\log p)/d$.
For fixed $p,u$ let $l\to\infty$. The left side then involves
$d_{v,+}$, and the bound on the right is independent of $u,v$.
First let $p\to\infty$, then let $\eta\downarrow0$.
\end{proof}

Both statements persist for rank limits of
such expressions at a fixed level. Indeed
uniform approximation of whole orbits follows
by isometry. Replacing one argument changes any $d_{aE}$ by
at most the rank distance between the old and new arguments,
hence the same holds for $d_{E,+}$. Moreover
for arbitrary $X,Y\in\mathcal L$ of the same
arity one has
\begin{equation}\label{eq:fieldunramabs}
    \sup_{u\in\R\times G_\Q}
      \big|\operatorname{dist}(X,Y)-
         d_{P_{\Q,p},+}(X\cdot u,Y\cdot u)\big|
                     \longrightarrow0.
\end{equation}
Indeed first approximate both by expressions
at one common finite level. Sum
\eqref{eq:fieldunram} with weights
$\partial E_{K,v}$ by \eqref{eq:fieldsplit}
and use that the weights sum to one.
The same argument gives
\eqref{eq:fieldperiod} with only length
translations and divisor $P_{\Q,p}$ for
$X\in\mathcal L^{G_\Q}$, using
Proposition~\ref{prop:fieldinv}.

\begin{cor}\label{cor:fieldperiod}
Fix $K$ and its finite family of separating
maps $A_\gamma$ from Theorem~\ref{th:fieldcurve},
one for each $\gamma\ne1$ of $G_K$.
There is a number $\eta_K>0$ such that
for all sufficiently large $p$, every
$v\mid p$, every $l\in\Z$ and $\tau\in G_K$,
the following implication holds. If
\begin{equation}\label{eq:fieldperiodtest}
   d_{v,+}\big(A_\gamma(t+l\log p,\sigma\tau),
                A_\gamma(t,\sigma)\big)<\eta_K
\end{equation}
for every $\gamma$ and all $t,\sigma$, then
$\tau=F_v^l$.
\end{cor}

\begin{proof}
The trivial group case is immediate. Otherwise
take $4\eta_K$ equal to the smallest of the
finitely many strictly positive numbers
$\operatorname{dist}(A_\gamma(0,\gamma),A_\gamma(0,1))$.
By \eqref{eq:fieldunram} the corresponding
distances at $d_{v,+}$ are greater than
$3\eta_K$ for large $p$. By \eqref{eq:fieldperiod}
we have, for all $\gamma,l$,
\[
        d_{v,+}(A_\gamma(-l\log p,F_v^{-l}),
                          A_\gamma(0,1))<\eta_K.
\]
If $\gamma=F_v^{-l}\tau\ne1$, apply \eqref{eq:fieldperiodtest}
at $t=-l\log p$, $\sigma=F_v^{-l}$ for this $\gamma$. By the
triangle inequality,
\[
 d_{v,+}(A_\gamma(0,\gamma),A_\gamma(0,1))<2\eta_K,
\]
contrary to the lower bound.
\end{proof}

Conversely $\tau=F_v^l$ satisfies \eqref{eq:fieldperiodtest}
for large $p$ by \eqref{eq:fieldperiod}. This characterizes the
arithmetic component by an approximate period condition. Existence
of an exact period at a particular prime remains a separate question.
\subsection{A comparison for finer specializations}\label{sec:r22_finer}
\sectionopening{In this subsection, we extend
Corollary~\ref{cor:fieldperiod} to finer specializations outside
an exceptional set of small measure. The estimate is uniform in
the chosen exponent, although the exceptional set may depend on it.}

A comparison for $E_{K,v}$ need not hold separately on each of
its parts. At level $K$ and prime $p$,
let a probability space be partitioned into
measurable parts $\Omega_v$, $v\mid p$, with
masses $\partial E_{K,v}$. Suppose each point
$\omega$ has a pseudometric $d_\omega$ on
the family in question with
\[
    d_\omega(X,Y)\le\operatorname{dist}(X,Y),\qquad
    \int_{\Omega_v} d_\omega(X,Y)\,d\mu_p(\omega)
                      =\partial E_{K,v}\,d_{v,+}(X,Y),
\]
with $\omega\mapsto d_\omega(X,Y)$ measurable for each fixed pair.
For instance take the finite set of places
at any higher field level with masses given
by degree and use the corresponding
small-depth pseudometrics; the identities hold by
\eqref{eq:fieldsplit} and refinement of
\eqref{eq:rayparts}.

\begin{lem}\label{lem:r22_finer}
Under the preceding mean identities, fix an integer $l=l(p)$ for
each prime. Outside a measurable set of probability $o_K(1)$,
every $\tau$ satisfying \eqref{eq:fieldperiodtest} with $d_\omega$
and zero distance for all the indicated maps and arguments must
equal $F_v^l$ on $\Omega_v$.
\end{lem}
\begin{proof}
For each $\gamma\ne1$ consider on $\Omega_v$ the two nonnegative
quantities
\begin{align*}
 &\operatorname{dist}(A_\gamma(0,\gamma),A_\gamma(0,1))
                     -d_\omega(A_\gamma(0,\gamma),A_\gamma(0,1)),\\
 &d_\omega(A_\gamma(-l\log p,F_v^{-l}),A_\gamma(0,1)).
\end{align*}
Their conditional means tend uniformly to
zero by Theorem~\ref{th:fieldspecial}.

With $\eta_K$ as in Corollary~\ref{cor:fieldperiod}, on each
$\Omega_v$ the conditional probability that either quantity is at
least $\eta_K$ for some $\gamma$ is at most $\eta_K^{-1}$ times the
sum over $\gamma$ of their conditional means. This bound is $o_K(1)$
uniformly in $v$ and $l$, since the family is finite. Averaging with weights $\partial E_{K,v}$ gives the
bound averaged over $v$. On the complement, the proof of
Corollary~\ref{cor:fieldperiod} applies with $d_\omega$.
We take no union over the integers $l$.
\end{proof}

In Lemma~\ref{lem:r22_finer} take $l=1$ and choose
$\sigma_\omega\in G_\Q$ lifting Frobenius
along a path over $v$ by Lemma~\ref{lem:carlift}.
Every exact period of length $\log p$ on
this family has Galois component in the
coset $\sigma_\omega\ker(G_\Q\to G_K)$
off the exceptional set. In a compatible
tower one may make the choice using the
part at level $K_p$ for each $p$.
It is then constant on each piece at that
finite level, and for each fixed $K_n$ it
has the required restriction when $p\ge n$
and $p$ is outside the exclusions for $K_n$.
As $n$ varies these cosets describe agreement
to every prescribed neighborhood of the identity.
For a proposed finer family this requires the
displayed mean identities and the period action
on these separating spaces.

\section{Prime intervals and neutral translates in the same system}
\label{sec:fieldlow}

\sectionopening{In this section, we construct neutral copies of a
separable family in the stretched system. Theorem~\ref{th:fieldlow}
expresses their reduced distances as integrals over intervals.
Corollary~\ref{cor:fieldfar} determines the limiting rank distance
between translates as their separation tends to infinity.}

We follow the argument of \emph{constantterm} using translations
far to the left. A single prime with a vanishing depth could have
degree tending to zero. We first group primes in an interval of
fixed logarithmic length, then decrease the common depth parameter.

Write $\mathcal F=\mathcal L^{G_\Q}$, and
$X_t=X\cdot(t,1)$ for $X\in\mathcal F$.
Let $\mathcal A\subseteq\mathcal F$ be a
closed subfamily containing zero and full
spaces, closed under all the finite linear
operations and real translations, and separable
in each arity. It may be required to be stable
under a given countable group of site permutations.
Such a family containing any countably many
specified elements of $\mathcal F$ exists.
Indeed close under rational translations, the
permutations and the finite operations first,
using countability of $\overline{\Q}$. Take
rank closure and use continuity.

\begin{thm}\label{th:fieldlow}
For each $i\ge1$ there are rank-preserving
maps $\psi_i$ on $\mathcal A$ into the neutral
spaces in the same arities. They preserve the
finite operations, commute with the given site
permutations and fix the neutral members of
$\mathcal A$. For every bounded half-open
interval $I=(a,b]$ with rational endpoints
$a<b$ there are effective divisors $D_i(I)$
of degree $|I|=b-a$, additive under subdivision,
disjoint for disjoint intervals at the same
$i$, and disjoint for different $i$.

For $X,Y\in\mathcal A$ of the same arity one has
\begin{equation}\label{eq:fieldlowgraph}
   d_{D_i(I),+}(X,\psi_i Y)
        =\frac1{|I|}\int_I \operatorname{dist}(X_{-s},Y)\,ds .
\end{equation}
In particular the reduction of $X$ and the
neutral copy of $X_{-s}$ have mean distance
tending to zero on shrinking intervals about
$s$ in this small-depth metric.
\end{thm}

\subsection{An estimate before the diagonal choice}\label{sec:r22_interval}
\sectionopening{In this subsection, we derive \eqref{eq:fieldlowpre}
from the prime interval estimate and Proposition~\ref{prop:fieldinv}.
This is the integral estimate used in Theorem~\ref{th:fieldlow}.}

For $T>0$ set
\[
      D(T,I)=\sum_{\log p-T\in I} w_p P_{\Q,p},
                              \qquad w_p=\frac{\log p}{p}.
\]
Then $\partial D(T,I)\to|I|$ as $T\to\infty$ by \eqref{eq:adwindows}
for $\Q$.
\begin{lem}\label{lem:r22_interval}
For each fixed $X,Y\in\mathcal F$ of the same arity, we have
\begin{equation}\label{eq:fieldlowpre}
 \lim_{h\downarrow0}\limsup_{T\to\infty}
 \left|d_{hD(T,I)}(X,Y_{-T})
          -\frac1{|I|}\int_I\operatorname{dist}(X_{-s},Y)\,ds
 \right|=0 .
\end{equation}
\end{lem}
\begin{proof}
First take $X,Y$ to be finite invariant
expressions. Given $\eta>0$ choose a depth
parameter $h_0$ for $X$ in \eqref{eq:fieldfixed}
with this tolerance. For each fixed $0<h\le h_0$
and every sufficiently large $p$,
\[
              d_{h w_p P_{\Q,p}}(X,X_{-\log p})\le\eta .
\]

For $s=\log p-T\in I$ the pair $X_{-\log p},Y_{-T}$
has ordinary distance $\operatorname{dist}(X_{-s},Y)$.
Since $e^{-T}=e^s/p\le e^b/p$, the decrease in distance after
reduction at this depth is at most
\[
               \frac{2(C_X+C_Y e^b)}{h\log p}
\]
by \eqref{eq:divdistloss} and the height bounds.
Thus by \eqref{eq:fieldsplit} the distance at
$h D(T,I)$ is within $\eta+o(1)$, as $T\to\infty$
at this fixed $h$, of the average of
$\operatorname{dist}(X_{-s},Y)$ over these
primes with weights $w_p$. For the convergence of this mean,
subdivide $I$ into intervals with rational endpoints on each
of which the continuous integrand varies by at most $\eta$.
By \eqref{eq:adwindows} each subinterval receives limiting
relative weight equal to its length divided by $|I|$.
The corresponding upper and lower sums differ by at most $\eta$.
As $\eta$ is arbitrary, this proves \eqref{eq:fieldlowpre}.
For general $X,Y$ use Proposition~\ref{prop:fieldinv}. The
approximation error is uniform on translates by isometry and
at all depths by contraction.
\end{proof}

\subsection{Neutral copies in the stretched system}\label{sec:r22_copies}
\sectionopening{In this subsection, we prove Theorem~\ref{th:fieldlow}
by choosing a single sequence of translations for the countable
family of comparisons in Lemma~\ref{lem:r22_interval}.}

\begin{proof}[Proof of Theorem~\ref{th:fieldlow}]
Take a countable dense family $\mathcal A_0$
as above, closed under rational translations,
the given permutations and finite operations.
By adding a countable dense subset of the
neutral members and closing under the same
operations we may assume that the neutral
members of $\mathcal A_0$ are dense among
those of $\mathcal A$. This uses separability
of subspaces of a separable metric space,
obtained by intersecting a countable basis
with the subspace.

For a positive integer $k$, consider the translates $X_{-ik}$.
In $D(ik,I)$ retain only primes with
$|\log p-ik|<k/3$ and denote the resulting
divisor by $D_{i,k}(I)$. For each fixed $I$,
$D_{i,k}(I)=D(ik,I)$ for large $k$. The
truncation makes the prime sets at distinct
$i$ disjoint for every $k$.

For each $X\in\mathcal A_0$ and $\ell\ge1$ fix
a finite invariant expression $Z_{X,\ell}$
within $1/\ell$ in rank distance, using
Proposition~\ref{prop:fieldinv}. We shall use
\[
   \operatorname{dist}(X_{-ik},(Z_{X,\ell})_{-ik})\le1/\ell,
                \qquad
   H((Z_{X,\ell})_{-ik})\le C_{X,\ell} e^{-ik}.
\]
The expressions need not themselves lie
in $\mathcal A_0$.

Use Theorem~\ref{th:stretchexact} with index $j$, scale $e_j$
and ultrafilter $\mathcal V$. For each space $X$ used here fix
a representative $X[j]$. When $H(X)<\infty$ choose it so that
$H_j(X[j])/e_j\to H(X)$ along $\mathcal V$. Equal spaces
use the same representative.
For each fixed $i,k,I$ the divisor $D_{i,k}(I)$
is the hat of an original divisor, say
$D_{i,k}^{\,0}(I)$, and its representative at $j$ is exactly
$e_j D_{i,k}^{\,0}(I)$. For each fixed $k$ we have the following
comparisons along $\mathcal V$.

\begin{enumerate}
\item Ranks and distances of any fixed finite
combination of the spaces $X$ and $X_{-ik}$
for $X\in\mathcal A_0$, allowing several
different indices $i$ simultaneously and
using the finite scalar operations of
\S\ref{sec:trlinear} and the chosen permutations, are
limits of the corresponding ranks and distances at index $j$.
\item The two quantities on the left in the approximation
and height estimates for $Z_{X,\ell}$ are limits of the
corresponding distances and normalized heights at index $j$.
\item For $h=1/\ell$, $X,Y\in\mathcal A_0$ and
$D_{i,k}(I)$ nonzero,
\[
 d_{h D_{i,k}(I)}(X,Y_{-ik})=
      \lim_{\mathcal V}
      d_{h e_j D_{i,k}^{\,0}(I)}
                      (X[j],Y_{-ik}[j]).
\]
This follows from \eqref{eq:strvol} on the
graph of addition, exactly as for
\eqref{eq:thetalimit}. For an empty prime
set we may assign both numerical quantities
the value zero in this comparison.
\end{enumerate}
Enumerate these comparisons with $k$ left as a variable.
There are only countably many, since all intervals have rational
endpoints and all operations involve only finitely many spaces and
scalars from countable families. For each integer $k\ge1$ choose
$S_k\in\mathcal V$ on which the first $k$ comparisons evaluated
at this $k$ have error less than $1/k$. For $j\in S_1$ put
\[
 k(j)=\max\{k\le j:j\in S_1\cap\cdots\cap S_k\},
\]
and put $k(j)=1$ elsewhere. For each $N$, the set
$\{j\ge N\}\cap S_1\cap\cdots\cap S_N$ belongs to $\mathcal V$.
There $k(j)\ge N$ and the first $N$ errors are at most
$1/k(j)$. Thus $k(j)\to\infty$ along $\mathcal V$, and every
fixed comparison has error tending to zero.

Define
\[
       \psi_i X=[\,X_{-i k(j)}[j]\,]_j,\qquad
       D_i(I)=\big(e_j D^{\,0}_{i,k(j)}(I)\big)_j .
\]
These divisor sequences belong to \eqref{eq:strdiv}
since their normalized degrees tend to $|I|$.
They have the asserted subdivision and disjointness
properties term by term. The second group
of comparisons gives approximability of each
displayed subspace with arbitrarily small
normalized heights at every accuracy. By
Theorem~\ref{th:stretchexact} this gives a
neutral space. The first group and the action
law give isometry, preservation of the operations
and compatibility with the chosen permutations.
A neutral $X$ has every translate equal to $X$,
so $\psi_i$ fixes it on $\mathcal A_0$.

By \eqref{eq:strvol} for the new divisor sequence
and the third group of comparisons, for
$h=1/\ell$ we have
\[
      d_{hD_i(I)}(X,\psi_i Y)
        =\lim_{\mathcal V}
            d_{hD_{i,k(j)}(I)}(X,Y_{-i k(j)}) .
\]
The degrees of the divisors on the right before
multiplication by $h$ tend to $|I|>0$, as
needed for dividing the volume differences.
For each fixed $\ell$ the absolute difference between the limit
on the right and the mean in \eqref{eq:fieldlowgraph} is bounded
by the inner upper limit of \eqref{eq:fieldlowpre} at $h=1/\ell$,
since $ik(j)\to\infty$ along $\mathcal V$. Now let $\ell\to\infty$.
Lemma~\ref{lem:r22_interval} gives \eqref{eq:fieldlowgraph}
on $\mathcal A_0$.
Complete by isometry, using continuity of
all the operations and closedness of the
neutral family. The identity passes by contraction
of the small-depth pseudometric and isometry
of translations. The chosen density of the
neutral members proves the remaining fixed
point assertion.
\end{proof}

\subsection{Distance at large separation}\label{sec:r22_far}
\sectionopening{In this subsection, we deduce
Corollary~\ref{cor:fieldfar} from Lemma~\ref{lem:r22_interval}
and identify the distances between the neutral copies of
Theorem~\ref{th:fieldlow}.}

\begin{cor}\label{cor:fieldfar}
For $X,Y\in\mathcal F$ of equal arity,
\begin{equation}\label{eq:fieldfar}
       \lim_{|t|\to\infty}\operatorname{dist}(X_t,Y)
                  =\sup_{s\in\R}\operatorname{dist}(X_s,Y).
\end{equation}
Equivalently the intersection rank tends to
its infimum. When $X,Y\in\mathcal A$, each
$\operatorname{dist}(X,\psi_i Y)$ and, for
$i\ne i'$, each
$\operatorname{dist}(\psi_i X,\psi_{i'}Y)$
equals this same supremum.
\end{cor}
\begin{proof}
For $T>0$ use
\[
   \operatorname{dist}(X_T,Y)=\operatorname{dist}(X,Y_{-T})
                     \ge d_{hD(T,I)}(X,Y_{-T})
\]
for any fixed $h>0$ and sufficiently large $T$.
Take the lower limit as $T\to\infty$ and then let $h\downarrow0$.
By \eqref{eq:fieldlowpre} the lower limit of the ordinary
distance is at least the mean over any $I$ of
$\operatorname{dist}(X_{-s},Y)$. Shrinking
these intervals proves the assertion for
$T\to+\infty$ by continuity. Interchange
$X,Y$ and use isometry to obtain the other
direction. The intersection variant follows
by constancy of rank. In the proof of
Theorem~\ref{th:fieldlow} the first group
of comparisons computes the indicated
distances on the diagonal by translations
whose length differences tend to infinity
in absolute value. Apply the limit just proved
and then use density.
\end{proof}

In particular if the orbit of $X$ is nonconstant,
it has no nonzero period and no sequence of
returns to $X$ with unbounded lengths. Indeed
the supremum for $Y=X$ is then positive. Each
orbit of this kind is a closed copy of $\R$.
For if $X_{t_n}$ converges, the parameters
are bounded by the Cauchy criterion and
\eqref{eq:fieldfar} applied to their differences.
Their subsequential limits agree by continuity
and absence of periods. If $X$ is fixed under
all real translations, it is neutral. In fact
by Corollary~\ref{cor:fieldfixed} it can be
approximated to any prescribed accuracy by
subspaces of arbitrarily small height. Choosing
both the error and height to tend to zero
proves neutrality by lower semicontinuity.

\section{A twisted graph for several simultaneous reductions}
\label{sec:cutgraph}

\sectionopening{In this section, we prove the tensor estimate of
\emph{constantterm} in the stretched system. Lemma~\ref{lem:cutgraph}
expresses the degree of a graph in terms of the reduced excesses.
Proposition~\ref{prop:cutapprox} and Lemma~\ref{lem:cutlow} give
the slope bounds needed for Theorem~\ref{th:cutpower}, which we
apply in Theorem~\ref{th:cutgrowth}.}

The proof uses finitely many disjoint divisors and neutral
projections. No measure on the space of all places is required.

Take specified subspaces of $W$ in the
stretched system. Fix effective, pairwise
disjoint divisors $J_i$, $1\le i\le m$,
of degrees $a_i>0$. Put $a=\sum_i a_i>0$.
For neutral subspaces $Y_i\subseteq W$ choose
a neutral projection $Q_i$ with kernel $Y_i$.
Indeed Theorem~\ref{th:polcommon} gives a
neutral complement, and the graph of the
projection onto it along $Y_i$ is neutral
by its description as an image of their
product. The proof of that theorem applies
here since the permutation automorphisms,
matrix units, disjoint rank identities and
closedness of the neutral family persist by
Theorem~\ref{th:stretchexact}. In the position argument there one can use
the neutral automorphisms implementing prescribed
permutations on the finitely many spaces directly,
without further approximation. The choices
can be included in a common countable support
of all the data by taking the union of the
supports of their graphs.

Put
\[
   M=\{(x,Q_1x,\ldots,Q_mx):x\in W\},\qquad
   D=(0,-J_1,\ldots,-J_m).
\]
Write $M_X$ for the graph over $X\subseteq W$.
It is specified when $X$ is, and $M$ is neutral.
Let $\rho_i$ denote reduction at $J_i$.

\begin{lem}\label{lem:cutgraph}
For every finite-height $X$ one has
\begin{equation}\label{eq:cutgraph}
    g_D(M_X)=-H(X)-\sum_i a_i
                    \operatorname{exc}(\rho_i X,\rho_i Y_i).
\end{equation}
\end{lem}
\begin{proof}
The height of $M_X$ is at most $H(X)$ by
intersecting $M$ with $X\times W^m$ and
applying height submodularity. Projection
to $X$ gives the reverse inequality. This
projection on $M_X$ therefore has zero
defect in \eqref{eq:divdefect}. Equivalently
\[
                      \pi_0 \rho_i M_X=\rho_i X
\]
by \eqref{eq:redtwist} and equality of ranks.
In particular the reduced graph of $M$ is
the graph of the reduced projections by
Proposition~\ref{prop:redalgebra}. Its
restriction to $\rho_i X$ is precisely
$\rho_i M_X$ by inclusion and the first
projection identity. The reduction of $Q_i$
has kernel $\rho_i Y_i$. Indeed it annihilates
this subspace and its image has rank
$r(Q_i W)$ by the same zero-defect argument
for the projection from $M$ to coordinate $i$.
Rank-nullity proves equality of the kernels.
Consequently
\[
       r_{J_i}(\pi_i \rho_i M_X)
                         =\operatorname{exc}(\rho_i X,\rho_i Y_i).
\]
Putting twist $-J_i$ only on that coordinate
changes the degree by $-a_i$ times this last
rank by \eqref{eq:redprojs}. The changes
add by disjointness, giving the formula.
\end{proof}

Suppose now $X$ has finite height and all
$Y_i$ have rank $r(X)$. For $0<\theta\le1$
and $\epsilon>0$ assume
\begin{equation}\label{eq:cutnear}
       H(X)\le\epsilon a,\qquad
       \sum_i a_i d_{J_i}(X,Y_i)\le\epsilon a .
\end{equation}
Write $\nu=(1-\theta/4)a$.

\begin{prop}\label{prop:cutapprox}
There is a finite-height $P\subseteq W$ with
a support contained in any support of $M$,
satisfying
\begin{align}
        \operatorname{exc}(P,X)&\le 8\epsilon/\theta,
                                 \label{eq:cutapprox}\\
       g_D(V)-g_D(M_P)&\le-\nu\big(r(V)-r(M_P)\big)
                      \qquad(M_P\subseteq V\subseteq M).
                                 \label{eq:cutlow}
\end{align}
\end{prop}

\begin{proof}
Maximize
\[
                     \Phi(V)=g_D(V)+\nu r(V),\qquad V\subseteq M .
\]
We prove that $\Phi$ has a unique largest maximizer on this
interval. Its supremum $b$ lies in $[0,\nu]$ since $\Phi(0)=0$,
$D\le0$, $g_0(V)=-H(V)$ and $r(M)=1$. Choose
$V_j$ with $\Phi(V_j)\ge b-2^{-j}$. By
supermodularity, for a finite sum of such
spaces the deficit from $b$ is bounded by the
sum of the deficits. Indeed for $V,V'\subseteq M$,
\[
 b-\Phi(V+V')\le b-\Phi(V)+b-\Phi(V')
\]
since $\Phi(V\cap V')\le b$. The finite sums $\sum_{j=n}^N V_j$
converge as $N\to\infty$, since their ranks are bounded and
distances between nested spaces are rank differences. The limit
lies in $M$ and has deficit at most $\sum_{j\ge n}2^{-j}=2^{1-n}$
by upper semicontinuity of $g_D$. These limits decrease with $n$, so
their limit is a maximizer by the same
argument.

Sums of maximizers are maximizers. Taking
an increasing sequence of their finite sums
with ranks tending to the supremum among
maximizers produces a largest one. Indeed
adding any maximizer to it cannot further
increase its rank. It is fixed by every site
permutation fixing a support of $M$ pointwise,
by uniqueness. Project to the first coordinate
to write this space as $M_P$. The graph and
its projection have finite height by finiteness
of the maximizing value and the kernel inequality.
Maximality gives \eqref{eq:cutlow}.

By \eqref{eq:cutgraph} and \eqref{eq:cutnear},
$g_D(M_X)\ge-3\epsilon a/2$, since equal ranks
make each excess half the corresponding distance.
Put $b'=\operatorname{exc}(P,X)$, so that
$r(P+X)=r(X)+b'$. Since each $Y_i$ has rank
$r(X)$, we have
\[
   \operatorname{exc}(\rho_i(P+X),\rho_i Y_i)\ge b'.
\]
Apply \eqref{eq:cutgraph} to $P+X$ to get
$g_D(M_{P+X})\le-a b'$. Supermodularity
and maximality at $M_P$ give
\[
        \Phi(M_X)\le\Phi(M_{P+X}),
\]
since $\Phi(M_{P\cap X})\le\Phi(M_P)$.
Thus $(a-\nu)b'\le3\epsilon a/2$. As $a-\nu=a\theta/4$,
this gives $b'\le6\epsilon/\theta$ in \eqref{eq:cutapprox}.
Also $\nu r(P)\ge\Phi(M_P)\ge\Phi(M_X)\ge \nu r(X)-3\epsilon a/2$.
Since $\nu\ge3a/4$, we get $r(X)-r(P)\le2\epsilon$. In particular
\[
        \operatorname{dist}(P,X)
                     \le12\epsilon/\theta+2\epsilon .
\]
This argument does not place $P$ in the
rational family $\mathcal K$.
\end{proof}

\subsection{The quotient slope for many factors}\label{sec:r22_quotient}
\sectionopening{In this subsection, we apply
Theorem~\ref{th:sloproduct} to the bounds of
Proposition~\ref{prop:cutapprox}. Lemma~\ref{lem:cutlow}
bounds the quotient slope for the sum of products in which
at least $b$ factors have been restricted.}

Use $n$ such constructions $M_k$ on pairwise
disjoint supports with the same $J_i,\theta$.
The targets are denoted by $X_k$, the neutral
spaces by $Y_{ik}$, the projections by $Q_{ik}$
and the approximants by $P_k$. Put $L_k=(M_k)_{P_k}$.
On the product
\[
            U_n=\mathop{\boxtimes}_{k=1}^n M_k
\]
use twist $D^{(n)}$ obtained by adding the
$n$ coordinate twists, so the multi-index
$(i_1,\ldots,i_n)$ receives twist
$-\sum_k J_{i_k}$ with $J_0=0$.
Write $g^{(n)}$ for this degree. For
$0\le b\le n$ put
\[
       R_n(b)=\sum_{\substack{S\subseteq\{1,\ldots,n\}\\ |S|=b}}
                    \mathop{\boxtimes}_{k=1}^n
                 \begin{cases}
                    L_k&k\in S,\\ M_k&k\notin S .
                 \end{cases}
\]
Thus $R_n(0)=U_n$. Put $R_n(n+1)=0$.

\begin{lem}\label{lem:cutlow}
For $1\le b\le n+1$ and
$R_n(b)\subseteq V\subseteq U_n$,
\begin{equation}\label{eq:cutlowprod}
 g^{(n)}(V)-g^{(n)}(R_n(b))
 \le -(n-b+1)\nu\big(r(V)-r(R_n(b))\big).
\end{equation}
\end{lem}
\begin{proof}
Say a subspace $E\subseteq U$ of finite
height has upper quotient bound $c$ if
$g(V)-g(E)\le c(r(V)-r(E))$ on $[E,U]$.

Two such subspaces $E,F$ for the same $c$
have intersection with the same bound. For
$E\cap F\subseteq V\subseteq U$ of finite
height use supermodularity twice to obtain
\begin{align*}
   g(V)-g(E\cap F)
      &\le g(V+E)-g(E)+g(V\cap E)-g(E\cap F)\\
      &\le g(V+E)-g(E)+g((V\cap E)+F)-g(F).
\end{align*}
The corresponding rank differences sum to
$r(V)-r(E\cap F)$ by modularity. If $V$ has infinite height,
then $g(V)=-\infty$ and the asserted bound follows at once.

If $E,F$ are supported off one another,
taking products with $F$ preserves sums
of subspaces on the first support. Indeed
\[
              (E+E')\boxtimes F
                     =E\boxtimes F+E'\boxtimes F
\]
by inclusion and equality of ranks, since
the two terms on the right intersect in
$(E\cap E')\boxtimes F$ by the array definition.
Use \eqref{eq:condrank} for the ranks.
Consequently, writing $A=R_{n-1}(b-1)$,
$B'=R_{n-1}(b)$ for $1\le b\le n$, we get
\begin{align*}
   R_n(b)
    &=B'\boxtimes M_n+A\boxtimes L_n\\
    &=(A\boxtimes M_n)\cap
              (B'\boxtimes M_n+U_{n-1}\boxtimes L_n).
\end{align*}
The second equality follows by modularity
since $B'\subseteq A$, and by the array
definition of the remaining intersection.
The first equality includes the convention
$B'=0$ when $b=n$.

We prove \eqref{eq:cutlowprod} by induction.
The case $b=n+1$ follows from $D^{(n)}\le0$.
For $n=1,b=1$ use \eqref{eq:cutlow}. For $n>1$ consider first
$A\boxtimes M_n$. If $b>1$, the inductive bound for
$A=R_{n-1}(b-1)$ is $-((n-1)-(b-1)+1)\nu=-(n-b+1)\nu$.
Apply the quotient assertion of Theorem~\ref{th:sloproduct}
with $0\subseteq M_n$ on the second support and bound zero
there since $D\le0$. When $b=1$ this first factor
is $U_n$ and the bound is vacuous. For the
second factor use the same theorem on
$B'\subseteq U_{n-1}$ with bound $-(n-b)\nu$
and on $L_n\subseteq M_n$ with bound $-\nu$.
The bounds add, and the intersection rule just
proved concludes the induction.
\end{proof}

\subsection{A neutral approximation to a sum}\label{sec:r22_sum}
\sectionopening{In this subsection, we prove
Theorem~\ref{th:cutpower} by comparing the lower slope bound
on a neutral subspace with the upper quotient bound of
Lemma~\ref{lem:cutlow}.}

For $Z_1,\ldots,Z_n\subseteq W$ define
\[
       \mathcal T_b(Z)=
          \sum_{\substack{S\subseteq\{1,\ldots,n\}\\ |S|=b}}
                          \bigcap_{k\in S} Z_k,\qquad
                    \mathcal T_0(Z)=W .
\]
For $b>n$ use zero. With
$j=\lceil\theta n\rceil$, $b=\lceil\theta n/4\rceil$
define the neutral space
\[
              K=\bigcap_{i=1}^m\mathcal T_j((Y_{ik})_{k=1}^n).
\]

\begin{thm}\label{th:cutpower}
Under \eqref{eq:cutnear} for all the factors
with $8\epsilon\le\theta$, one has
\begin{align}
 K&\subseteq\mathcal T_b((P_k)_{k=1}^n), \label{eq:cutinside}\\
      \operatorname{exc}\left(K,\sum_{k=1}^n X_k\right)
                 &\le\left(2(8\epsilon/\theta)^{\theta/4}\right)^n .
                                                  \label{eq:cutpower}
\end{align}
The disjoint supports here are those of the
$n$ collections, each containing $X_k$, all
its $Y_{ik}$ and the graphs used on that
factor. No separation between the $Y_{ik}$
for the same $k$ is required.
\end{thm}
\begin{proof}
The space $U_n$ is neutral of rank one by
\eqref{eq:sloproduct} with zero twists and
\eqref{eq:condrank}. Projection to the all-zero
coordinate is an isomorphism onto $W$. Indeed
if that coordinate vanishes, every entry is
zero by induction on the number of nonzero
indices, using the graph condition on each
coordinate line. Rank one gives surjectivity.

If one replaces $M_k$ by its restriction over
a subspace $Z_k$ on the same support in each
factor, the resulting image is
$\bigcap_k Z_k$. Inclusion is automatic and
the ranks on the two sides are $\prod_k r(Z_k)$.
In particular $R_n(b)$ projects onto
$\mathcal T_b((P_k)_k)$.

Let $K^*$ be the inverse image of $K$ in $U_n$.
It is neutral by intersection with the neutral
constraint on the first coordinate. For fixed
$i$ and $S$ of size $j$, the lift of
$\bigcap_{k\in S}Y_{ik}$ belongs to the
product in which each of those $j$ factors
is restricted to the kernel of $Q_{ik}$.
Thus an entry with more than $n-j$ indices
equal to $i$ is zero on this lift, since
some such index lies in $S$. The same
vanishing holds on $K^*$ after summation
over $S$ and then using the inclusion
defining $K$. This holds simultaneously
for all $i$.

For the coordinates still allowed on $K^*$,
the twists $D^{(n)}$ are bounded below by
the common divisor
\[
                         D_* = -(n-j)\sum_i J_i .
\]
On a coordinate where every vector of $K^*$ vanishes, replace the
twist $D'$ by $D'\vee D_*$. This leaves the degrees of all
subspaces of $K^*$ unchanged, since deletion and restoration of
a zero coordinate are inverse scalar maps on these subspaces
under arbitrary twists at that coordinate. The resulting twists
are everywhere at least $D_*$. By increasing
differences for ordered twists, for every
finite-height $V\subseteq K^*$ we get
\begin{align*}
  g^{(n)}(K^*)-g^{(n)}(V)
      &\ge g_{D_*\mathbf1}(K^*)-g_{D_*\mathbf1}(V)\\
      &\ge -(n-j)a\big(r(K^*)-r(V)\big).
\end{align*}
The second inequality uses neutrality of
$K^*$, nonnegativity of $H(V)$ and common
translation of twists.

Take $V=K^*\cap R_n(b)$ and use supermodularity
to bound the same degree difference from above
by
\[
     g^{(n)}(K^*+R_n(b))-g^{(n)}(R_n(b)).
\]
By Lemma~\ref{lem:cutlow} this is at most
$-(n-b+1)\nu\big(r(K^*)-r(V)\big)$.
Since
\[
    (n-b+1)(1-\theta/4)
        > n(1-\theta/4)^2
        > n(1-\theta)\ge n-j ,
\]
the two bounds force $r(K^*)-r(V)=0$. Thus $V=K^*$.
Projecting $K^*\subseteq R_n(b)$ proves \eqref{eq:cutinside}.

For any $S$ of size $b$ apply
Lemma~\ref{lem:trtensor} to the pairs $P_k,X_k$
on $S$. By \eqref{eq:cutapprox} the excess
of $\bigcap_{k\in S} P_k$ over $\sum_k X_k$
is at most $(8\epsilon/\theta)^b$.
Excess over a fixed subspace is subadditive in the first
argument under sums by modularity. By \eqref{eq:cutinside}
the desired excess is therefore at most
\[
 \binom nb (8\epsilon/\theta)^b
 \le 2^n(8\epsilon/\theta)^{\theta n/4},
\]
since $8\epsilon\le\theta$ and $b\ge\theta n/4$.
\end{proof}

\section{Exponential bounds for neutral approximants}
\label{sec:cutgrowth}

\sectionopening{In this section, we approximate sums of disjointly
supported translates by neutral subspaces. Lemma~\ref{lem:cutuniform}
gives a common family of positive depths. Theorem~\ref{th:cutgrowth}
bounds the excess relative to the codimension of the sum, with the
exponential decay needed in Theorem~\ref{th:cutpredict}.}

We retain the system of \S\ref{sec:fieldaction}, including
Hypothesis~\ref{hyp:bitprice} for its construction. We first compute
the ranks of the spaces $\mathcal T_j$ of \S\ref{sec:cutgraph}.

\begin{lem}\label{lem:cutbin}
For subspaces $Z_k\subseteq W$ of ranks $r_k$
on pairwise disjoint supports,
\[
       r(\mathcal T_j(Z))=\Pr\left(\sum_k B_k\ge j\right)
\]
where the $B_k$ are independent Bernoulli
variables of means $r_k$.
\end{lem}
\begin{proof}
Append the last variable to the first $n-1$.
If $T_j,T_{j-1}$ refer to the first $n-1$ spaces,
the resulting space is
\[
                         T_j+(T_{j-1}\cap Z_n).
\]
Indeed intersection with $Z_n$ distributes
over a sum supported away from it by
multiplicativity of rank, as in the proof
of Lemma~\ref{lem:cutlow}. Since
$T_j\subseteq T_{j-1}$, the rank is
$(1-r_n)r(T_j)+r_n r(T_{j-1})$, using
multiplicativity twice and modularity.
This is exactly the probability recursion,
with initial rank one for $j\le0$ and zero for $j>0$ when $n=0$.
\end{proof}

\subsection{The positive depths of the neutral copies}\label{sec:r22_depths}
\sectionopening{In this subsection, we obtain Lemma~\ref{lem:cutuniform} by comparing translates at rational times before passing to all real times. We use the lemma in Theorem~\ref{th:cutgrowth} to control all the factors with the same divisors.}

Let $X\in\mathcal L_{\mathrm{fin}}^{G_\Q}$ have
arity one. Write $X(t)=X_t$ and $r=r(X)$.
Choose $\mathcal A$ of Theorem~\ref{th:fieldlow}
containing the entire orbit. In its diagonal
construction we may use \emph{all positive
rational} $h$ in the third group of comparisons,
since this adds only countably many inequalities.
Use the resulting $\psi_i,D_i$ here.

\begin{lem}\label{lem:cutuniform}
For every $\epsilon>0$ there is a $c>0$ and
a countable sequence of pairwise disjoint
effective divisors $V_i$ of degree $c$ such that
\begin{equation}\label{eq:cutuniform}
         d_{e^t V_i}\big(X(t),\psi_i X(t)\big)\le\epsilon
                        \quad(i\ge1,\ t\in\R).
\end{equation}
\end{lem}
\begin{proof}
Include the rational times $X(t)$ in
$\mathcal A_0$. Choose a depth parameter
$h_0>0$ in \eqref{eq:fieldfixed} at tolerance
$\epsilon/3$ for $X$. Take an interval $I$
about zero with rational endpoints such that
$\operatorname{dist}(X_{-s},X)\le\epsilon/3$
on $I$ by continuity. For fixed $t$ and
all sufficiently large $T$, if
$0<b\le h_0 e^t$, then
\[
       d_{bD(T,I)}(X(t),X(t-T))\le2\epsilon/3 .
\]
Indeed on a summand at $p$ compare $X(t)$
to $X(t-\log p)$ at depth $b w_p$ by
\eqref{eq:fieldfixed} at time $t-\log p$
and monotonicity in depth. Then compare with
$X(t-T)$ in ordinary distance. By isometry this distance is
$\operatorname{dist}(X_{-(\log p-T)},X)\le\epsilon/3$ since
$\log p-T\in I$. Average by \eqref{eq:fieldsplit}.
For each rational $t$ the diagonal construction
gives the same bound with arguments
$X(t),\psi_i X(t)$ at $bD_i(I)$ whenever
$b$ is positive rational and $b\le h_0 e^t$.

For any real $t$ fix a rational $b$ strictly
between $h_0 e^t/2$ and $h_0 e^t$ and apply
the preceding assertion at rational times $t_n$ tending to $t$.
For large $n$ we still have $b<h_0 e^{t_n}$. At this fixed divisor
$bD_i(I)$, rank continuity of both maps and contraction of reduction
give the bound at $t$ itself. By depth
monotonicity we can take
$V_i=(h_0/2)D_i(I)$, of degree $c=h_0|I|/2$.
\end{proof}

\begin{thm}\label{th:cutgrowth}
Suppose $r<1$. There is a countable set $S$
supporting $X(t)$ and the copies $\psi_i X(t)$
for all $t,i$. For each $\delta>0$ there is
a finite $C_\delta$ with the following property.
Let $\sigma_1,\ldots,\sigma_n$ be site
permutations taking $S$ to pairwise disjoint
sets. Let $R\ge1$, $\xi>0$ and
$\xi\le e^{t_k}\le R\xi$ for $1\le k\le n$.
Put $X_k=\sigma_k X(t_k)$. Then some neutral
$K$ supported on $\bigcup_k\sigma_k S$ satisfies
\begin{align}
      1-r(K)&\le C_\delta R\, e^{\delta n}(1-r)^n,
                                       \label{eq:cutgrowthrank}\\
      \operatorname{exc}\left(K,\sum_k X_k\right)
                  &\le e^{-n/\delta}(1-r)^n .
                                       \label{eq:cutgrowtherr}
\end{align}
Here $1-r(\sum_k X_k)=(1-r)^n$ exactly.
\end{thm}

\begin{proof}
Take the countable union of supports at
rational times and use continuity for the
existence of $S$. Lemma~\ref{lem:cutbin}
with $j=1$ proves the exact assertion.
Assume $n\ge1$, taking $K=0$ and $C_\delta\ge1$
for $n=0$. Put $\gamma=1-r>0$.
First choose $0<x<1$ with $\gamma+x<e^\delta\gamma$,
then $0<\theta\le1$ so small that
\[
           x^{-\theta}(\gamma+x)\le e^\delta\gamma .
\]
Next choose $\epsilon>0$ so small that
\[
       8\epsilon\le\theta,\qquad
       2(8\epsilon/\theta)^{\theta/4}
                          \le e^{-1/\delta}\gamma .
\]
Use the divisors of Lemma~\ref{lem:cutuniform}
for this $\epsilon$ and write $C$ for the
constant in $H(X(t))\le C e^t$ from Proposition~\ref{prop:fieldinv}.
Choose
\[
         m=\left\lfloor\frac{C R}{c\epsilon}\right\rfloor+1,
          \qquad J_i=\xi V_i\quad(1\le i\le m).
\]
Then $m\le C_\delta R$ with
$C_\delta=1+C/(c\epsilon)$. We have
$H(X_k)\le C R\xi\le\epsilon m c\xi$.
For $Y_{ik}=\sigma_k\psi_i X(t_k)$, isometry
gives $r(Y_{ik})=r$ and \eqref{eq:cutuniform}
gives $d_{J_i}(X_k,Y_{ik})\le\epsilon$
by $\xi\le e^{t_k}$. Thus both conditions
\eqref{eq:cutnear} hold on every factor.

To separate the supports of the auxiliary
projections, choose the complements for each
factor first. Their graphs use countable
supports. For each $k$ separately fix
$\sigma_k S$ pointwise and move the remaining
sites of those supports to fresh disjoint
countable sets outside the whole union,
by a site permutation. This keeps all
$X_k,Y_{ik}$ unchanged on the corresponding
factor and gives the required projections.
The final $K$ of Theorem~\ref{th:cutpower}
only uses the $Y_{ik}$, hence is supported
on the original union. Its excess satisfies
\eqref{eq:cutgrowtherr} by the choice of
$\epsilon$.

For each $i$ use Lemma~\ref{lem:cutbin}.
The probability of fewer than $\lceil\theta n\rceil$
successes in $n$ trials of probability $r$
is at most
\[
            x^{-\theta n}(\gamma+r x)^n
                    \le (e^\delta\gamma)^n .
\]
Indeed if the number $L$ of successes is less than
$\lceil\theta n\rceil$, then $L<\theta n$ and
$x^L\ge x^{\theta n}$, whereas $\mathbb E x^L=(\gamma+rx)^n$.
The codimension of the intersection is at most
the sum of the $m$ codimensions. This gives
\eqref{eq:cutgrowthrank}.
\end{proof}

\section{Recovering a subspace from a short interval of ranks}
\label{sec:cutinterval}

\sectionopening{In this section, we compute the distance to the rational
family $\mathcal K$ after placing a subspace in a shorter rank interval
(Lemma~\ref{lem:cutinterval}). Theorem~\ref{th:cutinterval} sums the
result over a chain. Lemma~\ref{lem:cutexact} passes to exact upper
and lower bounds, as needed in \S\ref{sec:cutpredict}.}

We work towards \eqref{eq:fieldinv}. All distances to $\mathcal K$
are infima in the given arity.
For $2\le a<\infty$ write
\begin{align*}
  d_a(X,D)&=(a-1)\operatorname{exc}(X,D)+\operatorname{exc}(D,X)\\
          &=r(D)-r(X)+a\operatorname{exc}(X,D),\\
  d_a(X)&=\inf_{D\in\mathcal K}d_a(X,D),\qquad
  d_a'(X)=\inf_{D\in\mathcal K}d_a(D,X).
\end{align*}
For $a=2$ both infima equal
$\inf_{D\in\mathcal K}\operatorname{dist}(X,D)$, so $d_2(X)=0$
implies $X\in\mathcal K$ by closedness. Each $d_a$ satisfies the
triangle inequality by the excess inequality
and is bounded above by $(a-1)$ times
ordinary distance. The identification of translates
in Theorem~\ref{th:fieldaction} gives
$d_a(X_t)=d_a(X)$ and $d_a'(X_t)=d_a'(X)$ for $X\in\mathcal F$.

\begin{lem}\label{lem:cutinterval}
Let $U\subseteq V$ belong to $\mathcal K$
in arity one, and let $X\subseteq W$ be
supported off a common countable support
of $U,V$. Put $I=U+(V\cap X)$.
For every $D\in\mathcal K$ in arity one,
\begin{equation}\label{eq:cutinterval}
        \big(r(V)-r(U)\big)d_a(X)
                     \le d_a(I,D).
\end{equation}
Moreover $\inf_{D\in\mathcal K}d_a(I,D)=\big(r(V)-r(U)\big)d_a(X)$.
\end{lem}

\begin{proof}
Write $u=r(U)$, $v=r(V)$, $\Delta=v-u$.
For the upper bound take $X'\in\mathcal K$,
move the common support of $U,V$ to fresh
sites outside countable supports of $X,X'$
while fixing $X$, and use $U+(V\cap X')$
on the moved support as approximant. Indeed
multiplicativity and modularity give
\[
           r(U+(V\cap X'))=u+\Delta r(X'),
\]
and likewise with $X$ and $X\cap X'$.
The construction for $X\cap X'$ gives a
subspace of both results, so the two
directed excesses are at most $\Delta$ times
the corresponding excesses between $X$ and
$X'$. Apply the inverse permutation and take
the infimum.

For the lower bound assume $\Delta>0$.
Fix a countable support of $X$ disjoint
from the given support of $U,V$.
Make $m$ copies $(U_i,V_i,I_i,D_i)$
by site permutations fixing that support
pointwise and taking the given support of
$U,V$ to pairwise disjoint sets. No restriction
is placed on the supports of $D_i$.
For each of the four sequences separately, form a decreasing chain
by successive insertion. To insert $Z$ into
$T_1\supseteq\cdots\supseteq T_{m-1}$, start with $Z$ and at each
position retain the sum with $T_j$ and carry the intersection to
position $j+1$. The space carried into position $j$ is
$T_{j-1}\cap Z$ by nesting. Thus the new space at $j$ is
\[
               T_j+(T_{j-1}\cap Z)
\]
where $T_0=W$, $T_m=0$. This lies between $T_j$ and
$T_{j-1}$, giving another decreasing chain.

Each comparison preserves order in both variables and preserves
the sum of the ranks by modularity. For two sequences $(A_i),(B_i)$,
denote the resulting chains by superscript $*$. Applying the same
construction to $(A_i\cap B_i)$ gives a chain contained term by term
in $(A_i^*\cap B_i^*)$. Hence
\[
  \sum_i r(A_i^*\cap B_i^*)\ge\sum_i r(A_i\cap B_i),\qquad
  \sum_i d_a(A_i^*,B_i^*)\le\sum_i d_a(A_i,B_i),
\]
where the second assertion follows by expanding $d_a$.
In particular this contraction holds even if the $D_i$ share sites.

For $U,V$ the recursion is that of
Lemma~\ref{lem:cutbin}, so $r(U_j^*)$ and
$r(V_j^*)$ are the upper binomial tails at
$j$ with parameters $(m,u)$ and $(m,v)$.
Monotonicity gives
\[
           V_j^*\cap X\ \subseteq\ I_j^*\
                            \subseteq\ U_j^*+X.
\]
Indeed intersection with $X$ preserves
sums on the disjoint supports by
multiplicativity, and addition of $X$
preserves intersections there as well.
For the latter, use inclusion and compute
both ranks by modularity and
$r(A+X)=r(X)+(1-r(X))r(A)$.

Choose $0<\eta<\Delta/2$ and restrict to
$m(u+\eta)<j<m(v-\eta)$. On this interval
\[
    \operatorname{dist}(I_j^*,X)
       \le r(U_j^*)+1-r(V_j^*)\le 1/(2m\eta^2),
\]
by the two inclusions and the variance bound
$m/4$ for each binomial variable. Since every
$D_j^*$ belongs to $\mathcal K$, contraction
gives
\[
    \#\{j:m(u+\eta)<j<m(v-\eta)\}
       \left(d_a(X)-\frac{a-1}{2m\eta^2}\right)
          \le m d_a(I,D).
\]
Divide by $m$, let $m\to\infty$, then
$\eta\downarrow0$.
\end{proof}

\subsection{Rank bounds for common upper and lower approximations}\label{sec:r22_common}
\sectionopening{In this subsection, we apply Lemma~\ref{lem:cutinterval} to successive sums and intersections. In Theorem~\ref{th:cutinterval} the rank differences telescope while the errors add.}

Let $X\in\mathcal F$ be of arity one.
Take any finite sequence $t_1,\ldots,t_m$
of real numbers and $Z_1,\ldots,Z_m\in\mathcal K$
of arity one. We require a common countable
support of all $Z_j$ disjoint from a common
countable support of all $X_{t_j}$.
Write $C=\sum_j Z_j$, $C'=\bigcap_j Z_j$.
For $D\in\mathcal K$ the following estimates
allow errors separately at each parameter.

\begin{thm}\label{th:cutinterval}
Under these assumptions
\begin{align}
    (r(X)+d_a(X))r(C)
       &\le r(D\cap C)+
           a\sum_j\operatorname{exc}(X_{t_j}\cap Z_j,D),
                                  \label{eq:cutintervalsum}\\
    (1-r(X)+d_a'(X))(1-r(C'))
       &\le 1-r(D+C')+
           a\sum_j\operatorname{exc}(D,X_{t_j}+ Z_j).
                                  \label{eq:cutintervalmeet}
\end{align}
\end{thm}

\begin{proof}
At step $j$ write $U=\sum_{i<j}Z_i$,
$V=U+Z_j$, $\Delta=r(V)-r(U)$.
The space to which we apply Lemma~\ref{lem:cutinterval} is
\[
    I=U+(X_{t_j}\cap V)=U+(X_{t_j}\cap Z_j),
            \qquad r(I)=r(U)+\Delta r(X).
\]
Here we used disjointness to distribute
intersection over sums. Compare it with
$D'=U+(D\cap V)$, of rank
$r(U)+r(D\cap V)-r(D\cap U)$. We have
\[
         \operatorname{exc}(I,D')
                    \le\operatorname{exc}(X_{t_j}\cap Z_j,D).
\]
Indeed adding $U$ to both arguments contracts
excess by modularity, and intersecting $D$
with $V$ does not change the excess of a
subspace of $V$ over $D$. Consequently
\begin{align*}
    \Delta d_a(X)
       &\le d_a(I,D')\\
       &=r(D')-r(I)+a\operatorname{exc}(I,D')\\
       &\le r(D\cap V)-r(D\cap U)-\Delta r(X)
                +a\operatorname{exc}(X_{t_j}\cap Z_j,D).
\end{align*}
Summing gives \eqref{eq:cutintervalsum}.

For \eqref{eq:cutintervalmeet} repeat the
argument in the reverse order on the lattice,
interchanging sum and intersection, zero and
$W$, and replacing rank by $1-r$. The new rank is modular and multiplicative
on the new meet of disjointly supported spaces
by $1-r(A+B)=(1-r(A))(1-r(B))$ there, and
each $d_a$ has its arguments reversed. For the interval lemma
the space associated with $V\supseteq U$ in the original order is
$V\cap(U+X)$, exactly
$U+(V\cap X)$ by modularity. Excess becomes
excess with the arguments exchanged.
\end{proof}

\subsection{Exact hulls}\label{sec:r22_hulls}
\sectionopening{In this subsection, we recover the least upper and greatest lower approximants from the limits of $d_a$ and $d_a'$ (Lemma~\ref{lem:cutexact}). Corollary~\ref{cor:cutratio} compares their ranks with those of neutral bounds.}

Any rank-closed lattice containing zero and
$W$ is closed under arbitrary sums and
intersections in the ranked system. In fact
take an increasing sequence of finite sums with
ranks tending to the supremum of all finite
sum ranks. Its limit contains each summand
by continuity of addition and the definition
of supremum. It is contained in every common
upper bound. Use the reverse order for
intersections. Define
\[
       X^+=\bigcap_{\substack{U\in\mathcal K\\ X\subseteq U}}U,
       \qquad
       X^-=\sum_{\substack{U\in\mathcal K\\ U\subseteq X}}U .
\]
They are supported on any support of $X$ by
uniqueness and stability of $\mathcal K$ under
site permutations. For $X\in\mathcal F$ they
commute with real translation by the same
argument.

\begin{lem}\label{lem:cutexact}
One has
\[
   r(X^+)=r(X)+\lim_{a\to\infty}d_a(X),
       \qquad r(X^-)=r(X)-\lim_{a\to\infty}d_a'(X).
\]
In Lemma~\ref{lem:cutinterval},
\[
                I^\pm=U+(V\cap X^\pm).
\]
\end{lem}

\begin{proof}
Put $b=\lim_{a\to\infty}(r(X)+d_a(X))$.
The quantities increase and are bounded above
by $r(X^+)$ by taking $D=X^+$. Choose $D_j$
in $\mathcal K$ with
\[
            r(D_j)+2^j\operatorname{exc}(X,D_j)\le b+2^{-j}
                  \qquad (j\ge1).
\]
Then $E_n=\bigcap_{j\ge n}D_j$ belongs to $\mathcal K$ and
$r(E_n)\le\inf_{j\ge n}(b+2^{-j})=b$. Also
\[
 \operatorname{exc}(X,E_n)
 \le\sum_{j\ge n}\operatorname{exc}(X,D_j)
 \le\sum_{j\ge n}2^{-j}(b+2^{-j})\longrightarrow0 .
\]

Here the excess bound follows by modularity
on the intersections inside $X$ and passage
to a decreasing limit. Since the $E_n$ increase, $\sum_n E_n$ has
rank at most $b$ and contains $X$, proving equality. Reverse the order to
obtain the second limit.

For the interval formula, take the infimum
and then the limit in \eqref{eq:cutinterval}.
This gives $r(I^+)=r(U)+(r(V)-r(U))r(X^+)$.
The containment $I^+\subseteq U+(V\cap X^+)$
and equality of ranks prove the claim. Reverse
the order again for $I^-$.
\end{proof}

For $Z\in\mathcal F$ put
$\mathcal C(Z)=\sum_{t\in\R}Z_t$ and
$\mathcal C_*(Z)=\bigcap_{t\in\R}Z_t$.
Both lie in $\mathcal F$ and are fixed by
all translations, hence are neutral by
\S\ref{sec:fieldlow}. They are the least
neutral upper bound and greatest neutral
lower bound, since every neutral subspace
is fixed. In particular both lie in
$\mathcal K$.

\begin{cor}\label{cor:cutratio}
For $X\in\mathcal F$ and $Z\in\mathcal K$
of arity one with disjoint supports we have
\begin{align*}
  \mathcal C(X\cap Z)&=\mathcal C(X^+\cap Z),&
  r(\mathcal C(X\cap Z))&\ge r(X^+)\,r(\mathcal C(Z)),\\
  \mathcal C_*(X+Z)&=\mathcal C_*(X^-+Z),&
  1-r(\mathcal C_*(X+Z))&\ge
             (1-r(X^-))(1-r(\mathcal C_*(Z))).
\end{align*}
\end{cor}
\begin{proof}
Translations preserve supports. For each
$t$, the neutral upper bound on the left
contains $(X_t\cap Z_t)^+=X_t^+\cap Z_t$ by
Lemma~\ref{lem:cutexact} with $U=0,V=Z_t$.
Take the sum to get the first equality.
For the inequality take $D=\mathcal C(X\cap Z)$
and $Z_j=Z_{t_j}$ in \eqref{eq:cutintervalsum}.
All errors vanish. Take $a\to\infty$ and
the supremum over finite sets of times.
The second line follows by reversal.
\end{proof}

Thus it would suffice, for each such $X$,
to find $Z$ with $r(\mathcal C(Z))>0$
and ratio $r(\mathcal C(X\cap Z))/r(\mathcal C(Z))$
arbitrarily close to $r(X)$. Alternatively
one can seek the analogous upper estimate
for the right side of \eqref{eq:cutintervalsum}
at $a=2$, divided by $r(C)>0$, allowing
approximate containments. The latter
criterion is necessary as well, by taking
one time $t_1=0$, $Z_1=W$, $D=X$ if $X$
already belongs to $\mathcal K$. The neutral
approximation in Theorem~\ref{th:cutgrowth}
by itself gives neither estimate.

\section{How much of a translate is determined by earlier ones}
\label{sec:cutpredict}

\sectionopening{In this section, we apply \eqref{eq:cutgrowtherr}
to an ordered sequence of translates. Lemma~\ref{lem:cutpeel} removes
one summand at a time, giving the product estimate in
Theorem~\ref{th:cutpredict}. On an arithmetic progression this bounds
the codimension of the greatest lower approximant
(Corollary~\ref{cor:cutpredict}).}

In arity one put $q(A)=1-r(A)$. For a family
$\mathcal B$ of elements of $\mathcal F$,
let $\langle\mathcal B\rangle$ be the closed
family generated by $\mathcal B$, its site
permutations and all neutral spaces under the
operations of \S\ref{sec:trlinear}. No other
time translates are included as generators.
Use $d_a'(X\mid\mathcal B)$ for $d_a'(X)$ of
\S\ref{sec:cutinterval} with $\mathcal K$
replaced by $\langle\mathcal B\rangle$. Thus
\[
       d_a'(X\mid\mathcal B)
          =\inf_{A\in\langle\mathcal B\rangle}
             \big(q(A)-q(X)+a\operatorname{exc}(A,X)\big).
\]
This is at most $r(X)$ by taking $A=0$.
The interval lemma, its reversed form
and Lemma~\ref{lem:cutexact} hold for this
family since their proofs use just rank
closure, the lattice operations, the two
endpoints and stability under permutations.

\begin{lem}\label{lem:cutpeel}
Let $X,Z\in\mathcal F$ be supported on
disjoint countable sets, that for $Z$
being $T$. Suppose $Z\in\langle\mathcal B\rangle$.
Let $D$ be neutral, $a\ge2$, $0<\eta<q(X)$,
and set
\[
            \lambda=q(X)+d_a'(X\mid\mathcal B)-\eta .
\]
There is a neutral $M$ supported on $T$ with
\begin{align*}
          \lambda q(M)&\le q(D),\\
          \eta\operatorname{exc}(M,Z)
                   &\le a\operatorname{exc}(D,X+Z).
\end{align*}
\end{lem}

\begin{proof}
Maximize
\[
                q(D+U)-\lambda q(U)
\]
over all $U\in\mathcal F$ supported on $T$.
This is a continuous supermodular function
on a closed lattice. Indeed
$D+(U\cap V)\subseteq(D+U)\cap(D+V)$ and
$q$ reverses inclusion. The functional is
bounded, so the argument of
Proposition~\ref{prop:cutapprox} gives a
unique largest maximizer $M$. Since $D$
is neutral and the domain is invariant
under all translations, this maximizer is
fixed by all translations. Thus $M$ is
neutral by \S\ref{sec:fieldlow}.
Here the domain is the whole family on $T$. The smaller
$\langle\mathcal B\rangle$ need not be stable under translation.
Comparing with $W$ gives
$\lambda q(M)\le q(D+M)\le q(D)$.

Set $V=M\cap Z$, $\Delta=q(V)-q(M)$ and
\[
       A=M\cap(D+V),\qquad J=M\cap(X+V).
\]
Comparing with $V$ gives
\[
      q(A)-q(M)=q(D+V)-q(D+M)\le\lambda\Delta
\]
by modularity. We have $q(J)-q(M)=q(X)\Delta$
by the same identity and disjointness.
Also $J=M\cap(X+Z)$, since
$X+(M\cap Z)=(X+M)\cap(X+Z)$ by disjointness.
It follows that
\[
           \operatorname{exc}(A,J)
                      \le\operatorname{exc}(D,X+Z)
\]
by intersecting with $M$ and using $V\subseteq Z$.

All of $V,M,A$ belong to
$\langle\mathcal B\rangle$. Apply the
reversed interval estimate for $V\subseteq M$
to get
\begin{align*}
  \Delta d_a'(X\mid\mathcal B)
        &\le d_a(A,J)
         =q(A)-q(J)+a\operatorname{exc}(A,J)\\
        &\le(\lambda-q(X))\Delta+
                    a\operatorname{exc}(D,X+Z).
\end{align*}
Now $\Delta=\operatorname{exc}(M,Z)$,
giving the second inequality.
\end{proof}

\begin{thm}\label{th:cutpredict}
Let $X\in\mathcal L_{\mathrm{fin}}^{G_\Q}$
of arity one have $\gamma=q(X)>0$.
For $a\ge2$ and $\beta>0$ there exists
$C=C(X,a,\beta)$ such that for every
nonempty ordered sequence of times
$t_1,\ldots,t_n$,
\begin{equation}\label{eq:cutpredict}
   \prod_{j=1}^n
      \left(1+\frac{d_a'(X_{t_j}\mid
                   X_{t_1},\ldots,X_{t_{j-1}})}{\gamma}\right)
          \le C\exp\big(\max_j t_j-\min_j t_j+\beta n\big).
\end{equation}
The order need not be chronological.
\end{thm}
\begin{proof}
Put $\delta_j=d_a'(X_{t_j}\mid
                   X_{t_1},\ldots,X_{t_{j-1}})$.
Choose $0<\eta<\gamma$ so small that
$(1-\eta/\gamma)^{-1}\le e^{\beta/2}$,
then $0<\epsilon\le\beta/2$ so small that
$(a/\eta)e^{-1/\epsilon}\le1/2$.
Apply Theorem~\ref{th:cutgrowth} with
$\delta=\epsilon$,
$\xi=\exp(\min_j t_j)$,
$R=\exp(\max_j t_j-\min_j t_j)$.
Write $Y_j=\sigma_j X_{t_j}$ for disjoint
copies there, $Z_j=Y_1+\cdots+Y_j$ and
$Z_0=0$.

Starting from its neutral $D_n=K$, repeat
Lemma~\ref{lem:cutpeel} in decreasing order
$j=n,\ldots,1$. Use $D=D_j$, $X=Y_j$,
$Z=Z_{j-1}$, and the previous $j-1$ times
as generators. The distance is exactly
$\delta_j$ by permutation invariance.
Obtain neutral $D_{j-1}$ with
\begin{align*}
      (\gamma+\delta_j-\eta)q(D_{j-1})
                         &\le q(D_j),\\
         \operatorname{exc}(D_{j-1},Z_{j-1})
                         &\le(a/\eta)\operatorname{exc}(D_j,Z_j).
\end{align*}
Consequently
\[
          r(D_0)\le(a/\eta)^n e^{-n/\epsilon}\gamma^n
                              \le1/2,
      \qquad
          \prod_j(\gamma+\delta_j-\eta)
                  \le2 q(D_n)\le 2C_\epsilon R e^{\epsilon n}\gamma^n .
\]
For every $j$ we have
\[
 \frac{\gamma+\delta_j}{\gamma+\delta_j-\eta}
 \le(1-\eta/\gamma)^{-1}\le e^{\beta/2}.
\]
Multiply these inequalities, divide by $\gamma^n$ in the product
bound above and use $\epsilon\le\beta/2$. This gives
\eqref{eq:cutpredict} with $C=2C_\epsilon$.
\end{proof}

\begin{cor}\label{cor:cutpredict}
For $h\in\R$ and $X$ as above put
\[
          \mathcal P_h(X)=\langle X_{-jh}:j\ge1\rangle .
\]
Let $X_h^{\rm in}$ denote the greatest
subspace of $X$ belonging to $\mathcal P_h(X)$.
Then
\begin{equation}\label{eq:cutpast}
                  q(X_h^{\rm in})\le e^{|h|}q(X).
\end{equation}
\end{cor}
\begin{proof}
Use $t_j=jh$ and apply the translation
by $-jh$ in the $j$-th distance. It
identifies the comparison family with that
generated by $X_{-h},\ldots,X_{-(j-1)h}$
and their site permutations together with
the neutral spaces. Thus each distance is
at least $d_a'(X\mid (X_{-ih})_{i\ge1})$.
The span of the times is $(n-1)|h|$. With $a,\beta$ fixed,
take $n$-th roots in \eqref{eq:cutpredict} and let $n\to\infty$.
Then let $\beta\downarrow0$. This yields
\[
           \gamma + d_a'(X\mid (X_{-ih})_{i\ge1})
                          \le e^{|h|}\gamma .
\]
The limit $a\to\infty$ gives \eqref{eq:cutpast}
by Lemma~\ref{lem:cutexact}. For $X=W$,
\eqref{eq:cutpast} is immediate.
\end{proof}

\section{The reverse estimate by changing the order}
\label{sec:cutdual}

\sectionopening{In this section, we reverse the order in
Theorem~\ref{th:cutgrowth} to bound the rank of a least upper
approximant (Corollary~\ref{cor:cutpastplus}).
Lemma~\ref{lem:cutdualtilt} gives the degree inequality in this
order, and Lemma~\ref{lem:cutdualgraph} replaces the graph by
a quotient. Theorem~\ref{th:cutdual} then supplies the exponential
estimate for intersections.}

The construction uses the same ambient system and requires no
identification of $W$ with its algebraic dual.

\subsection{Two modified degrees in reverse order}\label{sec:r22_reversal}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cutdualtilt} by reflecting the piecewise linear majorant in \eqref{eq:limmajor}. We keep track of the degree of the full space in this reflection.}

Use precisely the same specified subspaces
in every arity $k$, with
\[
       r^\circ(A)=k-r(A),\qquad
       g_D^\circ(A)=g_{-D}(A)-g_{-D}(W^k).
\]
In this order, zero means the original $W^k$,
the top means the original zero, meet means
sum, and join means intersection. The rank
distance and the height are unchanged.
In particular the finite-height spaces are
unchanged. Rank is modular, degree is
supermodular and upper semicontinuous.
The degree is still additive on direct
sums, and
\[
     g^\circ_{D+B\mathbf1}(A)=g^\circ_D(A)+
                                      (\partial B)r^\circ(A).
\]
Monotonicity in twists follows by applying
increasing differences to $A\subseteq W^k$
with the two negated twists. Increasing
differences itself persists since both
orders, on twists and on subspaces, are
reversed. Repeat conditions on arrays as
before, using the new meet for their product,
so
\[
             Y\boxtimes^\circ X=Y^{[1]}+X^{[2]}.
\]
In particular rank is again multiplicative
on products with disjoint supports, by
modularity and \eqref{eq:condrank}.

\begin{lem}\label{lem:cutdualtilt}
The product degree, corner identity and
quotient slope assertion of
Theorem~\ref{th:sloproduct} hold in the
reversed order with the degrees and ranks
just defined.
\end{lem}
\begin{proof}
A modified degree $u^\circ$ with parameters
$(E,Y_0,Y_1,b,v)$ in the reversed notation
satisfies
\[
       u^\circ(A)=u(A)-U,\quad U=u(W^k),
       \quad u\ \text{has parameters}\
                    (-E,Y_0,Y_1,b,-v-2b).
\]
Indeed
$r^\circ(A+Y_i)=k-r(A)-r(Y_i)+r(A\cap Y_i)$.
The two terms with coefficient $b$ therefore contribute $-2b r(A)$
in addition to the two intersection ranks and the constant.
For the second modified degree $t^\circ$ in arity $n$ write
$T=t(W^n)$ similarly. On arrays the first pair of conditions is
repeated $n$ times and the second pair $k$ times. Thus
\eqref{eq:twotilts} and the definition of the maxima give
\begin{align*}
       (u^\circ*t^\circ)(A)&=(u*t)(A)-nU-kT,\\
       H_{u^\circ}(\mu)&=H_u(-\mu)-U+k\mu,\\
       H_{t^\circ}(\mu)&=H_t(-\mu)-T+n\mu .
\end{align*}
We use $H_u(\mu)=\max_A(u(A)+\mu r(A))$ as in
\S\ref{sec:matrixlimit}. Suppose \eqref{eq:limmajor} holds for
$u^\circ$ on $[-L_t-1,L_t+1]$, where $t$ denotes the ordinary
modified degree. Substituting $-\mu$ for $\mu$ and using
$(-\mu-a_i)_+=(\mu+a_i)_+-\mu-a_i$ gives on this interval
\[
   H_u(\mu)\le U+\alpha-\sum_i c_i a_i+
        \left(k-p-\sum_i c_i\right)\mu+
                             \sum_i c_i(\mu+a_i)_+ .
\]
The coefficient of $\mu$ may have either sign in
\eqref{eq:limmajor}. Apply \eqref{eq:limtilts} with knots $-a_i$
and subtract $nU+kT$. Each term with coefficient $c_i$ becomes
$H_t(a_i)-T-na_i=H_{t^\circ}(-a_i)$ after collection. This gives
\[
          (u^\circ*t^\circ)(A)
             \le n\alpha-pT+\sum_i c_i H_{t^\circ}(-a_i),
\]
precisely \eqref{eq:limtilts} in reversed
notation, since $t^\circ$ on the new top
is $-T$.

This implication enters Lemma~\ref{lem:sloapprox} as follows.
Lemma~\ref{lem:sloclip} and \eqref{eq:slobend} use only
supermodularity, modularity and local upper bounds from upper
semicontinuity. Return to the notation of that proof, where $T$
now denotes the coefficient in the second modified degree.
Choose $T$ there first, then choose $A$ large enough for all shifts
in $[-L_t-1,L_t+1]$ with $t$ the ordinary degree corresponding to
the second modified degree in reverse order. The proposed
$h$ has just two knots $-b,B-b$, with
nonnegative coefficients $q-u_0,u_0$.
Apply the implication just proved in place
of summing over subdivisions. The two last terms use the maxima
at shifts $b,b-B$ of the second modified degree. For $\ell=0,B$
these are bounded by $(T-a-\ell)s+H+m+\epsilon$ as there.
This gives the same bound for the combined degree.
The interval identities used
afterwards are modular lattice identities.
In particular for the penultimate one use
\[
    (V\vee(Y')^{[1]})\wedge X^{[2]}
      =V\vee((Y')^{[1]}\wedge X^{[2]})=V
\]
in the chosen order. Ranks on repeated
conditions and degrees there have the same
form by direct sums and common translation.
Thus \eqref{eq:sloapprox} follows in this
order. The two applications with an endpoint
at zero or top and the supermodularity
argument in Theorem~\ref{th:sloproduct} use
exactly these properties. This proves the
lemma.
\end{proof}

\subsection{A quotient in place of the graph}\label{sec:r22_dualquotient}
\sectionopening{In this subsection, we use a surjection onto $W$ to represent the reversed interval. Lemma~\ref{lem:cutdualgraph} computes the resulting degree from the ranks of intersections with the coordinate axes.}

Use the same $J_i,Y_i,a_i,a,\theta$ as in
\S\ref{sec:cutgraph}. For each $i$ choose a
neutral projection $R_i$ \emph{onto} $Y_i$.
Put
\[
        \pi(x)=x_0+\sum_{i=1}^m R_i x_i,\qquad
        N=\ker\pi,\qquad N_X=N+\iota_0X,
\]
where $\iota_i$ denotes the inclusion on
axis $i$ and $N_X=\pi^{-1}X$.
These are ordinary operations. In reverse
order $N$ plays the role of $M$ and $N_X$
that of $M_X$ in \S\ref{sec:cutgraph}.
Indeed $r^\circ(N_X)=1-r(X)$, and
$X\mapsto N_X$ gives a lattice isomorphism
onto the interval of ordinary superspaces
of $N$. Its inverse is pullback along
$\iota_0$.

\begin{lem}\label{lem:cutdualgraph}
For $D=(0,-J_1,\ldots,-J_m)$ and $X$ of
finite height,
\[
    g_D^\circ(N_X)=-H(X)-\sum_i a_i
                        \operatorname{exc}(\rho_iY_i,\rho_i X).
\]
\end{lem}
\begin{proof}
The height of $N_X$ is at most $H(X)$ by
neutrality of $N$ and height submodularity,
and at least $H(X)$ by intersecting with
the zeroth axis. The reduced graph of
$-\sum_i R_i x_i$ is the reduction of $N$
by Proposition~\ref{prop:redalgebra} since
all its maps are neutral. Each reduced $R_i$
has image $\rho_iY_i$, by the projection
argument of Lemma~\ref{lem:cutgraph}.

At the reduction indexed by $i$, inclusion
and equality of ranks give
\[
               \rho_i N_X=\rho_i N+\iota_0\rho_i X,
\]
since the two terms on the right have zero
intersection. Thus the intersection of
$\rho_i N_X$ with axis $i$ has rank
$1-\operatorname{exc}(\rho_iY_i,\rho_i X)$,
the rank of the inverse image of $\rho_i X$
under the reduced $R_i$.

Putting positive twist $J_i$ on axis $i$ changes ordinary degree
by $a_i$ times that intersection rank. Indeed translate every
coordinate by $J_i$, adding $a_i r(N_X)$, and apply
\eqref{eq:redprojs} with $-J_i$ on all other coordinates.
The subtracted term is $a_i$ times the rank of the projection of
$\rho_i N_X$ onto those coordinates. Rank-nullity gives the stated
change. For the full space the change is $a_i$. Subtract this and
sum over the disjoint divisors to obtain the formula.
\end{proof}

Since the last excess is exactly excess
in reverse order with the arguments $X,Y_i$
after reduction, Proposition~\ref{prop:cutapprox}
now applies verbatim with $N_X$ in place of
$M_X$. Its proof uses the order interval,
the degree formula, equal ranks and the
distance bound at the chosen depths. In the
reduced lattice the reversed rank is again
arity minus rank. In particular distances
are unchanged. The largest maximizer in
the reversed order gives the same support
conclusion by uniqueness. The product
quotient estimate of Lemma~\ref{lem:cutlow}
holds by Lemma~\ref{lem:cutdualtilt}, since
the proof used only that quotient inequality,
the nonpositive degree for nonpositive twists,
and distributivity across disjoint supports
by ranks.

\subsection{Lifting the reversed thresholds}\label{sec:r22_thresholds}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutdual} by representing each class modulo the sum of the kernels on a single coordinate axis. This allows us to apply Lemma~\ref{lem:cutlow} in the reversed order.}

For a sequence of length $n$ put
\[
    \mathcal U_j(Y)=\bigcap_{|S|=j}\sum_{k\in S}Y_k,
\]
the reversed $\mathcal T_j$. Use $n$
disjoint factors of the preceding construction,
with $N_k,R_{ik},Y_{ik}$ in place of
$N,R_i,Y_i$. In the array space let
\[
              N_*=\sum_{k=1}^n N_k^{[k]},
          \qquad e=\iota_{(0,\ldots,0)} .
\]
The codimension of $N_*$ is one by reversed
product rank. Also $N_*+eW$ is the full
array space. Indeed for a multi-index $I$ with
$I_k=i\ne0$ and $I'$ obtained by changing
that index to zero, the axis inclusions
satisfy
\[
               \iota_I x\equiv\iota_{I'}R_{ik}x
                                             \pmod{N_*}.
\]
Apply this until all indices are zero.
Thus the displayed sum is direct by rank.
Pullback along $e$ identifies the lattice
above $N_*$ in ordinary order with that
in $W$. In particular
\[
      \sum_k ((N_k)_{Z_k})^{[k]}=N_*+e\sum_k Z_k
\]
for any $Z_k$ on their respective supports,
where $(N_k)_{Z_k}$ denotes $N_{Z_k}$ on
factor $k$. Inclusion of the right side
is immediate, and both sides have ordinary
codimension $\prod_k(1-r(Z_k))$.

Take $j=\lceil\theta n\rceil$,
$b=\lceil\theta n/4\rceil$ and
\[
        K'=\sum_i\mathcal U_j((Y_{ik})_k),
               \qquad K^*=N_*+eK'.
\]
The latter is neutral and contains every
coordinate axis with more than $n-j$ occurrences
of any one $i\ge1$. Indeed, for a
given $i$ and any $S$ of size $j$, choose
$k\in S$ with $I_k=i$. In the congruence
argument above eliminate this index
\emph{last}. The representative on the
zeroth axis has coefficient in $Y_{ik}$.
The coefficient is unique by the direct
sum, hence lies in $\sum_{k\in S}Y_{ik}$
for every such $S$. This proves the assertion
without any commutativity assumption on
the projections.

For the reversed degree, containment of a full axis in the
ordinary order allows us to change the twist on that coordinate.
Indeed $K^*$ and its ordinary superspaces split off that axis,
whose degree cancels in the definition of $g^\circ$. Replace its
twist $D'$ by $D'\vee D_*$, where $D_*$ denotes
$-(n-j)\sum_i J_i$. On every remaining coordinate the twist
is at least this large since each $i\ge1$ occurs at most $n-j$ times.
Let $R$ denote $R_n(b)$ formed in reverse order and put
$V=K^*+R$, the meet in this order. Write $d=r^\circ(K^*)-r^\circ(V)$.
Increasing differences, neutrality of $K^*$ and common translation
give the lower bound below. Supermodularity and
\eqref{eq:cutlowprod} applied to the reversed join $K^*\cap R$
give the upper bound, since $r^\circ(K^*\cap R)-r^\circ(R)=d$.
With the array twists understood, we obtain
\[
 -(n-j)a d\le g^\circ(K^*)-g^\circ(V)
 \le g^\circ(K^*\cap R)-g^\circ(R)\le -(n-b+1)\nu d .
\]
As $(n-b+1)\nu>(n-j)a$, we have $d=0$ and hence $R\subseteq K^*$
in ordinary order. Pullback along $e$ now gives
\[
                 \mathcal U_b((P_k)_k)\subseteq K'
\]
in ordinary order, by the lattice identification
above. Here $P_k$ are the reversed approximants.

For any $b$ factors, the excess of
$\bigcap X_k$ over their sum of $P_k$ is
bounded by the product of
$\operatorname{exc}(X_k,P_k)$ on those
factors by Lemma~\ref{lem:trtensor}.
Thus summing over choices of factors gives
\[
      \operatorname{exc}\left(\bigcap_k X_k,K'\right)
                       \le \big(2(8\epsilon/\theta)^{\theta/4}\big)^n.
\]

\begin{thm}\label{th:cutdual}
Under the hypotheses and conventions of
Theorem~\ref{th:cutgrowth}, now assuming
$r>0$ in place of $r<1$, a neutral $K'$
on the same union of supports can be taken
with
\[
         r(K')\le C_\delta R e^{\delta n} r^n,\qquad
         \operatorname{exc}\left(\bigcap_k X_k,K'\right)
                                    \le e^{-n/\delta} r^n .
\]
\end{thm}
\begin{proof}
Use the same divisors, moving auxiliary
supports as there. Use the parameter choices
of that proof with $r$ in place of $\gamma$.
The threshold probability is now computed
by Lemma~\ref{lem:cutbin} in reverse order,
so that $r(\mathcal U_j((Y_{ik})_k))$ is
the probability of fewer than $j$ successes
with success probability $1-r$. The same
binomial bound gives the rank estimate.
The excess estimate was proved above.
\end{proof}

\begin{cor}\label{cor:cutpastplus}
Let $X\in\mathcal L_{\mathrm{fin}}^{G_\Q}$
have arity one. For any real $h$ let
$X_h^{\rm out}$ be the least member of
$\mathcal P_h(X)$ containing $X$. Then
\begin{equation}\label{eq:cutpastplus}
                  r(X_h^{\rm out})\le e^{|h|}r(X).
\end{equation}
\end{cor}
\begin{proof}
For $r(X)=0$ this is immediate. Otherwise
apply \S\ref{sec:cutpredict} in the reversed
order. The same comparison families are used
throughout, since they are closed under both
lattice operations. Lemma~\ref{lem:cutpeel}
uses only modularity, the rank on disjoint
supports, the interval lemma and the fact
that translation-fixed members of $\mathcal F$
are neutral. Theorem~\ref{th:cutdual} supplies
the starting approximant in this order, so
\eqref{eq:cutpredict} holds with $d_a$ in
place of $d_a'$ and $r(X)$ in place of
$\gamma$. Taking $a\to\infty$ as in
Corollary~\ref{cor:cutpredict} gives the claim.
\end{proof}

\section{Exact recovery from a one-sided arithmetic progression}
\label{sec:cutrecover}

\sectionopening{In this section, we extend the estimates to the rank
closure (Proposition~\ref{prop:cutclosure}). We then prove that the
translates at times $-jh$, $j\ge1$, generate $X$ whenever
$|h|<\log 2$ (Theorem~\ref{th:cutrecover}). The result holds in every
finite arity.}

The order of approximation matters. We compare individual factors
before multiplying their excesses, since an additive error independent
of $n$ would exceed the required exponential bound for large $n$.

\begin{prop}\label{prop:cutclosure}
Theorems~\ref{th:cutgrowth}, \ref{th:cutdual}
and~\ref{th:cutpredict}, the reversed form
of \eqref{eq:cutpredict}, and the bounds
\eqref{eq:cutpast} and \eqref{eq:cutpastplus}
hold for all $X\in\mathcal F$ of arity one
with the same rank restrictions.
\end{prop}

\begin{proof}
Choose finite invariant expressions $X^{(l)}$
tending to $X$ by Proposition~\ref{prop:fieldinv}.
Take a single countable support for all
their translates, those of $X$ and the neutral
copies used for the approximants in
\S\ref{sec:cutgrowth}. This is possible by
continuity of the orbit maps.

For Theorem~\ref{th:cutgrowth} write
$\gamma=1-r(X)>0$. Choose $x,\theta$ with
the strict inequality
$x^{-\theta}(\gamma+x)<e^\delta\gamma$.
Choose $\epsilon$ so small that
\[
         9\epsilon\le\theta,\qquad
            2(9\epsilon/\theta)^{\theta/4}
                          \le e^{-1/\delta}\gamma .
\]
Then fix $l$ so large that
\[
    \operatorname{dist}(X^{(l)},X)\le\epsilon,\qquad
    x^{-\theta}(1-r(X^{(l)})+x)<e^\delta\gamma.
\]
Use all the divisors, neutral copies, graphs
and comparison subspaces $P_k$ for this
single $X^{(l)}$. They give the same inclusion
\eqref{eq:cutinside} in terms of the $P_k$.
But by isometry and the triangle inequality
we now have
\[
              \operatorname{exc}(P_k,\sigma_k X_{t_k})
                   \le 8\epsilon/\theta+\epsilon
                   \le 9\epsilon/\theta .
\]

Apply Lemma~\ref{lem:trtensor} to these pairs before summation.
For $b=\lceil\theta n/4\rceil$ the resulting excess is bounded by
\[
 \binom nb(9\epsilon/\theta)^b
 \le\big(2(9\epsilon/\theta)^{\theta/4}\big)^n
 \le e^{-n/\delta}\gamma^n .
\]
This proves \eqref{eq:cutgrowtherr}. The second strict inequality
at the choice of $l$ gives the required rank
bound for the neutral intersection, and the
constant multiplying $R$ is independent of
$n$ because $l$ was fixed first. The proof
of Theorem~\ref{th:cutdual} works identically
with $\gamma=r(X)$, $r(X^{(l)})$ in place
of $1-r(X^{(l)})$, and the excesses reversed.
The other assertions now follow since
Lemma~\ref{lem:cutpeel} and the remaining
arguments require no height bound.
\end{proof}

\subsection{Two complementary restrictions}\label{sec:r22_complements}
\sectionopening{In this subsection, we apply the upper and lower estimates to two subspaces obtained from neutral complements. The resulting bounds on the same rank difference give Theorem~\ref{th:cutrecover} and the translation criterion in Corollary~\ref{cor:cutsemigroup}.}

For a rank-closed family $\mathcal D$
in $\mathcal F$ containing the neutral spaces,
write $X^-_{\mathcal D},X^+_{\mathcal D}$
for the greatest lower and least upper
approximants in $\mathcal D$, as in
Lemma~\ref{lem:cutexact}. Suppose $\mathcal D$
is stable under site permutations and the
finite operations. We use $\mathcal P_h(X)$
also for subspaces of higher arity, with
same generators as in \S\ref{sec:cutpredict}.

\begin{thm}\label{th:cutrecover}
Let $X\in\mathcal F$ have any finite arity.
If $\mathcal P_h(X)\subseteq\mathcal D$, set
$U=X^-_{\mathcal D}$, $V=X^+_{\mathcal D}$.
Then
\begin{equation}\label{eq:cutrecover}
    r(V)-r(U)
      \le e^{|h|}\min\{r(X)-r(U),r(V)-r(X)\}.
\end{equation}
In particular for $|h|<\log 2$,
\[
              X\in\langle X_{-jh}: j\ge1\rangle .
\]
\end{thm}
\begin{proof}
First consider arity one. The bounds
\eqref{eq:cutpast} and \eqref{eq:cutpastplus}
hold with $\mathcal D$ in place of
$\mathcal P_h(X)$, since enlarging the
comparison family can only improve them.
Apply Theorem~\ref{th:polcommon} separately to the singletons
$\{U\}$ and $\{V\}$ to choose neutral complements $C_U,C_V$,
respectively. Consider
\[
               Y=X\cap C_U,\qquad Z=X+C_V .
\]
All the past samples at times $-jh$, $j\ge1$,
of $Y,Z$ belong to $\mathcal D$ since
the complements are fixed by translation.
Write $A=Y^+_{\mathcal D}$. Then $A\subseteq V\cap C_U$.
As $U+A$ belongs to $\mathcal D$ and contains $X=U+Y$,
we have $V\subseteq U+A\subseteq V$. Intersecting with $C_U$
gives $A=V\cap C_U$ by modularity.

Likewise $B=Z^-_{\mathcal D}$ contains $U+C_V$, while
$B\cap V$ belongs to $\mathcal D$ and lies in $Z\cap V=X$.
Thus $B\cap V=U$. Since $C_V\subseteq B$ and $V+C_V=W$,
modularity gives $B=C_V+(B\cap V)=C_V+U$. Consequently
\begin{align*}
      r(V)-r(U)&=r(Y_{\mathcal D}^+)
           \le e^{|h|}r(Y)=e^{|h|}(r(X)-r(U)),\\
      r(V)-r(U)&=q(Z_{\mathcal D}^-)
           \le e^{|h|}q(Z)=e^{|h|}(r(V)-r(X)).
\end{align*}
This proves the first claim in arity one.

For arity $k>1$ we reduce to arity one
without changing the generated families or
the normalization of rank. First
the arity-one bounds imply, for every $X$
in arity $k$ whose indicated past samples
belong to $\mathcal D$,
\begin{equation}\label{eq:cutrecoverlarge}
      r(X^+_{\mathcal D})\le e^{|h|}r(X),\qquad
      k-r(X^-_{\mathcal D})\le e^{|h|}(k-r(X)).
\end{equation}
Take matrix units $E_{ij}$ on a fresh site
outside a support of $X$, hence also off all
its translates, as in \S\ref{sec:prodslopes}.
Write $Q_i=E_{ii}W$. Use the neutral
isomorphism $Q_1^k\to W$ of that section
to carry $X\cap Q_1^k$ to $\widehat X$.
It has rank $r(X)/k$ by disjointness.
This operation commutes with translation
as it uses only neutral graphs, intersections
and projections. In particular the past
samples of $\widehat X$ lie in $\mathcal D$.

Carry the upper and lower approximants
of $\widehat X$ back to $Q_1^k$, obtaining
$A^+,A^-$ in $\mathcal D$. Each sum
$\sum_i E_{i1} A^\pm$, with the maps acting
diagonally on coordinates, belongs to
$\mathcal D$ and has rank $k r(A^\pm)$ by
directness. The sums bound $X$ from above
and below respectively, since
\[
                X=\bigoplus_i E_{i1}(X\cap Q_1^k)
\]
by the disjoint matrix-unit identities.
This proves \eqref{eq:cutrecoverlarge}.
Apply these two bounds to $Y,Z$ formed as
in arity one, with complements in $W^k$.
In the codimension calculation replace $1$
by $k$. This proves \eqref{eq:cutrecover}
in every arity, including trivially arity
zero.

Writing $\Delta=r(V)-r(U)$, the two arguments of the minimum
are nonnegative and sum to $\Delta$. Thus
$\Delta\le e^{|h|}\Delta/2$. For $|h|<\log 2$ we get $\Delta=0$
and $U=X=V$. Apply this with $\mathcal D=\mathcal P_h(X)$.
\end{proof}

\begin{cor}\label{cor:cutsemigroup}
Suppose $\mathcal D$ as above is stable under
translation by $s$, with $|s|<\log2$. It is
then stable also under translation by $-s$.
If it is stable under translations by a
sequence of nonzero $s_i\to0$, it is stable
under all real translations.
\end{cor}
\begin{proof}
For $X\in\mathcal D$, the samples of $X_{-s}$
at times $js$, $j\ge1$, belong to $\mathcal D$.
Use the theorem with $h=-s$. For the second
assertion the integer multiples of the small
$s_i$ together are dense. Use continuity and
closedness.
\end{proof}

For instance the translates of $X$ on
either half-line, even with an arbitrarily
long initial interval omitted, generate all
its translates. The same holds for equality
of two continuous maps of the generated
family preserving the operations and site
permutations, agreeing on all neutral spaces
and on those translates. Indeed the family
where they agree is closed under generation.
This determines a given orbit. It does not
give generation of one orbit from a different orbit such as
that of the rational theta map.

\section{Finite descent with arbitrary neutral coefficients}
\label{sec:cutdescent}

\sectionopening{In this section, we prove that countably many invariant
subspaces of arity one generate the fixed family $\mathcal F$
(Theorem~\ref{th:cutdescent}). The neutral coefficients in finite
expressions range over an arbitrary family. We treat all such
coefficients at once by the decomposition of Lemma~\ref{lem:cutdespart}.
In \S\ref{sec:cutpack} we combine the generators into a single subspace.}

We retain the hypotheses of Theorem~\ref{th:fieldaction}, including
Hypothesis~\ref{hyp:bitprice} for the realization of the ranked system.

Throughout this section take $\mathcal L$ as
in Theorem~\ref{th:fieldaction} using $B$ and
the countably many separating families in
Theorem~\ref{th:fieldcurve}. At a finite Galois
level $K$ take the subfamily $\mathcal E$ of
finite expressions using only fields contained
in $K$. It includes all neutral spaces and
all site permutations of the indicated
generators. The right $G=G_K$ action on
$\mathcal E$ is faithful by the separating maps of arity one.
Write $A^g$ for
this action, also on maps by taking their
graphs. This is well defined since a graph
is characterized by the first projection
being onto and the intersection with its
kernel being zero. The action preserves the
graphs of sums and compositions by the
description with coordinate conditions and
projections. We use these operations only
on maps with graphs in $\mathcal E$, including
all neutral maps.

\begin{lem}\label{lem:cutdescommute}
If a specified endomorphism $a$ of $W$
has graph supported off $X\subseteq W^k$,
then $a$ acts diagonally into $X$.
Consequently specified endomorphisms with
disjoint graph supports commute.
\end{lem}
\begin{proof}
Write $\Gamma_a$ for the graph of $a$. Its product with $X$ in
\eqref{eq:condrank} consists of pairs $(x,a^{\oplus k}x)$ with
$x,a^{\oplus k}x\in X$. The product has rank $r(\Gamma_a)r(X)=r(X)$.
Projection to the first component is injective and hence has image
$X$. Applying this to $X=\Gamma_b$ gives
$(ax,abx)\in\Gamma_b$, so $ab=ba$.
\end{proof}

\subsection{A decomposition permuted regularly}\label{sec:r23_regular}
\sectionopening{In this subsection, we construct the decomposition of Lemma~\ref{lem:cutdespart} by first finding a positive-rank space whose translates are in direct sum. Neutral isomorphisms then give a decomposition of all of $W$.}

\begin{lem}\label{lem:cutdespart}
There is a direct sum decomposition
\[
              W=\bigoplus_{g\in G}P_g,\qquad
              P_g\in\mathcal E,\quad P_g^h=P_{gh}.
\]
\end{lem}
\begin{proof}
Write $d=|G|$. The claim is immediate if
$d=1$. For each $h\ne1$ choose $X_h$ of
arity one in $\mathcal E$ with $X_h^h\ne X_h$.
Move the supports to disjoint sets, including
all translates on each support by commutation
of the actions. The excess
$\operatorname{exc}(X_h,X_h^h)$ is strictly
positive since $r(X_h^h)=r(X_h)$ and $X_h^h\ne X_h$. Hence for
$Y=\bigcap_{h\ne1}X_h$ we have
\[
   \operatorname{exc}\left(Y,\sum_{h\ne1}Y^h\right)
         \ge\prod_{h\ne1}\operatorname{exc}(X_h,X_h^h)>0
\]
by $Y^h\subseteq X_h^h$ and
Lemma~\ref{lem:trtensor}. Put $J=Y\cap\sum_{h\ne1}Y^h$ and
choose a neutral complement $C_0$ to $J$ by Theorem~\ref{th:polcommon}.
Since $J\subseteq Y$, modularity gives
\[
     Y=J\oplus Z,\qquad Z=Y\cap C_0,\qquad
     r(Z)=\operatorname{exc}\left(Y,\sum_{h\ne1}Y^h\right)>0 .
\]
In particular $Z\cap\sum_{h\ne1}Z^h=0$. Acting by $g$ shows that
$Z^g$ meets the sum of all the other translates in zero, proving
directness.

Choose an integer $m$ with $md\,r(Z)\ge1$.
Intersect $Z$ with a neutral subspace of rank
$1/(md\,r(Z))$ on a fresh site as in
\S\ref{sec:neutralcomplement}. Keep the
notation $Z$ for this subspace, now of
rank $1/(md)$. Its translates are still
in direct sum. Their sum $E$ is invariant
and has rank $1/m$. Choose a neutral
complement $C$ to $E$, and a neutral
complement $Q$ to $C$. The projection onto
$Q$ along $C$ is neutral and identifies
$E$ with $Q$. Thus $Q$ is a direct sum
of the images of $Z^g$, permuted by right
multiplication as claimed.

Finally decompose $W$ into $m$ neutral
summands of rank $1/m$ by the matrix units
of \S\ref{sec:prodslopes}. Transport the
decomposition of $Q$ to each of these by
neutral isomorphisms from
Corollary~\ref{cor:poliso}, and sum the
parts with the same index $g$. All steps were
finite operations with neutral coefficients
on finite expressions in $\mathcal E$.
\end{proof}

We may move this whole decomposition off
any countable set of sites by a single
site permutation. For such a decomposition
write $p_g$ for the projection onto $P_g$
along the others. Its graph is in $\mathcal E$,
since the map is defined by the two
conditions $y\in P_g$ and $x-y\in\sum_{a\ne g}P_a$.
We have $p_g^h=p_{gh}$.

\subsection{Invariant operations on a disjoint support}\label{sec:r23_descent}
\sectionopening{In this subsection, we use the projections onto the summands of Lemma~\ref{lem:cutdespart} to form invariant expressions. The construction respects the finite operations and yields Theorem~\ref{th:cutdescent}.}

For $X\subseteq W^k$ in $\mathcal E$ supported
off the decomposition put
\[
             D_P(X)=\bigoplus_{g\in G}(X^g\cap P_g^k).
\]
This is invariant. Each $X^g$ is supported on
the same set as $X$, so each $p_a$ preserves
it by Lemma~\ref{lem:cutdescommute}. Thus
$X^g\cap P_a^k=p_a X^g$ and
$X^g=\bigoplus_a(X^g\cap P_a^k)$. In particular
\[
             D_P(X)=X\qquad\text{if $X$ is invariant}.
\]
This applies to every neutral coefficient
supported off the decomposition.

On the subfamily supported on a fixed
disjoint set, $D_P$ preserves products,
intersections, sums, and scalar matrix
images and inverse images. Indeed in the
decomposition $W^k=\bigoplus_g P_g^k$
products and intersections of split spaces
are taken componentwise, as are sums.
For a scalar matrix $T:W^k\to W^l$ let $T_g$ be its restriction
$P_g^k\to P_g^l$. For every split space $\bigoplus_g H_g$ in
the source and $\bigoplus_g J_g$ in the target,
\[
 T\Big(\bigoplus_g H_g\Big)=\bigoplus_g T_g H_g,\qquad
 T^{-1}\Big(\bigoplus_g J_g\Big)=\bigoplus_g T_g^{-1}J_g .
\]
Apply these identities on the $g$-th summand after acting by $g$,
which preserves the operations. This gives the assertion also for
images and inverse images.

\begin{thm}\label{th:cutdescent}
There is a sequence $(U_i)_{i\ge1}$ of invariant
finite expressions of arity one, with $U_1=B(0)$,
such that
\[
                   \mathcal F=\langle U_i:i\ge1\rangle .
\]
In particular no time translates are needed
as additional generators on the right.
\end{thm}
\begin{proof}
Use the increasing finite Galois levels
of \S\ref{sec:fieldcurve}. At each level fix
one decomposition from Lemma~\ref{lem:cutdespart},
on a countable support disjoint from a
common support of the initial maps $B,A$
at that level. Indeed take the union of supports for rational
times and all Galois components. Every permutation fixing this union
pointwise fixes the remaining values by continuity. Include $B(0)$
first, followed by the $D_P(X)$ for all levels and all initial
values $X$ at rational times in every component. This gives a
countable sequence in $\mathcal F$. Since $D_P$ is continuous
in rank distance, the closed family generated by this sequence
contains the corresponding $D_P(X)$ at every real time.

Take an invariant finite expression at
one such level. By moving permutation
operators down through all the operations,
write it using neutral spaces and individual
permuted initial values. Take a countable
support $T$ including supports of all
these neutral spaces and the transported
supports of the initial values. Move the
chosen decomposition by a site permutation
$\sigma$ off $T$. With $P'=\sigma P$, each
$D_{P'}(\tau X)$ needed for a permuted
initial value is a site permutation of
$D_P(X)$. Indeed a single permutation
can agree with $\sigma$ on the support of
$P$ and with $\tau$ on the original support
of $X$, since the two supports and the two
images are respectively disjoint, and all
are countable. Use commutation with $G$.

Apply $D_{P'}$ throughout the expression.
It fixes all the neutral coefficients and
the invariant expression itself. Thus that expression belongs to the
closed family generated by the $U_i$. Every element of $\mathcal F$
is approximable by such invariant expressions
by Proposition~\ref{prop:fieldinv}. This
proves generation in all arities.
\end{proof}

The whole finite level can also be recovered
explicitly from the invariants and one
decomposition. Take
$P$ off the support of the given $X\in\mathcal E$,
using a permutation if necessary. Then
\[
       X=\bigoplus_{g\in G}
              \big(P_g^k\cap D_P(X^{g^{-1}})\big),
\]
since the $g$ component on the right is
$P_g^k\cap X$. This uses only invariant
spaces and the given decomposition with
site permutations. Taking rank closure
recovers the closed family at that level.

\section{A linear bound in the depth of reduction}
\label{sec:cutlinear}

\sectionopening{In this section, we prove a linear dependence on depth
in Proposition~\ref{prop:fieldpowers}. Lemma~\ref{lem:cutlinker}
estimates a projection at a smaller depth. Subtraction in
Proposition~\ref{prop:cutlin} and summation in Theorem~\ref{th:cutlin}
cancel the main contribution from the additional section conditions.
Corollary~\ref{cor:cutlin} gives the bound for the generators of
Theorem~\ref{th:cutdescent}.}

Use the notation and the $K$ normalization
of \S\ref{sec:cartier}. Thus
$0$ is an unmarked point and $R=|T|$.
Fix $v\mid p$, $F$ as in \eqref{eq:carfrob},
$l\ge1$, $q=p^l$ and $T'=F^l T$.
All assertions are outside the fixed finite
exclusions for the marked sets. Write
$\rho_\delta$ for reduction at
$\delta\Delta_{K,v}$ with $\delta>0$
and use $r_\delta$ for its rank.
Set $s_m=s_m^{T'}$, keeping superscript $T$
on the source counts.

\subsection{A kernel estimate at smaller depth}\label{sec:r23_kernel}
\sectionopening{In this subsection, we estimate the rank of the kernel of the projection to the first $j$ blocks (Lemma~\ref{lem:cutlinker}). We use this estimate in Proposition~\ref{prop:cutlin} without increasing the graph height bound.}

Take $m,k,j,D$ positive integers with $j<D$,
$M=q(m+k)$, and use the extracted space
\[
              \mathcal L=(C_r)_{0\le r<q}\mathcal S^T_{qD}(M).
\]
Let $\pi$ project onto the first $j$ of the $D$ blocks and let
$\pi^q$ act by $\pi$ on each of the $q$ components. The argument
of Proposition~\ref{prop:fieldpowers} applies
to every choice of the section parameters
here. In particular Lemma~\ref{lem:carreduced}
holds with $q,T'$ in place of $p,FT$, and
the same condition $\delta\le k\log q_v$.
The relevant graph height bound concerns
the $D$-block target alone and uses the
same $C_T$ for every $q$.

\begin{lem}\label{lem:cutlinker}
For $1\le k'\le k$, $0<\delta'\le\delta$
and $\delta'\le k'\log q_v$,
\begin{equation}\label{eq:cutlinker}
       \frac1q r_\delta(\pi^q\rho_\delta\mathcal L)
      \ge \frac{s_M^T(qD)}q-s_{m+k}(D-j)-k'R
                                      -\frac{C_T D^2}{\delta'} .
\end{equation}
\end{lem}
\begin{proof}
By Proposition~\ref{prop:divdepth} the rank
on the left before division by $q$ is at
least the same image rank at $\delta'$,
since these ranks are normalized lengths
of the projection. No map between the two
reduced spaces is needed.

At $\delta'$ use Lemma~\ref{lem:carreduced}
with $m'=m+k-k'$ and $k'$ in place of $k$. Indeed
$q(m'+k')=M$, so the source is unchanged.
Write $S'$ for the resulting space. We have
$\rho_{\delta'}\mathcal L\subseteq(S')^q$.
We claim
\[
        r_{\delta'}(S'\cap\ker\pi)
                  \le s_{m'}(D-j)+ C_T D^2/\delta'.
\]
In the proof of the lemma intersect the jet
graph with the neutral constraint
\[
        (\ker\pi)\times\prod_{c\in T'}(M'_c)^{m'} .
\]
Since the constraint is neutral its reduction
is the same product formed with the reduced
marks, with the first $j$ blocks zero in the domain. Projection
to the domain is injective on the reduced graph. It identifies
the intersection of the two reductions with $S'\cap\ker\pi$.

Before reduction the same projection identifies the intersection
with a copy of $\mathcal S^{T'}_{D-j}(m')$
by multiplication by $z^{jN}$, as in
\eqref{eq:marksum}, since $0$ is unmarked.
The claim follows by \eqref{eq:reddefsum}
and \eqref{eq:cargraph}. Use it on each
of the $q$ components to bound the kernel
rank on $\rho_{\delta'}\mathcal L$, and
subtract from $s_M^T(qD)$. Finally apply
\eqref{eq:carthick} to get
$s_{m'}(D-j)\le s_{m+k}(D-j)+k'R$.
\end{proof}

For $D=i+jR+1$, $i\ge0$, put
\[
             X_i=E_m^{T'}(i),\qquad
             Z_i=E_M^T(q(D+jR)),\qquad
             u(D)=s_m(D)-s_{m+k}(D).
\]

\begin{prop}\label{prop:cutlin}
Under the hypotheses of Lemma~\ref{lem:cutlinker}
with $\delta\le k\log q_v$ we have
\begin{align}
    j\operatorname{exc}(\rho_\delta X_i,\rho_\delta Z_i)
       &\le u(D)-u(D-j)+s_{m+k}(D)-s_M^T(qD)/q\notag\\
       &\quad+k'R+C_TD^2(1/\delta+1/\delta').
                                      \label{eq:cutlin}
\end{align}
\end{prop}
\begin{proof}
At depth $\delta$ take $P=\mathcal S^{T'}_D(m)$
and $S$ from Lemma~\ref{lem:carreduced}.
Since $S$ contains $\rho_\delta P$, the kernel
of $\pi$ in $S$ has rank at least $s_m(D-j)$.
Indeed reduce the sections with the first
$j$ blocks zero and use multiplication by
$z^{jN}$ as above.

Consequently
\[
       r_\delta(\pi S)\le s_m(D)-s_m(D-j)+
                    \frac{C_T D^2-H_K(P)}{\delta}.
\]
Both inclusions \eqref{eq:carjets} apply with
$q$ components since $i+jR<D$. Thus just
as in Proposition~\ref{prop:carfrobenius},
\[
        \operatorname{exc}\big((\rho_\delta X_i)^j,\pi S\big)
                                     \le H_K(P)/\delta .
\]
On the other hand
\[
      \pi^q\rho_\delta\mathcal L
          \subseteq (\pi S)^q\cap((\rho_\delta Z_i)^j)^q .
\]
The excess of $\pi S$ over $(\rho_\delta Z_i)^j$
is therefore at most
$r_\delta(\pi S)-r_\delta(\pi^q\rho_\delta\mathcal L)/q$.
By the triangle inequality the height terms
cancel. Use \eqref{eq:cutlinker} and group
the two differences of counts to get
\eqref{eq:cutlin}.
\end{proof}

\subsection{Cancellation in the mean}\label{sec:r23_mean}
\sectionopening{In this subsection, we sum \eqref{eq:cutlin} over the block index. The differences involving $u$ cancel except at the endpoints, giving Theorem~\ref{th:cutlin} uniformly in the positive power $l$.}

\begin{thm}\label{th:cutlin}
For each $h>0$ and all sufficiently large
$m,p$, uniformly in $v,F,l$ as above, we have
\begin{equation}\label{eq:cutlinmean}
      \frac1R\int_0^R
        d_{h m\log p\,\Delta_{K,v}}\big(B_m^{F^lT}(a),
                                 B_{qm}^T(a)\big)\,da\le9h .
\end{equation}
The thresholds can be taken the same for
every conjugate of $T$.
\end{thm}
\begin{proof}
It suffices to take $0<h\le1$, since distances
are at most two. Put
\[
  j=k=\lceil hm\rceil,\quad k'=\lceil h^2m/R\rceil,
       \quad \delta=hm\log p,\quad \delta'=h^2m\log p/R .
\]
These satisfy the preceding conditions by
$q_v\ge p$. For $0\le i<mR$ we have
$D=i+jR+1\le2mR$, since $j\le m$.
Uniformly for these $D$ and all $q$,
\[
                 s_{m+k}(D)-s_M^T(qD)/q=o(m)
\]
as $m\to\infty$. Indeed divide by $m+k$
and compare the two normalized counts of
Theorem~\ref{th:carcount} at $D/(m+k)$
on $[0,2R]$, using $M=q(m+k)$ and the
common limit for the conjugates.
Moreover
\[
    0\le u(D)\le kR,\qquad
        \sum_{i=0}^{mR-1}\big(u(i+jR+1)-u(i+jR+1-j)\big)
                                      \le jkR
\]
by \eqref{eq:carthick}. Indeed the shifted sums have length $mR$,
and $j\le mR$. After cancellation only the last $j$ terms occur
with positive sign, each bounded by $kR$.

Sum \eqref{eq:cutlin} and divide by $jmR$.
The resulting mean excess is bounded above by
\[
       \frac{k}{m}+\frac{k'R}{j}
                 +\frac{8 C_T R^3}{h^3\log p}+o_h(1) ,
\]
where $o_h(1)\to0$ with $m\to\infty$ at
fixed $h$, uniformly in $p,l$.
Indeed $1/\delta+1/\delta'\le 2R/(h^2m\log p)$
and $j\ge hm$.

For $a$ with $\lfloor am\rfloor=i$ the first argument of the
excess is the reduction of $B_m^{T'}(a)$ and
\[
       Z_i\subseteq E_{qm}^T(q(D+jR))
          \subseteq B_{qm}^T(a+(2jR+1)/m)
\]
by \eqref{eq:carthick} and the definition
of $D$. Enlarging the second argument decreases the excess.
Write $\alpha=(2jR+1)/m$. Removing the shift increases the
normalized integral by at most $\alpha/R$, since
\[
 \int_0^R \big(r(B_{qm}^T(a+\alpha))-r(B_{qm}^T(a))\big)\,da
 \le\alpha .
\]
The two unshifted maps have the same mean rank by \eqref{eq:carmean}.
Their mean distance is twice the mean directed excess, hence at most
\[
               8h+\frac{16 C_T R^3}{h^3\log p}+o_h(1),
\]
using $j/m\to h$ and $k'R/j\to h$.
Choose the two thresholds to absorb the last
two terms into $h$.
\end{proof}

\subsection{The invariant generators}\label{sec:r23_invariants}
\sectionopening{In this subsection, we transfer Theorem~\ref{th:cutlin} to the stretched system. Corollary~\ref{cor:cutlin} gives a coefficient independent of $t$ and $l$ for each invariant finite expression, as required in Theorem~\ref{th:cutpack}.}

\begin{cor}\label{cor:cutlin}
For each $A$ constructed in the proof
of Theorem~\ref{th:fieldcurve} the estimate
\[
    d_{h e^t\log p\,E_{K,v}}
               (A(t+l\log p,\sigma F^l),A(t,\sigma))
                                      \le9d_K h
\]
holds for every $h>0$, all sufficiently
large $p$ depending on $h$ and the map,
and all $v\mid p$, $F,t,\sigma$ and integers $l\ge1$ with
the conventions of Proposition~\ref{prop:fieldpowers}.
For every invariant finite expression $U$
in the family of \S\ref{sec:cutdescent}
there are constants $C_U,L_U$ with
\begin{align}
       H(U_t)&\le C_U e^t,\notag\\
       d_{h e^t\log p\,P_{\Q,p}}(U_t,U_{t+l\log p})
                          &\le L_U h \qquad(t\in\R,\ l\ge1)
                                       \label{eq:cutlinexpr}
\end{align}
for every $h>0$ and all sufficiently large
$p$ depending on $h,U$.
\end{cor}

\begin{proof}
Take $d_K h$ as the depth parameter in
\eqref{eq:cutlinmean}. The comparison
\eqref{eq:fieldmetric} works exactly as
in Proposition~\ref{prop:fieldpowers}, since
$l_{K,v}\le d_K$ and
$m_j(t+l\log p)/(q m_j(t))\to1$ as $j\to\infty$
for each fixed $p,l,t$. The bound and the prime threshold were
chosen before taking this limit. This proves the first assertion.

Use a common degree-$d$ level for the
finite expression. By \eqref{eq:fieldsplit}, passage from a
subfield to this level multiplies the distance bound by at most $d$.
For $B$ use \eqref{eq:trdescend}. Products add the bounds, and
a shift by $b$ in length replaces $h$ by $he^{-b}$ since
$h e^t=(he^{-b})e^{t+b}$. Thus the product in \eqref{eq:trnormal}
has a bound $Lh$ with $L$ independent of $h$.
If its height bound is $C e^t$, take the
prime threshold so large that
$dC/(h\log p)\le h$. At each of the two
steps, intersection with a neutral space
and scalar image, the argument of
Theorem~\ref{th:fieldaction} bounds the
new distance by twice the old one plus
$2h$. Thus $4L+6$ suffices at all $E_{K,v}$.
For an invariant expression the endpoints
are independent of $v$ and we sum by
\eqref{eq:fieldsplit}. The height estimate
was already obtained in that theorem.
\end{proof}

\section{A rational length map generating the fixed family}
\label{sec:cutpack}

\sectionopening{In this section, we combine the generators of
Theorem~\ref{th:cutdescent} into one map $\Theta$ on the rational
length line (Theorem~\ref{th:cutpack}). Corollary~\ref{cor:cutpack}
describes the families at each finite Galois level. The original
map $B$ is the first component of $\Theta$ and ensures injectivity.}

\begin{thm}\label{th:cutpack}
For the choice of $\mathcal L$ in
\S\ref{sec:cutdescent}, there is a uniformly
continuous injection
\[
               \Theta:\R\longrightarrow\mathcal F
                    \qquad\text{of arity one}
\]
with $\Theta(t)=\Theta(0)\cdot(t,1)$,
constants $C,L>0$, and the following
properties.
\begin{align}
       H(\Theta(t))&\le C e^t,
                                         \label{eq:cutpackht}\\
       d_{h e^t\log p\,P_{\Q,p}}
           (\Theta(t+l\log p),\Theta(t))&\le L h ,
                                         \label{eq:cutpacklin}\\
       \langle\Theta(t):t\in\R\rangle
                   &=\mathcal L^{G_\Q}. \label{eq:cutpackfixed}
\end{align}
In \eqref{eq:cutpacklin}, for each $h>0$,
the estimate holds for all sufficiently
large $p$, all $t\in\R$ and all positive
integers $l$. In fact $\Theta(0)$ alone
generates the right side of \eqref{eq:cutpackfixed}.
\end{thm}

\begin{proof}
Use the sequence $U_i$ of
Theorem~\ref{th:cutdescent} with constants
$C_i,L_i$ in Corollary~\ref{cor:cutlin}.
Take strictly increasing positive integers
$b_i$ such that for $w_i=2^{-b_i}$,
\[
                    w_i(1+C_i+L_i)\le2^{-i}.
\]

Choose a site outside a common countable support of all $U_i$
and their translates. As before, it suffices to take supports at
rational times. There let $Q_i$ be the neutral coordinate space
for the interval $[w_i,2w_i)$, in
the convention of the projections of
\S\ref{sec:neutralcomplement}. Thus in the
factorial coordinate take the corresponding
interval of indices in the partition into
$2^{b_i}$ equal consecutive blocks. The
projections are pairwise orthogonal
idempotents of ranks $w_i$. These are fixed
matrices with weak bound zero on the
stretched scale. Put
\[
       \Theta_m(t)=\sum_{i=1}^m\big((U_i)_t\cap Q_i\big).
\]
Each sum is direct.

For the finite sums we have
\begin{align*}
        H(\Theta_m(t))&=\sum_{i\le m}w_i H((U_i)_t),\\
        d_D(\Theta_m(t),\Theta_m(s))
                         &=\sum_{i\le m}w_i d_D((U_i)_t,(U_i)_s)
\end{align*}
for $D=0$ or any effective divisor of positive
degree. To see this, use the averaging proof
of Lemma~\ref{lem:thetaavg} with $2^{b_m}$ equal blocks at
the chosen site. The interval $[w_i,2w_i)$ consists of
$2^{b_m-b_i}$ blocks for $i\le m$. Assign $(U_i)_t$ to each of
these blocks and zero to the remaining blocks. No change of
supports is needed. The matrix units preserve $(U_i)_t$ by
Lemma~\ref{lem:cutdescommute} and identify its intersections with
the respective coordinate blocks. Thus the averaging construction
gives exactly $\Theta_m(t)$, with weight
$2^{b_m-b_i}/2^{b_m}=w_i$ in both identities.

For $n>m$, directness gives
\[
 \operatorname{dist}(\Theta_n(t),\Theta_m(t))
   =\sum_{m<i\le n} w_i r((U_i)_t)\le\sum_{i>m}2^{-i}=2^{-m}.
\]
The limit $\Theta(t)$ lies in $\mathcal F$ and satisfies the stated translation
law. Uniform continuity follows either by
uniform convergence or by the isometric
translation law. Lower semicontinuity of
height gives \eqref{eq:cutpackht} with
$C=1$. The distance identity passes to
the infinite sum by continuity. Its first
term at $D=0$ is
$w_1\operatorname{dist}(B(t),B(s))$, proving
injectivity. For \eqref{eq:cutpacklin}, fix
$h>0$ and choose $m$ with $\sum_{i>m}2w_i\le h$.
Take the prime above the finitely many
thresholds for $U_1,\ldots,U_m$ at
this $h$. Their contribution is at most
$h\sum_{i\le m} w_i L_i\le h$, the remainder
at most $h$ by the rank bound. Thus $L=2$
works.

Finally $\Theta(0)\cap Q_i=U_i\cap Q_i$
by directness for each finite sum with
$m\ge i$ and then continuity. At denominator $2^{b_i}$ write
$Q_i=E_{aa}W$ with $a$ the corresponding block index. Since
the matrix units preserve $U_i$,
\[
        U_i=\bigoplus_{j=1}^{2^{b_i}} E_{ja}(U_i\cap Q_i).
\]
Indeed $E_{ja}E_{aj}=E_{jj}$ and $\sum_j E_{jj}=1$. The graphs
of the matrix units are neutral. Thus the closed family
generated by $\Theta(0)$ contains every
$U_i$. Theorem~\ref{th:cutdescent} gives
\eqref{eq:cutpackfixed} and its strengthening.
\end{proof}

The hypotheses on $B$ in the translated
height argument of \S\ref{sec:adtranslation}
hold for $\Theta$ on the length line with
the rational primes and divisors. Indeed
substitute $t-\log p$ for $t$ and $l=1$
in \eqref{eq:cutpacklin}. Hence
$H(\Theta(t))\ge c e^t$ for some $c>0$
by Theorem~\ref{th:trheight}.

\begin{cor}\label{cor:cutpack}
Write $G_\Q=\operatorname{Gal}(\overline{\Q}/\Q)$.
The right $\R\times G_\Q$ action on
$\mathcal L$ has the following properties
over the family generated by $\Theta$.
\begin{enumerate}
\item It is continuous, preserves ranks, the
finite operations and site permutations,
and fixes each neutral space.
\item The action on $\Theta$ is given by
$\Theta(t)\cdot(s,g)=\Theta(t+s)$. The
subgroup at length zero acts faithfully and
its fixed family is precisely the closed
family generated by $\Theta$.
\item The same assertions hold with any
finite Galois $K/\Q$, the group $G_K$ and
\[
        \mathcal L_K=
       \mathcal L^{\operatorname{Gal}(\overline{\Q}/K)}
\]
in place of $G_\Q,\mathcal L$.
The finite-level families increase under
field inclusion and their union is dense.
With the decomposition of
Lemma~\ref{lem:cutdespart} at $K$,
\[
            \mathcal L_K=\langle\Theta(0),P_g:g\in G_K\rangle.
\]
\end{enumerate}
\end{cor}
\begin{proof}
The first two assertions follow from
Theorems~\ref{th:fieldaction} and~\ref{th:cutpack}.
The restricted action in the third assertion
factors by the indicated normal subgroup.
It is faithful at length zero by the
separating maps for $K$. Its fixed family
is the same, since being fixed by both
the kernel and the quotient action is
equivalent to being fixed by the entire
group. Every finite expression is in
$\mathcal L_K$ for a sufficiently large
finite level $K$, proving density.
For the generator assertion apply the
last formula of \S\ref{sec:cutdescent}
directly to $X\in\mathcal L_K$, moving
the decomposition off its support. Each
$D_P(X^{g^{-1}})$ is fixed by $G_K$ and
belongs to $\mathcal F$, hence is generated
by $\Theta(0)$. The reverse inclusion follows
from membership of the generators.
\end{proof}

The choice of $\Theta$ depends on the arithmetic families
used to define $\mathcal L$. Theorem~\ref{th:cutpack} proves
generation by $\Theta(0)$, leaving open whether $B$ alone
generates the fixed family as asked in \eqref{eq:fieldinv}.
The action is defined on the families of Corollary~\ref{cor:cutpack}.
Extension to the full ambient system and existence of exact periods
after reduction are separate questions.

\section{Lifting agreement from the invariant family}
\label{sec:cutconj}

\sectionopening{In this section, we prove a finite-level form of
the conjugacy argument of \emph{constantterm}. Lemma~\ref{lem:cutconjarr}
allows comparison maps which need not preserve arbitrary intersections.
Theorem~\ref{th:cutconj} then lifts agreement on $\mathcal F$
to agreement up to a single Galois element on $\mathcal L$.
We apply this to periods in Lemma~\ref{lem:r23_lift}.}

In this section a target consists of specified
subspaces in all finite arities with the rank
laws, site permutations, countable supports
and the disjoint product rank of
\eqref{eq:condrank}. In particular a repeated
condition on one array index is formed by
direct products and coordinate permutations.
A comparison map to such a target is assumed
to preserve order, ranks, products, coordinate
permutations and site permutations. It preserves
supports and contracts distance. Indeed the
image of an intersection lies in the intersection
of the images with rank unchanged. The same
reason gives contraction for directed excess.

\begin{lem}\label{lem:cutconjarr}
Take $X_i,Y_i$ of arity $k_i$ in the source
or in the target, each pair supported off
the other pairs. In the array with indices
of sizes $k_i$, write $[i]$ for repetition
of a condition in direction $i$. Then
\begin{equation}\label{eq:cutconjarr}
        \operatorname{exc}\left(\bigcap_i X_i^{[i]},
                                     \sum_i Y_i^{[i]}\right)
                =\prod_i\operatorname{exc}(X_i,Y_i).
\end{equation}
For any comparison map both the intersection
and the sum displayed on the left commute
with the map.
\end{lem}
\begin{proof}
The rank of the intersection is the product
of the ranks and the codimension of the sum
is the product of the codimensions. For the
latter use the same argument as for
$\boxtimes^\circ$ in \S\ref{sec:cutdual}.
Thus the assertions on comparison maps follow
from inclusion by order and equality of ranks.

For the identity it suffices by induction
to treat two pairs. Write them $(X,Y)$
and $(V,U)$ and suppress the repetition
superscripts. Across disjoint supports
intersection with $V$ distributes over sums
in the first direction, by the rank argument
in Lemma~\ref{lem:cutlow}, and likewise
with the directions exchanged. Addition of
$U$ distributes over intersections in the
first direction by the same calculation
with codimensions. Thus
\begin{align*}
 X\cap V\cap(Y+U)
   &=X\cap V\cap((X\cap Y)+U)\\
   &=(X\cap V\cap Y)+(X\cap V\cap U).
\end{align*}
For the first equality intersect $Y+U$ also
with $X+U$. For the second, intersect also with
$(X\cap Y)+V$, distribute addition of
$X\cap Y$ over $U\cap V$, then use modularity
inside $V$ and inside $X$. Put $x=r(X)$, $v=r(V)$,
$y=r(X\cap Y)$ and $u=r(V\cap U)$, using the original arities.
The two summands have ranks $yv,xu$ and their intersection has
rank $yu$ by multiplicativity. Subtracting from $xv$ gives
$(x-y)(v-u)$ as in \eqref{eq:cutconjarr}.
\end{proof}

\begin{thm}\label{th:cutconj}
Let $\phi,\psi$ be comparison maps from
$\mathcal L_K$ to a common target at a
finite Galois level $K$. For any family
$(X_g)_{g\in G_K}$ in this family there
is $C\in\mathcal F$, independent of the maps,
with
\begin{equation}\label{eq:cutconj}
         \prod_{g\in G_K}
            \operatorname{exc}\big(\phi(X_g),\psi(X_g^g)\big)
                        \le\operatorname{exc}(\phi(C),\psi(C)).
\end{equation}
If the maps agree on $\mathcal F$, there
is a single $g\in G_K$ such that
$\phi(X)=\psi(X^g)$ for all $X\in\mathcal L_K$.
For maps on $\mathcal L$ agreeing on
$\mathcal F$, there is a single $g\in G_\Q$
with the corresponding property on all of
$\mathcal L$.
\end{thm}
\begin{proof}
Make the $X_g$ disjointly supported by
independent site permutations, which leave
the excesses on the left unchanged. Each
$X_g^g$ is supported on the same set as
$X_g$. Use one array direction per $g$ and put
\[
     A=\bigcap_g X_g^{[g]},\qquad
     C=\sum_h A^h,\qquad B'=\sum_g (X_g^g)^{[g]} .
\]
Then $A\subseteq C\subseteq B'$, since
for each $h$ one has $A^h\subseteq(X_h^h)^{[h]}$.
Moreover $C$ is invariant. Apply
Lemma~\ref{lem:cutconjarr} to bound
$\operatorname{exc}(\phi(A),\psi(B'))$
from above by the right side of
\eqref{eq:cutconj} and identify it with
the left side.

If the maps agree on $\mathcal F$ but
each $g$ fails for some $X_g$, all the
excesses in the product are positive by
equality of ranks. This contradicts
\eqref{eq:cutconj}. For the infinite family
take an increasing sequence of finite Galois
fields exhausting $\overline{\Q}$. At each
level the finite set of possible $g$ is
nonempty and restriction carries it into
the corresponding set at every earlier level.
Choose compatible elements by taking a
subsequence of choices from higher levels
constant on the first level, then on the
second and so on. Their restrictions give
an automorphism of the union, and the
agreement holds on the dense union of the
finite-level families. Pass to rank limits
using contraction.
\end{proof}

In particular the group of comparison
automorphisms of $\mathcal L$ acting
trivially on $\mathcal F$ consists exactly
of the substitutions $X\mapsto X^g$.
Use the identity for $\psi$ and apply
Theorem~\ref{th:fieldaction} for the converse
and faithfulness. The correspondence reverses
composition because of our right action
convention. The analogous assertion holds at
each finite level.

\subsection{An exact lifting criterion}\label{sec:r23_lift}
\sectionopening{In this subsection, we apply Theorem~\ref{th:cutconj} to lift a real period. For the finer specializations, Lemma~\ref{lem:r22_finer} identifies the restriction of every lift to a prescribed finite level outside a small exceptional set.}

For a comparison map $\rho$ on $\mathcal L$
call $(s,g)$ a period when
$\rho(X\cdot(s,g))=\rho(X)$ for every $X$
in the family. These periods form a closed
subgroup by continuity and the action law.
Use the analogous definition for $\mathcal F$
with the real coordinate alone.

\begin{lem}\label{lem:r23_lift}
If $s$ is a period of $\rho$ on $\mathcal F$, there is $g\in G_\Q$
such that $(s,g)$ is a period on $\mathcal L$.
\end{lem}
\begin{proof}
The comparison maps $\phi(X)=\rho(X)$ and $\psi(X)=\rho(X_s)$
agree on $\mathcal F$. Theorem~\ref{th:cutconj} gives one $g$
with $\rho(X)=\rho((X^g)_s)=\rho(X\cdot(s,g))$ for all $X$.
\end{proof}

Consequently if the finer specializations in
\S\ref{sec:fieldspecial} are comparison maps
in the sense of this section, and $\log p$
is a period on $\mathcal F$ outside sets
of probability tending to zero, then outside
sets of probability tending to zero it lifts
to a period on $\mathcal L$ and \emph{all}
lifts agree with arithmetic Frobenius at
any prescribed finite level. Indeed use the
pointwise lifting of Lemma~\ref{lem:r23_lift} and
Lemma~\ref{lem:r22_finer} with $l=1$.
The level is fixed before taking the limit.
Neither measurable choice of a lift nor a
common exceptional set for all levels is
needed.

This isolates two requirements on a reduction
argument. It must give the disjoint product
rank in the targets used to lift periods and
it must prove exact periods on the base.
The mixed rank formula \eqref{eq:redmixed}
alone does not imply the first property,
as the example at the end of
\S\ref{sec:reduct} shows. The bounds
\eqref{eq:fieldperiod} for each fixed space
alone do not imply the second.

\section{A finite bound on the number of possible comparisons}
\label{sec:cutbranch}

\sectionopening{In this section, we bound the number of possible
images of $X$ when comparison maps agree on its translates at
times $-jh$, $j\ge1$. Proposition~\ref{prop:cutbranch} applies to
arbitrary spacing, even when \eqref{eq:cutrecover} does not force
equality of the two approximants. Corollary~\ref{cor:cutbranch}
deduces a constancy assertion on a real interval.}

\begin{prop}\label{prop:cutbranch}
Let $\mathcal D\subseteq\mathcal F$ be as in
Theorem~\ref{th:cutrecover}, and let
$X\in\mathcal F$ have $\mathcal P_h(X)\subseteq
\mathcal D$. Among comparison maps from
$\mathcal F$ to a common target which agree
on $\mathcal D$, there are at most
$\lfloor e^{|h|}\rfloor$ distinct images of $X$.
The same bound holds for the number of distinct
restrictions to the entire family of such $X$.
\end{prop}

\begin{proof}
Take maps $\phi_1,\ldots,\phi_n$ with
$A_i=\phi_i(X)$ pairwise distinct. Put
$r=r(X)$. We may assume $r>0$, and
$r(A_i\cap A_j)=r_{ij}<r$ for $i\ne j$.
Form the array product $Y_m$ of $m$ disjoint
copies of $X$ for $m\ge n$. Its rank is $r^m$
and all its past samples at the indicated
times are members of $\mathcal D$. By
\eqref{eq:cutrecoverlarge} and the arity-one
bound, there is $V\in\mathcal D$ containing
$Y_m$ with $r(V)\le e^{|h|}r^m$. The common
image of $V$ therefore contains
$\sum_i\phi_i(Y_m)$, with each summand the
product of the corresponding copies of
$A_i$ by Lemma~\ref{lem:cutconjarr}.

For $i>1$ partition the $m$ factors into
$i-1$ blocks of sizes $b_j\ge\lfloor m/(i-1)\rfloor$
indexed by $j<i$. Enlarge the $j$-th
earlier summand to the subspace imposing
its product condition only on block $j$.
The excess of $\phi_i(Y_m)$ over the sum
of these enlargements equals
\[
      \prod_{j<i}(r^{b_j}-r_{ij}^{b_j})
             =r^m\prod_{j<i}\big(1-(r_{ij}/r)^{b_j}\big).
\]
Indeed use \eqref{eq:cutconjarr} on the blocks.
Within a block the intersection of the two
product conditions is the product of the
corresponding intersections, giving rank
$r_{ij}^{b_j}$. This excess is a lower bound
on the rank added by the $i$-th term, and
the first term has rank $r^m$. Sum the
bounds, divide by $r^m$, and let $m\to\infty$.
The result is $n\le e^{|h|}$.

For any finite collection of maps with pairwise distinct
restrictions, choose one subspace for each pair on which the maps
differ. The direct product of the chosen subspaces has the required
past samples, since $\mathcal D$ is closed under products. Its images
are distinct, since comparison maps preserve products and each factor
can be recovered by coordinate projection. The same bound therefore
holds for the number of distinct restrictions.
\end{proof}

\begin{cor}\label{cor:cutbranch}
Let $\sigma$ be an automorphism of
$\mathcal F$ preserving all the operations,
rank and site permutations, and fixing
the neutral spaces pointwise. Suppose that
for a real interval $I$ and some $h\in\R$,
\[
                 \sigma(X_{s-jh})=X_{s-jh}
                      \qquad(s\in I,\ j\ge1).
\]
Then $(\sigma(X_s))_{-s}$ is independent
of $s$ on $I$. In particular if $\sigma$
fixes $X_s$ at one $s\in I$, it does so
on all of $I$.
\end{cor}
\begin{proof}
The conjugate maps $Y\mapsto(\sigma(Y_s))_{-s}$
fix $\mathcal P_h(X)$ since they fix its
generators. The image of $X$ as $s$ varies
is finite by Proposition~\ref{prop:cutbranch}
and is continuous in $s$ by the isometries
and continuity of the action. The interval
is connected.
\end{proof}

\section{Products in the limit of infinitesimal reduction}
\label{sec:cutfiber}

\sectionopening{In this section, we show that array products on
disjoint supports commute with scalar images in the limit of small
depths (Proposition~\ref{prop:cutfiber}). Lemma~\ref{lem:cutdefects}
bounds two rank differences by increments of normalized lengths.
In \S\ref{sec:cutstates} we use this exactness to obtain
multiplicative ranks.}

We retain the hypotheses of Theorem~\ref{th:redtwist}, including
Hypothesis~\ref{hyp:bitprice} in the construction of the system.
The mixed formula \eqref{eq:redmixed} requires a direct image in
one factor. We use the product and corner degree identities of
Theorem~\ref{th:sloproduct} to treat scalar images in both factors.

Fix an effective divisor $D$ of positive degree.
Write $A=hD$, $a=\partial A$, with $h>0$,
and $\rho=\rho_h$ for the reduction of
Theorem~\ref{th:redtwist}. Use $r_h$ for
its rank. Directions on arrays will be
understood in compositions of scalar maps
in different directions. Take
\[
       X\subseteq W^k,\qquad Y\subseteq W^l,
        \qquad x=r(X),\qquad y=r(Y)
\]
with disjoint supports. Let $f,g$ be scalar
matrices from $k,l$ coordinates to $m,n$
coordinates respectively, and put
\[
   F=f\rho X,\qquad G=g\rho Y,\qquad
   K_f=\rho X\cap\ker f,\qquad K_g=\rho Y\cap\ker g .
\]
Use $\boxtimes$ for the array product also
in the reduced system. Put
\begin{align*}
       P_h &= r_h(fg\,\rho(X\boxtimes Y)),\\
       B_h &= n r_h(F)+m r_h(G)-r_h(F\boxtimes G).
\end{align*}
Both quantities are normalized lengths of
scalar images of direct reductions. Indeed
$B_h$ is the rank of $F^{[1]}+G^{[2]}$,
the image under addition after applying
$f,g$ to the two repeated factors on a
direct product. Thus both are nondecreasing
in $h$ and have finite limits at zero by
Proposition~\ref{prop:divdepth}.

\subsection{Two changes in the last coordinate}\label{sec:r23_increments}
\sectionopening{In this subsection, we compare the graph product with the sum of two larger products. The same inequality \eqref{eq:cutdepthinc} applied to each gives the two estimates in Lemma~\ref{lem:cutdefects}.}

For a subspace $S$ on coordinates $(z,u,v,w)$, each of which
may be an array, put $L(E)=-V_E(S)/a$. Consider the twists
\begin{align*}
 E_1=(0,-A,-A,-A),\qquad & E_2=(0,-A,-A,-2A),\\
 J_1=(0,0,0,-A),\qquad & J_2=(0,0,0,-2A).
\end{align*}
Then
\begin{equation}\label{eq:cutdepthinc}
           L(E_2)-L(E_1)\le L(J_2)-L(J_1)
\end{equation}
since the meet and join of $E_1,J_2$ are
$E_2,J_1$, respectively, in \eqref{eq:divmeet}.
All four terms have the same denominator $a$, including the
term with twist $-2A$ in the last coordinate. Denote the
nonnegative difference of the two sides, right minus left, by
\[
 R_h(S)=\frac{V_{E_2}(S)+V_{J_1}(S)-V_{E_1}(S)-V_{J_2}(S)}a .
\]

\begin{lem}\label{lem:cutdefects}
With the above conventions the following
inclusions have the indicated rank deficits.
\begin{align}
       g(K_f\boxtimes\rho Y)&\subseteq K_f\boxtimes G,
           &\text{deficit}&\le 2(P_{2h}-P_h), \label{eq:cutfdef}\\
       fg\,\rho(X\boxtimes Y)&\subseteq F\boxtimes G,
           &\text{deficit}&\le 2(B_{2h}-B_h). \label{eq:cutgdef}
\end{align}
In fact, writing $\delta_f(h),\delta_g(h)$ for the respective
deficits and $S_f,S_g$ for the graph product and corner below,
\begin{equation}\label{eq:c77exact}
 \begin{aligned}
 \delta_f(h)+R_h(S_f)&=2(P_{2h}-P_h),\\
 \delta_g(h)+R_h(S_g)&=2(B_{2h}-B_h).
 \end{aligned}
\end{equation}
\end{lem}

\begin{proof}
We may first take $X,Y$ of finite height.
The changes of variables below are scalar isomorphisms
with inverses compatible with the indicated
twists and with zero twists, so they preserve
the corresponding degrees by the kernel
inequality in both directions.

For \eqref{eq:cutfdef} take the product
$S_f=J_fX\boxtimes J_gY$ of the two graphs.
In block coordinates it is
\[
    z\in X\boxtimes Y,\quad u=fz,\quad
                         v=gz,\quad w=fgz .
\]
Indeed the graph conditions hold on all
lines in both directions, since scalar
combinations in the other direction
preserve the corresponding conditions.
The product degree formula at twists
$(0,-A)$ on each graph and at zero gives
\[
                      L(E_2)=y r_h(F)+x r_h(G).
\]
At $E_1$ the last coordinate is redundant
since $w=gu$. Thus $L(E_1)$ is the reduced rank of the joint
map $z\mapsto(fz,gz)$ by \eqref{eq:redtwist}.
Its reduced kernel is $K_f\boxtimes K_g$
by $\rho(X\boxtimes Y)=\rho X\boxtimes\rho Y$.
At $J_1,J_2$ discard $u,v$ and use $fg$.
Indeed one recovers the discarded blocks from $z$ by maps
between zero twists. At $J_2$ the length is
$\ell_{2A}(fg;X\boxtimes Y)=2aP_{2h}$ by
\eqref{eq:redtwist}. Consequently
\[
     L(E_1)=xy-r_h(K_f\boxtimes K_g),\qquad
            L(J_1)=P_h,\qquad L(J_2)=2P_{2h}.
\]

The image $g(\rho X\boxtimes\rho Y)$ equals
$\rho X\boxtimes G$ by \eqref{eq:c78map} with the directions
exchanged. The fixed factor here is the direct reduction
$\rho X$. After this step $G$ is a scalar image and we
cannot assume the same rule with $G$ as fixed factor. On $\rho X\boxtimes G$
the kernel of $f$ is $K_f\boxtimes G$.
Hence $r_h(K_f\boxtimes G)=x r_h(G)-P_h$.
Also $K_f\boxtimes\rho Y$ has rank
$(x-r_h(F))y$ and its kernel for $g$ is
$K_f\boxtimes K_g$. Subtracting the rank of the image from
that of the containing space in \eqref{eq:cutfdef} gives
\[
 \begin{aligned}
  &x r_h(G)-P_h-(x-r_h(F))y+r_h(K_f\boxtimes K_g)\\
  &\qquad =L(E_2)-L(E_1)-P_h
       \le 2P_{2h}-2P_h
 \end{aligned}
\]
by \eqref{eq:cutdepthinc}. Nonnegativity follows from inclusion.

For \eqref{eq:cutgdef} use instead the
corner $S_g$ of Theorem~\ref{th:sloproduct}
for
\[
             J_fX\subseteq X\times W^m,\qquad
             J_gY\subseteq Y\times W^n .
\]
This subspace has independent coordinates
\[
        z\in X\boxtimes Y,\quad
        u\in W^m\boxtimes Y,\quad
        v\in X\boxtimes W^n,\qquad
        w=gu+fv-fgz .
\]
In fact each corner summand satisfies the
equation. Conversely split a solution into
$(z,fz,v,fv)$ and $(0,u-fz,0,g(u-fz))$,
one in each summand.

Compute $L(E_2)$ anew, now for this
corner. By \eqref{eq:slocorner}, add the two contributions from
the larger products and subtract the one from the graph product.
More explicitly, in the first direction the two factors
$J_fX$ and $X\times W^m$ have ranks $x,x+m$ and decreases
in degree divided by $a$ equal to $r_h(F),m$, respectively.
For the latter only the free $m$ coordinates are twisted.
In the other direction the corresponding pairs are
$y,y+n$ and $r_h(G),n$. For each product the normalized
decrease is the sum of each decrease times the other rank,
by subtracting \eqref{eq:sloproduct} at the two twists.
This gives
\begin{align*}
 L(E_2)&=(y+n)r_h(F)+xn+my+(x+m)r_h(G)\\
       &\hspace{12mm}-y r_h(F)-x r_h(G)
           =nx+my+n r_h(F)+m r_h(G).
\end{align*}
At $E_1$ replace $w$ by $w-gu-fv$, using
equality of the last three twists. Adding back $gu+fv$
is the inverse. This separates the free blocks $u,v$ of
ranks $my,nx$ from the graph with last coordinate $-fgz$,
whose normalized decrease is $P_h$ since sign change
preserves the twist.

At $J_1,J_2$ retain the original last coordinate. The
shear just used would mix unequal twists. Instead apply
\eqref{eq:redtwist} to the map $(z,u,v)\mapsto gu+fv-fgz$
on the product of the three free domains displayed
above. At depth $h$ the $u,v$ images give
$G^{[2]}+F^{[1]}$ by repetition. The $z$ image lies in
both summands since $\rho(X\boxtimes Y)=\rho X\boxtimes\rho Y$
and the two scalar maps commute. This gives $B_h$ by
modularity. At doubled depth the same computation uses
the reductions at $2h$ throughout, with denominator $a$
instead of $2a$. Thus
\[
       L(E_1)=nx+my+P_h,\qquad
         L(J_1)=B_h,\qquad L(J_2)=2 B_{2h}.
\]
Here the difference of ranks in \eqref{eq:cutgdef} is
\[
 n r_h(F)+m r_h(G)-B_h-P_h
 =L(E_2)-L(E_1)-B_h\le 2(B_{2h}-B_h),
\]
again by \eqref{eq:cutdepthinc}. The inclusion is immediate
from the two sets of array conditions.

In the two calculations the gap in the final inequality is
exactly $R_h(S_f)$ or $R_h(S_g)$, respectively. This gives
\eqref{eq:c77exact} at finite height.

For general $X,Y$ choose finite-height approximations in rank.
Fix disjoint countable supports for $X,Y$. For the first
sequence move the union of its supports outside the support
of $X$ to fresh sites avoiding both fixed supports, by a
permutation fixing the support of $X$ pointwise. Do the same
separately for the second sequence with a disjoint fresh set.
These isometries preserve convergence to the respective limits.
At fixed $h$ and $2h$, reduction contracts distances, and all
the array domains, graphs and corners are continuous in rank
by their finite formulas. Volumes at each fixed twist are
continuous as well. Passing to the limit in \eqref{eq:c77exact}
therefore needs no bound on the approximating heights.
\end{proof}

\subsection{Scalar images of the generated subspaces}\label{sec:r23_images}
\sectionopening{In this subsection, we pass to the limit in Lemma~\ref{lem:cutdefects} and use linear equations to obtain Proposition~\ref{prop:cutfiber} for every finite expression.}

Take any $h_j>0$ tending to zero and
a nonprincipal ultrafilter on this sequence.
Use Lemma~\ref{lem:limitmodule} on the
reduced systems with scalars $\overline{\Q}$.
Write $\rho_+$ for the map defined by the
sequences $\rho_{h_j}X$. It preserves order,
ranks, products and permutations of coordinates.
Use the family of finite expressions in these images,
formed by the operations
of \S\ref{sec:trlinear}. A support for the
expression is a countable support common to the original
subspaces appearing in it. We first move all site permutations
to those subspaces. Simultaneously permuting their sites preserves
ranks and finite operations, hence also distances. This gives a
well-defined action on the expressions, without any need for an action
on individual vectors in the limit.
The mixed rank rule \eqref{eq:redmixed}
passes to expressions on disjoint supports, and
\[
      \operatorname{dist}(\rho_+X,\rho_+Y)=d_{D,+}(X,Y).
\]
For a pair of expressions on disjoint supports,
all assertions below use their given
expression supports.

\begin{prop}\label{prop:cutfiber}
For finite expressions $U,Z$ on disjoint supports
and a scalar matrix $f$ acting in the first
direction,
\[
                  f(U\boxtimes Z)=(fU)\boxtimes Z .
\]
In particular taking the array product with
$Z$ preserves both sums and intersections
of expressions on the other support.
\end{prop}
\begin{proof}
Use the notations $F,G,K_f,K_g$ of
Lemma~\ref{lem:cutdefects} now for $\rho_+$.
By Proposition~\ref{prop:divdepth}, $P_h$ and $P_{2h}$
have the same finite limit, as do $B_h$ and $B_{2h}$.
To pass to the limit, note that the array product is a
finite intersection of inverse images under the row and
column projections. It therefore commutes with passage to
the ranked module in Lemma~\ref{lem:limitmodule}. In particular
\eqref{eq:redmixed} and the disjoint product identity following
it identify $\rho_+(X\boxtimes Y)$ with
$\rho_+X\boxtimes\rho_+Y$. The two deficits in
\eqref{eq:cutfdef} and \eqref{eq:cutgdef} tend to zero.
For nested spaces the deficit is their rank distance, so the
two pairs represent identical expressions in the limit. Thus
\[
  g(K_f\boxtimes\rho_+Y)=K_f\boxtimes G,\qquad
  fg(\rho_+X\boxtimes\rho_+Y)=F\boxtimes G.
\]
It follows by inclusion that
$f(\rho_+X\boxtimes G)=F\boxtimes G$.

For any scalar $T$ on the second factor,
the first equality applied also with $Tg$
gives
\[
                 T(K_f\boxtimes G)=K_f\boxtimes TG.
\]
Let $b\in F\boxtimes(G\cap\ker T)$. Lift it to
$c\in\rho_+X\boxtimes G$ with $fc=b$.
Then $Tc\in K_f\boxtimes TG$ since
$fTc=Tb=0$. Thus $Tc=Tc'$ for some
$c'\in K_f\boxtimes G$. The difference
$c-c'$ is a lift in
$\rho_+X\boxtimes(G\cap\ker T)$. This proves
the desired equality with first factor
$\rho_+X$ and second factor $G\cap\ker T$.
Dropping coordinates known to be zero
in this second factor also preserves the
equality, by the inverse insertion of zeros.

Every expression can be written as
\[
              \{b:(b,0)\in g\rho_+Y\}
\]
on its prescribed support. As in \eqref{eq:trnormal}, membership
is expressed by finitely many homogeneous scalar equations with
auxiliary variables in the given subspaces. For a sum introduce
one variable in each summand and equate their sum to the required
vector. For an intersection impose both conditions on the same
variable. A matrix image or inverse image takes one additional
matrix equation.

Combine the original subspaces and full spaces for the free variables
into $\rho_+Y$ by direct products. Let $g$ be the linear map whose coordinates are the desired vector
and all the left sides of the equations. Setting the latter coordinates
to zero gives the stated description. Taking $T$ above to be projection
onto those coordinates, we see that the
equality holds for first factor $\rho_+X$
and arbitrary expression $Z$ off its support.

For a general first factor write
$U=\{b:(b,0)\in f_0\rho_+X\}$, and set
$f_1(b,c)=(fb,c)$. Use the equality for
$f_1 f_0$ and $Z$ just proved.
For $b'\in(fU)\boxtimes Z$ the array
$(b',0)$ belongs to $(f_1 f_0\rho_+X)
\boxtimes Z$, and therefore has a lift
in $\rho_+X\boxtimes Z$. Applying $f_0$
to this lift gives $(b,0)$ with
$b\in U\boxtimes Z$ and $fb=b'$, as required.

Intersection preservation follows from the
array definition. For sums apply image
preservation to the addition map on the
direct product of the two expressions.
\end{proof}

\section{Splitting the infinitesimal ranks into multiplicative ranks}
\label{sec:cutstates}

\sectionopening{In this section, we express the limiting rank of
\S\ref{sec:cutfiber} as an integral of multiplicative ranks.
Lemma~\ref{lem:cutstates} proves multiplicativity at extreme points.
Proposition~\ref{prop:cutstates} gives the integral representation,
and Theorem~\ref{th:cutstates} realizes each rank in a target of
the kind required in \S\ref{sec:cutconj}.}

We work at one fixed divisor and take the limit of small depths.
The example in \S\ref{sec:cutlaw} explains this restriction.

Let $\mathcal T$ denote the finite expressions of
the preceding section, identifying expressions
with the same value in its limiting space.
These are actual subspaces with operations
by construction. Write $s_0$ for the rank
there and call a real function $s$ on
$\mathcal T$ a rank function here if it has
the following properties.
\begin{enumerate}
\item It is monotone in each arity, zero on
zero and one on the full space in arity one.
It is modular on sums and intersections and
additive on direct products. It is unchanged
by site and coordinate permutations.
\item For every scalar matrix $f$ with $k$ columns and every
expression $X$ of arity $k$,
\[
              s(X)=s(X\cap\ker f)+s(fX).
\]
\item For $U\in\mathcal T$ and original $X$
with disjoint expression supports,
\[
                s(U\boxtimes\rho_+X)=s(U)\,r(X).
\]
\end{enumerate}
The last identity is required whenever
disjoint supports can be used for the
given expressions. Taking $U$ the top in
arity one gives $s(\rho_+X)=r(X)$.
No strictness is imposed for strict inclusions.

The set of these functions is convex and
compact for pointwise convergence. It contains
$s_0$ by \eqref{eq:redmixed}. All constraints
are closed and every coordinate belongs to
$[0,k]$ in arity $k$. For the compactness
argument one can take an ultrafilter extending
any family of closed sets with the finite
intersection property. The limits in the
individual compact intervals satisfy every
closed condition in this ultrafilter, by the
description of a basic neighborhood using
finitely many coordinates.

\begin{lem}\label{lem:cutstates}
Every extreme rank function is multiplicative,
that is,
\[
                    s(U\boxtimes Z)=s(U)s(Z)
\]
for expressions with disjoint expression supports.
\end{lem}
\begin{proof}
Fix an arity-$k$ expression $U$ with $k\ge1$.
For each expression $Z$ put
\[
        b(Z)=s(U'\boxtimes Z),\qquad
        b'(Z)=k s(Z)-b(Z),
\]
where $U'$ is a permuted copy of $U$ supported
off an expression for $Z$. This is well defined
by permutation invariance. Indeed two prescribed
placements of the support of $U$ off a fixed
support of $Z$ are related by a permutation
fixing that support of $Z$. For two expressions
of the same value take an intermediate placement
off both. One common placement works in all
calculations with finitely many expressions.

Both $b,b'$ satisfy all the identities for
a rank function except possibly normalization.
For $b$, direct products and coordinate
permutations are immediate from the array
conditions, and site invariance follows from
freedom of placement. The mixed identity
follows by associating the three factors,
choosing $U'$ off both others. Modularity
follows from the last assertion of
Proposition~\ref{prop:cutfiber}. For a scalar
matrix $f$ acting in the $Z$ direction, the
same proposition gives image $U'\boxtimes fZ$.
The kernel inside $U'\boxtimes Z$ is
$U'\boxtimes(Z\cap\ker f)$ by the array
definition. Rank-nullity for $s$ now gives
it for $b$. The identities for $b'$ follow
by subtraction.

Monotonicity of $b$ follows from inclusion.
For $Z\subseteq Y$ use
\[
              U'\boxtimes Z=(U'\boxtimes Y)\cap Z^k .
\]
By modularity for $s$, and since both spaces
on the right lie in $Y^k$, we have
\[
 b(Y)-b(Z)=s\big((U'\boxtimes Y)+Z^k\big)-s(Z^k)
              \le k(s(Y)-s(Z)).
\]
This proves monotonicity of $b'$. The two values at the top in arity
one are $s(U)$ and $k-s(U)$. If either
vanishes, that function vanishes on all
expressions by monotonicity and additivity on
products. Otherwise $s$ is the convex
combination of their normalizations with
coefficients $s(U)/k$ and $1-s(U)/k$.
Extremality therefore gives $b=s(U)s$
in every case. Use $U'=U$ when allowed.
\end{proof}

\subsection{An integral representation}\label{sec:r23_integral}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:cutstates} without assuming that the set of expressions is countable. We first match finitely many means to arbitrary accuracy and then construct one probability measure for all expressions.}

\begin{prop}\label{prop:cutstates}
There is a probability space and a family
of multiplicative rank functions $s_\omega$
such that for every expression $Z$ the value
$s_\omega(Z)$ is measurable and
\[
                    s_0(Z)=\int s_\omega(Z)\,d\mu(\omega).
\]
\end{prop}
\begin{proof}
The set of expressions may be uncountable. First, any linear
combination of finitely many coordinates
attains its maximum at an extreme rank
function. Its maximum set is a nonempty
compact face, meaning that an interior
point of a line segment in the convex set
can belong to the face only if both endpoints
do. Well order the coordinates and successively
maximize each on the remaining compact face, intersecting at limit
ordinals. Compactness keeps every such intersection nonempty, and
the final face is a singleton since no
coordinate can vary there.

Thus on each finite set $E$ of expressions,
$s_0$ is in the closed convex hull of the
restrictions of multiplicative rank functions.
Otherwise take a nearest point in that
bounded closed hull and use the difference
vector from it towards $s_0|_E$ as a linear
functional. On every segment starting at
the nearest point, nondecrease of squared
distance to $s_0|_E$ at the start bounds
this functional above by its value at
the nearest point. This contradicts the
preceding maximum property and
Lemma~\ref{lem:cutstates}.

Use the directed set of pairs $i=(E,N)$
with $E$ finite and $N\ge1$ an integer,
ordered by inclusion and increasing $N$.
For each $i$ choose a nonempty finite
probability space $(\Omega_i,\mu_i)$ of
multiplicative rank functions whose means
on $E$ differ coordinatewise from $s_0$
by at most $1/N$. Let $\mathcal U'$ be an
ultrafilter containing every tail of this
directed set. On
$\Omega=\prod_i\Omega_i$ use the algebra
of sets
\[
        [A_i]=\{\omega:\{i:\omega_i\in A_i\}\in\mathcal U'\}
                    \qquad(A_i\subseteq\Omega_i).
\]
They are closed under Boolean operations
coordinatewise. Moreover $[A_i]\ne\varnothing$
exactly when $A_i\ne\varnothing$ on an
ultrafilter member, by choosing elements
there. It follows by taking symmetric
differences that
\[
                    \mu([A_i])=\lim_{\mathcal U'}\mu_i(A_i)
\]
is well defined and finitely additive.

Any decreasing sequence of nonempty sets
of this algebra has nonempty intersection.
Indeed write the sets as $[A_{j,i}]$,
$j=1,2,\ldots$, replacing $A_{j,i}$ by the
intersection of the first $j$ sets at $i$.
At $i=(E,N)$ take the largest $j\le N$
with $A_{j,i}\ne\varnothing$ or zero if
there is none. This index tends to infinity
along $\mathcal U'$. Choose $\omega_i$ in
the corresponding set, arbitrarily if the
index is zero. Then $\omega$ is in every
set of the sequence. In particular any
countable cover of an algebra set by
algebra sets has a finite subcover.

For an arbitrary subset $S\subseteq\Omega$ put
\[
 \mu^*(S)=\inf\left\{\sum_{j\ge1}\mu(B_j):
             S\subseteq\bigcup_{j\ge1}B_j,\quad B_j
             \text{ in the algebra}\right\}.
\]
This is an outer measure. Countable
subadditivity follows by combining covers
with summably small errors. The finite
subcover property gives $\mu^*=\mu$ on the
algebra. Each algebra set $B$ splits the
outer measure of every $S$ additively
between $S\cap B$ and $S\setminus B$, by
splitting each set in a cover. The same
splitting property defines a class closed
under complements and finite unions by
successive splitting. For pairwise disjoint
members $B_j$ iterate the splitting to get
\[
     \mu^*(S)\ge\sum_{j=1}^m\mu^*(S\cap B_j)
                         +\mu^*\left(S\setminus\bigcup_{j\ge1}B_j\right).
\]
Taking $m\to\infty$ and using subadditivity
gives the property for their union and
countable additivity on this class. By
disjointifying unions this class is a
$\sigma$-algebra, giving the required
extension of $\mu$.

Put $s_\omega(Z)=\lim_{\mathcal U'}\omega_i(Z)$.
The rank and product identities are closed,
so every $s_\omega$ is multiplicative. In
each fixed arity round down to multiples of
$1/b$ before taking this limit. The rounded
function on $\Omega$ is simple on the algebra
above, as there are finitely many possible
values. Its integral equals the limit of
the finite integrals by the defining formula
for $\mu$. The simple function differs from $s_\omega(Z)$
by at most $1/b$, so $s_\omega(Z)$ is measurable by uniform
approximation. On each finite space the rounded and unrounded
integrals differ by at most $1/b$. Since the
ultrafilter contains every tail, for any fixed $Z$ the unrounded
finite integrals tend along it to $s_0(Z)$. Consequently the difference
between $\int s_\omega(Z)\,d\mu$ and $s_0(Z)$ is at most $2/b$
for every positive integer $b$, proving the assertion.
\end{proof}

\subsection{Individual specializations}\label{sec:r23_realization}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutstates}. We first identify expressions at rank distance zero for the chosen rank function, then pass to the closure and verify multiplicativity for disjoint supports there.}

\begin{thm}\label{th:cutstates}
For every effective $D$ of positive degree
there is a probability space and, for every
$\omega$ in it, a comparison map $\rho_\omega$
on the full original ranked system to a
target as in \S\ref{sec:cutconj}, with
\[
      d_{D,+}(X,Y)=\int\operatorname{dist}
                 (\rho_\omega X,\rho_\omega Y)\,d\mu(\omega).
\]
The integrand is measurable for each fixed
pair. The maps can be taken to satisfy
$f\rho_\omega X\subseteq\rho_\omega(fX)$
for scalar matrices $f$.
\end{thm}
\begin{proof}
Fix $\omega$ and apply
Lemma~\ref{lem:limitmodule} to constant copies
of the limiting vector space of
\S\ref{sec:cutfiber}, with specified family
$\mathcal T$ and rank $s_\omega$, along a
nonprincipal ultrafilter on the positive
integers. The hypotheses hold with
$R=\overline{\Q}$. The operations are the
original linear operations on actual expressions,
and the rank identities hold by definition,
allowing rank zero for nonzero expressions before identification.
The ultrafilter is countably incomplete since the tails of the
positive integers have empty intersection.

In that realization keep the rank closure
of the constant families of expressions. Site
permutations act on the constant expressions
by isometries, preserving the operations,
so they descend through equality in rank
distance and extend to the closure. Every
element has a countable support by taking
a countable union of expression supports
of approximating expressions. In particular set
$\rho_\omega X$ equal to the image of
the constant expression $\rho_+X$. Order, products
and the scalar inclusions follow on expressions
from Theorem~\ref{th:redtwist} and the
rank is $r(X)$ by the mixed identity. This
also proves compatibility with permutations.

Multiplicativity holds for disjoint expression
supports by construction. It holds also when
two members of the closure have disjoint
supports for the extended site action. For
each take an approximating sequence of
constant expressions. Move the extra sites used
in the expressions of that sequence to a
fresh countable set, by a permutation fixing
the given support of the limit pointwise.
Choose these sets disjoint and off both
original supports. This preserves convergence
and gives disjoint expression supports for
the two sequences, so the result follows by
rank continuity. Finally apply
Proposition~\ref{prop:cutstates} to the two
expressions $\rho_+X,\rho_+Y$ and their intersection.
The distance formula in
\S\ref{sec:cutfiber} proves the asserted
identity and measurability.
\end{proof}

\section{The law of specializations and its refinement}
\label{sec:cutlaw}

\sectionopening{In this section, we show that the joint distributions
of finitely many ranks are independent of the construction in
\S\ref{sec:cutstates} (Proposition~\ref{prop:cutlaw}).
Theorem~\ref{th:cutpath} puts the comparisons for all finite
number fields over a given rational prime on a single probability
space. We use its conditional means in \S\ref{sec:cutreturns}.}

\subsection{Why the limit of small depths matters}\label{sec:r23_positive}
\sectionopening{In this subsection, we compute the two differences of ranks in Lemma~\ref{lem:cutdefects} at positive depth. Both can be nonzero even when the two factors have empty support.}

The two exact image identities in the proof of
Proposition~\ref{prop:cutfiber} can both fail at positive depth.
Use the
factorial-scale example with $D=\Delta_{\Q,\infty}$,
$b$ and $0<t<1$ at the end of
\S\ref{sec:reduct}. Put
\[
             X=Y=\operatorname{graph}(b),
\]
which have empty supports. Take $f=g$ the
second projection. Then
\begin{equation}\label{eq:cutlawexample}
       r_h(F)=r_h(G)=B_h=(1-t/h)_+,\qquad
       P_h=(1-2t/h)_+ .
\end{equation}
Indeed with $B=t(\Delta_{\Q,2}-D)$ the twists
$(0,-hD)$ on $(x,bx)$ give the degree of
the minimum of $0,-hD-B$, namely
$-t-(h-t)_+$. Subtract $-t$ at the zero
twists and use \eqref{eq:redprojs}. The
two images coincide in arity one, giving
$B_h$. For the graph product the coordinates
are $x,bx,bx,b^2 x$, since the line
conditions determine the entries successively.
Twisting the last by $-hD$ gives degree
\[
              \partial\big(0\wedge(-B)\wedge(-2B-hD)\big)
                          =-2t-(h-2t)_+ .
\]
The same computation now gives $P_h$. The
two reduced kernels coincide on the first
axis, so their array product has rank
$1-r_h(F)$.

Writing $u=r_h(F)$, the graph product calculation gives
$L(E_2)=2u$ and $L(E_1)=1-(1-u)=u$. The corner calculation gives
$L(E_2)-L(E_1)=2u-P_h$ and $B_h=u$. Thus both rank differences
in Lemma~\ref{lem:cutdefects} equal $u-P_h$. At $h=2t$ they
equal $1/2$, attaining the bound \eqref{eq:cutgdef} since
$2(B_{4t}-B_{2t})=2(3/4-1/2)=1/2$. For fixed
$t$ they vanish for all sufficiently small
$h$. Thus a proof at infinitesimal depth
cannot simply be read as one at a fixed
positive depth.

\subsection{Canonical finite-dimensional distributions}\label{sec:r23_law}
\sectionopening{In this subsection, we compute all joint moments by placing finitely many expressions on disjoint supports. Proposition~\ref{prop:cutlaw} then follows from polynomial approximation on a compact cube.}

Fix an expression $U$ in the reductions of
finitely many specified subspaces, with
ordinary linear operations after reduction.
For each $h$ evaluate it on $\rho_h$ and
write $b_D(U)$ for its limiting rank as
$h\downarrow0$. This limit exists. Indeed
the description in the proof of
Proposition~\ref{prop:cutfiber} gives the
same scalar matrix $g$ and the same product
of original subspaces $Y$ for every $h$, with
\[
      r_h(U)=r_h(g\rho_hY)-r_h(\pi_2 g\rho_hY),
\]
where $\pi_2$ selects the coordinates
constrained to zero. Both ranks have
ordinary limits by Proposition~\ref{prop:divdepth}.
In particular $b_D(U)$ equals $s_0(U)$
of \S\ref{sec:cutstates} for any choice
in its construction. If $D=\sum_a D_a$
is a finite sum of disjoint effective
divisors of positive degrees, then
\begin{equation}\label{eq:cutlawadd}
       (\partial D)b_D(U)=
                   \sum_a(\partial D_a)b_{D_a}(U).
\end{equation}
Indeed the corresponding formula holds
for each of the two normalized lengths
before taking the limit, by additivity on
disjoint twists in \eqref{eq:divlength}.

\begin{prop}\label{prop:cutlaw}
For the specializations of
Theorem~\ref{th:cutstates}, the joint
distribution of ranks of any finite sequence
of such expressions is independent of all
choices in that construction. It mixes
under disjoint sums of divisors with the
weights in \eqref{eq:cutlawadd}.
\end{prop}
\begin{proof}
For $U_1,\ldots,U_m$, including repetitions,
choose site permutations $\sigma_i$ moving
their expression supports to pairwise disjoint
sets. If $r_\omega(U)$ denotes evaluation
of the rank at a specialization, then
\[
          \int\prod_i r_\omega(U_i)\,d\mu(\omega)
                    = b_D\left(\mathop{\boxtimes}_i \sigma_i U_i\right)
\]
by multiplicativity and
Proposition~\ref{prop:cutstates}. Each
$U_i$ here refers to operations on the
\emph{images} of the original subspaces. No interchange of
reduction and arbitrary intersections is needed. All joint
moments are thus canonical, and satisfy the
stated mixing rule.

To see that the moments determine the distribution, rescale
the nonconstant rank ranges to $[0,1]$. For a continuous function
$f$ on the resulting $d$-dimensional cube let
$P_n(x)=\mathbb E f(B_1/n,\ldots,B_d/n)$, where the $B_i$ are
independent binomial variables with parameters $(n,x_i)$.
This is a polynomial in $x$. For $\eta>0$, the probability that
some $|B_i/n-x_i|>\eta$ is at most $d/(4n\eta^2)$ by the variance
bound. Thus, writing $\omega_f$ for the modulus of continuity in
the maximum norm,
\[
 \|P_n-f\|_\infty\le\omega_f(\eta)
              +2\|f\|_\infty\,d/(4n\eta^2).
\]
Letting $n\to\infty$ and then $\eta\downarrow0$ shows that the
moments determine all continuous integrals. For an open set $O$ with
nonempty complement, increase
$\min(1,j\operatorname{dist}(x,O^c))$
to its indicator. This determines its
probability. To pass to all Borel sets,
the smallest class containing the open
sets and closed under complements and
countable disjoint unions is closed under
finite intersections.

Indeed for fixed open $O$, the sets in
that class whose intersections with $O$
belong to the class again have the required
closure and contain the open sets. Here
one uses closure under differences of nested
sets, by taking the complement of a disjoint
union. Repeat with any fixed set of the class
in place of $O$ to conclude. Thus the class
is a $\sigma$-algebra, and two probabilities
agreeing on open sets agree throughout it.
This proves the proposition.
\end{proof}

Two extremal equalities are also pointwise.
If $d_{D,+}(X,Y)=0$, the expressions $\rho_+X$ and
$\rho_+Y$ already coincide. If
$d_{D,+}(X,Y)=\operatorname{dist}(X,Y)$, then
$\rho_+(X\cap Y)=\rho_+X\cap\rho_+Y$ by order
and rank. Both conclusions pass through every
realization used in Theorem~\ref{th:cutstates},
simultaneously for all pairs satisfying their
respective hypotheses. In particular all
neutral pairs retain their distance and their
intersection. No removal of a union of null
sets indexed by the neutral spaces is involved.

\subsection{All levels over one rational prime}\label{sec:r23_paths}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutpath} by mixing at a finite level containing all the fields in a given finite family. We verify the extremal distance identities separately so that they hold pointwise for all qualifying pairs.}

\begin{thm}\label{th:cutpath}
For each rational prime $p$ there is a single
probability space $(\Omega_p,\mu_p)$ with
comparison maps $\rho_\omega$ as in
Theorem~\ref{th:cutstates} and a compatible
path of places over $p$ at each $\omega$.
For every finite Galois $K/\Q$ and $v\mid p$
the set $\Omega_v$ where the path restricts
to $v$ is measurable, of probability
$\partial E_{K,v}$. For each expression $U$
as above we have
\begin{equation}\label{eq:cutpath}
       \int_{\Omega_v}r_\omega(U)\,d\mu_p(\omega)
                    =(\partial E_{K,v}) b_{E_{K,v}}(U).
\end{equation}
The same holds for restrictions to subfields,
and in particular
\[
     \int_{\Omega_v}\operatorname{dist}
          (\rho_\omega X,\rho_\omega Y)\,d\mu_p(\omega)
                 =(\partial E_{K,v}) d_{E_{K,v},+}(X,Y).
\]
On each $\Omega_v$ the pointwise extremal
equalities just proved apply with $D=E_{K,v}$.
\end{thm}
\begin{proof}
Take the tower $K_j$ of \S\ref{sec:fieldcurve}
with $K_1=\Q$, inserting that term if needed.
Use $D=P_{\Q,p}$. For any $D_a=E_{K_j,w}$,
the evaluations of expressions at $D_a$ descend
as operations from $\mathcal T_D$, the expressions
at $D$. Indeed equality of two expressions at $D$
means their rank distance is zero there.
By \eqref{eq:cutlawadd}, applied to both
expressions and their intersection, the same
holds at $D_a$. The same reasoning handles
inclusion. Thus the multiplicative rank
functions at $D_a$ give multiplicative rank
functions on $\mathcal T_D$. The mixed rule
uses the same disjoint expressions, and the ranks of direct
reductions agree.

Consider finitely many triples $(K,v,U)$ in \eqref{eq:cutpath},
initially with $K$ in the tower. Include the full space of arity one
to prescribe the probability of each relevant $\Omega_v$.
For this finite set and accuracy $1/N$, choose $K_j$ containing all
the indicated fields and at least as far along the tower as any
indicated index. At this
level first choose $w\mid p$ with probability
$\partial E_{K_j,w}$, then a multiplicative
rank function at $E_{K_j,w}$ as in
Proposition~\ref{prop:cutstates}. Extend $w$ to a path by
successive lifting of places using \eqref{eq:fieldweights} and
restriction at the lower levels. For each triple the expected
rank times the indicator of its path condition is
\[
 \sum_{w\mid v}(\partial E_{K_j,w})b_{E_{K_j,w}}(U)
       =(\partial E_{K,v}) b_{E_{K,v}}(U)
\]
by refinement and \eqref{eq:cutlawadd}.
Replace this experiment by a finite one
with error at most $1/N$ for every triple, keeping the same
masses for the places $w$. For each $w$ partition the bounded
ranges of the finitely many ranks into intervals of length at
most $1/N$. Represent each resulting set of positive conditional
probability by one of its members with that conditional probability
as weight. The path indicators are constant for fixed $w$.

Now use the ultrafilter and probability
construction of Proposition~\ref{prop:cutstates}
on these finite experiments, ordered by
inclusion of the finite sets of triples and increasing $N$.
At each tower level
the ultralimit of the places is a place
there, since the set is finite. They are
compatible by restriction on tails. The
indicator of any fixed path condition is
measurable on the resulting space by the
algebra construction. The ultralimits of
rank functions are multiplicative rank
functions on $\mathcal T_D$. Realize them
as in Theorem~\ref{th:cutstates}. The same
rounding proof of the integral identity
applies with a path indicator, giving
\eqref{eq:cutpath} and the masses.
Any smaller field is covered by restriction
and finite addition over the places above $v$.

Finally, on $\Omega_v$ the construction
uses, on an ultrafilter member, only ranks
from places above $v$ and at levels containing
$K$. The extremal equalities at $E_{K,v}$
hold at each of these finer divisors by
\eqref{eq:fieldsplit} and the two bounds
on distance. They hold in the limit at
every such $\omega$. This proves the
pointwise assertion.
\end{proof}

\section{From approximate returns to exact periods on the line}
\label{sec:cutreturns}

\sectionopening{In this section, we give a sufficient condition
for $\log p$ to be an exact period on the invariant family.
Lemma~\ref{lem:cutreturnfree} excludes short periods with high
probability. Theorem~\ref{th:cutreturns} then gives the Frobenius
restriction at every integer multiple of $\log p$ for a fixed
finite Galois field.}

We follow the argument of \emph{constantterm} taking differences
of return times. The additional separation condition is
\eqref{eq:cutreturntest}. For the families constructed later,
Proposition~\ref{prop:cutarith} transfers the implication and
Corollary~\ref{cor:cutfixedperiod} applies it. Neither result is
used to prove the implication here.

Use Theorem~\ref{th:cutpath}. Write $d_\omega$
for the distance between images, $T_p=\log p$,
and
\[
          H_\omega=\{s\in\R:
               d_\omega(X_s,X)=0\ \text{for all }X\in\mathcal F\}.
\]
This is a closed subgroup of $\R$. Indeed if $s,t$ are periods,
then $\rho_\omega X_{s-t}=\rho_\omega X_{-t}=\rho_\omega X$
by applying the defining equalities to $X_{-t}$. Closedness
follows from continuity of each orbit and contraction of
$\rho_\omega$. Assertions holding with probability tending to one will
mean that the exceptions are contained in
measurable sets of probability tending to
zero. This convention avoids imposing any
measurability assumption on an intersection
over the whole family.

\begin{lem}\label{lem:cutreturnfree}
For every fixed $M>0$, with probability
tending to one as $p\to\infty$,
\[
                 H_\omega\cap[-M,M]=\{0\}.
\]
Also for any fixed $X\in\mathcal F$,
\begin{equation}\label{eq:cutreturnmean}
    \sup_{j\in\Z}\int_{\Omega_p}
            d_\omega(X_{jT_p},X)\,d\mu_p(\omega)\longrightarrow0 .
\end{equation}
\end{lem}
\begin{proof}
For fixed $M>0$ put
\[
      b=\min_{t\in[M,2M]}
             \operatorname{dist}(\Theta(t),\Theta(0))>0
\]
by continuity and injectivity. Choose finitely
many $t_i$ there such that every value
$\Theta(t)$ on the interval has distance
less than $b/3$ from one of the $\Theta(t_i)$.

For each $i$ the mean of
$d_\omega(\Theta(t_i),\Theta(0))$ tends
to the ordinary distance by
\eqref{eq:fieldunramabs} and
Theorem~\ref{th:cutpath}. For each $i$, the probability of
a distance at most $b/2$ is at most $2/b$ times the mean
nonnegative difference between the ordinary distance and the
specialized distance. These finitely many probabilities tend to
zero. Outside their union every specialized distance on $[M,2M]$
is at least $b/2-b/3>0$,
by contraction. For $0<s\le M$, the multiple
$\lceil M/s\rceil s$ lies in $[M,2M]$. Thus no such $s$ can
be a period, and the same holds for $-s$. The last claim is
\eqref{eq:fieldperiod} on the invariant
family, in its form following
\eqref{eq:fieldunramabs}, together with
Theorem~\ref{th:cutpath}.
\end{proof}

\subsection{Separation by a single subspace}\label{sec:r23_separation}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutreturns}. We first pass from a uniform bound on the probability of each failed return to a statement about all differences of successful return times.}

Fix $r>0$. Consider the following condition.
There are a single $X\in\mathcal F$ of finite
arity and a number $\delta>0$, independent of
$p$, such that outside measurable exceptional
sets of probability tending to zero
\begin{equation}\label{eq:cutreturntest}
   d_\omega(X_{jT_p},X)<\delta
       \quad\Longrightarrow\quad
       \operatorname{dist}(jT_p,H_\omega)<r/2
                       \qquad\text{for every }j\ge1 .
\end{equation}
Here $\operatorname{dist}(jT_p,H_\omega)=\inf_{u\in H_\omega}|jT_p-u|$.
This implication is an additional hypothesis.
A sufficient condition in terms of
codimensions is given in \S\ref{sec:r23_width}.

\begin{thm}\label{th:cutreturns}
Assume \eqref{eq:cutreturntest} for some
$r>0$. For every fixed $M>0$ and finite
Galois $K/\Q$, the following hold with
probability tending to one.
\begin{enumerate}
\item $H_\omega=\tau_\omega\Z$ with
$\tau_\omega>M$ and $T_p\in H_\omega$.
\item There is an exact period $(T_p,g)$
on $\mathcal L$. For every $l\in\Z$,
every period $(l T_p,g')$ on $\mathcal L$
satisfies
\[
                   g'|_K=F_v^l
                     \qquad(\omega\in\Omega_v).
\]
These assertions for all $l$ hold on the
same set for $K$.
\end{enumerate}
\end{thm}
\begin{proof}
Write $E_j=\{\omega:d_\omega(X_{jT_p},X)\ge\delta\}$ and
$\alpha_p=\sup_{j\ge1}\mu_p(E_j)$. By \eqref{eq:cutreturnmean},
$\alpha_p\to0$. Put $b_n=n^{-1}\sum_{j=1}^n\mathbf1_{E_j}$.
The measurable functions $\inf_{n\ge N}b_n$ increase to
$\liminf_n b_n$ and have integrals at most $\alpha_p$. Hence
\[
 \mu_p\{\liminf_n b_n\ge1/2\}
 \le 2\int\liminf_n b_n\,d\mu_p\le 2\alpha_p .
\]
This avoids summing over infinitely many exceptional sets.

Off this event the set of successful
positive integers has upper density greater
than $1/2$. Hence every $k\ge1$ is a difference
of successful indices. Otherwise the set
and its translate by $k$ are disjoint,
so twice its count up to $n$ is at most
$n+k$, a contradiction. By
\eqref{eq:cutreturntest}, on removing also
the stated exceptions there are $u_k\in H_\omega$
with $|kT_p-u_k|<r$ for every $k\ge1$.
Indeed subtract two approximating periods
for each difference.

Apply Lemma~\ref{lem:cutreturnfree} with
$\max(M,3r)$. We have
\[
           u_{k+1}-u_k-u_1\in H_\omega,\qquad
                 |u_{k+1}-u_k-u_1|<3r ,
\]
so $u_k=k u_1$. Dividing $|kT_p-ku_1|<r$
by $k$ proves $T_p=u_1$. The least positive
element of $H_\omega$ exists by closedness
and exclusion of the fixed interval about
zero. It exceeds $M$ and generates by
ordinary division with remainder.

By Theorem~\ref{th:cutpath}, $\rho_\omega$ is a comparison
map. Lemma~\ref{lem:r23_lift} therefore gives a period
$(T_p,g)$. For fixed $K$ remove the measurable exceptional set
of Lemma~\ref{lem:r22_finer} for $l=1$. Its mean identities
hold by Theorem~\ref{th:cutpath}, and an exact period gives
distance zero on all the indicated pairs. Every period
of length $T_p$ then restricts to $F_v$.
For any zero-length period $(0,a)$, multiply
it by $(T_p,g)$ to see that $a|_K=1$.
Thus comparison of $(lT_p,g')$ with
$(T_p,g)^l$ gives $g'|_K=F_v^l$
simultaneously for all integers $l$.
\end{proof}

\subsection{A sufficient pair of estimates}\label{sec:r23_width}
\sectionopening{In this subsection, we deduce \eqref{eq:cutreturntest} from two codimension estimates at a width chosen before the prime limit. This is the form used in Corollary~\ref{cor:cutfixedperiod}.}

For $Y$ of arity $k$
write $\operatorname{codim}Y=k-r(Y)$.
Take a sequence $B_k\in\mathcal F$ of
arities $k$ and a constant $m>0$ with
$\operatorname{codim}B_k=m$ for all
sufficiently large $k$. Write
\[
       c_k(\omega,s)=
          \operatorname{codim}\big(
             \rho_\omega B_k\cap \rho_\omega (B_k)_s\big).
\]
\begin{lem}\label{lem:r23_width}
Suppose that for a fixed $w$ in that range, outside a measurable
exceptional set over each prime of probability tending to zero,
one has for every $s=jT_p$, $j\ge1$,
\begin{align}
   \operatorname{dist}(s,H_\omega)\ge r/2
            &\quad\Longrightarrow\quad
                 \limsup_{k\to\infty}c_k(\omega,s)=2m,
                                     \label{eq:cutseparate}\\
   \limsup_{k\to\infty}c_k(\omega,s)
            &\le c_w(\omega,s)+m/2 . \label{eq:cutwidth}
\end{align}
Then \eqref{eq:cutreturntest} holds with
$X=B_w$, $\delta=m$.
\end{lem}
\begin{proof}
Both specialized spaces at width $w$ have rank $w-m$. Expanding
their distance by the rank of their intersection gives
$c_w(\omega,s)=m+d_\omega(B_w,(B_w)_s)/2$.
If the latter distance is less than $m$,
the right side of \eqref{eq:cutwidth} is
strictly less than $2m$. By \eqref{eq:cutseparate} we must have
$\operatorname{dist}(s,H_\omega)<r/2$, as claimed.
\end{proof}

In Lemma~\ref{lem:r23_width} the sequence must be independent of
the prime. An application must establish
\eqref{eq:cutseparate} and \eqref{eq:cutwidth} for one
fixed width. The lemma proves only the implication from these bounds.

\section{A finite estimate for products of subspaces}
\label{sec:cutcost}

\sectionopening{In this section, we prove the height estimate of
Theorem~\ref{th:cutcost} for products on disjoint supports.
Lemma~\ref{lem:cutcostflag} reduces the proof to a variance bound
for a finite distribution. We need both orders of the lattice
in \S\ref{sec:cutblock}.}

We begin the construction of sections for the separation problem
of \S\ref{sec:cutreturns}. We keep Hypothesis~\ref{hyp:bitprice}
for the realization of the ranked system. All heights in this
section are untwisted. Use either the original order or the
reversed one of \S\ref{sec:cutdual}. Write $r,\wedge,\vee$
for rank, meet and join in the chosen order.
The height is the same function in both.
For arity one, $\wedge$ on disjoint supports
is the product in this order. In particular
for such $U,V$,
\[
     r(U\wedge V)=r(U)r(V),\qquad
     H(U\wedge V)=r(U)H(V)+r(V)H(U)
\]
when the heights are finite, by
Theorem~\ref{th:sloproduct} and
Lemma~\ref{lem:cutdualtilt}.

For finite-height $A\le B$ define
$S(A,B;t)$ as the greatest maximizer of
\[
                 t r(Z)-H(Z),\qquad A\le Z\le B .
\]
The argument of Proposition~\ref{prop:cutapprox}
applies since the interval is closed under joins, meets and
rank limits and contains a point of finite height. By uniqueness
the maximizer is supported on every common support of the endpoints.

If $t<t'$, put $S=S(A,B;t)$ and $S'=S(A,B;t')$.
Replacing $S,S'$ by $S\wedge S',S\vee S'$ increases the sum
of the two functionals by at least
\[
            (t'-t)\big(r(S)-r(S\wedge S')\big)
\]
by modularity of rank and submodularity of height. Maximality
therefore gives $S\le S'$. We will use
\begin{equation}\label{eq:cutcoststep}
\begin{aligned}
 H(S)-H(U)&\le t\big(r(S)-r(U)\big) &&(A\le U\le S),\\
 H(V)-H(S)&\ge t\big(r(V)-r(S)\big) &&(S\le V\le B),
\end{aligned}
\end{equation}
where $S=S(A,B;t)$.

\begin{lem}\label{lem:cutcostflag}
Let $0=Y_0\le Y_1\le\cdots\le Y_a=Y$
be a finite flag in arity one, of finite
heights. Suppose that for $Y_{i-1}\le Z\le Y_i$
\[
    H(Z)-H(Y_{i-1})\ge c_i\big(r(Z)-r(Y_{i-1})\big).
\]
Put $b_i=r(Y_i)-r(Y_{i-1})$. Use $n\ge1$
permuted copies, the flags on disjoint
supports, with $P$ the meet of the copies
of $Y$. Then, for $X\le P$,
\begin{equation}\label{eq:cutcostflag}
   t r(X)-H(X)\le
        \sum_{\mathbf i\in\{1,\ldots,a\}^n}
            \left(t-\sum_{h=1}^n c_{i_h}\right)_+
                        \prod_{h=1}^n b_{i_h}.
\end{equation}
\end{lem}

\begin{proof}
Write $Q_{\mathbf i}$ for the product of
the indicated steps and $C_{\mathbf i}$
for the join of the $n$ products obtained
by lowering just one index by one. By
induction, with $B_{\mathbf i}=\prod_h b_{i_h}$,
\begin{align}
 r(Q_{\mathbf i})-r(C_{\mathbf i})&=B_{\mathbf i},
                                         \label{eq:cutcostrank}\\
 H(Q_{\mathbf i})-H(C_{\mathbf i})&=
      \sum_h \big(H(Y_{i_h})-H(Y_{i_h-1})\big)
                       \prod_{l\ne h}b_{i_l}.    \label{eq:cutcostdeg}
\end{align}
Also on $[C_{\mathbf i},Q_{\mathbf i}]$
the same lower bound for height increments
from the left endpoint holds with constant
$\sum_h c_{i_h}$. Indeed, combining any
two groups of factors gives for the lower
endpoint the corner of
Theorem~\ref{th:sloproduct}.

To justify this induction, for $U,V$ supported off $Z$ we have
\[
 (U\wedge Z)\vee(V\wedge Z)\le (U\vee V)\wedge Z .
\]
By modularity the left side has rank
$(r(U)+r(V)-r(U\wedge V))r(Z)$, the rank of the right side.
Thus meeting with $Z$ preserves finite joins on the other support.
For two groups of factors with endpoints $C_1,Q_1$ and $C_2,Q_2$,
the lower endpoint is consequently
$(C_1\wedge Q_2)\vee(Q_1\wedge C_2)$.
The corner identities and product formulas give
\eqref{eq:cutcostrank} and \eqref{eq:cutcostdeg}, and the
quotient slope bound for degree $-H$ adds the two lower bounds
on height per unit rank.
These rules hold also in the reversed order.

Choose a linear extension of the componentwise order on the
multi-indices. Let $U$ be the join of the preceding products
and $U'=U\vee Q_{\mathbf i}$, starting with $U=0$.
Every product defining $C_{\mathbf i}$ either precedes
$Q_{\mathbf i}$ or is zero, so $U\wedge Q_{\mathbf i}\ge C_{\mathbf i}$.
Hence
\[
 r(U')-r(U)=r(Q_{\mathbf i})-r(U\wedge Q_{\mathbf i})
                \le B_{\mathbf i}.
\]
The increments sum to $r(P)=r(Y)^n=\sum_{\mathbf i}B_{\mathbf i}$.
Equality holds at every step, giving
$U\wedge Q_{\mathbf i}=C_{\mathbf i}$.
Height submodularity gives
\[
       H(U')-H(U)\le H(Q_{\mathbf i})-H(C_{\mathbf i}).
\]
Again equality holds step by step. For $n\ge2$
both totals equal $n H(Y)r(Y)^{n-1}$ by
\eqref{eq:cutcostdeg} and the product formula.
For $n=1$ the equality is immediate.

Assume $H(X)<\infty$, and put
$X'=X\wedge U'$, $X_0=X\wedge U$,
$V=X'\vee U$. Write $Q=Q_{\mathbf i}$
and $C=C_{\mathbf i}$. Then
\[
 \begin{split}
 H(X')-H(X_0)&\ge H(V)-H(U)\\
        &\ge H(U')-H(U)-H(Q)+H(V\wedge Q)\\
        &= H(V\wedge Q)-H(C) .
 \end{split}
\]
Here we used submodularity twice and $V\vee Q=U'$.
By modularity
\[
 r(X')-r(X_0)=r(V)-r(U)=r(V\wedge Q)-r(C)
                      \in[0,B_{\mathbf i}].
\]
Apply the lower bound on $[C,Q]$. The contribution
$t(r(X')-r(X_0))-(H(X')-H(X_0))$ is at most
$(t-\sum_h c_{i_h})_+ B_{\mathbf i}$.
Summing gives \eqref{eq:cutcostflag}.
\end{proof}

\begin{thm}\label{th:cutcost}
Take $Y$ of finite height in arity one,
$q=r(Y)$, $\tau>0$, $0\le m\le\tau$,
$0<\beta\le1$. Suppose
\begin{equation}\label{eq:cutcostmod}
      m q\le H(Z)+\tau(q-r(Z))\qquad (Z\le Y).
\end{equation}
For the meet $P$ of $n$ disjoint copies,
$n\ge1$, one has, for every $X\le P$,
\begin{equation}\label{eq:cutcost}
    n(1-\beta)m r(X)-H(X)
                     \le \frac{\tau-m}{4\beta}\,q^n .
\end{equation}
In particular, in ordinary notation,
the assertion holds both for subspaces
of intersections with ordinary rank and
for superspaces of sums with codimension,
using the corresponding form of
\eqref{eq:cutcostmod}.
\end{thm}

\begin{proof}
Assume $q m>0$, the other cases being immediate.
For an integer $N\ge1$ put $\Delta=\tau/N$.
Use the flag with endpoints $0,Y$, inserting
$Y_i=S(0,Y;i\Delta)$ for $1\le i\le N$.
Use $c_i=(i-1)\Delta$ on the $N+1$ intervals,
by nonnegativity and \eqref{eq:cutcoststep}.
Let $T$ take the values $c_i$ with probabilities
$b_i/q$. Then $0\le T\le\tau$, and
\[
 \begin{split}
 m q&\le H(Y_N)+\tau(q-r(Y_N))\\
    &\le \sum_{i=1}^N i\Delta b_i+\tau b_{N+1}
        \le q(\mathbb E T+\Delta).
 \end{split}
\]
In particular no bound for heights per unit
rank is required at the last endpoint.

Let $\mu=\mathbb E T$.
For $N$ large enough we have
$\mu>(1-\beta)m$. With $T_h$ independent
copies, use Lemma~\ref{lem:cutcostflag}
to bound the left side of \eqref{eq:cutcost}
divided by $q^n$ by
\begin{align*}
  \mathbb E\left(n(1-\beta)m-\sum_h T_h\right)_+
        &\le
    \frac{\mathbb E(n\mu-\sum_h T_h)^2}{4n(\mu-(1-\beta)m)}\\
        &\le\frac{\mu(\tau-\mu)}{4(\mu-(1-\beta)m)} .
\end{align*}
Indeed $(z-a)_+\le z^2/(4a)$ for $a>0$. Independence gives
$\mathbb E(n\mu-\sum_h T_h)^2=n\operatorname{Var}(T)$,
and $T^2\le\tau T$ gives $\operatorname{Var}(T)\le\mu(\tau-\mu)$.
Both $\tau-\mu$ and $\mu/(\mu-(1-\beta)m)$
are nonnegative and nonincreasing on the
relevant range. Substitute $m-\Delta$ in
place of $\mu$ and let $N$ tend to infinity.
\end{proof}

\section{A choice of scale with uniform lower bounds nearby}
\label{sec:cutrobust}

\sectionopening{In this section, we translate the arithmetic maps
and rescale the heights at the same time (Proposition~\ref{prop:cutscale}).
Theorem~\ref{th:cutrobust} then gives a uniform radius for relative
lower bounds on the height near selected translates. We use these
bounds in Proposition~\ref{prop:cutblock}.}

Lower semicontinuity at $\Theta(x)$ alone gives no radius uniform
in $x$. Following \emph{constantterm}, we minimize an upper bound
for normalized heights. We use a single limit and carry the
arithmetic data through it.

\subsection{Simultaneous translation and rescaling}\label{sec:r24_scale}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:cutscale} for arbitrary real shifts $\xi_j$. The exact scalar comparisons of the stretched system allow even $e^{\xi_j}$ tending to zero.}

Take a sequence $\xi_j\in\R$, set
$\lambda_j=e^{\xi_j}$ and use a nonprincipal
ultrafilter $\mathcal V$ on the positive
integers. Rescale heights and degrees in
copy $j$ by division by $\lambda_j$.
Use the divisors $D$ of the current system
with representatives $\lambda_jD$.
Translate the time variable in every generating
map of \S\ref{sec:cutdescent} by $\xi_j$.
We use primes on symbols to indicate objects
in the new system. In particular, write
\[
  B'(t)=[B(t+\xi_j)],\qquad
  A'(t,\sigma)=[A(t+\xi_j,\sigma)],\qquad
  \Theta'(t)=[\Theta(t+\xi_j)].
\]

\begin{prop}\label{prop:cutscale}
The new data exist in a complete ranked
system with the scalar, divisor and slope
properties used in \S\S\ref{sec:divlength},
\ref{sec:reduct} and \ref{sec:cutcost}.
The three conclusions of
Corollary~\ref{cor:cutpack} hold for them,
with the closed family generated using
\emph{all} new neutral spaces.
The injection $\Theta'$ satisfies
\eqref{eq:cutpackht}, \eqref{eq:cutpacklin}
and the estimates
\eqref{eq:cutgrowthrank}--\eqref{eq:cutgrowtherr}
with unchanged constants and support.
There is a rank preserving embedding

\begin{equation}\label{eq:cutscaleembed}
      \mathcal L\longrightarrow\mathcal L',
                   \qquad X\longmapsto [X_{\xi_j}]
\end{equation}
commuting with the two actions, site
permutations and finite scalar operations.
\end{prop}

\begin{proof}
Use the rank construction of
Theorem~\ref{th:stretchexact}, retaining
the closure of sequences with bounded
rescaled height. Here we need just the
scalar operations, the neutral matrix
units for subdivision on a site and the
permutation action. None of these
requires a lower bound on $\lambda_j$.
The permitted scalar comparisons pass
with zero error for ordered twists, which
remain ordered under multiplication by
$\lambda_j$. Arbitrary scalar matrices
over $\overline{\Q}$ are permitted there
since we already work on the stretched scale.
The proof with minimizing representatives
applies unchanged. Thus for finite $H'(U)$
one can take representatives $U_j$ with
$H(U_j)/\lambda_j\to H'(U)$ along $\mathcal V$,
and for any representatives of a retained
space
\[
          V'_D(U)=\lim_{\mathcal V}
                        \frac{V_{\lambda_j D}(U_j)}{\lambda_j}.
\]
In particular, by the scalar graph formulas
\eqref{eq:divlength} and \eqref{eq:divdist},
\begin{equation}\label{eq:cutscaleloc}
       d'_D(U,V)=\lim_{\mathcal V}d_{\lambda_jD}(U_j,V_j)
                       \qquad(D\ge0,\ \partial D>0).
\end{equation}
The same finite disjoint splittings hold. For two countable
families on disjoint supports in the limit, take the countable
union of representative supports for each family. Move its sites
outside the prescribed limit support to a fresh countable set
while fixing that support pointwise. Choose the two fresh sets
disjoint and off both prescribed supports. This gives disjoint
representatives as in Theorem~\ref{th:limmodels}. The neutral
simultaneous automorphisms there apply as well. The matrix units
have height-zero graphs at every index.

To allow also $\lambda_j<1$, observe that
\eqref{eq:limtilts} already follows from
\eqref{eq:limmajor} on $[-L_t,L_t]$ alone.
In fact to the piecewise linear right side
add
\[
             B\big((\mu-L_t)_++(-L_t-\mu)_+\big)
\]
with $B$ larger than the sum of the Lipschitz
constants of the two sides. This gives a
majorant on the whole line. Write the second
positive part as $(\mu+L_t)_+-\mu-L_t$ to
use \eqref{eq:limtilts}. The change in its right side for arity
$n$ is
\[
  B\big(H_t(-L_t)+H_t(L_t)-t(W^n)-nL_t\big)=0
\]
by \eqref{eq:tiltspread}, evaluating also at $0,W^n$.
The shorter interval scales exactly under all positive rescalings,
so the multiplication and division argument of
\S\ref{sec:allactions} works for every $\lambda_j>0$.
In the comparison of two modified degrees the rescaled divisor
norms for fixed $D$ are exactly the original norms.
Thus the proof by compact intervals at the
end of Theorem~\ref{th:stretchexact} applies.

\paragraph{Products and corners after rescaling.}
We give details at zero twists, as used in
Proposition~\ref{prop:cutprod}. Write $H'$ for the new
height. For finite-height $B\subseteq Y$ and $C\subseteq Z$
with disjoint supports for the two pairs, put
$K=B\boxtimes Z+Y\boxtimes C$. We claim
\begin{equation}\label{eq:c62_transfer}
\begin{aligned}
 r(Y\boxtimes Z)&=r(Y)r(Z),\\
 H'(Y\boxtimes Z)&=r(Z)H'(Y)+r(Y)H'(Z),\\
 H'(K)&=H'(B\boxtimes Z)+H'(Y\boxtimes C)-H'(B\boxtimes C).
\end{aligned}
\end{equation}
Indeed the rank identity passes on disjoint representatives
since the array conditions are finite intersections of
repeated conditions. This works even without the height
restriction. Using minimizing representatives for each
factor, moved as above by height preserving permutations,
the old product formula gives a finite upper bound for
the height of each product. Sums of finite-height spaces
have finite height by submodularity and nonnegativity.
The reverse height bounds require care since the product
representatives have yet to be shown minimizing.

For this purpose take modified degrees $u,t$ with zero
twists on the new system, and disjointly represented test
pairs. Use $u_j,t_j$ with the same rank coefficients
and the rescaled height at index $j$. The
unscaled modified degree corresponding to $u_j$ has
rank coefficients multiplied by $\lambda_j$ and height
term $-H$. Its maximum at shift $\lambda_j\mu$ is
$\lambda_j H_{u_j}(\mu)$, and the corresponding bound
for the second degree is $\lambda_j L_t$.
Thus a majorant with parameters $\alpha,p,c_i,a_i$ in
\eqref{eq:limmajor} on $[-L_t,L_t]$ for $u_j$ scales
to one with parameters $\lambda_j\alpha,p,c_i,\lambda_j a_i$.
Apply the shortened interval argument above in the old
system and divide \eqref{eq:limtilts} by $\lambda_j$.

For each fixed shift the maximizing spaces for $u_j$
have bounded rescaled height, since the value at zero
is zero and all the rank terms are bounded. Their class
is retained, and minimizing its height can only increase
the limiting objective. Conversely use minimizing
representatives of a maximizer for $u$. Rank intersections
with the chosen tests pass on these representatives, so
$H_{u_j}(\mu)$ converges along $\mathcal V$ to $H_u(\mu)$.
The common arity bounds the Lipschitz constants, giving
uniform convergence on compact intervals by a finite mesh.
The same reasoning applies to $t_j$. Hence a majorant for
$u$ works at index $j$ after adding to $\alpha$ the uniform
error on $[-L_t,L_t]$. This error tends to zero. Evaluate
the resulting inequality on minimizing representatives
of the target array space, which need no separation from
the tests. All ranks pass to the limit, as do the maxima
at the finitely many knots. This proves \eqref{eq:limtilts}
in the new system for these data.

To see the consequence, use the notation of
Lemma~\ref{lem:sloapprox} with $Y'=B$, $X=Z$, $X'=C$
and all three ordinary degrees equal to minus the
corresponding height. For $q>0$ use the majorant there
with knots $-b,B_0-b$, writing $B_0$ for the large
number called $B$ in that proof. Its coefficients are
$q-u_0,u_0$. The choice of $T$ followed by $A$ is
available by Lemma~\ref{lem:sloclip}, which uses only
the rank operations, supermodularity and upper
semicontinuity of degree. In \eqref{eq:limtilts} the
two knot terms are therefore bounded together by
\[
 (q-u_0)H_t(b)+u_0H_t(b-B_0)
 \le q\big((T-a)s+H+m+\epsilon\big)-\Delta s,
\]
since $B_0u_0=\Delta$. Here $H$ denotes the degree of
$X'$ in that lemma. This gives exactly its bound for
$(u*t)(U)$, with the same constant and linear terms.
The remaining array intersections and rank calculations
there apply by the rank identity just proved. For $q=0$
the first interval is a point and the corner bound is
immediate. Taking $V=K$ and letting $m$ decrease to zero
as in \eqref{eq:slouppercorner} gives the upper degree
bound for the corner. Applying it also with the zero and
full endpoints as in Theorem~\ref{th:sloproduct} gives
both product inequalities and then equality for the
corner by supermodularity. Negating degrees proves
\eqref{eq:c62_transfer}.

For a finite expression $X$ the representatives
in \eqref{eq:cutscaleembed} have height
$O_X(\lambda_j)$ by
Theorem~\ref{th:fieldaction}. They have
constant rank and a common support, since
every permutation fixing a support of $X$
pointwise also fixes its translates.
They are obtained by the shifted substitutions
on the generators and constant substitution
on the neutral coefficients. This proves the
assertions about ranks and operations on
finite expressions. For $X$ in the closure
approximate by finite expressions and use
that translation is isometric uniformly in
$j$. In particular the displayed representatives
are retained for every $X$ in the closure.
These arguments give continuity, separation of the Galois
elements and injectivity on the length line. The height bounds
on the generators
pass by minimization. Equations \eqref{eq:fieldpowers}
and \eqref{eq:cutpacklin} pass by
\eqref{eq:cutscaleloc}, with the very same
thresholds, since $e^{t+\xi_j}=\lambda_j e^t$.
There is no interchange here of the ultralimit
and the limit of infinitesimal depth.

Apply Theorem~\ref{th:fieldaction} anew to the
shifted generators and \emph{all} neutral
coefficients in the new system. Its hypotheses
on the maps and divisors were just verified.
The formula on finite expressions proves
equivariance in \eqref{eq:cutscaleembed},
then continuity handles the closure.
For the fixed family take the images of
the old decompositions $(P_g)$ at each level.
They are still in the finite family, split
the full space, are permuted in the same way
and have the requisite disjoint supports.
The corresponding $D_P$ values on the new
generators at rational times are precisely
the images of the old ones by equivariance.
The proof of Theorem~\ref{th:cutdescent}
now applies with these decompositions,
including arbitrary new neutral coefficients
by moving the decompositions off their supports. All the
indicated values are generated by $\Theta'(0)$, since
\eqref{eq:cutscaleembed} preserves the neutral matrix units and
the intersections and sums used in Theorem~\ref{th:cutpack}.
This proves the fixed-family assertion.

Finally \eqref{eq:cutgrowthrank} and
\eqref{eq:cutgrowtherr} for $\Theta$ hold
by Proposition~\ref{prop:cutclosure}.
Fix the times, support permutations and bounds
$\xi\le e^{t_k}\le R\xi$ in the new system. At index $j$ use
$t_k+\xi_j$ in the old one, so that
\[
  \lambda_j\xi\le e^{t_k+\xi_j}\le R\lambda_j\xi .
\]
The ratio $R$ and the support permutations are unchanged.
The resulting approximants have height zero at every index and
the same common support bound. They are retained and give the
two inequalities on taking rank limits.
\end{proof}

This proof also permits iteration. The same
upper and nearby lower bounds for normalized
height hold in each limit. For the latter
use \eqref{eq:trheights} on representatives
attaining the limiting height, since the
distance condition there is strict.
The arguments of \S\S\ref{sec:cutconj}
and \ref{sec:cutfiber}--\ref{sec:cutreturns}
concerning comparison over finite Galois
levels, specialization and the period
criterion can be made afresh in such a
system. In particular the congruences for
any given expression with new neutral
coefficients needed in those arguments
follow by the finite-level action proof.
There is no claim that the laws at
infinitesimal depth of a given space agree
before and after rescaling.
\subsection{A compact family of scalar functions}\label{sec:r24_compact}
\sectionopening{In this subsection, we choose a single sequence of shifts for Theorem~\ref{th:cutrobust}. The constants $L,\delta$ may depend on $\gamma$, whereas this sequence is chosen before $\gamma$.}

\begin{thm}\label{th:cutrobust}
One can choose a sequence $\xi_j\to+\infty$
in Proposition~\ref{prop:cutscale} so that,
for every $0<\gamma<1$, there are $L<\infty$
and $\delta>0$ with the following property.
For each $y\in\R$ there is $x$ with
$|x-y|\le L$ and
\begin{equation}\label{eq:cutrobust}
 \operatorname{dist}(X,\Theta'(x))\le\delta
              \quad\Longrightarrow\quad
             H'(X)\ge(1-\gamma)H'(\Theta'(x)).
\end{equation}
\end{thm}

\begin{proof}
Use the constants $a>0$, $C<\infty$ in
\eqref{eq:trheights} and \eqref{eq:cutpackht}
for $\Theta$. For integers $m\ge1$ put
\[
       f_m(t)=\inf_X
             \big\{e^{-t}H(X)+m\operatorname{dist}(X,\Theta(t))\big\}.
\]
Then $a\le f_m(t)\le C$ by distinguishing
distances less than $a$ from all others.
These functions increase with $m$. For
fixed $m$ they are uniformly continuous.
Indeed for a competitor within one of the infimum at $t$, its
normalized height is at most $C+1$. Evaluating the same competitor
at $t+s$ increases the expression in braces by at most
\[
        (C+1)|e^{-s}-1|
             +m\operatorname{dist}(\Theta(s),\Theta(0)).
\]
Use also the reverse comparison.

Consider the set of limits $(g_m)_m$ of
$(f_m(\,\cdot+\xi_j))_m$ along sequences
$\xi_j\to+\infty$, in locally uniform
convergence for every $m$. This set is
nonempty and sequentially compact. Indeed
pass to a subsequence at all rational
arguments for all $m$, then use the common
modulus of continuity for each $m$ and
finite nets on compact intervals. A limit
of such limits is again obtained from
translates, by approximation on $[-j,j]$
in the first $j$ functions to error $1/j$
using a shift at least $j$.
The set is invariant by each fixed real
translation. Choose a member minimizing
\[
                       c=\sup_{m,t}g_m(t).
\]
Such a member exists by sequential compactness
applied to a minimizing sequence, since
each value in the limit is bounded by the
limiting supremum bound. In particular
$c\ge a>0$.

For each $0<\gamma<1$ there is an integer $n\ge1$ with
\[
   \forall y\in\R\ \ \exists x\in[y-n,y+n]:\quad
                       g_n(x)>(1-\gamma/2)c.
\]
Otherwise for each $n$ choose $y_n$ such that
$g_n(y_n+t)\le(1-\gamma/2)c$ for $|t|\le n$.
Pass to a subsequential limit of the translated families.
For each fixed $m,t$ we eventually have $n\ge m$ and $n\ge |t|$,
so $g_m(y_n+t)\le g_n(y_n+t)\le(1-\gamma/2)c$.
The supremum for the limiting family is therefore strictly
less than $c$, contradicting minimality.

Use shifts realizing the chosen member in
Proposition~\ref{prop:cutscale}.
For any fixed $X$ of finite limiting height,
use representatives attaining that height
in the inequality defining $f_m(t+\xi_j)$.
It follows that
\[
          e^{-t}H'(X)+m\operatorname{dist}(X,\Theta'(t))
                           \ge g_m(t).
\]
Moreover
\[
                   e^{-t}H'(\Theta'(t))=\sup_m g_m(t).
\]
Indeed the preceding inequality gives one
direction. Conversely, for fixed $m$ take competitors at $t+\xi_j$
with error at most $1/j$. Their rescaled heights are bounded by
$e^t(C+1)$, so their class $X_m$ is retained. It satisfies
\[
  \operatorname{dist}(X_m,\Theta'(t))\le(C+1)/m,\qquad
  e^{-t}H'(X_m)\le g_m(t).
\]
Let $m\to\infty$ and use lower semicontinuity.
At $x$ as above, put $\delta=\gamma c/(2n)$. If
$\operatorname{dist}(X,\Theta'(x))\le\delta$, then
\[
 e^{-x}H'(X)\ge g_n(x)-n\delta\ge(1-\gamma)c
                    \ge(1-\gamma)e^{-x}H'(\Theta'(x)).
\]
This proves \eqref{eq:cutrobust} with $L=n$.
\end{proof}

\section{Subspaces with controlled height on two sides}
\label{sec:cutblock}

\sectionopening{In this section, we bound the height on both sides
of a subspace $I$. Lemma~\ref{lem:cutblocksum} treats a sum of
copies on disjoint supports. In Proposition~\ref{prop:cutblock}
we choose the translate and the number of copies so that the
bounds hold at a prescribed scale. We use the proposition in
\S\S\ref{sec:cuthull} and~\ref{sec:cutstage}.}

From now on fix the system of Theorem~\ref{th:cutrobust} and
omit the primes from its notation.
Write $q(X)=1-r(X)$ in arity one and use
ordinary order for the notation $S(A,B;t)$.
Say that $I$ has upper quotient slope at most
$b$ if
\begin{equation}\label{eq:cutquot}
               H(Z)\ge H(I)-b(r(Z)-r(I))
                                      \qquad (Z\supseteq I).
\end{equation}
If $I_1,I_2$ have disjoint supports and
bounds $b_1,b_2$, their sum has bound
$b_1+b_2$, by the corner case of
Theorem~\ref{th:sloproduct} with both upper
endpoints equal to $W$. We will build
subspaces $I$ with this upper bound and
a lower estimate for $H(X)$ inside $I$.
The parameters below are chosen as in the
construction of \emph{constantterm}.

\begin{lem}\label{lem:cutblocksum}
Suppose $A$ has finite positive height,
$0<\gamma\le1/4$, $k\gamma\ge1$ for an
integer $k$, $q(A)>0$, and put
\[
         b=\frac{q(A)}k,\qquad \sigma=\frac{H(A)}b.
\]
Suppose for every $X$ one has
\begin{equation}\label{eq:cutblockpen}
       (1-\gamma)H(A)\le
           H(X)+\gamma^2\sigma\operatorname{dist}(X,A).
\end{equation}
Let $J$ be the sum of $k$ disjointly supported
copies of $A$. Then $q(J)=q(A)^k$,
$H(J)=\sigma q(J)$, and for every $X$,
\begin{equation}\label{eq:cutblocksum}
    \sigma q(X+J)-7\gamma\sigma q(J)
          \le H(X)+2\gamma\sigma\operatorname{exc}(J,X).
\end{equation}
\end{lem}

\begin{proof}
The equalities are the reversed product
formulas in \S\ref{sec:cutcost}. Put
$Y=S(0,A;2\gamma\sigma)$ and
$\Delta=r(A)-r(Y)$. By maximality,
\[
      H(Y)\le H(A)-2\gamma\sigma\Delta .
\]
Combine with \eqref{eq:cutblockpen} at $Y$
to get $\gamma(2-\gamma)\sigma\Delta\le\gamma H(A)$,
hence $(2-\gamma)\Delta\le b$. Thus
$q(Y)=q(A)+\Delta\le(1+1/k)q(A)$.
Write $J'$ for the sum of the corresponding copies of $Y$.
Then $J'\subseteq J$ and $q(J')=q(Y)^k\le3q(J)$
since $(1+1/k)^k\le e<3$.

For $Z\supseteq Y$ the triangle inequality
through $Y$ gives
\begin{align*}
 H(Z)+\gamma^2\sigma\big(q(Y)-q(Z)\big)
        &\ge (1-\gamma)\sigma b-\gamma^2\sigma\Delta\\
        &\ge (1-3\gamma)\frac{\sigma}k q(Y).
\end{align*}
Indeed $\Delta\le b$, $q(Y)\le(1+\gamma)kb$ and
$1-\gamma-\gamma^2\ge(1-3\gamma)(1+\gamma)$.
This is \eqref{eq:cutcostmod} in reversed
order with $m=(1-3\gamma)\sigma/k$ and
$\tau=\gamma^2\sigma$, including $m\le\tau$
by taking $Z=W$. By Theorem~\ref{th:cutcost}
with $\beta=\gamma$,
\[
         H(X+J')\ge (1-4\gamma)\sigma q(X+J')
                                      -\gamma\sigma q(J').
\]
Here $(1-\gamma)(1-3\gamma)\ge1-4\gamma$ and
$(\tau-m)/(4\gamma)\le\gamma\sigma/4$.

If $H(X)=\infty$ the conclusion is automatic. Assume it is finite.
For any $T$ and each copy $Y_i$,
\[
    H(T+Y_i)-H(T)\le H(Y_i)-H(T\cap Y_i)
        \le 2\gamma\sigma\big(r(T+Y_i)-r(T)\big)
\]
when $H(T)$ is finite, by submodularity
and \eqref{eq:cutcoststep}. Add the copies
one at a time starting with $X$. We get
\[
    H(X+J')\le H(X)+2\gamma\sigma\operatorname{exc}(J',X).
\]
Since $q(X+J')\ge q(X+J)$ and
$\operatorname{exc}(J',X)\le\operatorname{exc}(J,X)$, the two
bounds leave an error at most
\[
       4\gamma\sigma q(X+J)+\gamma\sigma q(J')
             \le 7\gamma\sigma q(J).
\]
This proves \eqref{eq:cutblocksum}.
\end{proof}

\begin{prop}\label{prop:cutblock}
Fix $0<\eta\le1/2$, $Q>0$, and
$q=q(\Theta(0))\in(0,1)$. There is $L<\infty$
such that for every $s>0$ we can choose
$x\in\R$ and an integer $1\le k\le L$
with $|x-\log s|\le L$, as follows.
Take any $k$ copies of $A=\Theta(x)$ on
disjoint copies of the common support
in \eqref{eq:cutgrowthrank}. Put
\[
    J=\sum_{i=1}^k A_i,\qquad
    I=S(J,W;-Qs),\qquad D=(1-\eta)Qs\,q^k.
\]
Then $I$ has upper quotient slope at most
$Qs$ and
\begin{align}
       0<D&\le\eta s,\qquad H(I)\le2D,
                                  \label{eq:cutblockht}\\
       D&\le H(X)+\frac{\eta^3 s}{8}\big(r(I)-r(X)\big)
                          \qquad(X\subseteq I).
                                  \label{eq:cutblockinside}
\end{align}

For the intersection $P$ of $n$ disjoint
copies of $I$, including $P=W$ if $n=0$,
one has
\begin{equation}\label{eq:cutblockrank}
          nD\le2s\quad\Longrightarrow\quad
                   r(S(0,P;nD-\eta s))\le\eta/4 .
\end{equation}
The three estimates hold with any larger
$\eta\le1/2$ on their right sides and in
the step parameter, keeping $D$ fixed.
\end{prop}

\begin{proof}
Choose $0<\gamma\le1/4$ so small that
$112\gamma\le\eta^2$, $16\gamma Q\le\eta^3$.
Use the constants $L_0,\delta$ in
Theorem~\ref{th:cutrobust} for $\gamma$.
Choose $k_0\ge1$ so that whenever $k\ge k_0$,
\[
         k\gamma\ge1,\quad \gamma^2 k\delta\ge1,\quad
         k\eta\ge5,\quad Q q^k\le\eta .
\]
Write $c=Qq/(1+\eta/4)$. Apply Theorem~\ref{th:cutrobust}
with $y=\log(cs/(Ck_0))-L_0$. It gives $x$ in
\[
    [\,\log(cs/(C k_0))-2L_0,\ \log(cs/(C k_0))\,],
\]
where $a e^t\le H(\Theta(t))\le C e^t$ as
before. With $h=H(A)$ and $k=\lfloor cs/h\rfloor$
we have
\[
   \frac{acs}{Ck_0}e^{-2L_0}\le h\le\frac{cs}{k_0},
       \qquad k_0\le k\le C k_0 e^{2L_0}/a .
\]
Thus a single $L$ bounds both $|x-\log s|$ and $k$ independently
of $s$ and of the placement of the copies. For $\sigma=kh/q$ we have
\[
         (1+\eta/4)\sigma\le Qs\le(1+\eta/2)\sigma,
\]
since $k\le cs/h<k+1$ and
$(1+\eta/4)(1+1/k)\le1+\eta/2$ by $k\eta\ge5$, $\eta\le1/2$.

Inequality \eqref{eq:cutblockpen} holds by
\eqref{eq:cutrobust} for distances at most
$\delta$, and elsewhere by
$\gamma^2\sigma\delta\ge h$. Thus
Lemma~\ref{lem:cutblocksum} applies.
Maximality in the definition of $I$ gives
\eqref{eq:cutquot} with $b=Qs$ and, writing
$\Delta=r(I)-r(J)$, gives
\[
       H(I)\le \sigma q^k-Qs\Delta .
\]
Combining this with \eqref{eq:cutblocksum}
at $X=I$ gives
\[
       (Qs-\sigma)\Delta\le7\gamma\sigma q^k,
            \qquad \Delta\le\frac{28\gamma}\eta q^k
                                         \le\frac\eta4 q^k .
\]
We have \eqref{eq:cutblockht} since
$Qq^k\le\eta$ and $\sigma q^k\le2D$.
For $X\subseteq I$ use $X+J\subseteq I$
and $\operatorname{exc}(J,X)\le r(I)-r(X)$.
The sum estimate now gives
\[
    H(X)+2\gamma\sigma(r(I)-r(X))
        \ge (1-\eta/4-7\gamma)\sigma q^k\ge D .
\]
Indeed $(1-\eta)(1+\eta/2)\le1-\eta/4-7\gamma$.
Since $2\gamma\sigma\le\eta^3s/8$, this
proves \eqref{eq:cutblockinside}.

For \eqref{eq:cutblockrank} use
Theorem~\ref{th:cutcost} in ordinary order
with $Y=I$, $m=D$, $\tau=\eta^3s/8$,
$\beta=\eta/4$. The premise holds by
\eqref{eq:cutblockinside}, even with $D$
in place of $D r(I)$, and taking $X=0$
shows $D\le\tau$. The step $V=S(0,P;nD-\eta s)$
satisfies $H(V)\le(nD-\eta s)r(V)$.
Thus for $n\ge1$ with $nD\le2s$,
\[
       \frac{\eta s}{2}r(V)
         \le n(1-\eta/4)D r(V)-H(V)\le\frac{\eta^2s}8.
\]
For $n=0$ the step is zero by nonnegativity
of height. Increasing $\eta$ while fixing $D$ enlarges the
right sides of \eqref{eq:cutblockht} and \eqref{eq:cutblockinside}
and decreases the parameter of $S$ in \eqref{eq:cutblockrank}.
The latter rank therefore cannot increase.
\end{proof}

\section{Neutral approximations with weighted excess}
\label{sec:cuthull}

\sectionopening{In this section, we minimize a weighted sum of
codimension and excess over neutral subspaces (Lemma~\ref{lem:cuthull}).
Lemma~\ref{lem:cuthulldis} treats disjoint supports and
Lemma~\ref{lem:cuthullgap} separates two ranges of slopes.
We combine these results in Proposition~\ref{prop:cuthull} for
use in Theorem~\ref{th:cutstage}.}

For arity $k$ write $q(X)=k-r(X)$, as in
\S\ref{sec:cutreturns}. For $a\ge0$ define
\begin{equation}\label{eq:cuthull}
    h_a(R)=\inf_{K\ \mathrm{neutral}}
                   \{q(K)+a\,\operatorname{exc}(K,R)\}.
\end{equation}
Choosing the largest minimizers at the same weight $a$ gives
the inclusions needed for interpolation.

\begin{lem}\label{lem:cuthull}
There is a largest neutral minimizer
$K_a(R)$. It is increasing under inclusion
of $R$ for fixed $a$, equivariant for site
permutations and supported on every support
of $R$. The value $h_a$ is nonnegative,
increasing in $a$, decreasing under inclusion
of $R$, invariant under permutations and
submodular in $R$.
\end{lem}
\begin{proof}
Denote the expression in braces by $c(K,R)$.
The function $r(K\cap R)$ is supermodular
on pairs, since
\[
       (K\cap R)+(L\cap T)\subseteq(K+L)\cap(R+T)
\]
and the intersection of the two summands is
$(K\cap L)\cap(R\cap T)$. Thus $c$ is
submodular on pairs. It is continuous, and
the neutral family is closed under sums,
intersections and rank limits. The argument
of Proposition~\ref{prop:cutapprox} applied to
$-c$ gives the largest minimizer. Take the largest minimizers
$K,L$ at $R,T$, respectively. Then
\[
 \begin{aligned}
 h_a(R+T)+h_a(R\cap T)
  &\le c(K+L,R+T)+c(K\cap L,R\cap T)\\
  &\le c(K,R)+c(L,T)=h_a(R)+h_a(T).
 \end{aligned}
\]
If $R\subseteq T$ both inequalities are equalities, so $K+L$
minimizes at $T$ and $K\subseteq L$. Equivariance and the support
assertion follow by uniqueness. The remaining claims follow
directly from \eqref{eq:cuthull}.
\end{proof}

\begin{lem}\label{lem:cuthulldis}
For $R\subseteq W$, $Y\subseteq W^k$ on
disjoint supports,
\begin{equation}\label{eq:cuthullsplit}
    h_a(R^k+Y)\ge
         \max\{q(R)h_a(Y),\, q(Y)h_a(R)\}.
\end{equation}
\end{lem}
\begin{proof}
For the first bound fix the support of $Y$,
and make $m$ copies $R_i$ of $R$ on disjoint
sets off this support, by permutations fixing
it pointwise. Use the corresponding copies
of a neutral minimizer $K$ for $R^k+Y$.
Apply the successive sums and intersections of
Lemma~\ref{lem:cutinterval} separately to these copies and to
the spaces $R_i^k+Y$. Write $K_j$ and $Z_j$ for the decreasing
chains obtained from the copies of $K$ and of $R$, respectively.
Submodularity of $c$ on pairs shows that the sum of its values
cannot increase. The chain for $R_i^k+Y$ consists of
$Z_j^k+Y$. Indeed addition of $Y$ preserves
intersections on the disjoint support, by
inclusion, modularity and
$r(Z^k+Y)=r(Y)+q(Y)r(Z)$.

If $r(R)<1$, fix $0<\delta<1-r(R)$.
For $j>m(r(R)+\delta)$ we have
$r(Z_j)\le1/(4m\delta^2)$ by the binomial
variance bound. Since $\operatorname{exc}(Z_j^k+Y,Y)\le k r(Z_j)$,
at each such position we have
\[
   c(K_j,Z_j^k+Y)\ge h_a(Y)-a k/(4m\delta^2)
\]
by the excess triangle inequality. Use
nonnegativity elsewhere, divide by $m$,
let $m$ tend to infinity and $\delta$ to
zero. This proves the first bound, which
is trivial for $r(R)=1$.

For the other bound suppose $k>0$. On
a site off all three supports of $R,Y,K$,
use the matrix units and neutral isomorphism
$Q_1^k\to W$ of the proof of
Theorem~\ref{th:cutrecover}. Restriction
to $Q_1^k$ followed by this isomorphism
preserves sums and intersections of the spaces considered here
and divides their ranks by $k$. Indeed
the rank division holds by disjointness
on all the intermediate spaces, giving
preservation of sums by inclusion and
modularity. It takes $R^k$ to $R$ since
the matrix units preserve $R$. It takes
$K$ to a neutral space and $Y$ to a space
$\widehat Y$ supported off $R$. Therefore
\[
  h_a(R^k+Y)/k\ \ge\ h_a(R+\widehat Y)
       \ \ge\ q(\widehat Y)h_a(R)=q(Y)h_a(R)/k
\]
by the first bound in arity one. For $k=0$
there is nothing to prove.
\end{proof}

\subsection{Removing a range of slopes}\label{sec:r24_slope}
\sectionopening{In this subsection, we compare the minima for $R^k+Y'$ and $R^k+Y$ under the slope condition \eqref{eq:cuthullgap}. Lemma~\ref{lem:cuthullgap} gives the change of weight needed in Proposition~\ref{prop:cuthull}.}

Suppose $R\subseteq W$ and $Y'\subseteq
Y\subseteq W^k$ have finite heights, with
$R$ supported off $Y',Y$. Use
\eqref{eq:cutquot} also in higher arity.
Let $s,b\ge0$ be upper quotient slope bounds
for $R,Y$ respectively, and suppose for a
number $d>0$ that
\begin{equation}\label{eq:cuthullgap}
    H(V)-H(Y')\ge(s+d)\big(r(V)-r(Y')\big)
                            \quad(Y'\subseteq V\subseteq Y).
\end{equation}

\begin{lem}\label{lem:cuthullgap}
For every neutral $K\subseteq W^k$,
\[
    d\,\operatorname{exc}(K,R^k+Y')
       \le(d+s+b)\operatorname{exc}(K,R^k+Y).
\]
Consequently
\[
       h_a(R^k+Y')\le h_{(1+(s+b)/d)a}(R^k+Y).
\]
\end{lem}

\begin{proof}
Put $T'=R^k+Y'$, $T=R^k+Y$ and
$C=T'\cap Y=Y'+(R^k\cap Y)$. In the
product of the intervals $[R,W]$, $[Y',Y]$
the corner is $C$. By
Theorem~\ref{th:sloproduct} and the hypotheses,
\[
    H(Z)-H(C)\ge d(r(Z)-r(C))\qquad (C\subseteq Z\subseteq Y),
\]
since the two upper bounds on the degree
increments per rank are $s$ and $-s-d$.
Also
\[
              H(C)+H(T)=H(T')+H(Y).
\]
Indeed the corner identity gives
$H(C)=H(Y')+H(R^k\cap Y)-H(R^k\cap Y')$.
Use $H(R^k+U)+H(R^k\cap U)=H(R^k)+H(U)$
for $U=Y,Y'$, the corner identity for
$[R,W]$ and $[U,W^k]$.
For $T'\subseteq V\subseteq T$ use
$V+Y=T$ and submodularity to get
\[
  H(V)-H(T')\ge H(V\cap Y)-H(C)\ge d(r(V)-r(T')).
\]
On $[T,W^k]$ the corresponding lower bound
from $T$ is $-(s+b)$ times the rank increment,
again by the product slope theorem.

A lower bound of this form on any interval
$[A,B]$ passes to the height difference
$H(B\cap K)-H(A\cap K)$ for finite-height
$K$. In fact this difference is at least
$H(A+(B\cap K))-H(A)$ by submodularity,
and the rank differences are equal.
Thus here
\[
 \begin{split}
    d\big(r(T\cap K)-r(T'\cap K)\big)
     &\le H(T\cap K)-H(T'\cap K)\\
     &\le H(T\cap K)\le(s+b)\operatorname{exc}(K,T)
 \end{split}
\]
using $H(K)=0$ at the last step. The rank difference on the
left is $\operatorname{exc}(K,T')-\operatorname{exc}(K,T)$.
Rearrange and use \eqref{eq:cuthull}.
\end{proof}

\begin{prop}\label{prop:cuthull}
Let $I,D,Q,\eta,s$ satisfy
\eqref{eq:cutblockht} and \eqref{eq:cutblockrank}
with upper quotient slope at most $Qs$ for
$I$, where $s,Q>0$, $0<\eta\le1/5$.
For $R\subseteq W$ of finite height supported
off $I$ and of upper quotient slope at most
$s$, we have, for all $a\ge0$,
\begin{equation}\label{eq:cuthullblock}
     \frac Ds h_a(R)\le(1+5\eta)\,h_{Na}(R+I),
                 \qquad N=\frac{\eta+1+Q}\eta .
\end{equation}
\end{prop}
\begin{proof}
Set $n=\lceil(1+2\eta)s/D\rceil$.
Since $D\le\eta s$, we have
$(1+2\eta)s\le nD\le(1+3\eta)s\le2s$.
Form $Y$ by intersecting $n$ copies $I_i$ of $I$ obtained
by permutations fixing a support of $R$ pointwise, with the
copies on pairwise disjoint supports off $R$. Since
$R+Y=\bigcap_i(R+I_i)$ by the disjoint rank
formula, submodularity and nonnegativity give
\[
              h_{Na}(R+Y)\le n h_{Na}(R+I).
\]

Also $Y$ has upper quotient slope at most
$Qs$. Indeed if $U,V$ have a common bound
$b$, for $Z\supseteq U\cap V$ write
\[
 H(Z)-H(U\cap V)\ge H(Z+U)-H(U)
                          +H(Z\cap U)-H(U\cap V).
\]
The second difference has the desired
bound by applying the bound for $V$ to
$V+(Z\cap U)$ and using submodularity.
The two rank increments add as required.

Take $Y'=S(0,Y;nD-\eta s)$.
Then $r(Y')\le\eta/4$ by \eqref{eq:cutblockrank},
and $nD-\eta s\ge s+\eta s$ gives
\eqref{eq:cuthullgap} with $d=\eta s$.
The maximizer $Y'$ is supported off $R$ by uniqueness.
Apply Lemmas~\ref{lem:cuthulldis} and~\ref{lem:cuthullgap}
with $b=Qs$ and $1+(s+b)/d=N$ to obtain
\[
    (1-\eta/4)h_a(R)\le h_a(R+Y')
                          \le h_{Na}(R+Y)\le n h_{Na}(R+I).
\]
Multiply by $D/s$ and use
$(1+3\eta)/(1-\eta/4)\le1+5\eta$.
\end{proof}

\section{A common scale for a finite family}
\label{sec:cutstage}

\sectionopening{In this section, we prove the simultaneous
approximation theorem used in \S\ref{sec:cutvalues}.
Lemma~\ref{lem:cutslow} selects a scale at which one estimate
controls the whole family. Theorem~\ref{th:cutstage} then gives
the bounds for each of its subfamilies.}

We retain the choice of Theorem~\ref{th:cutrobust} and the
hypotheses of Proposition~\ref{prop:cutscale}, including
Hypothesis~\ref{hyp:bitprice} for the ambient system.
We first bound the number of factors at any scale. The exponential
rate in \eqref{eq:cutgrowtherr} can then be chosen to dominate
the prescribed geometric increase in the coefficient of excess.

Use $q=1-r(\Theta(0))$ and the support $S$
of \eqref{eq:cutgrowthrank} for $\Theta$.
Here $0<q<1$ since the translates have equal rank and $\Theta$
is injective. Write $H(\Theta(t))\le C e^t$ and use $h_a$ as in
\eqref{eq:cuthull}.

\begin{lem}\label{lem:cutslow}
Fix $G>1$, $w\ge0$, a positive integer $l$,
and $\sigma_i=\sigma_0 G^i$ for $i\ge0$,
$\sigma_0>0$. Suppose $T_i\subseteq W$
are of finite height with upper quotient
slopes at most $(G-1)\sigma_i$. For each
$i$ suppose $T_i$ is supported on the union
of $l_i$ permuted copies of $S$, $1\le l_i\le l$,
all copies for all $i$ pairwise disjoint.
Suppose on each such copy $T_i$ contains
the corresponding permuted $\Theta(t)$
for some $|t-\log\sigma_i|\le w$.
Put $R_i=\sum_{j<i}T_j$. For every $B\ge1$
and $\theta>1$ there exists $i\ge0$ with
\[
 h_{B^i}(R_i)>0,\qquad
 h_{B^{i+1}}(R_i+T_i)\le
                   \theta G q^{l_i} h_{B^i}(R_i).
\]
Moreover $R_i$ has upper quotient slope
at most $\sigma_i$.
\end{lem}

\begin{proof}
The bounds for disjoint sums in
\S\ref{sec:cutblock} give the slope
bound, since $\sum_{j<i}(G-1)\sigma_j
=\sigma_i-\sigma_0$. Put $p_i=\sum_{j<i}l_j$.
We have $h_1(0)=1$ since $q(K)+\operatorname{exc}(K,0)=1$
for every neutral $K\subseteq W$. If the assertion failed,
$R_{i+1}=R_i+T_i$ would give by induction
\[
        h_{B^i}(R_i)\ge (\theta G)^i q^{p_i}>0
                                  \quad(i\ge0).
\]
Choose $\delta>0$ so small that
$e^{l\delta}<\theta$ and $B\le e^{1/\delta}$.
For $i>0$ apply \eqref{eq:cutgrowthrank}
and \eqref{eq:cutgrowtherr} to the $p_i$
positions used before $i$. Their exponential
lengths lie between $\sigma_0e^{-w}$ and
$\sigma_i e^w$. Since $R_i$ contains their
sum, the neutral approximant gives
\[
 h_{B^i}(R_i)\le
      \left(C_\delta e^{2w}G^i e^{\delta p_i}
                     +B^i e^{-p_i/\delta}\right)q^{p_i}.
\]
Since $i\le p_i\le il$, division by $G^i q^{p_i}$ would give
\[
 \theta^i\le C_\delta e^{2w} e^{il\delta}
              +G^{-i}(Be^{-1/\delta})^i .
\]
Dividing by $\theta^i$ and letting $i\to\infty$ gives a contradiction.
\end{proof}

\subsection{Simultaneous estimates at the selected scale}\label{sec:r24_selected}
\sectionopening{In this subsection, we choose the coefficients in Theorem~\ref{th:cutstage} before applying Lemma~\ref{lem:cutslow}. The use of a common coefficient for all the final minimizers ensures their required inclusions.}

\begin{thm}\label{th:cutstage}
Let $m\ge1$ be an integer, $0<\epsilon\le1$,
$s\ge m+1$, and $z_1,\ldots,z_n\in\R$ a
finite sequence, possibly empty. There exist
$c,D,M,u,a>0$ with $c$ as large as desired,
\[
                       D\le\epsilon,\quad
                       s/D\le M,\quad M\ge1 ,
\]
and finite-height subspaces $R,I_1,I_2,\ldots$
of $W$ on pairwise disjoint countable sets
of sites with union $S_*$. For any $i,v\ge1$ there is a site
permutation fixing the set for $R$ pointwise and sending $I_i$
and its set of sites to $I_v$ and its set of sites, respectively.
We have
the following conclusions.
\begin{enumerate}
\item The upper quotient slope bounds are
$cs$ for $R$ and $cM$ for the $I_i$, and
$H(I_i)\le2cD$. For an intersection $Y$
of any $j$ distinct $I_i$, $jD\le2s$,
\begin{equation}\label{eq:cutstageblock}
            s\,r\big(S(0,Y;c(jD-\epsilon))\big)
                                        \le\epsilon .
\end{equation}
\item There are neutral $K_0\subseteq K_i\ne W$
for all $i\ge1$, on $S_*$, with
\begin{align}
 q(K_0)&\le u(s+\epsilon),&
         q(K_i)&\le uD(1+\epsilon/s),\label{eq:cutstageupper}\\
 h_a(R)&\ge us,&
         h_a(R+I_i)&\ge uD(1-\epsilon).\label{eq:cutstagelower}
\end{align}
In addition
\begin{equation}\label{eq:cutstageloss}
    M^m a\,\operatorname{exc}(K_0,R)\le u,\qquad
    M^m a\,\operatorname{exc}(K_i,R+I_i)\le u .
\end{equation}
\item For each $z_j$ take $A$ any permuted
copy of $\Theta(\log c+z_j)$ supported off
$S_*$. There is $Y\supseteq A$ supported
on every support of $A$, with
\[
       H(Y)\le H(A),\qquad r(Y)-r(A)\le\epsilon .
\]
For each $i\ge1$ there is a neutral $X\supseteq
K_i$ with
\begin{equation}\label{eq:cutstageres}
  q(X)\le uD(q+\epsilon),\qquad
   M^m a\,\operatorname{exc}(X,R+I_i+Y)\le u.
\end{equation}
\end{enumerate}
\end{thm}

\begin{proof}
Choose $0<\eta\le1/8$ with $8\eta s\le\epsilon$,
and then $0<\zeta\le\eta$ so small that
\[
                  (1+\zeta)^2\le(1+\eta)(1-\zeta)^{n+1}.
\]
Choose $t\ge1$ large enough that for every
$j$,
\[
        |z_j-\log s|\le t,\qquad
                     C e^{z_j}/s\le t\zeta q.
\]
Set $Q=(1+nt)/\zeta$, $G=(1+\zeta)Q$.
In particular $G-1=Q+nt$.

At a scale $\sigma>0$ use
Proposition~\ref{prop:cutblock} with
$\zeta,Q,\sigma$ for $\eta,Q,s$. It gives
an integer $1\le k=k(\sigma)\le L$, with $L$
fixed, a space $I$ of upper quotient
slope at most $Q\sigma$ containing $k$
copies of $\Theta(x)$, $|x-\log\sigma|\le L$,
and parameter $(1-\zeta)Q\sigma q^k$.
Use $n$ more copies of $S$, all supports
pairwise disjoint, and on these put
\[
   A_j=\text{the copy of }\Theta(\log(\sigma/s)+z_j),
      \qquad Y_j=S(A_j,W;-t\sigma).
\]
Comparison with $A_j$ in the definition of $S(A_j,W;-t\sigma)$
gives
\[
    H(Y_j)+t\sigma(r(Y_j)-r(A_j))
         \le H(A_j)\le t\sigma\zeta q .
\]
Thus $r(Y_j)-r(A_j)\le\zeta q$, so $q(Y_j)\ge(1-\zeta)q$.
By \eqref{eq:cutcoststep} the upper quotient slope of $Y_j$ is
at most $t\sigma$. The sum $T=I+\sum_jY_j$ therefore has bound
$(G-1)\sigma$. It uses $k+n$ copies of $S$
and contains on each one a translate at
time within $L+t$ of $\log\sigma$.

Choose
\[
  M\ge\max\left(1,Qs,\frac1{(1-\zeta)Q q^L}\right),
       \qquad N=\frac{\eta+1+Q}\eta,\qquad B=2sM^m N^2 .
\]
All these constants are independent of $\sigma$. Use
$\sigma_i=\sigma_0 G^i$ with $\sigma_0$ arbitrarily large,
choosing fresh disjoint copies of $S$ at each step. Apply
Lemma~\ref{lem:cutslow} with $\theta=1+\zeta$, $w=L+t$ and
$l=\lceil L\rceil+n$. At the resulting index $i$ retain the
corresponding $I,k,Y_j$ and put
\[
 \begin{gathered}
     R=R_i,\quad c=\sigma_i/s,\quad
     D=(1-\zeta)Qs q^k,\quad \Lambda=B^i,\\
     u=h_\Lambda(R)/s,\quad a=N\Lambda,\quad
                       P=B\Lambda/N=2sM^m a.
 \end{gathered}
\]
We have $u>0$ by the choice of $i$ and $c\ge\sigma_0/s$.
By \eqref{eq:cutblockht}, $0<cD\le\zeta\sigma_i$, hence
$D\le\zeta s\le\epsilon$. Since $k\le L$, we have
$s/D\le 1/((1-\zeta)Qq^L)\le M$. The upper quotient slope bound
for $R$ is $\sigma_i=cs$ and that for $I$
is $cQs\le cM$. Its height is at most $2cD$.
Take infinitely many copies $I_v$ of $I$
on fresh disjoint sets off $R$ by permutations
fixing its supporting set, using $I_1=I$.
Here and below the sites chosen for each
$I_v$ include the $k$ copies of $S$ used
to construct it, and no sites used for
the $Y_j$. For $Y$ an intersection of $j$
of the $I_v$ with $jD\le2s$, use
\eqref{eq:cutblockrank} at the parameters
$cD,cs,\zeta$. The rank at $c(jD-\zeta s)$ is at most
$\zeta/4$. Since $\zeta s\le\epsilon$, monotonicity of
$S(0,Y;\cdot)$ and $s\zeta/4\le\epsilon$ prove
\eqref{eq:cutstageblock}.

For each subset $J\subseteq\{1,\ldots,n\}$
put $U_J=R+I+\sum_{j\in J}Y_j$.
At our chosen scale Lemma~\ref{lem:cutslow}
gives $h_{NP}(U_{\{1,\ldots,n\}})\le
(1+\zeta)^2 Q q^{k+n}us$ since $NP=B^{i+1}$.
For $j\notin J$, \eqref{eq:cuthullsplit} gives
\[
 h_{NP}(U_{J\cup\{j\}})\ge q(Y_j) h_{NP}(U_J)
                         \ge (1-\zeta)q h_{NP}(U_J).
\]
Remove the $n-|J|$ indices outside $J$ in turn and use
$D=(1-\zeta)Qs q^k$. We obtain
\begin{equation}\label{eq:cutstageall}
  h_{NP}(U_J)\le
       \frac{(1+\zeta)^2}{(1-\zeta)^{n-|J|+1}}
                        uD q^{|J|}\le(1+\eta)uD q^{|J|}.
\end{equation}
We can use Proposition~\ref{prop:cuthull} with $\eta,cs,cD$.
Indeed \eqref{eq:cutblockht} holds with the smaller $\zeta$,
and \eqref{eq:cutblockrank} still holds with $\eta$ because the
argument of $S$ decreases and the upper bound increases.
At coefficients $\Lambda$ and $P$ we get
\begin{align*}
   h_a(R+I)&\ge uD/(1+5\eta),\\
   h_P(R)&\le (s/D)(1+5\eta)h_{NP}(R+I)
              \le (1+5\eta)(1+\eta)us
              <(1+8\eta)us .
\end{align*}
Also $h_a(R)\ge h_\Lambda(R)=us$.

Take the largest minimizers for the same coefficient $P$,
\[
  K_0=K_P(R),\qquad K_v=K_P(R+I_v),\qquad
                           X_j=K_P(U_{\{j\}}).
\]
Lemma~\ref{lem:cuthull} gives $K_0\subseteq K_v$ and
$K_1\subseteq X_j$. The codimensions are bounded by the respective
minima. For $R$ we have $(1+8\eta)us\le u(s+\epsilon)$.
For $R+I$ and $U_{\{j\}}$ use $h_P\le h_{NP}$ in
\eqref{eq:cutstageall} to get bounds $(1+\eta)uD$ and
$(1+\eta)uDq$, respectively. Since $\eta\le\epsilon/s$ and
$(1+5\eta)^{-1}\ge1-5\eta\ge1-\epsilon$, this proves
\eqref{eq:cutstageupper} and \eqref{eq:cutstagelower}, and gives
$q(X_j)\le uD(q+\epsilon)$.

Every one of the minima at $P$ is at most $2us$.
Dividing by $P=2sM^m a$ proves
\eqref{eq:cutstageloss} and the excess
bound in \eqref{eq:cutstageres} for $I_1,Y_j$.
If $K_1=W$, then since $W$ is a competitor
also at coefficient $a$,
\[
      h_P(R+I)=P q(R+I)\ge(P/a)h_a(R+I)
                   \ge\frac{2sM^m}{1+5\eta}uD>(1+\eta)uD,
\]
contradicting \eqref{eq:cutstageall}.
Permutations fixing the support of $R$
give the assertions for all $I_v$.

Finally let $A$ be as in part 3. Its prescribed permutation need
only carry some support of $A_j$ off $S_*$. To justify the choice
of such a support, recall why two countable supports can be
intersected. If $U,V$ support a space and
$g$ fixes $U\cap V$ pointwise, take $p$
fixing $U$ pointwise and moving $gU\setminus U$
outside $U\cup V$. There is $q_0$ fixing $V$
pointwise and agreeing with $pg$ on $U$.
Indeed the prescriptions agree on the overlap
and have disjoint images elsewhere, so they
extend to a permutation. Now $q_0^{-1}pg$
fixes $U$ pointwise. All three factors
in $g=p^{-1}q_0(q_0^{-1}pg)$ preserve the
given space. Intersect the prescribed image
of the original support with a support off
$S_*$. On its preimage use the prescribed
permutation, simultaneously moving $I_1$ to
$I_v$ and fixing the supporting set of $R$.
The prescriptions on these disjoint countable
sets extend as above. For every $v$ the resulting image of $Y_j$
is the same space $Y=S(A,W;-t\sigma_i)$ by equivariance.
In particular $Y$ has every support of $A$. The earlier height
bound gives $H(Y)\le H(A)$ and $r(Y)-r(A)\le\zeta q\le\epsilon$.
Transporting $X_j$ by the permutation for $v$ gives the required
neutral superspace of $K_v$ and proves part 3.
\end{proof}

\section{Realizing a common quotient in the original space}
\label{sec:cutquotient}

\sectionopening{In this section, we realize the quotient by a neutral
space of codimension $d$ with ranks divided by $d$.
Proposition~\ref{prop:cutquotient} supplies one map for all
subspaces in all arities, as required for the interpolation
coordinates in \S\ref{sec:cutcoords}.}

In Proposition~\ref{prop:polquot} we treated prescribed subspaces.
Here an injection of the set of sites leaves one site available
for the same projection in every arity.

\begin{prop}\label{prop:cutquotient}
Let $E\subseteq W$ be neutral with $d=q(E)>0$.
There is a countable set $S_0$ supporting
$E$ and a map $\pi$ on specified subspaces
in every arity $k$, with the following
properties.
\begin{enumerate}
\item It preserves inclusions, sums and
products, and $\pi(X+E^k)=\pi(X)$.
On intervals above $E^k$ it also preserves
intersections. On these intervals it
commutes with scalar inverse images and
satisfies
\[
        \pi(fX)=f\pi(X)
\]
for scalar matrices $f$. The image formula
holds for arbitrary $X$.
\item For all $X$ one has
\[
   r(\pi X)=\frac{\operatorname{exc}(X,E^k)}d,\qquad
                    H(\pi X)\le H(X)/d .
\]
In particular it preserves neutrality.
\item The map is equivariant under site
permutations fixing $S_0$ pointwise, and
$\pi Y=Y$ whenever $Y$ is supported off $S_0$.
Given a countable set off a support of $E$,
we can choose $S_0$ disjoint from that set.
\end{enumerate}
\end{prop}

\begin{proof}
By Theorem~\ref{th:polcommon} take a neutral complement $V$
to $E$. The projection $Q$ onto $V$ along $E$ has neutral graph,
since the graph consists of $(x,y)$ with $y\in V$ and $x-y\in E$.
Choose distinct sites $a_0,a_1,\ldots$ outside their supports
and that of $E$. Let $J$ send $a_i$ to $a_{i+1}$
and fix all other sites.

This injection acts on any specified space
$X$ by extending its restriction on a
countable support to a permutation. It is
well defined, since two extensions on the
same support give the same image and we may
use a common extension on the union of two
supports. A common extension for each finite family shows that
$J$ preserves height, rank and all finite scalar operations.
It fixes $E,V,Q$, and every $JX$ is supported off $a_0$.

Take $b=\lceil1/d\rceil$. At $a_0$ use the
projection $p$ of rank $\alpha=1/(bd)$
from \S\ref{sec:neutralcomplement}.
Here we use the image of its neutral graph
under \eqref{eq:cutscaleembed}. Its rank
identities persist, including when $\alpha$
is irrational, and the graph is still
supported at $a_0$.
Then $pV=V\cap pW$ has rank $\alpha d$,
and there is a neutral isomorphism
$\phi:(pV)^b\to W$ by Corollary~\ref{cor:poliso}.
In arity $k$ define
\begin{equation}\label{eq:cutquotmap}
           \pi X=\phi^{[k]}\big((p Q J X)^b\big),
\end{equation}
where $Q,p$ act diagonally, superscript $b$
takes a direct product and $\phi$ is applied
separately for each of the $k$ coordinates
after reordering. We can arrange all auxiliary
supports off a given countable set as in the
statement. First move the additional supports
for $V,Q$ by a permutation fixing a support
of $E$ pointwise. Choose the sites $a_i$ outside the
forbidden set, and finally move
the additional support of the graph of $\phi$
while fixing the data of its domain.

Projection by $Q$ realizes the ordinary
quotient by $E$ with values in $V$.
It therefore preserves sums and commutes
with scalar images. For spaces containing
the corresponding power of $E$ it also
preserves intersections and commutes with
scalar inverse images taken within powers
of $V$, since such spaces are full inverse
images of their projections.

All spaces after projection are supported
off $a_0$. They split under $p$ and $1-p$
by Lemma~\ref{lem:cutdescommute}. Thus the
projection onto the $p$ component preserves intersections and sums
and commutes with scalar images and inverse images, the latter now
taken within powers of $pV$.
Repetition and the last isomorphism prove
the first assertion.

For the rank use
$r(Q JX)=\operatorname{exc}(X,E^k)$ and
$r(p Q JX)=\alpha r(Q JX)$ by disjointness.
The last operations multiply rank by $b$.
For the height, an image by a neutral map
cannot increase height. Indeed intersect
its neutral graph with the product of the
source subspace and a full space, then project to the second
factor. Apply submodularity and the scalar projection inequality.
For the projection $p$ we have the sharper identity
\[
                  H(p Q JX)=\alpha H(Q JX)
\]
for finite-height $X$, since $p Q JX$ is the disjoint product of
$Q JX$ with $pW$ of rank $\alpha$ and height zero.
This proves the height
estimate using additivity and $b\alpha=1/d$.

Include all auxiliary supports and the sites $a_i$ in $S_0$.
A permutation fixing $S_0$ pointwise commutes
with $J$ and with all the other operations in
\eqref{eq:cutquotmap}. For $Y$ off $S_0$ we
have $JY=Y$. Each map taking $x$ to $\phi$
applied to the tuple with $pQx$ in one
position and zero elsewhere has graph supported on $S_0$.
It therefore preserves $Y$ under diagonal action by
Lemma~\ref{lem:cutdescommute}. Summing the images of independent variables
shows $\pi Y\subseteq Y$. Since $Y$ and
$E$ have disjoint supports, the rank formula
gives equality.
\end{proof}

\section{Values and interpolation in a sequence of finite problems}
\label{sec:cutvalues}

\sectionopening{In this section, we use Theorem~\ref{th:cutstage}
at increasing scales. Theorem~\ref{th:cutvals} computes the
normalized codimension of intersections of the neutral subspaces
$K_i$ and describes the subspaces satisfying the corresponding
conditions. We use both assertions in \S\ref{sec:cutcoords}.}

Take a sequence of the constructions in
Theorem~\ref{th:cutstage}, indexed by $m\ge1$,
with
\[
         s=m+1,\quad\epsilon=1/s,\quad c\ge m ,
\]
and the first $m$ terms of an enumeration
of the rationals for $z_1,\ldots,z_m$. The parameters and
subspaces of the finite construction now depend on $m$.
We usually suppress this index. Write $S_0$
for a common countable set containing all
the sets $S_*$, and allow further countable
enlargements. We may start with all the
$S_*$ off the support $S$ of the family
$\Theta$, by moving the entire construction
for each $m$.

Use the system of Proposition~\ref{prop:cutscale}
with shifts $\log c$ along a fixed nonprincipal
ultrafilter on $m$. When we refer to limiting
objects, write $W'$ for the new space and
$\Theta'(t)=[\Theta(\log c+t)]$ for the new
generator. We retain the indexing of divisors
as in that proposition. Call a space
\emph{constant} in this section if it has
a sequence of neutral representatives.
This is a closed family contained in the
neutral family of the limit, and it is
preserved by site permutations and finite
scalar operations. For closedness, given
representable spaces tending to $Y$, choose
their representative sequences and any
representatives for $Y$. For each $l\ge1$
we can achieve rank distance less than
$1/l$ from the latter by neutral spaces
on a member of the ultrafilter. At index $m$
use the largest such $l\le m$ available
there, taking zero if necessary. This gives
the required representatives. When a limit
space has a support off $S_0$, we can take
representatives supported off $S_0$. Move
the countable union of their extra supports
to fresh sites by one permutation fixing
a support of the limit space. This preserves
neutrality or attainment of limiting height
when these were required.

\subsection{Normalized excess and negligible errors}\label{sec:r24_errors}
\sectionopening{In this subsection, we distinguish errors tending to zero from errors that still tend to zero after multiplication by any fixed power of $M$. The latter bound allows us to impose a growing number of conditions in Theorem~\ref{th:cutvals}.}

All limits in this and the next sections
use the given ultrafilter, and assertions
for large $m$ need only hold on one of its
members. Put
\[
       \nu(X)=q(X)/u,\qquad e(X,Y)=\operatorname{exc}(X,Y)/u.
\]
Both use ranks at index $m$, before taking a limit. Write $X\preceq Y$
for $e(X,Y)=o(1)$ and $X\simeq Y$ for
both inequalities.
A nonnegative error $\kappa=\kappa(m)$ is called negligible
here if $M^l\kappa\to0$ for every fixed
integer $l\ge0$. Recall that
\[
                 M\ge s/D\ge s^2 .
\]
In particular $1/D\le M/s\le M$, so negligible errors are $o(D)$
and remain negligible after multiplication by any fixed polynomial
in $M$.

For sequences $X,G$ in arity $b$ write
$X\mid G$ in this section and the following
ones if each $X$ is neutral, $G$ has a support disjoint from
the specified support of $R$ at the same index $m$, and
\begin{equation}\label{eq:cutvalue}
                  a\,e(X,R^b+G)\quad\text{is negligible}.
\end{equation}
This is a condition on the representatives themselves. In particular
\[
          K_0\mid 0,\qquad K_i\mid I_i
\]
by \eqref{eq:cutstageloss}, even for a
variable index $i=i(m)\ge1$. By
\eqref{eq:cuthullsplit} and
\eqref{eq:cutstagelower},
\begin{equation}\label{eq:cutvalbound}
   X\mid G\quad\Longrightarrow\quad
        \nu(X)\ge s q(G)-\rho
                       \quad\text{with $\rho$ negligible}.
\end{equation}

\begin{lem}\label{lem:r24_operations}
The relation $X\mid G$ is preserved by applying the same finite
operation on both sides, for products, sums, intersections,
scalar images and inverse images.
\end{lem}
\begin{proof}
First work
modulo $R$ in each coordinate. On subspaces
off the base set the quotient image has rank
$q(R)r(G)$, measuring rank in the quotient
by rank difference. This follows by
disjointness. It follows that quotient
images preserve intersections on this
family, since they preserve sums and
all ranks have the same factor.
They also commute with scalar inverse
images. Indeed they commute with images
and sums, so applying
\[
  r(U\cap f^{-1}V)+r(fU+V)=r(U)+r(V)
\]
with $U$ full in both systems proves equality
in the inclusion for inverse images.
Here the same identity holds in the
quotient by taking inverse images of
its spaces and subtracting the common
base ranks in the formula. Thus the exact
target $R^b+G$ commutes with intersections
and inverse images, and for sums, products
and images the required inclusion is
immediate. The excess of sums or intersections
is bounded by the sum of the excesses.
For intersections, intersect the two neutral spaces with both
of their respective containing conditions. The rank decreases by
at most the sum of the individual excesses, by modularity.
Images and inverse images cannot increase excess, by the rank
identity above. This proves preservation.
\end{proof}

We may also decrease $X$ among neutral spaces or increase $G$
among spaces supported off the specified support of $R$.

In Lemma~\ref{lem:r24_operations} we may even intersect up to
$2M$ spaces when the maximum of
the errors is negligible, since the sum
of that many errors is still negligible.
If
$X\mid G$ and $\widetilde G\subseteq G$
satisfy Lemma~\ref{lem:cuthullgap} with
the same $R$, the new relation $X\mid\widetilde G$
holds provided $\widetilde G$ is supported
off the support of $R$ and the factor $1+(s_1+b_1)/d$ in that
lemma is polynomially bounded in $M$.
Here $s_1,b_1$ are the slope bounds used
in the lemma.

\subsection{Intersecting the neutral constraints}\label{sec:r24_constraints}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutvals} by enlarging a finite set of indices until the lower slope estimate in Lemma~\ref{lem:cuthullgap} applies. We then subtract the contribution of the additional indices.}

Let $d$ be a finite set of positive indices
at each index $m$. Put
\[
        C_d=\bigcap_{i\in d}K_i,\qquad
        J_d=\bigcap_{i\in d}I_i,\qquad v_d=|d|D .
\]
Empty intersections mean full spaces.
When $v_d\le2s$ we have $|d|\le2M$, and
$C_d\mid J_d$. Moreover
\begin{equation}\label{eq:cutvalupper}
       \nu(C_d)\le\min(v_d,s)+2\epsilon,\qquad
                           \nu(K_0)=s+o(1).
\end{equation}
Indeed sum the codimension bounds for the $K_i$
and use $C_d\supseteq K_0$. For $K_0$ use
also \eqref{eq:cutvalbound} with $G=0$.

\begin{thm}\label{th:cutvals}
For any such sequence $d$ we have
\[
               \nu(C_d)=\min(v_d,s)+o(1).
\]
More generally for fixed $b$,
\[
               X\mid J_d^b\quad\Longrightarrow\quad
                            X\preceq C_d^b .
\]
\end{thm}
\begin{proof}
We first prove the lower bound
$\nu(X)\ge b\min(v_d,s)-o(1)$ under this
last hypothesis. Enlarge $d$ to $f$ of size
\[
              \max\{|d|,\lceil(s+2\epsilon)/D\rceil\}
\]
and put $X'=X\cap C_{f\setminus d}^b$.
For large $m$, $s+2\epsilon\le v_f\le2s$
and $X'\mid J_f^b$.

Set $P=S(0,J_f;c(v_f-\epsilon))$.
Then $s r(P)\le\epsilon$ by
\eqref{eq:cutstageblock}.
On $[P,J_f]$ we have the lower bound
$c(s+\epsilon)$ for height increments per
unit rank from $P$. Also $J_f$ has upper
quotient slope bound $cM$ by the intersection
argument of Proposition~\ref{prop:cuthull}.
These two assertions hold with the same
bounds on the corresponding direct powers.
Indeed the lower bound for increments from
$A$ in $[A,B]$ passes to $[A^b,B^b]$ by
the product slope bound with the second
interval $[0,W^b]$, which has upper degree
slope zero and empty support.
Use this also with $A=J_f,B=W$.
Since $P$ is supported on the support of $J_f$, both are disjointly
supported from $R$. Apply Lemma~\ref{lem:cuthullgap} to
$P^b\subseteq J_f^b$ with $s_1=cs$, $b_1=cM$ and $d=c\epsilon$.
Its factor satisfies
\[
 1+\frac{cs+cM}{c\epsilon}\le 1+2M^2
\]
since $1/\epsilon=s\le M$. This proves $X'\mid P^b$. By
\eqref{eq:cutvalbound},
\[
             \nu(X')\ge b s(1-r(P))-o(1)
                             \ge b(s-\epsilon)-o(1).
\]
The additional intersections increase normalized codimension by at
most $b\nu(C_{f\setminus d})$. Since
$v_{f\setminus d}\le(s-v_d)_++2\epsilon+D$ and $D\le\epsilon$,
\eqref{eq:cutvalupper} yields
\[
 \nu(X)\ge\nu(X')-b((s-v_d)_++5\epsilon)
         \ge b\min(v_d,s)-6b\epsilon-o(1).
\]
This proves the lower bound for fixed $b$.

Taking $b=1$, $X=C_d$ gives the equality
on combining with \eqref{eq:cutvalupper}.
For general $X$ use the lower bound on
$X+C_d^b$, which still has the same value
condition. Then
\[
      e(X,C_d^b)=b\nu(C_d)-\nu(X+C_d^b)=o(1).
\]
\end{proof}

\section{Interpolation coordinates and their filtration}
\label{sec:cutcoords}

\sectionopening{In this section, we construct the interpolation
coordinates $\Psi_k$ and the increasing filtration $T_k(w)$.
Proposition~\ref{prop:cutcoord} computes their ranks by comparing
addition with projection modulo a common neutral subspace.
The required estimates on both maps come from
Theorem~\ref{th:cutvals}.}

Write
\[
    N(w)=\left\lfloor\frac{(s-w)_+}{D}\right\rfloor,\quad
    L_w=C_{[1,N(w)]},\quad
    E=C_{(N(0),N(-1)]}.
\]
Here an interval of indices such as $(\alpha,\beta]$ means
$\{i\in\Z:i\ge1,\ \alpha<i\le\beta\}$.
For integers $j\ge0$ put
\[
     B_j=C_{[1,N(j+1)]\,\cup\,(N(j),N(0)]}.
\]
For fixed $w,j$, Theorem~\ref{th:cutvals} gives
\begin{equation}\label{eq:cutcoords}
 \begin{gathered}
     \nu(E)=1+o(1),\qquad
     e(L_w,K_0)=w_++o(1),\qquad e(B_j,K_0)=1+o(1),\\
     B_j\subseteq L_{j+1},\qquad
     B_j\cap L_j=L_0\simeq K_0,\qquad B_j\cap E\simeq K_0.
 \end{gathered}
\end{equation}
Indeed $N(w)D=s-w+O(D)$ eventually, so the
index sets for $B_j$ and $B_j\cap E$ have
sizes times $D$ equal to $s-1+O(D)$ and
$s+O(D)$ respectively. All these intersections
contain $K_0$. It follows inductively that
\begin{equation}\label{eq:cutcoordspan}
               K_0+\sum_{0\le j<k} B_j\simeq L_k
\end{equation}
for every fixed nonnegative integer $k$.
Indeed the sum through $j-1$ lies in $L_j$ and contains $K_0$.
Its intersection with $B_j$ is therefore between $K_0$ and
$B_j\cap L_j=L_0$. Since $L_0\simeq K_0$, adding $B_j$ increases
the rank by $u(1+o(1))$. The resulting sum for $j<k$ lies in $L_k$
and has the same rank up to $o(u)$ by \eqref{eq:cutcoords}.

For each $m$ apply Proposition~\ref{prop:cutquotient}
to $E$. It is proper, since $D<1$ and each
$K_i$ is proper. Enlarge $S_0$ to include the
countably many auxiliary supports and sites
required for all these maps $\pi$, still
avoiding $S$.
For a sequence of neutral spaces $X$ in
arity $b$ containing $K_0^b$ define
\begin{align}
   \mathcal B_{k,b}&=\prod_{0\le j<k} B_j^b,
                                                \notag\\
   V_k(X)&=\left\{(x_j)\in\mathcal B_{k,b}:
                                      \sum_{j<k}x_j\in X\right\},
                                                \notag\\
   \Psi_k(X)&=[\pi V_k(X)]\ \subseteq (W')^{k\times b}.
                                        \label{eq:cutcoordpsi}
\end{align}
Thus $\Psi_k(X)$ is constant. Define the
increasing filtration $T_k(w)=\Psi_k(L_w)$,
using arity one. Write $T_k(w)^{[1]}$ for the
space with this condition in every column.
Matrix actions on columns use the same scalar matrix for every
index $0\le j<k$.

\begin{prop}\label{prop:cutcoord}
For $X,Z$ as above,
\begin{align}
    r(\Psi_k(X))&=\lim e(X\cap L_k^b,K_0^b),\label{eq:cutcoordrank}\\
    \operatorname{exc}(\Psi_k(X),\Psi_k(Z))
                          &=\lim e(X\cap L_k^b,Z).\label{eq:cutcoordexc}
\end{align}
The construction preserves finite products,
intersections and scalar inverse images,
and commutes with any permutation fixing
$S_0$ pointwise. For $0\le w\le k$ we have
\begin{align}
      r(T_k(w))&=w, \notag\\
      r(\Psi_k(X)\cap T_k(w)^{[1]})
                           &=\lim e(X\cap L_w^b,K_0^b).
                           \label{eq:cutcoordfil}
\end{align}

For $0\le j\le k$, adjoining $k-j$ zero coordinates gives
\[
       \operatorname{pad}_{j,k}\Psi_j(X)
                    =\Psi_k(X)\cap T_k(j)^{[1]},
    \qquad
       \operatorname{pad}_{j,k}T_j(w)=T_k(w)\quad(w\le j).
\]
Here $j$ is an integer and $T_k(j)$ is exactly
the subspace with the last $k-j$ coordinates zero.
For a sequence of neutral spaces $U$ on supports off
$S_0$,
\begin{equation}\label{eq:cutcoordconst}
         \Psi_k(U+K_0^b)=[U]^k .
\end{equation}
\end{prop}

\begin{proof}
We compare two maps in \eqref{eq:cutcoordpsi}. Ranks on a quotient
always mean
differences of ranks between the specified
preimage and the kernel, before dividing by
any normalizing factor. Thus all calculations
are on the original subspaces.
Use the maps out of $\mathcal B_{k,b}/K_0^{kb}$
given by
\[
  \begin{array}{ll}
    L:(x_j)\longmapsto\sum_j x_j
                                   &\pmod{K_0^b}\ \text{in }L_k^b/K_0^b,\\
    F:(x_j)\longmapsto(x_j)
                                   &\pmod{E^{kb}}\ \text{in }(W/E)^{kb}.
  \end{array}
\]
The ranks of the domain and both targets
are $u(kb+o(1))$. The cokernel of $L$ has
rank $o(u)$ by \eqref{eq:cutcoordspan},
and the kernel of $F$ has rank $o(u)$ by
\eqref{eq:cutcoords}. Hence for both maps
the kernel and cokernel have rank $o(u)$
by rank-nullity.

For any $X$, $V_k(X)/K_0^{kb}$ is the
inverse image by $L$ of $(X\cap L_k^b)/K_0^b$.
This changes rank by at most $o(u)$ by
the two bounds on $L$. The image by $F$
then changes it by at most $o(u)$.
By Proposition~\ref{prop:cutquotient},
$\pi V_k(X)$ has rank equal to that of
this last image divided by
$q(E)=u(1+o(1))$. This proves
\eqref{eq:cutcoordrank}. The limit on the
right exists along the ultrafilter since
it is bounded. The same computation for a
sum of two subspaces of the domain of $F$
shows that their intersection has image
of codimension at most $o(u)$ in the
intersection of the two images. Indeed for
subspaces $A,B$ of that domain the deficit is
\[
  r((A+B)\cap\ker F)-
       r((A\cap\ker F)+(B\cap\ker F))\le r(\ker F)
\]
by rank-nullity and modularity.
The quotient realization $\pi$
preserves intersections after adding $E^{kb}$.
Thus intersections pass exactly in the
limit. Formula \eqref{eq:cutcoordexc} follows
by subtraction.

For a scalar matrix $f$ from arity $b$ to
arity $l$ denote its repeated action by
$\widetilde f$. Before applying $F$, the
space $V_k(f^{-1}Z)$ is precisely the
preimage of $V_k(Z)$ under $\widetilde f$
restricted to $\mathcal B_{k,b}$. Here $Z$
has arity $l$ and contains $K_0^l$.
In the target of $F$, this gives inclusion
in the desired preimage. Intersect the latter
with the image of $F$ in arity $b$, losing
at most $o(u)$ in rank. In the corresponding
preimage in the domain, $\widetilde f$
takes values in $V_k(Z)/K_0^{kl}$ plus
the kernel of $F$ in arity $l$.
Imposing membership in $V_k(Z)/K_0^{kl}$ itself decreases rank
by at most the rank of that kernel, again $o(u)$. After division
by $q(E)=u(1+o(1))$, the two errors above tend to zero. This
proves equality in the limit.
Products and equivariance follow directly
from the construction.

We have $\Psi_k(L_w^b)=T_k(w)^{[1]}$
by products, so \eqref{eq:cutcoordfil}
follows from intersections and
\eqref{eq:cutcoords}, using $L_w\subseteq L_k$.
Padding sends $\Psi_j(X)$ into the asserted
intersection since the shorter sum lies
in $L_j^b$, and \eqref{eq:cutcoordfil}
gives equality of ranks. With $X$ full,
this identifies $T_k(j)$ as stated.
Use $X=L_w$ in arity one for the other
padding assertion.

Finally each $(U\cap B_j^b)$ with $U$ as
in \eqref{eq:cutcoordconst} has image by
$\pi$ contained in $U$ and of rank
\[
        \frac{r(U)(r(B_j)-r(B_j\cap E))}{q(E)}
                            =r(U)+o(1)
\]
by disjointness. Their product lies in
$V_k(U+K_0^b)$ before applying $\pi$.
This gives inclusion of $[U]^k$ in the
left side of \eqref{eq:cutcoordconst}.
The rank of that side is $k r([U])$ by
\eqref{eq:cutcoordrank}, since
$(U+K_0^b)\cap L_k^b=K_0^b+(U\cap L_k^b)$
by modularity, and $U$ is off $S_0$.
\end{proof}

\section{The rank detected by interpolation at one index}
\label{sec:cutpoint}

\sectionopening{In this section, we define the rank $\rho$ measured
at a single interpolation index. Lemma~\ref{lem:cutpointmax}
proves attainment and upper semicontinuity.
Proposition~\ref{prop:cutpoint} identifies $\rho$ with ordinary
rank on the generated family away from the auxiliary sites, and
Lemma~\ref{lem:cutpointcut} bounds the effect of changing a condition.}

Use the auxiliary set $S_0$ enlarged in \S\ref{sec:cutcoords}.
A limiting space $Y$ under consideration
has a support off $S_0$. Call $G$ a
representative for $Y$ here if $[G]=Y$,
each $G$ at index $m$ has finite height and a support off
$S_0$, and
\begin{equation}\label{eq:cutpointsmall}
                             H(G)=o(cs).
\end{equation}
Every such $Y$ has these representatives.
For finite height take representatives
attaining the limiting height and move
their supports as in \S\ref{sec:cutvalues}.
In general take finite-height approximations
converging to $Y$. They may be moved off
$S_0$ by permutations fixing a support of
$Y$. For the $j$-th approximation within
$1/j$ of $Y$, the distance at index $m$ to fixed
representatives of $Y$ is less than $2/j$
and $H(G)/(cs)<1/j$ on an ultrafilter
member. Select a sequence with $j$ tending
to infinity by the largest available index
rule of \S\ref{sec:cutvalues}.
These representatives are closed under
finite scalar operations, by height
submodularity, additivity and the height
inequalities for images and inverse images.

For a sequence $d$ of finite sets of indices
as before and arity $b$ write
\[
       X\rightsquigarrow_d Y\quad\text{if}\quad
       X\mid G+J_d^b
                    \quad\text{for some representative $G$ of $Y$}.
\]
We also allow $d=*$ with $J_*=0$. Thus
the condition at $*$ implies every other
condition. For a singleton index $i=i(m)$
write the subscript $i$ in place of $\{i\}$.

For fixed $d$, the relation is preserved by products, sums,
intersections, scalar images and inverse images.
Apply Lemma~\ref{lem:r24_operations} and its quotient argument
also modulo $J_d$. Indeed $G$ is supported off $S_0$ while $J_d$
is supported on $S_0$.
One can decrease $X$ among neutral spaces
or enlarge $Y$ among spaces off $S_0$.
For the latter add representatives of the
larger space to $G$. We may always replace
$X$ by $X+K_0^b$.
For the same $Y$ and different sets $d,f$
we have
\begin{equation}\label{eq:cutpointunion}
    X\rightsquigarrow_d Y,\quad Z\rightsquigarrow_f Y
           \quad\Longrightarrow\quad
                    X\cap Z\rightsquigarrow_{d\cup f}Y .
\end{equation}
Indeed use the sum of the representatives
for both and $J_{d\cup f}=J_d\cap J_f$.
Adding their common representative preserves
this intersection on repeated spaces by
disjointness and rank multiplicativity.

\subsection{One index}\label{sec:r24_index}
\sectionopening{In this subsection, we compute the supremum in \eqref{eq:cutpointrank} using the same representative at every index (Lemma~\ref{lem:cutpointmax}). The scalar rank identity then gives Proposition~\ref{prop:cutpoint}.}

Define
\begin{equation}\label{eq:cutpointrank}
  \rho(Y)=\sup_{X\rightsquigarrow_1 Y}
              \left(b-\lim\frac{\nu(X)}D\right),
\end{equation}
allowing $+\infty$ as the limit of the
nonnegative ratios. We can replace the
first index by any sequence of indices.
Indeed there are permutations fixing
the base sites for $R$ and every site
off $S_0$, taking $I_1$ to $I_i$ by
exchanging the two disjoint copies.
Representatives of $Y$ remain fixed.
For the value of this supremum we have
\begin{equation}\label{eq:cutpointrangeb}
                           0\le\rho(Y)\le r(Y).
\end{equation}

For the lower bound use $K_1^b$ and
\eqref{eq:cutstageupper}. For the upper,
if $X\mid G+I_1^b$, then
\[
  \nu(X)\ \ge\
    u^{-1}h_a((R+I_1)^b+G)-o(D)
          \ \ge\ q(G)(1-\epsilon)D-o(D)
\]
by negligibility, \eqref{eq:cuthullsplit}
and \eqref{eq:cutstagelower}. Take limits
using $[G]=Y$.

\begin{lem}\label{lem:cutpointmax}
The supremum in \eqref{eq:cutpointrank} is
attained and $\rho$ is increasing under
inclusion and upper semicontinuous in rank
distance on spaces off $S_0$. For every
$Y$ there is a single representative $G$
and there are neutral spaces $Z_i$ with
\begin{equation}\label{eq:cutpointopt}
    Z_i\mid G+I_i^b,\qquad
             \nu(Z_i)=(b-\rho(Y)+o(1))D
\end{equation}
uniformly over all positive indices $i$ at each $m$.
\end{lem}
\begin{proof}
Monotonicity follows from enlargement of
$Y$. If $Y_j\to Y$ and $\rho(Y_j)\to l$,
pass to a subsequence with $\operatorname{dist}(Y_j,Y)<1/j$.
Choose $X_j\rightsquigarrow_1 Y_j$ within $1/j$ of the
supremum, with representatives $G_j$.
For each fixed $j$, on an ultrafilter member,
\begin{itemize}
\item $G_j$ is within $2/j$ in rank of fixed
representatives of $Y$ and
$H(G_j)/(cs)<1/j$,
\item the error in \eqref{eq:cutvalue} for
$X_j\mid G_j+I_1^b$, multiplied by $M^j$,
is less than $1/j$,
\item $\nu(X_j)/D\le b-\rho(Y_j)+2/j$.
\end{itemize}

At $m$ take the largest $j\le m$ for which all three conditions
hold, using zero if there is none. For each fixed $j$ the chosen
index is at least $j$ on an ultrafilter member. Thus the selected
$G_j$ represent $Y$, and the bound with $M^j$ implies negligibility
for every fixed power of $M$. The last inequality gives a value
at least $l$ in \eqref{eq:cutpointrank}. This proves upper
semicontinuity by taking a subsequence realizing the upper limit,
and attainment by taking $Y_j=Y$.

Move an attaining sequence by the exchanges above. They fix the
representative $G$ and $R$ and preserve all ranks and excesses
exactly, giving \eqref{eq:cutpointopt} uniformly in $i$.
\end{proof}

Say that $Y$ is \emph{resolved} if
$\rho(Y)=r(Y)$.
Define $\mathcal A_0$ in the limiting system
to be the rank-closed family generated by
the constants, all $\Theta'(t)$ and their
site permutations under finite scalar
operations. Constants are meant in the
sense of \S\ref{sec:cutvalues}. We have
not identified this particular family with
the one generated using all limiting neutral
spaces.

\begin{prop}\label{prop:cutpoint}
Every member of $\mathcal A_0$ supported
off $S_0$ is resolved.
\end{prop}
\begin{proof}
For $f$ a scalar matrix from arity $b$ to
arity $l$ and spaces $Y,Z$ off $S_0$ of arities $b,l$, respectively,
\begin{equation}\label{eq:cutpointfibre}
 \rho(Y)+\rho(Z)
      \le \rho(Y\cap f^{-1}Z)+\rho(fY+Z).
\end{equation}
Indeed choose attaining sequences $U,V$ at index $1$ for $Y,Z$.
Then $U\cap f^{-1}V$ and $fU+V$ satisfy the relations for the
two spaces on the right. Rank-nullity gives
\[
 q(U\cap f^{-1}V)+q(fU+V)=q(U)+q(V).
\]
Divide by $uD$ and pass to the limit to obtain
\eqref{eq:cutpointfibre}. Ordinary ranks give equality, so when
$Y,Z$ are resolved both spaces on the right are resolved by
\eqref{eq:cutpointrangeb}.

A constant $Y$ off $S_0$ is resolved. Take
neutral representatives $G$ off $S_0$ and
use $G+K_1^b\rightsquigarrow_1 Y$. Its codimension
is $q(G)q(K_1)$ by disjointness, giving
the result by \eqref{eq:cutstageupper}.
In particular zero and full spaces are
resolved. Thus \eqref{eq:cutpointfibre}
gives stability under the finite scalar
operations, using the identity matrix
for sums and intersections and using zero
or the full space for images or inverse
images. Products are sums of images by
the two coordinate inclusions.
Closedness follows from
Lemma~\ref{lem:cutpointmax}. Permutations
fixing $S_0$ pointwise preserve the property.

For rational $t$, use part 3 of Theorem~\ref{th:cutstage}.
The parameter $t$ occurs among the $z_j$ for all sufficiently
large $m$. The space called $Y$ there is supported off $S_0$ since
it has every support of $\Theta(\log c+t)$, in particular $S$.
It represents $\Theta'(t)$ since the distance is at most $\epsilon$
and $H(Y)/(cs)\le C e^t/s\to0$. The corresponding $X$ for
$i=1$ satisfies $\nu(X)/D\le q+\epsilon$, and
\eqref{eq:cutstageres} bounds the error in \eqref{eq:cutvalue}
by $M^{-m}$. Thus $\Theta'(t)$
is resolved. Use continuity and closedness
for all real $t$.

The operations used to generate
a member supported off $S_0$ need not have
been performed off $S_0$. For any space
$Y$, require that one permuted copy supported
off $S_0$ be resolved. This then holds for
every such copy. Indeed intersect any two
countable supports pulled back from the two
placements, as justified at the end of
Theorem~\ref{th:cutstage}. On its two
images one can match the placements by a
permutation fixing $S_0$ pointwise.
The requirement is therefore invariant under
all permutations. It is closed and preserved
by the finite operations, by first placing
members of a countable family off $S_0$ together. It holds for
the generators just
treated, proving the result.
\end{proof}

\subsection{A bound for changing the conditions}\label{sec:r24_change}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cutpointcut} by choosing an index of largest excess before passing to a limit. The estimate is uniform even when the set of indices varies with $m$.}

\begin{lem}\label{lem:cutpointcut}
Suppose $B\subseteq Y$ are supported off
$S_0$, and $v_d=|d|D\to v<\infty$.
If $X\rightsquigarrow_d Y$ there exists
$Z\rightsquigarrow_d B$ with
\[
                \lim e(X,Z)\le v(\rho(Y)-\rho(B)).
\]
When $B=0$, we may take $Z=C_d^b$.
\end{lem}
\begin{proof}
Use \eqref{eq:cutpointopt} for $B$, and put
$Z=\bigcap_{i\in d}Z_i$. The number of
indices is eventually at most $2M$ and
the errors are uniformly negligible.
Adding the common representative preserves
the intersections of the $I_i^b$ by the
disjoint rank formula. Hence $Z\rightsquigarrow_d B$.
For $B=0$ use $K_i^b$ in place of $Z_i$,
since $\nu(K_i)\le D(1+\epsilon/s)$
and
\[
     uD(1-\epsilon)\le h_a(R+I_i)\le q(K_i)+u/M^m
\]
uniformly in $i$, with $M^{-m}=o(D)$.

For $i\in d$ we have $J_d\subseteq I_i$, so
$X+Z_i\rightsquigarrow_i Y+B=Y$ even for a varying choice of
$i$. Consequently
\[
   e(X,Z_i)=\nu(Z_i)-\nu(X+Z_i)
                     \le D(\rho(Y)-\rho(B)+o(1))
\]
uniformly on $d$. Indeed if $d$ is nonempty on an ultrafilter
member, choose there an index maximizing $e(X,Z_i)$ at each $m$.
Apply \eqref{eq:cutpointrank} to that sequence of indices and use
\eqref{eq:cutpointopt}. If $d$ is empty on an ultrafilter member,
the assertion is immediate. Otherwise subadditivity gives
\[
 e(X,Z)\le\sum_{i\in d}e(X,Z_i)
 \le v_d\big(\rho(Y)-\rho(B)+o(1)\big),
\]
which suffices since $v_d\to v<\infty$.
\end{proof}

\section{Section spaces and changes of the vanishing conditions}
\label{sec:cutsections}

\sectionopening{In this section, we construct spaces of sections by
interpolation. Proposition~\ref{prop:cutsecspace} proves attainment
and compatibility with the linear operations specified there.
Corollary~\ref{cor:cutsecrk} bounds the change in rank as we vary
the vanishing conditions. We use this bound in
Theorem~\ref{th:cutpresent}.}

We retain the hypotheses and notation of \S\ref{sec:cutpoint},
including Hypothesis~\ref{hyp:bitprice} for the construction of
the ranked system. For a sequence of index sets $d$ as there,
also allowing $*$, and a subspace $Y$ of arity $b$ supported
off $S_0$, define
\begin{equation}\label{eq:cutsecspace}
     \mathcal S_{k,d}(Y)=
             \sup_{\substack{X\rightsquigarrow_d Y\\ X\supseteq K_0^b}}
                        \Psi_k(X),\qquad
         \Gamma_k(Y)=\mathcal S_{k,*}(Y),\qquad
         \Delta_k(x,Y)=\mathcal S_{k,[1,N(x)]}(Y).
\end{equation}
We regard $\Gamma_k$ as the full space of
sections at width $k$ and $\Delta_k$ as
the analogue with conditions only at the
indices in $[1,N(x)]$.
In particular $\Gamma_k(Y)\subseteq
\Delta_k(x,Y)$ and the latter increases
with $x$. The supremum is in the rank lattice.

\begin{prop}\label{prop:cutsecspace}
The supremum is a maximum. The spaces are
constant, and for fixed $d$ the construction
preserves intersections, scalar inverse
images and products. It is equivariant for
site permutations fixing $S_0$ pointwise.
It is increasing in $Y$ and has the following
closedness property. For $Y_i\to Y$ supported
off $S_0$,
\[
   U\subseteq\mathcal S_{k,d}(Y_i)\ \text{for all }i
               \quad\Longrightarrow\quad U\subseteq\mathcal S_{k,d}(Y).
\]
For $0\le j\le k$ integral, padding the
construction at $j$ to width $k$ gives
the intersection of the one at $k$ with
$T_k(j)^{[1]}$.
\end{prop}

\begin{proof}
The choice $X=K_0^b$ shows that the family is nonempty.
If $X,X'$ satisfy the conditions for $Y$, so does $X+X'$,
whose image under $\Psi_k$ contains both images.
Thus the family is directed upwards.

Suppose $Y_i\to Y$ and choose $X_i\rightsquigarrow_d Y_i$
containing $K_0^b$ with $\operatorname{exc}(U,\Psi_k(X_i))\to0$.
Pass to a subsequence on which both $\operatorname{dist}(Y_i,Y)$
and $\operatorname{exc}(U,\Psi_k(X_i))$ are less than $1/i$.
Perform the diagonal selection of
Lemma~\ref{lem:cutpointmax}, now with
$J_d^b$ in place of $I_1^b$, replacing
the last requirement in that selection by
\[
           \operatorname{exc}(U_m,\pi V_k(X_i))<2/i,
\]
where $U_m$ are representatives of $U$.
This is possible by \eqref{eq:cutcoordpsi}. The diagonal choice
gives $X\rightsquigarrow_d Y$ with $U\subseteq\Psi_k(X)$.
We may add $K_0^b$ to $X$.

Take $Y_i=Y$ and an increasing sequence of images whose ranks
tend to the supremum of the ranks. Its limit $U$ is contained
in an image as just proved. This image has maximal rank and
hence contains every other image by directedness. Being of the form
$\Psi_k(X)$, it is constant. For the asserted closedness take
maximizers at $Y_i$ in the same diagonal argument.

Monotonicity follows by enlarging the prescribed space in
$\rightsquigarrow_d$. For intersections, take the intersection
of two maximizing sequences and use Proposition~\ref{prop:cutcoord}
for $\Psi_k$. This gives one inclusion, and monotonicity gives the
other. Products of maximizing sequences give one inclusion for
products. For the converse we use the coordinate projections.

More generally, suppose $f$ is a scalar matrix with $l$ target
coordinates and $fY\subseteq Z$. If $X\rightsquigarrow_d Y$,
then $fX+K_0^l\rightsquigarrow_d Z$. Since
$X\subseteq f^{-1}(fX+K_0^l)$, the inverse image identity of
Proposition~\ref{prop:cutcoord} gives
\[
         \widetilde f\mathcal S_{k,d}(Y)
                               \subseteq\mathcal S_{k,d}(Z).
\]

Apply this to the projections for products, and to
$f^{-1}Z$ for one inclusion for inverse images. Conversely,
if $X$ attains the maximum for $Z$, then $f^{-1}X$ contains
the requisite power of $K_0$ and satisfies the condition for
$f^{-1}Z$. Equivariance follows because the permutations
fix $J_d$ and $K_0$ for every $m$. Finally apply the padding
identity of Proposition~\ref{prop:cutcoord}, first to a maximizer
at width $j$ and then to one at width $k$, to get both inclusions.
\end{proof}

We state two identities for
vanishing conditions. For $x\le k$ and
$Y=0$ in arity $b$,
\begin{equation}\label{eq:cutsecbot}
              \Delta_k(x,0)=T_k(x)^{[1]} .
\end{equation}
One inclusion follows by taking $X=L_x^b$,
since $L_x\mid J_{[1,N(x)]}$. Conversely
take a maximizer $X$ and set
$d=(N(k),N(x)]$. Since $J_{[1,N(x)]}\subseteq J_d$, we also have
$X\rightsquigarrow_d 0$. Since $v_d\to k-x$,
Lemma~\ref{lem:cutpointcut} gives $X\preceq C_d^b$.
Thus $X\cap L_k^b\preceq C_d^b\cap L_k^b=L_x^b$.
Apply \eqref{eq:cutcoordexc}. In particular we have allowed
the representative of zero to have positive rank tending to zero.

For $B\subseteq Y$ supported off $S_0$,
$x'\le x$, we also have
\begin{equation}\label{eq:cutsecdiff}
   \operatorname{exc}\big(\Delta_k(x',Y)\cap\Delta_k(x,B),
                                \Delta_k(x',B)\big)
               \le (x-x')(\rho(Y)-\rho(B)).
\end{equation}

Indeed take maximizing $X,Z$ for the first
two spaces on the left, respectively.
We have $X\rightsquigarrow_d Y$ for
$d=(N(x),N(x')]$. Apply
Lemma~\ref{lem:cutpointcut} to get
$U\rightsquigarrow_d B$ with
$\lim e(X,U)\le(x-x')(\rho(Y)-\rho(B))$,
including $K_0^b$ in $U$ as we may.
By \eqref{eq:cutpointunion}, $Z\cap U$
is admissible for $\Delta_k(x',B)$.
The left side is at most
\[
      \operatorname{exc}\big(\Psi_k(X\cap Z),\Psi_k(Z\cap U)\big)
                             \le \lim e(X,U)
\]
by \eqref{eq:cutcoordexc}, proving the claim.

\begin{cor}\label{cor:cutsecrk}
Let $Y$ be supported off $S_0$. Then
\[
   \Gamma_k(0)=0,\qquad
   r\big(\Gamma_k(Y)\cap T_k(w)^{[1]}\big)
                \le w\rho(Y)\le w r(Y)\qquad (0\le w\le k).
\]
For constant $Y$ one has $\Gamma_k(Y)=Y^k$.
Moreover, for $0\le x\le w\le k$,
\begin{equation}\label{eq:cutsecwindow}
     \operatorname{exc}\big(\Delta_k(x,Y)\cap T_k(w)^{[1]},
                              T_k(x)^{[1]}\big)\le(w-x)\rho(Y).
\end{equation}
\end{cor}
\begin{proof}
Apply \eqref{eq:cutsecdiff} at the two parameters $x,w$ with
$B=0$ and use \eqref{eq:cutsecbot} and $\rho(0)=0$. This gives
\eqref{eq:cutsecwindow}. Taking $x=0$ gives the rank bound since
$T_k(0)=0$ and $\Gamma_k(Y)\subseteq\Delta_k(0,Y)$.
For $Y=0$, $w=k$ this gives $\Gamma_k(0)=0$.
For constant $Y$ choose neutral representatives $U$ off $S_0$.
We have $U+K_0^b\rightsquigarrow_* Y$, whence
$Y^k\subseteq\Gamma_k(Y)$ by \eqref{eq:cutcoordconst}.
The upper bound with $w=k$ gives equality.
\end{proof}

\section{A bound for the height maximum on two successive intervals}
\label{sec:cutlayers}

\sectionopening{In this section, we refine the product inequality
of Lemma~\ref{lem:sloapprox} by keeping the two errors separate.
Lemmas~\ref{lem:cutlayerprod} and~\ref{lem:cutlayers} bound a
height maximum on an interval. Lemmas~\ref{lem:cutdrop}
and~\ref{lem:cutpref} allow us to remove conditions in the
vanishing argument of \S\ref{sec:cutzero}.}

For finite-height $A\subseteq B$, either before taking the limit
or in the limiting system, put
\begin{equation}\label{eq:cutlayersH}
   \mathcal H(A,B;t)
      =\max_{A\subseteq X\subseteq B}
                   \{t(r(X)-r(A))-H(X)+H(A)\}.
\end{equation}
Use the current height, denoted $H'$ in the
limiting system when a distinction is needed.
Write $l(A,B)=r(B)-r(A)$.
This maximum is nonnegative and the greatest
maximizer is $S(A,B;t)$.

\begin{lem}\label{lem:cutlayerprod}
For intervals $[A,B]$, $[C,D]$ on disjoint
supports, write
\[
      F=A\boxtimes D+B\boxtimes C,\qquad U=B\boxtimes D.
\]
Then for all real $t,v$,
\begin{equation}\label{eq:cutlayerprod}
 \mathcal H(F,U;t)\le l(C,D)\mathcal H(A,B;t-v)
                               +l(A,B)\mathcal H(C,D;v).
\end{equation}
\end{lem}
\begin{proof}
We refine the proof of Lemma~\ref{lem:sloapprox}. Its notation
will be local to this calculation, so in particular $A,B$ below
are scalar parameters. Take the first error in \eqref{eq:slofirst}
to be $m_1$ and the second in
\eqref{eq:slosecond} to be $m_2$.
Assume $q>0$, the other case being trivial.
Set $\Delta=bq+m_1-G\ge0$.
With $B>0$ sufficiently large,
$u_0=\Delta/B$, $u_1=m_1/B$, and
$z=r(Z)-p$, the bound in place of
\eqref{eq:slobend} is
\[
   d(Z)-F\le
       bz+m_1-B(z-q+u_0)_+-B(u_1-z)_++\epsilon .
\]
Indeed choose $u_0+u_1\le q$ by increasing
$B$, and use the same upper endpoint
bound as there. For $z<u_1$ we also use
$d(Z)-F\le (b+B)z+\epsilon$ by
\eqref{eq:slolocal} at the lower endpoint.
The two corrections have disjoint interiors
of their active intervals.

As in that proof choose the coefficient $T$ for the three shifts
$-a-\ell$, $\ell=0,B,-B$, and only then the coefficient $A$
for the resulting compact interval of shifts.
The successive slopes of the bound after adding $\mu z$ are
$\mu+b+B,\mu+b,\mu+b-B$ on intervals of lengths $u_1$,
$q-u_0-u_1$, $u_0$. Taking the positive parts gives the majorant
\[
  Ap+F+p\mu+2\epsilon+
                      \sum_{\ell=0,B,-B}c_\ell(\mu+b-\ell)_+,
\]
where $c_0=q-u_0-u_1$, $c_B=u_0$ and
$c_{-B}=u_1$. There is no $m_1$ in the
constant since $Bu_1=m_1$.

For the second modified degree at shift $b-\ell$
the maximum is at most
\[
       (T-a)s+H_{\rm old}+m_2+\epsilon
                           -\ell s+(-\ell)_+(x-s),
\]
where $H_{\rm old}$ denotes the quantity
called $H$ in Lemma~\ref{lem:sloapprox}.
Indeed Lemma~\ref{lem:sloclip} reduces the maximum to ranks
$r$ in $[s,x]$ up to the displayed error, and
$-\ell r\le-\ell s+(-\ell)_+(x-s)$. Thus in the proof of
Lemma~\ref{lem:sloapprox}, summation with these coefficients
replaces $-\Delta s$ by
\[
             -\Delta s+m_1s+m_1(x-s).
\]
All other estimates are the same, including
the lower bound for the combined modified degree.
Thus $-aqs-\Delta s+m_1s=-(a+b)qs+Gs$,
and the total remaining error after
$\epsilon\downarrow0$ is
\[
                       (x-s)m_1+q m_2 .
\]
Only the piecewise linear majorant implication
\eqref{eq:limmajor}--\eqref{eq:limtilts}
is needed for this computation. It therefore
applies also in the limiting systems.
Return to the two intervals in the statement, with degrees
equal to negative heights. Take $b=-(t-v)$ and $a=-v$ in
\eqref{eq:slofirst} and \eqref{eq:slosecond}, respectively, and set
\[
 m_1=\mathcal H(A,B;t-v),\qquad m_2=\mathcal H(C,D;v).
\]
Then $q=l(A,B)$, $x-s=l(C,D)$, and the degree at the corner is
$-H(F)$ by \eqref{eq:slocorner} and \eqref{eq:sloproduct}.
Thus for $F\subseteq Z\subseteq U$ we have
\[
 -H(Z)\le -H(F)-t(r(Z)-r(F))+l(C,D)m_1+l(A,B)m_2.
\]
Taking the maximum proves \eqref{eq:cutlayerprod}.
\end{proof}

\begin{lem}\label{lem:cutlayers}
Let $A\subseteq B\subseteq Y$ in arity $b$
and $I\subseteq W$ have finite heights, with
$I$ supported off the first three spaces.
Put $J=I^b$ and $G=Y\cap (B+J)$.
For all real $t,v$,
\begin{equation}\label{eq:cutlayers}
\begin{split}
 \mathcal H(A,G;t)\le {}&
        \mathcal H(A,Y;t-v)+l(A,Y)\mathcal H(0,I;v)\\
      &+\mathcal H(A,B;t)+l(A,B)H(I).
\end{split}
\end{equation}
\end{lem}

\begin{proof}
We use two elementary interval comparisons.
For $A\subseteq F\subseteq G$,
\[
       \mathcal H(A,G;t)\le\mathcal H(A,F;t)+\mathcal H(F,G;t).
\]
Indeed compare any argument $Z$ with
$Z\cap F,Z+F$ by modularity of rank and
submodularity of height. Also if
$U,V$ have
$H(U)+H(V)=H(U+V)+H(U\cap V)$ then
\[
       \mathcal H(U,U+V;t)=\mathcal H(U\cap V,V;t).
\]
In fact $Z\mapsto Z\cap V$ identifies
the two intervals by modularity, with
inverse $T\mapsto T+U$. Heights of
corresponding arguments differ by the
same constant, by submodularity first
against $V$ and then against $U$.

Use $F=A+(Y\cap J)$, so $G=F+B$.
There is equality of the height sum for
the pair $A,Y\cap J$ by \eqref{eq:slocorner}
for $[A,Y]$, $[I,W]$. There is equality
for $B,Y\cap J$ and $A,B\cap J$ in just
the same way. Subtracting the identities
gives equality for the pair $F,B$ since
$F\cap B=A+(B\cap J)$.

Consequently
\[
 \mathcal H(A,G;t)\le
   \mathcal H(A\cap J,Y\cap J;t)
             +\mathcal H(A+(B\cap J),B;t).
\]
Apply Lemma~\ref{lem:cutlayerprod} to the
interval pairs $[A,Y],[0,I]$ with shifts
$t-v,v$, and $[A,B],[I,W]$ with shifts $t,0$.
Use $r(I),1-r(I)\le1$ and
$\mathcal H(I,W;0)=H(I)$ to conclude.
\end{proof}

\subsection{Removing a subspace of very small rank}\label{sec:r25_small}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cutdrop} by increasing the coefficient of excess and use it in Lemma~\ref{lem:cutpref} to remove the part of an interval above a prescribed slope.}

The following estimate will be applied with
$I$ a step in an intersection of many of the
$I_i$ in Theorem~\ref{th:cutstage}.
The rate of approximation in \eqref{eq:cutvalue}
is important because $a/u$ can be large.

\begin{lem}\label{lem:cutdrop}
Suppose $X\mid G+I^b$, with $G$ supported
off the base sites and $I\subseteq W$ off
the base sites and $G$, and $s r(I)=o(1)$.
Then there is a sequence $X'\mid G$ with
$X\preceq X'$.
\end{lem}
\begin{proof}
Write $U=R^b+G$. Let $j=j(m)\to\infty$,
$j\le m$, chosen sufficiently slowly that
\[
          M^j a\, e(X,U+I^b)=o(1).
\]
Indeed choose the largest $j\le m$ for which the expression on
the left is at most $1/j$, using $j=1$ if none exists. For each
fixed positive integer $l$, negligibility makes $l$ eligible on
an ultrafilter member. Thus $j$ tends to infinity.
Set $P=M^j a$ and $X'=K_P(U)$.
By the competitor $K_0^b$,
\[
       h_P(U)\le ub(s+\epsilon+1),
\]
using $P\le M^m a$ and \eqref{eq:cutstageloss}.
Thus $a e(X',U)\le b(s+\epsilon+1)/M^j$
is negligible, proving $X'\mid G$.

On the other hand by \eqref{eq:cuthullsplit}
and the competitor $X+X'$,
\[
 \begin{split}
   (1-r(I))h_P(U)&\le h_P(U+I^b)\\
       &\le h_P(U)-\operatorname{exc}(X,X')
                                  +P\operatorname{exc}(X,U+I^b).
 \end{split}
\]
Here $q(X+X')=q(X')-\operatorname{exc}(X,X')$ and the excess
of the sum is bounded by the sum of the two excesses. After
division by $u$ this yields
$e(X,X')\le b(s+\epsilon+1)r(I)+o(1)=o(1)$,
as required.
\end{proof}

\begin{lem}\label{lem:cutpref}
Let $G'\subseteq G$ be sequences of subspaces of
finite height and arity $b$, supported off
$S_0$, with upper quotient slope bound $2cM$
for $G$. Suppose, for some fixed $\delta>0$,
\[
   H(V)-H(G')\ge c(k+\delta)(r(V)-r(G'))
                   \qquad(G'\subseteq V\subseteq G).
\]
If $X\mid G$ and $X\mid J_{[1,N(k)]}^b$
then some $X'\mid G'$ has $X\preceq X'$.
\end{lem}
\begin{proof}
Put $d=[1,N(k)]$, $J=J_d$ and
$P=S(0,J;c(v_d-\epsilon))$.
By \eqref{eq:cutstageblock}, $sr(P)\le\epsilon$
eventually. On $[P,J]$ the lower bound
for height increments per rank from $P$
is $c(v_d-\epsilon)$.
Use Theorem~\ref{th:sloproduct} for
$[G',G]$ and $[P,J]$. Its corner
\[
             C=(G'\cap J^b)+(G\cap P^b)
\]
lies in $V_0=G\cap J^b$, and on $[C,V_0]$
the lower bound from $C$ is
$c(k+\delta+v_d-\epsilon)\ge c(s+\delta/2)$
eventually, since $v_d=s-k+o(1)$.

Also $V_0$ has upper quotient slope at most
$2cM$ by the intersection argument for
\eqref{eq:cutquot} and its direct powers,
as in the proof of Theorem~\ref{th:cutvals}.
We have $X\mid V_0$ by intersections.
Apply Lemma~\ref{lem:cuthullgap} to $C,V_0$.
Its factor $1+2(s+2M)/\delta$ is polynomially
bounded in $M$. This gives $X\mid C$, hence
$X\mid G'+P^b$. Apply Lemma~\ref{lem:cutdrop}.
\end{proof}

\subsection{Simultaneous minimization for products and corners}
\label{sec:c63}
\sectionopening{In this subsection, we give a second proof
of the height identities in \eqref{eq:c62_transfer}.
Following \emph{constantterm}, we work with the representatives
themselves. We use \eqref{eq:cutlayerprod} only
before taking the limit.}

Use the rank limit and positive scales of
Subsection~\ref{sec:r24_scale}. A representative is
minimizing if its rescaled heights tend along $\mathcal V$
to the finite height of its class. We may take finite
heights at every index by changing representatives on
a set outside the ultrafilter.

\begin{prop}\label{prop:c63}
For two finite-height intervals $[A,B]$, $[C,D]$ with
disjoint supports one can choose minimizing representatives
ordered at every index and with disjoint supports between
the two families. For any such choice the four products
between the families and the sums
$A_j\boxtimes D_j+B_j\boxtimes C_j$ are minimizing
representatives of the respective products and corner.
\end{prop}
\begin{proof}
First choose minimizing representatives separately,
moving the two families to disjoint supports as in
Proposition~\ref{prop:cutscale}. Replace $B_j$ by
$B_j+A_j$. The sums represent $B$ and the intersections
represent $A$. By submodularity their combined rescaled
height is at most that of the original pair. Neither
limiting height can be below the infimum for its class,
so both sequences minimize. Do the same for $C,D$.

Write $h=H/\lambda_j$ at index $j$. In what follows
all competitors have finite height. A representative
$P_j$ of a finite-height class $P$ minimizes exactly
when for every $m>0$ some $a\ge0$ gives, on a member of
$\mathcal V$, simultaneously for every $Z$,
\begin{equation}\label{eq:c63_stab}
 h(P_j)\le h(Z)+a\operatorname{dist}(P_j,Z)+m.
\end{equation}
Indeed comparison with a minimizing representative proves
sufficiency. Conversely, if the assertion fails for some
$m$, the sets of indices admitting a violating $Z$ for
$a=k$ belong to $\mathcal V$ and decrease with the
positive integer $k$. At each index choose such a $Z$ for
the largest such $k\le j$, using $P_j$ if none exists.
The chosen $k$ tends to infinity along $\mathcal V$.
Since $h(P_j)$ stays bounded there and $h(Z)\ge0$,
these subspaces have distance tending to zero, yet reduce
the limiting height by at least $m$, a contradiction.

Suppress the index. Consider the following two inequalities
for a space $P$, each required for every $Z$:
\begin{align}
 h(Z+P)-h(Z)&\le a(r(Z+P)-r(Z))+m,\label{eq:c63_join}\\
 h(Z\cap P)-h(Z)&\le a(r(Z)-r(Z\cap P))+m.\label{eq:c63_meet}
\end{align}
Both follow from \eqref{eq:c63_stab} by taking competitors
$Z\cap P$ and $Z+P$, respectively, and using submodularity
and rank modularity. Conversely apply \eqref{eq:c63_join}
at $Z$ and \eqref{eq:c63_meet} at $Z+P$. Their errors
add and the rank increments sum to the rank distance.
The join inequality for two spaces with the same $a$
passes to their sum with errors added, by adjoining
one space at a time.

Let the factor arities be $k,n$ and set $N=k+n$.
Use $\mathcal H$ with height $h$. The stage inequality
\eqref{eq:cutlayerprod} still holds since one multiplies
both slope parameters by $\lambda_j$ and divides the
inequality by $\lambda_j$. Suppose $P,Q$ on separate
factors satisfy \eqref{eq:c63_join} with parameters $a,m$.
Taking $Z\subseteq P$ gives
\[
 \mathcal H(0,P;a)\le ar(P)-h(P)+m,
\]
and similarly for $Q$. Apply \eqref{eq:cutlayerprod} at
$t=2a,v=a$ to the two intervals starting at zero.
By the stage product rank and height identities, for
$R=P\boxtimes Q$ this gives
\[
 \mathcal H(0,R;2a)\le 2ar(R)-h(R)+Nm .
\]
Evaluate at $Z\cap R$ and use
$h(Z+R)-h(Z)\le h(R)-h(Z\cap R)$.
This proves \eqref{eq:c63_join} for $R$ with $2a,Nm$.

For the meet inequality take
$F=A\boxtimes D+B\boxtimes C$, $U=B\boxtimes D$
at the given index. Suppose $A,C$ satisfy
\eqref{eq:c63_meet} with $a,m$ and $U$ satisfies it
with $2a,m'$. Testing on spaces containing $A$ gives
$\mathcal H(A,B;-a)\le m$, and similarly for $C,D$.
Thus \eqref{eq:cutlayerprod} gives
$\mathcal H(F,U;-2a)\le Nm$. Set $Z_0=Z\cap U$ and
evaluate at $Z_0+F$. We obtain
\[
\begin{aligned}
 h(Z\cap F)-h(Z_0)
 &\le h(F)-h(Z_0+F)\\
 &\le 2a(r(Z_0)-r(Z\cap F))+Nm .
\end{aligned}
\]
Adding the estimate for $U$ proves the meet inequality
for $F$ with $2a,m'+Nm$.

In particular $P\boxtimes Q$ satisfies the meet inequality
with $2a,2Nm$ if both factors satisfy it with $a,m$.
Indeed start with both upper endpoints full and lower
endpoints $0,Q$. The upper product is full, with error
zero, and the corner is the full first factor times $Q$.
Next take upper endpoints the full first factor and $Q$,
and lower endpoints $P,0$. The zero space satisfies the
meet inequality with error zero by nonnegativity.
These two applications give the asserted bound.

Finally choose a common $a$ in \eqref{eq:c63_stab}
for the four representatives at error $m$, possible by
finite intersection and increasing $a$. The corner has
join error $2Nm$ and meet error $3Nm$, both at coefficient
$2a$. Thus it satisfies \eqref{eq:c63_stab} with error
$5Nm$. Products alone have error at most $3Nm$.
Since $m$ is arbitrary this proves minimization, with
zero arities trivial. All these expressions represent
the asserted limit spaces by continuity of the finite
rank operations. Passing the stage product and corner
equalities to the limit now gives \eqref{eq:c62_transfer}
directly.
\end{proof}

\subsection{Convergence of the maxima on intervals}
\label{sec:c64}
\sectionopening{In this subsection, we show that one may
pass the two separate errors in \eqref{eq:cutlayerprod}
to the limit. The argument also gives convergence at
fixed twists and identifies what happens to maximizing
spaces when the slope varies.}

Keep the rank limit of Subsection~\ref{sec:r24_scale}
and the ordinary order. Take an interval $[A,B]$ of
finite-height spaces in arity $k$ and minimizing
representatives $A_j\subseteq B_j$. For a fixed list
of divisors $D$ set
\[
 d_j(X)=\lambda_j^{-1}g_{\lambda_j D}(X),\qquad
 d(X)=g'_D(X)=V'_D(X)-H'(X).
\]
Write $M_j(t)$ for the maximum on $[A_j,B_j]$ of
\[
 d_j(X)-d_j(A_j)+t\big(r(X)-r(A_j)\big)
\]
and $M(t)$ for the analogous maximum on $[A,B]$ with
$d$. These maxima exist by the summable-deficit argument
of Proposition~\ref{prop:cutapprox}: the interval is
closed under sums, intersections and rank limits, the
objective is upper semicontinuous and supermodular,
and its value at the lower endpoint is zero. It is
bounded above by \eqref{eq:condlip} and nonnegativity
of height. The unscaled stage objective uses shift
$\lambda_j t$ and is divided by $\lambda_j$. In particular
a degree increment bounded by $a$ times the rank
increment plus $m$ means $M(-a)\le m$.

\begin{prop}\label{prop:c64}
For every finite $R\ge0$,
\begin{equation}\label{eq:c64_uniform}
 \lim_{\mathcal V}\sup_{|t|\le R}|M_j(t)-M(t)|=0.
\end{equation}
If $t_j\to t$ along $\mathcal V$, maximizers at $t_j$
represent a maximizer at $t$ and minimize its height.
At a differentiability point of $M$ this limiting
maximizer is unique and has rank $r(A)+M'(t)$.
\end{prop}
\begin{proof}
For every representative of a retained space the
volume term converges by Proposition~\ref{prop:cutscale}.
In particular $d_j(A_j)\to d(A)$ along $\mathcal V$.
For maximizers $X_j$ at $t_j$, comparison with $A_j$
and \eqref{eq:condlip} give
\[
 0\le H(X_j)/\lambda_j
 \le kL_D-d_j(A_j)+k|t_j|.
\]
Indeed the volume vanishes at zero and
$L_{\lambda_j D}=\lambda_j L_D$. Thus $X_j$ represents
a retained space $X$ of finite height. It lies in
$[A,B]$ by passage of intersections to the limit.
Put $h_*=\lim_{\mathcal V}H(X_j)/\lambda_j\ge H'(X)$.
Passing to the limit in the objective gives
\[
 \lim_{\mathcal V} M_j(t_j)
 =d(X)-d(A)+t(r(X)-r(A))-(h_*-H'(X))\le M(t).
\]

Conversely let $Y$ maximize at $t$ and choose a minimizing
representative $Y_j$. The sequence
\[
                 (Y_j\cap B_j)+A_j
\]
lies in the required intervals and minimizes for $Y$.
Indeed $Y_j\cap B_j$ and $Y_j+B_j$ represent $Y,B$,
respectively, so submodularity forces both to minimize
as in Proposition~\ref{prop:c63}. Applying the same
argument to the intersection and $A_j$ proves the claim.
The objective on these competitors converges to $M(t)$.
Thus the preceding upper bound is an equality, forcing
$h_*=H'(X)$ and maximality of $X$.

All maxima are $k$-Lipschitz as functions of the shift,
since the rank increments lie in $[0,k]$. Convergence
on a finite mesh therefore gives \eqref{eq:c64_uniform}.
For a maximizer at $t$ its affine objective supports
$M$ from below there, so at a differentiability point
the rank increment equals $M'(t)$. The sum of any two
maximizers is still a maximizer by supermodularity.
It has the same rank as each summand, hence equals
both by strictness for nested spaces.
\end{proof}

The same convergence holds for the difference between
the maximum and the objective at the upper endpoint,
\[
 M_j(t)-t\big(r(B_j)-r(A_j)\big)-d_j(B_j)+d_j(A_j).
\]
Indeed the coefficients of this affine correction converge
by minimization at both endpoints and convergence of the
volumes. At zero twist this is the normalized $h^1$
expression of \eqref{eq:cutpresenth} for the interval:
the height correction is $(H(B_j)-H(A_j))/\lambda_j$.
No convergence on an unbounded range of shifts is needed.

For example, take zero twists and the ordered
representatives of Proposition~\ref{prop:c63}.
Apply \eqref{eq:c64_uniform} to the two factor intervals
and the interval from their corner to their full product.
The latter endpoints minimize by that proposition.
The two rank lengths converge by construction. Thus
the stage inequality \eqref{eq:cutlayerprod} passes
to the limit with precisely the two indicated coefficients,
even for convergent sequences of shifts $t_j,v_j$.
This gives a second derivation of its limiting form
using only the stage inequality and the rank construction.
At a nondifferentiability point the argument identifies
a maximizer without asserting that it is the greatest one.

\section{A vanishing estimate for sections}
\label{sec:cutzero}

\sectionopening{In this section, we prove the vanishing assertion
of Theorem~\ref{th:cutzero}. We move the additional indices away
from the auxiliary sites and apply Lemma~\ref{lem:cutlayers}.
Lemma~\ref{lem:cutpref} then gives the inclusion needed for the
rank formula in \S\ref{sec:cutrr}.}

Let $B\subseteq Y$ be limiting spaces of arity $b$, both of finite
height and supported off $S_0$. Suppose for a real $\alpha$ that
\begin{equation}\label{eq:cutzeroslope}
  H'(Z)-H'(B)\ge\alpha(r(Z)-r(B))
                                      \quad(B\subseteq Z\subseteq Y).
\end{equation}

\begin{thm}\label{th:cutzero}
If $x<\alpha$ and $x\le k$, then
\begin{equation}\label{eq:cutzero}
            \Gamma_k(Y)\cap\Delta_k(x,B)=\Gamma_k(B).
\end{equation}
\end{thm}

\begin{lem}\label{lem:r25_reps}
Let $A$ represent $B$ with $\lim H(A)/c=H'(B)$.
For any representative $C$ of $Y$ containing $A$, we have
\begin{equation}\label{eq:cutzeroh}
               \mathcal H(A,C;c\alpha)/c\ \longrightarrow\ 0 .
\end{equation}
For $C$ representing $B$ and containing $A$, the same conclusion
holds for every fixed $\alpha\in\R$.
Moreover, any representative in the sense of \S\ref{sec:cutpoint}
can be enlarged to one of upper quotient slope at most $cs$
without changing its limiting space or its prescribed support.
\end{lem}
\begin{proof}
Here only the lower representative must minimize.
In particular, $H(C)/c$ need not be bounded, and we
use only the upper bound argument of
Proposition~\ref{prop:c64}. At zero twist the degree
is minus the height, so the degree slope bound is
$-\alpha$ and the shift is $+\alpha$.
For the first assertion the maximizing space $Z_m$ satisfies
$H(Z_m)\le H(A)+c|\alpha|b$ by comparison
with $A$. It therefore has a limiting class
$Z\in[B,Y]$. Divide the objective by $c$
and use $\lim H(A)/c=H'(B)$ and
$H'(Z)\le\lim H(Z_m)/c$. By
\eqref{eq:cutzeroslope} the limiting maximum
is at most zero, hence zero. When $C$ represents $B$ we can
apply the same argument to $[B,B]$ with arbitrary $\alpha$.

For the final assertion put $C_1=S(C,W^b;-cs)$ for the
representative $C$ under consideration. By definition
\[
     H(C_1)+cs(r(C_1)-r(C))\le H(C),
\]
and $H(C)=o(cs)$. Thus $r(C_1)-r(C)=o(1)$ and $H(C_1)=o(cs)$.
The slope bound follows from \eqref{eq:cutcoststep}, and uniqueness
of the greatest maximizer gives the support assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cutzero}]
The inclusion from right to left follows
from monotonicity. For the converse, choose maximizers in the
three spaces in \eqref{eq:cutzero}, with respective conditions
\[
       X_1\mid Y_0,\qquad
       X_2\mid B_0+J_{[1,N(x)]}^b,\qquad
       Z_0\mid B_2,
\]
where $Y_0$ represents $Y$ and $B_0,B_2$
represent $B$. Thus, for example,
$\Psi_k(Z_0)=\Gamma_k(B)$.
These choices are possible by Proposition~\ref{prop:cutsecspace},
and we take all three neutral spaces to contain $K_0^b$.
Choose $A$ minimizing for $B$ with support off $S_0$,
as in \S\ref{sec:cutpoint}. Since $s\to\infty$, its
bounded rescaled height implies \eqref{eq:cutpointsmall}.
Apply the final assertion of Lemma~\ref{lem:r25_reps}
first to $A+B_0$ to obtain a representative $B_1$ for
$B$, and then to $B_1+Y_0$ to obtain $Y_1$ for $Y$.
Both have upper quotient slope bound $cs$.
Take one countable support $T$ off $S_0$
for these representatives, including $A$
and $B_2$.

Write $d=[1,N(k)]$, $f=(N(k),N(x)]$.
Put $X=X_1\cap X_2\cap L_k^b$. It contains
$K_0^b$, and its image by $\Psi_k$ is
the left side of \eqref{eq:cutzero}, since
$T_k(k)$ is full. We have
\begin{equation}\label{eq:cutzerotwo}
    X\mid Y_1\cap(B_1+J_f^b),\qquad X\mid J_d^b.
\end{equation}

The first follows by intersections and
$J_{[1,N(x)]}\subseteq J_f$. For the second
use $L_k=C_d$.

\paragraph{Moving the extra indices.}
For each $m$ choose a permutation $g$ fixing
the base sites for $R$, the sites for $I_i$
with $i\in d$, and $T$, and taking the sites
for the $I_i$ with $i\in f$ to fresh sites
outside $S_0\cup T$. Indeed the point supports
are pairwise disjoint, disjoint from the base and
contained in $S_0$. Exchange the union of those for
$f$ with a set of the same cardinality outside
$S_0\cup T$, fixing all remaining sites. In particular
$R$, $J_d$ and the representatives supported on $T$
are fixed. The space $K_0$ need not be fixed. Set
\[
                     I=gJ_f,\qquad
                G=Y_1\cap(B_1+I^b).
\]
The two conditions \eqref{eq:cutzerotwo}
give
\[
                        gX\mid G,\qquad gX\mid J_d^b .
\]
The permutation is allowed to vary with $m$.
We use no commutation of this sequence of
permutations with $\Psi_k$. The two assertions about
$gX$ use only \eqref{eq:cutvalue}: at each index the
permutation preserves neutrality and excess, fixes $R$
and transports the other argument to the indicated
space. The new arguments still have supports off the base.

Here $I$ is supported off $T$ and $S_0$,
has upper quotient slope at most $cM$,
and satisfies
\[
               H(I)/c\le2 v_f=2(k-x)+o(1).
\]
To see preservation of a common upper quotient slope
bound $b_0$ under intersections, put $P(V)=H(V)+b_0r(V)$.
For a space $E$ with that bound and any finite-height $V$,
submodularity gives
\[
 P(V\cap E)\le P(V)+P(E)-P(V+E)\le P(V)
\]
by \eqref{eq:cutquot}. Iterate over the factors, taking
$V$ to contain their intersection. This proves the bound.
Also $H(I)\le\sum_{i\in f}H(I_i)\le2cD|f|$ by
submodularity and nonnegativity. The floor formula gives
$v_f=D(N(x)-N(k))=k-x+O(D)$ eventually, so $v_f\le2s$
as required in \eqref{eq:cutstageblock}.
For the sum $B_1+I^b$ use the corner of
Theorem~\ref{th:sloproduct} on $[B_1,W^b]$ and $[I,W]$.
This gives upper quotient slope at most $cs+cM\le2cM$.
Intersecting with $Y_1$ preserves the bound, so it holds for $G$.
For fixed $v<k-x$ we have
\[
                  \mathcal H(0,I;cv)/c=o(1).
\]
Indeed $v_f\to k-x$ so eventually the maximizer at $cv$
is contained in the one at $c(v_f-\epsilon)$. The latter
has rank at most $\epsilon/s$ by \eqref{eq:cutstageblock}.
Since height is nonnegative, the normalized maximum is between
zero and $\max(v,0)\epsilon/s$. This includes $f=\varnothing$,
when $I=W$ and $v<0$.

\paragraph{A strict slope inequality.}
Take $\delta=(\alpha-x)/4>0$ and put
$t=k+2\delta$, $v=k-x-2\delta$.
Thus $t-v=\alpha$, $v<k-x$ and $k+\delta<t$.
The first strict inequality permits the estimate for
$I$ even when $x=k$, and the second leaves a positive
margin for bounding the rank of the selected step. Apply
Lemma~\ref{lem:cutlayers} to $A,B_1,Y_1,I$
with parameters $ct,cv$ and divide by $c$.
The first and third terms on its right
tend to zero by \eqref{eq:cutzeroh}.
The second does so by the bound for $I$.
The fourth tends to zero since
$l(A,B_1)\to0$ and $H(I)/c$ is bounded.
We have proved
\[
                      \mathcal H(A,G;ct)=o(c).
\]
Take
\[
                        G'=S(A,G;c(k+\delta)).
\]
By maximality over $A$,
\[
 \delta\big(r(G')-r(A)\big)\le
                  \mathcal H(A,G;ct)/c=o(1),\qquad
 H(G')/c\le H(A)/c+(k+\delta)\big(r(G')-r(A)\big).
\]
Indeed evaluating the maximum at $G'$ and subtracting
the nonnegative objective there at shift $c(k+\delta)$
gives the first inequality. Since $A\subseteq G'$,
the rank increment is their distance. The second inequality
gives $H(G')=O(c)=o(cs)$. Every permutation fixing the
combined supports of $A,G$ fixes the greatest maximizing
space, and these supports avoid $S_0$. Thus $G'$ represents
$B$ off $S_0$.
By \eqref{eq:cutcoststep} it satisfies the
lower bound in Lemma~\ref{lem:cutpref} on
$[G',G]$. That lemma supplies $U\mid G'$
with $gX\preceq U$. We can include $K_0^b$
in $U$ and retain both conclusions.

\paragraph{Returning to the original indices.}
Since $gX\mid J_d^b$, Theorem~\ref{th:cutvals}
gives $gX\preceq L_k^b$.
We also have $\Psi_k(U)\subseteq
\Gamma_k(B)=\Psi_k(Z_0)$. By
\eqref{eq:cutcoordexc},
\[
                  gX\preceq U\cap L_k^b\preceq Z_0.
\]
For the first comparison use
$e(gX,U\cap L_k^b)\le e(gX,U)+e(gX,L_k^b)$, by bounding
the codimension of an intersection inside $gX$ by the
sum of the two codimensions. For the second,
\eqref{eq:cutcoordexc} gives $\lim e(U\cap L_k^b,Z_0)=0$.
Transitivity follows from the triangle inequality for
excess. Neither comparison requires $gX$ to contain $K_0^b$.

Apply $g^{-1}$ for each $m$. Normalized excess is unchanged,
so $X\preceq g^{-1}Z_0$. Also $g^{-1}Z_0\mid B_2$ since $g$
fixes the support of $B_2$ and the sites for $R$. Add $K_0^b$
if necessary, using $K_0^b\mid 0$ and Lemma~\ref{lem:r24_operations}.
Explicitly $Z_1=g^{-1}Z_0+K_0^b$ satisfies $Z_1\mid B_2$
and $X\preceq Z_1$. Since $X\subseteq L_k^b$,
\eqref{eq:cutcoordexc} gives
\[
 \operatorname{exc}(\Psi_k(X),\Psi_k(Z_1))
                 =\lim e(X,Z_1)=0.
\]
Thus $\Psi_k(X)\subseteq\Psi_k(Z_1)\subseteq\Gamma_k(B)$.
This proves
\eqref{eq:cutzero}.
\end{proof}

\section{An exact formula for the rank of sections}
\label{sec:cutrr}

\sectionopening{In this section, we compare the rank of sections
with the height maximum. Lemma~\ref{lem:cutrrmono} bounds the
increments of the rank by those of the maximum in the limit of
fine partitions. Theorem~\ref{th:cutrr} gives the exact rank
formula and proves that the steps between resolved endpoints
are resolved. We use both facts in \S\ref{sec:cutpresent}.}

Throughout this section take finite-height
$B\subseteq Y$ in the limit supported off
$S_0$. Write $H$ for the limiting height.
Put
\[
 \begin{split}
       h(x)&=\mathcal H(B,Y;x),\qquad S_x=S(B,Y;x),\\
       g_k(x)&=r(\Gamma_k(Y)\cap\Delta_k(x,B)).
 \end{split}
\]

\subsection{The two end limits}\label{sec:r25_limits}
\sectionopening{In this subsection, we determine the endpoint values in \eqref{eq:cutrrends} and \eqref{eq:cutrrgend}. We then use Theorem~\ref{th:cutzero} to prove the monotonicity in Lemma~\ref{lem:cutrrmono}.}

For $x<y$ comparison of maximizers gives
\begin{equation}\label{eq:cutrrdiff}
   l(B,S_x)\le\frac{h(y)-h(x)}{y-x}\le l(B,S_y).
\end{equation}
The steps are increasing, with $S_x\to B$
at $-\infty$ and $S_x\to Y$ at $+\infty$.
Indeed for $x<0$ maximality over $B$ gives
$|x|l(B,S_x)\le H(B)$, and for $x>0$
maximality over $Y$ gives $x l(S_x,Y)\le H(Y)$.
By lower semicontinuity at these endpoints
we get
\begin{equation}\label{eq:cutrrends}
  \lim_{x\to-\infty}h(x)=0,\qquad
  h(x)=x l(B,Y)-H(Y)+H(B)+o(1)
                         \quad(x\to+\infty).
\end{equation}
Indeed at the lower end $0\le h(x)\le H(B)-H(S_x)$ for $x<0$.
At the upper end the difference between $h(x)$ and the value
at $Y$ is nonnegative and at most $H(Y)-H(S_x)$.
The steps are right continuous. As $y$
decreases to $x$ they have a rank limit
containing $S_x$ by monotonicity. This limit
is a maximizer at $x$ by lower semicontinuity
and \eqref{eq:cutrrdiff}, so equals the
greatest one.

For $x\le k$ and $a>x$,
\begin{equation}\label{eq:cutrrinclusion}
             \Gamma_k(Y)\cap\Delta_k(x,B)
                         \subseteq\Gamma_k(S_a).
\end{equation}
Indeed enlarge $B$ to $S_a$ in $\Delta_k$
and apply Theorem~\ref{th:cutzero} with
$\alpha=a$, using \eqref{eq:cutcoststep}.
It follows that
\begin{equation}\label{eq:cutrrgend}
      \lim_{x\to-\infty} g_k(x)=r(\Gamma_k(B)),
                    \qquad g_k(k)=r(\Gamma_k(Y)).
\end{equation}
For the first assertion the decreasing
intersection contains $\Gamma_k(B)$ and,
by \eqref{eq:cutrrinclusion}, is contained
in all $\Gamma_k(S_{-j})$ for positive
integers $j$. Use $S_{-j}\to B$ and the
closedness assertion of
Proposition~\ref{prop:cutsecspace}.
Here the intersection is taken in the
rank lattice, by the limit along the
negative integers. For the second assertion
use $\Delta_k(k,0)$ full by \eqref{eq:cutsecbot}.

\begin{lem}\label{lem:cutrrmono}
If $B$ is resolved, $g_k-h$ is nonincreasing
on $(-\infty,k]$. In particular, for $x\le k$,
\begin{equation}\label{eq:cutrrbounds}
     r(\Gamma_k(Y))-h(k)
        \ \le\ g_k(x)-h(x)\ \le\ r(\Gamma_k(B)).
\end{equation}
\end{lem}

\begin{proof}
For $x'<x\le k$, $a>x$, we have
\begin{equation}\label{eq:cutrrpoint}
          g_k(x)-g_k(x')\le
               (x-x')\big(\rho(S_a)-\rho(B)\big).
\end{equation}
Indeed the difference is the excess of
$\Gamma_k(Y)\cap\Delta_k(x,B)$ over
$\Delta_k(x',B)$. The first space is
contained in $\Gamma_k(S_a)$ by
\eqref{eq:cutrrinclusion}, hence in $\Delta_k(x',S_a)$.
It is also contained in $\Delta_k(x,B)$. Apply
\eqref{eq:cutsecdiff} with upper space $S_a$ and
lower space $B$, using monotonicity of excess in its
first argument. The step is supported off $S_0$ since
it is determined by the two endpoints as the greatest
maximizer. No resolution of this step has been used.
The right side of \eqref{eq:cutrrpoint}
is at most $(x-x')l(B,S_a)$ by resolution
of $B$ and \eqref{eq:cutpointrangeb}.
Partition any $[p,q]\subseteq(-\infty,k]$
into equal subintervals of length $\delta$.
On $[x-\delta,x]$ use $a=x+\delta$.
Then
\[
   g_k(x)-g_k(x-\delta)\le
    \delta\,l(B,S_{x+\delta})
               \le h(x+2\delta)-h(x+\delta).
\]
Summing the inequalities gives
\[
  g_k(q)-g_k(p)\le h(q+2\delta)-h(p+2\delta).
\]
The function $h$ is defined on the whole line and is Lipschitz
by \eqref{eq:cutrrdiff}. Let $\delta$ tend to zero. This proves
monotonicity, including when $q=k$.
Apply \eqref{eq:cutrrends} and
\eqref{eq:cutrrgend} for the stated bounds.
\end{proof}

\subsection{The rank formula}\label{sec:r25_formula}
\sectionopening{In this subsection, we use complementary rank bounds to prove Theorem~\ref{th:cutrr}. The padding identities turn an asymptotic equality into an exact equality at every fixed width.}

\begin{thm}\label{th:cutrr}
For a resolved $Y$ of finite height and every
$w\le k$ one has
\begin{equation}\label{eq:cutrr}
      r(\Gamma_k(Y)\cap T_k(w)^{[1]})
                              =\mathcal H(0,Y;w).
\end{equation}
Moreover, for resolved $B\subseteq Y$ of
finite heights and each fixed $x\in\R$,
\begin{equation}\label{eq:cutrrlimit}
       \lim_{k\to\infty}
            \big(g_k(x)-r(\Gamma_k(B))\big)
                                  =\mathcal H(B,Y;x).
\end{equation}
Every step $S(B,Y;x)$ for these endpoints
is resolved.
\end{thm}
\begin{proof}
Apply \eqref{eq:cutrrbounds} first to $[0,Y]$ and then to
$[Y,(W')^b]$, using $\Gamma_k(0)=0$ and the full section space
of $(W')^b$ by Corollary~\ref{cor:cutsecrk}.
In the second application the lower endpoint is $Y$,
which is where its resolution is needed. Since $k\ge0$
and heights are nonnegative, the full space of height zero
maximizes the objective on $[Y,(W')^b]$. Hence
\[
 kr(Y)-H(Y)=kb-\mathcal H(Y,(W')^b;k)
       \le r(\Gamma_k(Y))\le \mathcal H(0,Y;k).
\]
For any finite-height interval put
\[
 E_k(B,Y)=\mathcal H(B,Y;k)-k l(B,Y)+H(Y)-H(B).
\]
This is nonnegative by testing $Y$ and tends to zero by
\eqref{eq:cutrrends}. For resolved $B\subseteq Y$ and
every $x\le k$, \eqref{eq:cutrrbounds} now gives
\begin{equation}\label{eq:c66_gap}
\begin{aligned}
 0&\le h(x)-\big(g_k(x)-r(\Gamma_k(B))\big)\\
  &\le h(k)+r(\Gamma_k(B))-r(\Gamma_k(Y))\\
  &\le E_k(B,Y)+E_k(0,B).
\end{aligned}
\end{equation}
Indeed the last line uses the upper bound for $B$ and
the lower bound for $Y$. This proves \eqref{eq:cutrrlimit}
with an error uniform on the whole half-line $x\le k$.

Take $B=0$ and $x=w$ in \eqref{eq:c66_gap}.
The leftmost difference is independent of the admissible
integer width. Explicitly, for $w\le k\le m$ let $i$ pad
from $k$ to $m$ by zeros. By
Propositions~\ref{prop:cutcoord} and~\ref{prop:cutsecspace},
\[
\begin{aligned}
 i\big(\Gamma_k(Y)\cap T_k(w)^{[1]}\big)
 &=\Gamma_m(Y)\cap T_m(k)^{[1]}\cap T_m(w)^{[1]}\\
 &=\Gamma_m(Y)\cap T_m(w)^{[1]} .
\end{aligned}
\]
Here $i$ preserves intersections and rank since projection
onto the first $k$ coordinates is a left inverse. The last
equality uses the increasing filtration, also for $w<0$.
By \eqref{eq:cutsecbot} these ranks are $g_k(w),g_m(w)$
for the interval starting at zero. Applying the bound at
width $m$ and sending $m$ to infinity proves \eqref{eq:cutrr}.

Finally fix $t<y<a$ and apply
\eqref{eq:cutrrpoint} with $x'=t,x=y$.
Pass to the limit in $k$ using
\eqref{eq:cutrrlimit}. Then
\[
    l(B,S_t)\le\frac{h(y)-h(t)}{y-t}
                              \le\rho(S_a)-\rho(B).
\]
For each $a>t$ take $y=(t+a)/2$, so the outer
inequality holds with left side independent of $a$.
Right continuity of the steps and upper semicontinuity
of $\rho$ give
\[
 r(S_t)-r(B)\le\limsup_{a\downarrow t}
            (\rho(S_a)-\rho(B))\le\rho(S_t)-\rho(B).
\]
Since $\rho(B)=r(B)$ this proves
$\rho(S_t)\ge r(S_t)$, hence equality.
\end{proof}

Conversely, among finite-height spaces supported off
$S_0$, resolution is necessary even for the asymptotic
rank equality $r(\Gamma_k(Y))/k\to r(Y)$.
Indeed Corollary~\ref{cor:cutsecrk} at $w=k>0$ gives
$r(\Gamma_k(Y))/k\le\rho(Y)\le r(Y)$.
Thus this asymptotic, resolution, and the full collection
of identities \eqref{eq:cutrr} are equivalent, the last
implying the first by \eqref{eq:cutrrends}.

Define $\mathcal A$ to be the smallest
rank-closed family containing $\mathcal A_0$
and stable under permutations, finite scalar
operations and all steps on its finite-height
intervals. We call these the regular spaces
in the present construction.
Theorem~\ref{th:cutrr} applies to every
finite-height interval in $\mathcal A$
supported off $S_0$. Indeed the last
assertion of the theorem and the simultaneous
placement argument in Proposition~\ref{prop:cutpoint}
show that all regular spaces supported off
$S_0$ are resolved.
The finite-height regular spaces are dense
in $\mathcal A$. Their closure contains the
generators, is stable under finite scalar
operations by continuity, and contains
each step on any of its finite-height
intervals because the endpoints are regular
and the step itself has finite height.
For a regular $Y$ supported off $S_0$ we
can arrange the approximations off $S_0$
by moving them while fixing its support.

\section{Sections of finite presentations}
\label{sec:cutpresent}

\sectionopening{In this section, we extend the rank formula to
finite presentations. Theorem~\ref{th:cutpresent} computes the
rank after imposing equations and eliminating variables.
Proposition~\ref{prop:cutpresentops} characterizes the order on
presentations by ranks and heights.}

An image can have additional conditions on sections coming from
the domain of the map. We therefore keep both the domain and the
matrix in the presentation.

Work in the limiting system of
\S\ref{sec:cutvalues}. By a presentation we
mean $P=(Y,f)$ where $Y\subseteq(W')^n$ is
regular and of finite height, supported off
$S_0$, and $f$ is a scalar matrix with $n$
columns. Write $b$ for its target arity and put
\[
  B=Y\cap\ker f,\qquad U_P=fY,\qquad
  p(P)=r(U_P),\qquad H(P)=H(Y)-H(B).
\]
Here $B,U_P$ are also regular, of finite
height and supported off $S_0$.
We have $p(P)=l(B,Y)$ and
$H(P)\ge H(U_P)$ by the height inequality
for $f$. The space $U_P$ will be called
the saturation. A space $Y$ by itself
stands for $(Y,1)$.

For every real $w$ write
\begin{equation}\label{eq:cutpresenth}
        h^0(P,w)=\mathcal H(B,Y;w),\qquad
        h^1(P,w)=h^0(P,w)-w p(P)+H(P).
\end{equation}
Both are nonnegative by inserting $B$ and $Y$ in the maximum,
respectively. As $w\to+\infty$, $h^1(P,w)\to0$ by
\eqref{eq:cutrrends}. With $i_{km}$ denoting the inclusion
from width $k$ to width $m$ by adjoining zeros, put
\begin{equation}\label{eq:cutpresentsection}
        \Gamma_k(P)=\lim_{m\to\infty,\ m\ge k}
                i_{km}^{-1}\big(f^{[m]}\Gamma_m(Y)\big),
\end{equation}

where $f^{[m]}$ acts separately at each of the $m$ indices. This
ordinary rank limit exists because the spaces
increase by the padding identities. We have
\[
    \Gamma_k(P)\subseteq\Gamma_k(U_P),\qquad
    i_{jk}^{-1}\Gamma_k(P)=\Gamma_j(P)\quad (j\le k).
\]
For the first assertion use
$f^{[m]}\Gamma_m(Y)\subseteq\Gamma_m(fY)$
and the padding identity again. For the
second take inverse images in
\eqref{eq:cutpresentsection}. In particular
the convention for $f=1$ is consistent.

\begin{thm}\label{th:cutpresent}
The section spaces are constant, and
equivariant under permutations fixing $S_0$
pointwise. Write
\[
              \Gamma_{k,w}(P)=\Gamma_k(P)\cap T_k(w)^{[1]} .
\]
For $w\le k$ we have
\begin{equation}\label{eq:cutpresentrank}
                    r(\Gamma_{k,w}(P))=h^0(P,w).
\end{equation}
For any scalar matrix $a$ with $b$ columns and
$w\le v\le k$,
\begin{equation}\label{eq:cutpresentgen}
 \operatorname{exc}\big(a^{[k]}\Gamma_{k,v}(P),T_k(w)^{[1]}\big)
                    \ge (v-w) r(a U_P)-h^1(P,w).
\end{equation}
\end{thm}

\begin{proof}
Constancy and equivariance follow from
Proposition~\ref{prop:cutsecspace} by the
finite operations and closedness of the
constant family. For $m\ge k$, $w\le k$,
\begin{equation}\label{eq:cutpresenttest}
  \Gamma_m(Y)\cap (f^{[m]})^{-1}T_m(w)^{[1]}
                   =\Gamma_m(Y)\cap\Delta_m(w,B).
\end{equation}
Indeed apply preservation of intersections
and inverse images by $\Delta_m(w,\cdot)$
to $Y\cap f^{-1}0$, use \eqref{eq:cutsecbot}
and intersect with $\Gamma_m(Y)\subseteq
\Delta_m(w,Y)$. The kernel in this space
is $\Gamma_m(B)$ by the corresponding rules
for $\Gamma_m$ and $\Gamma_m(0)=0$.
Write $V_{k,m}(P)$ for the $m$-th term in
\eqref{eq:cutpresentsection}. Padding maps
$V_{k,m}(P)\cap T_k(w)^{[1]}$ bijectively onto
\[
 f^{[m]}\Gamma_m(Y)\cap T_m(w)^{[1]}
 = f^{[m]}\big(\Gamma_m(Y)\cap\Delta_m(w,B)\big).
\]
Indeed $T_m(w)$ is the padded image of $T_k(w)$
for $w\le k$, and the second equality is
\eqref{eq:cutpresenttest}. Subtracting the kernel rank
gives $g_m(w)-r(\Gamma_m(B))$ for the pair $B,Y$.
Both endpoints are resolved, so \eqref{eq:c66_gap} gives
\begin{equation}\label{eq:c67_rate}
 0\le h^0(P,w)-r(V_{k,m}(P)\cap T_k(w)^{[1]})
       \le E_m(B,Y)+E_m(0,B).
\end{equation}
The error tends to zero independently of $w\le k\le m$.
At fixed $k,w$ intersection with $T_k(w)^{[1]}$ is
continuous in rank distance, giving \eqref{eq:cutpresentrank}.

For \eqref{eq:cutpresentgen} let
$Z=\Gamma_{k,v}(P)\cap (a^{[k]})^{-1}T_k(w)^{[1]}$.
By the inclusion in $\Gamma_k(U_P)$ and
\eqref{eq:cutpresenttest} applied to $U_P,a$,
\[
                Z\subseteq
        \Delta_k(w,U_P\cap\ker a)\cap T_k(v)^{[1]} .
\]
Apply \eqref{eq:cutsecdiff} at $x'=w,x=v$ with
lower space zero and upper space $U_P\cap\ker a$.
Since $\Delta_k(v,0)=T_k(v)^{[1]}$ and
$\Delta_k(w,0)=T_k(w)^{[1]}$, the excess of $Z$ over
$T_k(w)^{[1]}$ is at most $(v-w)r(U_P\cap\ker a)$.
This also covers negative shifts. Because scalar
combinations preserve the condition that each column
belongs to $T_k(w)$ and $T_k(w)\subseteq T_k(v)$,
we have $Z\cap T_k(w)^{[1]}=\Gamma_{k,w}(P)$. Hence
\[
           r(Z)\le h^0(P,w)+(v-w)r(U_P\cap\ker a).
\]

The left side of \eqref{eq:cutpresentgen} is
$h^0(P,v)-r(Z)$ by rank-nullity: the map $a^{[k]}$
sends $Z$ onto the intersection of the image with the
target filtration space, and its kernel on $Z$ is its
whole kernel on $\Gamma_{k,v}(P)$. The bound for $r(Z)$ and
\eqref{eq:cutpresenth} give
\[
 h^0(P,v)-r(Z)\ge (v-w)r(aU_P)+h^1(P,v)-h^1(P,w),
\]
since $p(P)-r(U_P\cap\ker a)=r(aU_P)$.
Drop the nonnegative $h^1(P,v)$ to conclude.
\end{proof}

\subsection{Comparing presentations}\label{sec:r25_comparison}
\sectionopening{In this subsection, we compare two presentations by their spaces of sections. Proposition~\ref{prop:cutpresentops} gives the order criterion \eqref{eq:cutpresentorder} and the height identity \eqref{eq:cutpresentexact}.}

For presentations with the same target arity write $P\le Q$ if
$\Gamma_k(P)\subseteq\Gamma_k(Q)$ for
every $k$, and identify presentations
when both inequalities hold. The following
formulas give a finite criterion for the order
and show that the operations used here pass
to the resulting classes.

For $P=(Y,f)$ and $Q=(Z,g)$ use
\[
\begin{split}
  P\cap Q &=\big(\{(y,z)\in Y\times Z:fy=gz\},\ (y,z)\mapsto fy\big),\\
  P+Q &=\big(Y\times Z,\ (y,z)\mapsto fy+gz\big).
\end{split}
\]
The direct product has domain $Y\times Z$
and map $(y,z)\mapsto(fy,gz)$. For compatible
scalar matrices $a,t$, use
\[
     aP=(Y,af),\qquad
     t^{-1}P=\big(\{(x,y):y\in Y,\ tx=fy\},\ (x,y)\mapsto x\big).
\]
All domains are regular and of finite height
by construction. The formulas use these domains even when a
vector has several preimages.

\begin{prop}\label{prop:cutpresentops}
Sections preserve intersections, direct
products and inverse images in these formulas.
For images,
\begin{equation}\label{eq:cutpresentimage}
      \Gamma_k(aP)=\lim_{m\to\infty,\ m\ge k}
                     i_{km}^{-1}\big(a^{[m]}\Gamma_m(P)\big).
\end{equation}

All operations preserve the order. The
saturation $U_P$, rank $p(P)$ and height
$H(P)$ depend only on the class.
We have
\begin{equation}\label{eq:cutpresentorder}
     P\le Q\quad\Longleftrightarrow\quad
     p(P\cap Q)=p(P),\quad H(P\cap Q)=H(P).
\end{equation}
Moreover $p$ and $H$ are modular for this
sum and intersection, and
\begin{equation}\label{eq:cutpresentexact}
        H(P)=H(P\cap\ker a)+H(aP).
\end{equation}
Here $\ker a$ denotes the regular space
with identity presentation.
\end{prop}

\begin{proof}
At width $m$ sections of the domain of
$P\cap Q$ consist of pairs of sections of
$Y,Z$ with the same image by
Proposition~\ref{prop:cutsecspace}. Thus in
\eqref{eq:cutpresentsection} we obtain
the intersection of the two $m$-th terms
and this passes to the rank limit. Direct
products work the same way. For $t^{-1}P$
the free variable $x$ has full section space and satisfies
$t^{[m]}x=f^{[m]}y$.
Taking the inverse image by padding commutes
with this condition, so the $m$-th term
is the inverse image under $t^{[k]}$ of the
$m$-th term for $P$.

For images put $D_{k,m}=i_{km}^{-1}(a^{[m]}\Gamma_m(P))$.
These spaces increase with $m$ by padding of sections of
$P$ and commutation of padding with $a$. For $k\le m\le j$
we have
\[
 V_{k,m}(aP)\subseteq D_{k,m},\qquad
 i_{km}^{-1}\big(a^{[m]}V_{m,j}(P)\big)
                    \subseteq V_{k,j}(aP).
\]
The first inclusion uses $f^{[m]}\Gamma_m(Y)\subseteq
\Gamma_m(P)$. For the second, write $i_{km}z=a^{[m]}u$
and $i_{mj}u=f^{[j]}y$ with $y\in\Gamma_j(Y)$.
Then $i_{kj}z=(af)^{[j]}y$. Fixing $k,m$ and letting
$j$ tend to infinity gives $D_{k,m}\subseteq\Gamma_k(aP)$
by rank continuity of images and inverse images. Thus
$D_{k,m}$ lies between $V_{k,m}(aP)$ and its increasing
limit. Letting $m$ tend to infinity proves
\eqref{eq:cutpresentimage}. This argument compares both
families to one limit and requires no interchange of
limits. It proves order preservation for images, hence
also for sums by applying the addition matrix to a product.

If $P\le Q$, then
\[
      \Gamma_k(P)\subseteq\Gamma_k(U_P)\cap
                    \Gamma_k(U_Q)=\Gamma_k(U_P\cap U_Q).
\]
Divide ranks by $k$ and let $k\to\infty$
using \eqref{eq:cutpresentrank} and
\eqref{eq:cutrrends}. This gives $U_P\subseteq U_Q$.
In particular both $U_P$ and $p(P)$ are
class invariants. The height is recovered
from
\begin{equation}\label{eq:cutpresentasym}
          r(\Gamma_k(P))=k p(P)-H(P)+o(1).
\end{equation}
For arbitrary $P,Q$ of the same target arity put
$e_k=\operatorname{exc}(\Gamma_k(P),\Gamma_k(Q))$.
For $m\ge k$ the two padded spaces are obtained by
intersecting the width-$m$ spaces with the same coordinate
subspace $L$. Writing $X=\Gamma_m(P)$ and $Z=\Gamma_m(Q)$,
rank modularity gives
\[
 e_k=r((X\cap L)+Z)-r(Z)\le r(X+Z)-r(Z)=e_m .
\]
Since sections preserve intersections,
\eqref{eq:cutpresentasym} yields
\[
 e_k=k\big(p(P)-p(P\cap Q)\big)+H(P\cap Q)-H(P)+o(1).
\]
Thus $P\le Q$ forces both coefficients to vanish.
Conversely their vanishing gives $e_k\to0$, hence
$e_k=0$ at every width by monotonicity. This proves
\eqref{eq:cutpresentorder}. More generally,
$U_{P\cap Q}=U_P\cap U_Q$ by the defining equations, so
\begin{equation}\label{eq:c68_excess}
 \sup_{k\ge1}e_k=
 \begin{cases}
 H(P\cap Q)-H(P),& U_P\subseteq U_Q,\\
 +\infty,& U_P\not\subseteq U_Q.
 \end{cases}
\end{equation}
Indeed a proper inclusion $U_P\cap U_Q\subsetneq U_P$
gives a strictly positive linear coefficient. In particular
if $P\le Q$ and $p(P)=p(Q)$, applying this formula in
reverse order gives $H(P)\ge H(Q)$, with equality only
when $Q\le P$.

The saturation commutes with each of the
finite operations by solving the displayed
linear equations, so $p$ is modular.
For the height put $B_f=Y\cap\ker f$
and $B_g=Z\cap\ker g$, and write $D$
for the domain of $P\cap Q$. The kernel
for the sum presentation is $D$ after
negating the second coordinate, a change
preserving height. The kernel for the
intersection is $B_f\times B_g$. Thus
\begin{align*}
   H(P+Q)&=H(Y)+H(Z)-H(D),\\
   H(P\cap Q)&=H(D)-H(B_f)-H(B_g).
\end{align*}

For $P\cap\ker a$ the domain is a graph
over $Y\cap\ker(af)$ with scalar maps in
both directions, hence of that height. Its
kernel is isomorphic by scalar maps to $B_f$, so has height
$H(B_f)$. This gives
\eqref{eq:cutpresentexact} on adding
$H(aP)=H(Y)-H(Y\cap\ker(af))$.
\end{proof}

For a scalar map $a$ from the target of $P$ to that of
$Q$ we obtain the more general identity
\begin{equation}\label{eq:c68_fibre}
 H(P\cap a^{-1}Q)+H(aP+Q)=H(P)+H(Q).
\end{equation}
Indeed apply \eqref{eq:cutpresentexact} to the map
$(u,v)\mapsto au-v$ on the direct product of $P,Q$.
The height of this product is the sum of the heights
by the direct product formulas for domains and kernels.
Its image is $aP+Q$ since negation preserves $Q$.
Its kernel on the product is the graph over $P\cap a^{-1}Q$:
at each width the sections are precisely the pairs
$(u,a^{[k]}u)$ with $u\in\Gamma_k(P\cap a^{-1}Q)$
by the intersection and inverse image identities.
These graphs have the same ranks as their domains at
every width, hence the same heights by
\eqref{eq:cutpresentasym}. This proves \eqref{eq:c68_fibre}.

The operations $P\cap Q$ and $P+Q$ give
the meet and join for this order.
For the sum, both summands are below it
by the matrix inclusions, and if $P,Q\le F$
then $P+Q\le F+F=F$ by order preservation
and the linearity of each $\Gamma_m(F)$.
The equality also follows directly from
\eqref{eq:cutpresentimage}.
Thus \eqref{eq:cutpresentorder} gives
an order criterion in terms of the rank and
height of finite spaces with scalar equations.
It includes the case of two presentations
of one saturation with different heights.

\paragraph{A description by all images below a presentation.}
The choice of a single presentation in
\eqref{eq:cutpresentsection} gives the same answer as
allowing lifts through every smaller image. In this
paragraph we may also admit domains of finite height
supported off $S_0$ that are merely resolved. Indeed
\eqref{eq:cutpointfibre} gives closure under the scalar
operations used above, and Theorem~\ref{th:cutrr} applies
to the resulting kernels and domains. The proofs of
Theorem~\ref{th:cutpresent} and
Proposition~\ref{prop:cutpresentops} therefore still apply.

Fix $P$ and $k$. Consider the constant subspaces $L$
of the width-$k$ target for which there is a presentation
$Q=(Z,g)$ of the same target arity with
\[
 p(Q\cap P)=p(Q),\qquad H(Q\cap P)=H(Q),\qquad
 i_{km}L\subseteq g^{[m]}\Gamma_m(Z)
          \quad\text{for all sufficiently large }m .
\]
The last condition is equivalent to $L\subseteq V_{k,m}(Q)$
for some $m\ge k$, by monotonicity. This family contains
zero and is directed under sums. Indeed take $Q+Q'$ for
two such subspaces. It is below $P$ by \eqref{eq:cutpresentorder}
and the join property. At a common large width, lifts in
the two domains give a lift in their direct product by
Proposition~\ref{prop:cutsecspace}, with the sum as image.

Every such $L$ lies in $\Gamma_k(Q)\subseteq\Gamma_k(P)$
by the order criterion. Conversely each $V_{k,m}(P)$
is constant by closure under scalar images and inverse
images, and is itself a member, with $Q=P$.
Their increasing rank limit is contained in any upper
bound by closedness of inclusion. Hence $\Gamma_k(P)$
is the least upper bound of the entire family. This
comparison uses the finite order criterion only after
proving it from the single presentation formula.

\subsection{The error in taking images at a fixed width}
\label{sec:c69}
\sectionopening{In this subsection, we quantify how far
taking sections commutes with scalar images and sums.
The bound also controls the approximants to the moving
kernels in Theorem~\ref{th:cutgenerickernel}.}

\begin{prop}\label{prop:c69}
Let $P$ be a presentation, $a$ a scalar matrix on its
target, $K=P\cap\ker a$, and $w\le k$. Then
\begin{equation}\label{eq:c69_image}
\begin{aligned}
 0&\le\operatorname{exc}\big(\Gamma_{k,w}(aP),
                         a^{[k]}\Gamma_{k,w}(P)\big)\\
  &=h^1(K,w)+h^1(aP,w)-h^1(P,w)\le h^1(K,w).
\end{aligned}
\end{equation}
For two presentations with the same target,
\begin{equation}\label{eq:c69_sum}
 \operatorname{exc}\big(\Gamma_{k,w}(P+Q),
             \Gamma_{k,w}(P)+\Gamma_{k,w}(Q)\big)
             \le h^1(P\cap Q,w).
\end{equation}
In both cases the second space lies in the first.
At $w=k$ the excess tends to zero as $k$ tends to
infinity with the data fixed. If the kernel in the
first assertion or the intersection in the second has
height zero, the corresponding spaces agree at every
width and shift.
\end{prop}
\begin{proof}
For $P=(Y,f)$ the definition gives
\[
 h^1(P,w)=\max_{Y\cap\ker f\subseteq Z\subseteq Y}
        \{H(Y)-H(Z)-w(r(Y)-r(Z))\}.
\]
Replacing $f$ by $af$ raises the lower endpoint, so
$h^1(aP,w)\le h^1(P,w)$. The inclusion for the image
follows from \eqref{eq:cutpresentimage} at its initial
width and preservation of the column condition under
scalar matrices. The kernel on the filtered source is
$\Gamma_{k,w}(K)$ by preservation of intersections
and inverse images. Consequently the excess is
\[
 h^0(aP,w)-h^0(P,w)+h^0(K,w).
\]
Use $p(P)=p(K)+p(aP)$ and \eqref{eq:cutpresentexact}
to cancel the rank and height terms in
\eqref{eq:cutpresenth}, proving \eqref{eq:c69_image}.

Apply this result to addition on the direct product
of $P,Q$. Its filtered sections are the direct product
of their filtered sections. The kernel has the same
$h^1$ as $P\cap Q$: its sections at every width are
the pairs $(u,-u)$ with $u$ a section of the intersection,
and the column condition is preserved in both directions.
Thus the filtered ranks agree, and equality of the ranks
and heights of the presentations follows from
\eqref{eq:cutpresentasym}. This proves \eqref{eq:c69_sum}.

At $w=k$ the filtration is full and the error bounds
tend to zero by \eqref{eq:cutrrends}. If $H(K)=0$ and
$w\ge0$, then $h^0(K,w)\le w p(K)$ by inclusion of
sections in those of the saturation and
Corollary~\ref{cor:cutsecrk}, so $h^1(K,w)=0$.
The same argument applies to $P\cap Q$. For $w<0$
the filtration is zero by monotonicity and $T_k(0)=0$.
\end{proof}

For $m\ge k$, put $D_{k,m}=i_{km}^{-1}
(a^{[m]}\Gamma_m(P))$ as in the proof of
Proposition~\ref{prop:cutpresentops}. We obtain
\begin{equation}\label{eq:c69_padding}
  \operatorname{dist}\big(\Gamma_k(aP),D_{k,m}\big)
                      \le h^1(P\cap\ker a,m).
\end{equation}
Indeed the smaller space is contained in the larger,
and both are inverse images under the same padding map.
The induced map of their quotient into the quotient at
width $m$ is injective. Equivalently, intersecting nested
spaces with the same coordinate subspace cannot increase
their rank difference, as in \eqref{eq:c68_excess}.
Now use \eqref{eq:c69_image} at width and shift $m$.

\section{Arithmetic generators and the constant family}
\label{sec:cutarith}

\sectionopening{In this section, we prove that the transported
arithmetic generators with constants $\mathcal C$ have fixed family
$\mathcal A_0$ (Proposition~\ref{prop:cutarith}).
Theorem~\ref{th:cutarithcopy} constructs an isometric copy in
$\mathcal C$ with prescribed constants. Corollary~\ref{cor:cutarithwindow}
identifies the two families after specialization and translation.}

We retain the hypotheses of Proposition~\ref{prop:cutscale}, including
Hypothesis~\ref{hyp:bitprice} in the construction of the system.
Consider the two changes of scale in
\S\S\ref{sec:cutrobust} and \ref{sec:cutvalues}.
Use the notation $\Theta$ for the length
map between these changes and $\Theta'$
for the final length map.
Write $\mathcal C$ for the constants of
\S\ref{sec:cutvalues}. Thus a space of
$\mathcal C$ has representatives of height
zero in the intermediate system. We do not assume that all neutral spaces in the
final system have such representatives. Throughout this
section generation over $\mathcal C$ means that only members of
$\mathcal C$ are adjoined as constants.

\begin{prop}\label{prop:cutarith}
In the final system, generate a closed
family $\mathcal L_0$ by the twice transported
$B,A$ of \S\ref{sec:cutdescent} and the
constants $\mathcal C$, using finite scalar
operations and all site permutations.
The real and Galois actions preserve this
family, and
\[
                          \mathcal L_0^{G_\Q}=\mathcal A_0.
\]
The assertions of Corollary~\ref{cor:cutpack}
hold with $\mathcal C,\mathcal L_0,\mathcal A_0$
as constants, full family and fixed family,
respectively. The implication from
\eqref{eq:cutreturntest} to the period
and Frobenius conclusions of
\S\ref{sec:cutreturns} holds with these
families and $H_\omega$ defined using
$\mathcal A_0$.
\end{prop}

\begin{proof}
The actions of Proposition~\ref{prop:cutscale}
fix every member of $\mathcal C$, since
these are neutral in the final system.
The formulas on the other generators give
stability. Under \eqref{eq:cutscaleembed} an intermediate neutral
space is represented by its constant sequence since translation
fixes it. In particular all neutral coefficients in the original
finite expressions for the decompositions $(P_g)$ of
Lemma~\ref{lem:cutdespart} belong after both embeddings to
$\mathcal C$. Thus each transported decomposition still belongs to
the finite expressions over $\mathcal C$.

Likewise the projections $Q_i$ and matrix units of
Theorem~\ref{th:cutpack} become constants. The partial sums
defining $\Theta'$ therefore belong to $\mathcal L_0$ and are
Galois invariant. Taking limits and translating gives
$\mathcal A_0\subseteq\mathcal L_0^{G_\Q}$. Conversely, intersecting
$\Theta'(0)$ with the transported $Q_i$ and applying the
corresponding matrix units recovers each transported $U_i$ in
$\mathcal A_0$.

Let $X$ be an invariant finite expression over $\mathcal C$ at
a finite level with group $G$. Move the transported decomposition
by a permutation $\sigma$ off all the supports occurring in $X$,
including the supports of its constant coefficients. Write
$P'=\sigma P$. As in \S\ref{sec:cutdescent}, the operation
\[
 D_{P'}(Z)=\bigoplus_{g\in G}\big(Z^g\cap(P'_g)^k\big)
 \qquad (Z\text{ of arity }k)
\]
commutes with finite scalar operations on the indicated supports
by Lemma~\ref{lem:cutdescommute}. It fixes each coefficient and $X$.
For a permuted initial value $\tau Z$ at a rational time,
$D_{P'}(\tau Z)$ is a permutation of a transported $U_i$.
Indeed one permutation can agree with $\sigma$ on the support
of $P$ and with $\tau$ on that of $Z$, since these two supports
are disjoint both before and after the prescribed moves. Continuity
gives membership in $\mathcal A_0$ also at real times. Applying
$D_{P'}$ throughout the expression gives $X\in\mathcal A_0$.

For a general invariant, first approximate by a finite expression
over $\mathcal C$ and fix its level. The finite expressions at
this level form a lattice stable under $G$. Lemma~\ref{lem:fieldbest}
gives invariant approximations arbitrarily close to the same
infimum of distances. Closedness proves the reverse inclusion.
At each finite level the reconstruction formula
\[
 Z=\bigoplus_{g\in G}\big((P'_g)^k\cap D_{P'}(Z^{g^{-1}})\big)
\]
recovers every $Z$ there from the invariants and the decomposition
moved off its support. The transported separating maps still
separate every nonidentity element, and each finite expression uses only
one sufficiently large finite level. This proves the remaining assertions of
Corollary~\ref{cor:cutpack} for these families.

For the last assertion, the probability
laws and contractions of
Theorem~\ref{th:cutpath} in the final
system restrict to the smaller families.
The proof of Lemma~\ref{lem:cutreturnfree}
uses $\Theta'$ and the approximate return
bound on the fixed family, which still holds
by restriction. To lift a period, apply the proof of
Theorem~\ref{th:cutconj} on these finite levels and then
Lemma~\ref{lem:r23_lift} with the smaller invariant family.
Only the fixed-family identity, the action, closure and products
of disjoint copies are needed. The separating maps and their
positive-depth estimates are retained by
Proposition~\ref{prop:cutscale} with the same divisors at the
places. Thus Lemma~\ref{lem:r22_finer} applies in the final system,
and the proof of Theorem~\ref{th:cutreturns} gives the stated
implication. Here a separation
estimate need only determine
periods on $\mathcal A_0$.
\end{proof}

\subsection{Generic copies with prescribed constants}\label{sec:r25_copies}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutarithcopy} by taking a diagonal sequence inside the intermediate system first. This ensures that the final representatives have height zero before the second change of scale.}

In both changes of scale allow also the
varying divisor sequences of
\eqref{eq:strdiv}, with the corresponding
scales in place of $e_j$. Including these divisors changes
neither the rank system nor its heights. Indeed a representative
is retained by a condition on height alone.
The limiting volume is still the normalized
limit of the volumes by the Lipschitz
estimate, and all finite disjoint splittings
hold term by term. The proof in
\S\ref{sec:stretch} of the compact interval
argument for modified degrees uses only convergence of
the normalized norms of the divisors.
Scalar comparisons with ordered twists
hold in every term. Thus
\eqref{eq:cutscaleloc} holds with $D$ on
the left represented by any sequence
of effective divisors $D_j$ of bounded
rescaled norm and positive limiting degree, and with $D_j$ in place
of $\lambda_j D$ on the right, ignoring
the exceptional indices of nonpositive degree.
As in \eqref{eq:strdiv} the norm is the
degree of the absolute value. These rules
apply also to the specialization arguments
of \S\S\ref{sec:cutfiber}--\ref{sec:cutlaw}.

Fix a countable group $\Pi$ of site
permutations and any countable collection
$\mathcal D$ of members of $\mathcal C$,
of possibly different arities.
Let $\mathcal E$ be the closed family
generated by $\mathcal D$, the values of
$\Theta'$ and zero and full spaces under
finite scalar operations and $\Pi$.
This is separable and stable under real
translations. For $X\in\mathcal E$ write
$X_t$ for its real translate.

\begin{thm}\label{th:cutarithcopy}
There is an isometric map $y:\mathcal E
\to\mathcal C$ preserving ranks, the finite
operations and $\Pi$, fixing $\mathcal D$.
The spaces $y\Theta'(t)$ have a common
countable support off $S_0$.

There are effective divisors $D(I)$, of
degree $|I|$ for bounded half-open intervals
$I=(a,b]$ with rational $a<b$, additive under
subdivision and disjoint for disjoint
intervals, such that
\begin{equation}\label{eq:cutarithwindow}
     d_{D(I),+}(X,yY)=
        \frac{1}{|I|}\int_I\operatorname{dist}(X_{-s},Y)\,ds
                         \qquad(X,Y\in\mathcal E)
\end{equation}
for pairs of the same arity. In particular
replacing every $\Theta'(t)$ by $y\Theta'(t)$
in any rank calculation with the prescribed
constants, finite operations and permutations
in $\Pi$ preserves the result.
\end{thm}

\begin{proof}
Choose neutral representatives of the
prescribed constants in the intermediate
system. Fix a finite expression $E$ over
these constants at rational times. In the
intermediate system at index $m$, make the
substitutions $\Theta'(t)\mapsto\Theta(\log c+t)$
and replace each prescribed constant by its
representative. Write $E_m$ for this
subspace and $E_m(z)$ for the result after
adding $z$ to all the times. Thus
$[E_m(z)]=E_z$ for every fixed $z$. Here
$E_z$ denotes translation of the final
value of the expression.

There are constants $C_E,L_E$ independent
of $m$ such that
\begin{equation}\label{eq:cutarithuniform}
\begin{aligned}
        H(E_m(z))&\le C_E c e^z ,\\
 d_{h c e^z\log p\,P_{\Q,p}}
             (E_m(z+\log p),E_m(z))&\le L_E h
\end{aligned}
\end{equation}
for each $h>0$ and all sufficiently large
$p$, uniformly in $z$ and $m$.

Indeed the normal form \eqref{eq:trnormal}
uses the same finite product for every $m$,
with some neutral constraint that may vary.
For this product the estimates follow by
adding \eqref{eq:cutpackht} and
\eqref{eq:cutpacklin}, using $he^{-t}$ for a factor at time
$t$, since $(he^{-t})e^{\log c+t+z}=hce^z$. Sum the corresponding
height bounds, absorbing the fixed factors $e^t$ into $C_E$.
Intersection with a neutral space and scalar projection preserve
this upper bound. The argument following \eqref{eq:trnormal}
gives at each of these two operations a
distance bound at most twice the preceding
one plus $2C_E/(h\log p)$.
Indeed the ranks are constant along each
orbit and the constraint has height zero.
If $L$ is the sum of the coefficients for the product, take
$p$ large enough that $2C_E/(h\log p)\le h$. The successive
bounds are $(2L+1)h$ and $(4L+3)h$. This proves
\eqref{eq:cutarithuniform} without requiring
any bound on the complexity of the individual
neutral representatives.

For fixed $m$, use the prime intervals
$D(T,I)$ of \S\ref{sec:fieldlow} in the
intermediate system. For two expressions
$E,F$ of the same arity and fixed $h>0$,
\begin{equation}\label{eq:cutarithpre}
 \begin{split}
 \limsup_{T\to\infty}\ \bigg|&
       d_{hc D(T,I)}(E_m,F_m(-T))\\
     &-\frac1{|I|}\int_I
             \operatorname{dist}(E_m(-s),F_m)\,ds\bigg|
                           \le L_E h .
 \end{split}
\end{equation}
To see this, for $s=\log p-T\in I=(a,b]$
first replace $E_m$ by $E_m(-\log p)$ at
depth $hc(\log p)/p$ on $P_{\Q,p}$. The change in distance
is at most $L_E h$ by \eqref{eq:cutarithuniform} at $z=-\log p$.

Since $e^{-T}=e^s/p$, the difference between ordinary and reduced
distance on this
pair is bounded by
$2(C_E+C_F e^b)/(h\log p)$ by
\eqref{eq:divdistloss}, and ordinary distance
equals $\operatorname{dist}(E_m(-s),F_m)$
by the intermediate translation action.
Use disjoint additivity and the prime interval
limit as for \eqref{eq:fieldlowpre}.
In particular the constant on the right of
\eqref{eq:cutarithpre} is uniform in $m$.

Take a diagonal \emph{inside} the
intermediate system for each $m$. This is
essential to obtain representatives that
are neutral there. That system was itself
formed as a limit with shifts $\xi_j$.
For all positive integers $T$ represent
the spaces $\Theta(\log c+t-T)$ for rational
$t$ by sequences attaining their heights.
Take them off $S_0$ at every index $j$ by
moving the extra supports as in
\S\ref{sec:cutvalues}. This is possible
because $\Theta$ has common support $S$
off $S_0$. Represent the prescribed neutral
coefficients once and for all at this $m$,
independently of $T$. For each fixed $T$
the following are limits over $j$.
\begin{enumerate}
\item The ranks of the finite expressions
$E_m(-T)$, read on these representatives.
\item The normalized heights of the representatives of
$\Theta(\log c+t-T)$ before the intermediate limit.
\item The distances in \eqref{eq:cutarithpre}
for rational $h>0$ and rational intervals
with $D(T,I)$ nonzero, using representatives
of $E_m$ independent of $T$ and the divisors
$hc e^{\xi_j}D^{\rm old}(T,I)$ at index $j$.
Here $D^{\rm old}(T,I)$ is the same prime
sum before the intermediate change of scale.
\end{enumerate}

Here the enumeration is of tests with a free integer parameter
$T$, not of separate tests for each fixed value of $T$. Use one
representative per generator at each $T$, evaluating every
expression, including its permutations and intersections, on these
same representatives. In the third test the first argument is always the
fixed representative of $E_m$, and only the second argument uses
the translated representatives. The tests are countable since the scalar
field, prescribed coefficients, group $\Pi$, rational parameters
and finite words over these alphabets are countable.

For each $n\ge1$ let $A_n$ consist of indices $j$ at which the
first $n$ tests, evaluated at $T=n$, have errors less than $1/n$,
omitting an interval test if its divisor is zero. Each $A_n$
belongs to the inner ultrafilter by finite intersection. Put
\[
 T(j)=\max\big(\{1\}\cup\{n\le j:j\in A_n\}\big).
\]
For every $N\ge2$, on $A_N\cap\{j\ge N\}$ we have $T(j)\ge N$
and $j\in A_{T(j)}$. Thus the error of each fixed applicable
test tends to zero along the inner ultrafilter, with the very
same choice of $T(j)$ for every interval and depth. For any fixed $I$ the
prime sum is nonzero for all sufficiently large $T$ by the prime
interval limit, so the corresponding comparisons are eventually
applicable. All the selected classes of the translates of $\Theta$
are neutral, since $Ce^{\log c+t-T(j)}\to0$ for fixed $m$.
Denote by $y_m(E_m)$ evaluation
of the expression on these classes and the
unchanged neutral coefficients. This is
well defined on the values, since all ranks
are preserved by translation and by the
first diagonal comparisons, also for
intersections of two expressions.

In detail, write $\widetilde E_m$ for the class obtained by
this substitution. For every two expressions of equal arity,
\[
 r(\widetilde E_m\cap\widetilde F_m)
 =\lim_j r(E_m(-T(j))\cap F_m(-T(j)))=r(E_m\cap F_m),
\]
where the first equality uses the test for the intersection
and the second uses simultaneous translation with fixed neutral
coefficients. Taking also $E=F$ gives the individual ranks.
Hence the rank distance is unchanged, so two descriptions
of the same argument give the same value. Substitution on the
common arguments respects finite operations and $\Pi$ already
before taking classes. There is a common support off $S_0$
for the selected translates of $\Theta$ by countability.
With the divisors
\[
      D_m(I)=\big(e^{\xi_j}D^{\rm old}(T(j),I)\big)_j
\]
of degree $|I|$, the last comparisons and
\eqref{eq:cutarithpre} give
\[
 \left| d_{hcD_m(I)}(E_m,y_m(F_m))
     -\frac1{|I|}\int_I
        \operatorname{dist}(E_m(-s),F_m)\,ds\right|\le L_E h.
\]

Finally set $D(I)=(c D_m(I))_m$ and
$yE=[y_m(E_m)]$. The degree, disjointness
and additivity assertions follow immediately,
and rank preservation gives well-defined
isometric maps into $\mathcal C$ respecting
all the operations and $\Pi$. The integrals
converge along the outer ultrafilter to the
one in \eqref{eq:cutarithwindow} for the two
limiting expressions. To see this, write
$u_m(s)=\operatorname{dist}(E_m(-s),F_m)$ and
$\omega(\delta)=\sup_{|v|\le\delta}
\operatorname{dist}(\Theta(v),\Theta(0))$.
If the normal form uses $q$ translated factors, then
\[
 |u_m(s)-u_m(t)|\le q\,\omega(|s-t|).
\]
Indeed translation acts isometrically on each orbit, product
distances add, and intersection with the same constraint and
projection contract rank distance. This bound passes to the
pointwise outer limit $u(s)=\operatorname{dist}(E_{-s},F)$.
On a finite $\delta$-net of the closed interval the maximum
error tends to zero along the outer ultrafilter by finite
intersection. The supremum error is at most this maximum plus
$2q\,\omega(\delta)$, proving uniform convergence along that
ultrafilter and hence convergence of the integrals.

The left distance converges to
$d_{hD(I)}(E,yF)$ by the varying divisor
rule. Let $h$ decrease to zero through the
rationals, and then extend from the finite
expressions at rational times by continuity
and contraction. This proves
\eqref{eq:cutarithwindow}. The asserted
support property holds by taking a countable union over $m$ and
rational times and then using continuity.
\end{proof}

\subsection{Exact coincidence on a parameter interval}\label{sec:r25_interval}
\sectionopening{In this subsection, we refine the interval in Theorem~\ref{th:cutarithcopy} by bisection and obtain exact equality for one random translate, simultaneously on the separable family (Corollary~\ref{cor:cutarithwindow}).}

\begin{cor}\label{cor:cutarithwindow}
Fix $I$ as in Theorem~\ref{th:cutarithcopy}.
On a probability space there are comparison
maps $\phi_\omega$ with the infinitesimal
law at $D(I)$, and a uniformly distributed
real $s_\omega$ on $I$ up to endpoints, such
that, almost surely, simultaneously on
$\mathcal E$,
\begin{equation}\label{eq:cutarithmeet}
                 \phi_\omega X=\phi_\omega(y(X_{-s_\omega})).
\end{equation}
In particular
$\phi_\omega\Theta'(t)=
\phi_\omega(y\Theta'(t-s_\omega))$ for all $t$.
\end{cor}
\begin{proof}
Use successive bisections of $I$, with the
divisors of the pieces. The compatible
probability construction in
Theorem~\ref{th:cutpath} works with these
finite partitions in place of the places
in a tower. Indeed at every refinement the
divisors sum disjointly to their parent.
Use weights $|J|/|I|$ for a piece $J$,
so the expectation of the rank of each expression on
its path event is $|J|/|I|$ times the
infinitesimal rank at $D(J)$.

The nested closed intervals of a path
meet in a single point $s_\omega$. It is
measurable as a limit of the midpoints,
and it has the uniform law by the lengths
of the pieces. Each endpoint has zero
probability, by enclosing it in at most
two adjacent pieces at each level.

For fixed $X\in\mathcal E$ let $\omega_X(\delta)$
be the supremum of $\operatorname{dist}(X_t,X)$
for $|t|\le\delta$. On the event for $J$
of midpoint $a_J$, the mean distance
between the images of $X$ and $y(X_{-a_J})$
is at most $\omega_X(|J|)$ conditionally
on that event, by \eqref{eq:cutarithwindow}.
Replacing $a_J$ by $s_\omega$ changes this distance by at most
$\omega_X(|J|)$ by isometry of $y$ and contraction of $\phi_\omega$.
At subdivision depth $n$ the midpoint approximation is measurable,
and its uniform error tends to zero. The limiting distance is
therefore measurable and has expectation at most
$2\omega_X(2^{-n}|I|)$ for every $n$, hence zero.
Intersect the resulting full-measure sets
for a countable dense subset, in all arities,
and use continuity to get
\eqref{eq:cutarithmeet}.
\end{proof}

This construction gives positive mass for
the indicated coincidence with a generic
copy, with respect to the divisors of these
intervals. It does not by itself imply that
the vanishing conditions given by the
intervals can be imposed by regular finite
presentations. This distinction will matter
when using the rank formula to obtain uniform
separation.

\section{Generic evaluation and moving systems of equations}
\label{sec:cutgeneric}

\sectionopening{In this section, we extend the evaluation of
Theorem~\ref{th:cutarithcopy} to commute with every site permutation
(Proposition~\ref{prop:cutgeneric}). Its linearity is required only
on a separable domain. Theorem~\ref{th:cutgenerickernel} computes
section spaces for a moving system of equations on that domain.}

\subsection{Definition and existence}\label{sec:r25_points}
\sectionopening{In this subsection, we specify where evaluation preserves the operations, prove existence in Proposition~\ref{prop:cutgeneric} and show in Lemma~\ref{lem:cutgenericpure} that agreement on the length map suffices on the whole domain.}

In this section a point consists of a
separable closed subfamily $\mathcal E$
of $\mathcal A_0$, closed under the finite
scalar operations and translations and
containing $\Theta'(t)$ for all real $t$,
generated as a closed family by some
constants and some permuted copies of the
values of $\Theta'$ using the finite scalar
operations, and a map $y$ on $\mathcal A_0$ taking
values in $\mathcal C$. Require that $y$
preserve arities, fix all of $\mathcal C$
and commute with all site permutations.
On its domain of linearity $\mathcal E$
it must preserve ranks and the finite
operations. In particular it is isometric
there. No preservation of rank is required
outside this domain. We write $y$ also for
the point, and $\mathcal E_y$ for its domain.
Every $yX$ has all the supports of $X$,
by the permutation identity.

A property holds \emph{generically} if there
is a countable set of members of $\mathcal A_0$
such that the property holds whenever
$\mathcal E_y$ contains this set. Countably
many generic properties hold simultaneously
generically, by taking the union of their
countable sets.

For $t\in\R$ let $y^t X=y(X_t)$ with the
same domain. This is again a point since
translations commute with the operations
and permutations and fix the constants.
The set of points specified by domain
containments is invariant under every
such translation.

\begin{prop}\label{prop:cutgeneric}
Given any countable subset of $\mathcal A_0$,
a point exists whose domain contains it.
One can use the map of
Theorem~\ref{th:cutarithcopy} on a suitable
$\mathcal E$ containing the subset, with
\eqref{eq:cutarithwindow} and
\eqref{eq:cutarithmeet} unchanged there.
\end{prop}
\begin{proof}
Every member of $\mathcal A_0$ is the rank
limit of a sequence of finite expressions.
Thus the given set is covered by the
$\mathcal E$ of Theorem~\ref{th:cutarithcopy}
by using all constants and site permutations
in those sequences and the countable group
the latter generate. This domain has the
generation property because permutations
can be moved to the individual generators.
Denote the map on $\mathcal E$ by $y_0$.
Choose one comparison $\phi$ and offset $s$ for which
\eqref{eq:cutarithmeet} holds on the whole domain.
Moreover $\phi$ is simultaneously isometric on
all constants, even those outside $\mathcal E$.
For every pair $K,L$ of constants of the same arity,
neutrality gives
$d_{D(I),+}(K,L)=\operatorname{dist}(K,L)$.
Thus in the system of expressions at $D(I)$ the reduction of
$K\cap L$ is the intersection of the reductions, by
the extremal equality of \S\ref{sec:cutlaw}. Every
rank used at a subdivision factors through this system
of expressions. Indeed the parent distance of two expressions is the
weighted sum of their child distances by
\eqref{eq:cutlawadd}, with strictly positive weights.
Zero distance therefore descends to each child.
In particular the intersection identity survives every
choice of rank in the finite experiments and their limit.
Direct reductions retain their ranks, so the distance
formula using the three ranks of $K,L,K\cap L$ gives
the assertion for every realization. Only the agreement
on $\mathcal E$ requires the countable dense set in
Corollary~\ref{cor:cutarithwindow}.

For arbitrary $X\in\mathcal A_0$ define
$yX$ as the unique member $K\in\mathcal C$
of that arity satisfying
\[
                           \phi(X_s)=\phi(K)
\]
if it exists, and zero otherwise.

Uniqueness follows from the isometry on
$\mathcal C$. This formula agrees with the
old $y$ on the whole domain by
\eqref{eq:cutarithmeet} applied to $X_s$.
It fixes each constant. Since $\phi$ and
translation commute with site permutations,
both existence and the chosen value are
equivariant. Explicitly, a solution $K$ for $X$ gives
$gK$ for $gX$, and $g^{-1}$ gives the converse. If
there is no solution, the chosen zero is fixed by $g$.
This proves the proposition.
\end{proof}

\begin{cor}\label{cor:c71}
For fixed $y_0$ as in the proof, all choices of comparison
and offset there give the same point values on
\[
 \mathcal U=\overline{\mathcal C\ \cup\
          \bigcup_g g\mathcal E},
\]
where $g$ runs over all site permutations and closure is
in rank distance in each arity. The common map is a contraction
there and is isometric on each $g\mathcal E$.
\end{cor}
\begin{proof}
Before closure the values are forced, namely $K$ on
constants $K$ and $g y_0 X$ on $gX$ for $X\in\mathcal E$.
In each case the defining equation has a solution.
Whenever $A,B$ have solutions of the same arity we have
\[
 \operatorname{dist}(yA,yB)
 =\operatorname{dist}(\phi(A_s),\phi(B_s))
 \le \operatorname{dist}(A,B)
\]
by the constant isometry, contraction of the comparison
and translation invariance. Along a convergent sequence
from the union, the values thus converge in the closed
constant family. Continuity of translation and comparison
shows that this limit solves the equation at the limit
argument, hence is the prescribed value for every choice.
Isometry on each copy follows from that of $y_0$ and the
site action. This argument gives no joint preservation of
intersections between different copies.
\end{proof}

\begin{lem}\label{lem:cutgenericpure}
Let $\phi$ be any comparison from the
infinitesimal constructions above, preserving
the operations on the constant family.
If $y$ is a point and for some $s$ we have
\[
                \phi(\Theta'(t))=\phi(y\Theta'(t-s))
                                         \quad(t\in\R),
\]
then $\phi(X)=\phi(y(X_{-s}))$ for all
$X\in\mathcal E_y$. The parameter $s$ is
unique.
\end{lem}
\begin{proof}
On $\mathcal E_y$ compare $\phi$ with
$\psi(X)=\phi(y(X_{-s}))$. The latter preserves ranks and the
finite operations since $y$ takes values in $\mathcal C$ and
$\phi$ preserves the operations there. The maps agree on the
constant generators and
on each permuted generator, by the hypothesis
and the permutation identity. For $X,Z$ on which the two maps
agree we have
\[
 \phi(X\cap Z)\subseteq\phi(X)\cap\phi(Z)=\psi(X\cap Z).
\]
Equality follows since both ends have rank $r(X\cap Z)$.
Products are preserved by both maps. For a scalar matrix $f$,
Theorem~\ref{th:cutstates} gives $f\phi(X)\subseteq\phi(fX)$.
Applied to $f^{-1}Z$ this gives
$f\phi(f^{-1}Z)\subseteq\phi(ff^{-1}Z)\subseteq\phi(Z)$.
Hence
\[
  \psi(fX)\subseteq\phi(fX),\qquad
  \phi(f^{-1}Z)\subseteq\psi(f^{-1}Z).
\]
Again the ranks agree. Sums are images of products. Use continuity for the closed
domain. Uniqueness follows since $\phi$
preserves constant distances, $y$ preserves
distances on $\mathcal E_y$, and $\Theta'$
is injective.
\end{proof}

\subsection{Taking limits after evaluation}\label{sec:r25_evaluation}
\sectionopening{In this subsection, we show that a generic rank limit can be computed before evaluation. We use this to represent the sections of a moving presentation in Theorem~\ref{th:cutgenerickernel}.}

For a family of spaces $U(y)$, call
$K\in\mathcal A_0$ a representative if
$U(y)=yK$ generically. Such a $K$ is
unique, since both candidates belong to a
common domain for generic $y$ and evaluation
is isometric there. Its rank is the generic
rank of $U(y)$. Existence is preserved by
finite scalar operations, site permutations
and the substitution $y\mapsto y^t$. The
last operation takes $K$ to $K_t$.

If $U_j(y)$ have representatives $K_j$
and converge in rank generically to $U(y)$,
then $K_j$ converge and the limit represents
$U(y)$. Indeed generically all these
evaluations hold, the $K_j$ all belong to
the domain, and the convergence holds.
Use any one such point to prove the Cauchy
property of $(K_j)$ by isometry. Then on
the same generic set the limit also belongs
to the closed domain, and evaluation gives
$U(y)$. In particular no uniform rate in
$y$ is needed. This argument works within
any closed subfamily of $\mathcal A_0$
containing the $K_j$. For a separable
collection of spaces in $\mathcal A_0$,
require a countable dense subset to be
in the domain to obtain simultaneous
evaluation on the collection.

Consider now a moving presentation of the
form
\[
                  P_y=(Y\cap yB,f),
\]
where $Y$ is regular of finite height,
$B\in\mathcal A_0$ has the same arity,
and both are supported off $S_0$. The
coefficients of $f$ are fixed scalars.
This presentation is defined for all
points since $yB$ is constant and its
support is controlled.

\begin{thm}\label{th:cutgenerickernel}
For a moving presentation $P_y$ as above,
there exist unique $K_k\in\mathcal A_0$
representing $\Gamma_k(P_y)$, namely
\begin{equation}\label{eq:cutgenerickernel}
 K_k=\lim_{m\to\infty,\ m\ge k}
        i_{km}^{-1}\left(f^{[m]}
                  \big(\Gamma_m(Y)\cap B^m\big)\right).
\end{equation}
These kernels belong to the closed family
generated by $B$ and the constants.
Generically for all real $t$ and all $k$,
\[
              \Gamma_k(P_{y^t})=y((K_k)_t).
\]
The saturation rank and presentation height
of $P_y$ are generically constant, also
upon replacing $y$ by all $y^t$ simultaneously.
\end{thm}
\begin{proof}
The spaces on the right in
\eqref{eq:cutgenerickernel} increase with
$m$ by padding and are obtained by the
indicated operations. Since the spaces increase in a fixed
arity, their rank differences are their distances, so the limit
exists by completeness. Require $\mathcal E_y$ to contain $B$
and all the constants $\Gamma_m(Y)$. It contains every $B_t$ by
translation stability and hence the entire increasing sequence
and its limit, also after any fixed translation. We have
\[
        \Gamma_m(Y\cap yB)=\Gamma_m(Y)\cap(yB)^m
\]
by Proposition~\ref{prop:cutsecspace} and
Corollary~\ref{cor:cutsecrk}.

Applying $y$ to \eqref{eq:cutgenerickernel} now gives
\eqref{eq:cutpresentsection} for $P_y$, since evaluation preserves
finite operations and is continuous on the domain. Translation
changes only $B$ to $B_t$. Thus on the same domain
$\Gamma_k(P_{y^t})=y((K_k)_t)$ simultaneously for every $t,k$.
There is also a quantitative comparison. Let $K_{k,m}$
be the term of width $m$ in \eqref{eq:cutgenerickernel}.
On this same generic set, with $Z=Y\cap yB$,
\begin{equation}\label{eq:c69_moving}
 \operatorname{dist}(K_k,K_{k,m})
 =\operatorname{dist}\big(\Gamma_k(P_y),yK_{k,m}\big)
 \le h^1(Z\cap\ker f,m).
\end{equation}
The equality uses isometry of evaluation. For the inequality
apply \eqref{eq:c69_padding} to the identity presentation
of $Z$ and the matrix $f$. For any one such $y$ the
right side tends to zero independently of $k\le m$.
Since the left side is independent of $y$ and unchanged
by translating both spaces, this also controls the
evaluated distances for all the translates on this set.
No uniform estimate for the heights of the moving
kernels is assumed.

The sections at width $k$ have rank $r(K_k)$ on this set,
also at every $y^t$. Hence by \eqref{eq:cutpresentasym}
\[
       p=\lim_k r(K_k)/k,\qquad H=\lim_k(kp-r(K_k)),
\]
and both are independent of $y$ and $t$ there.
\end{proof}

These assertions apply simultaneously to
countably many moving presentations. Finite
products, sums, intersections, scalar images
and inverse images again have moving
presentations generically. For example to
intersect $(Y\cap yB,f)$ and $(Z\cap yC,g)$
use the fixed domain
\[
            (Y\times Z)\cap\{(u,v):fu=gv\}
\]
with variable constraint $y(B\times C)$
and map $(u,v)\mapsto fu$. This follows from the finite
formulas in \S\ref{sec:cutpresent} and
$y(B\times C)=yB\times yC$ generically.
For a sum use the same products without
the equality constraint and map $(u,v)$ to $fu+gv$. For a product
take the pair $(fu,gv)$. For inverse images add a free variable
to both the fixed and variable domains and impose the scalar
equation on the fixed one. For images compose the scalar matrices.
The supports remain off $S_0$ throughout.
Consequently for any two such presentations
with the same target arity, their generic order is equivalent to
inclusion of the corresponding $K_k$ for every $k$. Indeed
inclusion of two spaces in the domain of
$y$ is equivalent to inclusion of their
images by the intersection and rank rules.
In particular countably many
widths can be compared without interchanging
evaluation with a supremum over points.

\paragraph{Placing a family away from the auxiliary sites.}
A class may have a representative supported off $S_0$ even
when its given equations use sites of $S_0$. We choose new
equations once for the entire family.

Temporarily allow arbitrary countable domain supports in
\S\ref{sec:cutpresent}. Use the numerical test on the right of
\eqref{eq:cutpresentorder} to define the order, with intersection
formed by the same scalar fibre product. This is a preorder.
Indeed for any three presentations move the union of their
supports off $S_0$ by one permutation, using the extension
argument in Proposition~\ref{prop:c60}. Regularity, rank and
height are invariant under site permutations, and the fibre
products and kernels commute with them. Thus every comparison
is unchanged and reflexivity and transitivity follow from
the order on sections there. Passing to classes by mutual
comparison gives an action of the full permutation group.
The original classes embed by \eqref{eq:cutpresentorder}.
A support of the domain supports the class, where a support
means a countable set whose pointwise stabilizer fixes the
object. We still take sections only of the original classes.

\begin{prop}\label{prop:c70}
Let $F_j(y)$ be a countable list of families of these classes.
For each $j$ suppose generically
\[
 F_j(y)=[(Y_j\cap yB_j,f_j)]
\]
with the data of Theorem~\ref{th:cutgenerickernel} except for
the restriction on supports. Suppose also that generically
$F_j(y)$ has a support disjoint from $S_0$, possibly depending
on $y$. There is one site permutation $g$ placing all
$Y_j,B_j$ off $S_0$ such that generically, simultaneously
for all $j$, real $t$ and widths $k$,
\[
 F_j(y^t)=[(gY_j\cap y^t(gB_j),f_j)],\qquad
 \Gamma_k(F_j(y^t))=y((K_{j,k})_t),
\]
where \eqref{eq:cutgenerickernel} uses the new data.
For each $j$ the rank $p$ and height $H$ are fixed on this
same set for all $t$.
\end{prop}
\begin{proof}
Take a countable union $T$ of supports for all the fixed
data $Y_j,B_j$. On the common generic set for the two
hypotheses, $T$ supports every $F_j(y)$ since $y$ commutes
with all permutations. Intersect $T$ with the support supplied
by the second hypothesis. By the two-support argument in
the proof of Proposition~\ref{prop:c60}, this intersection
supports the class, so the larger set $T\setminus S_0$
does too. Exchange $T\cap S_0$ with an equally large fresh
set outside $T\cup S_0$ by disjoint transpositions. The
resulting $g$ fixes each of these classes and takes $T$
off $S_0$. Applying $g$ to the displayed hypothesis and
using $g(yB_j)=y(gB_j)$ proves the new presentation at $y$.
This step does not require $g$ to commute with sections.

Combine the countable domain requirements for both hypotheses
and for Theorem~\ref{th:cutgenerickernel} on all the new data.
Proposition~\ref{prop:cutgeneric} supplies a point satisfying
them. Every such point has exactly the same domain as each
of its translates, so the presentation identity holds at all
$y^t$ and the theorem gives the remaining assertions. No
union of supports indexed by points or translations occurs.

For the numerical conclusion alone one may drop the second
hypothesis. Indeed the very same exchange then presents
$gF_j(y)$ off $S_0$ generically. Apply the theorem to these
moved families and use invariance of $p,H$ under $g$.
This gives no formula for sections of the unmoved classes
when they lie outside the original domain of sections.
\end{proof}

\section{Disjoint copies of scalar presentations}
\label{sec:cutpolar}

\sectionopening{In this section, we compare disjoint copies of
scalar presentations. Lemma~\ref{lem:cutpolarmix} gives a height
inequality for their intersections. In Theorem~\ref{th:cutpolar}
we iterate sums and intersections with equal probability and prove
convergence of the section spaces. Corollary~\ref{cor:cutpolarmove}
treats moving presentations.}

We seek presentations whose saturation ranks tend to one while
their heights converge to a finite value independent of the
placement of the copies. The construction uses only the rank and
height formulas of \S\ref{sec:cutpresent}.

In this section every presentation has target arity one.
By support of a presentation
we mean a countable support for its domain
disjoint from $S_0$. A copy means the result
of a site permutation fixing $S_0$ pointwise.
When two specified supports are disjoint
we say the presentations are independent.
The same conventions apply to a presentation
and a space. Ranks and heights of any finite
combination of independent copies are
unchanged if we choose different, still
independent, copies. Indeed one site
permutation takes all the respective
supports to their new positions by the prescribed bijections.
We can also fix any additional countable set disjoint from
both families of supports. In particular
statements involving a single fresh copy
will be unambiguous.

\begin{lem}\label{lem:cutpolarmix}
Let $P,Q$ be independent and put
$p=p(P)$, $q=p(Q)$. Then
\begin{align}
    p(P\cap Q)&=pq,\label{eq:cutpolarprod}\\
    H(P\cap Q)&\ge qH(P)+pH(U_Q).\label{eq:cutpolarineq}
\end{align}
There is equality in \eqref{eq:cutpolarineq}
if $Q$ is a space with the identity presentation.
If $G\le P$ is also independent of $Q$,
\begin{equation}\label{eq:cutpolarslope}
  qH(G)\ \ge\ p(G)H(Q)+qH(P)-H(P\cap Q).
\end{equation}
\end{lem}

\begin{proof}
Saturation commutes with intersection.
Rank multiplicativity gives the first formula.
For a space $U$ off the support of $P=(Y,f)$
put $B=Y\cap\ker f$. The domain of $P\cap U$,
after dropping a graph coordinate, is
\[
                  Y\cap f^{-1}U=B+(Y\boxtimes U).
\]
The right side is contained in the left.
Their ranks are both $r(B)+p\,r(U)$ by
the rank of $U_P\cap U$, the product rule
and $B\cap(Y\boxtimes U)=B\boxtimes U$.
The kernel is $B$. The corner for $B\subseteq Y$ and
$U\subseteq W'$ is $(B\boxtimes W')+(Y\boxtimes U)$.
Thus \eqref{eq:slocorner} and \eqref{eq:sloproduct} give
\[
     H(P\cap U)=H(Y\boxtimes U)-H(B\boxtimes U)
                   =r(U)H(P)+pH(U).
\]
Since $P\cap Q\le P\cap U_Q$ with equal
saturation this proves \eqref{eq:cutpolarineq}.

We have
\[
    (P\cap Q)+(G\cap U_Q)\le P\cap U_Q
\]
with equal saturation, since the first summand already has
saturation $U_P\cap U_Q$. The meet of the two summands is
$G\cap Q$. By modularity of presentation height, the formula
just proved and the height inequality at equal saturation,
\begin{align*}
 H(P\cap Q)+qH(G)+p(G)H(U_Q)
   &\ge qH(P)+pH(U_Q)+H(G\cap Q)\\
   &\ge qH(P)+pH(U_Q)+p(G)H(Q)+qH(U_G).
\end{align*}
Discarding the nonnegative terms
$(p-p(G))H(U_Q)$ and $qH(U_G)$ gives
\eqref{eq:cutpolarslope}.
\end{proof}

\begin{cor}\label{cor:cutpolarslope}
With the preceding notation and $q>0$,
\begin{equation}\label{eq:cutpolarrank}
  (wp-H(P))_+\le h^0(P,w)\le
      p\big(w-H(Q)/q\big)_+
       +\frac{H(P\cap Q)-qH(P)}q .
\end{equation}
Here $u_+=\max(u,0)$.
\end{cor}
\begin{proof}
For $P=(Y,f)$ put $B=Y\cap\ker f$ and
$G=(S(B,Y;w),f)$. This is a regular
presentation by the closure under steps.
It is supported on the given support of
$P$ by uniqueness of the greatest step
and invariance of height. Its kernel is $B$, so
$h^0(P,w)=w p(G)-H(G)$.
Use \eqref{eq:cutpolarslope} and
$0\le p(G)\le p$. The lower bound follows
from \eqref{eq:cutpresenth}.
\end{proof}

\subsection{Binary comparisons}\label{sec:r25_binary}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutpolar} by controlling the intersection of a fresh copy with every later presentation. This gives one limit for all placements and permits the simultaneous evaluation in Corollary~\ref{cor:cutpolarmove}.}

Start at $P_0=P$. At each step take an
independent copy of the current presentation.
With probability $1/2$ each, take for
$P_{n+1}$ the intersection or the sum of
$P_n$ with this copy. Make the choices independently,
for instance using successive binary digits of a uniform
variable on $(0,1)$, ignoring the dyadic endpoints.
Write $p_n=p(P_n)$ and $H_n=H(P_n)$.
The numerical data depend only on the
choices of operations. Define $F_n$ on
$[0,1]$ by $F_0(u)=u$ and successive
postcomposition by
\[
                   u\longmapsto u^2,\qquad
                   u\longmapsto 2u-u^2,
\]
according as the operation is intersection
or sum. By \eqref{eq:cutpolarprod} and
modularity, $p_n=F_n(p_0)$.

\begin{thm}\label{th:cutpolar}
There is a uniform random variable $a$ on
$[0,1]$ such that almost surely
$F_n(u)\to\mathbf1_{u>a}$ simultaneously
for all $u\ne a$. The heights $H_n$ have
a finite limit $m\ge0$ almost surely,
with $\mathbb E m\le H_0$. Almost surely
on $a<p_0$ the following further conclusions
hold.
\begin{enumerate}
\item $h^0(P_n,w)\to(w-m)_+$ for all real $w$.
\item For every $k$ the spaces $\Gamma_k(P_n)$
converge in rank to a constant space $V_k$
supported on $S_0$, independently of all the
choices of copies, even choices varying with
$n$. These limits satisfy
\begin{equation}\label{eq:cutpolarflag}
   r(V_k\cap T_k(w)^{[1]})=(w-m)_+
               \quad(w\le k),\qquad i_{jk}^{-1}V_k=V_j
               \quad(j\le k).
\end{equation}
\end{enumerate}
\end{thm}
\begin{proof}
Conditionally on the first $n$ choices, the mean over the two
possibilities for the next operation is the arithmetic mean.
Thus $F_n(u)$ for fixed $u$ and $H_n$ are nonnegative martingales,
the latter by modularity of height in Proposition~\ref{prop:cutpresentops}.

For either process $Z_n$ and rationals $0<b<c$, count successive
upcrossings from $Z_i\le b$ to $Z_j\ge c$. Put $A_i=1$ if an
upcrossing has started but has not ended at time $i$, and zero
otherwise. With $N_n$ completed upcrossings by time $n$,
\[
 \sum_{i=0}^{n-1}A_i(Z_{i+1}-Z_i)\ge(c-b)N_n-b.
\]
The last unfinished crossing contributes at least $-b$ by
nonnegativity. Each $A_i$ depends only on the first $i$ choices,
so the left side has expectation zero by conditioning. Hence
$\mathbb E N_n\le b/(c-b)$ uniformly in $n$.

Taking all such pairs gives existence of a
limit in $[0,\infty]$ almost surely.
Indeed a strict gap between the lower and upper limits would
give infinitely many crossings for some rational pair.
Since $\inf_{j\ge n} Z_j$ increases to the lower limit and its
expectation is at most $\mathbb E Z_0$, the limit has expectation
at most $\mathbb E Z_0$ and is finite almost surely.

For fixed $u$ the absolute increments of
$F_n(u)$ are $F_n(u)(1-F_n(u))$, so its
limit is zero or one. The probability of
one is $u$ by bounded convergence. Take all
rationals simultaneously and let $a$ be
the infimum of those with limit one.
Monotonicity gives the claimed pointwise
convergence off $a$. The event $a<t$ is
the union over rationals $u<t$ of the events
with limit one, so has probability $t$ for
$0<t\le1$.

For each $n$ let $P_n'$ be a fresh copy of
$P_n$. Since the two possible heights at
the next step have mean $H_n$, on every
path with $H_n\to m$ one has
\[
       |H(P_n\cap P_n')-H_n|=|H_{n+1}-H_n|\to0.
\]
On $a<p_0$ we have $p_n\to1$. In \eqref{eq:cutpolarrank} with
$P_n,P_n'$ the error in the upper bound is
\[
 \frac{H(P_n\cap P_n')-p_nH_n}{p_n}\longrightarrow0 .
\]
The lower and upper bounds therefore have the same limit $(w-m)_+$
for every $w$ on this one event.

We need one further estimate for arbitrary
later indices. For $j\ge n$ set
\[
          R_{n,j}=H(P_n'\cap P_j)-p_j H_n
\]
using a copy disjoint from the whole
construction. For fixed $n$ these numbers
are nonnegative by \eqref{eq:cutpolarineq}
and form a supermartingale in $j$.
Indeed let $A,B$ be the two independent copies at the next
step and put $C=P_n'$. Then
\[
                (A\cap C)+(B\cap C)\le (A+B)\cap C
\]
with equal saturation.

To see equality of saturations, the two
ranks are both $p_n(2p_j-p_j^2)$ by
independence of $C$ from the joint support
and modularity. Using the height order
and modularity now gives
\[
 H((A\cap B)\cap C)+H((A+B)\cap C)
        \le H(A\cap C)+H(B\cap C)=2H(P_j\cap C).
\]
The ranks $p_j$ are a martingale, proving
the assertion about $R_{n,j}$.

Conditionally on any fixed first $n$ choices, the probability of
$\sup_{j\ge n}R_{n,j}>\delta$ is at most
$R_{n,n}/\delta$. Indeed freeze the process
when it first exceeds $\delta$, which
preserves the supermartingale inequality.
At every fixed horizon its conditional
expectation is at least $\delta$ times the
probability of crossing by that horizon.
Now increase the horizon.

Let $\tau_l$ be the first $n\ge l$ with
$R_{n,n}\le 2^{-2l}$, or infinity if none
exists. On $a<p_0$ all $\tau_l$ are finite
almost surely, since $R_{n,n}\to0$ there.
For each $n$, the event $\tau_l=n$ depends only on the first
$n$ choices. Multiply the preceding bound by the probability
of each such event and sum over $n$ to obtain
\[
 \Pr\{\tau_l<\infty,\ \sup_{j\ge\tau_l}R_{\tau_l,j}>2^{-l}\}
                                                    \le 2^{-l}.
\]
The probability of any such event for $l\ge L$ is at most
$\sum_{l\ge L}2^{-l}$, which tends to zero.

Thus on the paths under consideration, for
$n=\tau_l$ and all sufficiently large $l$, we have
$0\le H(P_n'\cap P_j)-p_jH_n\le2^{-l}$ for every $j\ge n$.
Since $p(P_n'\cap P_j)=p_n p_j$, this yields
\[
  p(P_n'\cap P_j)\to1,\qquad H(P_n'\cap P_j)\to m
                       \quad\text{uniformly for }j\ge n.
\]
By the lower bound in \eqref{eq:cutpolarrank}
or directly by \eqref{eq:cutpresenth},
\[
   r(\Gamma_k(P_n')\cap\Gamma_k(P_j))
          \ge (k p_n p_j-H(P_n'\cap P_j))_+ .
\]
The two separate ranks tend to $(k-m)_+$
by the first conclusion. The distances
therefore tend to zero uniformly over
$j\ge n$ for each fixed $k$.
For any two indices $j,i\ge n$, choose
the same reference $P_n'$ disjoint from
both presentations, whatever their mutual
positions. The triangle inequality proves
the Cauchy assertion with all the stated
uniformity in the choices of copies.

The constant family is closed, and
\eqref{eq:cutpolarflag} follows from
\eqref{eq:cutpresentrank} and padding.
Equivariance and independence of copies
show that the limit is fixed by every site
permutation fixing $S_0$ pointwise. This
means it is supported on $S_0$.
\end{proof}

\begin{cor}\label{cor:cutpolarmove}
Let $P_y$ be a moving scalar presentation,
with generic rank $p$. For almost every
path with $a<p$ there are a number $m\ge0$
and spaces $K_k\in\mathcal A_0$ of arity $k$
such that generically, for all $t$ and $k$,
the section limits in Theorem~\ref{th:cutpolar}
for $P_{y^t}$ are $y((K_k)_t)$ with this same
$m$. In particular
\[
   \operatorname{codim}K_k=\min(k,m),\qquad
            i_{jk}^{-1}K_k=K_j\quad(j\le k).
\]
Each $K_k$ is supported on $S_0$.
\end{cor}
\begin{proof}
Choose countably many disjoint placements of the original data
to realize all finite sequences of choices, as well as all the
intersections with fresh copies of earlier presentations.
They give moving presentations by \S\ref{sec:cutgeneric}, since
evaluation commutes with every site permutation. For this countable
family the ranks, heights and $R_{n,j}$ are generically constant
simultaneously, including for
all translates of the point, by
Theorem~\ref{th:cutgenerickernel}. Thus
probability-one conditions in the proof of Theorem~\ref{th:cutpolar}
are conditions on a single countable family of numerical data.
They suffice for every such point at once. Fix a path in this event
with $a<p$. At each width $k$ take the rank limit of the representatives
of the successive section spaces by \S\ref{sec:cutgeneric}. The same
domain contains these representatives and all their translates.
Translation is isometric, hence the limits at $y^t$ are $y((K_k)_t)$.
The codimension and padding identities follow by isometry and
preservation of inverse images. For each permutation fixing
$S_0$ pointwise, evaluation generically
identifies the images of $K_k$ and its
permuted copy by Theorem~\ref{th:cutpolar}. Uniqueness of
representatives gives equality for this permutation. This argument
is made separately for each permutation, so it does not require
an uncountable intersection of generic sets.
\end{proof}
\section{A positive mass detected by the arithmetic intervals}
\label{sec:cutpositive}

\sectionopening{In this section, we determine when the limiting
height $m$ of Theorem~\ref{th:cutpolar} is positive.
Lemma~\ref{lem:cutpositiveops} compares reduction with intersection.
Theorem~\ref{th:cutpositive} computes a derivative at depth zero,
which gives the positive codimension in Corollary~\ref{cor:cutpositive}.}

A decrease of rank may at first be visible only at depths depending
on $n$. To detect it at a fixed positive depth we estimate the
conditional mean of the reduced rank. The corresponding inequality
becomes an equality for the infinitesimal law.

For $D\ge0$ with $d=\partial D>0$ let $\rho_h$
denote reduction at $hD$ for $h>0$, and let
$\phi$ have the infinitesimal probability
law of \S\S\ref{sec:cutstates}--\ref{sec:cutlaw}
at $D$, written $\mu_D$. For a scalar
presentation $P=(Y,f)$ put
\[
  I_\rho(P)=f\rho Y,\qquad
  q_h(P)=r_h(I_{\rho_h}(P))=\frac{\ell_{hD}(f;Y)}{hd},
        \qquad u_\phi(P)=r_\phi(I_\phi(P)).
\]
We may use the specific presentations given
by the finite constructions throughout.
The image ranks lie between zero and $p(P)$
by inclusion in the image of the saturation.
By \eqref{eq:divdefect}, Proposition~\ref{prop:divdepth}
and the infinitesimal rank formula,
\begin{align}
  0&\le hd\,(p(P)-q_h(P))\le H(P)-H(U_P),
                                       \label{eq:cutpositiveloss}\\
      q_h(P)&\downarrow\int u_\phi(P)\,d\mu_D(\phi)
                        \qquad (h\downarrow0).
                                       \label{eq:cutpositiverank}
\end{align}

\begin{lem}\label{lem:cutpositiveops}
For $\rho=\rho_h$ or $\rho=\phi$ the
construction $I_\rho$ preserves the order,
and
\[
  I_\rho(P+Q)=I_\rho(P)+I_\rho(Q),\qquad
  I_\rho(P\cap Q)\subseteq I_\rho(P)\cap I_\rho(Q).
\]
For $\rho=\phi$ there is equality in the
second formula for independent $P,Q$. For such $P,Q$ the
finite-depth deficit satisfies
\begin{equation}\label{eq:c76loss}
\begin{aligned}
 0\le \Delta_h(P,Q)
   &:=q_h(P)+q_h(Q)-q_h(P+Q)-q_h(P\cap Q)\\
   &\le 2\big(q_{2h}(P+Q)-q_h(P+Q)\big).
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Write $P=(Y,f)$, $Q=(Z,g)$.
The formulas for the sum and the inclusion
for the meet follow from the direct product
rule and the scalar inclusions applied to
the domain
\[
                T=\{(y,z)\in Y\times Z:fy=gz\}.
\]
When $P\le Q$, the projection $\pi:T\to Y$
is onto and
\[
       H(T)-H(T\cap\ker\pi)=H(P\cap Q)+H(Y\cap\ker f)=H(Y).
\]
The first equality uses
$T\cap\ker\pi=0\times(Z\cap\ker g)$.
By \eqref{eq:divdefect} the image
$\pi\rho_h T$ has rank $r(Y)$, hence equals
$\rho_hY$. The same holds for $\phi$ because
the equality holds in the infinitesimal
system of expressions before passing to multiplicative
ranks. Apply $f$ to obtain order preservation.

Suppose now that $P,Q$ are independent. Applying $g$ and $f$
in the two directions of an array gives a scalar map
$Y\boxtimes Z\to T$, $b\mapsto(gb,fb)$, since $fgb=gfb$.
Applying the scalar inclusion to this map and then projecting
to the common value gives, for either comparison,
\[
  fg\,\rho(Y\boxtimes Z)\subseteq I_\rho(P\cap Q)
                     \subseteq f\rho(Y)\cap g\rho(Z).
\]
At finite depth the difference between the ranks of the right
and middle terms is $\Delta_h(P,Q)$ by modularity and the sum
formula. The difference between the outer ranks is bounded
by \eqref{eq:cutgdef}, since for scalar targets the array
product is intersection. Here $B_h$ of
Lemma~\ref{lem:cutdefects} is the rank of
$f\rho_h(Y)+g\rho_h(Z)$, precisely $q_h(P+Q)$.
This proves \eqref{eq:c76loss}.

Before splitting the infinitesimal rank we have
the identity of expressions
\[
 fg\,\rho_+(Y\boxtimes Z)
 =fg(\rho_+Y\boxtimes\rho_+Z)
 =(f\rho_+Y)\boxtimes(g\rho_+Z).
\]
The first equality uses disjointness and the second follows
by applying Proposition~\ref{prop:cutfiber} in each direction.
Already the outer deficit estimate above suffices for this
identity in scalar arity. Every rank function of
\S\ref{sec:cutstates} is defined on the identified expressions.
Realization preserves their finite operations, including the
array product. Hence the identity holds for each $\phi$
individually, and the middle term equals both outer terms.
\end{proof}

Write $q_0(P)=\int u_\phi(P)\,d\mu_D(\phi)=\lim_{h\downarrow0}q_h(P)$.
Summing \eqref{eq:c76loss} at $h=2^{-j}H$
and telescoping gives, for independent $P,Q$ and $H>0$,
\[
 \sum_{j\ge1}\Delta_{2^{-j}H}(P,Q)
       \le 2\big(q_H(P+Q)-q_0(P+Q)\big).
\]
Indeed the partial sum through $j=N$ has the same bound with
$q_{2^{-N}H}$ in place of $q_0$, so \eqref{eq:cutpositiverank}
gives the claim.

\begin{thm}\label{th:cutpositive}
Use Theorem~\ref{th:cutpolar} for $P_0=P$
of rank $p$. For fixed $D$, almost every path
has limits
\[
         L(h)=\lim_n hq_h(P_n)\qquad(h\ge0),
          \qquad L(0)=0
\]
with zero understood for $h=0$. The function
$L$ is increasing in the weak sense, convex
and $1$-Lipschitz. Almost surely
\begin{equation}\label{eq:cutpositiveident}
                 L'_+(0)=\mu_D\{u_\phi(P)>a\}.
\end{equation}
More precisely, almost surely
\begin{equation}\label{eq:c75uniform}
 \lim_{h\downarrow0}\sup_{n\ge0}
       |q_h(P_n)-q_0(P_n)|=0,\qquad
 \lim_{\substack{n\to\infty\\ h\to0,\ h\ge0}}
       q_h(P_n)=L'_+(0).
\end{equation}
On $a<p$ one has
\begin{equation}\label{eq:cutpositivebound}
               0\le d\,(h-L(h))\le m
                                       \qquad(h>0).
\end{equation}
Consequently, almost surely on $a<p$ with
$\mu_D\{u_\phi(P)<a\}>0$, one has $m>0$.
All these assertions hold simultaneously
for any prescribed countable family of $D$.
The left side of the upper bound in
\eqref{eq:cutpositivebound} may also be
summed over any finite disjoint subfamily,
with independent choices of $h$.
\end{thm}
\begin{proof}
Use $\mathbb E$ for expectation over paths,
keeping the comparison law $\mu_D$ separate.
For fixed $h>0$ denote the two copies of $P_n$ by $P',P''$.
Lemma~\ref{lem:cutpositiveops} and modularity of reduced rank give
\[
 q_h(P'+P'')+q_h(P'\cap P'')\le q_h(P')+q_h(P'')=2q_h(P_n),
\]
since moving to disjoint sites preserves reduced rank. The two
choices have equal probability. Thus $q_h(P_n)$ is a bounded
supermartingale.

The upcrossing argument of Theorem~\ref{th:cutpolar} applies
because the expected sum of the selected increments is nonpositive.
Take all positive rational $h$ simultaneously.
By Proposition~\ref{prop:divdepth} and
\eqref{eq:divincrement} the functions
$h q_h(P_n)$, extended by zero at zero,
are convex and nondecreasing with Lipschitz
constant at most one. On each bounded interval, the
supremum distance between two such functions is at most
their maximum difference on a finite rational $\delta$-net
plus $2\delta$. Thus convergence is locally uniform on the
same event, with the stated properties of $L$. On $a<p$,
pass to the limit in \eqref{eq:cutpositiveloss}
to get \eqref{eq:cutpositivebound}, also
in the summed form by Lemma~\ref{lem:divdefect}.

At infinitesimal depth fix a comparison $\phi$. The two
copies have the same image rank $u$ by site equivariance.
Their images have disjoint supports, so their intersection
has rank $u^2$ by multiplicativity for independent scalar
spaces. By Lemma~\ref{lem:cutpositiveops} this is exactly the
image rank for the intersection presentation. The sum has
rank $2u-u^2$ by modularity. Thus
\[
 u_\phi(P_n)=F_n(u_\phi(P)),\qquad
 q_0(P_n)=\int F_n(u_\phi(P))\,d\mu_D(\phi).
\]
Here disjointness concerns supports in the ranked system.
The two copies use the same comparison. Averaging the two
child ranks gives $u$, so $q_0(P_n)$ is a martingale.

For fixed $h>0$ the difference
$Z_n=q_h(P_n)-q_0(P_n)$ is therefore a nonnegative
supermartingale by \eqref{eq:cutpositiverank}. For
$\epsilon>0$ let $\tau$ be the first $n$ with
$Z_n\ge\epsilon$, or infinity if none exists. For every $N$,
\[
 \epsilon\,\Pr(\tau\le N)\le \mathbb E Z_{\min(\tau,N)}
 = Z_0+\sum_{i<N}\mathbb E\big[
       \mathbf1_{\{\tau>i\}}(Z_{i+1}-Z_i)\big]\le Z_0,
\]
since the indicator is determined by the first $i$ choices.
Consequently
\begin{equation}\label{eq:c75max}
 \Pr\!\left(\sup_n(q_h(P_n)-q_0(P_n))>\epsilon\right)
       \le \frac{q_h(P)-q_0(P)}{\epsilon}.
\end{equation}
As $h$ decreases to zero the supremum decreases by
\eqref{eq:cutpositiverank}. Taking $h=1/j$ and all positive
rational $\epsilon$ proves the first assertion of
\eqref{eq:c75uniform} for every approach to zero.

The law of $u_\phi(P)$ has at most countably many atoms,
since at most $k$ have mass at least $1/k$. The uniform
threshold $a$ avoids this fixed set almost surely. On each
such path satisfying Theorem~\ref{th:cutpolar}, bounded
convergence gives $q_0(P_n)\to\mu_D\{u_\phi(P)>a\}$.
The uniform estimate gives the same joint limit with $h\to0$.
For fixed $h>0$, taking $n\to\infty$ also gives
\[
 0\le L(h)/h-\mu_D\{u_\phi(P)>a\}
 \le\sup_n(q_h(P_n)-q_0(P_n)).
\]
Since $L(0)=0$, letting $h\downarrow0$ identifies the derivative
and proves both \eqref{eq:cutpositiveident} and
\eqref{eq:c75uniform}.

If this derivative is less than one, then $h-L(h)>0$ for all
sufficiently small $h>0$. On $a<p$, \eqref{eq:cutpositivebound}
now gives $m>0$. Intersecting the sets of full probability proves
the simultaneous assertion.
\end{proof}

\subsection{Application to two values of the length map}
\label{sec:r26_positive}

\sectionopening{In this subsection, we apply Theorem~\ref{th:cutpositive}
to the sum of two translates. Corollary~\ref{cor:cutpositive}
gives the positive codimension sought in \S\ref{sec:cutreturns}.}

Write $A=\Theta'(0)$, $b=r(A)$, and
consider the moving presentation
\begin{equation}\label{eq:cutpositivepair}
             P_y=A+yA,
\end{equation}
where both summands are identity presentations. The map
$A\times yA\to W'$ is addition, with kernel
$\{(x,-x):x\in A\cap yA\}$. We must use the height of this
presentation, which can exceed the height of its saturation.
Write $p$ for the generic rank, so
generically $r(A+y\Theta'(t))=p$ for all
$t$, by Theorem~\ref{th:cutgenerickernel}.
By the rank distance formula and isometry
on the domain of $y$,
\begin{equation}\label{eq:cutpositivegap}
   4(p-b)\ \ge\ \sup_{t\in\R}
                 \operatorname{dist}(\Theta'(t),\Theta'(0))>0 .
\end{equation}
Indeed the triangle inequality through $A$
bounds the distance between $y\Theta'(t)$
and $y\Theta'(0)$, and the last strict
inequality follows from injectivity.

\begin{cor}\label{cor:cutpositive}
For almost every path with $b<a<p$,
Corollary~\ref{cor:cutpolarmove} applied to
\eqref{eq:cutpositivepair} gives $m>0$.
In particular there is a sequence
$K_k\in\mathcal A_0$ as in that corollary
of constant positive codimension for all
sufficiently large $k$.
\end{cor}

\begin{proof}
Before choosing the random path, fix a single point by
Proposition~\ref{prop:cutgeneric}. Impose both the countably many
conditions on finite words in Corollary~\ref{cor:cutpolarmove}
and the interval comparisons of that proposition.

Use $D=D(I)$ for $I=(-1/j,1/j]$, $j\ge1$.
Under its infinitesimal law
\eqref{eq:cutarithmeet} and preservation of
constant distances give
\[
  u_\phi(P_y)=b+\tfrac12\operatorname{dist}
                  (\Theta'(-s_\omega),\Theta'(0))
                        \qquad\text{almost surely}.
\]
Here the rank of the sum in the comparison
space is computed after reduction by
Lemma~\ref{lem:cutpositiveops}. By continuity
the right side tends to $b$ uniformly in
the offset as $j\to\infty$.
On the full probability set of
Theorem~\ref{th:cutpositive} for this family,
if $b<a<p$, some $j$ has
$\mu_{D(I)}\{u_\phi(P_y)<a\}=1$. Thus $m>0$.
This $m$ is the limit of the generic heights
and is therefore the same for all points
of the generic set.
\end{proof}

This supplies the prescribed positive
codimension in \S\ref{sec:cutreturns}.
Here \eqref{eq:cutpositiveident}
is a statement at a given divisor; it does
not identify the full height with the
integral of local rank differences.

\section{Products and lengths of finite presentations}
\label{sec:cutprod}

\sectionopening{In this section, we compute the rank and height
of a product of independent presentations in
Proposition~\ref{prop:cutprod}. The resulting formula
\eqref{eq:cutprodlength} for lengths explains the normalization
of the intervals in \S\ref{sec:cutpairs}.}

Following \emph{constantterm}, we compare the mass of
\S\ref{sec:cutpositive} with height differences between
presentations having the same saturation. To place two such
differences on a common space, we first multiply presentations.

We allow targets of arbitrary finite arity.
For independent $P=(Y,f)$ and $Q=(Z,g)$
write
\begin{equation}\label{eq:cutproddef}
                  PQ=(Y\boxtimes Z,f\otimes g).
\end{equation}
The coordinates of the target form an array, and
$f\otimes g$ applies the two scalar matrices
in their respective directions. Repeated
copies of a presentation in one direction
of an array will be denoted by $P^{[1]}$
or $Q^{[2]}$ just as for spaces. Put
$p=p(P)$ and $q=p(Q)$.

\begin{prop}\label{prop:cutprod}
The product is well defined on classes for
independent representatives. In comparing
classes in either factor the support of the
other factor is to be disjoint from the joint
support of the two representatives being
compared. We have
\begin{align}
 U_{PQ}&=U_P\boxtimes U_Q,\qquad p(PQ)=pq,\label{eq:cutprodsat}\\
 H(PQ)&=qH(P)+pH(Q).\label{eq:cutprodht}
\end{align}
The product is associative and commutative
up to coordinate identifications on
independent factors, has the full space in
arity one as unit, and in either argument
preserves order, sums and intersections.
If $Q$ is a space $U$ with identity
presentation then
\begin{equation}\label{eq:cutprodspace}
                 PU=P^{[1]}\cap U^{[2]}.
\end{equation}
\end{prop}

\begin{proof}
Put $B=Y\cap\ker f$ and $C=Z\cap\ker g$.
On $Y\boxtimes Z$ the kernel of $f$ acting
in the first direction is $B\boxtimes Z$.
Thus the image is the whole of
$fY\boxtimes Z$, by inclusion and equality
of rank using the disjoint product formula
for spaces. Apply the same argument to $g$.
This proves \eqref{eq:cutprodsat}. Also
\[
       \ker(f\otimes g)\cap(Y\boxtimes Z)
                       =B\boxtimes Z+Y\boxtimes C .
\]
Indeed the right side is in the kernel and
has rank $r(Y)r(Z)-pq$ by modularity,
since the intersection of its summands is
$B\boxtimes C$. The kernels and domains are regular
of finite height by the scalar operations of
\S\ref{sec:cutpresent}, and taking the kernels preserves
the respective supports. Apply \eqref{eq:c62_transfer},
writing $H$ for the height in this rescaled system, to obtain
\[
  H(PQ)=H(Y\boxtimes Z)-H(B\boxtimes Z)
                   -H(Y\boxtimes C)+H(B\boxtimes C).
\]
The coefficients of $H(Y)$ and $H(B)$ are respectively
$r(Z)-r(C)=q$ and $-q$. Those of $H(Z)$ and $H(C)$ are
$r(Y)-r(B)=p$ and $-p$. This proves \eqref{eq:cutprodht}.

For order preservation, suppose $P\le P'=(Y',f')$,
and take $Q$ off both supports. For
\[
           T=\{(y,y')\in Y\times Y':fy=f'y'\}
\]
the first projection $\pi:T\to Y$ has full
image and $H(T)-H(T\cap\ker\pi)=H(Y)$ by
the argument of Lemma~\ref{lem:cutpositiveops}.
The presentation $(T,\pi)$ is therefore
equal to $Y$ by inclusion, rank and height.
Form $(T\boxtimes Z,\pi\otimes1)$.
By the two formulas just proved this
presentation too has the same saturation
and height as the space $Y\boxtimes Z$.

Hence the two are equal. Applying
$f\otimes g$ gives $PQ$. On the other hand
the same scalar map on $T\boxtimes Z$
factors through the second projection into
$Y'\boxtimes Z$ followed by $f'\otimes g$,
giving $PQ\le P'Q$. Here a projected
presentation is always below its saturation
by \S\ref{sec:cutpresent}. This proves order
preservation for one factor at a time.

If both factors are replaced
by equivalent representatives with supports
$S,T$ in the old pair and $S',T'$ in the new
pair, we need only $S\cap T=S'\cap T'=\varnothing$.
Each $\Gamma_k$ of the second class has both
supports $S_0\cup T$ and $S_0\cup T'$, hence
also $S_0\cup(T\cap T')$ by the intersection
property of supports. Since $T\cap T'$ is disjoint from
$S\cup S'$, we may fix $S_0\cup(T\cap T')$ pointwise and
move the remaining sites of $T$ outside $S\cup S'$.
By equivariance this preserves every $\Gamma_k$ of the second
factor, hence its class. With this representative we may change
the first factor from support $S$ to support $S'$, comparing
one factor at a time.

The unit, associativity and symmetry follow from the constraints
on the lines of the arrays and the scalar maps. Both parenthesizations
of a triple product impose the same three families of constraints.
For sums the array domain $(Y\times Y')\boxtimes Z$ identifies
with $(Y\boxtimes Z)\times(Y'\boxtimes Z)$. Indeed the first
direction separates into the two blocks by the definition
of $Y\times Y'$, and the second direction requires membership
in $Z$ on every line of either block. Under this identification
the matrix for the product of the sum with $Q$ is
\[
 (u,v)\longmapsto(f\otimes g)u+(f'\otimes g)v,
\]
since the matrix for $P+P'$ sends $(y,y')$ to $fy+f'y'$.
Thus the domains and maps agree up to reindexing, which gives
\[
                       (P+P')Q=PQ+P'Q .
\]
By monotonicity $(P\cap P')Q\le PQ\cap P'Q$.
Write $F=P\cap P'$. By modularity and the sum identity,
\[
 H(PQ\cap P'Q)=H(PQ)+H(P'Q)-H((P+P')Q)
              =qH(F)+p(F)H(Q)=H(FQ).
\]
Likewise
\[
 p(PQ\cap P'Q)=q\big(p(P)+p(P')-p(P+P')\big)=q p(F).
\]
Let $A=FQ$ and
$D=PQ\cap P'Q$. The inclusion $A\le D$ makes the section
gaps $b_k=r(\Gamma_k(D))-r(\Gamma_k(A))$ nonnegative.
For $m\ge k$ let $L$ be the padded coordinate space of
width $k$ inside width $m$. Put $X=\Gamma_m(A)$ and
$Y_0=\Gamma_m(D)$. By padding and modularity,
\[
 b_k=r(Y_0\cap L)-r(X\cap L)
     =r(X+(Y_0\cap L))-r(X)\le r(Y_0)-r(X)=b_m,
\]
where $X\subseteq Y_0$ gives $X\cap(Y_0\cap L)=X\cap L$.
By \eqref{eq:cutpresentasym} and the two equalities just
proved, $b_m=o(1)$. Hence every gap vanishes. Strictness
of rank on nested spaces gives equal sections at every
width, proving equality of classes as in
\eqref{eq:cutpresentorder}. This uses the section formula
for individual presentations, without any assertion that
sections commute with the product.

Finally the domain for $P^{[1]}\cap U^{[2]}$
after dropping graph coordinates is, with
$l$ the arity of $U$,
\[
  Y^{[1]}\cap (f^{[1]})^{-1}U^{[2]}
      = B\boxtimes(W')^l+Y\boxtimes U.
\]
The notation $f^{[1]}$ means acting in the
first direction throughout. The sum is in
the indicated domain, and both ranks equal
$l r(B)+p\,r(U)$ by the product calculation
for $f$ on $Y\boxtimes U$. The kernel on
this domain is $B\boxtimes(W')^l$.
Apply \eqref{eq:slocorner} to
$B\subseteq Y$, $U\subseteq(W')^l$.
The height after subtracting that of the
kernel is
\[
             H(Y\boxtimes U)-H(B\boxtimes U)=H(PU).
\]
Since $PU$ is included by the formulas
for domains, and the saturation is the
same, this proves \eqref{eq:cutprodspace}.
\end{proof}

For independent factors we omit the coordinate
identifications, writing $PQ$ for scalar
presentations $P,Q$.
Then $PQ\le P\cap Q$ by comparison with the
unit in each factor; equality is not
needed here. For a moving presentation,
products of independent placements again
have moving presentations. Indeed membership
in the domain array requires membership
in the respective fixed and variable
spaces on each line, so we take the two
fixed domains in their array product and
do likewise for the variable constraints.
Generic evaluation preserves this last
array construction by the product and
intersection identities.

\subsection{Length from one presentation to another}
\label{sec:r26_length}

\sectionopening{In this subsection, we prove the triangle inequality
\eqref{eq:cutprodtriangle} and the multiplication formula
\eqref{eq:cutprodlength} used in Lemma~\ref{lem:cutpairs}.}

For $U_F\subseteq U_G$ define
\[
       l(F\mid G)=H(F\cap G)-H(F)=H(G)-H(F+G).
\]
Then $l(F\mid G)\ge0$ by the height order at
equal saturation, with equality if and only if
$F\le G$; also $l(F\mid G)>0$ is possible
when $U_F=U_G$.
For $U_F\subseteq U_G\subseteq U_R$ we have
\begin{equation}\label{eq:cutprodtriangle}
             l(F\mid R)\le l(F\mid G)+l(G\mid R).
\end{equation}
Indeed $l$ increases in its first entry and
decreases in its second whenever defined,
using respectively the sum and intersection
formulas at fixed saturation of the sum or
intersection. Thus
\begin{align*}
 l(F\mid R)&\le H(F\cap G\cap R)-H(F)\\
           &=l(F\mid G)+l(F\cap G\mid R)
                         \le l(F\mid G)+l(G\mid R).
\end{align*}
For any presentation $C$ of the same target arity we have
\begin{equation}\label{eq:cutprodcontract}
   l(F+C\mid G+C),\quad l(F\cap C\mid G\cap C)
                                      \ \le\ l(F\mid G).
\end{equation}
For the first, $l(F+C\mid G+C)=l(F\mid G+C)$
by the sum formula. For the second use
$l(F\cap C\mid G\cap C)=l(F\cap C\mid G)$.
For a common independent factor $Q$,
\begin{equation}\label{eq:cutprodlength}
                     l(FQ\mid GQ)=p(Q)l(F\mid G)
\end{equation}
by Proposition~\ref{prop:cutprod} using
$p(F\cap G)=p(F)$.

For $F\le G$,
\begin{equation}\label{eq:cutprodexactlength}
    l(G\mid R)-l(F\mid R)=l(G\mid F+R)
                    \qquad (U_G\subseteq U_R).
\end{equation}
Use $G+F+R=G+R$ in the sum formula.
For $U_F=U_G$,
\begin{equation}\label{eq:cutprodheightlength}
               H(G)-H(F)=l(F\mid G)-l(G\mid F).
\end{equation}
This follows on subtracting the intersection
formulas. These arguments require only
the modular numerical functions and the
height inequality at equal saturation.

\section{Normalized intervals with equal saturation}
\label{sec:cutpairs}

\sectionopening{In this section, we divide a height difference by
the common rank of the two saturations. Lemma~\ref{lem:cutpairs}
gives the comparison identities, and Lemma~\ref{lem:cutpairscompact}
realizes countably many limiting comparisons. We use both in
\S\S\ref{sec:cutcone}--\ref{sec:cutlevels}.}

Here and below, operations on intervals always use independent
copies, even when both arguments denote the same interval.
Consequently the distance from an interval to an independent
copy of itself can be positive.

Take pairs $x=[A,B]$ of scalar presentations
with $A\le B$ and $p(A)=p(B)=r_x>0$, so
$U_A=U_B$. Identify pairs under simultaneous
site permutations fixing $S_0$ pointwise.
Set
\[
            |x|=\frac{H(A)-H(B)}{r_x}.
\]
For $x=[A,B]$, $y=[C,D]$ on independent
supports define
\begin{equation}\label{eq:cutpairsops}
\begin{aligned}
 x+y&=[AC,BD],&
 x\wedge y&=[AD+BC,BD],\\
 x\vee y&=[AD\cap BC,BD],&
 x\ominus y&=[AD\cap BC,BC].
\end{aligned}
\end{equation}
Use $0$ for the pair of two units.
Proposition~\ref{prop:cutprod} gives equal saturations of rank
$r_xr_y$ for both members of each new interval. Any two
independent placements give equivalent intervals. Indeed, a
bijection between the two placements of each countable support
extends simultaneously to a site permutation fixing $S_0$
pointwise, since the two supports in each placement are disjoint.

We may enlarge a support before moving it. If two supports are
available for the same interval, their intersection still supports
both classes by the argument with $\Gamma_k$ in
Proposition~\ref{prop:cutprod}. Thus changing representatives
does not affect the construction.

We apply the finite calculation of
Subsection~\ref{sec:c59}. The sites in
Proposition~\ref{prop:c60} are those outside $S_0$,
with their permutations extended by the identity on $S_0$.
A domain support supports its presentation class by
equivariance of sections. For the product we still choose
disjoint domain supports as in Proposition~\ref{prop:cutprod}.
The height $h$ of Subsection~\ref{sec:c59} is the present
$H$, and its normalized height is $H(P)/p(P)$ for
$p(P)>0$. On a fixed saturation the rank is constant,
and sums and intersections preserve that saturation by
Proposition~\ref{prop:cutpresentops}. The same proposition
gives modularity and its proof gives the height order.
Equations~\eqref{eq:cutprodsat} and \eqref{eq:cutprodht}
give multiplicativity of rank and additivity of normalized
height. Thus $|x|$, $C(x,y)$ and $d(x,y)$ below correspond
to $C(x)$, $[x,y]$ and $\delta(x,y)$ there. In particular
Proposition~\ref{prop:c59} applies to \eqref{eq:cutpairsops}
before any passage to limits or construction of local orders.

The three operations $+,\wedge,\vee$ are
commutative and associative by the product
rules. For instance a triple meet has upper
term the product of the three upper terms,
and lower term the sum of the three products
in which one upper term is replaced by its
lower one. For the join use intersection
in place of sum.

Write
\[
    C(x,y)=|x\wedge y|,\qquad d(x,y)=|x\ominus y|.
\]
Thus $C(x,y)=C(y,x)$, whereas $d$ need not be
symmetric and $d(x,x)$ may be positive.

\begin{lem}\label{lem:cutpairs}
For any pairs we have
\begin{align}
 |x+y|&=|x|+|y|,\qquad 0\le C(x,y)\le\min(|x|,|y|),
                                          \label{eq:cutpairsadd}\\
 |x\vee y|&=|x|+|y|-C(x,y),\qquad
 d(x,y)=|x|-C(x,y),\label{eq:cutpairsmax}\\
 C(z,x)+C(z,y)&\le C(z,x\wedge y)+C(z,x\vee y),
                                          \label{eq:cutpairssuper}\\
 C(x\ominus y,z)&=C(x,y+z)-C(x,y)\le C(x,z),
                                          \label{eq:cutpairsincr}\\
 C(x,y\vee z)&\le C(x,y+z).\label{eq:cutpairscomp}
\end{align}
Moreover
\begin{align}
 d(x,z)&\le d(x,y)+d(y,z),\label{eq:cutpairstri}\\
 d(x+y,x'+y')&\le d(x,x')+d(y,y'),\label{eq:cutpairssum}\\
 d(x\ominus y,x'\ominus y')&\le d(x+y',x'+y),\label{eq:cutpairsdiff}\\
 \left|\ \big|(x\ominus z)\vee(y\ominus z)\big|
            -\big|(x\vee y)\ominus z\big|\ \right|
                                      &\le d(z,z).\label{eq:cutpairssub}
\end{align}
\end{lem}

\begin{proof}
Place the pairs $x_i=[A_i,B_i]$, $1\le i\le k$, on independent
supports. For $I\subseteq\{1,\ldots,k\}$ put
\[
            M_I=\prod_{i\in I} A_i\prod_{i\notin I} B_i,
       \qquad M=M_\varnothing,\qquad R=\prod_i r_{x_i}.
\]
Write $M_{ij}=M_{\{i,j\}}$ and similarly for other subscripts.
All $M_I$ and their sums and intersections have the same
saturation, of rank $R$. Write $h(F)=H(F)/R$
for presentations with this saturation.
By \eqref{eq:cutprodht}, $|[AQ,BQ]|=|[A,B]|$ for every
pair $[A,B]$ and independent $Q$ with $p(Q)>0$.
This permits the insertion of the
missing $B_i$ in all formulas below.

For $i\ne j$,
\begin{align*}
       |x_i|&=h(M_i)-h(M),\\
    C(x_i,x_j)&=h(M_i+M_j)-h(M),\\
    d(x_i,x_j)&=h(M_i\cap M_j)-h(M_j)=l(M_j\mid M_i)/R.
\end{align*}
These equalities give \eqref{eq:cutpairsmax}
by modularity, and \eqref{eq:cutpairsadd}
follows from \eqref{eq:cutprodht} and the
height order. Use $x,y,z$ at positions
$1,2,3$. Then
\[
        (M_1\cap M_2)+M_3\le (M_1+M_3)\cap(M_2+M_3).
\]

By the height order and modularity this is
\eqref{eq:cutpairssuper}. Next
\begin{align*}
 C(x\ominus y,z)&=h((M_1\cap M_2)+M_{23})-h(M_2)\\
               &=h(M_1+M_{23})-h(M_1+M_2)
                    =C(x,y+z)-C(x,y).
\end{align*}
The second equality follows by applying
modularity to $M_1+M_{23},M_2$ and using
\[
            (M_1+M_{23})\cap M_2=(M_1\cap M_2)+M_{23}.
\]
To verify this modular law, the inclusion from right to left
follows from $M_{23}\le M_2$. The height of either side is
\[
 h(M_1)+h(M_2)-h(M_1+M_2)+h(M_{23})-h(M_1\cap M_{23})
\]
in the normalization above, by modularity. Since the saturations
agree, the inclusion is an equality.
Since $M_{12}\le M_1\cap M_2$, the expression for
$C(x\ominus y,z)$ is at most
$h(M_{12}+M_{23})-h(M_2)=C(x,z)$, where
we multiplied both terms for $C(x,z)$ by
$A_2$. Finally $M_{23}\le M_2\cap M_3$
gives \eqref{eq:cutpairscomp}.

The triangle inequality follows from \eqref{eq:cutprodtriangle}
applied to $M_3,M_2,M_1$ in this order. For
\eqref{eq:cutpairssum} use $x,y,x',y'$ in
positions $1,2,3,4$. The desired bound is
\[
          l(M_{34}\mid M_{12})
          \le l(M_{34}\mid M_{14})+l(M_{14}\mid M_{12}),
\]
since dividing the terms on the right by $R$ gives respectively
$d(x,x')$ and $d(y,y')$ by \eqref{eq:cutprodlength}.

With the same indexing the directed comparison
in \eqref{eq:cutpairsdiff}, multiplied by $R$,
is
\[
     l(M_{23}\cap M_{24}\mid M_{14}\cap M_{24})
                         \le l(M_{23}\mid M_{14}).
\]
Indeed the upper member of $x\ominus y$
uses $A_2$ and that of $x'\ominus y'$
uses $A_4$. The inequality follows from
\eqref{eq:cutprodcontract}.

For \eqref{eq:cutpairssub} use $x,y,z,z$
on $1,2,3,4$. The first size on the
left is
\[
         h(M_{34}\cap M_{14}\cap M_{23})-h(M_{34}).
\]
For the second comparison multiply both
members by $A_4$. Its size is
\[
         h(M_{34}\cap M_{14}\cap M_{24})-h(M_{34}).
\]
The difference in absolute value is bounded
by the maximum of the two directed lengths
between $M_{23},M_{24}$ divided by $R$,
by \eqref{eq:cutprodheightlength} and
\eqref{eq:cutprodcontract}. Both normalized
lengths are $d(z,z)$ by \eqref{eq:cutprodlength}, since the two
products differ only in the independent copies of $z$.
\end{proof}

\subsection{Limits of bounded sequences of intervals}
\label{sec:r26_limits}

\sectionopening{In this subsection, we pass to bounded sequences of
intervals. The diagonal argument of Lemma~\ref{lem:cutpairscompact}
will give metric completeness in Proposition~\ref{prop:cutcone}
and existence of maximizers in Theorem~\ref{th:cutlevels}.}

Fix a nonprincipal ultrafilter on the positive integers.
We now allow a pair to be a sequence of pairs of bounded size,
identifying an ordinary pair with the constant sequence.
Perform the operations componentwise, with independent
placements at each index, and take ultralimits of numerical
quantities. Equations \eqref{eq:cutpairsadd} and
\eqref{eq:cutpairsmax} ensure boundedness, so the identities
and inequalities of Lemma~\ref{lem:cutpairs} still hold.

\begin{lem}\label{lem:cutpairscompact}
Suppose $z_n$ is a sequence of pairs with
$|z_n|\to b$ and for each member $q_i$ of
a countable family, $C(z_n,q_i)\to b_i$.
There is a pair $z$ with $|z|=b$ and
$C(z,q_i)=b_i$ for all $i$.
\end{lem}
\begin{proof}
Write $z_{n,j},q_{i,j}$ for the pairs before
taking the ultralimit. At each $j$ choose
the largest $n\le j$ such that the sizes of
$z_{n,j}$ and the comparisons with
$q_{1,j},\ldots,q_{n,j}$ agree to within
$1/n$ with their respective ultralimits
for $z_n$. If none exists take the zero
pair. The selected indices tend to infinity
along the ultrafilter since each fixed index
qualifies on a set in the ultrafilter.
For a selected index $n$, the size is at most
$1+\sup_m|z_m|$. For each fixed $i$, eventually along the
ultrafilter $n\ge i$, so the error in the $i$th comparison
is at most $1/n$ relative to $C(z_n,q_i)$. Both this error
and the error in size tend to zero, as required.
\end{proof}

\section{The ordered cone of pairs of zero self-distance}
\label{sec:cutcone}

\sectionopening{In this section, we show that the pairs of zero
self-distance give a complete metric space with a distributive
lattice order. Proposition~\ref{prop:cutcone} describes subtraction
in this cone, which we use in Theorem~\ref{th:cutlevels}.}

In the notation of \S\ref{sec:cutpairs}
write $x\preceq y$ if $d(x,y)=0$, or
equivalently $C(x,y)=|x|$. Call a pair
\emph{deterministic} if $x\preceq x$, that is,
$C(x,x)=|x|$ for an independent copy. Denote by $\mathcal J$ the set of
deterministic pairs up to mutual $\preceq$.

\begin{prop}\label{prop:cutcone}
The set $\mathcal J$ is a distributive
lattice with bottom $0$ and a cancellative
commutative addition. Its order and lattice
operations are induced by $\preceq,\wedge,\vee$.
The size $|J|$ is strictly increasing,
additive and modular, and $C(J,x)$ is well
defined for $J\in\mathcal J$ and arbitrary
pairs $x$. The operation $\ominus$ descends
on $\mathcal J$ and
\begin{align}
 J\ominus K\le L &\ \Longleftrightarrow\
                         J\le K+L,\label{eq:cutconediff}\\
 J\le K &\ \Longleftrightarrow\
     K=J+E\quad\text{for some }E\in\mathcal J.
                                            \label{eq:cutconele}
\end{align}
In the latter case $E=K\ominus J$, denoted
also by $K-J$. With
\[
              d_1(J,K)=d(J,K)+d(K,J)
                      =|J\vee K|-|J\wedge K|
\]
this lattice is complete as a metric space.
\end{prop}

\begin{proof}
For arbitrary pairs, $\preceq$ is transitive
by \eqref{eq:cutpairstri}, and $x\preceq y$
implies $|x|\le |y|$ with equality only for
mutual comparison. Moreover $C(w,x)\le C(w,y)$
by the same triangle inequality and
\eqref{eq:cutpairsmax}. Hence the size and
comparisons descend to classes as stated.

First consider arbitrary pairs. If $w\preceq x,y$, then
\eqref{eq:cutpairssuper} gives
\[
  2|w|\le C(w,x\wedge y)+C(w,x\vee y)\le 2|w|.
\]
Thus $w\preceq x\wedge y$. If $x,y\preceq w$, the same sum
is at least $|x|+|y|$ and at most $|x\wedge y|+|x\vee y|$.
These bounds agree, so $x\vee y\preceq w$.
If $w\preceq x$, then $w\preceq x\vee y$ by
\eqref{eq:cutpairssuper}, since
\[
          C(w,x\wedge y)=C(w\wedge y,x)\le C(w,y).
\]
Also $w\wedge y\preceq x$ because
\[
       C(w\wedge y,x)=C(w,x\wedge y)
             \ge C(w,x)+C(w,y)-C(w,x\vee y)\ge C(w,y).
\]
By symmetry, if $x\preceq x'$ and $y\preceq y'$, then
$x\wedge y\preceq x',y'$ and $x,y\preceq x'\vee y'$.
The preceding implications give
\[
 x\wedge y\preceq x'\wedge y',\qquad x\vee y\preceq x'\vee y'.
\]
In particular the operations preserve determinism and descend
to meet and join on the classes. Zero lies below every pair.
Addition and $\ominus$ descend in the same
way by \eqref{eq:cutpairssum} and
\eqref{eq:cutpairsdiff}, with reversed order
in the second argument of $\ominus$.
Modularity and additivity of size are
\eqref{eq:cutpairsadd}--\eqref{eq:cutpairsmax}.

By \eqref{eq:cutpairsincr} we have
\[
                   d(x\ominus y,z)=d(x,y+z)
\]
even for general pairs. This gives
\eqref{eq:cutconediff}. When $J\le K$
it follows that $K\le J+(K\ominus J)$,
and equality holds by size comparison.
Conversely $J\le J+E$ by monotonicity.
This proves \eqref{eq:cutconele}.
For any $J,E$,
$(J+E)\ominus J\le E$ with the same size,
so the two are equal. This gives cancellation
also in inequalities by monotonicity of
$\ominus$ in its first argument.

Translation by $J$ is now an order isomorphism
onto the interval above $J$. Thus it preserves
meets and joins. In particular
\[
         (K\wedge L)+(K\vee L)
           =\big((K\wedge L)+K\big)\vee
                         \big((K\wedge L)+L\big)\le K+L.
\]
Equality follows by modularity of size.
We can therefore expand
\begin{align*}
 (J\wedge K)+(J\wedge L)
   &=(2J)\wedge(J+(K\wedge L))\wedge(K+L)\\
   &=(J\wedge(K\wedge L))+(J\wedge(K\vee L)).
\end{align*}
Indeed, expanding the last line gives the additional term
$J+(K\vee L)$ in the meet. It can be omitted because it lies
above $J+(K\wedge L)$. Taking sizes and subtracting
$|J\wedge K\wedge L|$ from both sides, modularity gives
\[
 |(J\wedge K)\vee(J\wedge L)|=|J\wedge(K\vee L)|.
\]
The left member inside the size is below the right member.
Strict increase of size gives distributivity.

Finally $d_1$ is a metric by
\eqref{eq:cutpairstri} and the definition
of the classes. If $(J_n)$ is Cauchy, take
representatives $x_n$. The sizes converge
as do $C(x_n,x_i)$ for every fixed $i$ by
the triangle inequality for $d$. Take $z$
from Lemma~\ref{lem:cutpairscompact} with
these limiting data. Then
\[
         d(z,x_i)+d(x_i,z)=\lim_n d_1(J_n,J_i)
                                 \longrightarrow0
                                 \quad(i\to\infty).
\]
The triangle inequality gives $0\le d(z,z)\le d(z,x_i)+d(x_i,z)$,
so $z$ is deterministic and its class is the limit.
\end{proof}

By \eqref{eq:cutpairstri}, for every pair $x$,
\begin{equation}\label{eq:cutconecompare}
              |C(x,J)-C(x,K)|\le d_1(J,K).
\end{equation}
Also $x\wedge 0$ has size zero, and
$x\ominus0$ may be taken to be $x$ by
\eqref{eq:cutpairsops}. If $K\le J$, then
\begin{equation}\label{eq:cutconerel}
     C(x,J)-C(x,K)=C(x\ominus K,J-K)
                     \le C(x,J-K).
\end{equation}
Here and below choose representatives whenever
a deterministic class occurs inside an expression
in pairs. The values in \eqref{eq:cutconerel}
are independent of those choices by
\eqref{eq:cutpairsincr}.

\section{A one-variable formula for the comparison of pairs}
\label{sec:cutlevels}

\sectionopening{In this section, we express $C(x,y)$ as an
integral of comparisons with deterministic pairs in
Theorem~\ref{th:cutlevels}. Averaging in each argument then gives
the distributive identity of Theorem~\ref{th:cutlevelsmod},
used in \S\ref{sec:cutdis}.}

The variational argument of \emph{constantterm} associates to $x$
a decreasing family of deterministic pairs. This allows us to use
distributivity in $\mathcal J$ without assuming it for the original
subspaces.

\begin{thm}\label{th:cutlevels}
For any pair $x$ and $t>0$ choose a pair
$J_t=J_t(x)$ maximizing
\begin{equation}\label{eq:cutlevelsmax}
                    C(x,z)-t|z|
\end{equation}
over all pairs, of smallest size among the
maximizers. Such a pair exists and is
deterministic. Its class is uniquely determined
and decreasing in $t$ in the weak sense,
with $J_t=0$ for $t\ge1$. For every pair $y$,
\begin{equation}\label{eq:cutlevels}
                   C(x,y)=\int_0^1 C(J_t(x),y)\,dt.
\end{equation}
\end{thm}

\begin{proof}
The supremum is nonnegative by comparison
with zero. A sequence approaching it has
bounded sizes since $C(x,z)\le|x|$. Pass
to a subsequence of convergent sizes and
use Lemma~\ref{lem:cutpairscompact} with
the single comparison against $x$. The same argument for
a minimizing sequence of sizes among the
maximizers gives the specified choice.

By \eqref{eq:cutpairssuper} and modularity
of size, both $\wedge$ and $\vee$ of two
maximizers give maximizers. Indeed the sum of the two functional
values cannot decrease, and neither can exceed the maximum.
Thus $|J_t\wedge J_t|\ge|J_t|$ by minimality. The reverse
bound holds by \eqref{eq:cutpairsadd}, so $J_t$ is deterministic.
For any other minimum-size choice $J'_t$, the same argument gives
$C(J_t,J'_t)=|J_t|=|J'_t|$, proving uniqueness of the class.

For $0<s<t$ compare $J_s$ with
$J_s\vee J_t$ at $s$, and $J_t$ with
$J_s\wedge J_t$ at $t$. Adding with
\eqref{eq:cutpairssuper} gives
$(t-s)(|J_t|-C(J_s,J_t))\le0$, hence
$J_t\le J_s$. Since $C(x,z)\le |z|$,
zero is optimal for $t\ge1$.

For arbitrary pairs $u,v$ and a deterministic
$E$ we have
\begin{equation}\label{eq:cutlevelsdrop}
   C(u,v)-C(u\ominus E,v\ominus E)
              =C(u,E)+C(v,E)-C(u\vee v,E).
\end{equation}
Indeed in \eqref{eq:cutpairssub} with
$z=E$ the right side vanishes, so we may
expand both sizes there by \eqref{eq:cutpairsmax}.
Also whenever $J,E$ are deterministic,
\begin{equation}\label{eq:cutlevelsrepeat}
 C((x\ominus J)\ominus E,v)
                         = C(x\ominus(J+E),v).
\end{equation}
Both sides equal $C(x,J+E+v)-C(x,J+E)$
by \eqref{eq:cutpairsincr}. In particular
these comparisons do not depend on the
representatives of $J,E$. To see this also
for the expression $C(x,J+E+v)$ with $v$
arbitrary, use
$C(x,J+E+v)=C(x,v)+C(x\ominus v,J+E)$.

Now put
\[
          g(t)=C(y,J_t),\qquad
          R(t)=C(x\ominus J_t,y\ominus J_t).
\]
Then $g$ is nonincreasing and $0\le g\le|y|$.

For $0<s<t\le1$ set $J=J_t$, $E=J_s-J$,
$u=x\ominus J$, $v=y\ominus J$. Optimality
at $t$ against $J+z$, and at $s$ against
$J$, give respectively
\[
          C(u,z)\le t|z|\quad\text{for every }z,\qquad
          C(u,E)\ge s|E|.
\]
Here we used \eqref{eq:cutpairsincr}.
In particular $0\le R(t)\le t|y|$.

We claim
\begin{equation}\label{eq:cutlevelsbound}
  0\le t\big(g(s)-g(t)\big)-\big(R(t)-R(s)\big)
                                   \le (t-s)|E|.
\end{equation}
Indeed $g(s)-g(t)=C(v,E)$, and by
\eqref{eq:cutlevelsrepeat} in both variables,
followed by \eqref{eq:cutlevelsdrop},
\[
            R(t)-R(s)=C(u,E)+C(v,E)-C(u\vee v,E).
\]
The latter is at most
$C(u\wedge v,E)=C(u,v\wedge E)\le t C(v,E)$
by \eqref{eq:cutpairssuper} and the first
optimality bound. For a lower bound use
\[
 C(u\vee v,E)\le C(u+v,E)=C(v,E)+C(E\ominus v,u)
                              \le C(v,E)+t(|E|-C(v,E))
\]
by \eqref{eq:cutpairscomp} and
\eqref{eq:cutpairsincr}. Substituting $C(u,E)\ge s|E|$ gives
\[
 R(t)-R(s)\ge t C(v,E)-(t-s)|E|,
\]
as required.

Sum \eqref{eq:cutlevelsbound} on a partition
$s=t_0<\cdots<t_l=1$. The total error is
at most $\max_i(t_i-t_{i-1})\,|J_s|$, since
$\sum_i|J_{t_{i-1}}-J_{t_i}|=|J_s|-|J_1|$. The main sum is
\[
   \sum_{i=1}^l t_i\big(g(t_{i-1})-g(t_i)\big)
             =s g(s)-g(1)+\sum_{i=1}^l(t_i-t_{i-1})g(t_{i-1}).
\]
Use $J_1=0$, $R(1)=C(x,y)$ and $g(1)=0$.
Letting the mesh decrease to zero gives
\[
                   C(x,y)-R(s)=s g(s)+\int_s^1 g(t)\,dt.
\]
Since $R(s)\le s|y|$ and $g(s)\le |y|$,
we obtain \eqref{eq:cutlevels} by sending
$s$ down to zero.
\end{proof}

\subsection{An exact distributive identity}
\label{sec:r26_distributive}

\sectionopening{In this subsection, we prove that the inequality
\eqref{eq:cutpairssuper} is an equality. Theorem~\ref{th:cutlevelsmod}
deduces the resulting identity for presentations from the integral
formula of Theorem~\ref{th:cutlevels}.}

\begin{thm}\label{th:cutlevelsmod}
For every three pairs, including those of
positive self-distance,
\begin{equation}\label{eq:cutlevelsmod}
               C(z,x\wedge y)+C(z,x\vee y)=C(z,x)+C(z,y).
\end{equation}
In particular for three independent
equal-saturation pairs as in the proof of
Lemma~\ref{lem:cutpairs},
\begin{equation}\label{eq:cutlevelsdis}
        (M_1\cap M_2)+M_3=(M_1+M_3)\cap(M_2+M_3).
\end{equation}
\end{thm}

\begin{proof}
The left side minus the right in
\eqref{eq:cutlevelsmod} equals
\[
  |x\wedge y\wedge z|-|x\vee y\vee z|
       +|x|+|y|+|z|-C(x,y)-C(x,z)-C(y,z)
\]
by \eqref{eq:cutpairsmax}. In particular
it is symmetric. In the original expression
it is a sum of four signed comparisons
with $z$. Hence it equals the integral
of its value with $z$ replaced by $J_t(z)$
by \eqref{eq:cutlevels}. By symmetry the
same averaging is possible for each of
the other two arguments. With all three
arguments deterministic it vanishes by
distributivity and modularity of size in
Proposition~\ref{prop:cutcone}. Apply the
averaging statement three times, first for
two deterministic arguments and one arbitrary,
then for one deterministic argument, then
in general. This requires only successive
one-variable identities.

In the proof of \eqref{eq:cutpairssuper}
the difference between the two sides arose
from the height difference for the inclusion
in \eqref{eq:cutlevelsdis}, divided by $R$.
Both saturations are the same. Thus equality
of heights proves equality of presentations.
\end{proof}

The proof of \eqref{eq:cutlevelsmod} needs no passage of
distributivity through specialization or a limit of ranks.

\section{A simultaneous measure for countably many comparisons}
\label{sec:cutdis}

\sectionopening{In this section, we represent the comparisons of a countable
family of pairs by integrals on one measure space
(Proposition~\ref{prop:cutdis}). Theorem~\ref{th:cutdisrule} gives the
rank factors for sums and intersections. We use these identities in
\S\ref{sec:cutthreshold} to pass from binary comparisons to levels.}

Only deterministic classes need be represented by sets. Their meets
and joins correspond to intersection and union. We impose no such
requirement on addition and make no identification of points of
the measure space with arithmetic places.

\begin{prop}\label{prop:cutdis}
For any countable family of pairs there exist a $\sigma$-finite
measure space $(\Omega,\mu)$, a countable subset
$\mathcal D\subseteq\mathcal J$ containing the deterministic classes
in the family, and measurable functions $0\le f_x\le1$ for the given
pairs such that
\begin{align}
                 \int f_x\,d\mu &\le |x|,\label{eq:cutdisnorm}\\
             \int f_x f_y\,d\mu&= C(x,y).\label{eq:cutdisinner}
\end{align}
The family may be closed under the operations
of \eqref{eq:cutpairsops} and enlarged by
representatives of all members of $\mathcal D$.
For each $J\in\mathcal D$, $f_J$ is the
indicator of a set $E_J$ of measure $|J|$.
We can take $\mathcal D$ closed under finite
meets and joins, with the sets representing
these by intersection and union up to null
sets. All the functions $f_x$ are limits in
$L^1$ of finite linear combinations of these
indicators. We have almost everywhere
\begin{align}
           f_{x\wedge y}&=f_x f_y,\label{eq:cutdismin}\\
           f_{x\vee y}&=f_x+f_y-f_x f_y.\label{eq:cutdismax}
\end{align}
\end{prop}

\begin{proof}
Repeatedly add the indicated operations
and the deterministic maximizers $J_t(x)$
for positive dyadic $t\le1$ of each given
pair, and take the countable union.
Include zero. Take $\mathcal D$ to consist
of the deterministic classes encountered.

Enumerate $\mathcal D$. For a prescription
of membership or nonmembership in the first
$n$ sets, with at least one positive choice,
assign the corresponding set the mass
\begin{equation}\label{eq:cutdiscell}
                |J|-|J\wedge K|,
\end{equation}
where $J$ is the meet of the positive
choices, $K$ the join of the negative
ones, and an empty join is zero. The mass
is nonnegative. For a further class $L$ the
two new masses add to the old one since
\[
      |J\wedge (K\vee L)|
       =|J\wedge K|+|J\wedge L|-|J\wedge K\wedge L|
\]
by Proposition~\ref{prop:cutcone}. Realize
each prescription with first positive choice at the
$n$-th step by a new half-open interval of
length \eqref{eq:cutdiscell}, disjoint from
all earlier ones. At subsequent steps split
this interval and its pieces into the stated
lengths. Use the disjoint union of the new
intervals with ordinary length measure.
No interval is needed for points outside every set.
The resulting measure is $\sigma$-finite since we introduced only
countably many intervals of finite length. The successive partitions
define sets $E_J$ realizing the prescribed masses.
Indeed, for an arbitrary finite prescription
with at least one positive choice the same
splitting identity applies on adding any
missing earlier choices. In particular
intersections of sets in the family have mass the
size of the corresponding meet. This and
modularity imply the set identities for
meets and joins, by checking the measure
of the symmetric differences.

For $n$ a power of two set
\[
          f_{x,n}=\frac1n\sum_{i=1}^n
                            \mathbf1_{E_{J_{i/n}(x)}} .
\]
After discarding one null set these increase
with dyadic refinement since the classes
decrease with $t$. Take the pointwise
limit $f_x$. When $x$ represents a
deterministic $J$, the unique maximizing
class for $0<t<1$ is $J$.
Indeed $C(x,z)\le\min(|J|,|z|)$, with
$z=x$ attaining the resulting maximum
$(1-t)|J|$ in \eqref{eq:cutlevelsmax},
and equality forces mutual comparison
with $x$. Thus $f_x=\mathbf1_{E_J}$.

Put $M(t)=\sup_z(C(x,z)-t|z|)$ for
$0\le t\le1$. Then $M(0)\le|x|$, $M(1)=0$,
and for $0\le s<t\le1$ we have
\[
                 M(s)-M(t)\ge(t-s)|J_t(x)|.
\]
Sum this inequality over consecutive dyadic points of mesh $1/n$.
Then $\int f_{x,n}\,d\mu\le M(0)-M(1)\le |x|$. Monotone convergence
gives \eqref{eq:cutdisnorm} and $L^1$ convergence. Equality
$\int f_x\,d\mu=|x|$ is not needed.

For $J\in\mathcal D$, integrating
$f_{x,n}$ over $E_J$ gives the right
Riemann sum for $C(J_t(x),J)$. Thus
\[
                       \int_{E_J} f_x\,d\mu=C(x,J)
\]
by \eqref{eq:cutlevels}. Now integrating
$f_x f_{y,n}$ gives the Riemann sum for
$C(x,J_t(y))$, proving \eqref{eq:cutdisinner}.

Two bounded functions in the $L^1$ closure
of the span of these indicators agree if
their integrals over all $E_J$ agree.
Indeed integrate their difference against
linear combinations approximating the
difference to deduce that its square has
integral zero. The product $f_x f_y$
belongs to this closure, by the bounded
approximations above and the set identities.
First, $f_{y\wedge J}=f_y\mathbf1_{E_J}$
for $J\in\mathcal D$, since integrating
over $E_K$ gives $C(y,J\wedge K)$ on
both sides by associativity. Then
\[
        \int_{E_J} f_x f_y\,d\mu
           = C(x,y\wedge J)
           =\int_{E_J} f_{x\wedge y}\,d\mu.
\]
This proves \eqref{eq:cutdismin}. Finally
\eqref{eq:cutlevelsmod} tested against $J$
gives \eqref{eq:cutdismax}.
\end{proof}

\subsection{Scalar equations of different ranks}\label{sec:r26_ranks}
\sectionopening{In this subsection, we retain the saturation in the normalization
of each pair. This gives the coefficients in Theorem~\ref{th:cutdisrule}
and the distributivity assertion of Corollary~\ref{cor:cutdis}.}

For a scalar presentation $P$ put
\[
  x_P=
   \begin{cases}
       [P,U_P],&p(P)>0,\\
       0,&p(P)=0,
   \end{cases}
 \qquad
      D_P=p(P)f_{x_P},\qquad \sigma_P=p(P)-D_P.
\]
Here $U_P$ on the right of the pair denotes
its identity presentation. For any
countable family of presentations, include
all their $x_P$ in the preceding construction.
In particular
\begin{equation}\label{eq:cutdisloss}
        0\le D_P\le p(P),\qquad
        \int D_P\,d\mu\le H(P)-H(U_P).
\end{equation}

\begin{thm}\label{th:cutdisrule}
Suppose $P,Q$ are independent scalar
presentations of ranks $p,q$. Include
also their intersection and sum. Then
\begin{align}
 H(P\cap Q)
    &=qH(P)+pH(Q)-\int D_P D_Q\,d\mu,\label{eq:cutdisheight}\\
 \sigma_{P\cap Q}&=\sigma_P\sigma_Q,\qquad
 \sigma_{P+Q}=\sigma_P+\sigma_Q-\sigma_P\sigma_Q
                      \quad\text{almost everywhere}.\label{eq:cutdissum}
\end{align}
\end{thm}
\begin{proof}
The formulas hold when $p q=0$ since
a presentation of rank zero is zero. In
the remaining case write $U=U_P$, $V=U_Q$,
$x=x_P$, $y=x_Q$. By \eqref{eq:cutprodspace},
\[
            PV\cap UQ=(P\cap V)\cap(U\cap Q)=P\cap Q.
\]
The saturation of the intersection is $UV$.
Thus $x_{P\cap Q}=x\vee y$ and
\eqref{eq:cutdismax} gives the intersection
formula for $\sigma$. Also
\begin{align*}
 pq\, C(x,y)&=H(PV+UQ)-H(UV)\\
            &=q H(P)+p H(Q)-H(P\cap Q)
\end{align*}
by \eqref{eq:cutprodht} and modularity.
This is \eqref{eq:cutdisheight} by
\eqref{eq:cutdisinner}.

For the sum put $s=p+q-pq$. The identity
presentation of the space $U+V$ agrees
with the sum of the identity presentations.
Indeed the latter is included in the former,
of the same rank. Its height
$H(U)+H(V)-H(U\cap V)$ agrees with the
space height by \eqref{eq:slocorner} on
$U\subseteq W'$, $V\subseteq W'$.

Test against any pair $z=[A,B]$ of rank
$r>0$ on fresh sites. For sequences of
pairs the calculation is done before taking
the ultralimit. Write
\[
          T_P=PB+UA,\qquad T_Q=QB+VA .
\]
Then
\[
   rs\, C(x_{P+Q},z)=H(T_P+T_Q)-H(UB+VB).
\]
Here $UB\cap VB=UVB$ by preservation of
intersections. Moreover
\[
 \begin{split}
 T_P\cap T_Q
    &=(T_P\cap V)\cap(T_Q\cap U)\\
    &=(PVB+UVA)\cap(QUB+UVA),
 \end{split}
\]
since $T_P\le U$, $T_Q\le V$, and
\eqref{eq:cutprodspace} applies with $V,U$
respectively. Subtract the height of $UVB$
from that of this intersection. By modularity
the result is
\[
        rpq\big(C(x,z)+C(y,z)-C(x\wedge y,z)\big).
\]
Indeed the two terms in the intersection are $T_P V$ and $T_Q U$.
The product formula gives
\[
 H(T_P V)-H(UVB)=q\big(H(T_P)-H(UB)\big)=rpq\,C(x,z).
\]
The terms involving $H(V)$ cancel because both ranks are $rp$.
Interchanging $P,Q$ gives $rpq\,C(y,z)$ for the other difference.
The sum is $(PV+UQ)B+UVA$, whose height minus $H(UVB)$ is
$rpq\,C(x\wedge y,z)$ by the definition of the meet.
Using modularity again in the expression
for $rs\, C(x_{P+Q},z)$ and dividing by $r$
gives
\[
    s C(x_{P+Q},z)
      =p(1-q)C(x,z)+q(1-p)C(y,z)+pq\, C(x\wedge y,z).
\]
By testing against $z=J\in\mathcal D$
this yields
\[
                 D_{P+Q}=(1-q)D_P+(1-p)D_Q+D_P D_Q
\]
almost everywhere by \eqref{eq:cutdismin}
and the uniqueness argument in the proof of
Proposition~\ref{prop:cutdis}.
Subtract from $s$ to obtain the sum
formula in \eqref{eq:cutdissum}.
\end{proof}

\begin{cor}\label{cor:cutdis}
For independent scalar presentations $P,Q,R$,
\[
          (P\cap Q)+R=(P+R)\cap(Q+R).
\]
\end{cor}
\begin{proof}
The left side is included in the right.
The sums of the two ranks and of the two
heights in
\[
        (P\cap Q)\cap R,\quad (P+Q)\cap R
\]
equal those for $P\cap R,Q\cap R$
respectively. For ranks this is
multiplicativity and modularity. For
heights use \eqref{eq:cutdisheight},
modularity of the heights of $P,Q$,
and $D_{P\cap Q}+D_{P+Q}=D_P+D_Q$ by
\eqref{eq:cutdissum}. Expanding by modularity
now gives equal ranks and heights in the asserted inclusion.
The order criterion gives equality.
\end{proof}

\section{Levels of scalar equations and the arithmetic comparisons}
\label{sec:cutthreshold}
\sectionopening{In this section, we identify the strict sublevel sets
of $\sigma_P$ with deterministic classes (Lemma~\ref{lem:cutthresholdlevel}).
Theorem~\ref{th:cutthreshold} approximates almost every such class by
scalar presentations and shows how a vanishing size constrains the
arithmetic comparisons of \S\ref{sec:cutpositive}.}

Let $P$ be a scalar presentation with
$p=p(P)>0$. For $0\le a<p$ set
\[
                J(P,a)=J_{1-a/p}(x_P)\in\mathcal J .
\]
As $a$ increases the classes increase. The strict inequality
$\sigma_P<a$ below determines which endpoint to use at a jump.

\begin{lem}\label{lem:cutthresholdlevel}
For every pair $x$, its classes $J_t(x)$
are right continuous in $d_1$ for $t>0$.
In the construction of
Proposition~\ref{prop:cutdis}, whenever
$J_t(x)$ is included we have
\[
            E_{J_t(x)}=\{f_x>t\}
                              \quad\text{up to null sets}.
\]
In particular
\[
        E_{J(P,a)}=\{\sigma_P<a\},\qquad
        \mu\{\sigma_P<a\}=|J(P,a)|.
\]
The quantity $\mu\{\sigma_P=a\}$ for
$0<a<p$ is independent of the family
containing $x_P$, and is zero except for
countably many $a$.
\end{lem}
\begin{proof}
If $t_i\downarrow t>0$, the increasing
classes $J_{t_i}(x)$ are bounded by $J_t(x)$.
The sizes converge, so the classes are
Cauchy by the metric formula. The limit
is below $J_t(x)$ by the comparison
inequality \eqref{eq:cutconecompare}, and
maximizes \eqref{eq:cutlevelsmax} at $t$
by passing to the limit. Minimality of
$|J_t(x)|$ thus forces equality.

For $0<t<1$, the sets for dyadic $d>t$
are contained in $E_{J_t(x)}$ and exhaust
its measure by right continuity. Their
union is exactly $\{f_x>t\}$ up to null
sets by the dyadic sum defining $f_x$.
For $t\ge1$ both sets are null. Even if
$J_t(x)$ was not included, the dyadic
union determines the measure of
$\{f_x>t\}$ to be $|J_t(x)|$. The assertions
for $\sigma_P$ follow, since $\mu\{\sigma_P=a\}$
is the right jump of this increasing size
function of $a$ and it is finite on compact
subintervals of $[0,p)$.
\end{proof}

For a sequence of scalar presentations we write $I_n\to J$,
where $J\in\mathcal J$, if
\begin{equation}\label{eq:cutthresholdapprox}
      p(I_n)\longrightarrow1,\qquad
      H(I_n)\longrightarrow |J|,\qquad
      p(I_n) C(x_{I_n},J)\longrightarrow |J|.
\end{equation}
Independent copies give the same comparisons. In any simultaneous
representation the three conditions are equivalent to
\begin{equation}\label{eq:cutthresholdlone}
 p(I_n)\to1,\quad
 \|D_{I_n}-\mathbf1_{E_J}\|_1\to0,\quad
 H(I_n)-\int D_{I_n}\,d\mu\to0.
\end{equation}
Indeed, since $0\le D_I\le1$ and $\int_{E_J}D_I\,d\mu=p(I)C(x_I,J)$,
\[
 H(I)+|J|-2p(I)C(x_I,J)
 =\left(H(I)-\int D_I\,d\mu\right)
  +\|D_I-\mathbf1_{E_J}\|_1 .
\]
Both terms on the right are nonnegative by \eqref{eq:cutdisloss}.
Conversely $L^1$ convergence gives convergence of the integrals
over $E_J$ and over the whole space.

\begin{thm}\label{th:cutthreshold}
For the binary comparisons of
Theorem~\ref{th:cutpolar}, almost surely on
$a<p$ we have
\begin{equation}\label{eq:cutthreshold}
              P_n\longrightarrow J(P,a),\qquad m=|J(P,a)|.
\end{equation}
For any fixed effective divisor $D$ of
positive degree,
\begin{equation}\label{eq:cutthresholdphi}
   |J(P,a)|=0\quad\Longrightarrow\quad
        \mu_D\{\phi:u_\phi(P)<a\}=0
                   \qquad (0\le a<p).
\end{equation}
\end{thm}
\begin{proof}
Use one measure for all the presentations obtained by finitely many
binary choices, their associated pairs and the dyadic levels of those
pairs. Only countably many objects occur. At each
step the two independent copies have the
same function, since the underlying pairs
are taken up to simultaneous permutation.
By \eqref{eq:cutdissum},
\[
             D_{P_n}=F_n(p)-F_n(\sigma_P)
\]
outside one null set in $\Omega$ for every finite sequence of choices.
For almost every
path this converges almost everywhere in
$\Omega$ to the indicator of
$\{\sigma_P<a<p\}$. Indeed the only possible
ties are $a=p$ or $\sigma_P=a$, and we may
discard the countably many exceptional
thresholds of Lemma~\ref{lem:cutthresholdlevel}
and the endpoints. On paths with $a<p$,
$\{\sigma_P<a\}$ represents the class
$J(P,a)$ in the sense that
\[
      \int_{\{\sigma_P<a\}} D_{P_n}\,d\mu
                       =p_n C(x_{P_n},J(P,a)).
\]

For a level outside the countable family, take dyadic $d$
decreasing to $1-a/p$ from above. The sets increase to the required
set up to a null set. The corresponding classes converge in $d_1$,
so \eqref{eq:cutconecompare} gives the same identity. The empty
level at $a=0$ is immediate.

Write $B_n=\int D_{P_n}\,d\mu\le H_n$.
On the paths of Theorem~\ref{th:cutpolar}
with $a<p$ we have
\[
  H_n\ge B_n\ge \int D_{P_n}^2\,d\mu
       =2p_nH_n-H(P_n\cap P_n')\longrightarrow m,
\]
using \eqref{eq:cutdisheight} on an independent
copy and the equality of absolute height
increments in that proof. Thus $B_n\to m$
on these paths.

The space $\Omega$ can have infinite measure, so pointwise
convergence alone does not determine the limit of $B_n$.
We take expectations over the binary choices.
Since each $F_n(u)$ has expectation $u$,
\[
        \mathbb E B_n=\int D_P\,d\mu
           =\mathbb E\mu\{\sigma_P<a<p\}.
\]
For the second equality integrate over $a$
first, using nonnegative simple functions
increasing to the indicator if necessary.
By Fatou's inequality on $\Omega$ and
then on the path space,
\[
  \mu\{\sigma_P<a<p\}\le\liminf_n B_n,\qquad
  \mathbb E\liminf_n B_n\le\int D_P\,d\mu .
\]
The first inequality must therefore be
equality almost surely. On $a<p$ this gives
$m=|J(P,a)|$. Bounded convergence over
$\{\sigma_P<a\}$, a set of finite measure,
gives the remaining comparison in
\eqref{eq:cutthresholdapprox}, proving
\eqref{eq:cutthreshold}.

Finally, if $\mu_D\{u_\phi(P)<a\}>0$,
there is some $0<a'<a$ with the same
strict positivity at $a'$. With positive
probability the uniform threshold lies
between $a'$ and $a$. On almost every
such path we have $m>0$ by
Theorem~\ref{th:cutpositive}. By
\eqref{eq:cutthreshold} and monotonicity
of $J(P,\cdot)$ this implies $|J(P,a)|>0$,
as asserted.
\end{proof}

Thus the classes $J(P,a)$ detect rank
loss in each arithmetic specialization,
in one direction.
For example if $\sigma_P\ge c$ almost
everywhere in the measure of
Proposition~\ref{prop:cutdis}, with
$0<c\le p$, then $u_\phi(P)\ge c$
almost surely in each fixed
infinitesimal law. Apply
\eqref{eq:cutthresholdphi} first to
thresholds below $c$ and then use a
countable sequence increasing to $c$.
No identification of the two measure
constructions is needed.

\section{Measuring equations by limiting section spaces}
\label{sec:cutresponses}

\sectionopening{In this section, we construct the limiting spaces of
Proposition~\ref{prop:cutresponseslimit} and compute their effect on
sections in Theorem~\ref{th:cutresponses}. The estimate uniform in
the width will allow us to compare moving presentations in
\S\ref{sec:cutmotion}.}

Call $J\in\mathcal J$ a \emph{regular condition} if it admits
regular scalar presentations converging to it in the sense of
\eqref{eq:cutthresholdapprox}. Write $\mathcal R$ for their set.
We continue to place the presentations away from $S_0$.

\subsection{A bound for products}\label{sec:r26_products}
\sectionopening{In this subsection, we deduce Lemma~\ref{lem:r26_productbound}
from Theorem~\ref{th:sloproduct} to bound the error in
Theorem~\ref{th:cutresponses}.}

\begin{lem}\label{lem:r26_productbound}
For independent presentations $P,Q$ of ranks
$p,q$ and real $s,t$,
\begin{equation}\label{eq:cutresponsesprod}
 h^i(PQ,s+t)\le q h^i(P,s)+p h^i(Q,t)
                                  \qquad (i=0,1).
\end{equation}
\end{lem}
\begin{proof}
The two inequalities are equivalent by
\eqref{eq:cutpresenth} and the height and
rank formulas. We prove the one for $i=0$.

Write $[B,Y]$, $[C,Z]$ for the domain
intervals of the presentations, so that
$h^0(P,s)=\mathcal H(B,Y;s)$ and similarly
for $Q$. The domain interval for $PQ$ is
\[
      [A,Y\boxtimes Z],\qquad
          A=B\boxtimes Z+Y\boxtimes C
\]
by Proposition~\ref{prop:cutprod}. With
$l(B,Y)=p$, $l(C,Z)=q$, the case $i=0$
is precisely \eqref{eq:cutlayerprod}
at total parameter $s+t$ and second parameter $t$.
\end{proof}

\subsection{The limiting space}\label{sec:r26_sectionlimits}
\sectionopening{In this subsection, we show that the limit at fixed width depends
only on $J$. The comparison in Proposition~\ref{prop:cutresponseslimit}
uses disjoint supports even when the original sequences overlap. }

\begin{prop}\label{prop:cutresponseslimit}
Let $J\in\mathcal R$, $m=|J|$. For each
$k$ there is a unique limit
\[
                 V_k(J)=\lim_n\Gamma_k(I_n)
                           \qquad(I_n\to J),
\]
independent of the approximating sequence.
These spaces are constant, supported on
$S_0$, and satisfy \eqref{eq:cutpolarflag}.
Also $h^0(I_n,w)\to(w-m)_+$ for each
$w\in\R$.
\end{prop}
\begin{proof}
For $I_i'\to J$, $I_j\to J$ on disjoint
supports we have
\[
            H(I_i'\cap I_j)\to m,\qquad
            p(I_i'\cap I_j)\to1
                        \qquad(i,j\to\infty).
\]
Indeed in \eqref{eq:cutdisheight} both
functions in the integral are bounded
by one and converge to $\mathbf1_{E_J}$
in $L^1$ by \eqref{eq:cutthresholdlone}.
Use \eqref{eq:cutpolarrank} with a fresh
copy to obtain the asserted limit of
$h^0$. The intersection of the two section
spaces at width $k$ has limiting rank
$(k-m)_+$ by the lower bound
\eqref{eq:cutpresenth} and inclusion.
The rank distance thus tends to zero.
For any placements compare both with
a common fresh copy as in
Theorem~\ref{th:cutpolar}. This proves
the Cauchy property and independence.
The assertions on the constant family,
supports and filtration follow by the
same equivariance and padding argument
as there.
\end{proof}

\subsection{A uniform error in the width}\label{sec:r26_width}
\sectionopening{In this subsection, we compare a fixed presentation with the limiting
spaces at two widths. Theorem~\ref{th:cutresponses} recovers the
integral of $\sigma_P$ over $E_J$ in the scalar case.}

Write $F$ for a presentation of arity $b$.
Use the notation $V_k(J)^{[1]}$ for its
repetition in these $b$ columns. Set
\[
  e_{k,w}(F,J)=\operatorname{exc}
              \big(\Gamma_{k,w}(F), V_k(J)^{[1]}\big)
                         \qquad(0\le w\le k).
\]
Here $\operatorname{exc}(X,X')=r(X)-r(X\cap X')$. The numbers $e_{k,k}$ increase by
padding and are bounded by $bm$ for $m=|J|$.
Define
\[
                    L_J(F)=\lim_k e_{k,k}(F,J).
\]

\begin{thm}\label{th:cutresponses}
For $J\in\mathcal R$, $m=|J|$ and
$0\le w\le k$ we have
\begin{equation}\label{eq:cutresponseswidth}
  0\le L_J(F)-e_{k,w}(F,J)
                \le h^1(F,w-m)-h^1(F,w).
\end{equation}
If $I_n\to J$ are placed off the support
of $F$, then
\begin{equation}\label{eq:cutresponsescost}
  L_J(F)=\lim_n\big(H(F\cap I_n^b)-p(I_n)H(F)\big).
\end{equation}
Here $I_n^b$ denotes the direct product
of $b$ copies in the $b$ target coordinates
on the same sites. For a scalar presentation
$P$, of rank $p$,
\begin{equation}\label{eq:cutresponsesone}
       L_J(P)=p\big(|J|-C(x_P,J)\big)
                       =\int_{E_J}\sigma_P\,d\mu .
\end{equation}
\end{thm}

\begin{proof}
Put $q_n=p(I_n)$, $G_n=F\cap I_n^b$. We
have $FI_n\le G_n$ by comparison in each
factor with the full space, and their
common saturation is $U_F\boxtimes U_{I_n}$.
If $P\le Q$ have the same saturation,
$h^1(Q,w)\le h^1(P,w)$ for every $w$.
Indeed, intersecting the two section spaces at a larger width
with the common filtration at $w$ recovers the two smaller spaces.
Thus the quotient at $w$ embeds into the quotient at the larger width.
The rank of the latter tends to $H(P)-H(Q)$ by
\eqref{eq:cutpresentasym}. Now apply \eqref{eq:cutpresenth}.

Using Lemma~\ref{lem:r26_productbound} we obtain
\begin{align*}
      0\le h^1(G_n,w)&\le h^1(FI_n,w)\\
             &\le q_n h^1(F,w-m)+p(F)h^1(I_n,m).
\end{align*}
The last term tends to zero by
Proposition~\ref{prop:cutresponseslimit}.

The excess defining $e_{k,w}$ with
$V_k(J)$ replaced by $\Gamma_k(I_n)$
equals
\[
   h^0(F,w)-h^0(G_n,w)
     =H(G_n)-q_nH(F)+(1-q_n)(w p(F)-H(F))
                       +h^1(F,w)-h^1(G_n,w).
\]
Use the intersection and rank identities
for sections. Thus for each $k,w$,
putting $a_n=H(G_n)-q_nH(F)$,
\[
  e_{k,w}-h^1(F,w)\le\liminf_n a_n
    \le\limsup_n a_n\le e_{k,w}-h^1(F,w)+h^1(F,w-m).
\]

In these inequalities $n$ has already tended to infinity at fixed
$k,w$. Now take $k=w\to\infty$ through integers. Both $h^1$ terms
tend to zero, proving \eqref{eq:cutresponsescost}.
Return to the upper bound at the original $k,w$ and
use $e_{k,w}\le e_{k,k}\le L_J(F)$ to get
\eqref{eq:cutresponseswidth}. In particular
the bound is uniform in $J$ of bounded
size, since $h^1(F,\cdot)$ is nonincreasing
by \eqref{eq:cutrrdiff}.
For $b=1$,
\eqref{eq:cutdisheight} and
\eqref{eq:cutthresholdlone} give
\[
                L_J(P)=p m-\int_{E_J} D_P\,d\mu.
\]
This is \eqref{eq:cutresponsesone}.
\end{proof}

In particular a space $U$ with identity
presentation and scalar output has
$L_J(U)=r(U)m$. For an arbitrary scalar
$P$, if $K\in\mathcal R$ satisfies
$K\le J(P,a)$, one has
\begin{equation}\label{eq:cutresponseslevel}
                     L_K(P)\le a |K|.
\end{equation}
Indeed $E_K\subseteq\{\sigma_P<a\}$ up
to null sets in a common representation
by Lemma~\ref{lem:cutthresholdlevel}.
The argument applies to a portion of the
condition as well as to the whole level.

\section{Regular conditions and their motion}
\label{sec:cutmotion}

\sectionopening{In this section, we prove that regular conditions are
closed under the lattice operations and limits
(Proposition~\ref{prop:cutmotion}). We then show that a single sequence
of moving presentations suffices for a prescribed level at all generic
points (Theorem~\ref{th:cutmotionlevel}). This will allow us to move a
positive condition by arithmetic translations.}

\subsection{The closed family of regular conditions}\label{sec:r26_closed}
\sectionopening{In this subsection, we recover the metric on $\mathcal R$ from
section spaces of sufficiently large width in
Proposition~\ref{prop:cutmotion}.}

\begin{prop}\label{prop:cutmotion}
The family $\mathcal R$ contains zero and
every $J(P,a)$ for $0\le a<p(P)$. It is
closed for $d_1$ and under addition, meet
and join. For $J,K\in\mathcal R$,
\begin{align}
 V_k(J\vee K)&=V_k(J)\cap V_k(K),\label{eq:cutmotionmeet}\\
 \operatorname{exc}(V_k(J),V_k(K))
                   &\le |K|-C(J,K).\label{eq:cutmotionexc}
\end{align}
Equality holds in \eqref{eq:cutmotionexc}
if $k\ge |J\vee K|$. In particular the
rank distance of the two spaces then
equals $d_1(J,K)$.
\end{prop}

\begin{proof}
The unit presentation approximates zero.
If $J_i\to J$ in $d_1$ with $J_i\in\mathcal R$,
use \eqref{eq:cutthresholdapprox} to select
one approximant to $J_i$ at error $1/i$
in all three numerical comparisons. These
approximate $J$ by \eqref{eq:cutconecompare}
and $||J_i|-|J||\le d_1(J_i,J)$. Thus
$\mathcal R$ is closed. By
Theorem~\ref{th:cutthreshold} the set of
thresholds giving regular classes is dense
in $(0,p(P))$, since the threshold is uniform.
Approach any positive $a<p(P)$ from below
and use the right continuity of
$J_t(x_P)$ in $t$. At zero the class
is zero.

Take $I_n\to J$, $R_n\to K$ in the sense
of \eqref{eq:cutthresholdapprox} with
independent placements. In \eqref{eq:cutdissum}
the corresponding $D$ functions for
$I_n\cap R_n$ and $I_n+R_n$ converge in
$L^1$ to the indicators of $E_J\cup E_K$
and $E_J\cap E_K$ respectively. Indeed
with $p_n=p(I_n)$ and $q_n=p(R_n)$ the
first function equals
\[
            q_n D_{I_n}+p_n D_{R_n}-D_{I_n}D_{R_n}
\]
and their sum is $D_{I_n}+D_{R_n}$.
Use \eqref{eq:cutthresholdlone} and the
bound by one. By \eqref{eq:cutdisheight}
and modularity their heights converge to
$|J|+|K|-C(J,K)$ and $C(J,K)$, respectively,
and their ranks tend to one. Thus
\begin{equation}\label{eq:cutmotionops}
              I_n\cap R_n\to J\vee K,\qquad
              I_n+R_n\to J\wedge K .
\end{equation}

Also $I_n R_n\to J+K$. In fact, on discarding
any initial zero ranks,
\[
                x_{I_n R_n}=x_{I_n}+x_{R_n}
\]
by \eqref{eq:cutprodsat} and the identity
for products of spaces. The comparison
$d(x_{I_n},J)+d(J,x_{I_n})$ tends to zero
since $C(x_{I_n},J)\to|J|$ and
\[
              C(x_{I_n},J)\le |x_{I_n}|
                                     \le H(I_n)/p_n.
\]

Apply the same argument for $K$, then
\eqref{eq:cutpairssum} in both directions
with fixed representatives of $J,K$.
Together with the product laws for ranks
and heights this proves the convergence for
the product.

The first formula in \eqref{eq:cutmotionops}
and preservation of intersections of
sections give \eqref{eq:cutmotionmeet}.
The resulting excess equals
\[
                  (k-|J|)_+-(k-|J\vee K|)_+.
\]
This proves all remaining statements by
modularity of size.
\end{proof}

\subsection{Moving conditions}\label{sec:r26_moving}
\sectionopening{In this subsection, we construct representatives in $\mathcal A_0$
in Proposition~\ref{prop:cutmotiongeneric} and prove completeness
in Lemma~\ref{lem:r26_complete}.}

A moving condition $\mathcal J_y$ means a
family with values in $\mathcal R$, specified
up to generic equality, such that for some
sequence of moving scalar presentations
$I_n(y)$,
\[
                      I_n(y)\longrightarrow\mathcal J_y
                              \quad\text{generically}
\]
in the sense of \eqref{eq:cutthresholdapprox}.
Thus convergence is required on a single
generic set, with no uniform rate prescribed.
We write $J(y)$ for such a family,
to distinguish it from the cone
$\mathcal J$.

\begin{prop}\label{prop:cutmotiongeneric}
For a moving condition $J(y)$ the size is
generically a constant $m_J$. There are
unique representatives $K_k(J)\in\mathcal A_0$,
supported on $S_0$, with
\[
               V_k(J(y^t))=y\big((K_k(J))_t\big)
\]
generically for all $t$ and $k$ together.
In particular
$r(K_k(J))=(k-m_J)_+$.
Addition, meet and join taken pointwise
on a generic set yield moving conditions.
The translate $J^t(y)=J(y^t)$ is moving
and $K_k(J^t)=(K_k(J))_t$.
\end{prop}

\begin{proof}
The heights of $I_n(y)$ are generically
constant for all $n$ simultaneously by
Theorem~\ref{th:cutgenerickernel}, so their
limit is generically constant. Use the
representatives in that theorem and
Proposition~\ref{prop:cutresponseslimit}
to take the limit by \S\ref{sec:cutgeneric}.
The resulting representative is supported
on $S_0$ by uniqueness and equivariance,
as in Corollary~\ref{cor:cutpolarmove}.
The same generic set works at $y^t$ for every real $t$.
Indeed the required domain inclusions persist under every translation.
Thus we impose the domain inclusions at $y$ once, without taking
an intersection of exceptional-set complements indexed by $t$.

For a translate, replace the variable argument of each presentation
by its translate. For two approximating sequences, choose permutations
at each index, fixing $S_0$ and placing the two supports outside
$S_0$ disjointly. These choices use the given supports of the constant
and variable arguments and precede evaluation at $y$.
Evaluation commutes with these permutations. The
operations on approximating sequences in
Proposition~\ref{prop:cutmotion} preserve
the moving property by \S\S\ref{sec:cutgeneric}
and \ref{sec:cutprod}. They therefore give
the required approximations on a common
generic set.
\end{proof}

For two moving conditions $J,K$, write
$d_1(J,K)$ also for the generic distance.
It exists by the proposition and
\eqref{eq:cutmotionexc}, and
\begin{equation}\label{eq:cutmotionmetric}
    d_1(J,K)=\operatorname{dist}(K_k(J),K_k(K))
                                       \quad(k\ge m_J+m_K).
\end{equation}
This is a metric up to generic equality.
In this notation the map $t\mapsto J^t$
is continuous by strong continuity of
translation on $\mathcal A_0$. Translation
is isometric.

For any moving presentation $F_y$, also
$L_{J(y)}(F_y)$ is generically constant.
Indeed take the limit of excesses defining
it. Both spaces have representatives at
every fixed integer width by
Theorem~\ref{th:cutgenerickernel} and
Proposition~\ref{prop:cutmotiongeneric}.
In particular, for scalar moving approximants
each number in \eqref{eq:cutthresholdapprox}
is generically constant by
\eqref{eq:cutresponsesone}.

\begin{lem}\label{lem:r26_complete}
Moving conditions modulo generic equality form a complete metric space
for $d_1$.
\end{lem}
\begin{proof}
Given a Cauchy sequence $J_i$, impose on $y$ the
countably many requirements making all
distances equal their generic values, and
realizing all the preceding numerical
comparisons for given sequences approximating
the $J_i$. At each such point there is
a limit in $\mathcal R$ by completeness
and closedness. Use zero elsewhere.
Select one approximant for $J_i$ with
the three errors in
\eqref{eq:cutthresholdapprox} at most
$1/i$ at their generic values. This index depends only on $i$,
since the numerical comparisons are constant on the common generic
set. As in the proof of Proposition~\ref{prop:cutmotion}, the selected
sequence converges to the pointwise limit there in the sense of
\eqref{eq:cutthresholdapprox}. Hence the limit is moving. Its distance
to $J_i$ is generically $\lim_j d_1(J_i,J_j)$, which tends to zero.
\end{proof}

\subsection{A common sequence of equations for a level}\label{sec:r26_onelevel}
\sectionopening{In this subsection, we prove Theorem~\ref{th:cutmotionlevel} by
recovering the distribution away from zero from moments of order
at least two. This determines the numerical comparisons before
we choose a path.}

\begin{thm}\label{th:cutmotionlevel}
Let $P_y$ be a moving scalar presentation
of positive generic rank $p$. For every
$0\le a<p$, $J(P_y,a)$ is a moving
condition, using zero when the level is
undefined. For \eqref{eq:cutpositivepair}
its generic size is positive whenever
$b<a<p$.
\end{thm}
\begin{proof}
Fix independent placements in each finite expression formed from
$P_y$ by sums and intersections, including the two operations used
in Theorem~\ref{th:cutthreshold}. The expressions are countable.
On one generic set their ranks and heights are all constant.
At each $y$ in this set apply Proposition~\ref{prop:cutdis} to
this family. The measure space may depend on $y$. Write $D=D_{P_y}$
in that space.

We claim that the moments
\begin{equation}\label{eq:cutmotionmom}
                      \int D^j\,d\mu,\qquad j\ge2
\end{equation}
are determined by the common numerical
data. Indeed for a sum $Q$ of $l\ge1$
independent copies, \eqref{eq:cutdissum}
gives
\[
             D_Q=(1-p+D)^l-(1-p)^l.
\]
Consequently
\[
 \int D D_Q\,d\mu
 =\sum_{i=1}^l \binom{l}{i}(1-p)^{l-i}\int D^{i+1}\,d\mu .
\]
By \eqref{eq:cutdisheight} the left side is determined by the
ranks and heights of $Q$, a fresh copy of $P_y$ and their
intersection. The coefficient of the highest moment is one.
Starting with $l=1$ proves the claim by induction. This argument
does not require the first moment to be determined by the heights.

Consequently for any fixed polynomial $R$
and $0<\epsilon\le p$ the numbers
\[
                 \int_{\{D>\epsilon\}} R(D)\,d\mu
\]
are common to all these points. Indeed
integrate continuous functions of
$D$ against the finite measure $D^2d\mu$.
Their integrals are determined by
\eqref{eq:cutmotionmom} by polynomial
approximation on $[0,1]$. Explicitly for
continuous $g$ take the polynomial
$\mathbb E g(T/n)$ with $T$ binomial of
parameters $n,u$. Uniform convergence to
$g(u)$ follows by uniform continuity and
$\Pr\{|T/n-u|>\delta\}\le1/(4n\delta^2)$.
Now use the functions of $u$ given by
\[
       \frac{R(u)}{\max(u,\epsilon)^2}
                         \min(1,j(u-\epsilon)_+)
\]
and bounded convergence as $j\to\infty$.

For every $a<p$ in the stated range take
$\epsilon=p-a$. We obtain the common size
of $J(P_y,a)$ by taking $R=1$. For every
finite sequence of binary choices with presentation $I$
we have $D_I=F_n(p)-F_n(p-D)$, another
polynomial. Thus we also get a common
number $p(I) C(x_I,J(P_y,a))$ by integrating
this polynomial over the indicated set,
using Lemma~\ref{lem:cutthresholdlevel}.
If the level is outside the countable family, we use the dyadic
unions as in Theorem~\ref{th:cutthreshold}. Thus for each $a$
all three quantities in \eqref{eq:cutthresholdapprox} for each
finite sequence have the same values throughout the generic set.
No further restriction on $y$ was imposed in varying $a$.

Apply Theorem~\ref{th:cutthreshold} at just one point of this set.
Given $0<a<p$, choose thresholds $a_i\uparrow a$ strictly below $a$
with an approximating path for each $a_i$. This is possible because
the threshold has uniform law. Each chosen path works at every
point of the set by the numerical equalities above. Hence
$J(P_y,a_i)$ is moving. By Lemma~\ref{lem:cutthresholdlevel} these
conditions increase to $J(P_y,a)$ in $d_1$ at each such $y$.
Their mutual distances are differences of their generic sizes,
so they are Cauchy for the generic metric as well.
Lemma~\ref{lem:r26_complete} identifies the moving limit with
the stated pointwise limit up to generic equality.
At $a=0$ the condition is zero. For
\eqref{eq:cutpositivepair}, take the
particular generic point so that
Corollary~\ref{cor:cutpositive} applies on
the same paths as
Theorem~\ref{th:cutthreshold}. Some threshold
strictly between $b$ and $a$ has positive
size, hence so does $a$.
\end{proof}

\section{A positive moving condition on a short interval of offsets}
\label{sec:cutlocal}

\sectionopening{In this section, we use countably many values of the
length map to construct the moving condition of
Theorem~\ref{th:cutlocal}. The product bound of
Lemma~\ref{lem:cutlocalprod} gives a positive lower bound for its size
independent of the fineness of the partition. In
\S\ref{sec:cutlayerscontrol} we use the resulting restrictions to
construct finite chains.}

Put
\[
         A_t=\Theta'(t),\qquad b=r(A_0),\qquad
         \gamma=\tfrac12\sup_t\operatorname{dist}(A_t,A_0)>0 ,
\]
the supremum being positive by \eqref{eq:cutpositivegap}.
If $X$ is constant then for all $v,t$ we have
\[
 \operatorname{dist}(A_v,A_0)\le
 \operatorname{dist}(A_v,X)+\operatorname{dist}(X,A_0)
 =2\operatorname{dist}(A_t,X)
\]
by translation invariance. Thus $\operatorname{dist}(A_t,X)\ge\gamma$
for every constant $X$ and every $t$.

Write $P_y(t,u)$ for the sum presentation $A_t+yA_u$.
Since $yA_u$ is constant, the ordinary sum has rank
\[
 r(A_t+yA_u)=r(A_0+yA_u)=p
\]
generically for all $t,u$ simultaneously. The last equality follows
from Theorem~\ref{th:cutgenerickernel} applied to
\eqref{eq:cutpositivepair} with $y$ replaced by $y^u$.
In particular $p\ge b+\gamma/2$ by \eqref{eq:cutpositivegap}.

For $0<\eta<\gamma/2$ let
\[
          N(t,u,\eta)(y)=J(P_y(t,u),b+\eta).
\]
These are moving conditions by
Theorem~\ref{th:cutmotionlevel}.
Order relations between moving conditions
mean generic order.

\begin{lem}\label{lem:cutlocalprod}
For independent scalar presentations $P,Q$,
an effective divisor $D$ of positive degree,
and $h,k>0$,
\begin{equation}\label{eq:cutlocalprod}
 (h+k)q_{h+k}(PQ)
                  \le h p(Q)q_h(P)+k p(P)q_k(Q)
\end{equation}
in the notation of \S\ref{sec:cutpositive}.
Consequently for the product $P^{*l}$ of
$l\ge1$ independent copies we have
$q_h(P^{*l})\le p(P)^{l-1} q_{h/l}(P)$.
\end{lem}
\begin{proof}
Write $P=(Y,f)$, $Q=(Z,g)$, $B=Y\cap\ker f$,
$C=Z\cap\ker g$. Use the graph product
$G=J_fY\boxtimes J_gZ$ of \S\ref{sec:cutfiber}
with coordinates $(z,fz,gz,fgz)$, and
twists
\[
 E=(0,-hD,-kD,-(h+k)D),\qquad
 E'=(0,0,0,-(h+k)D).
\]
Write $\lambda(F)=-V_E(F)$ and
$\lambda'(F)=-V_{E'}(F)$ for the decreases in volume.
By the product degree identity and deleting
redundant coordinates at the zero twist,
\begin{align*}
      \lambda(G)&=r(Z)\ell_{hD}(f;Y)+r(Y)\ell_{kD}(g;Z),\\
      \lambda'(G)&=\ell_{(h+k)D}(f\otimes g;Y\boxtimes Z).
\end{align*}

Consider the corner
\[
            G_0=J_f B\boxtimes J_g Z+J_f Y\boxtimes J_g C.
\]
It has last coordinate zero, so $\lambda'(G_0)=0$.
By \eqref{eq:slocorner} at the product
twists and at zero,
\[
             \lambda(G_0)=r(C)\ell_{hD}(f;Y)+r(B)\ell_{kD}(g;Z).
\]
Since $E\le E'$, the difference
$\lambda-\lambda'$ increases under
inclusion, by the increasing difference
of volumes used in Lemma~\ref{lem:divdefect}.
Thus $\lambda'(G)\le\lambda(G)-\lambda(G_0)$.
Subtracting gives coefficients $r(Z)-r(C)=p(Q)$ and
$r(Y)-r(B)=p(P)$ for the two lengths. Divide by $\partial D$
to obtain \eqref{eq:cutlocalprod}. Iterating with $l$ equal
depths $h/l$ proves the last assertion.
\end{proof}

\subsection{Restriction to a band}\label{sec:r27_band}
\sectionopening{In this subsection, we restrict an initial condition
to successively smaller bands. In Theorem~\ref{th:cutlocal} we fix
one depth for the initial condition before we refine any partitions.}

For regular conditions $F,R$ define
\[
             F|_R=\lim_{l\to\infty}(F\wedge lR)
\]
and use the same operation for moving
conditions. This is restriction to the
band generated by $R$, meaning the part
captured by arbitrary multiples of $R$.
Indeed the increasing sequence has bounded
sizes and is Cauchy by the order formula for
$d_1$. Its limit exists by the two completeness
statements in \S\ref{sec:cutmotion}.
For moving conditions the equality holds
also pointwise generically, by using
countably many equalities of distances to
the limit. This operation is monotone in
both arguments, since comparison is closed
in $d_1$ by \eqref{eq:cutconecompare}.
If $B\le F|_R$ then $B|_R=B$. In fact
$B\wedge lR=B\wedge (F\wedge lR)\to B$,
by continuity of meet.

For this continuity, meeting with a fixed
condition contracts the size difference
between nested conditions by modularity.
Apply this to the meet and join of two
arbitrary conditions to get contraction
for $d_1$. The same argument works for
joins.

Fix $\eta_*=\gamma/16$. For any prescribed
$r>0$, choose rational $c>0$ with $c<r/4$
sufficiently small that
\[
      \tfrac12\operatorname{dist}(A_s,A_0)<\eta_*/2
                                  \qquad(|s|\le c).
\]
Let $S=[-c,c]$, $I=(-c,c]$ and
$J_*=N(0,0,\eta_*)$. Enumerate the rationals
$t_i$, starting with $t_1=0$, and take
$\eta_n=\eta_*2^{-n}$. For each $n\ge1$
choose a finite partition $\mathcal P_n$
of $I$ into half-open intervals with
rational endpoints, nested under refinement.
Choose the mesh small enough that for each
piece $U$, with midpoint $s_U$,
\[
      \tfrac12\operatorname{dist}(A_{-s},A_{-s_U})<\eta_n/2
                              \qquad (s\in\overline U).
\]
Write
\begin{equation}\label{eq:cutlocaltest}
 R_n=\bigvee_{U\in\mathcal P_n}
              \bigwedge_{i=1}^n N(t_i,t_i-s_U,\eta_n),
             \qquad B_n=\bigwedge_{j=1}^n R_j.
\end{equation}

\begin{thm}\label{th:cutlocal}
The limit
\[
                   J=\lim_{n\to\infty}J_*|_{B_n}
\]
is a moving condition of strictly positive
size. It satisfies
\begin{equation}\label{eq:cutlocalband}
                 J\le J_*,\qquad J|_{R_n}=J
                                             \quad(n\ge1).
\end{equation}
\end{thm}
\begin{proof}
The conditions decrease with $n$, so the
limit exists and \eqref{eq:cutlocalband}
holds by the preceding observations. It
remains to bound $|J_*|_{B_n}|$ below uniformly in $n$.

Choose a single generic point $y$ realizing
the sizes and operations of all the
conditions above, including the finite
multiples and restrictions in their
definitions. Use Proposition~\ref{prop:cutgeneric}
to impose these countably many requirements
and supply the effective divisors $D(U)$
of \S\ref{sec:cutarith}, including $D(I)$.
They are chosen for this point only.
Write $q_{h,U}$ for normalized image
rank at depth $hD(U)$.

For the initial equation $P_y(0,0)$,
the comparison law for $D(I)$ has
$u_\phi(P_y(0,0))< b+\eta_*/2$ almost
surely by \eqref{eq:cutarithmeet}. For
$U\in\mathcal P_j$, $i\le j$ and any
finer piece $V\subseteq U$, that for $D(V)$
has
\begin{equation}\label{eq:cutlocalnear}
 u_\phi(P_y(t_i,t_i-s_U))
   =b+\tfrac12\operatorname{dist}(A_{t_i-s_\omega},A_{t_i-s_U})
                              < b+\eta_j/2
\end{equation}
almost surely. Here constant distances
are preserved and $s_\omega\in\overline V$.

Choose a path in Theorem~\ref{th:cutthreshold} for the initial
equation with $b+\eta_*/2<a_*<b+\eta_*$ on which the conclusion
of Theorem~\ref{th:cutpositive} holds for $D(I)$. Such a path exists
because the threshold has uniform law.
With $M_l$ the successive presentations
along this path, write
\[
        M_l\to J_*'=J(P_y(0,0),a_*)\le J_*(y).
\]
By \eqref{eq:cutpositiveident} the limiting function $L$ has
$L'_+(0)=0$. Since $L(0)=0$, choose $h>0$ with $L(h)/h<1/2$.
Thus
\begin{equation}\label{eq:cutlocalanchor}
                         \lim_l q_{h,I}(M_l)<1/2.
\end{equation}

For each of the countably many equations indexed by $(j,U,i)$
in \eqref{eq:cutlocaltest}, choose a path with threshold in
$(b+\eta_j/2,b+\eta_j)$ satisfying both theorems for $U$ and all
its finer pieces. These impose only countably many almost sure
requirements for each equation.
Let its presentations be $Q_l(j,U,i)$.
Each sequence approximates a class bounded
above by the corresponding $N$ at $y$.
By \eqref{eq:cutlocalnear} and
\eqref{eq:cutpositiveident},
\begin{equation}\label{eq:cutlocalsmall}
          \lim_{\delta\downarrow0}\lim_l
                       q_{\delta,V}(Q_l(j,U,i))=0
\end{equation}
for each of these $V$.

Fix $n$ and form $T_l$ approximating
$B_n'\le B_n(y)$ by the very same finite
operations as in \eqref{eq:cutlocaltest}
on the smaller levels. Thus at the
presentation level use sums for meets and
intersections for joins, with independent
placements throughout as in
\eqref{eq:cutmotionops}. At each $l$ give
every occurrence of a leaf its own disjoint countable support
outside $S_0$, using the extension argument of
Proposition~\ref{prop:c60} with $S_0$ fixed. Each internal
domain is supported on the union of the supports below it,
so the two arguments at every vertex are independent. The scalar
maps are fixed under these permutations. The graph formula
\eqref{eq:divlength} therefore leaves every leaf length
unchanged for each fixed divisor, including all the $D(V)$.
By \eqref{eq:cutthresholdapprox} the approximated classes
are also unchanged by replacing the leaves by copies.
Induction up this finite tree now gives the asserted
approximation. An entire tree can in turn be copied by one
permutation, preserving its internal placements relative to
one another.

For each $V\in\mathcal P_n$ let $U_j(V)\in\mathcal P_j$ be
the unique interval containing $V$ at each
$j\le n$. Lemma~\ref{lem:cutpositiveops}
and the upper bound for rank of a sum give
\[
       q_{\delta,V}(T_l)\le
               \sum_{j=1}^n\sum_{i=1}^j
                         q_{\delta,V}(Q_l(j,U_j(V),i)).
\]
Indeed for each join over pieces we used
an intersection and hence may keep the
term belonging to $U_j(V)$. Since
$D(I)$ is the disjoint sum of the $D(V)$,
normalized rank at $\delta D(I)$ is the
average with weights $|V|/|I|$ by
additivity of lengths. By \eqref{eq:cutlocalsmall},
\[
           \lim_{\delta\downarrow0}\limsup_l
                              q_{\delta,I}(T_l)=0 .
\]
The number of terms can depend on $n$
because we may now take a large multiple
of $B_n'$. For fixed positive integer $k$,
take $M_l+T_l^{*k}$ on independent
placements. This approximates
$J_*'\wedge k B_n'$ by
Proposition~\ref{prop:cutmotion}. By
Lemma~\ref{lem:cutlocalprod},
\[
     q_{h,I}(M_l+T_l^{*k})
                  \le q_{h,I}(M_l)+q_{h/k,I}(T_l).
\]
Here the $k$ whole trees and $M_l$ occupy disjoint supports,
and the omitted factor $p(T_l)^{k-1}$ is at most one.
Write $W_l=M_l+T_l^{*k}$. For fixed $n,k$ we have
$p(W_l)\to1$ and $H(W_l)\to |J_*'\wedge k B_n'|$ by
\eqref{eq:cutthresholdapprox}. By \eqref{eq:cutpositiveloss}
and nonnegativity of the saturation height,
\[
 H(W_l)\ge h|I|\big(p(W_l)-q_{h,I}(M_l)-q_{h/k,I}(T_l)\big).
\]
Taking the lower limit in $l$ gives
\[
   |J_*'\wedge k B_n'|\ge
         |I|\left(h-L(h)-h\limsup_l q_{h/k,I}(T_l)\right).
\]
For every $k$ the left side is at most $|(J_*|_{B_n})(y)|$,
since $J_*'\le J_*(y)$ and $B_n'\le B_n(y)$. Let $k$ tend
to infinity at fixed $n,h$. The last error vanishes by the
finite sum estimate above. In particular the number of leaves
need not be bounded as $n$ varies.

The point $y$ was chosen to realize the generic sizes of
all the original restrictions by
Proposition~\ref{prop:cutmotiongeneric}. Only these sizes
are transferred from $y$. Neither the smaller thresholds
nor the approximating paths need be generic in $y$.
The restrictions decrease to $J$ in $d_1$, hence their sizes
converge to $m_J$. The argument works at every fixed depth
with the same initial path by Theorem~\ref{th:cutpositive},
so in fact
\begin{equation}\label{eq:c74bound}
       m_J\ge |I|\sup_{x>0}\big(x-L(x)\big).
\end{equation}
At the depth $h$ in \eqref{eq:cutlocalanchor} this gives
$m_J>h|I|/2$ as required.
\end{proof}

For each $V$ the intervals $U_j(V)$ select compatible offsets at
all earlier refinements. The paths and large multiples are needed
only at the one point $y$ chosen in the proof. The definition of
$J$ uses only the fixed levels, the lattice operations and limits.

\section{Lengths on an interval of presentations}
\label{sec:cuttest}

\sectionopening{In this section, we define a length for any pair
(Lemma~\ref{lem:cuttest}) and bound the associated pseudometric on
finite expressions (Proposition~\ref{prop:cuttestexpr}).
In \S\ref{sec:cutlayerscontrol} the pair will represent a difference
of regular conditions. Such a difference need not have been obtained
by a regular approximation.}

In a pair $[C,B]$ both presentations are scalar, whereas $F$ may
have any arity $b$.

\begin{lem}\label{lem:cuttest}
For $x=[C,B]$ on sites off $F$, put
\begin{equation}\label{eq:cuttest}
         L_x(F)=\frac{l(BF\mid C^b)}{r_x}
                  =\frac{b H(C)-H(C^b+BF)}{r_x}.
\end{equation}
For general pairs take the ultralimit.
Then $L_x$ is nonnegative, increasing under
inclusion, additive on direct products and
submodular. It is invariant under site
permutations of $F$, using a fresh
placement of the pair as needed. For an
identity presentation $Y$ and for arbitrary
$F$,
\begin{equation}\label{eq:cuttestspace}
        L_x(Y)=r(Y)|x|,\qquad L_x(F)\le p(F)|x|.
\end{equation}
For a scalar matrix $t$ and $F\le G$ we have
\begin{equation}\label{eq:cuttestmap}
                L_x(tG)-L_x(tF)\le L_x(G)-L_x(F).
\end{equation}
For scalar presentations $P$,
\begin{equation}\label{eq:cuttestscalar}
           L_x(P)=p(P)\big(|x|-C(x_P,x)\big).
\end{equation}
In particular the latter value depends only
on the class of $x$ when $x$ is deterministic,
and agrees with \eqref{eq:cutresponsesone}
for a regular class.
\end{lem}

\begin{proof}
For any finite comparison place the pair on sites disjoint from
all the presentations under consideration. We can permute the pair
while fixing these presentations, so the choice of placement does
not affect the result. The lengths are defined since
$U_{BF}\subseteq U_C^b$. Nonnegativity,
monotonicity and additivity follow from
\S\ref{sec:cutprod}. For submodularity use
\[
  (C^b+BF)\cap(C^b+BG)\ \ge\
                     C^b+B(F\cap G)
\]
with both saturations equal to $U_C^b$.
The corresponding sum is $C^b+B(F+G)$.
Apply the height order and modularity
in \eqref{eq:cuttest}.

We have $BY=B^b\cap Y$ and
$BY\cap C^b=CY$ by \eqref{eq:cutprodspace}.
Thus the length in \eqref{eq:cuttest}
is $H(CY)-H(BY)=r(Y)(H(C)-H(B))$
by the product law. This proves the first
formula in \eqref{eq:cuttestspace}, and the
second follows from $F\le U_F$.
These bounds justify the ultralimits.

For $U_P\subseteq U_Q$ in any arity,
\[
                    l(tP\mid tQ)\le l(P\mid Q).
\]
Indeed $t(P\cap Q)\le tP\cap tQ$ with
saturation $tU_P$, so the left side is
at most $H(t(P\cap Q))-H(tP)$.
By \eqref{eq:cutpresentexact} this is
bounded by $H(P\cap Q)-H(P)$ because
$(P\cap Q)\cap\ker t\le P\cap\ker t$
with equal saturation.

If $t$ maps into arity $a$, take $P=BG$ and $Q=BF+C^b$.
The product commutes with composition by $t$
by \eqref{eq:cutproddef}. Also
$t(C^b)\le C^a$ by linearity on the section
spaces. By \eqref{eq:cutprodexactlength},
\[
 \begin{split}
 r_x(L_x(tG)-L_x(tF))
     &=l(t(BG)\mid t(BF)+C^a)\\
     &\le l(BG\mid BF+C^b)=r_x(L_x(G)-L_x(F)).
 \end{split}
\]

Finally for scalar $P$ and $U=U_P$ we have
$BP\le BU\le U$, so
\[
           l(BP\mid C)=l(BP\mid C\cap U)
                        =H(CU)-H(CU+BP).
\]
Subtract and add $H(BU)$ and use
\eqref{eq:cutpairsops} and
\eqref{eq:cutprodht} to get
\eqref{eq:cuttestscalar} for $p(P)>0$.
It holds also at rank zero. All numerical
identities now pass to ultralimits.
\end{proof}

\subsection{A pseudometric attached to a pair}\label{sec:r27_distance}
\sectionopening{In this subsection, we use submodularity to bound the
distance between a scalar expression and its translated evaluation by
the sum of the distances on its generators
(Proposition~\ref{prop:cuttestexpr}).}

For spaces $Y,Z$ of finite height in our
regular family off $S_0$, put
\[
      d_x(Y,Z)=2L_x(Y+Z)-(r(Y)+r(Z))|x|.
\]
The argument of $L_x$ is the sum
\emph{presentation}. If there is any
ambiguity we write $Y+_{\rm pr} Z$ for this
sum, reserving $Y+Z$ for the ordinary
space. By monotonicity and
\eqref{eq:cuttestspace},
\begin{equation}\label{eq:cuttestdist}
      0\le d_x(Y,Z)\le |x|\operatorname{dist}(Y,Z).
\end{equation}

Then $d_x$ is a pseudometric. For the triangle
inequality apply submodularity to
$Y+_{\rm pr} U$ and $U+_{\rm pr} Z$,
using $U$ below their intersection and
$Y+_{\rm pr} Z$ below their sum. On constants
we have equality in the upper bound since
the sum presentation of two constants is
the ordinary sum. Indeed both have height
zero and the same saturation.

\begin{prop}\label{prop:cuttestexpr}
Let $Y$ be the value of a fixed expression
formed from constants and permuted copies
of $A_{t_i}$ by finite scalar operations, all
generators supported off $S_0$. For any point
$y$ whose domain contains these generators, and
any real $s$,
\begin{equation}\label{eq:cuttestexpr}
           d_x(Y,y(Y_{-s}))
              \le \sum_i d_x(A_{t_i},y A_{t_i-s}),
\end{equation}
where a separate index is used for each
occurrence of a nonconstant generator. The
estimate uses any pair $x$ as above.
\end{prop}

\begin{proof}
The domain of $y$ contains all translated generators by translation
stability. Thus evaluation after translation preserves the rank of
every subexpression and gives constant spaces. For an original
space $R$ let $R'$ be its constant counterpart. We bound
\[
        e(R)=L_x(R+_{\rm pr}R')-r(R')|x|
                            =\tfrac12 d_x(R,R').
\]
For constants the excess is zero, and for
permuted generators it is unchanged by the
permutation. Direct products add excesses
by \eqref{eq:cuttest} and the ordinary
linear formulas for products and sums of
presentations.

For $R=U\cap V$ apply submodularity to
$R+_{\rm pr}U'$ and $R+_{\rm pr}V'$.
Their intersection contains $R+_{\rm pr}R'$,
and their sum contains the ordinary constant
sum $U'+V'$. Hence
\[
 \begin{split}
 L_x(R+_{\rm pr}R')+r(U'+V')|x|
     &\le L_x(U+_{\rm pr}U')+L_x(V+_{\rm pr}V'),\\
 e(R)&\le e(U)+e(V)
 \end{split}
\]
by modularity of rank on the constant spaces.

For an ordinary scalar image $R=tU$, let
$F$ denote the image presentation of $U$
under $t$. We have $F\le R$. The corresponding
image of $U'$ is exactly the identity
presentation $R'$ since it has height zero.
By submodularity and \eqref{eq:cuttestmap},
\[
 \begin{split}
 L_x(R+_{\rm pr}R')-L_x(R)
      &\le L_x(F+R')-L_x(F)\\
      &\le L_x(U+_{\rm pr} U')-L_x(U).
 \end{split}
\]
Here we used $t(U+_{\rm pr} U')=F+R'$
as presentations, which follows by composing
the matrix defining the sum with $t$.
Since the two ordinary ranks in each pair
agree, $e(R)\le e(U)$. Ordinary sums use
addition on a product. For a scalar inverse
image, intersect the product of a free
space and the given space with the constant graph
of the scalar map and project. These rules
give \eqref{eq:cuttestexpr} by induction.
\end{proof}

\subsection{Separation from a fixed condition}\label{sec:r27_fixed}
\sectionopening{In this subsection, we deduce disjointness of certain
levels from the triangle inequality. Corollary~\ref{cor:cuttestfixed}
gives generic vanishing of their comparisons with any fixed pair.}

Take $0<\eta<\gamma/4$. If $X$ is a fixed
regular space of rank $b$ in arity one,
of finite height and supported off $S_0$,
and $Y_i$ are constants of rank $b$ also
off $S_0$ with distances at least $\gamma$
between distinct members, put
\[
               P_i=X+_{\rm pr}Y_i .
\]
Suppose $p(P_i)>b+\eta$. Then
\begin{equation}\label{eq:cuttestdisjoint}
       J(P_i,b+\eta)\wedge J(P_j,b+\eta)=0
                                                 \qquad(i\ne j).
\end{equation}
Indeed take $x$ representing the meet.
By \eqref{eq:cuttestscalar} and Lemma~\ref{lem:cutthresholdlevel},
$L_x(P_i),L_x(P_j)\le(b+\eta)|x|$, so
$d_x(X,Y_i),d_x(X,Y_j)\le 2\eta |x|$.
Their sum is at least $d_x(Y_i,Y_j)\ge\gamma |x|$
by the triangle inequality on the constants.
Thus $(\gamma-4\eta)|x|\le0$, forcing $|x|=0$.

\begin{cor}\label{cor:cuttestfixed}
For any fixed pair $x$, fixed $t,u\in\R$
and $0<\eta<\gamma/4$,
\[
                    C(x,N(t,u,\eta)(y))=0
                                     \quad\text{generically}.
\]
\end{cor}
\begin{proof}
It suffices to show
$C(x,N(t,u,\eta)(y))<\delta$
generically for each rational
$\delta>0$. If this fails,
choose successively points $y_i$ violating
that inequality, each meeting the generic
rank requirements and having in its
domain all the previous $Y_j=y_j A_u$.
Failure of a generic assertion allows a
counterexample with any countable family of
domain requirements.

Then $Y_i=y_i A_u$ has distance
$\operatorname{dist}(A_u,Y_j)\ge\gamma$
from each previous $Y_j$, since $y_i$
fixes constants and is isometric on its
domain. By \eqref{eq:cuttestdisjoint} the
selected classes have pairwise zero meet.
Represent any finite number of them with
$x$ by Proposition~\ref{prop:cutdis}.
The corresponding sets are disjoint up
to null sets, so the sum of the comparisons
is at most $\int f_x\,d\mu\le|x|$.
This contradicts arbitrarily many terms
at least $\delta$.
\end{proof}

For instance, take $x=x_P$ for a fixed scalar presentation
supported off $S_0$. Then \eqref{eq:cuttestscalar} and symmetry give
\[
 L_{N(t,u,\eta)(y)}(P)=p(P)\left|N(t,u,\eta)(y)\right|
 \qquad\text{generically}.
\]

\section{Controlling the successive layers of a moving condition}
\label{sec:cutlayerscontrol}

\sectionopening{In this section, we bound the excess for two nested
conditions by the length on their difference
(Lemma~\ref{lem:cutlayercost}). Theorem~\ref{th:cutlayerchain}
constructs a single chain for a finite family of scalar expressions
at every sufficiently large width. We specialize these inequalities
in \S\ref{sec:cutenough}.}

\begin{lem}\label{lem:cutlayercost}
Let $E,F\in\mathcal R$ with $E\le F$ and
let $Y,X$ be regular scalar spaces of finite
height off $S_0$, with $X$ constant. For
$k\ge|F|$ we have
\begin{equation}\label{eq:cutlayercost}
 \operatorname{exc}\big(\Gamma_k(Y)\cap V_k(E),
                             V_k(F)+X^k\big)
         \le L_{F-E}(Y+_{\rm pr} X)-r(X)|F-E|.
\end{equation}
Here the right side uses
\eqref{eq:cuttestscalar}, which requires
only $F-E\in\mathcal J$. If $r(X)=r(Y)$
the right side is $\frac12 d_{F-E}(Y,X)$.
\end{lem}

\begin{proof}
Take approximations $I_n\to E$ and $G_n\to F$
independently on sites disjoint from $X$ and $Y$.
The identity spaces $U_{G_n}$ approximate
zero, since $p(G_n)\to1$ and
$H(U_{G_n})\to0$ by \eqref{eq:cutthresholdlone}
and \eqref{eq:cutdisloss}. Put
\[
             C_n=I_n\cap G_n,\qquad B_n=I_n U_{G_n}.
\]
By \eqref{eq:cutmotionops} and the product
rule in \S\ref{sec:cutmotion} these approximate
$F$ and $E$, respectively.

Also $C_n\le B_n$ by \eqref{eq:cutprodspace},
with the same saturation. Omitting finitely
many terms,
\[
       z_n=[C_n,B_n]=x_{G_n}\ominus x_{I_n},\qquad
                           r_{z_n}\to1 .
\]
Indeed the numerator in
\eqref{eq:cutpairsops} is the intersection
of $G_n\cap U_{I_n}$ and $I_n\cap U_{G_n}$.
By \eqref{eq:cutpairssum} and
\eqref{eq:cutpairsdiff}, $d(z_n,F-E)$
and $d(F-E,z_n)$ tend to zero. Here we use
the two directed comparisons for each approximating sequence
with its limit obtained in the proof of
Proposition~\ref{prop:cutmotion}. Hence for
$P=Y+_{\rm pr} X$,
\begin{equation}\label{eq:cutlayercompare}
               L_{z_n}(P)\longrightarrow L_{F-E}(P)
\end{equation}
by \eqref{eq:cuttestscalar} and the triangle
inequality for $d$.

For fixed $n$ abbreviate
$C=C_n$, $B=B_n$ and set
\[
      W=\Gamma_k(Y)\cap\Gamma_k(B),\qquad
      T=X^k\cap\Gamma_k(B),\qquad V=\Gamma_k(C).
\]
Then $V,W,T\subseteq\Gamma_k(B)$.
By the constant section identity,
\eqref{eq:cutprodspace} and intersection of
sections, $T=\Gamma_k(XB)$ and $W=\Gamma_k(YB)$.
As $W+T\subseteq\Gamma_k(PB)$, ordinary
linear algebra gives
\begin{align*}
  \operatorname{exc}(W,V+X^k)
      &=\operatorname{exc}(W+T,V)-\operatorname{exc}(T,V)\\
      &\le\operatorname{exc}(\Gamma_k(PB),\Gamma_k(C))
                                      -\operatorname{exc}(T,V).
\end{align*}

For the first equality intersect $V+X^k$
with $\Gamma_k(B)$ to obtain $V+T$, then
subtract dimensions modulo $V$.

Since $U_{PB}\subseteq U_C$, the first
excess on the last line is at most
$l(PB\mid C)=r_{z_n}L_{z_n}(P)$.
Indeed \eqref{eq:c68_excess} identifies this length
with the supremum of the excess over all widths for
the fixed pair $PB,C$. The other term is
\[
       \operatorname{exc}(T,V)
          = r(X)\big(r(\Gamma_k(B))-r(\Gamma_k(C))\big),
\]
since $T\cap V=X^k\cap V$ and both section
spaces have supports disjoint from $X$.
For the support assertion use equivariance
of the sections for permutations fixing
$S_0$, and the choice of placements off $X$.

Take $n\to\infty$ using
\eqref{eq:cutlayercompare}. For $k\ge|F|$
the limiting difference of ranks is
$|F|-|E|=|F-E|$ by \eqref{eq:cutpolarflag}.
This proves \eqref{eq:cutlayercost}.
\end{proof}

For a moving condition $E$ write $E\le F$
for generic comparison, as above. Then
$K_k(F)\subseteq K_k(E)$ for all $k$ by
\eqref{eq:cutmotionmeet} and evaluation.
For a scalar expression $Y$ as in
Proposition~\ref{prop:cuttestexpr} put
\begin{equation}\label{eq:cutlayernumber}
  \lambda_k(E,F;Y,s)=
   \operatorname{exc}\big(\Gamma_k(Y)\cap K_k(E),
                             K_k(F)+(Y_{-s})^k\big).
\end{equation}

For $k\ge m_F$ we have generically, with
$Z=F(y)-E(y)$,
\begin{equation}\label{eq:cutlayereval}
      \lambda_k(E,F;Y,s)\le
                              \tfrac12 d_Z(Y,y(Y_{-s})).
\end{equation}
In fact impose the countably many domain
requirements for all the spaces occurring
on the right of \eqref{eq:cutlayernumber}.
Their ranks and operations are preserved
by $y$, and $\Gamma_k(Y)$ is fixed since
it is constant. Use
Proposition~\ref{prop:cutmotiongeneric} at
$t=0$ and Lemma~\ref{lem:cutlayercost}
with $X=y(Y_{-s})$. This is a constant
supported off $S_0$ by the form of the
expression and the support rule for $y$.
Its rank equals $r(Y)$.

\begin{thm}\label{th:cutlayerchain}
Let $J$ be the moving condition of
Theorem~\ref{th:cutlocal} and $m=m_J$.
There is a countable family of finite
increasing chains of moving conditions
\[
                0=J_0\le J_1\le\cdots\le J_l=J
\]
with an offset $s_i\in S$ for each step,
such that for every scalar expression $Y$
as above and every $\epsilon>0$ some
chain satisfies
\begin{equation}\label{eq:cutlayerchain}
        \sum_{i=1}^l\lambda_k(J_{i-1},J_i;Y,s_i)
                             \le\epsilon
                             \quad\text{for every }k\ge m.
\end{equation}
One chain can serve any prescribed finite
family of expressions. The offsets used are
rational.
\end{thm}

\begin{proof}
For a fixed $n$ write $R_n=\bigvee_U T_U$,
where $T_U$ is the meet in
\eqref{eq:cutlocaltest}. Arrange these $T_U$ in order of the
intervals, repeating the whole sequence $L$ times. Denote the successive
entries by $T^{(1)},\ldots,T^{(l-1)}$
and use
\[
     J_i=J\wedge\left(\sum_{j=1}^i T^{(j)}\right)
                               \qquad(0\le i<l).
\]
Use offset $s_i=s_U$ for $T^{(i)}=T_U$,
and append the final condition $J_l=J$
with offset zero. This gives the countable
family as $n,L$ range over positive integers.

At every step except the last,
$J_i(y)-J_{i-1}(y)\le T^{(i)}(y)$
generically. Indeed for deterministic
classes $D,H,G$,
\[
             D\wedge(H+G)\le (D\wedge H)+G
\]
by preservation of meet under translation.
For any fixed $n$ the final size difference
$m-m_{J_{l-1}}$ tends to zero as $L$ increases.
In fact $\sum_{j<l}T^{(j)}\ge L R_n$ because
a sum dominates the join, so use
\eqref{eq:cutlocalband}.

For a nonfinal step let
$Z=J_i(y)-J_{i-1}(y)$ on the generic set.
From $Z\le N(t_j,t_j-s_i,\eta_n)(y)$ and
the length formula \eqref{eq:cuttestscalar} with
Lemma~\ref{lem:cutthresholdlevel},
\[
            d_Z(A_{t_j},y A_{t_j-s_i})\le2\eta_n |Z|
                                             \qquad(j\le n).
\]

For any fixed $v\in\R$ the triangle
inequality, \eqref{eq:cuttestdist} and
translation isometry give
\[
 \tfrac12 d_Z(A_v,y A_{v-s_i})\le
       \left(\eta_n+\min_{1\le j\le n}
                     \operatorname{dist}(A_v,A_{t_j})\right)|Z|.
\]
For each $v$ the parenthesis tends to zero by continuity and
density of the rationals. Denote the sum of these bounds inside
parentheses over occurrences of $A_v$ in $Y$ by $\delta_n(Y)$.
It tends to zero independently of the number $L$ of repetitions.
Proposition~\ref{prop:cuttestexpr} and
\eqref{eq:cutlayereval} bound the
contribution of all nonfinal steps by
$\delta_n(Y)m$. The last step contributes
at most $r(Y)(m-m_{J_{l-1}})$ by
\eqref{eq:cuttestdist} and equal ranks.
The bounds on \eqref{eq:cutlayernumber} are numerical. For each
$k$ it suffices to verify them at a point meeting the countable
domain requirements for that $k$. For a prescribed finite family
choose $n$ so that $\delta_n(Y)m<\epsilon/2$ for each $Y$,
then choose $L$ so that $r(Y)(m-m_{J_{l-1}})<\epsilon/2$ for
each $Y$. Neither choice depends on $k$.
\end{proof}

\section{Section ranks against arbitrary spaces on the auxiliary sites}
\label{sec:cutenough}

\sectionopening{In this section, we prove the uniform lower bound
of Theorem~\ref{th:cutenough} for section ranks modulo spaces of
bounded codimension. We then transfer the chain estimates of
Theorem~\ref{th:cutlayerchain} to individual comparisons for use in
\S\ref{sec:cutoverlap}.}

Fix a comparison $\rho$ from
Theorem~\ref{th:cutstates} in the final
system, including any of the compatible
comparisons of Theorem~\ref{th:cutpath}.
On constants $\rho$ preserves all finite
scalar operations. Indeed reduction at
every positive depth preserves them on
neutral spaces. For intersections this is
\eqref{eq:reddefsum} with zero heights,
for scalar images it is \eqref{eq:divdefect},
and the other operations follow by products,
graphs, intersection and projection. These
are equalities of expressions in
\S\ref{sec:cutfiber} and hence hold in
each individual comparison. In particular
the assertion does not involve an intersection
of uncountably many events of probability one.

For a regular scalar space $Y$ of finite
height off $S_0$, put $b=r(Y)$ and
\[
              G_k=\rho\Gamma_k(Y).
\]
For a space $N$ of arity $k$ in the target,
supported on $S_0$, set
\[
    c(N)=k-r(N),\qquad
    \Delta_k(N)=\operatorname{exc}(G_k,N)-b c(N).
\]
The ranks and excesses on these spaces are
in the target system. We use only spaces
in its specified family.

\begin{thm}\label{th:cutenough}
For every fixed $M>0$ we have
\begin{equation}\label{eq:cutenough}
                  \Delta_k(N)\ge-o(1)
\end{equation}
as $k\to\infty$, uniformly in $\rho$
and $N$ supported on $S_0$ with $c(N)\le M$.
\end{thm}

\begin{proof}
First we claim for all $k,N$ as above,
even without the codimension bound,
\begin{equation}\label{eq:cutenoughrough}
        r(G_k\cap N)\le b r(N),\qquad
        \Delta_k(N)\ge-H(Y).
\end{equation}
Take $n$ disjoint copies $Y_i$ by permutations
fixing $S_0$ pointwise. Sort them in decreasing
order by the insertion procedure of
\S\ref{sec:cutinterval}, taking ordinary spaces,
and call the resulting spaces $Y_{n,j}$
for $1\le j\le n$. Then
\[
     r(Y_{n,j})=B_{n,j}=\Pr\{\operatorname{Bin}(n,b)\ge j\}
\]
by the independent rank recursion.
Sort also the $G_{k,i}=\rho\Gamma_k(Y_i)$
and write $G_{k;n,j}$ for the resulting spaces. These
are contained in $\rho\Gamma_k(Y_{n,j})$
since sections preserve intersections
and the sum of sections is contained
in the sections of the sum. Here we also
used exactness of $\rho$ on constants.
Thus
\[
                         r(G_{k;n,j})\le k B_{n,j}
\]
by \eqref{eq:cutrr} and nonnegativity of
height.

Sort the spaces $G_{k,i}\cap N$. Their ranks agree by equivariance,
since the permutations fix $S_0$ pointwise. Replacing a pair by its sum and intersection
preserves the total rank of the two spaces taken together. The
$j$th resulting space lies in both $N$ and $G_{k;n,j}$. Thus
\[
       n r(G_k\cap N)\le
                           \sum_{j=1}^n\min(r(N),k B_{n,j}).
\]
For $j>(b+\delta)n$ the probability is at
most $1/(4n\delta^2)$ by the variance bound.
Divide by $n$, send $n\to\infty$ at fixed
$k$ and then $\delta\downarrow0$. This proves
the first inequality in \eqref{eq:cutenoughrough}.
The second follows from $r(G_k)\ge kb-H(Y)$.

We claim
\begin{equation}\label{eq:cutenoughht}
       H(Y_{n,j})=n H(Y)
                       \Pr\{\operatorname{Bin}(n-1,b)=j-1\}.
\end{equation}
Write $T_j=Y_{n-1,j}$, with $T_0=W'$
and $T_n=0$. The $j$-th result is
$T_j+(T_{j-1}\cap Y_n)$. This is the
corner for $T_j\subseteq T_{j-1}$ and
$Y_n\subseteq W'$. Thus by the corner and
product formulas its height is
\[
  (1-b)H(T_j)+bH(T_{j-1})
             +\big(r(T_{j-1})-r(T_j)\big)H(Y).
\]
The rank difference is
$\Pr\{\operatorname{Bin}(n-1,b)=j-1\}$.
Starting with $n=1$, the binomial recursion
proves \eqref{eq:cutenoughht}. In particular
the resulting heights sum to $nH(Y)$.

For each fixed $n$, the inclusions
$G_{k;n,j}\subseteq\rho\Gamma_k(Y_{n,j})$
have rank differences tending to zero as
$k\to\infty$, uniformly in $\rho$. Indeed
the sum of the ranks on the left is
$n r(G_k)$, that on the right is
$\sum_j r(\Gamma_k(Y_{n,j}))$, and both
equal $n(kb-H(Y))+o(1)$ by
\eqref{eq:cutpresentasym} and the two totals.

Sorting cannot increase the total excess
over $N$, by submodularity of this excess
in its first argument. This submodularity
follows by using inclusion of the sum of
the two intersections with $N$ in the
intersection of the sum with $N$.
The sorted spaces decrease in $j$.
Consequently for fixed $n,j$,
\begin{align*}
 n\operatorname{exc}(G_k,N)
      &\ge j\operatorname{exc}(G_{k;n,j},N)\\
      &\ge j\big(B_{n,j} c(N)-H(Y_{n,j})-o(1)\big)
\end{align*}
by \eqref{eq:cutenoughrough} applied to
$Y_{n,j}$ and the vanishing rank differences.

If $b=0$ there is nothing to prove.
For $0<\delta<b$ take $j=\lfloor(b-\delta)n\rfloor$
with $n$ large. Then $B_{n,j}\to1$ and
$H(Y_{n,j})\to0$ as $n\to\infty$.
For the latter, at small fixed $\lambda>0$,
\[
       e^{\lambda(b-\delta/2)}
                      (1-b+b e^{-\lambda})<1
\]
by the derivative at zero. Its $(n-1)$-st
power bounds the probability in
\eqref{eq:cutenoughht} for all large $n$,
since $T=j-1$ implies $e^{-\lambda T}\ge
e^{-\lambda(b-\delta/2)(n-1)}$ for $T$ of law
$\operatorname{Bin}(n-1,b)$ and all large $n$. Thus the factor $n$
does not affect convergence to zero.
For $c(N)\le M$ and fixed $n,j$ this gives
\[
 \Delta_k(N)\ge
 -M\left(b-\frac{j}{n}B_{n,j}\right)
 -\frac jn H(Y_{n,j})-o(1),
\]
since $j/n\le b$. The error is uniform in $N$ and $\rho$.
First choose $\delta$ small, then $n$ large and finally $k$ large.
This proves \eqref{eq:cutenough}.
\end{proof}

\subsection{Effect on a specialized chain}\label{sec:r27_special}
\sectionopening{In this subsection, we show that the defect for each
specialized condition tends to zero, uniformly in the translation
and the comparison. This yields the estimate
\eqref{eq:cutenoughlayer} used in Theorem~\ref{th:cutoverlap}.}

Put $\psi_t(X)=\rho(X_t)$ for $X\in\mathcal A_0$.
For a moving condition $E$ let
$N_k=\psi_t(K_k(E))$. These spaces are
supported on $S_0$ since translation and
$\rho$ commute with permutations.
For $G_k$ as above and $k\ge m_E$,
\begin{equation}\label{eq:cutenoughdef}
             -o(1)\le\Delta_k(N_k)\le0.
\end{equation}
Indeed the ordinary excess of $\Gamma_k(Y)$
over $K_k(E)$ is at most $bm_E$. Compute
it by generic evaluation as $e_{k,k}(Y,E(y))$,
which is bounded by $L_{E(y)}(Y)=bm_E$
by Theorem~\ref{th:cutresponses}. Since
$\Gamma_k(Y)$ is constant it is fixed
by translation. The comparison preserves
rank and order, so it cannot increase
excess, and $c(N_k)=m_E$. This gives the
upper bound, and Theorem~\ref{th:cutenough}
gives the lower.

The conclusion that the defects tend to
zero extends to finite sums and intersections
of such sequences, with different translates
allowed. Indeed all the codimensions are
bounded by sums of the separate bounds.
The function $\Delta_k$ is submodular since
$\operatorname{exc}(G_k,N)$ is submodular
in $N$ by the same intersection argument
as in the proof above, and $c$ is modular.
Thus if two defects tend to zero, those
for both the sum and intersection have sum
bounded above by $o(1)$, and both have
lower bound $-o(1)$. This proves the assertion
by induction. For each fixed finite expression
the estimates are uniform in $\rho$ and all
translation parameters.

For $E\le F$ and $Y$ as in
Theorem~\ref{th:cutlayerchain}, we now have
\begin{equation}\label{eq:cutenoughlayer}
\begin{split}
  &\operatorname{exc}\big(G_k\cap\psi_t(K_k(E)),
            \psi_t(K_k(F))+\psi_t(Y_{-s})^k\big)\\
  &\hspace{18mm}\le\lambda_k(E,F;Y,s)+o(1).
\end{split}
\end{equation}
Indeed $\psi_t(\Gamma_k(Y)\cap K_k(E))\subseteq G_k\cap N_k$.
The difference in ranks is
\[
 \operatorname{exc}(\Gamma_k(Y),K_k(E))
   -\operatorname{exc}(G_k,N_k)
 \le b m_E-\operatorname{exc}(G_k,N_k)=-\Delta_k(N_k)
\]
by the proof of \eqref{eq:cutenoughdef}. On the other hand the
image of $K_k(F)+(Y_{-s})^k$ equals the
sum in the second argument. The inclusion
of the sum in the image is automatic, and
their ranks agree by rank multiplicativity
on the two disjoint supports. Here the
intersection of a space on $S_0$ with a
repeated scalar space supported off $S_0$
is their array product. The same support
separation holds after translation and
comparison. Use the contraction of excess
and the vanishing first rank difference to
obtain \eqref{eq:cutenoughlayer}.

\section{Separation at large widths}
\label{sec:cutoverlap}
\sectionopening{In this section, we prove the first estimate
\eqref{eq:cutseparate} of Lemma~\ref{lem:r23_width}.
Theorem~\ref{th:cutoverlap} takes the width to infinity with the
comparison and translate fixed. The choice of one finite width
requires the additional argument of \S\ref{sec:cutfixed}.}

Retain $r,S,J$ of \S\ref{sec:cutlocal} and
put $m=m_J>0$. For a comparison $\rho$
as in \S\ref{sec:cutenough} write
\[
       H_\rho=\{u\in\R:\rho X=\rho(X_u)
                            \text{ for all } X\in\mathcal A_0\},
            \qquad B_k=K_k(J).
\]

\begin{thm}\label{th:cutoverlap}
For any $v$ with
$\operatorname{dist}(v,H_\rho)\ge r/2$,
\begin{equation}\label{eq:cutoverlap}
                  \lim_{k\to\infty}
         c\big(\rho B_k\cap\rho((B_k)_v)\big)=2m .
\end{equation}
The conclusion holds separately for every
comparison and every such $v$. We do not
assert uniform convergence in $v$.
\end{thm}

We first distinguish the two comparisons by finitely many scalar
expressions. We then apply these expressions to two flags coming
from the same chain of moving conditions.

\begin{lem}\label{lem:cutoverlaptest}
Under the hypotheses of
Theorem~\ref{th:cutoverlap} there are finitely
many scalar expressions $Y_a$ as in
Proposition~\ref{prop:cuttestexpr} and
$\delta>0$ such that
\[
     \sum_a\operatorname{exc}
       \big(\rho((Y_a)_{-s}),\rho((Y_a)_{v-s'})\big)
                         \ge\delta\qquad(s,s'\in S).
\]
\end{lem}

\begin{proof}
For fixed $s,s'\in S$ the two maps
$\psi_{-s},\psi_{v-s'}$ cannot agree
on $\mathcal A_0$. Otherwise
$v+s-s'\in H_\rho$, so $\operatorname{dist}(v,H_\rho)\le|s-s'|<r/2$,
since $S$ has diameter less than $r/2$ by its choice in \S\ref{sec:cutlocal}.
By contraction they already disagree on
a finite expression of some positive arity
$d$. Write every permutation as acting on the individual
generators by commuting it through the scalar operations.
Apply a common permutation to move the resulting supports off
$S_0$. Equivariance preserves the disagreement. Denote the new
expression by $U$.

To reduce to arity one, at a fresh site
off $S_0$ and the supports of the generators use the
constant matrix units of
\S\ref{sec:cuthull} and the corresponding
isomorphism $T:Q^d\to W'$ where $Q$ is the
first coordinate block of rank $1/d$.
These matrix units and the graph of $T$
are strict constants, since their fixed
neutral representatives are carried through
both changes of scale. Set
\[
                        Y=T(U\cap Q^d).
\]
This is a scalar expression by using the
graph, intersection and projection.
For $\psi$ equal to either comparison,
$\psi(U\cap Q^d)=\psi(U)\cap(\rho Q)^d$
by disjointness and equality of ranks.
The image of the graph of $T$ under $\rho$
is a graph of an isomorphism from
$(\rho Q)^d$ onto the full scalar space
in the target by exactness on constants.

Also $\psi Y$ is the image of
$\psi(U)\cap(\rho Q)^d$ by this isomorphism.
Indeed the restricted graph maps inside the
restriction of the image graph, with equal
rank by the first projection. Project to
the target and use the scalar inclusion and equality of ranks
once more. The translates of $U$ avoid the fresh site by the
formulas on the generators. Thus
intersecting the two images of $U$ with
$(\rho Q)^d$ divides their distance by $d$,
by multiplicativity for both spaces and
their intersection. Applying the same graph
isomorphism preserves this distance. Hence
the two images of $Y$ differ.

They have equal rank, so their directed
excess is positive. For fixed $Y$ this
excess is continuous in $(s,s')$ by
strong continuity and contraction. Take
a finite subcover of $S\times S$ by the
open sets where the respective excesses
are positive, then the minimum of their
sum.
\end{proof}

\subsection{An inequality on two flags}\label{sec:r27_flags}
\sectionopening{In this subsection, we distribute the codimension of the sum
of two spaces among successive quotients of two flags.
Lemma~\ref{lem:r27_flags} bounds the resulting weighted sum
in the proof of Theorem~\ref{th:cutoverlap}.}

In a fixed arity $k$ of the target take
decreasing flags
\[
  N_0\supseteq\cdots\supseteq N_l,\qquad
  M_0\supseteq\cdots\supseteq M_{l'}
\]
on $S_0$ with $N_0=M_0$ the full space.
For $1\le i\le l$, $1\le j\le l'$ put
\[
 \begin{split}
   D_{ij}&=N_{i-1}\cap M_{j-1},\\
   C_{ij}&=(N_i\cap M_{j-1})+(N_{i-1}\cap M_j),\\
   w_{ij}&=r(D_{ij})-r(C_{ij}).
 \end{split}
\]
These weights are nonnegative and
\begin{equation}\label{eq:cutoverlapweight}
                \sum_{i,j} w_{ij}=c(N_l+M_{l'}).
\end{equation}

Indeed, writing $r_{ij}=r(N_i\cap M_j)$, modularity gives
\[
 w_{ij}=r_{i-1,j-1}-r_{i,j-1}-r_{i-1,j}+r_{ij}.
\]
The sum telescopes to $k-r(N_l)-r(M_{l'})+r_{l,l'}$,
as required.

\begin{lem}\label{lem:r27_flags}
Let $G$ be any space in arity $k$, and
$X_i,Z_j$ scalar spaces of rank $b$ in
the target supported off $S_0$. Write
$\Delta(T)=\operatorname{exc}(G,T)-b c(T)$.
Then
\begin{equation}\label{eq:cutoverlapflags}
\begin{split}
  \sum_{i,j} w_{ij}\operatorname{exc}(X_i,Z_j)
    \le{}&\sum_i\operatorname{exc}(G\cap N_{i-1},N_i+X_i^k)\\
         &+\sum_j\operatorname{exc}(G\cap M_{j-1},M_j+Z_j^k)\\
         &+\sum_{i,j}\big(\Delta(D_{ij})-\Delta(C_{ij})\big).
\end{split}
\end{equation}
\end{lem}
\begin{proof}
Fix $i,j$ and drop their
subscripts on $D,C,w$. Modulo $C$ the
part of $G\cap D$ has rank
\[
           \operatorname{exc}(G\cap D,C)
                       =b w+\Delta(C)-\Delta(D).
\]
Inside $D$ modulo $C$, the condition
$C+X_i^k$ has rank $w\,r(X_i)$, by
disjointness of supports and modularity.
Likewise the intersection of this condition
with $C+Z_j^k$ has rank $w\,r(X_i\cap Z_j)$.
Indeed each condition in $D$ is
$C+(D\cap X_i^k)$ or $C+(D\cap Z_j^k)$.
Their sum is $C+(D\cap (X_i+Z_j)^k)$
by the disjoint product identity for sums.
Subtract its rank modulo $C$ from the sum
of the two ranks modulo $C$.

Consequently
\[
 \begin{split}
    w\operatorname{exc}(X_i,Z_j)\le{}&
          \operatorname{exc}(G\cap D,C+X_i^k)
             +\operatorname{exc}(G\cap D,C+Z_j^k)\\
       &+\Delta(D)-\Delta(C),
 \end{split}
\]
since the codimension imposed by two conditions together is
at most the sum of their separate codimensions in $G\cap D$.

To sum the first excess, fix $i$, put
$T=N_i+X_i^k$ and
$P_j=G\cap N_{i-1}\cap M_j$. We have
\[
          P_{j-1}\cap T\subseteq C_{ij}+X_i^k.
\]
Indeed
$D_{ij}\cap(N_i+X_i^k)=(D_{ij}\cap N_i)
     +(D_{ij}\cap X_i^k)$.
To verify this equality, use
$r(H\cap X_i^k)=b r(H)$ on
$H=D_{ij},N_i,D_{ij}+N_i,D_{ij}\cap N_i$
and expand by modularity, giving equal
ranks for the two sides of the inclusion.
Also $P_j\subseteq C_{ij}$. Thus
\begin{align*}
 \operatorname{exc}(P_{j-1},C_{ij}+X_i^k)
       &\le r(P_{j-1})-r((P_{j-1}\cap T)+P_j)\\
       &=\operatorname{exc}(P_{j-1},T)
                             -\operatorname{exc}(P_j,T).
\end{align*}
Sum in $j$, using $M_0$ full. The second
excess sums by interchanging the flags.
This proves \eqref{eq:cutoverlapflags}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cutoverlap}]
For $\epsilon>0$ take one chain from
Theorem~\ref{th:cutlayerchain} for the finite
family $Y_a$ of Lemma~\ref{lem:cutoverlaptest}.
Using tolerance $\epsilon$ divided by the
number of expressions, make the total of
the left sides of \eqref{eq:cutlayerchain}
at most $\epsilon$. Use the flags
\[
          N_i=\rho K_k(J_i),\qquad
          M_j=\psi_v(K_k(J_j)).
\]
The zero condition has full section space.
Every $D_{ij},C_{ij}$ has defect tending to zero for each
of the given expressions by \S\ref{sec:cutenough}. Indeed we fixed
the finite chain before letting $k$ increase, so only finitely many
such terms occur at this accuracy.

For each $a$ use \eqref{eq:cutoverlapflags}
with
\[
        G=\rho\Gamma_k(Y_a),\qquad
        X_i=\rho((Y_a)_{-s_i}),\qquad
        Z_j=\rho((Y_a)_{v-s_j}).
\]
All $X_i,Z_j$ have rank $r(Y_a)$ and are
supported off $S_0$. Sum over $a$.
The left side is at least
$\delta\,c(N_l+M_l)$ by
Lemma~\ref{lem:cutoverlaptest} and
\eqref{eq:cutoverlapweight}. By
\eqref{eq:cutenoughlayer} the first two
sums together are at most $2\epsilon+o(1)$
after summation over $a$. Taking the upper
limit and then letting $\epsilon$ decrease
to zero proves $c(N_l+M_l)\to0$, since
the last spaces of both flags are independent
of the intervening chain. For $k\ge m$ each
of $N_l,M_l$ has codimension $m$, so the
conclusion follows by modularity.
\end{proof}

This establishes \eqref{eq:cutseparate}
in the final system with $\mathcal A_0$
for the fixed family, and with a limit
instead of an upper limit. The compact
set in Lemma~\ref{lem:cutoverlaptest}
concerns the offsets of the two chains.
The finite family produced there may depend
on the comparison and on $v$, so the
argument does not yet give the fixed width
in \eqref{eq:cutwidth}.

\section{A binomial comparison for sums of products}
\label{sec:cutwords}

\sectionopening{In this section, we show that upper and lower bounds
on subintervals pass to sums of independent products
(Lemma~\ref{lem:cutwords}). Proposition~\ref{prop:cutwordsuniv}
deduces an almost sure rank bound from inequalities for finite pairs.
Both results enter the two estimates of \S\ref{sec:cutblocks}.}

\subsection{Subintervals}\label{sec:r27_subintervals}
\sectionopening{In this subsection, we derive the two inequalities
\eqref{eq:cutwordsupper} and \eqref{eq:cutwordslower} from the
level sets of \S\ref{sec:cutthreshold}.}

Suppose $x=[A,B]$ and $w=[A',B']$ are given
on a common support with
\[
                   A\le A'\le B'\le B.
\]
Then all four saturations agree and we call
$w$ a subinterval of $x$. This also applies
componentwise to sequences of pairs, using
representatives before the ultralimit.
For any pair $z$,
\begin{equation}\label{eq:cutwordssub}
       C(w,z)\le C(x,z),\qquad d(w,z)\le d(x,z).
\end{equation}
To see this take a fresh $z=[U,V]$ and
$r=r_x r_z$. We have
\[
  r d(x,z)=l(BU\mid AV),\qquad
  r C(x,z)=r|z|-l(AV\mid BU).
\]
Apply monotonicity of the two lengths in
the respective directions. This proves
both assertions, which also pass to the
ultralimit.

Let $P$ be scalar of rank $p$ and
$0\le q<p$. Take $D=J(P,q)$.
For any pair $x$ and every one of its
subintervals $w$ we have
\begin{align}
    d(x,D)=0 &\ \Longrightarrow\
                    L_w(P)\le q |w|,\label{eq:cutwordsupper}\\
    C(x,D)=0 &\ \Longrightarrow\
                    L_w(P)\ge q |w|.\label{eq:cutwordslower}
\end{align}

By \eqref{eq:cutwordssub} we can use the
same hypothesis with $w$ in place of $x$.
In the first case $\int_{E_D} f_w\,d\mu=|w|$,
so $f_w$ vanishes off $E_D$ and its integral
is $|w|$ by \eqref{eq:cutdisnorm}. On
$E_D$ we have $p(1-f_{x_P})<q$, giving
the upper bound by \eqref{eq:cuttestscalar}.
In the second case $f_w$ vanishes on $E_D$.
Thus $p f_{x_P}\le p-q$ wherever $f_w>0$
up to a null set, so
$p C(w,x_P)\le(p-q)|w|$. This proves the
lower bound. The latter also holds at
$q=p$ if $C(x,x_P)=0$, directly by
\eqref{eq:cutwordssub}.

\subsection{Increasing families of subsets}\label{sec:r27_increasing}
\sectionopening{In this subsection, we split an increasing family according
to its last index. The resulting subinterval gives exactly the
coefficients of the probability recursion in Lemma~\ref{lem:cutwords}.}

Let $P_1,\ldots,P_n$ be independent scalar
presentations. For an increasing family
$\mathcal U$ of subsets of $\{1,\ldots,n\}$,
that is, one closed under taking supersets,
write
\[
                 W(\mathcal U)=\sum_{T\in\mathcal U}
                                          \prod_{i\in T}P_i .
\]
The empty product is the full scalar space.
Let $\Pr_{\mathbf q}(\mathcal U)$ be the
probability that the set of successes
belongs to $\mathcal U$, with independent
success probabilities $q_i\in[0,1]$.

\begin{lem}\label{lem:cutwords}
Suppose for each $i$ and all subintervals
$w$ of $x$ that $L_w(P_i)\le q_i|w|$.
Then
\begin{equation}\label{eq:cutwords}
                 L_x(W(\mathcal U))
                            \le\Pr_{\mathbf q}(\mathcal U)|x|.
\end{equation}
The same holds with both inequalities
reversed.
\end{lem}

\begin{proof}
Place $x=[A,B]$ off all the $P_i$. The
assertion for $n=0$ follows from
\eqref{eq:cuttestspace}. Split the family
according to the last coordinate, getting
families $\mathcal U_0\subseteq\mathcal U_1$
on the other indices. Set $W_i=W(\mathcal U_i)$.
Then $W_0\le W_1$ and, by the product rule
for sums,
\[
                  W(\mathcal U)=W_0+P_n W_1 .
\]
Use the subinterval
$w=[A+BW_0,A+BW_1]$ of $x$, enlarging
the support to include the first $n-1$
presentations. Its two endpoints
have the common saturation of $A,B$. By
\eqref{eq:cuttest},
\begin{align*}
                |w| &= L_x(W_1)-L_x(W_0),\\
    L_x(W(\mathcal U))&=L_x(W_0)+L_w(P_n).
\end{align*}
For the second identity use $A P_n\le A$
in the length formula. The support of $P_n$ is disjoint from
that of $w$. For a sequence
of pairs the construction of $w$ is
componentwise, giving the same equalities.
For upper bounds, we have obtained
\[
          L_x(W(\mathcal U))\le
               (1-q_n)L_x(W_0)+q_n L_x(W_1).
\]
Apply the induction hypothesis and the
probability recursion. The same proof
applies to lower bounds.
\end{proof}

\subsection{Individual reduction ranks}\label{sec:r27_reductions}
\sectionopening{In this subsection, we first treat scalar presentations,
then use matrix units to reduce Proposition~\ref{prop:cutwordsuniv}
to the scalar case without changing the relative rank bound.}

\begin{lem}\label{lem:r27_scalar}
For a scalar presentation $P$, suppose
\begin{equation}\label{eq:cutwordsuniv}
                L_x(P)\ge u|x|\quad\text{for every finite pair }x,
\end{equation}
where a finite pair refers to a single pair of
presentations before the sequence construction.
Then in every fixed infinitesimal law,
$u_\phi(P)\ge u$ almost surely.
\end{lem}
\begin{proof}
The inequality passes to all pairs by taking ultralimits. There are
pairs of positive size by
Theorem~\ref{th:cutlocal}, so $u\le p(P)$.
When $u>0$, take $0\le q<u$ and apply
\eqref{eq:cutwordsupper} with $x$ representing
$J(P,q)$. This forces $|J(P,q)|=0$. Apply
\eqref{eq:cutthresholdphi} for a countable
sequence $q\uparrow u$. Nonpositive $u$
requires no argument.
\end{proof}

We need the same criterion for sums of
spaces in arbitrary arity and with any
countable support.

\begin{prop}\label{prop:cutwordsuniv}
Let $Y_1,\ldots,Y_s$ be regular spaces, of
finite height and common positive arity $d$,
and let $F$ be their sum as presentations.
Suppose $L_x(F)\ge u|x|$ for every finite
pair $x$, evaluated on fresh sites.
Then in any fixed infinitesimal law,
\[
                r_\phi\left(\sum_{i=1}^s\phi Y_i\right)
                                            \ge u
                                    \quad\text{almost surely}.
\]
It suffices to consider pairs supported off any prescribed countable
set as well as off the $Y_i$. In particular when the $Y_i$ use
$S_0$ the hypothesis may be computed with
a copy of the section system on fresh
auxiliary sites.
\end{prop}

\begin{proof}
The order on presentations is determined by the numerical
criterion \eqref{eq:cutpresentorder}.
We can therefore use any copy of the section
system obtained by a site permutation
moving $S_0$ off the prescribed supports.
The regular family is permutation invariant,
as are ranks, heights and the expression
\eqref{eq:cuttest}, and every comparison
commutes with permutations. This also shows
that any extra countable set can be avoided
by moving a finite pair off it. We may thus
work off $S_0$.

Use an isomorphism $T:Q^d\to W'$
on a further fresh site as in
Lemma~\ref{lem:cutoverlaptest}. With
$\widehat Y_i=T(Y_i\cap Q^d)$ let
$\widehat F$ be the sum of these scalar
spaces as presentations. We claim
\begin{equation}\label{eq:cutwordspack}
                  L_x(\widehat F)=L_x(F)/d .
\end{equation}
For this calculation place $x=[A,B]$
off the site of $T$ also. For a space
$U$ of arity $kd$ regarded as $k$ groups of $d$ coordinates,
write
\[
              \mathcal P_k(U)=T^{[k]}\big(U\cap Q^{kd}\big).
\]
This divides ranks by $d$ on spaces
supported off the site of $T$, and
preserves their sums and intersections.
Indeed intersection with $Q^{kd}$ has
the rank property by the disjoint product
identity and commutes with sums there by
modularity. Application of $T^{[k]}$ is
injective on these intersections and
preserves ranks by its graph. The operation
commutes with taking inverse images under
zero padding, since $T$ acts on each group
and is injective on $Q^d$.

For any scalar presentation $R$ supported
off this site we have
\[
        \mathcal P_k(\Gamma_k(R)^d)=\Gamma_k(R).
\]
In fact the matrix units at the site of $T$ preserve the space $\Gamma_k(R)$
since it is supported off that site.
Indeed for $G=\Gamma_k(R)$ and a matrix
unit $e$, the intersection
$(G\times G)\cap(\operatorname{graph}e)^k$
has rank $r(G)$ by disjointness. Its
first projection is injective into $G$,
hence onto, giving $eG\subseteq G$. Thus $T$
maps the $d$ copies in the first block to
their successive coordinate blocks, and the
sum has full required rank.

For a regular space $Y$ of arity $d$ off
the site of $T$,
\[
             \mathcal P_k(\Gamma_k(Y))=\Gamma_k(\widehat Y).
\]
Indeed sections of the restricted graph are
given by intersecting with the repeated
constant graph, so projecting the sections
onto the target gives inclusion from left
to right. Conversely on $\widehat Y$ the
inverse map $T^{-1}$ is given by the opposite
constant graph. The same argument yields
the reverse inclusion. For $BY_i$,
use \eqref{eq:cutprodspace} to intersect
$Y_i$ with $B^d$. The two preceding
identities show that the image under $\mathcal P_k$ of
$\Gamma_k(BY_i)$ is
$\Gamma_k(B\widehat Y_i)$. Therefore
\[
     \mathcal P_k\big(\Gamma_k(A^d+BF)\big)
                        =\Gamma_k(A+B\widehat F).
\]
Here for the sums we used the product rule
for sums, then \eqref{eq:cutpresentimage}
for addition, since the restriction followed by $T$ commutes with
the ordinary sums in the larger width,
padding back and rank limits. For the last
operation, preservation of intersections
and rank division give
$\operatorname{dist}(\mathcal P_k U,\mathcal P_k V)
=\operatorname{dist}(U,V)/d$ off the site of $T$.

These rank divisions for every $k$ divide
both saturation ranks and heights by $d$
by \eqref{eq:cutpresentasym}. In particular
\eqref{eq:cuttest} gives
\eqref{eq:cutwordspack}. Lemma~\ref{lem:r27_scalar}
applied to $\widehat F$ with lower bound $u/d$ gives
\[
                r_\phi\left(\sum_i\phi\widehat Y_i\right)
                                      \ge u/d
\]
almost surely, by exact specialization of
sums of presentations. As in
Lemma~\ref{lem:cutoverlaptest}, $\phi\widehat Y_i$
is the image of the restriction of $\phi Y_i$ to the repeated
block under the specialized constant isomorphism. Since
the sum of the $\phi Y_i$ avoids the site of $T$,
intersection with the repeated block
preserves the sum and divides the rank
by $d$ also in the target. This proves
the proposition.
\end{proof}

\section{Two blocks of independent translates}
\label{sec:cutblocks}
\sectionopening{In this section, we construct a space with small
excess over two translated conditions (Lemma~\ref{lem:cutblocksvanish}).
At the same time its sum with the filtration has small codimension
(Theorem~\ref{th:cutblockslead}). The two binomial bounds will give
a summable error in \S\ref{sec:cutfixed}.}

Use $J\le J_*$ from Theorem~\ref{th:cutlocal},
$m=m_J$ and $B_k=K_k(J)$. The two probabilities
that we will separate are
\[
                  q_-=b+\gamma/16,\qquad q_+=b+\gamma/4.
\]
Both are strictly between zero and one since
$p\ge b+\gamma/2$ as in \S\ref{sec:cutlocal}.
Write $\mathcal B(q,j,K)$ for
$\Pr\{\operatorname{Bin}(j,q)\ge K\}$.

Take two disjoint index blocks $I_1,I_2$ of
size $j\ge1$, and write $I=I_1\cup I_2$.
Let $g_i$, $i\in I$, be site permutations
fixing $S_0$ pointwise and putting a common
support of all $A_t$ onto pairwise disjoint
supports off $S_0$. Such a common support
exists by continuity and countably many
rational parameters. For arbitrary real
$v_1,v_2$ put
\[
         a_i=g_i A_0,\qquad
         b_i=g_i A_{v_\nu}\quad(i\in I_\nu).
\]
For $S\subseteq I$ use $a_S=\bigcap_{i\in S}a_i$
and similarly for $b_S$, with full space for
the empty set. Say that $(S,T)$ is admissible
at $K$ if
\[
         S\cap T=\varnothing,\qquad
         |(S\cup T)\cap I_\nu|\ge K\quad(\nu=1,2).
\]
Define the ordinary space
\begin{equation}\label{eq:cutblocksword}
    W_k(K)=\sum_{(S,T)\ {\rm admissible\ at}\ K}
                         \Gamma_k(a_S)\cap b_T^k .
\end{equation}
In particular $W_k(K)\in\mathcal A_0$.

\begin{lem}\label{lem:cutblocksvanish}
For $K\ge0$ and every comparison $\rho$,
\begin{equation}\label{eq:cutblocksvanish}
    \operatorname{exc}\left(\rho W_k(K),
            \rho((B_k)_{v_1})\cap\rho((B_k)_{v_2})\right)
                           \le 2m\,\mathcal B(q_-,j,K).
\end{equation}
\end{lem}
\begin{proof}
It suffices to estimate the excess over
each individual space before specialization,
since comparison contracts excess and the excess over an intersection
is at most the sum of the two excesses.
For $I_\nu$ enlarge
the space \eqref{eq:cutblocksword} by keeping
only the conditions in this block, that is,
use $S,T\subseteq I_\nu$ with
$S\cap T=\varnothing$, $|S\cup T|\ge K$.
This is an enlargement by monotonicity
of sections. Translate by $-v_\nu$, which
fixes $\Gamma_k(a_S)$ and takes $b_T$ to
$a_T$. The comparison space is now $B_k$.

Evaluate by a generic point $y$. Write
$P_i=a_i+_{\rm pr}y a_i$, $i\in I_\nu$,
and $D=J(y)$. For all pairs in this block,
\[
      \Gamma_k(a_S)\cap(y a_T)^k
        =\Gamma_k(a_S\cap y a_T)
                        \subseteq\Gamma_k\left(\prod_{i\in S\cup T}P_i\right).
\]
Indeed $y a_T$ is constant and by disjointness
the intersection on the right of the equality
is the product of the chosen identity
presentations $a_i,y a_i$. Use order
preservation for the last inclusion.

Consequently the evaluated sum is contained
in $\Gamma_k(W(\mathcal U))$ for the scalar
presentation of Lemma~\ref{lem:cutwords}
with the increasing family $|T|\ge K$ in
the block. The evaluated comparison space
is $V_k(D)$. Its excess is thus bounded by
$L_D(W(\mathcal U))$ by
Theorem~\ref{th:cutresponses}. Since $P_i$
are copies of the same presentation and
$D\le J_*(y)=J(P_i,q_-)$, we have $d(D,J(P_i,q_-))=0$.
Apply \eqref{eq:cutwordsupper} on every subinterval and then
Lemma~\ref{lem:cutwords}. This gives the bound
$|D|\mathcal B(q_-,j,K)$. We can require all the generic kernel
identities for this finite family at once, together with $|D|=m$.
Summing over the two blocks proves
\eqref{eq:cutblocksvanish}.
\end{proof}

The opposite estimate concerns the sum of
\eqref{eq:cutblocksword} with the filtration
at fixed width $w$.

\begin{thm}\label{th:cutblockslead}
Let $h>0$, $a_i'=S(0,a_i;h)$ and
$e=b-r(a_i')$, independent of $i$.
For $2jh\le w\le k$ and integers $K,n\ge0$,
in every fixed infinitesimal law we have
almost surely
\begin{equation}\label{eq:cutblockslead}
\begin{split}
           c\big(\rho T_k(w)+\rho W_k(K)\big)
            &\le (k-w)(\theta+\theta'),\\
        \theta&=2\big(1-\mathcal B(q_+,j,K+n)\big),\\
        \theta'&=2^{-n}(1+2e)^{2j}.
\end{split}
\end{equation}
\end{thm}

\subsection{A second section system}\label{sec:r27_second}
\sectionopening{In this subsection, we estimate the rank modulo a fixed subspace
in an auxiliary system. Lemma~\ref{lem:cutblocksfull} gives the
bound before we restrict the $a_i$ to steps of their filtrations.}

Choose a copy $\tau$ of the section system
on an auxiliary set $S_1$ disjoint from
$S_0$ and the supports of all $a_i,b_i$.
This is obtained by a permutation as in
Proposition~\ref{prop:cutwordsuniv}. The
sections $\Gamma^\tau$ are still constants
in $\mathcal C$. Let $x=[C,B]$ be any finite pair supported
off both auxiliary sets and all the $a_i,b_i$.
At width $l$ in this second system put
\[
         D=\Gamma_l^\tau(C),\qquad
         D_*=\Gamma_l^\tau(B),\qquad
         D_T=\Gamma_l^\tau(B b_T).
\]
Here $B b_T$ is the product with the
identity space $b_T$. All $D_T$ lie in
$D_*$, and $D\subseteq D_*$. Write
\[
                  d_l=r(D_*)-r(D)\ \longrightarrow\ r_x |x|
\]
by \eqref{eq:cutpresentasym}.

\begin{lem}\label{lem:cutblocksfull}
With $\theta$ as in
Theorem~\ref{th:cutblockslead}, as $l\to\infty$
we have
\begin{equation}\label{eq:cutblocksfull}
  \liminf_l\operatorname{exc}\left(
      \sum_{(S,T)\ {\rm admissible\ at}\ K+n}
                   (a_S^l\cap D_T),\, D\right)
                               \ge(1-\theta) r_x |x|.
\end{equation}
\end{lem}
\begin{proof}
Choose a point $y$ having in its domain
the spaces $a_i$ and the constants $D,D_*,D_T$ for all
integer widths $l$. For
the scalar presentations
$P_i=b_i+_{\rm pr}y a_i$ impose also
\[
                    p(P_i)=p,\qquad C(x,J(P_i,q_+))=0 .
\]

These are generic requirements by
Corollary~\ref{cor:cuttestfixed} for
$t=v_\nu$, $u=0$ and permutation equivariance.
To include the endpoint $\eta=\gamma/4$
take a countable sequence increasing to it
and use Lemma~\ref{lem:cutthresholdlevel}
and \eqref{eq:cutconecompare}. Only countably many conditions
are needed. Thus $y$ may depend on $x$ but remains fixed
as $l\to\infty$.

For the increasing family $\mathcal U$
requiring at least $K+n$ successes in each
block, form $W(\mathcal U)$ from the $P_i$.
By \eqref{eq:cutwordslower} and
Lemma~\ref{lem:cutwords},
\[
                 L_x(W(\mathcal U))\ge (1-\theta)|x|,
\]
using the sum of the two failure
probabilities. By distributing the products
over the sums, $B W(\mathcal U)$ is the sum
of the presentations
\[
                    B b_T (y a_S)
\]
over the disjoint pairs admissible at $K+n$. Since
$y a_S$ is constant off $S_1$, the width
$l$ section space of this presentation
in the second system equals
$(y a_S)^l\cap D_T$ by
\eqref{eq:cutprodspace}. These are precisely
the images of the summands in
\eqref{eq:cutblocksfull} under $y$, which
preserves the ordinary excess under
consideration.

For any fixed finite sum of presentations,
the sum of their section spaces in width
$l$ has rank within $o(1)$ of the section
space of the sum as $l\to\infty$. Indeed
write the sum as the image of the direct
product $P$ under addition $f$. The sum
of sections is the image of the sections
of the product. Its kernel is the section
space of $P\cap\ker f$, so its asymptotic
rank agrees with that of the sections of
$fP$ by \eqref{eq:cutpresentexact} and
\eqref{eq:cutpresentasym}.
Apply this statement with the extra summand
$C$. The limit of the excess in
\eqref{eq:cutblocksfull} is therefore
\[
            H(C)-H(C+B W(\mathcal U))
                         =r_x L_x(W(\mathcal U)),
\]
since the two saturations agree. This
proves the bound.
\end{proof}

\subsection{Restriction to steps of the filtrations}\label{sec:r27_truncation}
\sectionopening{In this subsection, we estimate the change caused by replacing
$a_i$ by $a'_i$ and lowering the threshold from $K+n$ to $K$.
Working modulo $D$ in Lemma~\ref{lem:r27_truncate} keeps the bound
finite as $l$ increases.}

For $S\subseteq I$ put $a'_S=\bigcap_{i\in S}a'_i$.
At fixed $l$ define
\[
 \begin{split}
 U&=\sum_{(S,T)\ {\rm admissible\ at}\ K+n}
                     (a_S^l\cap D_T),\\
 U'&=\sum_{(S,T)\ {\rm admissible\ at}\ K}
                     ((a'_S)^l\cap D_T).
 \end{split}
\]
\begin{lem}\label{lem:r27_truncate}
For every $l$ we have
\begin{equation}\label{eq:cutblockserase}
                    \operatorname{exc}(U,U'+D)\le d_l\theta'.
\end{equation}
\end{lem}
\begin{proof}
We keep the factor $d_l=r(D_*)-r(D)$ throughout, since $r(D_*)$
alone can grow with $l$.

For $E\subseteq I$ set
\[
     R_E=\sum_{\substack{(S,T)\ {\rm admissible\ at}\ K+n\\ E\subseteq S}}
                     \big((a'_{S\setminus E})^l\cap D_T\big),
                          \qquad U_E=a_E^l\cap R_E.
\]
We have $R_E\subseteq D_*$ and $R_E$ is
supported off the sites indexed by $E$. Indeed $D_T$ uses
only the sites of $B$, $S_1$ and the supports of the $b_i$ for
$i\in T$, while $T\cap E=\varnothing$. The same disjointness
holds for $D$. The sum of all the $U_E$
contains $U$ by taking $E=S$ in each term.
For $|E|\le n$ one has $R_E\subseteq U'$,
since removing $E$ decreases the number of indices in
either block by at most $n$.

Start with $U'+D$ and add the $U_E$ in
increasing order of $|E|$. At the step
for $|E|>n$ the previous space contains
\[
             R_E\cap Z_E^l,\qquad
             Z_E=\sum_{i\in E}(a_E\cap a'_i).
\]
Indeed intersection of the repeated
$Z_E$ with $R_E$ distributes over this sum
by disjointness. The summand for $i$ is
contained in $U_{E\setminus\{i\}}$ because
intersecting $R_E$ with $(a'_i)^l$ puts
the condition $a'_i$ back into every summand.
This intersection distributes over the terms of $R_E$ by the same disjoint
product identity. Also
\[
                  r(a_E)-r(Z_E)=e^{|E|}.
\]
Indeed, for $i\in E$ and $F=E\setminus\{i\}$ we have
\[
 Z_E=(Z_F\cap a_i)+(a_F\cap a'_i).
\]
The intersection of the summands is $Z_F\cap a'_i$.
Modularity and independence therefore give
\[
 r(a_E)-r(Z_E)=\big(r(a_F)-r(Z_F)\big)\big(r(a_i)-r(a'_i)\big).
\]
The empty set has $a_\varnothing$ full and $Z_\varnothing=0$.

After quotienting by $D$, the rank added
by $U_E$ is therefore at most
\[
       \big(r(a_E)-r(Z_E)\big)\operatorname{exc}(R_E,D)
                                                \le e^{|E|}d_l.
\]
Indeed compute separately the ranks modulo
$D$ of $R_E\cap a_E^l$ and $R_E\cap Z_E^l$
by disjointness from $R_E$ and $R_E\cap D$,
and subtract. The sum over $|E|>n$ is bounded by
\[
 d_l\sum_{t=n+1}^{2j}\binom{2j}{t}e^t
 \le d_l\,2^{-n}(1+2e)^{2j}=d_l\theta' ,
\]
since $2^{t-n}\ge1$ for $t>n$. This proves \eqref{eq:cutblockserase}.
\end{proof}

\subsection{Passing to leading coordinates}\label{sec:r27_leading}
\sectionopening{In this subsection, we use the quotient estimate from
Lemma~\ref{lem:r27_truncate} to prove Theorem~\ref{th:cutblockslead}.
The limit is in the auxiliary width $l$ with $k$ fixed.}

\begin{proof}[Proof of Theorem~\ref{th:cutblockslead}]
Assume $k>0$, the zero width case being
immediate. Write $F$ for the sum \emph{as
presentations} of $T_k(w)$ and the individual
regular spaces occurring in
\eqref{eq:cutblocksword}. Here the finite
presentation calculus uses the auxiliary
system $\tau$. Its application is legitimate
since these summands avoid $S_1$. For an arbitrary finite
pair $x=[C,B]$ as above, consider
\[
            N=\Gamma_l^\tau(BF)
\]
with coordinates indexed by $\{1,\ldots,k\}\times\{1,\ldots,l\}$,
interchanging the order of the factors.
We have
\begin{equation}\label{eq:cutblocksresponse}
         r_x L_x(F)=\lim_{l\to\infty}
                      \operatorname{exc}(N,D^k).
\end{equation}
Indeed $BF$ has saturation contained in the
saturation of $C^k$ since $U_B=U_C$. In the
excess subtract the rank of
$\Gamma_l^\tau(BF\cap C^k)$ from that of $N$.
The terms linear in $l$ cancel in
\eqref{eq:cutpresentasym}, and the remaining
difference tends to $l(BF\mid C^k)$, with
$l(\cdot\mid\cdot)$ here denoting length.
This is \eqref{eq:cutblocksresponse}.

The space $N$ lies in $D_*^k$ and contains
\begin{equation}\label{eq:cutblocksarrays}
       T_k(w)\boxtimes D_*,\qquad
        \Gamma_k(a_S)\boxtimes D_T
                \quad((S,T)\ {\rm admissible\ at}\ K).
\end{equation}

For the first inclusion use
\eqref{eq:cutprodspace} on the corresponding
summand multiplied by $B$ and the constant
section identity for $T_k(w)$. For the others
use the same formula twice to write
\[
 B\big(\Gamma_k(a_S)\cap b_T^k\big)
                  =\Gamma_k(a_S)\cap (B b_T)^k .
\]
Indeed $\Gamma_k(a_S)$ is constant supported
off both $B$ and $b_T$ since $S\cap T$
is empty. Taking $\Gamma_l^\tau$ of this
intersection gives exactly the second array
space in \eqref{eq:cutblocksarrays}.

Return to the original system for an
estimate inside $N+D^k$. For every admissible
pair set $Y_{ST}=(a'_S)^l\cap D_T$. By the
constant section identity and preservation
of intersections,
\[
        \Gamma_k(Y_{ST})=\Gamma_k(a'_S)\boxtimes D_T
                    \subseteq N,\qquad
        \Gamma_k(D)=D^k.
\]
All spaces here avoid $S_0$. In particular the greatest step $a_i'$
is supported on the sites of $a_i$ by
equivariance. Its height is finite and
$h^1(a'_i,h)=0$, since the maximum at
parameter $h$ on $[0,a_i]$ is attained there
and remains attained there on $[0,a'_i]$.
For $D_T,D$ the same vanishing holds at
parameter zero by constancy. Each $Y_{ST}$
is a disjoint product of $D_T$ with
the $a'_i$, $i\in S$. Repeated application
of \eqref{eq:cutresponsesprod} gives
$h^1(Y_{ST},|S|h)=0$. Since $h^1$ is
nonincreasing by \eqref{eq:cutrrdiff},
all these vanishings hold at $w\ge2jh$.

Apply \eqref{eq:cutpresentgen} to the
direct product of the $Y_{ST}$ and $D$
with the addition map and $v=k$.
Its $h^1$ vanishes at $w$ by additivity,
also immediate from \eqref{eq:cutpresentrank}.
The image of its saturation has rank
$r(U'+D)$, so
\[
   \operatorname{exc}(N+D^k,T_k(w)^{[1]})
                                  \ge(k-w)r(U'+D).
\]
By \eqref{eq:cutblocksarrays} the intersection
with the filtration contains the space
$T_k(w)\boxtimes D_*$ of rank $w r(D_*)$.
Adding this lower bound and subtracting
$k r(D)$ gives
\[
           \operatorname{exc}(N,D^k)
                       \ge w d_l+(k-w)\operatorname{exc}(U',D).
\]
Now
$\operatorname{exc}(U',D)\ge\operatorname{exc}(U,D)-d_l\theta'$
by \eqref{eq:cutblockserase}. Use
\eqref{eq:cutblocksresponse} and
Lemma~\ref{lem:cutblocksfull}, then divide
by $r_x>0$, obtaining
\[
     L_x(F)\ge\big(k-(k-w)(\theta+\theta')\big)|x|.
\]
This holds for every finite pair placed as above, so
Proposition~\ref{prop:cutwordsuniv}
applies. The sum of the individual specialized
spaces is contained in
$\rho T_k(w)+\rho W_k(K)$ by order preservation.
This proves \eqref{eq:cutblockslead}.
\end{proof}

\section{One width for all powers of all primes}
\label{sec:cutfixed}
\sectionopening{In this section, we sum the width errors to obtain
Theorem~\ref{th:cutfixed}. The width is independent of the prime
and the translate. Together with Theorem~\ref{th:cutoverlap} this
proves the separation hypothesis needed for the periods of
Corollary~\ref{cor:cutfixedperiod}.}

Keep the final system of
Proposition~\ref{prop:cutarith} with fixed
family $\mathcal A_0$. For every $r>0$
we use the condition $J$ of
Theorem~\ref{th:cutlocal}, $B_k=K_k(J)$
and $m=m_J>0$. For a comparison $\rho$ put
\[
                N_k(v)=\rho B_k\cap\rho((B_k)_v).
\]

\begin{thm}\label{th:cutfixed}
For every $\epsilon>0$ there is an integer
$w_0\ge m$ such that for every prime $p$,
almost surely in its infinitesimal law,
\begin{equation}\label{eq:cutfixed}
      c(N_k(v))\le c(N_{w_0}(v))+\epsilon
                 \qquad(k\ge w_0,\quad v\in(\log p)\Z).
\end{equation}
In fact, for each prime there is one set of full probability on which
the inequality holds for every integer $k\ge w_0$ and every $v\in\R$.
\end{thm}

\begin{proof}
Take an integer $Q>32/\gamma$ and put
$a=\lceil Q(b+\gamma/8)\rceil$, so
\[
              q_-< a/Q < (a+1)/Q < q_+ .
\]
As $h\to\infty$ the difference
$e=b-r(S(0,A_0;h))$ tends to zero by
the endpoint argument at
\eqref{eq:cutrrends}. Fix an integer
$h>0$ with $(1+2e)^{2Q}<2$ and set
$H=2Qh+1$. For integers $i\ge1$ take
\[
 j=Qi,\qquad K=ai,\qquad n=i,\qquad
              w=Hi,\qquad Hi\le k\le H(i+1).
\]

Use $v_1=0,\ v_2=v$ in
\S\ref{sec:cutblocks}. By
\eqref{eq:cutblocksvanish} and
\eqref{eq:cutblockslead}, almost surely
\begin{equation}\label{eq:cutfixedtail}
\begin{split}
          c(\rho T_k(w)+N_k(v)) &\le f_i,\\
 f_i &=
      2m\,\mathcal B(q_-,Qi,ai)
      +2H\big(1-\mathcal B(q_+,Qi,(a+1)i)\big)\\
    &\hspace{15mm} + H\big((1+2e)^{2Q}/2\big)^i .
\end{split}
\end{equation}
Indeed adjoining $\rho W_k(K)$ to the space
on the left adds at most the excess over
$N_k(v)$. After adjunction its codimension
is bounded by \eqref{eq:cutblockslead},
with $2jh\le w$ and $k-w\le H$.

The series $\sum_i f_i$ converges. For
the first probability take $\lambda>0$
small and use the bound
\[
             \big(e^{-\lambda a}
                      (1-q_-+q_- e^\lambda)^Q\big)^i
\]
by averaging the exponential of the number
of successes. The base has value one at
zero and negative derivative $Qq_--a$.
For the second probability take $-\lambda$
and replace $a,q_-$ by $a+1,q_+$, giving
derivative $a+1-Qq_+<0$ in $\lambda$.
The last term decreases geometrically by
the choice of $h$. The deterministic bounds are independent of
the translate and the prime. For each prime separately intersect
the full probability sets for all $i,k$ in the indicated ranges
and all rational $v$. We first work on this set with $v$ rational.

Since $w$ is integral, $T_k(w)$ is the image of the padding map
$i_{wk}$ by
Proposition~\ref{prop:cutcoord}, and
$\rho T_k(w)$ is this same coordinate
condition after comparison. We have
\[
                   i_{wk}N_w(v)\subseteq N_k(v).
\]
Indeed $i_{wk}B_w\subseteq B_k$ by
\eqref{eq:cutpolarflag} evaluated at a
generic point using
Proposition~\ref{prop:cutmotiongeneric}.
Translate this inclusion also by $v$,
then apply the comparison. Padding is
a scalar injection, so its image of the
intersection satisfies both inclusions.
Consequently
\begin{align*}
           c(N_k(v))
              &= c(\rho T_k(w)+N_k(v))
                     +w-r(\rho T_k(w)\cap N_k(v))\\
              &\le f_i+c(N_{Hi}(v)).
\end{align*}
Choose $i_0$ so that $w_0=Hi_0\ge m$ and
$\sum_{i\ge i_0}f_i\le\epsilon$. Neither the prime nor $v$ enters
this choice. For $Hi\le k<H(i+1)$ and $i\ge i_0$, iteration at
the intervening multiples of $H$ gives
\[
 c(N_k(v))\le c(N_{w_0}(v))+\sum_{t=i_0}^{i} f_t .
\]

To pass to real translates, fix any comparison in this set.
Since both spaces in the intersection have codimension $m$,
for each integer $k\ge w_0$ we have
\[
 c(N_k(v))=m+\tfrac12\operatorname{dist}
               \big(\rho B_k,\rho((B_k)_v)\big).
\]
The change on replacing $v$ by $u$ is bounded by
$\tfrac12\operatorname{dist}((B_k)_v,(B_k)_u)$ by contraction.
Strong continuity of translation on $\mathcal A_0$ thus gives
continuity on both sides of the desired inequality for each fixed
$k$. Density of $\Q$ proves the assertion on the same set.
This passage uses no uniform rate of continuity in $k$.
\end{proof}

\begin{cor}\label{cor:cutfixedperiod}
For the final system the conclusions of
Theorem~\ref{th:cutreturns} hold for the
families $\mathcal A_0,\mathcal L_0$ without
a further separation hypothesis. In particular
for every fixed finite Galois $K/\Q$ and
$M>0$, with probability tending to one
as $p\to\infty$,
\[
         H_\omega=\tau_\omega\Z,\qquad
                   \tau_\omega>M,\qquad
                        \log p\in H_\omega .
\]

There is a period $(\log p,g)$ on
$\mathcal L_0$. Every period $(j\log p,g')$
there restricts to $g'|_K=F_v^j$ at the
place $v$ for which $\omega\in\Omega_v$, simultaneously
for $j\in\Z$.
\end{cor}
\begin{proof}
Take $\epsilon=m/2$ in Theorem~\ref{th:cutfixed}.
For each prime, on the resulting set of full probability,
Theorem~\ref{th:cutoverlap} gives for every $s\in\R$
\[
 \operatorname{dist}(s,H_\omega)\ge r/2
 \ \Longrightarrow\
 2m=\lim_{k\to\infty}c(N_k(s))
 \le c(N_{w_0}(s))+m/2 .
\]
The limit may be taken separately for each $s$. Consequently
$d_\omega(B_{w_0},(B_{w_0})_s)\ge m$ for every such $s$.
In particular \eqref{eq:cutseparate} and \eqref{eq:cutwidth}
hold at every positive multiple of $\log p$.
Lemma~\ref{lem:r23_width} gives \eqref{eq:cutreturntest}
with $X=B_{w_0}$ and $\delta=m$. Proposition~\ref{prop:cutarith}
now transfers the implication of Theorem~\ref{th:cutreturns}
to the final system.
\end{proof}

The width in this argument is chosen
before taking the prime limit. The period
conclusion allows proper divisors of
$\log p$ as the least positive period
of an individual comparison. Also the
exceptional set may depend on $K$.
No representation attached to a Maass
eigenform has been used in constructing
these actions.

\section{An additive representation of the numerical conditions}
\label{sec:cutbands}

\sectionopening{In this section, we realize countably many classes
of the cone of \S\ref{sec:cutcone} by nonnegative functions
(Theorem~\ref{th:cutbands}). Proposition~\ref{prop:cutbandslaw}
then represents the operations on arbitrary pairs by laws of depths.
We use these laws to define the local orders of \S\ref{sec:cutorders}.}

The representation uses ordinary length measures. It does not
presuppose local valuations.

\begin{thm}\label{th:cutbands}
For any countable family in $\mathcal J$,
closed under $+,\wedge,\vee,\ominus$,
there is a countable union $V$ of disjoint
finite intervals with length measure $\nu$
and a representation of these classes
by nonnegative integrable functions $D(v)$.
It preserves the four operations as addition,
minimum, maximum and positive part of
difference, almost everywhere. We have
\begin{equation}\label{eq:cutbands}
      |D|=\int_V D(v)\,d\nu(v),\qquad
      d_1(D,E)=\int_V |D(v)-E(v)|\,d\nu(v).
\end{equation}
Before taking the representation one may enlarge the family by
countably many prescribed classes, for example by the limits of
countably many increasing sequences from the family, closing again
under the four operations. The prescribed limit identities then hold
simultaneously almost everywhere.
\end{thm}

\subsection{Projections in the cone}\label{sec:r28_projections}
\sectionopening{In this subsection, we split each class into the two parts of
\eqref{eq:cutbandssplit}. On each interval in the proof of
Theorem~\ref{th:cutbands}, these projections determine the values
of the representing functions by comparison with rational numbers.}

For all $D,R\in\mathcal J$ we have
$D|_R=\lim_n(D\wedge nR)$. Indeed these classes increase and their
sizes are bounded by $|D|$. On a chain the distance $d_1$ is the
absolute difference of sizes, so completeness gives the limit.
Call $D$ disjoint from $R$ if $D\wedge R=0$.
In the present discussion disjointness
refers to this order relation in the cone.
The elementary decomposition
\[
   A\le B+C\quad\Longrightarrow\quad
   A=(A\wedge B)+(A\ominus B),\qquad A\ominus B\le C
\]
follows from \eqref{eq:cutconediff} since
$A\ominus B=A\vee B-B$ by translation of
the order. If $B,C$ are disjoint from $R$, apply this decomposition
to $A=(B+C)\wedge R$. Both summands vanish, so $B+C$ is disjoint
from $R$.

There is a unique splitting
\begin{equation}\label{eq:cutbandssplit}
       D=D|_R+D^\perp_R
\end{equation}
into a part $U$ with $U|_R=U$ and a part
disjoint from $R$. In fact, with
$U=D|_R$ and $B=(D-U)\wedge R$,
\[
                  (D\wedge nR)+B\le D\wedge(n+1)R
\]
for every $n$, hence $B=0$. Also
$U|_R=U$ since every term of the defining
limit is retained. Conversely in any such
splitting, $D\wedge nR$ is bounded by the
retained part by the elementary decomposition
and disjointness from $nR$ of the other part.
This proves uniqueness.

Both classes of summands are hereditary downwards. Indeed if
$0\le A\le U=U|_R$, then $A\wedge nR=A\wedge(U\wedge nR)\to A$.
For disjointness use monotonicity of the meet. Both classes are
also closed under addition. For the retained part use
$(A\wedge nR)+(B\wedge nR)\le(A+B)\wedge 2nR$
and take limits. Thus both projections are
additive. They are monotone by additivity
and \eqref{eq:cutconele}. An inequality
between sums in the two parts is equivalent
to the two component inequalities. Hence
both projections preserve the lattice
operations and $\ominus$. Projections for
two different classes commute, also for
either choice of parts. Indeed splitting
both summands of \eqref{eq:cutbandssplit}
by the second class gives a decomposition
into four parts which, by heredity and
uniqueness, is the same in the reverse order.
All projections contract $d_1$ by the
formula for $d_1$ in terms of the lattice
operations.

\begin{proof}[Proof of Theorem~\ref{th:cutbands}]
Adjoin zero and enumerate the family as $D_j$, repeating
terms if necessary. Remove from $D_j$
the parts retained by $D_i$ for $i<j$,
and call the remainder $R_j$. These classes
are pairwise disjoint. Successive splitting
by the $R_i$ for $i\le j$ exhausts $D_j$.
Indeed on the part disjoint from all earlier
$R_i$, induction shows that the earlier
$D_i$ also have zero part, so that the
part of $D_j$ there is exactly $R_j$.
It suffices to work in each retained part
separately, omitting zeros. Write $R=R_j$,
replace all classes by their projections
onto this part, and take an interval of
length $|R|$.

For each projected class $D$ and each
rational $a=m/n\ge0$, consider the projection
retained by
\[
                     (nD)\ominus(mR).
\]
Call it the upper projection at $a$, and its complement the
lower projection. On the upper
part $nD\ge mR$, and on the lower part
$nD\le mR$, with all terms projected.
Indeed the two opposite positive differences
are disjoint by subtracting their common
meet from both original operands. This
proves the two inequalities.

Enumerate the comparisons $(D,a)$ and split the interval
successively according to these two projections. Give each
subinterval length equal to the size of the corresponding
projection of $R$. This is possible by additivity and commutation.
Discard the countably many endpoints and all intervals of zero
length. At any remaining point every finite sequence of choices
holds in a part where the projection of $R$ has positive size.

For each $D$ let $D(v)$ be the supremum
of the rationals with upper choice at $v$,
taking zero for the empty set. After
$l$ comparisons let $P_l$ be the composite projection corresponding
to the interval containing $v$. We have
\[
                   D(v)=\lim_l\frac{|P_l D|}{|P_l R|}.
\]
Indeed the fraction obeys all lower and
upper bounds prescribed so far, and rational
numbers separate distinct limits. This
includes a possible infinite limit. The
fractions have integral $|D|$ since a
projection annihilating $R$ annihilates all
retained classes by approximation with
multiples of $R$. By Fatou, $D(v)$ has
integral at most $|D|$. We can therefore
work at points where all functions are
finite.

The formula gives pointwise additivity.
It gives minimum for the meet as well.
For every nonnegative rational $a=m/n$
strictly below both values, at all
sufficiently late steps we have
$nP_l D,nP_l E\ge m P_l R$ by the choices,
using rational bounds strictly above $a$
if necessary. Multiplication by $n$ preserves
meets. Indeed subtract the common meet,
multiply the two disjoint remainders by
$n$ and use their disjointness. Therefore
$nP_l(D\wedge E)\ge mP_l R$. Passing to
limits gives the lower bound for minimum.
The upper bound follows from monotonicity.
The identities for join and positive
difference now follow by additivity.

For an integer $M\ge1$ the fractions for
$D\wedge MR$ are bounded by $M$. Their
limit is $\min(D(v),M)$ by the same argument,
whether or not $R$ belongs to the original family. Its integral
is $|D\wedge MR|$ by bounded convergence.
Increase $M$ to infinity to obtain the
integral formula for $D$. Combine the
intervals for all $R_j$. This gives the
first identity in \eqref{eq:cutbands} and
the second follows by the lattice formula.
For any prescribed increasing sequence $D_n\to D$ the functions
increase to a limit bounded above by $D(v)$. Its integral equals
$\lim_n|D_n|=|D|$, which gives equality almost everywhere. The
exceptional sets for the prescribed sequences have null union.
\end{proof}
\subsection{A random depth for each pair}\label{sec:r28_depth}
\sectionopening{In this subsection, we realize the level classes by subgraphs and
prove the distributional identities of Proposition~\ref{prop:cutbandslaw}.
The independent variables in these identities correspond to disjoint
placements of the pairs.}

Given a countable family of arbitrary pairs $x$, include the
deterministic classes $J_t(x)$ for positive rational $t\le1$
and all prescribed deterministic classes.
Close under the cone operations and apply
Theorem~\ref{th:cutbands}. The space
\[
                    V\times(0,\infty)
\]
with measure $d\nu(v)\,dh$ can now serve
in Proposition~\ref{prop:cutdis}. Use
$E_D=\{(v,h):0<h<D(v)\}$. All finite prescriptions with a positive
choice have the required masses \eqref{eq:cutdiscell}, since
the length at $v$ of the corresponding vertical interval is
$J(v)-\min(J(v),K(v))$ in the notation of that formula.
Thus \eqref{eq:cutdisinner} and the pointwise identities of
\S\ref{sec:cutdis} apply. We include all required pair operations
and rational levels by countably many successive enlargements
before applying
Theorem~\ref{th:cutbands}.

For $0<t<1$ put
\[
   \lambda_x(v,t)=\sup_{t<q<1,\ q\in\Q} J_q(x)(v).
\]
This is a measurable nonnegative function.
We use $t$ uniformly distributed on $(0,1)$
and write simply $\lambda_x$ when the
variable is understood. For deterministic
$D$, $\lambda_D=D(v)$. For almost every
$v$ let
\[
                   f_x(v,h)=\Pr_t\{\lambda_x(v,t)>h\}
                                  \qquad(h\ge0).
\]
This agrees with the construction of
Proposition~\ref{prop:cutdis} for $h>0$,
since the matching dyadic thresholds
exhaust an initial interval up to its
endpoints. It is right continuous in $h$.
The integral of $\lambda_x$ over $v,t$ is
at most $|x|$ by \eqref{eq:cutdisnorm},
so it is finite almost everywhere.

\begin{prop}\label{prop:cutbandslaw}
At almost every $v$ the laws for $x+y$ and
$x\ominus y$ are respectively those of
\[
               \lambda_x+\lambda_y,\qquad
                         (\lambda_x-\lambda_y)_+,
\]
using \emph{independent} uniforms even
when the two arguments agree. Those for
$x\wedge y,x\vee y$ are the corresponding
laws of minimum and maximum.
\end{prop}

\begin{proof}
For any of the proposed nonnegative
variables $Z$ the tail $\Pr\{Z>h\}$ is in
the $L^1$ closure of the span of the
subgraph indicators $\mathbf1_{E_D}$.
Indeed replace each $\lambda_x$ by
$J_q(x)(v)$ with $q$ the next dyadic
point above $t$ on successively finer
meshes, allowing $q=1$. These approximations
increase to $\lambda_x$ except on a null
set. Their combinations converge in $L^1$
over $v$ and the uniform variables by
domination by the sum of the two depths.
The integral in $h$ of the absolute
difference of two subgraph indicators is
the absolute difference of the depths.
Averaging gives the asserted approximation,
since each finite mesh uses only combinations
in the chosen family.

Consequently, by the uniqueness argument of
\S\ref{sec:cutdis}, it suffices for a
proposed law of $z$ to prove
\[
                   C(z,E)=\int_V\mathbb E\min(Z,E(v))\,d\nu(v)
\]
for every deterministic $E$ in the family. For
$Z=\lambda_z$ this follows from
\eqref{eq:cutdisinner} by integration of
tails. Equality almost everywhere in $v,h$
of two tails gives equality for almost
every $v$ at every $h\ge0$ by right
continuity. The minimum and maximum
statements follow already from
\eqref{eq:cutdismin} and \eqref{eq:cutdismax}.

For any two pairs in our family the value $C(x,y)$
is the integral of the expected minimum
of their independent depths by
\eqref{eq:cutdisinner}. Thus for deterministic
$D$ the identity
\[
              C(x+D,E)=C(D,E)+C(x,E\ominus D)
\]
from \eqref{eq:cutpairsincr} proves the
formula for $x+D$, using
$\min(a+b,c)=\min(b,c)+\min(a,(c-b)_+)$
for nonnegative real arguments.
Now
\[
               C(x\ominus y,E)=C(x,y+E)-C(x,y).
\]
Insert the law for addition by $E$ and use
$\min(a,b+c)-\min(a,b)=\min((a-b)_+,c)$
to prove the difference formula. Finally
\[
               C(x+y,E)=C(y,E)+C(x,E\ominus y)
\]
gives addition in general by the same
minimum identity.
\end{proof}

This computation concerns only the part detected by comparisons
and uses $\int f_x\le |x|$ for arbitrary pairs.
We call this construction a representation of the given family.
The prescribed countable enlargements are always made before the
construction, and the resulting identities hold almost everywhere.

\section{Local orders and a pullback formula}
\label{sec:cutorders}
\sectionopening{In this section, we attach a local order to a scalar
presentation, allowing infinite order when its rank is less than one.
After treating higher arity, we prove Theorem~\ref{th:cutorderspull}.
Its specialization at depth zero is the basis for the comparison
of ratios in \S\ref{sec:cutratios}.}

For each scalar presentation $P$ of rank
$p$, use the law of $\lambda_{x_P}$ in
\S\ref{sec:cutbands} with probability $p$
and put the remaining mass $1-p$ at
$+\infty$. Denote a variable with this
law at $v$ by $Z_P$. Write
\[
          \sigma_P(v,h)=\Pr\{Z_P\le h\},\qquad
          s_P(v)=\sigma_P(v,0).
\]
Thus $\sigma_P$ agrees with
\S\ref{sec:cutdis} on $V\times(0,\infty)$.
For $0\le a<p$,
\begin{equation}\label{eq:cutorderslevel}
    \sigma_P(v,h)<a\quad\Longleftrightarrow\quad
             h<J(P,a)(v)\qquad(h\ge0).
\end{equation}
By Lemma~\ref{lem:cutthresholdlevel} the two sets agree up to a
null set in the product space. For almost every $v$ their sections
therefore agree for almost every positive $h$. Both sections on
$[0,\infty)$ are initial intervals open at their upper endpoint,
by right continuity and monotonicity of $\sigma_P(v,\cdot)$.
Hence the equivalence holds at every $h\ge0$ for such $v$.
We impose this conclusion simultaneously for a prescribed countable
family of thresholds unless otherwise stated.

For independent scalar presentations $P,Q$
the laws for $PQ$, $P\cap Q$ and $P+Q$ are
those of
\begin{equation}\label{eq:cutordersprod}
         Z_P+Z_Q,\qquad\max(Z_P,Z_Q),\qquad
                         \min(Z_P,Z_Q),
\end{equation}
respectively, with independent variables
at each $v$. For the product of nonzero
ranks use $x_{PQ}=x_P+x_Q$ and
Proposition~\ref{prop:cutbandslaw}.
The zero-rank case is immediate. The other
two assertions follow by
\eqref{eq:cutdissum} and right continuity.

\subsection{Presentations of higher arity}\label{sec:r28_higher}
\sectionopening{In this subsection, we reduce to the scalar case by an isomorphism
on a constant summand. Formula~\eqref{eq:cutordersint} then
determines the local function used in Theorem~\ref{th:cutorderspull}.}

For an arbitrary presentation $F$ of positive
arity $d$, choose fresh constant matrix
units as in Proposition~\ref{prop:cutwordsuniv}
and a graph $G$ of $T:Q^d\to W'$. Define
\[
     \widehat F=\pi_2\big((F\times W')\cap G\big).
\]
Here $(x,y)\in G$ with $x\in Q^d$ and $y=Tx$.
The operations defining $\widehat F$
are operations on presentations. We have
\begin{equation}\label{eq:cutorderspack}
  p(\widehat F)=p(F)/d,\qquad H(\widehat F)=H(F)/d,
              \qquad L_x(\widehat F)=L_x(F)/d.
\end{equation}
Indeed
$\Gamma_k(\widehat F)=\mathcal P_k(\Gamma_k(F))$
with the map $\mathcal P_k$ of
Proposition~\ref{prop:cutwordsuniv}. In
\eqref{eq:cutpresentimage} for the projection,
the larger widths impose the same graph
on every group of $d$ coordinates. Since $T$ is injective on
$Q^d$, the equation $Tx=0$ forces $x=0$. Pulling back by padding
gives exactly the displayed identity at
width $k$. This divides ranks and heights
by $d$ by \eqref{eq:cutpresentasym}, and
also proves preservation of sums as in
that proof.

If $B$ is scalar and its support avoids that of $F$ and the
site of $T$, then $B\widehat F\le\widehat{BF}$. Indeed the product by $B$
commutes with the projection and intersection
and replaces $F\times W'$ by $BF\times B$
and $G$ by $BG\le G$. These rules follow
from \eqref{eq:cutproddef} by products of
domains and Proposition~\ref{prop:cutprod}.

The two sides have equal rank and equal
height by \eqref{eq:cutprodsat} and
\eqref{eq:cutprodht}, hence are equal.
Further $\widehat{C^d}=C$ as seen on every
section space in the proof of
Proposition~\ref{prop:cutwordsuniv}.
Applying the height calculation to
$C^d+BF$ now proves
\eqref{eq:cutorderspack} for $x=[C,B]$,
and hence in general.

Put $\sigma_F=d\sigma_{\widehat F}$ and
$s_F(v)=\sigma_F(v,0)$, with zero for
arity zero. Then for each pair $x$ of the family
\begin{equation}\label{eq:cutordersresponse}
  L_x(F)=p(F)|x|-\int_{V\times(0,\infty)}
                       f_x(v,h)\big(p(F)-\sigma_F(v,h)\big)
                                            \,d\nu(v)\,dh.
\end{equation}
Indeed use \eqref{eq:cuttestscalar} and
\eqref{eq:cutdisinner} for $\widehat F$, then multiply by $d$.
In particular
\begin{equation}\label{eq:cutordersint}
             L_D(F)=\int_V\int_0^{D(v)}
                        \sigma_F(v,h)\,dh\,d\nu(v)
                     \qquad(D\text{ deterministic}).
\end{equation}
The function $p(F)-\sigma_F$ is in the
$L^1$ closure of the subgraph span. Thus
these formulas determine $\sigma_F$
independently of the choice of matrix units. Indeed for two choices
included in the same representation, the difference has integral zero
over each $E_D$, so the uniqueness argument in \S\ref{sec:cutdis}
and right continuity apply. The same argument proves
$\sigma_Y(v,h)=r(Y)$ for an identity
presentation by \eqref{eq:cuttestspace}.

\subsection{Detecting which equation has greater order}\label{sec:r28_pullback}
\sectionopening{In this subsection, we compute the height difference
\eqref{eq:cutordersdiff}. It gives the strict comparison of
independent orders in Theorem~\ref{th:cutorderspull}, including
the contribution of infinite order.}

Let $I=(Y,f)$ and $J$ be scalar
presentations on disjoint supports. Form
the presentation
\[
                         R=Y\cap f^{-1}J .
\]
In particular, the value at depth zero of the function attached
to this presentation compares $I$ and $J$, even when $Y$ has
arity greater than one.

\begin{thm}\label{th:cutorderspull}
With independent variables for $I,J$ at
each $v$ we have, for all $h\ge0$,
\begin{equation}\label{eq:cutorderspull}
              r(Y)-\sigma_R(v,h)=\Pr\{Z_J>Z_I+h\}.
\end{equation}
Use $\infty+h=\infty$ and strict comparison,
also when both orders are infinite.
\end{thm}

\begin{proof}
Write $p=p(I),q=p(J)$, $U=U_I,V'=U_J$.
To avoid confusion with the measure space
we use the prime on $V'$ only here.
For every pair $x$ we first establish
\begin{equation}\label{eq:cutordersdiff}
   r(Y)|x|-L_x(R)
       =p(1-q)|x|+pq C(x,x_J\ominus x_I).
\end{equation}
Place $x=[C,B]$ afresh and let $d$ be
the dimension of the source of the scalar matrix $f$. By
\eqref{eq:cutprodexactlength} and
$BY\cap C^d=CY$ we have
\[
 r_x\big(L_x(Y)-L_x(R)\big)
     = l(BY\mid BR+C^d)=l(BY\mid BR+CY).
\]
Indeed $BR\le BY$, so the two intersections
with $BY$ agree by modularity.

The last two operands have the same
kernel under $f$, since
$BY\cap\ker f=B(Y\cap\ker f)\le BR$
by \eqref{eq:cutprodspace} and preservation
of intersections. Thus \eqref{eq:cutpresentexact}
allows application of $f$ without changing
this last length. Since $fR=I\cap J$ by
the presentation obtained by equating the two images, the length
becomes
\begin{align*}
     l(BI\mid B(I\cap J)+CI)
         &=l(BI\mid BJ+CI)\\
         &=H(CI+BJ)-H(BI+BJ).
\end{align*}
The first equality again follows by
intersection with $BI$, and the second
uses $CI\le BI$.

Write $N=B(I\cap J)$. By modularity
the height difference on the last line
is
\[
             p(H(C)-H(B))-H(CI\cap BJ)+H(N).
\]
We have $CI\cap BJ=CIV'\cap N$, since
$BJ\le V'$ and $CI\le BI$, using
\eqref{eq:cutprodspace}. The expression
is therefore
\[
             p(H(C)-H(B))-H(CIV')+H(CIV'+N).
\]
For $pq>0$, $x_J\ominus x_I=[I\cap J,IV']$
by \eqref{eq:cutpairsops}. Thus
\[
       H(CIV'+N)-H(BIV')=r_x pq C(x,x_J\ominus x_I).
\]
Also $H(CIV')-H(BIV')=pq(H(C)-H(B))$.
For $pq=0$ all three heights involving
$IV'$ here are zero, including that of
$CIV'+N$. This proves
\eqref{eq:cutordersdiff} after division by
$r_x$, and the formula passes to sequences.

The saturation of $R$ has rank
$r(Y)-p(1-q)$ since $f$ on $Y$ has
image $U$ and $r(U\cap V')=pq$.
Using \eqref{eq:cutordersresponse}
with deterministic $x$ in
\eqref{eq:cutordersdiff} and integrating over the corresponding
subgraphs gives
\[
      p(R)-\sigma_R(v,h)=pq f_{x_J\ominus x_I}(v,h).
\]
Both sides belong to the required
$L^1$ closure, so this holds almost
everywhere and then at every depth by
right continuity for almost every $v$.
Apply Proposition~\ref{prop:cutbandslaw}.
Adding $p(1-q)$ accounts exactly for $Z_I$
finite and $Z_J$ infinite. This proves
\eqref{eq:cutorderspull}.
\end{proof}

At $h=0$ this becomes $s_R(v)=r(Y)-\Pr\{Z_J>Z_I\}$, a comparison
of the two entire order distributions.

\section{Recovering all order ratios from depth zero}
\label{sec:cutratios}

\sectionopening{In this section, we use the binary comparisons of
\S\ref{sec:cutpolar} to prove a version of the order comparison of
\emph{constantterm}. Theorem~\ref{th:cutratios} recovers the orders up
to one common scale. The continuity estimate
\eqref{eq:cutratioscont} permits passage to all real translates
in \S\ref{sec:cutbottom}.}

Use two countable families of presentations related by corresponding
operations, including repetitions on fresh sites. They may belong
to one system with different measuring points. Primes indicate the
second family. We work at points $v,v'$ satisfying the countably
many identities of \S\ref{sec:cutorders} that occur below.
For disjoint copies we use the same order law, since permutation
invariance of $L_x$ and \eqref{eq:cutordersint} give equality
by the subgraph uniqueness argument.

\begin{thm}\label{th:cutratios}
Consider corresponding scalar presentations
$I,I'$ with $p(I)=p(I')$ and $s_I(v)=s_{I'}(v')$.
Include in the families the following operations.
\begin{enumerate}
\item Take sums and intersections on disjoint
copies in finite binary comparisons, and
products on disjoint copies of the resulting presentations.
Each new independent copy uses a fresh placement of the whole
construction.
\item For any two scalar results use disjoint
copies to form $R=Y\cap f^{-1}J$ as in
Theorem~\ref{th:cutorderspull}, and the
corresponding $R'$. Assume $r(Y)=r(Y')$
and $s_R(v)=s_{R'}(v')$ for every such comparison.
\end{enumerate}
Suppose at least one of the original pairs
has $s_I(v)<p(I)$. Then there is a unique
number $c>0$ such that, for every original
pair,
\begin{equation}\label{eq:cutratios}
                  \sigma_{I'}(v',ch)=\sigma_I(v,h)
                                     \qquad(h\ge0).
\end{equation}
\end{thm}

\begin{proof}
For $0<a<p(I)$ let
\[
              z_I(a)=\inf\{h\ge0:\sigma_I(v,h)\ge a\}.
\]
This finite nondecreasing function is
positive if $a>s_I(v)$ and is zero if
$a\le s_I(v)$. Right continuity gives
\[
              z_I(a)\le h\quad\Longleftrightarrow\quad
                                a\le\sigma_I(v,h).
\]
Use the same convention with primes.
Write $I_n$ for the presentation obtained from $I$ by the first
$n$ binary choices along a path. By
\eqref{eq:cutordersprod},
\[
                   \sigma_{I_n}(v,h)=F_n(\sigma_I(v,h)).
\]
There are paths with thresholds $a$ dense
in $(0,1)$ for which the simultaneous
limit in Theorem~\ref{th:cutpolar} holds
and $a$ avoids every value at which any
distribution function in either family
is constant on a nontrivial interval.
Indeed the latter exception is countable
by using intervals with rational endpoints.
Also avoid all saturation ranks and all
values at zero.

For such a path with $a<p(I)$, $Z_{I_n}$
concentrates at $z_I(a)$. At every strictly
smaller nonnegative argument the distribution
functions tend to zero, and at each strictly
larger one they tend to one by the exclusion
of intervals of constancy. This holds also
for $z_I(a)=0$. The same path gives
concentration at $z_{I'}(a)$ on the other
side.

Choose an original pair $B,B'$ with
$s_B(v)<p(B)$ and such a path with
threshold $b$ strictly between these
numbers. Both $z_B(b)$ and $z_{B'}(b)$
are positive. Put $c=z_{B'}(b)/z_B(b)$.
For every other choice of $I,a$ as
above we claim
\[
                         z_{I'}(a)=c z_I(a).
\]
If this fails, there exist positive
integers $m,n$ such that $m z_I(a)$ and
$n z_B(b)$ are strictly ordered in one
direction and their primed counterparts
strictly in the other. This follows by
choosing $n/m$ strictly between the two
ratios $z_I(a)/z_B(b)$ and $z_{I'}(a)/z_{B'}(b)$. At step $l$ use the product of
$m$ disjoint copies of $I_l$ and the
product of $n$ disjoint copies of $B_l$.
Their depths concentrate at these respective
multiples by \eqref{eq:cutordersprod} and
the union bound. The probability that the
first depth is strictly smaller than the
second consequently tends to one on one
side and zero on the other. By
\eqref{eq:cutorderspull} at $h=0$ the
probabilities are equal for every $l$,
a contradiction.

For each $h\ge0$ and each of our dense thresholds $0<a<p(I)$,
\[
 a\le\sigma_I(v,h)
 \ \Longleftrightarrow\ z_I(a)\le h
 \ \Longleftrightarrow\ z_{I'}(a)\le ch
 \ \Longleftrightarrow\ a\le\sigma_{I'}(v',ch).
\]
Both distribution functions take values in $[0,p(I)]$.
Density gives \eqref{eq:cutratios}, including the endpoints of
this range. For rank zero both functions vanish. Any scale giving
\eqref{eq:cutratios} carries the positive finite quantile $z_B(b)$
to $z_{B'}(b)$, proving uniqueness.
\end{proof}

In this argument the two measuring points
need only belong to representations of
the respective countable families, with
no coupling of the two spaces.
In particular the operations can be
translated expressions on the line; there
the nontrivial point is the
equality at depth zero for the pullbacks.

\subsection{Uniform continuity in the domain space}\label{sec:r28_continuity}
\sectionopening{In this subsection, we show that the dependence on the domain
is Lipschitz uniformly in the depth (Lemma~\ref{lem:r28_continuity}).
In \S\ref{sec:cutbottom} this will allow us to use one countable
dense set of parameters.}

\begin{lem}\label{lem:r28_continuity}
For finite-height regular spaces $Y,Z$ of the same arity
and a scalar matrix $f$ with target of dimension $b$, for almost every $v$ we have
\begin{equation}\label{eq:cutratioscont}
    |\sigma_{(Y,f)}(v,h)-\sigma_{(Z,f)}(v,h)|
             \le\operatorname{dist}(Y,Z)\qquad(h\ge0).
\end{equation}
\end{lem}
Here $(Y,f)$ denotes a presentation with saturation $fY$.
\begin{proof}
First let $Z\subseteq Y$. Use two
pairs $x=[A,B]$, $z=[C,D]$ supported
independently of one another and of the
spaces $Y,Z$. Write
\[
      \partial_{x,z}(P)=L_{x+z}(P)-L_x(P),
                        \qquad r_*=r_xr_z.
\]
For a presentation $P$ of arity $b$ we have
\begin{equation}\label{eq:cutratiosslice}
    r_*\partial_{x,z}(P)=
               l\big(BDP\cap(AD)^b\mid(AC)^b\big).
\end{equation}
Indeed use \eqref{eq:cutprodlength}
to compute $r_* L_x(P)$ as
$l(BDP\mid(AD)^b)$, subtracting it from
$l(BDP\mid(AC)^b)$. Use the intersection
formula for these lengths.
The increment is thus monotone in $P$.

Put $P_Y=BY\cap f^{-1}A^b$, and define
$P_Z$ likewise. Then
\[
  B D(Y,f)\cap(AD)^b=f(DP_Y),\qquad P_Z=P_Y\cap Z .
\]
For the first identity use
$f(P_Y)=B(Y,f)\cap A^b$, by imposing equality of the two
images on the domain, then
use preservation of intersection and
composition in multiplying by $D$. For
the second use $BY\cap Z=BZ$ from
\eqref{eq:cutprodspace}.
Also $f(CP_Y)\le(AC)^b$. Consequently
\begin{align*}
 0&\le r_*\big(\partial_{x,z}((Y,f))-
                        \partial_{x,z}((Z,f))\big)\\
  &=l(f(DP_Y)\mid f(DP_Z)+(AC)^b)\\
  &\le l(DP_Y\mid DP_Z+CP_Y)\\
  &= l(DP_Y\mid CP_Y)-l(DP_Z\mid CP_Z)\\
  &= r_*(r(Y)-r(Z))|z|.
\end{align*}
The inequality uses contraction of length
under $f$ from \S\ref{sec:cuttest}. The
next equality follows by
\eqref{eq:cutprodexactlength} since
$DP_Z\cap CP_Y=CP_Z$. Indeed
$DP_Z=DP_Y\cap Z$ by \eqref{eq:cutprodspace}
since $DP_Y$ is contained in repeated
copies of $D$. Intersect with $CP_Y\le DP_Y$
and use $CP_Z=CP_Y\cap Z$ in the same way. Finally
$p(P_Y)=r_x r(Y)$ since the condition
$f^{-1}A^b$ imposes no further restriction
on the saturation of $BY$, and the same
holds for $Z$. This gives the last equality
by \eqref{eq:cutprodht}. Divide by $r_*$
before passing to sequences.

For a set $E_J\setminus E_K$ as in \eqref{eq:cutdiscell},
take $x=J\wedge K$, $z=J-x$. By
\eqref{eq:cutordersint} this bounds the
integral of $\sigma_{(Y,f)}-\sigma_{(Z,f)}$
over this set between zero and $r(Y)-r(Z)$ times its measure.
The same bounds hold
pointwise almost everywhere. To see this,
restrict to an individual subgraph of
finite measure. On this subgraph
\eqref{eq:cutordersresponse} gives $L^1$ approximation of the
difference by finite linear combinations of subgraph indicators
and constants. Partition the subgraph successively by the
countable family of indicators. Each part has the form
$E_J\setminus E_K$ up to a null set. Averages over the parts
converge in $L^1$ along these refining partitions,
since averaging is contractive and
eventually fixes each approximating
function. The bounds pass to the limit.
Off the union of subgraphs the two
functions have their saturation values
almost everywhere, with the same bounds
by ordinary rank comparison. Right
continuity gives the bounds at every
$h\ge0$ for almost every $v$.

For arbitrary $Y,Z$ compare through
$Y\cap Z$ to get \eqref{eq:cutratioscont}, since the two rank
differences sum to $\operatorname{dist}(Y,Z)$.
\end{proof}

Along any continuous orbit of domain spaces the functions at rational
times extend by uniform limits in $h$,
for almost every $v$. Their extensions
are still right continuous in $h$ and
have the correct limits at infinity by
continuity of saturation ranks. At any
further prescribed countable set of times
they agree with the corresponding functions
when all the times are included
in one enlarged family before constructing
the representation. This extension uses
no uniform control of the heights.

\section{Realizing prescribed ranks at depth zero}
\label{sec:cutbottom}

\sectionopening{In this section, we construct a rank comparison
at almost every measuring point $v$ of the numerical orders.
Lemma~\ref{lem:cutbottom} approximates countably many prescribed
ranks by normalized lengths. Proposition~\ref{prop:cutbottom}
realizes them by quotients of section spaces for use in
\S\ref{sec:cutonesheet}. We make no identification of $v$
with an arithmetic specialization.}

\begin{lem}\label{lem:cutbottom}
Fix a countable family of presentations $F$
in \S\ref{sec:cutorders}. At almost every
$v$ there exist finite pairs $x_n$ of
positive size such that
\begin{equation}\label{eq:cutbottom}
                 L_{x_n}(F)/|x_n|\longrightarrow s_F(v)
\end{equation}
for every $F$ in the family. Here finite means
before the sequence construction of
\S\ref{sec:cutpairs}.
\end{lem}

\begin{proof}
By \eqref{eq:cutorderspack} it suffices to treat scalar presentations
$P$. For each $P$ with positive rank include the classes $J(P,a)$
for a countable dense set of $a$ in $(0,p(P))$.
Close the family under finite combinations of the cone operations
and the following projections on deterministic classes
before making the representation. Retaining
a part by $R$ in \eqref{eq:cutbandssplit}
has function
$D(v)\mathbf1_{\{R(v)>0\}}$ by the monotone
limit rule. Removing that part gives the
complementary indicator. The classes
$R_j$ in the proof of Theorem~\ref{th:cutbands}
can be used as well. Equivalently take
as reference on each successive part
the first member of the enumerated family
nonzero there. Discard the null set where
any of the countably many identities fails or
any class of size zero in the family has
nonzero value.

On each interval in the construction, its defining $R_j$
has value one almost everywhere, since all its nonzero projected
ratios to itself are one. As $R_j\le D_j$, at the chosen point
$v$ we can thus start with a class of the family having positive
value. For each of finitely many $P$
choose lower and upper bounds within
$\epsilon$ of $s_P(v)$, using strict
inequalities and the chosen thresholds,
except that $0$ and $p(P)$ may be used
with equality. For a strict upper threshold
$a<p(P)$ meet the current class with
$J(P,a)$. For a strict lower threshold
$a>0$ remove the part retained by $J(P,a)$.
All successive classes still have positive
value at $v$ by \eqref{eq:cutorderslevel},
so the final class $D$ has $|D|>0$.
At almost every $w$ with $D(w)>0$ each
of the chosen bounds now holds weakly for
$\sigma_P(w,h)$ for every $0<h<D(w)$.
Thus by \eqref{eq:cutordersint} the averages
$L_D(P)/|D|$ are within $\epsilon$ of
$s_P(v)$. This construction requires no
division of a class into proportional parts.

Take a sequence representative of $D$. Its sizes tend along
the ultrafilter to $|D|>0$, and the finitely many lengths tend to
their values at $D$. Thus for each of these lengths the ratio to
size differs from the limiting ratio by at most $\epsilon$ on a
set in the ultrafilter. Pick an index in their intersection with
the set of positive sizes. This gives a finite pair with error
at most $2\epsilon$. Exhaust the family and let $\epsilon$ decrease
to zero.
\end{proof}

\begin{prop}\label{prop:cutbottom}
For any countable family of presentations $F=(Y,f)$ with
$Y$ a finite expression from $\mathcal A_0$,
for almost every $v$ there exists a map
$\rho$ from $\mathcal A_0$ to a ranked
module over $\overline{\Q}$ with these
properties.
\begin{enumerate}
\item The map preserves ranks, order,
direct products and coordinate permutations.
It contracts excess and rank distance.
On the constants it preserves all finite
scalar operations. The ranks $r(f\rho X)$
are unchanged by a site permutation on $X$.
\item For each prescribed presentation,
\[
                        r(f\rho Y)=s_F(v).
\]
\item If $U$ is constant and $X$ has
support disjoint from $U$, then
\begin{equation}\label{eq:cutbottommixed}
         r(\rho U\boxtimes f\rho X)=r(U)r(f\rho X)
\end{equation}
for every scalar matrix $f$. In particular
the sum in arrays of the repeated $U$
and repeated $X$ maps to the sum of the
corresponding repeated images.
\end{enumerate}
\end{prop}

The spaces $Y$ need not all avoid $S_0$. Move their expressions
to fresh sites to compute the numerical comparisons.
Equivalently, work with an auxiliary
section system as in
Proposition~\ref{prop:cutwordsuniv}.
All pair and order calculations use only
ranks and heights and are unchanged.
In particular a copy of a presentation
has the same function $\sigma_F$, as
follows by \eqref{eq:cutordersresponse}
and uniqueness on subgraphs, with both included
in a representation.

\begin{proof}
Take the pairs of Lemma~\ref{lem:cutbottom}.
First use one finite $x=[C,B]$ of positive
size. Choose finitely many expressions and finitely many mixed
rank identities to be imposed on them. Take a section system
$\tau$ on a set $S_1$ avoiding all the supports used in these
expressions and identities. Their union is countable.
Place $x$ off
these sites and supports. Use
\[
          D=\Gamma_l^\tau(C),\qquad
          D_*=\Gamma_l^\tau(B),\qquad
          d_l=r(D_*)-r(D)\longrightarrow r_x|x|>0.
\]
For large $l$ use the quotient $D_*/D$
with rank normalized by $d_l$. In arity
$b$ use subspaces given by members of
the ranked family between $D^b$ and
$D_*^b$, subtracting $b r(D)$ from their
ranks before division. This gives the
ranked operations required in
Lemma~\ref{lem:limitmodule}. Indeed sums
and intersections lift to the same operations
on representatives. Matrix images lift
by adding the full power of $D$ in the target,
and inverse images by restricting the domain to the
corresponding power of $D_*$. Kernels and
images obey the rank identity by applying
the ordinary one before quotienting and
subtracting the ranks of the lower spaces.

For each chosen $Y$ of arity $b$ put
\[
           R_l(Y)=\big(\Gamma_l^\tau(BY)+D^b\big)/D^b .
\]
This formula preserves order, products
and coordinate permutations. Write $r_l$
for normalized rank. For every scalar matrix
$f$,
\begin{equation}\label{eq:cutbottomsection}
             \lim_l r_l(fR_l(Y))=L_x((Y,f))/|x|.
\end{equation}

In fact let $a$ be the dimension of the target of $f$.
The rank before division is
$\operatorname{exc}(f^{[l]}\Gamma_l^\tau(BY),D^a)$.
The image is contained in the section
space of $B(Y,f)$ and their rank difference
tends to zero. Subtract the rank of the
sections of $BY\cap\ker f$ and use
\eqref{eq:cutpresentexact} and
\eqref{eq:cutpresentasym} as in
Lemma~\ref{lem:cutblocksfull}. Now
\eqref{eq:cutblocksresponse} with
$(Y,f)$ in place of $F$ proves
\eqref{eq:cutbottomsection}. This includes
the identity matrix, hence
$r_l(R_l(Y))\to r(Y)$.

For constant $U$,
$\Gamma_l^\tau(BU)=D_*\boxtimes U$ by
\eqref{eq:cutprodspace} and
Corollary~\ref{cor:cutsecrk}. Thus
$R_l(U)$ has rank $r(U)$, and
$R_l$ on constants preserves all finite
operations under consideration. For example,
the matrix image is contained in the
value on the ordinary image and has the
same rank by the disjoint product identity
on $D_*$ and on $D$. The inclusion for
sums follows by order, then equality by
the image assertion on addition, and
intersection follows by modularity.
Inverse images use the constant graph.

For $U,X$ on disjoint prescribed supports,
let $G$ between $D^a$ and $D_*^a$ represent
$fR_l(X)$. This space is supported off
$U$ by the choices of auxiliary sites and
equivariance of sections, using supports
of $X$ itself. In the array product with
$R_l(U)$, the lift of the intersection
is $G\boxtimes U$ plus the lower space.
Indeed the repeated $G$ already contains
the lower space, so that one may intersect
before adding it by modularity. The part of
$G\boxtimes U$ in the lower space is
$D^a\boxtimes U$. Thus the normalized rank
is exactly
\[
                    r(U)\,(r(G)-a r(D))/d_l .
\]

Index the construction by finite sets of requirements on
expressions, matrices and supports, together with integers
$n\ge1$. Use an ultrafilter containing all sets on which a given
finite set of requirements is included and $n$ exceeds a prescribed
bound. Such sets have the finite intersection property by taking
unions of requirements and maxima of bounds. In each construction
use $x_n$ and choose $l$ large enough for error below $1/n$ in
\eqref{eq:cutbottomsection} for the prescribed expressions and matrices.
All these choices are compatible, by first
fixing the requirements and $n$, then choosing
fresh sites, and last increasing $l$.
There is no assertion of uniformity in
$x_n$ in that formula. Assign arbitrary
subspaces of the correct arity at indices
where the desired expression is absent. Use
Lemma~\ref{lem:limitmodule} on this
countably incomplete ultrafilter.

The resulting map has the asserted rank
properties on finite expressions, including
permutation invariance by applying
\eqref{eq:cutbottomsection} with the same
$x_n$ to both expressions and using invariance
of $L_{x_n}$. Contraction of excess follows by order
and preservation of ranks using the
intersection. Thus the map extends to
$\mathcal A_0$ by taking limits. Order
passes to limits using the excess, as
do products and coordinate permutations.
For \eqref{eq:cutbottommixed} we may
approximate $X$ off the support of $U$.
Indeed fix a support of $X$ disjoint
from that of $U$ and move all extra sites
in a countable sequence of approximations
off the latter by a single permutation
fixing that support of $X$. The distances
to $X$ are unchanged. This gives the
mixed identity by continuity. The
assertion for the indicated sums follows
from inclusion and modularity, since
the intersection ranks agree by the
identity with $f=1$.
\end{proof}

For scalar presentations whose domains
are finite expressions we can therefore
read $s_{(Y,f)}(v)$ as the rank of $f$
on $\rho Y$. The same conclusion holds
for any continuous family of these spaces
on a separable parameter space for which
the matrix $f$ is fixed, using the
extension in \eqref{eq:cutratioscont} from
a countable dense set and contraction by
$\rho$. The assertion concerns only the
specified comparisons. We have imposed no rank
product rule for two arbitrary images in
this construction.

\section{Comparing points with a common translation}
\label{sec:cutonesheet}

\sectionopening{In this section, we compare two realizations of the
ranks at depth zero. Theorem~\ref{th:cutonesheet} determines the
translation relating their image ranks. In \S\ref{sec:cutposition}
we use this equality to compare the scales of positive depths.}

For a point $y$ as in \S\ref{sec:cutgeneric} use
the convention that a comparison $\rho$
has offset $s$ if
\begin{equation}\label{eq:cutonesheetoffset}
                  \rho A_t=\rho(y A_{t-s})
                                     \qquad(t\in\R).
\end{equation}
Since $\rho$ is isometric on constants and
$t\mapsto y A_t$ is injective, there is
at most one such $s$. We use the comparisons
constructed in Proposition~\ref{prop:cutbottom}.

\begin{thm}\label{th:cutonesheet}
Generically in $y$, if $\rho$ and $\rho'$
have offsets $s$ and $s'$ at this same
point, then
\begin{equation}\label{eq:cutonesheet}
             r(f\rho Y)=r\big(f\rho'(Y_{s'-s})\big)
\end{equation}
for every $Y\in\mathcal A_0$ and every
compatible scalar matrix $f$.
The two ranked modules in this identity
can be different.
\end{thm}

\subsection{The common domain}\label{sec:r28_agreement}
\sectionopening{In this subsection, we extend the offset identity from the
generators to the whole domain $\mathcal E_y$ in
\eqref{eq:cutonesheetagree}.}

For every $X,Y\in\mathcal A_0$ of common
arity, every finite matrix $f$ acting on the coordinates
of $X$ and every site permutation $g$,
\begin{align}
 \operatorname{dist}(\rho(gX),\rho(gY))
        &=\operatorname{dist}(\rho X,\rho Y),\label{eq:cutonesheetperm}\\
 r(f\rho(gX))&=r(f\rho X).\notag
\end{align}

For finite expressions the second formula
holds by \eqref{eq:cutbottomsection} and
invariance of $L_x$ under permutations
of the presentation. In the ultralimit impose the requirements
for both expressions at the same indices and use the same $x_n$.
The first
formula follows by addition on a direct
product. Both pass to limits by continuity.

Now \eqref{eq:cutonesheetoffset} implies
\begin{equation}\label{eq:cutonesheetagree}
                     \rho X=\rho(y(X_{-s}))
                            \qquad(X\in\mathcal E_y).
\end{equation}
For a permuted generator $g A_t$ the distance between the
two sides equals the distance in \eqref{eq:cutonesheetoffset},
by \eqref{eq:cutonesheetperm} and equivariance of $y$.
For constants the identity is immediate.
It is preserved under intersections by
inclusion and equality of ranks. More
explicitly, the intersection of the two
right-hand sides is the image of the
intersection of the two constants, so it
has the rank of the original intersection.
The same proof works for sums with the
inclusion reversed. For scalar images
we have $f\rho X\subseteq\rho(fX)$.
Indeed the image of the graph on $X$
is in the graph of $f$ on the product of
the images of $X,fX$, since the full graph
is constant. Its first projection is
onto $\rho X$ by ranks. When \eqref{eq:cutonesheetagree}
holds for $X$, exactness on constants shows that $f\rho X$
has rank $r(fX)$, so the inclusion is equality. Products are
preserved, and inverse images follow by intersection with a
constant graph and projection. This proves \eqref{eq:cutonesheetagree}
by generation and continuity. This proof
uses only the linearity of $y$ on its
stated domain.

\subsection{A layer with arbitrarily small relative error}\label{sec:r28_thin}
\sectionopening{In this subsection, we choose two nested conditions whose difference
has positive size. The relative error in Lemma~\ref{lem:r28_thin}
can be made small independently of the subsequent choice of width.}

Fix one of the short intervals of \S\ref{sec:cutlocal} and the
chains used to prove Theorem~\ref{th:cutlayerchain}.

\begin{lem}\label{lem:r28_thin}
There is a countable family of triples $(E,F,a)$,
$E\le F$, $a\in S$, $m_F>m_E$, with the
following property. For every finite
expression $Y$ of arity $d$, with generators
off $S_0$, and every $\epsilon>0$, there
is such a triple with
\begin{equation}\label{eq:cutonesheetthin}
      \operatorname{exc}\big(\Gamma_k(Y_a)\cap K_k(E)^d,
                            K_k(F)^d+Y^k\big)
                    \le \epsilon(m_F-m_E)\qquad(k\ge m_F).
\end{equation}
\end{lem}
\begin{proof}
Take the nonfinal positive steps
of those chains and their assigned offsets.
The proof of Lemma~\ref{lem:cutlayercost}
applies in all arities with the repeated
conditions $V_k(E)^d,V_k(F)^d$. In the
calculation use $W=\Gamma_k(Y)\cap\Gamma_k(B)^d$,
$T=X^k\cap\Gamma_k(B)^d$, $V=\Gamma_k(C)^d$
for a constant comparison space $X$ of arity
$d$. The same excess bound follows since
\eqref{eq:cutlayercompare} holds also for
arbitrary arity by \eqref{eq:cutorderspack}.
The product rank in the subtracted term
is still $r(X)(r(\Gamma_k(B))-r(\Gamma_k(C)))$.
Thus \eqref{eq:cutlayereval} holds in these
arities.

For each nonfinal step apply that
inequality with the translated expression
$Y_a$ and offset $a$ of the step. The
nonfinal estimate in the proof of
Theorem~\ref{th:cutlayerchain} gives
\eqref{eq:cutonesheetthin} with
$\epsilon=\delta_n(Y_a)$. These errors
tend to zero uniformly for $a\in S$,
since the finitely many parameters of the nonconstant generators
of $Y_a$ lie in a fixed compact set. The first $n$ rational
parameters approximate this set uniformly in the orbit metric
by a finite covering argument. Proposition~\ref{prop:cuttestexpr}
counts each occurrence separately, and their number is independent
of $a$. Choose $n$ large and repeat its finite family often enough
that there is a nonfinal step
of positive size, possible since the final
remainder tends to zero and $m_J>0$.
This proves \eqref{eq:cutonesheetthin}.
No domain condition on $Y$ at a previously
chosen point is necessary for the conclusion.
\end{proof}

\subsection{Recovering the image rank in a common quotient}\label{sec:r28_quotient}
\sectionopening{In this subsection, we finish the proof of Theorem~\ref{th:cutonesheet}.
A common rank computed on constants allows us to compare scalar images
even when the two target modules differ.}

\begin{proof}[Proof of Theorem~\ref{th:cutonesheet}]
Impose the generic conditions of
Proposition~\ref{prop:cutmotiongeneric}
for the countably many $E,F$ of Lemma~\ref{lem:r28_thin}.
Include their kernels at every integer width in $\mathcal E_y$.
First take a finite expression $Y$ with generators off $S_0$.
Choose a triple from that lemma for $Y,\epsilon$, let $d$ be the arity of
$Y$, $b=r(Y)$, $\Delta=m_F-m_E>0$, and put
\[
       G=\Gamma_k(Y_a),\qquad
       U=y((K_k(E))_{-s}),\qquad V'=y((K_k(F))_{-s}).
\]
These are all constant. The latter two
spaces are on $S_0$, with
$V'\subseteq U$ and $r(U)-r(V')=\Delta$
at $k\ge m_F$.

For $i=1,2$ write
$\rho_1=\rho$, $\rho_2=\rho'$ and
$u_1=0,\ u_2=s'-s$. Then
\eqref{eq:cutonesheetagree} gives
\[
     \rho_i((K_k(E))_{u_i})=\rho_i U,\qquad
     \rho_i((K_k(F))_{u_i})=\rho_i V'.
\]
Indeed, if $s_1=s$ and $s_2=s'$, then $u_i-s_i=-s$ for
both $i$. This fixes the sign of the translation in
\eqref{eq:cutonesheet}. As $k\to\infty$,
\begin{align}
 \operatorname{exc}(G,U^d)&=b m_E+o(1),&
 \operatorname{exc}(G,(V')^d)&=b m_F+o(1).
                                                   \label{eq:cutonesheetrk}
\end{align}
In fact $U=V_k(E(y^{-s}))$, and likewise
for $F$. Apply Theorem~\ref{th:cutresponses}
and \eqref{eq:cuttestspace}, since the
error $h^1(Y_a,k-m_E)$ tends to zero.
The same estimates hold with $K_k(E),K_k(F)$
in place of $U,V'$. For this assertion we may use a second
generic point whose domain contains the countably many spaces
$G$ as $k$ varies, as well as the given kernels. The estimates
persist on translating these kernels by $u_i$ since $G$ is constant.

Write $X_i=\rho_i(Y_{u_i})$. In the $i$-th
target the subspace
\[
                    M_i=\rho_i(G\cap U^d)
                             =\rho_i G\cap(\rho_i U)^d
\]
contains the image of
$G\cap ((K_k(E))_{u_i})^d$. The gap in
rank tends to zero by
\eqref{eq:cutonesheetrk}. The sum in
\eqref{eq:cutonesheetthin} translated by
$u_i$ maps to $(\rho_i V')^d+X_i^k$.

Indeed the sum of the images is included
and has full required rank by
\eqref{eq:cutbottommixed} and the disjoint
supports of $V'$ and $Y_{u_i}$, as well as
those of the translated kernel and $Y_{u_i}$.
Consequently
\[
       \operatorname{exc}(M_i,(\rho_i V')^d+X_i^k)
                                  \le\epsilon\Delta+o(1)
\]
by contraction and \eqref{eq:cutonesheetthin}.

Pass in the $k$ direction to the quotient
by $\rho_i V'$ inside $\rho_i U$. Here
the image of $M_i$ has rank $b\Delta+o(1)$
by subtracting the two excesses in
\eqref{eq:cutonesheetrk}. The image of
\[
                      (\rho_i U)\boxtimes X_i
\]
has rank exactly $b\Delta$ by
\eqref{eq:cutbottommixed}. The first
image has excess over the second at most
$\epsilon\Delta+o(1)$ since one may
intersect $(\rho_i V')^d+X_i^k$ with
$(\rho_i U)^d$ before passing to the
quotient. Hence the same excess bound
holds in reverse, by the ranks.

Applying $f$ separately to the $d$ coordinates at every index
cannot increase either excess. For the second space the
rank of the resulting image in the quotient
is exactly $\Delta r(f X_i)$. Indeed the
image of $(\rho_i U)\boxtimes X_i$ is
$(\rho_i U)\boxtimes f X_i$ by inclusion
and equality of ranks. For this last
equality the kernel intersects the original
array in $(\rho_i U)\boxtimes(X_i\cap\ker f)$.

The mixed rank identity applies also
to this kernel. In the quotient construction
of Proposition~\ref{prop:cutbottom} its
lift is obtained by taking the inverse
image of the lower space under $f$ and
intersecting with the lift of $X_i$.
This still avoids the support of $U$,
so exactly the rank calculation there
applies, now to this lift. Subtracting the
corresponding rank for $\rho_i V'$ after
the image gives the stated quotient rank.

If $f$ has $e$ target coordinates, the
rank for the first space in the quotient
is
\[
          R_k=\operatorname{exc}
           \big(f^{[k]}(G\cap U^d),(V')^e\big)
\]
by exactness on constants. It is independent
of $i$. Thus
\[
             |R_k-\Delta r(fX_i)|\le\epsilon\Delta+o(1).
\]
Subtract the two comparisons, let $k\to\infty$
at fixed $\Delta>0$ and divide by $\Delta$.
The resulting bound $2\epsilon$ for the
absolute rank difference proves
\eqref{eq:cutonesheet} for this $Y$ since
$\epsilon$ is arbitrary.

For any finite expression use
\eqref{eq:cutonesheetperm} to move all
its generators off $S_0$, using commutation
of translation with permutations.
Extend to the closed family by continuity.
\end{proof}

\section{The order scale at a translated coincidence}
\label{sec:cutposition}

\sectionopening{In this section, we deduce a common ratio of order
scales from Theorems~\ref{th:cutratios} and \ref{th:cutonesheet}.
Theorem~\ref{th:cutpositionscale} expresses this ratio in terms of
one quantile. We compute its translation factor in \S\ref{sec:cutspread}.}

Choose a generic $y$ as in Theorem~\ref{th:cutonesheet}. Write
\[
                  P_y(t,u)=A_t+_{\rm pr} y A_u
\]
as before. For the sum use the addition
matrix on the two factors. In particular
it varies continuously through its
presenting domains.

\subsection{Simultaneous conventions}\label{sec:r28_families}
\sectionopening{In this subsection, we extend the order identities of
\S\ref{sec:cutorders} from countable dense sets to separable
families of presentations on a single set of full measure.}

Take a common representation including
the members of this family at all rational
parameters. We may include any countable
collection of additional families of
presentations $(Y,f)$ with fixed matrix $f$ in each family,
the domains being
finite expressions from $\mathcal A_0$
varying continuously
in rank on a separable metric parameter
space. Include the translates of the domains with an additional
real parameter. For
constants such as $y A_u$ this translation
fixes the space. If necessary move a whole
family to fresh sites. There is a common
countable support for each family by taking
the union over a countable dense subset
and using closedness of the condition of
being fixed by each permutation.

Include all the finite constructions of
Theorem~\ref{th:cutratios} on independent
copies, by choosing disjoint supports for
each finite construction. For arity greater than one include
the scalar presentations of \eqref{eq:cutorderspack} as well.
All these operations still have continuous
presenting domains. Indeed use the product
of the two domains with the corresponding
matrices for sums, intersect that product with a fixed kernel
to equate the two images, and use the two repeated
conditions on arrays for products. A
pullback uses the same equal-output domain
and projection. These fixed operations are
continuous in rank and commute with
simultaneous translation, by the scalar
operations, constant coefficients and
site permutations.

It suffices to enter each resulting
family at a countable dense set of
parameters, including both the composite
and the presentations from which it was formed. Close the parameter
sets under these projections by iterating
the enlargement countably many times. Thus we may use
\eqref{eq:cutratioscont} and
Proposition~\ref{prop:cutbottom} on one
set of full measure. In particular for
each $v$ there we can take a single $\rho_v$
realizing the ranks at zero for all the
chosen real parameters. For the products,
binary comparisons and pullbacks the law
identities extend to all parameters on
this set. We justify this for the
discontinuous inequality in \eqref{eq:cutorderspull}.

Let $\Phi_1,\Phi_2$ be distribution functions on $[0,\infty]$
with $|\Phi_1(h)-\Phi_2(h)|\le\epsilon$ for $0\le h<\infty$. Then
$|\int\phi\,d\Phi_1-\int\phi\,d\Phi_2|\le\epsilon$ for every
monotone $\phi\colon[0,\infty]\to[0,1]$,
including a possible jump at infinity.
Indeed the probabilities of all initial
and final intervals differ by at most
$\epsilon$ by one-sided limits, and one
may integrate the indicators of superlevel
sets. Change one variable at a time in
the independent laws. Each indicator used in
\eqref{eq:cutordersprod} and
\eqref{eq:cutorderspull} is monotone in
each variable separately for every fixed
$h$. The resulting bound for the change
in probability is the sum of the two
uniform errors. This proves the extension,
including in the presence of atoms.
The finite-rank term in
\eqref{eq:cutorderspull} is continuous
as well.

\subsection{A scale defined by one quantile}\label{sec:r28_quantile}
\sectionopening{In this subsection, we prove measurability of the offset
and identify the scale in Theorem~\ref{th:cutpositionscale}
by a quantile strictly above the rank at zero.}

Call $v$ a point of coincidence if it
has an offset $s=s_y(v)$ in
\eqref{eq:cutonesheetoffset} for $\rho_v$.
Equivalently
\begin{equation}\label{eq:cutpositiontest}
                s_{P_y(t,t-s)}(v)=b\quad(t\in\Q).
\end{equation}
Indeed both summands have rank $b$ and
their sum after comparison has this rank
exactly when the two agree. Continuity
then gives the remaining times.
This description is independent of the
choice of realizing map. The coincidence
set and the function $s_y$ there are
measurable. For any nonempty compact set
$T\subset\R$, the condition that some
$s\in T$ satisfies \eqref{eq:cutpositiontest}
is equivalent to requiring the minimum
over $T$ of each successive finite sum
of the nonnegative discrepancies to be
zero. This follows by nested compact sets.
Each minimum is the infimum over a fixed
countable dense subset by continuity,
and the functions at each parameter are
measurable by approximation. Use the
uniqueness of $s$ and exhaustion by
compact intervals.

At a point of coincidence define
\begin{equation}\label{eq:cutpositionscale}
    L_y(v)=\inf\{h\ge0:
             \sigma_{P_y(s,0)}(v,h)\ge q_0\},\qquad
                   q_0=b+\gamma/16.
\end{equation}
Since the distribution function at zero
equals $b$, and its limit at infinity
is $p\ge b+\gamma/2$, this is finite
and strictly positive. It is measurable,
by evaluating at rational depths and approximating $s$ by simple
functions. Indeed $\{L_y>h\}$ on the coincidence set is exactly
$\{\sigma_{P_y(s,0)}(v,h)<q_0\}$ by right continuity.
Use $L_y(v)=0$ off the coincidence set.

\begin{thm}\label{th:cutpositionscale}
In the common construction above, after
removal of one null set, the following
hold.
\begin{enumerate}
\item If $v,v'$ have offsets $s,s'$, then
for every presentation $P=(Y,f)$ in the chosen
families, writing $P_u=(Y_u,f)$,
\begin{equation}\label{eq:cutpositionratio}
 \sigma_{P_{s'-s}}\big(v',L_y(v')h\big)
                          =\sigma_P\big(v,L_y(v)h\big)
                                      \qquad(h\ge0).
\end{equation}
\item For every $u\in\R$ the points of
coincidence for $y^u$ are the same as
for $y$, with offsets $s+u$. If this set
is nonempty, then
\begin{equation}\label{eq:cutpositionweight}
             L_{y^u}(v)=g(u)L_y(v)
\end{equation}
for some $g(u)>0$ independent of $v$.
\end{enumerate}
\end{thm}
\begin{proof}
For a scalar presentation compare $P$ and
$P_{s'-s}$. They have the same saturation
rank and the ranks at zero agree by
Theorem~\ref{th:cutonesheet}. All the
required pullbacks likewise have this
equality at zero since their domains
are corresponding finite expressions
and their matrices agree. Translation preserves the domain ranks.
In particular the translate of $P_y(s,0)$ by $s'-s$ is $P_y(s',0)$,
since $y A_0$ is constant. These two presentations have rank $p$
and their ranks at zero are $b<p$. Thus the nondegeneracy assumption
of Theorem~\ref{th:cutratios} holds. For each $P$ separately,
apply that theorem to $P$ and the reference presentation, their
translates and the countably many finite constructions they require.
All identities used here already hold on the common set of full
measure by Lemma~\ref{lem:r28_continuity} and the extension above.
The choice of dense quantile parameters in the proof of
Theorem~\ref{th:cutratios} may depend on $P,v,v'$, since it
removes no further measuring points. Its scale factor $c$ carries the
set of depths where the first distribution function is at least
$q_0$ onto the corresponding set for the second. Taking infima gives
$c=L_y(v')/L_y(v)$. This proves \eqref{eq:cutpositionratio}.
For higher arity use \eqref{eq:cutorderspack} with constant matrix
units on fresh sites and undo the common rank division.

For $y^u$ we have
$P_{y^u}(t,t-s-u)=P_y(t,t-s)$, proving
the offset assertion. Its scale at $v$
is the $q_0$ quantile for $P_y(s+u,u)$.
Apply \eqref{eq:cutpositionratio} to this
presentation, whose translate by $s'-s$
is $P_y(s'+u,u)$. Taking the same quantile
gives
\[
         \frac{L_{y^u}(v')}{L_y(v')}=
                    \frac{L_{y^u}(v)}{L_y(v)}.
\]
All arguments use the simultaneous
identities above, so the points can be
chosen before $u$. This proves
\eqref{eq:cutpositionweight}.
\end{proof}

The functions for $y^u$ here are read in
one and the same representation using the
continuous family $P_y(t,u)$. We next
identify the factor $g(u)$ using masses
independent of the representation.

\section{Normalization by the height bound}
\label{sec:cutspread}

\sectionopening{In this section, we derive the normalization of
\emph{constantterm} directly from the localized conditions.
Theorem~\ref{th:cutspread} computes the measure of offsets and
the change in depth under translation. We retain the orientation
$s$ of \eqref{eq:cutonesheetoffset}. The coordinate on the line
in \S\ref{sec:cutprofile} will be $-s$.}

\begin{thm}\label{th:cutspread}
For every compact $T\subset\R$ there is
a moving condition $M_T$ with the following
description in the representation of
\S\ref{sec:cutposition} at generic $y$.
\begin{equation}\label{eq:cutspread}
       M_T(y)(v)=L_y(v)\mathbf1_{\{s_y(v)\in T\}},
\end{equation}
interpreted as zero off the coincidence
set. There is a common $\kappa>0$ with
\begin{equation}\label{eq:cutspreadmass}
                     m_{M_T}=\kappa\int_T e^s\,ds .
\end{equation}
Moreover, for every prescribed $u\in\R$
one has
\begin{equation}\label{eq:cutspreadshift}
                   L_{y^u}(v)=e^u L_y(v)
\end{equation}
almost everywhere. These assertions apply
in any common representation including
the countably many comparisons of the proof.
One may impose any countable family of
compact sets and translations simultaneously.
\end{thm}

\subsection{Localizing to a compact set of offsets}\label{sec:r28_localized}
\sectionopening{In this subsection, we realize restriction to a compact
set $T$ of offsets by countably many operations on moving conditions.
Formula~\eqref{eq:cutspreadband} will also give a compact set of
positive measure for Theorem~\ref{th:cutspread}.}

For every moving
condition $F$ the restriction in the
measuring variable to the event
\[
                  \Omega_y(T)=\{v:s_y(v)\in T\}
\]
is again moving; we denote it by
$F[T]$. The empty case is immediate.
Take $t_i$ and $\eta_n\downarrow0$ as in
\S\ref{sec:cutlocal}.

Choose finite $T_n\subset T$ such that for
each $s\in T$ there is $a\in T_n$ with
$\operatorname{dist}(A_s,A_a)<\eta_n$.
Use the moving conditions
\[
             R_n(T)=\bigvee_{a\in T_n}
                   \bigwedge_{i\le n}N(t_i,t_i-a,\eta_n).
\]
The event $\Omega_y(T)$ agrees up to a
null set with
\begin{equation}\label{eq:cutspreadband}
                    \bigcap_n\{v:R_n(T)(y)(v)>0\}.
\end{equation}
Indeed positivity of an individual level
means that $s_{P_y(t_i,t_i-a)}(v)<b+\eta_n$
by \eqref{eq:cutorderslevel}. At offset $s$
the corresponding value with $a=s$ is
$b$, and changing to the approximant $a$
changes it by less than $\eta_n$ by
\eqref{eq:cutratioscont}, isometry on the
domain of $y$ and translation invariance.
Conversely choose $a_n\in T_n$ satisfying the inequalities for $i\le n$.
By compactness a subsequence converges to
some $s\in T$. For each fixed $i$,
continuity in $a$ gives equality to $b$
at the limit, since the sum has rank at
least that of either operand after comparison.
This proves \eqref{eq:cutpositiontest}.

Starting with $F_0=F$, form
\[
 F_n=F_{n-1}|_{R_n(T)}
     =\lim_{j\to\infty}\big(F_{n-1}\wedge jR_n(T)\big).
\]
By \S\S\ref{sec:cutmotion} and \ref{sec:cutlocal} these are moving
conditions. By \eqref{eq:cutbandssplit} the represented function is
multiplied at step $n$ by $\mathbf1_{\{R_n(T)(y)>0\}}$.
The decreasing limit $F[T]$ therefore represents precisely the
restriction to $\Omega_y(T)$. This uses no nesting of the finite
sets $T_n$.

\begin{prop}\label{prop:c73}
With $J,J_*,S,I$ as in Theorem~\ref{th:cutlocal} and
$h$ chosen in \eqref{eq:cutlocalanchor}, in the common
representation at generic $y$ we have almost everywhere
\[
 J(y)(v)=J_*(y)(v)\mathbf1_{\Omega_y(S)}(v),\qquad
 \{v:J(y)(v)>0\}=\Omega_y(S)
\]
up to null sets. In particular
\begin{equation}\label{eq:c73mass}
 \int_{\Omega_y(S)} J_*(y)(v)\,d\nu(v)=m_J\ge h|I|/2>0 .
\end{equation}
\end{prop}
\begin{proof}
Include the original $R_n,B_n$ and restrictions of
\S\ref{sec:cutlocal} in Theorem~\ref{th:cutbands}.
For the midpoints used in $R_n$, the proof of
\eqref{eq:cutspreadband} gives the same equality of events.
Indeed for $s\in S$ choose $U$ with $s\in\overline U$,
including at the left endpoint. At coincidence the rank
of the sum for each $i\le n$ at the midpoint is
\[
 b+\tfrac12\operatorname{dist}(A_{-s},A_{-s_U})
       < b+\eta_n/2 .
\]
This uses the constant isometry and simultaneous translation.
Conversely a sequence of successful midpoints has a convergent
subsequence in $S$, giving \eqref{eq:cutpositiontest} for every
fixed $i$. Thus the decreasing indicators of $B_n(y)>0$
converge to the indicator of $\Omega_y(S)$. Multiply by
$J_*(y)$ and take the decreasing limit of the restrictions.
The same rank calculation at time zero with center zero gives
$b+\tfrac12\operatorname{dist}(A_{-s},A_0)<b+\eta_*$
throughout this event. Hence $J_*(y)>0$ there by
\eqref{eq:cutorderslevel}. Finally \eqref{eq:cutbands}
identifies the integral with the generic size, and the last
estimate in the proof of Theorem~\ref{th:cutlocal} gives
\eqref{eq:c73mass}. The depth $h$ was fixed before the
refinements and the size is independent of the point used
to obtain that estimate.
\end{proof}

Consequently $J(y)\,d\nu/m_J$ is a probability measure with
the same null sets as $\nu$ restricted to $\Omega_y(S)$.
In particular $\nu(\Omega_y(S))>0$. This argument transfers
positivity from the interval comparisons via the size estimate.
It requires no identification of the interval probability
space in Corollary~\ref{cor:cutarithwindow} with $V$, and uses
no formula for the distribution of offsets.

\subsection{The reference measure}\label{sec:r28_reference}
\sectionopening{In this subsection, we prove the growth estimate
\eqref{eq:cutspreadgrowth} and construct $M_T$ in
Theorem~\ref{th:cutspread} by approximation from below in the
quantile parameter.}

On Borel sets of the real line consider
the measure
\[
                  \mu_y(T)=\int_{\Omega_y(T)} L_y(v)\,d\nu(v).
\]
It is locally finite. More precisely for
every fixed compact $T$ there is a constant
$C_T$ with
\begin{equation}\label{eq:cutspreadgrowth}
                      \mu_y(T+t)\le C_T e^t
\end{equation}
for every $t$ in a prescribed countable family. To see this choose
$q_0<q_1<b+\gamma/2$ and cover $T$ using
finitely many $a$ such that for each $s$
some $\operatorname{dist}(A_s,A_a)<q_1-q_0$.
At offset $s+t$, $s\in T$, we have
\[
                   L_y(v)\le J(P_y(a+t,0),q_1)(v)
\]
for the corresponding $a$ by
\eqref{eq:cutratioscont} and the quantile
definition. Each of these finitely many
upper bounds has integral at most
\[
     \frac{H(P_y(a+t,0))}{p-q_1}
            \le\frac{H(A_{a+t})}{p-q_1}\le C e^{a+t}
\]
by \eqref{eq:cutdisloss}, the sum with a constant, and the height
bound on the generator. Indeed on the subgraph of the level at
$q_1$ the integrand $p-\sigma_{P_y(a+t,0)}$ exceeds $p-q_1$.
Its integral over the whole space is bounded by the height of
the presentation. The bound on the generator is uniform on
the whole line by \eqref{eq:cutpackht}
and the height bound under the two changes
of scale in Proposition~\ref{prop:cutscale}.
Sum over $a$.

Take $0<\epsilon_n\downarrow0$ with
$2\epsilon_n<q_0-b$. Cover $T$ by finitely
many compact sets $T_{n,j}\subseteq T$
with centers $a_{n,j}$ satisfying
\[
         \operatorname{dist}(A_s,A_{a_{n,j}})
                         <\epsilon_n\qquad(s\in T_{n,j}).
\]
Use the moving condition obtained by
taking the join over $j$ of
\[
       J(P_y(a_{n,j},0),q_0-2\epsilon_n)[T_{n,j}].
\]
Here $[T_{n,j}]$ is the restriction
$F\mapsto F[T_{n,j}]$ constructed above. The functions obtained in
one common representation are bounded
by the right side of \eqref{eq:cutspread}
and converge to it. Indeed each center
covering a given offset $s$ has the
distribution function within $\epsilon_n$
of that for $P_y(s,0)$, uniformly in depth.
Thus its indicated quantile is at most
$L_y(v)$. At each $h<L_y(v)$ the latter
distribution function is strictly below
$q_0$, so all covering centers give
quantiles greater than $h$ for large $n$.

The bound is integrable by
\eqref{eq:cutspreadgrowth}. The generic
distances of the moving conditions are
their represented $L^1$ distances by
\eqref{eq:cutbands}, so they are Cauchy
by dominated convergence. Take their
moving limit $M_T$ by Lemma~\ref{lem:r26_complete}.
On including that limit its representation
must be \eqref{eq:cutspread} by the same
distances. In particular $\mu_y(T)$ is
the generic size $m_{M_T}$. This argument
also shows independence of the choices
of covers since one may compare two
constructions in a common representation.

\subsection{The exponential factor}\label{sec:r28_factor}
\sectionopening{In this subsection, we apply the height bound at both positive
and negative multiples of a translation. This determines the factor
in \eqref{eq:cutspreadshift} without assuming continuity of the quantile
as a function of the translation.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:cutspread}]
Include all compact intervals with rational
endpoints, $S$, and the prescribed compact
sets, with their translates under the
countable additive group generated by
$\Q$ and the prescribed shifts. Include
the same constructions at $y^u$ for the
members $u$ of that group, and all the
levels used above. This is legitimate
since the domain of a point is unchanged
by translation. In the common representation
the calculations at $y^u$ use $P_y(t,a+u)$
for $P_{y^u}(t,a)$.

By \eqref{eq:cutpositionweight} and positivity
on $\Omega_y(S)$ we obtain a positive $g(u)$
such that
\[
          \mu_y(T+u)=\mu_{y^u}(T+u)=g(u)\mu_y(T)
\]
for every included $T$. The first equality
is the generic size formula at both points,
and in the second we used the offset change
$s\mapsto s+u$. The factor $g(u)$ is independent of $T$.
Apply this equality successively to $T=S+ju$. For negative $j$
use the same equality in reverse, dividing by $g(u)>0$. This gives
\[
             g(u)^n\mu_y(S)=\mu_y(S+nu)\le C_S e^{nu}
                                             \qquad(n\in\Z).
\]
Dividing by $e^{nu}\mu_y(S)$ bounds $(g(u)e^{-u})^n$ for all
integers $n$, since $0<\mu_y(S)<\infty$. Thus $g(u)=e^u$,
proving \eqref{eq:cutspreadshift}.

The measure $e^{-s}\,d\mu_y(s)$ gives equal
mass to rational translates of each closed
interval with rational endpoints. This
follows by subdivision and uniform
approximation of $e^{-s}$ by step functions
there, using the same transformation law
on singleton endpoints. In fact a rational
singleton has zero mass by local finiteness
and rational translation invariance.
Dividing $[0,1]$ into equal parts shows
that this measure agrees on all rational
intervals with $\kappa\,ds$, where
$\kappa$ is its mass on $[0,1]$. Thus it
agrees on all Borel sets by uniqueness
of locally finite measures on the line.
On each bounded rational
interval the sets where two such finite
measures agree are closed under complements
and disjoint countable unions. The smallest
such family containing the rational intervals
is closed under intersections, by first
intersecting with any one of the intervals
and then with any one set in the family.
Hence it contains their generated Borel
sets. Exhaust the line.

The constant $\kappa$ is independent of
the point and representation by its
calculation from the rational interval
masses. It is positive since $\mu_y(S)>0$.
This proves \eqref{eq:cutspreadmass}
by the size formula for each prescribed
compact set, and completes the proof.
\end{proof}

\begin{cor}\label{cor:r28_shifts}
In a common representation enlarged by countably many comparisons,
\eqref{eq:cutspreadshift} holds for all real $u$ outside a single
null set.
\end{cor}
\begin{proof}
Use the preceding argument for a sequence of thresholds
$q_j$ increasing strictly to $q_0$ in
$(b,q_0)$, as well as $q_0$, at all rational
shifts. The proof uses only positivity
at coincidence and a gap to $p$ for the
reference quantile, which persist. At a
point with offset $s$ write $z_u(q)$ for
the quantile of $P_y(s+u,u)$ at $q$.
For rational $t\to u$, uniform convergence
of distribution functions in depth gives
\[
       e^u z_0(q_j)\le z_u(q_0)\le e^u z_0(q_0).
\]
For the first inequality fix $j$. At $h=z_u(q_0)$ the distribution
function is at least $q_0$ by right continuity. Thus for rational
$t$ sufficiently close to $u$ it exceeds $q_j$ at that depth,
giving $e^t z_0(q_j)=z_t(q_j)\le z_u(q_0)$. For the other inequality,
each $0\le h<z_u(q_0)$ satisfies $h<z_t(q_0)=e^t z_0(q_0)$ eventually.
Let $t\to u$, then $h\uparrow z_u(q_0)$.

Finally $z_0(q_j)\uparrow z_0(q_0)$, since at each depth strictly
below $z_0(q_0)$ the distribution function is eventually less
than $q_j$. The two bounds therefore agree. Only rational
translations and the countably many indicated thresholds were
used to choose the full measure set.
\end{proof}

\section{Graph conditions for nonnegative functions on the line}
\label{sec:cutprofile}
\sectionopening{In this section, we change variables from $s$ to
$\sigma=-s$ and use Theorem~\ref{th:cutspread} to realize the
nonnegative cone of $L^1(\R)$ isometrically by moving conditions.
Theorem~\ref{th:cutprofile} computes the corresponding section ranks.}

Write $\sigma=-s_y(v)$ at a point of
coincidence. Define the normalizing function
\[
              w_y(v)=\kappa^{-1}e^{-s_y(v)}L_y(v)
\]
there, and zero elsewhere. Thus
\begin{equation}\label{eq:cutprofilemeasure}
 \int_V w_y(v)\phi(-s_y(v))\,d\nu(v)
                          =\int_{\R}\phi(\sigma)\,d\sigma
\end{equation}
for every nonnegative Borel function, using
zero for the integrand off the coincidence
set. By Corollary~\ref{cor:r28_shifts} we may impose
$w_{y^u}=w_y$ simultaneously for all $u$, since
$e^{-(s+u)}e^u=e^{-s}$. Throughout we take nonnegative integrable
Borel functions up to equality almost everywhere. Write
$\tau_u\phi(\sigma)=\phi(\sigma-u)$.

\begin{thm}\label{th:cutprofile}
There is an isometric map from the nonnegative cone of $L^1(\R)$
to the moving conditions
with $d_1$, denoted by $\phi\mapsto D(\phi)$.
It preserves addition, meet and join, with
\begin{align}
  D(\phi)(y)(v)&=w_y(v)\phi(-s_y(v)),\label{eq:cutprofile}\\
  m_{D(\phi)}&=\int_\R\phi,\qquad D(\phi)^u=D(\tau_u\phi).
                                        \label{eq:cutprofiletr}
\end{align}
As in Theorem~\ref{th:cutspread} the first
formula is almost everywhere in a common
representation at generic $y$, for any
prescribed countable family of functions.

In particular put $K_k(\phi)=K_k(D(\phi))$
and $K_{k,a}(\phi)=K_k(\phi)\cap T_k(a)$
for $0\le a\le k$. These spaces are in
$\mathcal A_0$ on $S_0$. We have
\begin{align}
    r(K_{k,a}(\phi))&=\left(a-\int_\R\phi\right)_+,
                                     \label{eq:cutprofilerank}\\
    K_{k,a}(\phi\vee\psi)&=K_{k,a}(\phi)\cap K_{k,a}(\psi),
                                      \notag\\
    (K_{k,a}(\phi))_u&=K_{k,a}(\tau_u\phi),
                                      \notag\\
    \operatorname{exc}(K_{k,a}(\phi),K_{k,a}(\psi))
          &\le \int_\R(\psi-\phi)_+ ,\label{eq:cutprofileexc}
\end{align}
with equality in \eqref{eq:cutprofileexc}
if $a\ge\int(\phi\vee\psi)$. Zero padding
identifies $K_{j,a}(\phi)$ with $K_{k,a}(\phi)$
when $a\le j\le k$.
\end{thm}

\begin{proof}
First we can realize $c M_T(y)(v)$ as
a moving condition for \emph{any} constant
$c>0$. Indeed take $u=\log c$ and
use $(M_{T+u})^u$. Its function at $y$
is $e^u L_y(v)$ on the event $s_y(v)\in T$,
zero elsewhere, by the offset change
and \eqref{eq:cutspreadshift}. This uses no
closure of the original cone under division.

By finite sums, functions of the form
$L_y(v)H(s_y(v))$ are thus realized for
all nonnegative step functions $H$ on
bounded intervals, using closed intervals
since the endpoints have zero measure
for $\mu_y$. Their sizes are
$\kappa\int e^s H(s)\,ds$, and applying
\eqref{eq:cutbands} in a common representation
gives the identical norm formula with the
absolute difference for their distances.

Such step functions are dense in the
nonnegative part of $L^1(\kappa e^s\,ds)$.
Indeed first truncate the line and the
range, then round values down on a fine
mesh. On bounded intervals the density
is bounded and Borel sets are approximated
in length by finite unions of intervals.
For the latter assertion the approximable
sets form a sigma algebra containing the
intervals, since complements and finite
unions preserve approximability and partial
unions of a sequence converge in measure
to its union on a finite interval.

For a given $\phi$ use this approximation
for $H(s)=\kappa^{-1}e^{-s}\phi(-s)$.
Completeness by Lemma~\ref{lem:r26_complete}
gives $D(\phi)$ with \eqref{eq:cutprofile}
by convergence in the common representation.
The same distance calculation proves the
isometry and independence of choices.
Since the lattice operations and addition
are preserved in the representation, we
obtain the asserted identities by taking
the indicated finite families together. The size follows from
\eqref{eq:cutprofilemeasure}. For translation the represented
function at $y^u$ is
\[
 w_{y^u}(v)\phi(-s_{y^u}(v))
 =w_y(v)\phi(-s_y(v)-u)
 =w_y(v)(\tau_u\phi)(-s_y(v)).
\]
In each
use, equality of the represented values
gives zero generic distance and therefore
equality of moving conditions.

For the assertions about section spaces
use Proposition~\ref{prop:cutmotiongeneric}
and \eqref{eq:cutpolarflag} at a generic
point, including the filtration spaces
in its domain. The identity for joins
uses \eqref{eq:cutmotionmeet} and the
translation formula uses constancy of
the filtration. Subtract the ranks for
$\phi$ and $\phi\vee\psi$ to obtain
\eqref{eq:cutprofileexc} and its equality
case. The padding assertion follows
from \eqref{eq:cutpolarflag} since
$T_k(a)$ is contained in the image of
padding from $j$ for $a\le j$.
\end{proof}

For instance, for nonnegative $a_1,a_2$
and bounded intervals $I_1,I_2$ of disjoint
interiors, the two conditions for
$a_1\mathbf1_{I_1}$ and $a_2\mathbf1_{I_2}$
impose total codimension
\[
                         a_1|I_1|+a_2|I_2|
\]
in $T_k(a)$ whenever this number is at
most $a\le k$. This ordinary rank statement
does not yet give a height bound for the
resulting subspaces or their length of
intersection after specialization.

\section{The local excess along a graph}
\label{sec:cutdrift}

\sectionopening{In this section, we define the local excess
$\delta(X,Y;h)$ for spaces of common arity $d$.
Theorem~\ref{th:cutdrift} computes its translation law and
Corollary~\ref{cor:r28_driftsection} bounds the excess of
section spaces by its integral.}

\begin{thm}\label{th:cutdrift}
There is a function of $X,Y$ and $h\ge0$
with the following properties. It is
nondecreasing and right continuous in $h$,
and
\begin{align}
  \delta(X,Y;0)&=\operatorname{exc}(X,Y),&
  0\le\delta(X,Y;h)&\le r(X),\label{eq:cutdriftzero}\\
  \delta(X_t,Y_t;e^t h)&=\delta(X,Y;h),\label{eq:cutdrifttr}\\
  \delta(X,Y;h)&\le\delta(X',Y';h)
               +\operatorname{exc}(X,X')+\operatorname{exc}(Y',Y).
                                                   \label{eq:cutdriftcont}
\end{align}
For finite expressions $X,Y$ with generators
off $S_0$, at generic $y$ in the convention
of \S\ref{sec:cutposition}, at almost every
point of coincidence, for all $t,u\in\R$
and all $h\ge0$,
\begin{equation}\label{eq:cutdrift}
    \sigma_{X_t+_{\rm pr} y(Y_u)}(v,w_y(v)e^t h)
           = r(Y)+\delta\big(X,Y_{u+s_y(v)-t};h\big).
\end{equation}
In particular for any $\phi\in L^1(\R)$ with $\phi\ge0$,
generically
\begin{equation}\label{eq:cutdriftmeasure}
 \begin{split}
 L_{D(\phi)(y)}(X+_{\rm pr} yY)-r(Y)\int_\R\phi
     &=\int_\R\int_0^{\phi(\sigma)}
                      \delta(X,Y_{-\sigma};h)\,dh\,d\sigma .
 \end{split}
\end{equation}
\end{thm}

\begin{proof}
Start with fixed finite expressions off
$S_0$, and impose that $X,Y$ belong to
$\mathcal E_y$, so all their translates
also belong. Take the sum presentations
of \eqref{eq:cutdrift} with two continuous
parameters in \S\ref{sec:cutposition}.
At offset $s=s_y(v)$ set
\[
     d_y(X,Y;h)=
         \sigma_{X_s+_{\rm pr} yY}(v,w_y(v)e^s h)-r(Y).
\]
This is independent of the choice of
$v$ in the coincidence set where the rules
hold, by \eqref{eq:cutpositionratio} and
$w_y(v)e^s=L_y(v)/\kappa$. Such points
exist by \eqref{eq:cutprofilemeasure}.
Use the same definition with all translates
of $X,Y$ simultaneously. We obtain
\begin{equation}\label{eq:cutdriftpre}
   \sigma_{X+_{\rm pr}yY}(v,w_y(v)h)
             =r(Y)+d_y(X_{-s},Y;e^{-s}h).
\end{equation}
At zero the sum in the defining formula
has rank $r(X+Y)$ since the comparison
maps $X_s$ to the same space as $yX$ by
\eqref{eq:cutonesheetagree}. Thus $d_y$
has initial value $\operatorname{exc}(X,Y)$.
Its upper bound $r(X)$ follows from
the saturation rank.

The change in this excess satisfies
\eqref{eq:cutdriftcont} at fixed $y$.
Indeed enlarging the first space increases the distribution
function by at most the rank increment by \S\ref{sec:cutratios}.
Enlarging the second space has the same effect on the distribution
function, but we subtract its rank, so the excess decreases by
at most the rank increment. Compare $X$ to $X'$ through $X\cap X'$
and $Y$ to $Y'$ through $Y\cap Y'$.
All these comparisons can be made with
additional expressions and their translates
included from the beginning. In particular
$d_y$ is uniformly continuous in both spaces, uniformly over
depths. It is
nondecreasing and right continuous in
depth by construction.

To see independence of $y$ and the common
representation, fix $a>0$ and take
$\phi=a\mathbf1_{[-\epsilon,\epsilon]}$.
By \eqref{eq:cutordersint},
\eqref{eq:cutprofile} and
\eqref{eq:cutdriftpre},
\begin{align*}
 &\frac{L_{D(\phi)(y)}(X+_{\rm pr}yY)}{2\epsilon}-a r(Y)\\
 &\hspace{7mm}=\frac1{2\epsilon}\int_{-\epsilon}^{\epsilon}
               \int_0^a d_y(X_{-s},Y;e^{-s} h)\,dh\,ds .
\end{align*}
Here we substituted the depth $w_y(v)h$
and then used \eqref{eq:cutprofilemeasure}.
The integrands are measurable by continuity
in the spatial arguments and right continuity
in depth, for instance by approximating
depth from above by dyadics.

The left side is generically constant
by the moving presentation rule in
\S\ref{sec:cutmotion}. The inner integral
on the right is continuous in $s$. First
change variables to $e^{-s}h$, then use
uniform continuity in the first space
and boundedness. More explicitly, the inner integral is
\[
 e^s\int_0^{a e^{-s}} d_y(X_{-s},Y;t)\,dt .
\]
Taking $\epsilon=1/n$ and passing to the limit shows that
$\int_0^a d_y(X,Y;h)\,dh$ is generically constant.
Impose this for all positive rational $a$ together. Boundedness
extends the integral identity to all $a$ by continuity, and the
right averages on $[a,a+\eta]$ recover the value at $a$ as
$\eta\downarrow0$ by right continuity.
This defines $\delta(X,Y;h)$ with
$d_y(X,Y;h)=\delta(X,Y;h)$ generically
for every $h$ together. For the translates
of both spaces use the same argument at rational times and
extend by uniform continuity in the spaces. All the prescribed
comparisons and functions are included together.

Now at $y^u$ the offset and weight are
$s+u$ and $w_y(v)$. Reading the defining
formula there gives
\[
                  d_{y^u}(X,Y;h)=d_y(X_u,Y_u;e^u h).
\]
For each fixed $u$ we can impose the required generic conditions
at both points and use a common representation by the two-parameter
convention. This yields \eqref{eq:cutdrifttr} as a numerical identity
for each $u$. To check the signs, apply \eqref{eq:cutdriftpre} with
$X_t,Y_u$ and depth parameter $e^t h$. The term after subtracting
$r(Y)$ becomes
\[
 \delta(X_{t-s},Y_u;e^{t-s}h)
   =\delta(X,Y_{u+s-t};h).
\]
This proves \eqref{eq:cutdrift}. At $t=u=0$ we have $u+s-t=-\sigma$.
Integrating as above gives \eqref{eq:cutdriftmeasure}.

All comparisons for a finite family of expressions can be imposed
at one point. In particular we have \eqref{eq:cutdriftcont}.
For expressions involving $S_0$ first move all their generators
off $S_0$ by a single permutation.
The definition is unchanged by further
permutation of the generators taken together,
since $y$ commutes with permutations and
the order functions are invariant. Include the original and
permuted generators together in the domain requirements on $y$.
Different choices of the move therefore
give the same values, using a common
placement and \eqref{eq:cutdriftcont} on
equal spaces. Finally extend from finite
expressions to $\mathcal A_0$ in rank.
Convergence is uniform in $h$ by
\eqref{eq:cutdriftcont}, so right continuity,
monotonicity, the bounds and the translation
identity all persist.
\end{proof}

\begin{cor}\label{cor:r28_driftsection}
For $X$ a finite expression of arity $d$
with generators off $S_0$ and $Y\in\mathcal A_0$
also supported off $S_0$ we have
\begin{equation}\label{eq:cutdriftsection}
 \operatorname{exc}\big(\Gamma_k(X),K_k(\phi)^d+Y^k\big)
      \le\int_\R\int_0^{\phi(\sigma)}
                     \delta(X,Y_{-\sigma};h)\,dh\,d\sigma
                   \qquad\left(k\ge\int_\R\phi\right).
\end{equation}
\end{cor}
\begin{proof}
For a finite expression $Y$ this follows
by taking the two conditions $0,D(\phi)$
in the vector form of
Lemma~\ref{lem:cutlayercost} from
\S\ref{sec:cutonesheet} and using
\eqref{eq:cutdriftmeasure}. In general take a sequence of finite
expressions tending to $Y$ in rank. A single permutation fixing
a support of $Y$ off $S_0$ moves all additional sites of the
sequence off $S_0$. At fixed $k$ the change on the left is at most
$k$ times the rank distance. On the right, \eqref{eq:cutdriftcont}
and translation invariance bound the change by that distance
times $\int\phi$. Both errors tend to zero.
\end{proof}

\section{Arithmetic divisors and numerical conditions}
\label{sec:cutvisible}

\sectionopening{In this section, we associate to an arithmetic divisor
$D$ a function $T_D$ on regular conditions
(Proposition~\ref{prop:cutvisible}). We prove the localization formula
\eqref{eq:cutvisibleloc} needed for the depth estimate in
Theorem~\ref{th:cutmodulus}. The two constructions need no common
space of places.}

For an effective divisor $D$ of positive
degree $d=\partial D$, write
\[
           \ell_D(P)=d q_1(P)=\ell_D(f;Y)
                    \qquad(P=(Y,f))
\]
as in \S\ref{sec:cutpositive}, using $D$
as the base divisor. If $D=0$ put
$\ell_D(P)=0$. We use scalar presentations
and disjoint placements as in
\S\ref{sec:cutpolar}.

\begin{prop}\label{prop:cutvisible}
For every regular condition $E$ the limit
\begin{equation}\label{eq:cutvisible}
                 T_D(E)=d-\lim_n\ell_D(I_n)
\end{equation}
exists and is independent of the approximations
$I_n\to E$ of \eqref{eq:cutthresholdapprox}.
It is additive in $D$ over disjoint sums.
For regular $E,F$,
\begin{align}
   0\le T_D(E)&\le\min(d,|E|),\label{eq:cutvisiblecap}\\
   T_D(E)-T_D(F)&\le |E|-C(E,F),\label{eq:cutvisibledist}\\
   T_D(E)+T_D(F)&\le T_D(E\wedge F)+T_D(E\vee F).
                                    \label{eq:cutvisiblemeet}
\end{align}
In particular it is nondecreasing and
$1$-Lipschitz in $E$ for $d_1$. For
$a>0$, $T_{aD}(E)/a$ is nonincreasing
in $a$, and for every positive integer $l$,
\begin{equation}\label{eq:cutvisiblepower}
               T_D(lE)\ge l\,T_{D/l}(E).
\end{equation}
\end{prop}

\begin{proof}
Suppose first $D\ne0$. We claim that for
$P\le Q$ with equal saturations,
\begin{equation}\label{eq:cutvisibleproj}
          0\le\ell_D(Q)-\ell_D(P)\le H(P)-H(Q).
\end{equation}
Write $Q=(Z,g)$, and project the domain
\[
         B=\{(y,z)\in Y\times Z: fy=gz\}
\]
onto $Z$ by $\pi$. The projection is
surjective by equality of the saturations.
Moreover
\[
    H(B)-H(B\cap\ker\pi)-H(Z)
       =H(P\cap Q)-H(Q)=H(P)-H(Q)
\]
by the height formula for the presentation on which the
two images agree and
$B\cap\ker\pi=(Y\cap\ker f)\times0$.
Write $\rho$ for reduction at $D$. On
applying $g$ to the inclusion
$\pi\rho B\subseteq\rho Z$ the smaller
image is contained in $f\rho Y$, itself
contained in $g\rho Z$ by
Lemma~\ref{lem:cutpositiveops}. Thus
the increase of image rank from $P$ to
$Q$ is at most $r(Z)-r_D(\pi\rho B)$,
where $r_D$ denotes reduced rank.
Multiply by $d$ and apply
\eqref{eq:divdefect} to $\pi$ on $B$.

For an independent scalar space $U$,
\begin{equation}\label{eq:cutvisiblecut}
     \ell_D(PU)=r(U)\ell_D(P).
\end{equation}
Indeed reduction of $Y\boxtimes U$ gives
$\rho Y\boxtimes\rho U$ by \eqref{eq:redmixed}.
The kernel of the induced map on this space is
$(\rho Y\cap\ker f)\boxtimes\rho U$.
Apply \eqref{eq:redmixed} to the two ranks
and subtract. This argument is uniform in
the arity of $Y$.

Take $I_n\to E$, $R_n\to F$ on disjoint
supports at each index. Both
\[
                I_n\cap R_n\le R_n U_{I_n},
             \qquad I_n\cap R_n\le I_n
\]
follow from \eqref{eq:cutprodspace} and
inclusion in the saturation. The first
comparison has equal saturations, both
$U_{I_n}\cap U_{R_n}$. Thus
\begin{align*}
  \ell_D(R_n)-\ell_D(I_n)
   &\le d(1-p(I_n))+
              \ell_D(R_n U_{I_n})-\ell_D(I_n\cap R_n)\\
   &\le d(1-p(I_n))+
                  H(I_n\cap R_n)-H(R_n U_{I_n}).
\end{align*}
The first inequality uses
\eqref{eq:cutvisiblecut} and order after
reduction, and the second uses
\eqref{eq:cutvisibleproj}.
By \eqref{eq:cutmotionops} the intersection
height tends to $|E\vee F|$. The last
height tends to $|F|$ by
\eqref{eq:cutprodht}. Indeed
$H(U_{I_n})\to0$ since
\[
           p(I_n) C(x_{I_n},E)
              \le p(I_n)|x_{I_n}|=H(I_n)-H(U_{I_n})
              \le H(I_n),
\]
with both outer quantities tending to $|E|$.

The resulting upper limit of
$\ell_D(R_n)-\ell_D(I_n)$ is at most
\[
                  |E\vee F|-|F|=|E|-C(E,F).
\]
For $E=F$ the reverse comparison gives the lower limit zero
as well. Apply this to any two subsequences of one approximating
sequence, moving the two presentations at each index to disjoint
supports. Their lengths are unchanged. Thus the lengths are
Cauchy, and the same comparison proves independence of the sequence.
This proves \eqref{eq:cutvisibledist}. Taking limits in
\eqref{eq:cutpositiveloss}, using $p(I_n)\to1$ and
$H(I_n)\to |E|$, gives \eqref{eq:cutvisiblecap}.
For \eqref{eq:cutvisiblemeet} use
Lemma~\ref{lem:cutpositiveops}, which gives
\[
 \ell_D(I_n+R_n)+\ell_D(I_n\cap R_n)
                        \le\ell_D(I_n)+\ell_D(R_n),
\]
and apply \eqref{eq:cutmotionops}.
Disjoint additivity passes directly to the limit. Since $a q_a$
is convex and vanishes at zero, $q_a$ is nondecreasing. Hence
$T_{aD}(E)/a=d(1-\lim_n q_a(I_n))$ is nonincreasing.
Finally
$I_n^{*l}\to l E$ by
Proposition~\ref{prop:cutmotion}.
Lemma~\ref{lem:cutlocalprod} gives
\[
           \ell_D(I_n^{*l})\le
                   l\,p(I_n)^{l-1}\ell_{D/l}(I_n).
\]
Pass to limits and subtract from $d$.
All assertions are immediate at $D=0$.
\end{proof}

\subsection{Detecting a level}\label{sec:r29_level}
\sectionopening{In this subsection, we recover the strict distribution
function at infinitesimal depth in \eqref{eq:cutvisibleder}.
The inequalities \eqref{eq:cutvisiblelower} and
\eqref{eq:cutvisiblefull} will allow us to work at positive depth.}

Fix $D$ of positive degree $d$. For
$0\le a<p(P)$ we have
\begin{equation}\label{eq:cutvisibleder}
       \lim_{h\downarrow0}\frac{T_{hD}(J(P,a))}{hd}
                        =\mu_D\{u_\phi(P)<a\}.
\end{equation}
Indeed take the uniform path threshold
$\alpha$ of \S\ref{sec:cutpolar}. For
almost every path with $\alpha<p(P)$,
Theorems~\ref{th:cutthreshold} and
\ref{th:cutpositive} give
\[
    \lim_{h\downarrow0}\frac{T_{hD}(J(P,\alpha))}{hd}
                 =1-L'_+(0)=\mu_D\{u_\phi(P)\le\alpha\}.
\]
For $a>0$ choose thresholds $\alpha_j\uparrow a$ strictly below
$a$ on paths satisfying this identity. By
Lemma~\ref{lem:cutthresholdlevel}, $J(P,\alpha_j)$ increases to
$J(P,a)$ in $d_1$. For each $h>0$ the corresponding values of
$T_{hD}$ therefore increase to the value at $a$.
The normalized limits in $j$ and as $h\downarrow0$ are both
suprema by Proposition~\ref{prop:cutvisible}, so they commute.
Finally $\bigcup_j\{u_\phi(P)\le\alpha_j\}=\{u_\phi(P)<a\}$,
even if the law has an atom at $a$. At $a=0$ both sides vanish.

The following inequality holds at positive
depth. Suppose that $u_\phi(P)\ge b_0$
almost surely for some $0\le b_0<a<p(P)$.
Then
\begin{equation}\label{eq:cutvisiblelower}
  \frac{\ell_D(P)}d\ \ge\
        b_0+(a-b_0)\left(1-\frac{T_D(J(P,a))}d\right).
\end{equation}

Indeed, by Lemma~\ref{lem:cutpositiveops}, the sequence
$\ell_D(P_n)/d$ is a bounded supermartingale.
Thus $\ell_D(P)/d$ is at least the expectation of its limit.
On $\{\alpha<b_0\}$ the limit is one,
since \S\ref{sec:cutpositive} gives the
lower bound $\int F_n(u_\phi(P))\,d\mu_D$
which tends to one there. On
$\{b_0<\alpha<a\}$ it is almost surely
$1-T_D(J(P,\alpha))/d$ by threshold
convergence, hence at least
$1-T_D(J(P,a))/d$. These two events have probabilities
$b_0$ and $a-b_0$ respectively. Nonnegativity on the remaining
paths gives \eqref{eq:cutvisiblelower}.

If $u_\phi(P)<a<p(P)$ almost surely,
then $R=J(P,a)$ satisfies
\begin{equation}\label{eq:cutvisiblefull}
                  T_{hD}(E|_R)=T_{hD}(E)
                        \qquad(h>0,\ E\in\mathcal R).
\end{equation}
Indeed by \eqref{eq:cutvisiblepower} and \eqref{eq:cutvisibleder},
\[
 1\ge \frac{T_{hD}(lR)}{hd}
 \ge \frac{T_{(h/l)D}(R)}{(h/l)d}\longrightarrow1.
\]
By
\eqref{eq:cutvisiblemeet},
\[
  0\le T_{hD}(E)-T_{hD}(E\wedge lR)
                         \le hd-T_{hD}(lR).
\]
Let $l\to\infty$ and use continuity.
This retention property for all $E$
is preserved by increasing $R$, by
monotonicity. It also passes to finite
meets. Indeed one may restrict $E$
successively, since
$(E|_R)|_F=E|_{R\wedge F}$ by
\S\ref{sec:cutbands}.

\subsection{Localization to arithmetic intervals}\label{sec:r29_local}
\sectionopening{In this subsection, we use the arithmetic comparison
\eqref{eq:cutarithmeet} on a finite subdivision of $U$ to prove
\eqref{eq:cutvisibleloc} at every positive depth.}

We distinguish the divisors $D(U)$ of
\S\ref{sec:cutarith} from the graph
conditions $D(\phi)$ of \S\ref{sec:cutprofile}
by the argument, an interval or a
function respectively. Fix a point $y$
as in Proposition~\ref{prop:cutgeneric}
with these divisors. Take all the generic
requirements of \S\S\ref{sec:cutposition}--\ref{sec:cutdrift}
for the chosen families. For a bounded half-open
interval $U$ of positive length with rational
endpoints we have
\begin{equation}\label{eq:cutvisibleloc}
  T_{hD(U)}(E[\overline U])=T_{hD(U)}(E)
                               \qquad(h>0).
\end{equation}
Here $E$ denotes the value at $y$ of any
of the prescribed moving conditions, and
$E[\overline U]$ denotes its restriction
to offsets in $\overline U$ as in
\S\ref{sec:cutspread}. We state this for
countably many intervals and conditions
chosen before taking $y$.

To prove the formula put $T=\overline U$
and use $T_n$ and $R_n(T)$ from the proof
of \eqref{eq:cutspreadband}. For fixed
$n$ partition $U$ into finitely many
rational intervals $V$ such that for
each one some $a\in T_n$ satisfies
\[
        \operatorname{dist}(A_s,A_a)<\eta_n
                                   \qquad (s\in\overline V).
\]
This is possible by a finite open cover
of $T$ and compactness.

For each $i\le n$ with the indicated
center, \eqref{eq:cutarithmeet} at $D(V)$
gives
\[
 u_\phi(P_y(t_i,t_i-a))
       =b+\tfrac12\operatorname{dist}(A_{t_i-s_\omega},A_{t_i-a})
       < b+\eta_n
\]
almost surely, using $s_\omega\in\overline V$.
Thus \eqref{eq:cutvisiblefull} holds for
each of the corresponding conditions
$N(t_i,t_i-a,\eta_n)(y)$, for their meet,
and hence for $R_n(T)(y)$ by monotonicity.
Sum over $V$ by disjoint additivity to get
the same assertion for $D(U)$ and
$R_n(T)(y)$. Restrict successively for
$n=1,2,\ldots$ and use continuity to obtain
\eqref{eq:cutvisibleloc}.

The point $y$ remains fixed throughout. At each $n$ disjoint
additivity is used only on a finite subdivision, before taking
the decreasing limit of the restrictions.

\section{Linear growth of the local excess at the diagonal}
\label{sec:cutmodulus}

\sectionopening{In this section, we prove Theorem~\ref{th:cutmodulus}
by combining \eqref{eq:cutvisibleloc} with the arithmetic estimate
\eqref{eq:cutarithpre} at positive depth. We need its uniform error
as the interval varies to control the excess in
\S\ref{sec:cutpeak}.}

\begin{thm}\label{th:cutmodulus}
There is a constant $C>0$ such that
\begin{equation}\label{eq:cutmodulus}
              \delta(A_0,A_0;h)\le C h\qquad(h>0).
\end{equation}
Consequently, for all real $t,u$ and $h\ge0$,
\begin{equation}\label{eq:cutmodulusall}
 \operatorname{exc}(A_t,A_u)\le \delta(A_t,A_u;h)
            \le\operatorname{exc}(A_t,A_u)+C e^{-t}h.
\end{equation}
\end{thm}

\begin{proof}
Fix a short interval $I=(-c,c]$ of
\S\ref{sec:cutlocal} and put
$E=J_*(y)=N(0,0,\gamma/16)(y)$. We use
a point $y$ and the divisors $D(U)$ as
at the end of \S\ref{sec:cutvisible}.
For each rational subinterval $U\subseteq I$
of positive length let $m_U$ be its
midpoint and put
\[
               P_U=A_0+_{\rm pr} y A_{-m_U}.
\]
There are only countably many such intervals. Impose at the
same point the requirements for their levels at rational $h>0$
specified below, and those of \S\ref{sec:cutdrift} for the generator.
In particular $p(P_U)=p\ge b+\gamma/2$
for all these intervals.
By \eqref{eq:cutvisibleder} and
\eqref{eq:cutarithmeet},
\begin{equation}\label{eq:cutmodulusanchor}
       \lim_{h\downarrow0}
              \frac{T_{4h D(I)}(E)}{4h|I|}=1 ,
\end{equation}
since the infinitesimal rank of $P_y(0,0)$
is strictly below $b+\gamma/16$ almost surely.

Take a positive rational $h$, small enough
that $T_{4h D(I)}(E)\ge2h|I|$. Partition
$I$ into finitely many rational intervals
$U$ of positive length such that
\[
       \operatorname{dist}(A_s,A_{m_U})<h
                                  \qquad(s\in\overline U).
\]
Write $D_U=4h D(U)$ and $d_U=4h|U|$.
The proof of Theorem~\ref{th:cutarithcopy}
gives, for some fixed $L$,
\[
 d_{D_U}(A_0,y A_{-m_U})
     \le \frac1{|U|}\int_U
           \operatorname{dist}(A_{-s},A_{-m_U})\,ds +4Lh
     \le (1+4L)h .
\]
Indeed use $A_0$ and $A_{-m_U}$ as the two expressions in
\eqref{eq:cutarithpre}, with depth parameter $4h$, and pass to
the limit as in Theorem~\ref{th:cutarithcopy}. All parameters are
rational. The coefficient $L=L_{A_0}$ in \eqref{eq:cutarithuniform}
depends only on $A_0$, so it is independent of $U$ and $m_U$.
The distance on the orbit depends only on
the difference of the parameters and is
even in that difference. Thus
\begin{equation}\label{eq:cutmodulusupper}
         \ell_{D_U}(P_U)/d_U\le b+C_0 h,
                 \qquad C_0=(1+4L)/2 ,
\end{equation}
by \eqref{eq:divdist}.

Write $z=\delta(A_0,A_0;h)$, so
$z\le p-b$ by \eqref{eq:cutdrift} and
the saturation rank. If $z\le 2h$ we
are done for this $h$. Otherwise take
\[
                    a=b+z/2<p,\qquad R_U=J(P_U,a).
\]
The levels to be included at the beginning
use only rational $h$ and the already
defined function $\delta$.

For almost every $v$ with offset
$s\in\overline U$, we have
\begin{align*}
    \sigma_{P_U}(v,w_y(v)h)
       &=b+\delta(A_0,A_{s-m_U};h)\\
       &\ge b+z-\operatorname{exc}(A_{s-m_U},A_0)>a.
\end{align*}
Here we used \eqref{eq:cutdriftcont} and
our mesh bound. Thus by
\eqref{eq:cutorderslevel}, $R_U(v)\le w_y(v)h$
on this event. In particular
\[
             |E[\overline U]\wedge R_U|
               \le h\int_{\Omega_y(\overline U)}w_y(v)\,d\nu(v)
               =h|U|
\]
by \eqref{eq:cutprofilemeasure} with the
graph coordinate $\sigma=-s$.
Use \eqref{eq:cutvisibleloc},
\eqref{eq:cutvisiblemeet} and \eqref{eq:cutvisiblecap} to get
\begin{align*}
    T_{D_U}(E)+T_{D_U}(R_U)
      &= T_{D_U}(E[\overline U])+T_{D_U}(R_U)\\
      &\le d_U+h|U|.
\end{align*}
In the infinitesimal law for $D_U$ the
rank of the sum is at least $b$, since
the two operands have that rank.
Therefore \eqref{eq:cutvisiblelower} and
\eqref{eq:cutmodulusupper} give
\[
       d_U C_0 h\ge
            \frac z2\big(d_U-T_{D_U}(R_U)\big)
           \ge \frac z2\big(T_{D_U}(E)-h|U|\big).
\]

Summing over the partition gives
$\sum_U d_U=4h|I|$ and
$\sum_U T_{D_U}(E)=T_{4hD(I)}(E)\ge 2h|I|$.
Therefore
\[
                  4 C_0 h^2 |I|\ge \tfrac12 z h |I|.
\]
This proves \eqref{eq:cutmodulus} for all
sufficiently small rational $h$ with
$C=\max(2,8 C_0)$. Use right continuity
and then boundedness, increasing $C$ for
larger depths. For the last assertion use \eqref{eq:cutdriftzero},
\eqref{eq:cutdriftcont} and \eqref{eq:cutdrifttr} to write
\[
 0\le\delta(A_t,A_u;h)-\operatorname{exc}(A_t,A_u)
 \le\delta(A_t,A_t;h)=\delta(A_0,A_0;e^{-t}h).
\]
This proves \eqref{eq:cutmodulusall}.
\end{proof}

The infinitesimal comparison alone would not give the rate in
\eqref{eq:cutmodulusupper}. Retaining the coefficient $L$ in the
positive-depth bound gives more precisely
\[
                 \limsup_{h\downarrow0}\frac{\delta(A_0,A_0;h)}{h}
                     \le 2L .
\]
Take mesh error $<h^2$, $D_U=2h D(U)$
and, for $z>h^2$, set $a=b+z-h^2$.
This is still strictly below $p$. Its level
at offsets in $\overline U$ is bounded by
$w_y(v)h$ by the same argument.
Now the upper bound on the excess in
\eqref{eq:cutmodulusupper} becomes $Lh+h^2/2$.
Consequently
\[
      (z-h^2)\left(\frac{T_{2hD(I)}(E)}{|I|}-h\right)
                          \le 2h\left(Lh+h^2/2\right).
\]
The second factor on the left is asymptotic
to $h$ by \eqref{eq:cutmodulusanchor}.
Thus the asserted bound follows on rational
depths, including the trivial case $z\le h^2$,
and then at arbitrary depths by monotonicity
and approximation from above.

\section{Mixed ranks at a point of the numerical representation}
\label{sec:cutmixed}

\sectionopening{In this section, we strengthen the construction
of Proposition~\ref{prop:cutbottom}. Proposition~\ref{prop:cutmixed}
gives the product ranks and the distributive identity needed for
the argument with two flags in \S\ref{sec:cutisolate}.}

\begin{prop}\label{prop:cutmixed}
For a prescribed countable family in
Proposition~\ref{prop:cutbottom}, its
comparisons $\rho$ can be taken to have
the following additional properties.
\begin{enumerate}
\item Ranks of finite expressions in the
$\rho X$, using the finite scalar
operations, are invariant under a common
site permutation on the spaces $X$.
\item Suppose $N$ in arity $k$ is made by
sums and intersections of finitely many
$\rho X$, $X\in\mathcal A_0$. For a prescribed
scalar presentation $P=(Y,f)$ on sites
disjoint from those of all the $X$, write
$I(P)=f\rho Y$. Then
\begin{equation}\label{eq:cutmixed}
           r(N\cap I(P)^k)=r(N)\,r(I(P)).
\end{equation}
In particular this holds for the scalar
spaces $\rho U,\rho V$ and their sum
when $U,V,U+_{\rm pr}V$ are among these
presentations. In that case
\begin{equation}\label{eq:cutmixeddis}
   N\cap(\rho U+\rho V)^k
          =(N\cap(\rho U)^k)+(N\cap(\rho V)^k).
\end{equation}
\end{enumerate}
The presentations in the second assertion can
also vary in continuous families with fixed
matrix on a separable parameter space,
using common supports for the stated
disjointness.
\end{prop}

\subsection{Controlling every subinterval of a selected pair}\label{sec:r29_subpairs}
\sectionopening{In this subsection, we strengthen Lemma~\ref{lem:cutbottom}
to obtain \eqref{eq:cutmixedsub} uniformly over all subintervals
of each selected finite pair.}

We can choose the finite pairs $x=x_n$ in
Lemma~\ref{lem:cutbottom} so that for each prescribed scalar
presentation $P$,
\begin{equation}\label{eq:cutmixedsub}
    \big|L_w(P)-s_P(v)|w|\big|\le\epsilon_n |x|
       \qquad\text{for every subinterval }w\text{ of }x,
\end{equation}
where $\epsilon_n\to0$ for each fixed $P$.
For calculating $L_w(P)$ we use independent
sites as usual.

Indeed, for $0\le q<p(P)$ and $D_q=J(P,q)$,
the proof of \eqref{eq:cutwordsupper}
and \eqref{eq:cutwordslower} gives
\begin{equation}\label{eq:cutmixedtwo}
   -C(x,D_q)\le L_w(P)-q|w|\le d(x,D_q).
\end{equation}
To see this, with $p=p(P)$, write
\[
       L_w(P)-q|w|=(p-q)\left(|w|-\int f_w\right)
                              +\int f_w(\sigma_P-q)
\]
in the representation of \S\ref{sec:cutdis}.
The first term lies between zero and $|w|-\int f_w$.
In the second term $\sigma_P-q$ lies in $[-1,0)$ on
$E_{D_q}$ and in $[0,1]$ elsewhere. Thus the lower bound is
$-\int_{E_{D_q}} f_w=-C(w,D_q)$ and the upper bound is
$|w|-\int_{E_{D_q}} f_w=d(w,D_q)$.
Now apply \eqref{eq:cutwordssub}.

For the deterministic class $D$ selected
in Lemma~\ref{lem:cutbottom}, we have
$C(D,D_q)=0$ at each chosen $0<q<s_P(v)$ and $d(D,D_q)=0$
at each chosen $s_P(v)<q<p(P)$. Write $D=[x_j]_{\mathcal U}$
with $x_j$ finite pairs. Apply
\eqref{eq:cutmixedtwo} with $x=D$ to
every sequence of subintervals $w_j$
of the $x_j$. Such a sequence is allowed
since $|w_j|\le |x_j|$. Using also the
endpoint bounds $0\le L_w(P)\le p|w|$,
we obtain
\[
  \lim_{\mathcal U}\big|L_{w_j}(P)-s_P(v)|w_j|\big|
                                       \le\epsilon |D|
\]
for the defining ultrafilter $\mathcal U$.
Here $P$ is fixed. Hence on a set of
indices belonging to $\mathcal U$ the
error is at most $2\epsilon |x_j|$ for
every choice of subinterval. Otherwise
choose a violating subinterval on the
set of failure and a zero subinterval
elsewhere, contradicting the inequality
since $|D|>0$. Intersect these sets for the finitely many
presentations at this step, together with the condition
$|x_j|>|D|/2$, and only then select the finite representative.
This gives \eqref{eq:cutmixedsub} without interchanging ultralimits
in two families of pairs. For higher arity use
\eqref{eq:cutorderspack} as in Lemma~\ref{lem:cutbottom}.

\subsection{The length estimate in several coordinates}\label{sec:r29_coordinates}
\sectionopening{In this subsection, we first prove \eqref{eq:cutmixedlower}
by projecting to one coordinate. Two applications give opposite
bounds on the length of the intersection used in
Proposition~\ref{prop:cutmixed}.}

Fix $x=[C,B]$ as above. For
\[
                      C^k\le T\le R\le B^k
\]
in the presentation calculus on sites off
$P$, put $s=s_P(v)$. We claim that
\begin{equation}\label{eq:cutmixedlower}
          l(RP\mid T)\ge s\,l(R\mid T)-k\epsilon_n r_x |x|.
\end{equation}
Here and below we realize the finite
presentations on sites avoiding also the
auxiliary section system in use. In arity
one this follows from \eqref{eq:cutmixedsub}
for $[T,R]$, multiplying by $r_x$.

For a first-coordinate projection $\pi$,
write $R^0$ for $R\cap\ker\pi$ with the
zero coordinate removed, and similarly
for other presentations. Then
\[
    C\le\pi T\le\pi R\le B,\qquad
    C^{k-1}\le T^0\le R^0\le B^{k-1}.
\]
In particular all the displayed
saturations are equal within each chain.
We have
\[
       l(R\mid T)=l(\pi R\mid\pi T)+l(R^0\mid T^0)
\]
by \eqref{eq:cutpresentexact}, subtracting
the heights of nested presentations.
On the other hand,
\[
       l(RP\mid T)\ge
             l((\pi R)P\mid\pi T)+l(R^0P\mid T^0).
\]
Indeed use $H(T)-H(T+RP)$ and split
both heights by $\pi$. The projection of
the sum is $\pi T+(\pi R)P$, since taking
the product commutes with projection to the first coordinate.
Its kernel contains $T^0+R^0P$
as $R^0P$ maps to zero. Both kernel
presentations have the saturation of
$C^{k-1}$, so the height of the larger
one is at most that of the smaller.
This proves the inequality. Apply the
scalar bound and induction in $k$ to
obtain \eqref{eq:cutmixedlower}.

Put $F_P=C^k+(BP)^k$. From the product
laws and $P$ below the scalar unit,
\[
                  C^k+RP\le R\cap F_P .
\]
Applying \eqref{eq:cutmixedlower} first
to $[C^k,R]$ and then to $[R,B^k]$
gives the two sides of the following estimate.
\begin{align*}
  s\,l(R\mid C^k)-k\epsilon_n r_x|x|
     &\le l(C^k+RP\mid C^k)\le l(R\cap F_P\mid C^k)\\
     &=k r_x L_x(P)-l((BP)^k\mid R)\\
     &\le s\,l(R\mid C^k)+2k\epsilon_n r_x|x|.
\end{align*}
The equality uses modularity of height
for $R,F_P$ and $F_P+R=(BP)^k+R$.
The final inequality uses
\eqref{eq:cutmixedsub} at $x$ itself and
$l(B^k\mid R)+l(R\mid C^k)=k r_x|x|$.
Thus the two presentations in the inclusion
have lengths over $C^k$ agreeing up to
$3k\epsilon_n r_x|x|$.

\subsection{Passage to the section quotients}\label{sec:r29_sections}
\sectionopening{In this subsection, we prove Proposition~\ref{prop:cutmixed}
by first choosing a finite pair and then increasing the width in
the auxiliary section system.}

\begin{proof}[Proof of Proposition~\ref{prop:cutmixed}]
Repeat Proposition~\ref{prop:cutbottom}
with the strengthened choices of $x$.
For the first assertion take a finite family of expressions $X$
and their images under $g$. Choose the auxiliary sites and the
placement of $x$ off both families of supports. There
is a permutation agreeing with $g$ on the
first supports and fixing these auxiliary
sites and the support of $x$ pointwise.
Indeed the prescribed bijection on
countable sets extends by a bijection
of the complements. By equivariance of
sections this induces an automorphism on
the section quotient carrying all
$R_l(X)$ to the corresponding $R_l(gX)$.
Apply it to any finite expression. This proves
the rank identity on passage to the limit
for finite expressions. The extension by
rank continuity holds for arbitrary $X$.

For the second assertion use finite
expressions first. With $x$ fixed, use
the quotient $D_*/D$ of the proof of
Proposition~\ref{prop:cutbottom}, with
$d_l\to r_x|x|$. A presentation $R$
between $C^k$ and $B^k$ gives the space
\[
                   [R]_l=\Gamma_l^\tau(R)/D^k
\]
in this quotient. Its normalized rank
tends to $l(R\mid C^k)/(r_x|x|)$, since the
saturations agree. It respects intersections
exactly, and finite sums up to a rank
difference tending to zero, by the
asymptotic exactness proved in
Lemma~\ref{lem:cutblocksfull}.

In particular $N$ is represented up to this
error by $[R]_l$ where we replace each
$\rho X$ in its construction by $C^k+BX$
and perform the indicated sums and
intersections of presentations. Here $R$
may depend on $x$. Similarly $I(P)^k$ is
represented up to vanishing error by
$[F_P]_l$, by the argument of
\eqref{eq:cutbottomsection}. Every comparison
at fixed $x$ involves only finitely many
such terms. Thus the spaces for $N\cap I(P)^k$
are asymptotic to $[R\cap F_P]_l$. By the
preceding length bounds their limiting
normalized rank differs from $s$ times
that for $[R]_l$ by at most $2k\epsilon_n$.
They can equally be replaced by
$[C^k+RP]_l$, with an additional limiting
error at most $3k\epsilon_n$ in distance.

In forming the ultralimit, first fix the finite family of
expressions and the index $n$. Choose $x=x_n$ and the auxiliary
sites as in Proposition~\ref{prop:cutbottom}. Only then choose
$l$ so large that all approximations to the limiting ranks for
this family have error at most $1/n$. Thus for fixed $k$ the
errors $2k\epsilon_n$ and $3k\epsilon_n$ also vanish in the
ultralimit, and we obtain \eqref{eq:cutmixed}, since
$s=r(I(P))$.
For \eqref{eq:cutmixeddis} use
\[
        C^k+R(U+_{\rm pr}V)
                     =(C^k+RU)+(C^k+RV).
\]
The spaces after passing to sections and
taking the quotient thus obey the asserted
sum rule in the limit. This argument
avoids assuming distributivity for
arbitrary subspaces.

For arbitrary $X$ in the construction
of $N$ approximate by finite expressions
on sites off those of the finitely many
other presentations in question. As in
Proposition~\ref{prop:cutbottom}, permuting
extra sites away while fixing a support
of $X$ preserves the approximation.
Take limits in the asserted identities.
For continuous families first use a countable dense set and then
continuity of the finite operations and of $\rho$. For sums use
dense parameters for both summands and include their sums. This proves
the proposition.
\end{proof}

In particular in the situation of
\eqref{eq:cutmixeddis}, the analogous
rank equality for $\rho U\cap\rho V$
in \eqref{eq:cutmixed} follows by
modularity, even when this intersection
is larger than $\rho(U\cap V)$.

\section{Separating a translated comparison from a constant copy}
\label{sec:cutisolate}

\sectionopening{In this section, we compare a translate with a
constant copy at a generic point $y$. Theorem~\ref{th:cutisolate}
detects coincidence by finitely many inequalities at depth zero,
uniformly in the two real translations. We use this finite set of
parameters to form the product in \S\ref{sec:cutpeak}.}

\begin{thm}\label{th:cutisolate}
Given $r>0$ there is a finite set
$U\subset\R$ containing zero and a number
$\eta>0$ such that the following holds
for generic $y$. In a common representation
as in \S\ref{sec:cutposition}, at almost
every $v$, simultaneously for all
$z,z'\in\R$,
\begin{equation}\label{eq:cutisolate}
 \left.
 \begin{array}{c}
    s_{P_y(u+z,u+z')}(v)<b+\eta\\
                       \text{for all }u\in U
 \end{array}
 \right\}
 \ \Longrightarrow\
 \begin{array}{c}
       v\text{ is a point of coincidence},\\
                        |s_y(v)-(z-z')|<r .
 \end{array}
\end{equation}
The countable family defining the representation is to include
the presentations used in the proof.
\end{thm}

\subsection{Two maps at one point}\label{sec:r29_maps}
\sectionopening{In this subsection, we specify the two maps to be compared
in Theorem~\ref{th:cutisolate} and choose their common domain
before varying $z,z'$.}

Use $S=[-c,c]$ with $2c<r/2$, $J$, $m>0$,
$B_k=K_k(J)$ as in \S\ref{sec:cutoverlap}.
For a comparison $\rho$ of
Proposition~\ref{prop:cutmixed} at $v$ define
\[
            \psi_z X=\rho(X_z),\qquad
            \chi_{z'}X=\rho\big(y(X_{z'})\big)
                              \quad(X\in\mathcal E_y)
\]
with the first map also used on $\mathcal A_0$.
Both maps preserve ranks and order and
agree on constants in the domain. The
second preserves the finite scalar
operations and distances.

Impose that $\mathcal E_y$ contain all
the $B_k$. To distinguish the maps it suffices to use
$Y=A_u$ with $u\in\Q$. Choose in advance chains in
Theorem~\ref{th:cutlayerchain} for every finite family of
such expressions and
every positive rational tolerance. Include
all their $K_k$ and all $\Gamma_k(A_u)$
in $\mathcal E_y$. This suffices also
for the translates, by stability of that
domain. Use in Proposition~\ref{prop:cutmixed}
the continuous families $A_t,y A_{t'}$
and their sum presentations for all real
$t,t'$. The additional presentations needed below for a
fixed width and for one approximating expression likewise
belong to countably many continuous families. We take
their union before taking the numerical
representation. All statements below
refer to points outside the resulting
single null set.

\subsection{The large-width limit}\label{sec:r29_wide}
\sectionopening{In this subsection, we prove \eqref{eq:cutisolatewide} for
each pair of translates separately. The finite family
distinguishing the maps here may depend on that pair.}

We claim that unless $v$ has an offset
within distance strictly less than $r$
of $z-z'$,
\begin{equation}\label{eq:cutisolatewide}
   c(\psi_z B_k\cap\chi_{z'} B_k)\longrightarrow 2m.
\end{equation}
Indeed for any $s,s'\in S$ we must have
\[
          \psi_z A_{u-s}\ne\chi_{z'} A_{u-s'}
                              \quad\text{for some }u\in\Q.
\]
Otherwise continuity extends the equality to every real $u$.
Setting $t=u-s+z$ gives
\[
  \rho A_t=\rho\big(y A_{t-(z-z'-s+s')}\big).
\]
Since $|s-s'|\le 2c<r/2$, this gives an offset in the excluded
interval. For each $u$ the directed excess is continuous in
$(s,s')$ and is positive at any pair where these equal-rank
spaces differ. By compactness of $S\times S$ finitely many
rational $u$ suffice, and the sum of the corresponding excesses
has a positive minimum $\delta_0$.

We apply the flag argument of Lemma~\ref{lem:r27_flags}.
For one such $Y=A_u$ of rank $b$ use $G_k=\rho\Gamma_k(Y)$
and $\Delta_k$ of \S\ref{sec:cutenough}.
The proof of \eqref{eq:cutenough} still
applies when $N$ is any finite sum and
intersection expression in $\rho X$ with
the $X$ supported on $S_0$. In the sorting
argument $r(G_{k,i}\cap N)$ is independent
of the copy by the common permutation
assertion of Proposition~\ref{prop:cutmixed},
since the permutations fix $S_0$ and
sections are equivariant. The bounds on
the sorted section ranks and asymptotic
equalities use only exactness on constants
and ordinary section ranks. The same
permutation assertion applies to the
sorted spaces formed from fresh copies of $Y$.
Thus the argument, including its uniform
lower bound for bounded codimension,
uses no other invariance in the target.

For either map $\xi=\psi_z,\chi_{z'}$,
the bound $\Delta_k(\xi K_k(F))\le0$
in \eqref{eq:cutenoughdef} follows as
there from contraction of excess,
since $\xi\Gamma_k(Y)=G_k$. Then the
defects tend to zero also on finite sums
and intersections of the two families
of flags by submodularity. For
\eqref{eq:cutenoughlayer} we need the image
of $K_k(F)+(Y_{-s})^k$ to be the sum of
the images. This holds for $\chi_{z'}$ by
exactness and for $\psi_z$ by inclusion
and equality of ranks using
\eqref{eq:cutmixed}. For the intersection
in the first argument of that estimate,
the defect bound is unchanged. Thus
\eqref{eq:cutenoughlayer} holds for both maps.

Given $\epsilon>0$ choose one of the
prescribed chains for this finite family with total errors
at most $\epsilon$.
In \eqref{eq:cutoverlapflags} take
\[
    N_i=\psi_z K_k(J_i),\quad M_j=\chi_{z'} K_k(J_j),
    \quad X_i=\psi_z(Y_{-s_i}),\quad
    Z_j=\chi_{z'}(Y_{-s_j}).
\]
All the rank and distribution rules with
the repeated $X_i,Z_j$ and the two flags
used to prove that inequality hold by
\eqref{eq:cutmixed} and \eqref{eq:cutmixeddis}.
Indeed the spaces defining the flags are supported on $S_0$
and the scalar spaces are supported off $S_0$. In particular the sum
and intersection of these two scalar
spaces have the required product ranks
against both $D_{ij}$ and $C_{ij}$.
The remaining calculations in that
inequality are identities or inequalities
of ranks in one module. Summing over
the finite family gives
\[
     \delta_0\, c(\psi_z B_k+\chi_{z'} B_k)
                                \le 2\epsilon+o(1)
\]
as $k\to\infty$ with this chain fixed.
Let $\epsilon$ decrease to zero and use
modularity as in \S\ref{sec:cutoverlap}.
This proves \eqref{eq:cutisolatewide}.

\subsection{One width independent of the comparison}\label{sec:r29_width}
\sectionopening{In this subsection, we prove \eqref{eq:cutisolatewidth}
with one width for all the translates. The estimate uses
the same summable error as Theorem~\ref{th:cutfixed}.}

For every $\epsilon>0$ we can fix
$w_0\ge m$ such that
\begin{equation}\label{eq:cutisolatewidth}
 c(\psi_z B_k\cap\chi_{z'} B_k)
    \le c(\psi_z B_{w_0}\cap\chi_{z'} B_{w_0})+\epsilon
                                   \qquad(k\ge w_0)
\end{equation}
for all $z,z'$. Here $y$ is subject
to additional generic requirements.

Keep all data of \S\ref{sec:cutblocks}
except that we use the spaces
\[
 a_i=g_i A_0,\qquad
 b_i=
 \begin{cases}
      g_i A_z & (i\in I_1),\\
      g_i y A_{z'} & (i\in I_2).
 \end{cases}
\]
Use the same fixed permutations for
all real parameters. Impose the domain
conditions on $y$ for all these permuted
generators and for all the constants
$\Gamma_k(a_S)$ in that section, over
the countably many choices of sizes and
widths. They suffice since the domain
is closed and the generators vary
continuously. Then the space $W_k(K)$ of \eqref{eq:cutblocksword}
formed with these $a_i,b_i$ satisfies
\begin{equation}\label{eq:cutisolatevan}
       \operatorname{exc}(\rho W_k(K),
               \psi_z B_k\cap\chi_{z'} B_k)
                       \le 2m\,\mathcal B(q_-,j,K).
\end{equation}
In fact enlarge to one block at a time.
The enlarged space in the first block
is the translate by $z$ of the one-block
space for parameter zero. In the second
it is the evaluation by $y$ of that
one-block space translated by $z'$,
since $y$ fixes the indicated constant
section spaces and preserves the finite
operations in its domain. The proof of
Lemma~\ref{lem:cutblocksvanish} before
specializing gives ordinary excess over
$B_k$ at most $m\,\mathcal B(q_-,j,K)$
for each of the two one-block spaces
at zero. Apply the two maps respectively
and add.

For the leading coordinate estimate use
the presentation $F$ of
\S\ref{sec:cutblocks} formed by adding
$T_k(w)$ and the individual summands of
$W_k(K)$. Fix $z,z'$ and $y$. Now choose a finite pair $x$
on disjoint sites and the auxiliary section system. Only then
choose a further generic point $\widetilde y$ for
Lemma~\ref{lem:cutblocksfull}. Require its domain to contain
the $a_i$, all $b_i$ in the second block and the constants
$D,D_*,D_T$ at every auxiliary width $l$. Thus $\widetilde y$
may depend on $x$ but can be held fixed as $l\to\infty$.
In the first block the two requirements
for $P_i=b_i+_{\rm pr}\widetilde y a_i$
follow from Corollary~\ref{cor:cuttestfixed}
and the same limiting argument at $q_+$
as before. In the second block $b_i$ is
constant, and
\[
       \operatorname{dist}(b_i,\widetilde y a_i)
                   =\operatorname{dist}(b_i,a_i)\ge\gamma
\]
by the generator gap and isometry on the
chosen domain. So $p(P_i)\ge b+\gamma/2$.
Also $P_i$ is an ordinary sum of constants,
so $J(P_i,q_+)=0$. The only use of the
saturation rank in
Lemma~\ref{lem:cutblocksfull} is that it is
strictly above $q_+$ in \eqref{eq:cutwordslower}.
The proof therefore applies with these spaces.
In detail, $D_T$ still uses the
actual $b_T$, and $\widetilde y$ fixes
$D_T$ whether or not $b_T$ itself is
constant. It takes $a_S^l\cap D_T$ to
$(\widetilde y a_S)^l\cap D_T$ as required.

Lemma~\ref{lem:r27_truncate} and the passage to leading
coordinates require only disjoint supports for distinct indices,
regularity of the spaces and the same filtration steps of the $a_i$.
Thus the same numerical bound
\[
        L_x(F)\ge\big(k-(k-w)(\theta+\theta')\big)|x|
\]
holds before making a specialization,
with $\theta,\theta'$ as in
Theorem~\ref{th:cutblockslead}. Both
$\widetilde y$ and the auxiliary sites
can be chosen after $x$.

For the present comparison we can pass
this bound directly to the $x_n$ in
Lemma~\ref{lem:cutbottom}. The family must
include $F$ with its actual addition
matrix on the product of the summands.
Its domain is a finite expression from
$\mathcal A_0$, since the section spaces
are constants. Thus in the target the sum
of the individual images has rank at least
$k-(k-w)(\theta+\theta')$ and is contained
in $\rho T_k(w)+\rho W_k(K)$ by order.
This proves \eqref{eq:cutblockslead} in
the required form. Use countably many
rational parameters $z,z'$ and all the
integer sizes and widths in
\S\ref{sec:cutfixed}, then continuity of
the finite operations and of both maps
in $z,z'$. These are all the additional
presentations needed for this estimate.

Combining with \eqref{eq:cutisolatevan},
the estimate \eqref{eq:cutfixedtail} now
holds with the same summable $f_i$ and
with $\psi_z B_k\cap\chi_{z'} B_k$ in
place of $N_k(v)$. The padding argument
works for both maps since each preserves
order, sends spaces extended by zeros into the
corresponding padded spaces, and fixes
the coordinate condition under
specialization. Choose the same tail
cutoff as in Theorem~\ref{th:cutfixed}.
This proves \eqref{eq:cutisolatewidth}.

\subsection{A finite set of translation parameters}\label{sec:r29_finite}
\sectionopening{In this subsection, we complete the proof of
Theorem~\ref{th:cutisolate} by approximating $B_{w_0}$ once.
Its approximating expression determines both $U$ and $\eta$.}

\begin{proof}[Proof of Theorem~\ref{th:cutisolate}]
Use \eqref{eq:cutisolatewidth} with
$\epsilon=m/2$. Unless the required offset
exists, \eqref{eq:cutisolatewide} then
implies
\[
           c(\psi_z B_{w_0}\cap\chi_{z'} B_{w_0})\ge 3m/2,
  \qquad
       \operatorname{dist}(\psi_z B_{w_0},\chi_{z'} B_{w_0})\ge m
\]
since the individual codimensions are $m$.
The width $w_0$ depends only on $J$ and the generator estimates.
Before choosing $y$, fix a finite expression $K$ at distance
$<m/8$ from $B_{w_0}$. Commute all permutations through the finite
operations so that they act on the generators themselves. Require
that $\mathcal E_y$ contain these generators and all intermediate
values. By contraction the two approximation errors sum to less
than $m/4$, so
\begin{equation}\label{eq:cutisolateapart}
                  \operatorname{dist}(\psi_z K,\chi_{z'} K)>3m/4.
\end{equation}

Let $u_1,\ldots,u_n$ be the parameters of the nonconstant
generators in $K$, counted with multiplicity. We have
\begin{equation}\label{eq:cutisolatelist}
      \operatorname{dist}(\psi_z K,\chi_{z'} K)
          \le 2\sum_{i=1}^n
                  \big(s_{P_y(u_i+z,u_i+z')}(v)-b\big).
\end{equation}
Use \eqref{eq:cuttestexpr} with expression
$K_z$ and $s=z-z'$, for the pairs $x_j$
of Lemma~\ref{lem:cutbottom}. If necessary
move all generators off $S_0$ simultaneously,
using permutation invariance of lengths
and equivariance of translation and $y$.
The permutation can be fixed before $y$
and the moved generators and subexpressions can be included
in $\mathcal E_y$. Divide by $|x_j|$ and apply
\eqref{eq:cutbottom} to the presentation of the sum of
$K_z,y(K_{z'})$ and to the corresponding sums of generators.
For two spaces of rank $b$ the distance is twice the rank of
their sum minus $2b$. The analogous identity with $r(K)$ holds
on the left. This gives \eqref{eq:cutisolatelist} first for rational
parameters, then for all $z,z'$ by continuity in both variables.

Take $U=\{0,u_1,\ldots,u_n\}$ and
$\eta=m/(8(n+1))$. If the hypotheses of \eqref{eq:cutisolate}
hold, the right side of \eqref{eq:cutisolatelist} is at most
$2n\eta\le m/4$, contradicting
\eqref{eq:cutisolateapart} in the absence
of the desired offset. This proves
\eqref{eq:cutisolate}, including the
stated uniform quantifiers.
\end{proof}

\section{An isolated product and the functions it detects}
\label{sec:cutpeak}

\sectionopening{In this section, we use the isolation construction
of \emph{constantterm} to replace the finitely many comparisons
of Theorem~\ref{th:cutisolate} by a single scalar space $B$.
Proposition~\ref{prop:cutpeak} and Lemma~\ref{lem:cutpeakbump}
give functions supported near zero. We realize their integrals
by presentations of arbitrarily small height in
\eqref{eq:cutpeaklowarea}.}

\subsection{The product}\label{sec:r29_product}
\sectionopening{In this subsection, we estimate the order of the product by
two different inequalities. At depth zero \eqref{eq:cutpeakletter}
detects each factor. At positive depth \eqref{eq:cutpeakupper}
gives the linear bound \eqref{eq:cutpeakdiag}.}

Take $U,\eta$ from Theorem~\ref{th:cutisolate}
for $r=1$ and put $n=|U|\ge1$. Choose
permutations $g_u$ fixing $S_0$ pointwise,
taking the common support of the $A_t$
to pairwise disjoint sets off $S_0$.
Use
\begin{equation}\label{eq:cutpeakprod}
        B=\bigcap_{u\in U} g_u A_u,\qquad
        \beta=r(B)=b^n,\qquad \gamma_B=1-\beta.
\end{equation}
Here $0<b<1$ by nonconstancy and fixed
rank. There is a fixed $C_0>0$ such that
\begin{equation}\label{eq:cutpeakheight}
                  H(B_z)\le C_0 e^z\qquad (z\in\R).
\end{equation}
Indeed $B_z$ is the intersection of the
$g_u A_{u+z}$, so take the sum of their
height bounds by submodularity and
nonnegativity. The common bound on
$e^{-t}H(A_t)$ was used in
\S\ref{sec:cutspread}.

The orbit of $B$ is injective. In fact
\[
          \operatorname{exc}(B_z,B_{z'})
                        \ge b^{n-1}\operatorname{exc}(A_z,A_{z'}).
\]
Indeed $0\in U$. Replacing $B_{z'}$ by the larger space
$g_0 A_{z'}$ can only decrease the excess. Independence of the
remaining $n-1$ factors then gives the right side. We use the
same argument below for each factor after comparison.

For generic $y$ put
\[
                   P^B_y(z,z')=B_z+_{\rm pr} y B_{z'}.
\]
Take one representation including the
comparisons of \S\ref{sec:cutisolate},
the scalar expressions here and the
finite operations below, with real
parameters imposed by continuity.
For almost every $v$ we have for all
$z,z'\in\R$ and $u\in U$,
\begin{equation}\label{eq:cutpeakletter}
 s_{P^B_y(z,z')}(v)-\beta
       \ge b^{n-1}\big(s_{P_y(u+z,u+z')}(v)-b\big).
\end{equation}
Indeed write $X=g_u A_{u+z}$,
$Y=g_u y A_{u+z'}$ and $R$ for the product
of the other $n-1$ factors of $B_z$,
using the full space when $n=1$.
Require the domain of linearity of $y$ to contain all the
permuted generators at rational times. It then contains the
real translates and the products used here by \S\ref{sec:cutgeneric}. Then
$B_z=R\cap X$ and $y B_{z'}\subseteq Y$.
In the comparison
$\rho B_z=\rho R\cap\rho X$, by inclusion
and equality of ranks from
Proposition~\ref{prop:cutmixed}.
For the threefold intersection that proposition gives
\[
      r(\rho R\cap\rho X\cap\rho Y)
                  =b^{n-1} r(\rho X\cap\rho Y)
\]
because $R$ has support disjoint from $X,Y$. More explicitly,
apply \eqref{eq:cutmixed} to each of $\rho X,\rho Y$ and their
sum with $N=\rho R$. Subtract the rank for the sum from the
sum of the two ranks using \eqref{eq:cutmixeddis}.
Since $\rho(yB_{z'})\subseteq\rho Y$, it follows that
\[
 \operatorname{exc}(\rho B_z,\rho(yB_{z'}))
 \ge b^{n-1}\big(b-r(\rho X\cap\rho Y)\big).
\]
Permutation invariance of the sum ranks and realization at
depth zero give \eqref{eq:cutpeakletter}.

At every depth we have the complementary inequality
\begin{equation}\label{eq:cutpeakupper}
    \sigma_{P^B_y(z,z')}(v,a)
            \le\prod_{u\in U}\sigma_{P_y(u+z,u+z')}(v,a)
                                  \qquad(a\ge0).
\end{equation}
In fact the presentation on the left
is below the intersection of the sum
presentations for $g_u A_{u+z}$ and
$g_u y A_{u+z'}$ over all $u\in U$.
The distribution functions respect this
order. Indeed the increment formula
\eqref{eq:cutratiosslice} is monotone for
arbitrary inclusions of presentations by
monotonicity of products, intersections and
length in its first argument. The approximation by partition
averages in Lemma~\ref{lem:r28_continuity} therefore gives
nonnegativity of the difference for ordered distribution
functions. Use right continuity and
\eqref{eq:cutordersprod} for the independent
intersection, and remove the permutations.
The proof can first be given at rational
$z,z'$ and extended by uniform continuity
in the domain spaces.

At a coincidence of offset $s$, take
$z=0,z'=-s$ and $a=w_y(v)h$ in
\eqref{eq:cutpeakupper}. The signs here
come from \eqref{eq:cutdrift}, which gives
the second space parameter $z'+s-z$.
Thus
\[
         \beta+\delta(B,B;h)
           \le\prod_{u\in U}\big(b+\delta(A_0,A_0;e^{-u}h)\big).
\]
Such points of coincidence exist by
\eqref{eq:cutprofilemeasure}. Each factor
is between $b$ and one by the rank
bounds. Subtract $b^n$, expand by
telescoping and use Theorem~\ref{th:cutmodulus}
to get
\begin{equation}\label{eq:cutpeakdiag}
          0\le\delta(B,B;h)\le C_B h,\qquad
                        C_B=C\sum_{u\in U}e^{-u}.
\end{equation}

\subsection{The agreement function}\label{sec:r29_agreement}
\sectionopening{In this subsection, we prove that the function $S$ has a unique
maximum at depth zero and that its excess over a fixed threshold
is integrable (Proposition~\ref{prop:cutpeak}).}

Put
\begin{equation}\label{eq:cutpeak}
                S(\sigma,h)=\gamma_B-\delta(B,B_{-\sigma};h)
                              \qquad(\sigma\in\R,\ h\ge0).
\end{equation}
Choose
\[
       0<\gamma_B-t_1<
       \min\left(\gamma_B,\ b^{n-1}\eta,\
                      \tfrac14\operatorname{dist}(B_1,B)\right).
\]
In particular $0<t_1<\gamma_B$. For every
constant $Q$ of rank $\beta$ in arity one,
\begin{equation}\label{eq:cutpeakcork}
                    1-r(B_z+Q)\le t_1 \qquad (z\in\R).
\end{equation}
Indeed the distance to $Q$ is independent
of $z$, so is at least half the distance
between $B_1$ and $B$. Use that both
spaces have rank $\beta$.

For generic $y$ the following hold in
the common representation, for almost
every $v$ and all the indicated parameters.
If $v$ has offset $s$, write $\sigma=-s$.
Then
\begin{equation}\label{eq:cutpeakread}
     1-\sigma_{P^B_y(z,z')}(v,w_y(v)e^z h)
                          =S(\sigma+z-z',h)
\end{equation}
by \eqref{eq:cutdrift}. At any $v$ where
\[
                   1-s_{P^B_y(z,z')}(v)>t_1
\]
the offset exists and $|\sigma+z-z'|<1$.
Indeed \eqref{eq:cutpeakletter} bounds each
$s_{P_y(u+z,u+z')}(v)-b$ by a number strictly less than
$(\gamma_B-t_1)/b^{n-1}<\eta$. Apply \eqref{eq:cutisolate}.
Thus at points without an offset the
left side before normalization, namely
$1-\sigma_{P^B_y(z,z')}(v,a)$, is at
most $t_1$ for every $a\ge0$.

\begin{prop}\label{prop:cutpeak}
The function $S$ takes values in
$[0,\gamma_B]$, is nonincreasing and
right continuous in $h$, and uniformly
continuous in $\sigma$ uniformly over $h$.
We have
\begin{align}
      S(\sigma,0)=\gamma_B
                    &\quad\Longleftrightarrow\quad\sigma=0,
                                             \label{eq:cutpeakunique}\\
      S(\sigma,0)>t_1&\quad\Longrightarrow\quad |\sigma|<1,
                                             \label{eq:cutpeakcompact}\\
      \int_{\R}\int_0^\infty (S(\sigma,h)-t_1)_+\,dh\,d\sigma
                    &\le C_0 .                 \label{eq:cutpeakmass}
\end{align}
\end{prop}
\begin{proof}
For the range and \eqref{eq:cutpeakcompact}
use one point of coincidence with the
simultaneous comparisons, and vary $z,z'$ in
\eqref{eq:cutpeakread}. At depth zero
$\delta(B,B_{-\sigma};0)$ is the ordinary
excess, vanishing only at zero by equal
ranks and injectivity. The assertions of
monotonicity and continuity follow from
Theorem~\ref{th:cutdrift} and uniform
continuity of the orbit in rank.
These imply joint measurability by rounding
depth up on dyadic grids.

For the integral put $P=P^B_y(0,0)$.
Then $p(P)\ge1-t_1$ by
\eqref{eq:cutpeakcork} with $Q=yB$.
At each measuring point,
\[
      (1-t_1-\sigma_P(v,a))_+\le p(P)-\sigma_P(v,a).
\]
The integral on $V\times(0,\infty)$ of
the right side is at most $H(P)$ by
\eqref{eq:cutdisloss}. Also $H(P)\le H(B)$
since the domain is the product of $B$
with a constant and the kernel has
nonnegative height. On the left the
integrand vanishes off the coincidence
set. Change variables to $a=w_y(v)h$ on
that set and apply \eqref{eq:cutpeakread}
and \eqref{eq:cutprofilemeasure}. This gives
exactly the left side of
\eqref{eq:cutpeakmass}, proving the estimate.
\end{proof}

\subsection{Two compactly supported functions}\label{sec:r29_compact}
\sectionopening{In this subsection, we integrate the level sets of $S$.
Lemma~\ref{lem:cutpeakbump} gives a common bound in depth and
shows how the supports shrink as the threshold increases.}

For $t>t_1$ define
\begin{equation}\label{eq:cutpeakbump}
  q_t(\sigma)=\inf\{h\ge0:S(\sigma,h)\le t\},
        \qquad
  b_t(\sigma)=\int_0^\infty(S(\sigma,h)-t)_+\,dh .
\end{equation}
Here $b_t$ is a function on the line,
unrelated to the Hecke eigenvalues of the
earlier sections.

\begin{lem}\label{lem:cutpeakbump}
Both $q_t,b_t$ are bounded functions of compact support, and
\begin{equation}\label{eq:cutpeakbumpint}
        b_t(\sigma)=\int_t^{\max(t,\gamma_B)}q_a(\sigma)\,da,
           \qquad \int_\R b_t\le C_0 .
\end{equation}
The function $q_t$ is lower semicontinuous and $b_t$ is
continuous. For fixed
$\sigma$, $q_t$ is continuous at $\sigma$
except possibly for countably many $t$.
For $t_1<t<\gamma_B$ both functions are
strictly positive at zero and have positive
integral. Their closed supports agree and
can be confined to any given neighborhood
of zero by taking $t$ sufficiently near
$\gamma_B$ from below.
\end{lem}

\begin{proof}
There is a common $H_t<\infty$ with
$S(\sigma,H_t)\le t$ for every $\sigma$.
In fact choose $\epsilon=(t-t_1)/2$ and
$\delta_1>0$ so that a change of $\sigma$
by less than $\delta_1$ changes the
function by at most $\epsilon$, uniformly
in depth.

If $S(\sigma,H)>t$, the integral
in \eqref{eq:cutpeakmass} is at least
$2\delta_1 H\epsilon$, by the rectangle
of that width and height about $\sigma$.
This proves the uniform bound.

By right continuity and monotonicity,
\[
                 h<q_t(\sigma)
                  \quad\Longleftrightarrow\quad S(\sigma,h)>t
                                       \qquad(h\ge0).
\]
Thus $q_t$ is lower semicontinuous,
also jointly in $\sigma,t$. Integrate this
equivalence over depths and higher levels
to obtain \eqref{eq:cutpeakbumpint}, using
\eqref{eq:cutpeakmass} for the bound.
The integral defining $b_t$ can be stopped
at $H_t$ and is continuous by uniform
continuity in $\sigma$. If $t_1<a<t$,
then for $\sigma'$ sufficiently close to
$\sigma$ we have $q_t(\sigma')\le q_a(\sigma)$
by the same uniform continuity. Consequently
whenever $a\mapsto q_a(\sigma)$ is continuous
at $t$, upper semicontinuity in $\sigma$
also holds at the point. A nonincreasing
real function has only countably many
discontinuities, since the open jump
intervals are disjoint.

The common positivity set is the open set
$\{S(\sigma,0)>t\}$, by right continuity
at zero. It lies in $(-1,1)$, contains
zero for $t<\gamma_B$ and has closure in
$\{S(\sigma,0)\ge t\}$. The assertions on
positivity of the integrals follow. On
the complement of a given neighborhood
in $[-1,1]$ the continuous function
$S(\cdot,0)$ is bounded strictly below
$\gamma_B$ by \eqref{eq:cutpeakunique}
and compactness. This proves the support
claim.
\end{proof}

\subsection{Identifying levels and integrated levels}\label{sec:r29_areas}
\sectionopening{In this subsection, we identify the levels of $P^B_y(z,z')$
with translated functions on the line. Formula~\eqref{eq:cutpeaklowarea}
will give the area identity in Theorem~\ref{th:cutlawwords}.}

For $t_1<t<\gamma_B$ the inequality
$1-t<p(P^B_y(z,z'))$ holds generically
by \eqref{eq:cutpeakcork}. The two functions
satisfy the following identities for
$P=P^B_y(z,z')$.
\begin{align}
 J(P,1-t)&= D(e^z\tau_{z'-z}q_t)(y),
                                             \label{eq:cutpeakidentify}\\
 \int_0^\infty(1-t-\sigma_P(v,a))_+\,da
            &=D(e^z\tau_{z'-z} b_t)(y)(v).
                                             \label{eq:cutpeakarea}
\end{align}
The second identity is almost everywhere
in the representation, and the first
is an identity of regular conditions.
As usual these statements hold at generic
$y$ for any prescribed countable family of
the parameters.

Indeed at a coincidence of offset $s$,
\eqref{eq:cutpeakread} gives
\[
         1-t-\sigma_P(v,w_y(v)e^z h)
                   =S(-s+z-z',h)-t .
\]
The strict positivity sets as functions
of $h$ give \eqref{eq:cutpeakidentify} by
\eqref{eq:cutorderslevel} and
\eqref{eq:cutprofile}. Their endpoints
are the first depths of the corresponding
closed inequalities. Integration of the
positive part gives \eqref{eq:cutpeakarea}
by a change of variables. Off the
coincidence set both expressions on
the left vanish, by the bound at zero
after \eqref{eq:cutpeakread}. Equality
of functions for the first formula gives
equality in $d_1$ by \eqref{eq:cutbands}.

In particular, fix $z,z'\in\R$ and, for
an integer $m\ge1$, put
\begin{equation}\label{eq:cutpeaklow}
    P_m=P^B_y(z-\log m,z'-\log m),\qquad
              D_0=D(e^z\tau_{z'-z} b_t)(y).
\end{equation}
Then, simultaneously for all $m$,
\begin{equation}\label{eq:cutpeaklowarea}
        m\int_0^\infty(1-t-\sigma_{P_m}(v,a))_+\,da
                           =D_0(v),\qquad
             H(P_m)\le C_0 e^z/m .
\end{equation}
The height bound uses only $B_{z-\log m}$, as in the proof of
Proposition~\ref{prop:cutpeak}. The
formula recovers a fixed condition while
the height of each equation tends to zero.
Bounding the heights of its section spaces
requires combining many independent
copies of the small equations.

\section{The order of a sum of products with shared factors}
\label{sec:cutpoly}
\sectionopening{In this section, we determine the order law of
a sum whose summands can contain the same factor. In
Theorem~\ref{th:cutpoly} one independent variable is used for each
index, with the same value at every occurrence of that index.
The resulting order statistic is used in \S\ref{sec:cutlawwords}.}

For independent scalar presentations
$P_1,\ldots,P_m$ consider
\begin{equation}\label{eq:cutpolyword}
     W_j=\sum_{\substack{S\subseteq\{1,\ldots,m\}\\ |S|=j}}
                              \prod_{i\in S}P_i
                      \qquad(0\le j\le m).
\end{equation}
Although the factors indexed by different
$i$ are independent, the summands usually
share factors. We eliminate one index at a time by replacing
its finite depths by deterministic levels.

\begin{thm}\label{th:cutpoly}
At almost every $v$ use independent
variables $Z_{P_i}$ with the distributions
of \S\ref{sec:cutorders}. For the
presentation $W_j$, the law of $Z_{W_j}$
is that of $Z_{(1)}+\cdots+Z_{(j)}$, where
$Z_{(1)}\le\cdots\le Z_{(m)}$ is the increasing
rearrangement of $Z_{P_1},\ldots,Z_{P_m}$. Use zero for the
empty sum, and infinity if fewer than $j$
variables are finite. In particular
\begin{equation}\label{eq:cutpolyp}
      p(W_j)=\Pr\left\{\sum_i \xi_i\ge j\right\},
\end{equation}
with independent Bernoulli variables
$\xi_i$ of means $p(P_i)$.
\end{thm}

\subsection{Deterministic coefficients on a common support}\label{sec:r29_coefficients}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:r29_min}
by comparing the original coefficients with independent copies
after multiplication by common factors.}

We use the sequence construction of
\S\ref{sec:cutpairs}. All formulas with
upper and lower presentations of a pair
are applied componentwise before taking
the limit of the normalized differences.

\begin{lem}\label{lem:r29_min}
Suppose that $A_1,\ldots,A_N$ are below $B$
and have its saturation, of positive rank
$r_B$, and that $D_i=[A_i,B]$ are deterministic
classes. The coefficients need not have
independent supports. Then
\begin{equation}\label{eq:cutpolymin}
       \lim_{\mathcal U}\frac{H(\sum_i A_i)-H(B)}{r_B}
                              =\left|\bigwedge_i D_i\right|,
                               \qquad N\ge1.
\end{equation}
\end{lem}
\begin{proof}
Take independent fresh copies
$[A_i',B_i']$ of the respective pairs,
off the entire original family. With
$M=B\prod_i B_i'$ compare
\[
       R_i=A_i\prod_j B_j',\qquad
       T_i=B A_i'\prod_{j\ne i} B_j' .
\]
Each has the saturation of $M$.
Both $l(R_i\mid T_i)/p(M)$ and
$l(T_i\mid R_i)/p(M)$ tend to
$d(D_i,D_i)=0$ by the calculation after
\eqref{eq:cutpairssub}, or directly from
\eqref{eq:cutpairsops} and cancellation
of common independent factors.
By the triangle inequality for $l$ and
contraction under adjoining a summand,
the same holds for $\sum R_i,\sum T_i$.
Their normalized heights relative to
$M$ therefore agree in the limit by
\eqref{eq:cutprodheightlength}.
For the first sum the height difference
divided by $p(M)$ is exactly the expression
on the left before passage to the limit,
by \eqref{eq:cutprodht}. For the second
sum it computes the meet by independent
placements. This proves \eqref{eq:cutpolymin}.
\end{proof}

\subsection{Elimination}\label{sec:r29_eliminate}
\sectionopening{In this subsection, we deduce the minimum formula
\eqref{eq:cutpoly}. The empty subset provides an integrable
upper bound throughout the induction.}

Let $A_j,B$ be such coefficients off all
the $P_i$, and let $S_j$ be subsets of
$\{1,\ldots,m\}$, allowing repetitions,
with at least one $S_j$ empty. Use
\[
                F=\sum_{j=1}^N A_j\prod_{i\in S_j}P_i .
\]
Thus $F\le B$ with equal saturation.
The normalized height difference
\[
             \mathcal D_B(F)=
                 \lim_{\mathcal U}\frac{H(F)-H(B)}{r_B}
\]
exists, being bounded above before the
limit by the corresponding quantity for
the coefficient of any empty set.

\begin{lem}\label{lem:r29_minimum}
With the above notation,
\begin{equation}\label{eq:cutpoly}
  \mathcal D_B(F)
      =\int_V \mathbb E
           \min_{1\le j\le N}
                  \left(D_j(v)+\sum_{i\in S_j}Z_{P_i}\right)\,d\nu(v).
\end{equation}
Each variable has a single value in all
the summands where it occurs. There is no
integrability problem since the coefficient
of an empty set bounds the minimum.
We use a representation enlarged by the countably many
comparisons in the proof.
\end{lem}
\begin{proof}
For $m=0$ this is Lemma~\ref{lem:r29_min}.
To eliminate the last factor $P=P_m$
write $F=F_0+G P$, where $F_0$ consists
of the terms omitting that factor and
$G$ consists of \emph{all} terms with
that factor deleted wherever present.
This formula holds because $F_0P\le F_0$.
We have $F_0\le G\le B$, all with equal
saturation. Put $w=[F_0,G]$ and
$p=p(P)$. Then
\begin{equation}\label{eq:cutpolyrecur}
 \mathcal D_B(F)=(1-p)\mathcal D_B(F_0)+p\mathcal D_B(G)
                                       +p C(w,x_P).
\end{equation}

Indeed
$\mathcal D_B(F_0)-\mathcal D_B(F)=L_w(P)$
by \eqref{eq:cuttest}, and
$|w|=\mathcal D_B(F_0)-\mathcal D_B(G)$.
Use \eqref{eq:cuttestscalar}. If $p=0$, then $F=F_0$ and
$Z_P=\infty$ almost surely, so induction on $F_0$ suffices.
Assume $p>0$.

For a positive dyadic $a\le1$ let
$J=J_a(x_P)=[C,D]$ on independent sites,
where $J_a$ is the level in
\S\ref{sec:cutbands}. By
\eqref{eq:cutpairsops},
\begin{equation}\label{eq:cutpolycoef}
       \mathcal D_{BD}(F_0 D+G C)
                          =\mathcal D_B(G)+C(w,J).
\end{equation}
Indeed the numerator on the left can
be split at the height of $G D$, giving
the two terms after normalization.
Let $a_l(u)$ be the next dyadic strictly
above $0<u<1$ on the mesh $2^{-l}$.
Then
\[
  \int_0^1 C\big(w,J_{a_l(u)}(x_P)\big)\,du
                          \longrightarrow C(w,x_P).
\]
To see this, write each comparison as
the integral of a minimum of independent
depths, as in \S\ref{sec:cutbands}.
The deterministic depth
$J_{a_l(u)}(x_P)(v)$ increases to
$\lambda_{x_P}(v,u)$. Use monotone
convergence.

Now $F_0 D+G C$ is an expression in the
first $m-1$ factors of the same type.
For $m\notin S_j$ use the coefficient
$A_jD$, since the extra $A_jC$ term is
already contained there. For $m\in S_j$
use $A_j C$ and remove $m$ from $S_j$.
Relative to $BD$ the coefficient classes
are $D_j$ and $D_j+J$ respectively by
the product formula for pairs. They are
deterministic. All the resulting classes
for dyadic $a$ can be included together
in the representation, repeating the
construction finitely many times in
the remaining variables.

Apply induction to \eqref{eq:cutpolycoef} and average over $u$
with $a=a_l(u)$. The same $u$ appears at every occurrence of
$m$. The minimum of the finitely many sums increases to the
minimum with $\lambda_{x_P}(v,u)$ added precisely at those
occurrences. Monotone convergence therefore identifies
$\mathcal D_B(G)+C(w,x_P)$ with the integral for the finite
part of the law of $Z_P$, normalized to mass one. With probability
$1-p$ the order is infinite, so only the summands of $F_0$
remain. The two contributions with weights $p$ and $1-p$ give
\eqref{eq:cutpolyrecur} and prove \eqref{eq:cutpoly}.
\end{proof}

\subsection{Recovering the law}\label{sec:r29_orderlaw}
\sectionopening{In this subsection, we use Lemma~\ref{lem:r29_minimum} with
one deterministic bound and all subsets of size $j$ to prove
Theorem~\ref{th:cutpoly}.}

\begin{proof}[Proof of Theorem~\ref{th:cutpoly}]
For the saturation ranks use the recursive
formula $W_j=W_j'+P_m W_{j-1}'$, with
primes indicating that $P_m$ is omitted.
Use $W_0'=1$ for the unit and $W_m'=0$.
For $1\le j\le m$ we have $W_j'\le W_{j-1}'$
by dropping a factor from each term.
The intersection of the two saturated
summands has rank $p(W_j')p(P_m)$ since
it is $U_{W_j'}\cap U_{P_m}$. Thus
\[
       p(W_j)=(1-p(P_m))p(W_j')+p(P_m)p(W_{j-1}').
\]
This is the recursion in
\eqref{eq:cutpolyp}, with the evident
initial values.

For $j\ge1$ let $T$ be the sum of the $j$
smallest orders, with the stated convention.
For every deterministic class in the representation
$E=[A,B]$, use \eqref{eq:cutpoly} with
$A$ for the empty set and $B$ for all
sets of size $j$. The minimum on the
right is $\min(E(v),T)$, so
\[
    \int_V\mathbb E\min(E(v),T)\,d\nu(v)
            =\mathcal D_B(A+B W_j)
            =|E|-L_E(W_j)
            =\int_V\int_0^{E(v)}
                   (1-\sigma_{W_j}(v,h))\,dh\,d\nu(v).
\]
Here the last equality uses
\eqref{eq:cutordersint}.

The probabilities of infinite order agree
by \eqref{eq:cutpolyp}. After subtracting
this constant, both tails are in the
$L^1$ closure of the subgraph span used
in \S\ref{sec:cutorders}. For $T$, fix the subset of indices
with finite orders. If it has at least $j$ elements, approximate
those orders by the dyadic levels above. The
minimum of their $j$-fold sums increases
to $T$ and is bounded by the sum of all
finite orders, integrable in $v$ and the independent uniform
parameters by \S\ref{sec:cutbands}. This
gives the claimed approximation by
averaging their subgraph indicators.
If fewer than $j$ orders are finite, the contribution to the
tail is exactly the probability of this event, already subtracted.

Start with the dyadic levels of the $P_i$ and
$W_j$ and close under finite sums and meets. Include every
deterministic class $E$ so obtained in the integral comparison,
together with all classes required by its proof. Repeat this
countable enlargement as needed. The difference of the tails
is bounded, belongs to the $L^1$ closure just described, and
integrates to zero on each of the generating subgraphs. Integrating
it against linear combinations approximating it in $L^1$ gives
zero integral of its square.
Equality almost everywhere then implies
equality at every $h\ge0$ for almost
every $v$ by right continuity.
The case $j=0$ uses the scalar unit.
\end{proof}

\section{Concentration for many small equations}
\label{sec:cutlawwords}

\sectionopening{In this section, we estimate the sum of the smallest
orders for a sequence of small presentations
(Theorem~\ref{th:cutlawwords}). Corollary~\ref{cor:cutlawwordspair}
gives convergence of heights after adding an independent copy,
including for the restricted families used later.}

Write $\mathbf1_D$ for the indicator of
$0<h<D(v)$, up to the null boundary.

\begin{thm}\label{th:cutlawwords}
Suppose $0<q<p_0\le1$. For each positive
integer $m$ take a scalar presentation
$P_m$ with $p_m=p(P_m)\ge p_0$ and
$m H(P_m)\le A$ for a fixed $A$. Suppose
a deterministic $D$ satisfies
\begin{equation}\label{eq:cutlawwordsarea}
              D(v)=m\int_0^\infty(q-\sigma_{P_m}(v,h))_+\,dh
\end{equation}
almost everywhere for all $m$.
Let $W_m$ denote \eqref{eq:cutpolyword}
formed from $m$ independent copies of $P_m$
at an integer $j=j_m$ with $0\le j\le m$
and $j/m\to q$. Then
\begin{align}
          p(W_m)&\longrightarrow1,\qquad
          \|D_{W_m}-\mathbf1_D\|_1\longrightarrow0 ,
                                        \label{eq:cutlawwordsconv}\\
          H(W_m)&\le m H(P_m).
                                        \label{eq:cutlawwordsht}
\end{align}
Here $D_{W_m}=p(W_m)-\sigma_{W_m}$ as in
\S\ref{sec:cutdis}. In particular, for
every pair $x$,
\begin{equation}\label{eq:cutlawwordstest}
  \big|L_x(W_m)-(|x|-C(x,D))\big|
               \le (1-p(W_m))|x|+o(1)
\end{equation}
with error independent of $x$.
\end{thm}

\begin{proof}
The rank conclusion follows at once
from \eqref{eq:cutpolyp} and the variance
bound $m/4$ for the binomial variable.
Fix $v$ and let $Z_i$ be
the independent orders of Theorem~\ref{th:cutpoly}. Put
\[
    N_h=\#\{i:Z_i\le h\},\qquad
    N_*=\#\{i:Z_i<\infty\},\qquad
    B_h=(j-N_h)_+-(j-N_*)_+.
\]
Write $p=p_m$ and $a=\sigma_{P_m}(v,h)$.
We claim that
\begin{equation}\label{eq:cutlawwordsbin}
          \mathbb E|B_h-m(q-a)_+|
                    \le \epsilon_m m(p-a),
                         \qquad \epsilon_m\longrightarrow0,
\end{equation}
uniformly in $v,h$.

If $a\le(p+q)/2$, then $p-a\ge(p_0-q)/2$.
The expected error is at most
\[
   2|j-mq|+\mathbb E|N_h-ma|+\mathbb E|N_*-mp|
                                \le 2|j-mq|+\sqrt m.
\]
Here we used $(q-p)_+=0$ and the two
variance bounds. If $a>(p+q)/2$, the
deterministic target vanishes and
\[
                   0\le B_h\le (N_*-N_h)\mathbf1_{\{N_h<j\}}.
\]
For each of the $m$ possible indices
in the difference, the event
$h<Z_i<\infty$ has probability $p-a$.
On this event the count at $h$ is that
among the other independent variables.

Their probability of fewer than $j$
successes is $O(1/m)$ for large $m$, by
the variance bound and
$(m-1)a-j\ge m(p_0-q)/4$ eventually.
Summing over $i$ proves \eqref{eq:cutlawwordsbin}. More explicitly,
writing $\Delta=p_0-q>0$, for all sufficiently large $m$ we can take
\[
 \epsilon_m=\frac{4|j/m-q|+2/\sqrt m}{\Delta}
                +\frac{4}{m\Delta^2}.
\]
Indeed the second term bounds the probability for the other $m-1$
variables by dividing their variance by $(m\Delta/4)^2$.

Let $T$ be the sum of the $j$ smallest
orders and $G=\{N_*\ge j\}$. On $G$ one
has $T=\int_0^\infty B_h\,dh$ by counting
the selected draws greater than $h$.
Thus
\[
 \int_V\mathbb E\big[\mathbf1_G |T-D(v)|\big]\,d\nu(v)
  \le\epsilon_m m\int_V\int_0^\infty
                 (p-\sigma_{P_m}(v,h))\,dh\,d\nu(v)
  \le \epsilon_m A .
\]
Use the value zero off $G$ inside the
expectation. By \eqref{eq:cutpolyword} and
Theorem~\ref{th:cutpoly}, $D_{W_m}(v,h)$
is the expectation of
$\mathbf1_G\mathbf1_{\{h<T\}}$. On $G$
the integral of the absolute difference
of the two subgraph indicators is
$|T-D(v)|$. Off $G$ the comparison with
zero contributes $D(v)$. Since
$\Pr(G)=p(W_m)$ independently of $v$,
this proves
\[
            \|D_{W_m}-\mathbf1_D\|_1
                 \le \epsilon_m A+(1-p(W_m))|D|.
\]
For \eqref{eq:cutlawwordstest} use
\[
        L_x(W_m)=p(W_m)|x|-\int f_x D_{W_m},\qquad
        C(x,D)=\int f_x\mathbf1_D
\]
and $0\le f_x\le1$. In particular the $o(1)$ can be taken to be
$\epsilon_m A+(1-p(W_m))|D|$. It remains valid after
enlarging the representation to include $x$, since
\eqref{eq:cutlawwordsarea} persists. Indeed take
$M=2^l$ and use the lower sums
\[
                   R_l=m\sum_{n=0}^{\lfloor Mq\rfloor-1}J(P_m,n/M).
\]
For fixed $m$, $R_l(v)/M$ increases to
the right side of \eqref{eq:cutlawwordsarea}.
Indeed integrate the lower sums for
$\mathbf1_{\{\sigma_{P_m}(v,h)<a\}}$ in
$a$ on $[0,q]$, using \eqref{eq:cutorderslevel}
and monotone convergence. Thus
$d_1(R_l,M D)/M\to0$ in the given representation by monotone
convergence. This is an identity about the metric in the original
cone, so it holds after enlargement. In the enlarged representation
the same lower sums converge pointwise to the new area and in $L^1$
to $D$. Thus the two agree almost everywhere. Only integer multiples
in the cone were used.

For \eqref{eq:cutlawwordsht} there is nothing to prove if $j=0$.
For $1\le j\le m$ write $F=W_j'$, $G'=W_{j-1}'$ on the first
$m-1$ indices. Then $F\le G'$ and
$W_m=F+G'P_m$. The intersection
$F\cap G'P_m$ is below $F\cap U_{P_m}$
with equal saturation, as in the proof
of \eqref{eq:cutpolyp}. Consequently
its height is at least $p H(F)$ by
Lemma~\ref{lem:cutpolarmix}. Thus
\[
             H(W_m)\le (1-p)H(F)+p H(G')+H(P_m)
\]
by modularity and $p(G')\le1$.
Induct on the number of factors at fixed
$P_m$, using zero height for the omitted
endpoint and the unit. This proves
\eqref{eq:cutlawwordsht}.
\end{proof}

In \eqref{eq:cutpeaklow} take $q=1-t$,
$p_0=1-t_1$, $D=D_0$ and $A=C_0 e^z$.
All the hypotheses follow from
\eqref{eq:cutpeakcork} and
\eqref{eq:cutpeaklowarea}. In particular
$L_{D_0}(W_m)\to0$. The height bound in
\eqref{eq:cutlawwordsht} by itself may
be greater than $|D_0|$.

\subsection{A height criterion using two copies}\label{sec:r29_copies}
\sectionopening{In this subsection, we use the estimate uniform in $x$ twice,
first to control the rank and then to control the height in
Corollary~\ref{cor:cutlawwordspair}.}

\begin{cor}\label{cor:cutlawwordspair}
Under the assumptions of
Theorem~\ref{th:cutlawwords}, let $W_m^+$
be formed from the same presentations with
another number of factors $j_m^+\ge j_m$
per term, still with $j_m^+/m\to q$.
Suppose $F_m\le W_m$ are presentations
of bounded height, and
\begin{equation}\label{eq:cutlawwordsprune}
          L_x(F_m)\ge L_x(W_m^+)-\alpha_m |x|
         \qquad\text{for all finite pairs }x,
                            \qquad\alpha_m\to0 .
\end{equation}
Then $p(F_m)\to1$ and for independent copies
$F'_m$ we have
\[
                      F_m+F'_m\longrightarrow D
\]
in the sense of \eqref{eq:cutthresholdapprox}.
In particular the hypotheses apply to
$F_m=W_m$, $j_m^+=j_m$.
\end{cor}

\begin{proof}
The lower bound extends to all pairs
by the sequence construction, since
the presentations are fixed at this $m$.
To avoid dividing by a possibly zero length, take $x$ to be
a large integer multiple of a fixed positive deterministic class.
Such a class exists
by Theorem~\ref{th:cutlocal}, and
$C(x,x_{W_m^+})\le |x_{W_m^+}|$ for fixed
$m$. Divide by $|x|$ and let the multiple
increase to infinity. By
\eqref{eq:cuttestspace} and
\eqref{eq:cuttestscalar},
$p(F_m)\ge p(W_m^+)-\alpha_m$, proving
the rank claim.

Write $F=F_m$, $p=p(F)$.
Since $p\to1$ and $H(F)$ is bounded,
$|x_F|$ is bounded. Using $x=x_F$ in
\eqref{eq:cutlawwordsprune} and applying
\eqref{eq:cutlawwordstest} to $W_m^+$ yields
\[
             p C(x_F,x_F)\le C(x_F,D)+o(1)
                                      \le |D|+o(1).
\]
Hence by \eqref{eq:cutdisheight} and
modularity,
\[
          H(F+F'_m)=2(1-p)H(F)+p^2 C(x_F,x_F)
                                  \le |D|+o(1).
\]
On the other hand $L_D(F)\le L_D(W_m)\to0$.
Submodularity then gives
$L_D(F+F'_m)\le 2L_D(F)\to0$. The rank
of this sum tends to one, so with
$R=F+F'_m$ we get
\[
           |D|\ \longleftarrow\ p(R) C(x_R,D)
                    \le p(R)|x_R|\le H(R).
\]
This proves all three parts of
\eqref{eq:cutthresholdapprox}.
\end{proof}

Thus the common part of the order
distributions controls the height of
a sum on two disjoint sets of sites.
The bound uses no equality between the total
mass of the detected orders and the
height of one summand.

\section{The part of the height not measured by orders}
\label{sec:cuthidden}

\sectionopening{In this section, we prove that $H(W_m)$ itself
converges to $|D|$ in Theorem~\ref{th:cutlawwords}.
We derive the hidden degree estimate of \emph{constantterm}
from the interval inequalities. Proposition~\ref{prop:r29_pivotal}
also allows unequal ranks and an arbitrary increasing family of
subsets. Proposition~\ref{prop:cuthidden} specializes it to
subsets of prescribed size.}

For a scalar presentation $F$ put
\[
             h_{\rm hid}(F)=H(F)-\int D_F\ge0 .
\]
The integral is independent of the common
representation by \eqref{eq:cutdisnorm}
and the level description of $f_{x_F}$.
Recall that it counts only finite positive
orders.
\begin{lem}\label{lem:cuthidden}
The function $h_{\rm hid}$ is submodular,
and nonincreasing under inclusion at equal
saturation. For $P,F$ on disjoint supports,
\begin{equation}\label{eq:cuthidden}
 h_{\rm hid}(PF)=h_{\rm hid}(P\cap F)
                  =p(P) h_{\rm hid}(F)+p(F) h_{\rm hid}(P).
\end{equation}
\end{lem}
\begin{proof}
For each deterministic class $J$ use
\[
    h_J(F)=H(F)+L_J(F)-p(F)|J|
                         =H(F)-\int_{E_J}D_F .
\]
This is submodular by Lemma~\ref{lem:cuttest}
and modularity of height and rank for
presentations.

If $F\le G$ with equal saturation, then
for a fresh finite pair $x=[C,B]$ we have
\[
          r_x(L_x(G)-L_x(F))
            =l(BG\mid BF+C)
            \le l(BG\mid BF)=r_x(H(F)-H(G)).
\]
Use \eqref{eq:cutprodexactlength} and
\eqref{eq:cutprodlength}. Thus $h_J(G)\le h_J(F)$
by taking a representative sequence for
$J$. To pass the two inequalities to
$h_{\rm hid}$ take increasing finite joins
of all levels $J_a(x_F)$ for positive
dyadic $a$ of the finitely many presentations
in the comparison. Their subgraphs exhaust
the union of the positivity sets of the
$D_F$ by construction. Use monotone
convergence.

The integral of $D_{PF}$ is the integral
over $v$ of the expected sum of the two
orders on the event that both are finite,
by \eqref{eq:cutordersprod}. Thus it equals
$p(P)\int D_F+p(F)\int D_P$. Combine with
the product height formula. For the
intersection \eqref{eq:cutdissum} gives
\[
          D_{P\cap F}=p(P)D_F+p(F)D_P-D_PD_F .
\]
The last term cancels the integral in
\eqref{eq:cutdisheight} upon subtraction.
This proves \eqref{eq:cuthidden}.
\end{proof}

\begin{prop}\label{prop:r29_pivotal}
Let $P_1,\ldots,P_m$ be independent scalar presentations and
$\mathcal U$ an increasing family of subsets of $\{1,\ldots,m\}$
as in \S\ref{sec:r27_increasing}. Let $T$ be a random subset
with independent inclusion probabilities $p_i=p(P_i)$. Then
\[
 \begin{aligned}
 p(W(\mathcal U))&=\Pr\{T\in\mathcal U\},\\
 h_{\rm hid}(W(\mathcal U))&\le
 \sum_{i=1}^m h_{\rm hid}(P_i)
 \Pr\{T\setminus\{i\}\notin\mathcal U,\ T\cup\{i\}\in\mathcal U\}.
 \end{aligned}
\]
\end{prop}
\begin{proof}
For $m=0$ the presentation is zero or the unit and its hidden
height vanishes. Split $\mathcal U$ according to absence or presence
of $m$, obtaining $\mathcal U_0\subseteq\mathcal U_1$ on the first
$m-1$ indices. Put $F=W(\mathcal U_0)$, $G=W(\mathcal U_1)$,
$P=P_m$ and $p=p_m$. Thus $F\le G$ and $W(\mathcal U)=F+GP$.
The inclusions
\[
 FP\le F\cap GP\le F\cap P
\]
follow from $F\le G$ and from domination by the scalar unit.
Both endpoints have saturation $U_F\cap U_P$ by
\eqref{eq:cutprodsat} and independence. Therefore
\[
 p(F+GP)=(1-p)p(F)+p\,p(G).
\]
By induction this is the probability of membership, computed
by splitting according to the last index.

Lemma~\ref{lem:cuthidden} gives the same hidden height at the
two endpoints and hence also at the middle term. Submodularity
and the product identity in that lemma now give
\[
 \begin{aligned}
 h_{\rm hid}(F+GP)
 &\le h_{\rm hid}(F)+h_{\rm hid}(GP)-h_{\rm hid}(FP)\\
 &=(1-p)h_{\rm hid}(F)+p\,h_{\rm hid}(G)
                   +(p(G)-p(F))h_{\rm hid}(P).
 \end{aligned}
\]
For each $i<m$, the first two terms give, by induction, the
two contributions according to absence or presence of $m$ in $T$.
For $i=m$, changing just that index changes membership precisely
when the other indices belong to $\mathcal U_1\setminus\mathcal U_0$.
Its probability is $p(G)-p(F)$ by the rank formula.
This proves the bound even when some $p_i$ are zero or one.
\end{proof}

\begin{prop}\label{prop:cuthidden}
For $W_{m,j}$ formed as in
\eqref{eq:cutpolyword} with $m\ge1$
independent copies of $P$ of rank $p$
and $1\le j\le m$,
\begin{equation}\label{eq:cuthiddenbin}
   h_{\rm hid}(W_{m,j})
          \le m\Pr\{\operatorname{Bin}(m-1,p)=j-1\}\,
                                                h_{\rm hid}(P).
\end{equation}
Consequently in Theorem~\ref{th:cutlawwords},
$W_m\to D$ in \eqref{eq:cutthresholdapprox}.
\end{prop}
\begin{proof}
Take $\mathcal U=\{S:|S|\ge j\}$. The products for larger
subsets lie below the products for their $j$-element subsets,
so $W(\mathcal U)=W_{m,j}$. For each $i$, changing membership of
$i$ changes the event precisely when the other $m-1$ indices
contain $j-1$ successes. Proposition~\ref{prop:r29_pivotal}
gives \eqref{eq:cuthiddenbin}, including $j=1$ and $j=m$.

In Theorem~\ref{th:cutlawwords} the hidden height in fact tends
to zero exponentially. Choose $q<q'<p_0$. For large $m$,
$j\ge1$ and $(j-1)/(m-1)\le q'$. If
$N\sim\operatorname{Bin}(m-1,p_m)$, then for $\lambda>0$,
\[
 \Pr\{N=j-1\}\le
 \Pr\{N\le q'(m-1)\}
 \le\big(e^{\lambda q'}(1-p_0+p_0 e^{-\lambda})\big)^{m-1}.
\]
Indeed on the indicated event $e^{\lambda(q'(m-1)-N)}\ge1$,
and its expectation decreases with $p_m$. The base equals one
at $\lambda=0$ and has derivative $q'-p_0<0$ there. Fixing a
small positive $\lambda$ makes it some $\theta<1$. Hence
\[
 0\le H(W_m)-\int D_{W_m}\le A\theta^{m-1},
 \qquad
 \big|H(W_m)-|D|\big|\le A\theta^{m-1}
                   +\|D_{W_m}-\mathbf1_D\|_1 .
\]
Now use \eqref{eq:cutlawwordsconv} and \eqref{eq:cutthresholdlone}.
The exponential estimate concerns the hidden height alone.
For example, if $j=\lfloor mq\rfloor$, then the estimate following
\eqref{eq:cutlawwordsbin} gives $\epsilon_m=O(m^{-1/2})$.
Also $1-p(W_m)\le 1/(4m(p_0-q)^2)$ by the variance bound for
$\operatorname{Bin}(m,p_m)$. The norm estimate in the proof of
Theorem~\ref{th:cutlawwords} therefore yields
$H(W_m)=|D|+O(m^{-1/2})$ with constants depending only on
$A,p_0-q$ and $|D|$.
\end{proof}

In particular for \eqref{eq:cutpeaklow}
we now know $\Gamma_k(W_m)\to V_k(D_0)$
in each fixed width by
Proposition~\ref{prop:cutresponseslimit}.

\section{Truncating by simultaneous decompositions}
\label{sec:cutprune}

\sectionopening{In this section, we truncate the factors in a sum of
products using a single exceptional subspace for the entire sum.
Theorem~\ref{th:cutprune} gives a bound relative to the rank of the
containing quotient, independent of its arity and of the number of
summands. We apply it in \S\ref{sec:cutgraphwords}.}

For regular finite-height scalar spaces
$X_i$ on pairwise disjoint supports off
$S_0$ put
\[
   X_S=\bigcap_{i\in S} X_i,\qquad
          X_S[t]=S(0,X_S;t),
\]
using the greatest step of
\S\ref{sec:cutcost}. The notation
$X_S[t]$ in this section is a truncation
of a space, distinct from the restriction
of a moving condition in
\S\ref{sec:cutspread}. The empty intersection
is full. All the data are in the final
system, with ordinary ranks and heights.

\begin{thm}\label{th:cutprune}
Fix $a\ge0$.
For $m$ spaces $X_i$ as above with $\sum_i H(X_i)\le a$,
put $d_m=\lceil m^{5/6}\rceil$. Let
$D\subseteq N$ in arity $k$ have supports
disjoint from all the $X_i$ and let
$G_j\subseteq N$, for $j$ in a finite
index set, have supports disjoint from
those of $X_i$ for $i\in S_j$, where
$S_j\subseteq\{1,\ldots,m\}$. There need
be no disjointness between the $G_j$.
Set
\[
  U=\sum_j (G_j\cap X_{S_j}^k),\qquad
  U'=\sum_j
     \sum_{\substack{T\subseteq S_j\\ |S_j\setminus T|\le d_m}}
                           (G_j\cap X_T[a]^k).
\]
Then for some $\epsilon_m\to0$ depending
only on $m$,
\begin{equation}\label{eq:cutprune}
         \operatorname{exc}(U,U'+D)
                        \le \epsilon_m\big(r(N)-r(D)\big).
\end{equation}
\end{thm}

\begin{proof}
If $a=0$, the disjoint product rule gives
$H(X_{S_j})=0$, so $X_{S_j}[0]=X_{S_j}$
and the assertion follows. Take $a>0$ and
choose the mesh $\Delta=a m^{-3/2}$.
For each $i$ split the finite flag
\[
       0\subseteq X_{\{i\}}[\Delta]\subseteq
             \cdots\subseteq X_{\{i\}}[m\Delta]
                        \subseteq X_i\subseteq W'
\]
into direct summands $E_{ij}$ indexed by $j\in\{1,\ldots,m,*,\infty\}$.
The first $m$ summands correspond to the steps at $j\Delta$, followed
by the increments to $X_i$ and $W'$ respectively.
For consecutive members $L\subseteq L'$ of the flag, take a neutral
complement $C$ of $L$ in the ambient space by
Theorem~\ref{th:polcommon}. Use $C\cap L'$ as the summand, since
$L'=L\oplus(C\cap L')$.
For this use the assertion persists
under the changes of scale. Indeed one
can take neutral complements of the
representatives at each index. These are
retained because they have height zero,
and the direct sum identities pass to
the limit by preservation of the finite
rank operations. This applies at both
changes, and on approximating by
representatives in rank when necessary.
Only the ambient ranked system is needed for the splitting.
Neither regularity nor a height bound is required for $C\cap L'$.

For each $i$ move the finitely many
complements together, fixing a support
of $X_i$. The intermediate steps have
that same support by uniqueness.
Thus the enlarged supports for the
different $i$ can be taken pairwise
disjoint and still off $D,N$ and off all
$G_j$ for which $i\in S_j$. Indeed the
extra sites can be placed on fresh sets
avoiding all the finitely many given
countable supports.

Choose the indices $\alpha_i$ independently with
$\Pr\{\alpha_i=j\}=r(E_{ij})$. These probabilities sum to one
for each $i$. Thus the probability of a tuple $\alpha$ equals
\[
            r(E_\alpha),\qquad
                   E_\alpha=\bigcap_{i=1}^m E_{i,\alpha_i}
\]
by the disjoint product formula. The
spaces $E_\alpha$ sum directly to $W'$.
In fact one may expand the intersections
of the decompositions by distributivity
on separate supports. For two factors
this distributivity follows from
containment and equality of ranks by
modularity and the product rule. The sum
thus fills $W'$ and the ranks add to one.
In particular, prescribing the indices on $S\subseteq\{1,\ldots,m\}$
gives the identity
\[
 \bigcap_{i\in S}E_{i,\alpha_i}
 =\bigoplus_{\beta:\,\beta|_S=\alpha|_S}E_\beta .
\]

Put $Z_i=j\Delta$ when $\alpha_i=j\in\{1,\ldots,m\}$ and $Z_i=0$
when $\alpha_i\in\{*,\infty\}$. Let $M=\#\{i:\alpha_i=*\}$.
We have
\begin{equation}\label{eq:cutprunemean}
        \sum_i\mathbb E Z_i\le a+m\Delta,\qquad
                          \mathbb E M\le a/(m\Delta)=\sqrt m.
\end{equation}
Indeed \eqref{eq:cutcoststep} bounds the
height increment at step $j$ below by
$(j-1)\Delta r(E_{ij})$, using
nonnegativity at the first step.
The increment to $X_i$ is at least
$m\Delta r(E_{i*})$. Sum to $X_i$ and
then over $i$. Rounding $(j-1)\Delta$ up to $j\Delta$
adds at most $\Delta$ for each $i$.

Call $\alpha$ exceptional when $M>d_m/2$
or $\sum_i Z_i>(1+d_m/(4m))a$. Since
$Z_i\le m\Delta$, independence gives
\[
      \operatorname{Var}\left(\sum_i Z_i\right)
                    \le m\Delta(a+m\Delta).
\]
Using \eqref{eq:cutprunemean}, Markov's
inequality for $M$ and the variance bound
for the sum show that the probability of
the exceptional set is at most
\[
   \epsilon_m=\frac{2\sqrt m}{d_m}+
         \frac{m^{-1/2}(1+m^{-1/2})}{(d_m/(4m)-m^{-1/2})^2}
\]
when the difference in the denominator
is positive. Use $\epsilon_m=1$ for smaller
$m$ where that condition fails. The two
terms are $O(m^{-1/3})$ and $O(m^{-1/6})$
respectively as $m\to\infty$. Write
$Z$ for the sum of the $E_\alpha$ over
this exceptional set, so $r(Z)\le\epsilon_m$.

Fix $j$. In $G_j\cap X_{S_j}^k$ expand only $X_{S_j}$, using
the decompositions for $i\in S_j$. Their supports avoid $G_j$,
so the intersection distributes over the sum. Each term prescribes
$\alpha_i\in\{1,\ldots,m,*\}$ for $i\in S_j$.

Suppose there is a nonexceptional extension to all $m$ indices.
Remove from $S_j$ those $i$ with $\alpha_i=*$ and also the
$\lceil d_m/2\rceil$ largest remaining $Z_i$, or all remaining
indices if fewer. This removes at most
$\lfloor d_m/2\rfloor+\lceil d_m/2\rceil=d_m$ indices.
For the retained set $T$ we have
\[
          \sum_{i\in T}Z_i
              \le (1-d_m/(2m))(1+d_m/(4m))a\le a.
\]
Indeed, if there are enough remaining indices, the largest
$\lceil d_m/2\rceil$ values account for at least the fraction
$d_m/(2m)$ of their sum since $|S_j|\le m$. If fewer remain, $T$
is empty. For $i\in T$, $E_{i,\alpha_i}\subseteq X_{\{i\}}[Z_i]$.
We claim that
\begin{equation}\label{eq:cutprunestep}
          \bigcap_{i\in T} X_{\{i\}}[Z_i]
                                 \subseteq X_T[a].
\end{equation}

Indeed $h^1(X_{\{i\}}[Z_i],Z_i)=0$ by maximality in the
definition of the step. Apply \eqref{eq:cutresponsesprod} successively
to the disjoint factors. This gives vanishing at $\sum_{i\in T} Z_i$,
hence also at $a$ by monotonicity.
A subspace $Y\subseteq X_T$ with
$h^1(Y,a)=0$ lies in $X_T[a]$.
To see this put $L=X_T[a]$. The
objective $a\,r-H$ on $Y$ is at
least its value on $L\cap Y$ by that
vanishing. Supermodularity of the objective
makes $L+Y$ another maximizer on $X_T$,
so $L+Y=L$. This proves
\eqref{eq:cutprunestep}, also immediate
for the empty set. The term of the
expansion is therefore contained in $U'$.

If every extension is exceptional, the intersection prescribed
on $S_j$ lies in $Z$ by the direct sum identity above. Its
contribution after intersection with $G_j$ therefore lies in
$N\cap Z^k$. No expansion of $G_j$ on the remaining sites is
needed, so $G_j$ may depend arbitrarily on those sites. Consequently
\[
                       U\subseteq U'+(N\cap Z^k).
\]
By separation from both $D$ and $N$ the
excess of $N\cap Z^k$ over $D$ is exactly
$(r(N)-r(D))r(Z)$. This proves
\eqref{eq:cutprune}.
\end{proof}

The space $Z$ was chosen before considering any $G_j$.
A separate bound on each summand would introduce a factor
depending on their number.

\section{Relations between sections from two independent families}
\label{sec:cutrelations}

\sectionopening{In this section, we bound the space of relations
between sections from two independent families
(Lemma~\ref{lem:cutrelations}). The estimate gives the limit
\eqref{eq:cutrelationslimit} used in Theorem~\ref{th:cutgraphwords}.}

All spaces in this section are regular, of finite height and
supported off $S_0$. We need a lower bound at a fixed width for
the rank of a sum of section spaces. Its inclusion in the section
space of the sum presentation gives the opposite bound.

For a pair of spaces $A\subseteq Y$ put
\[
  h^1(A,Y;w)=\max_{A\subseteq Z\subseteq Y}
                 \{H(Y)-H(Z)-w(r(Y)-r(Z))\}.
\]
Thus for a space $Y$ the earlier $h^1(Y,w)$
is $h^1(0,Y;w)$. For $P=(Y,f)$ we have
$h^1(P,w)=h^1(Y\cap\ker f,Y;w)$ by
\eqref{eq:cutpresenth}. We use the following rules.

\begin{enumerate}
\item Vanishing at $w$ persists for all $w'\ge w$ by the sign of
$r(Y)-r(Z)$ in the maximum. It also passes from $Y$ to the
ordinary image $fY$ under a scalar matrix.
For the second assertion,
$h^1(P,w)\le h^1(Y,w)$ since the maximum
is over fewer spaces. The proof of
Theorem~\ref{th:cutresponses} gives
$h^1(fY,w)\le h^1(P,w)$ by the inclusion
$P\le fY$ at equal saturation.
\item The quantity $h^1$ adds on direct
products of intervals. Indeed in the
objective for a space between the product
endpoints, project to the first coordinate
block and intersect with its kernel.
The two results belong to the respective
intervals and the ranks add. The original
height is at least the sum of the two
heights by the projection inequality.
Conversely use a product of maximizers.
\item For $T\subseteq R$,
\[
                   h^1(R,w)\le h^1(T,w)+h^1(T,R;w).
\]
Meet and join a maximizing space with
$T$. Apply modularity of rank and
submodularity of height.

\item If $Q$ is a scalar space on sites
disjoint from $K$, then
\begin{equation}\label{eq:cutrelationsprod}
 h^1(K\boxtimes Q,K;w)
                  \le(1-r(Q))h^1(K,w).
\end{equation}
Indeed the product estimate for $h^1$ holds for arbitrary independent
intervals. Apply Lemma~\ref{lem:cutlayerprod} and use
\[
 h^1(A,Y;w)=\mathcal H(A,Y;w)+H(Y)-H(A)-w(r(Y)-r(A)).
\]
The rank and height terms combine by the independent corner identity
\eqref{eq:slocorner}, as in Lemma~\ref{lem:r26_productbound}.
Take $[0,K]$ at $w$ and $[Q,W']$ at zero.
The resulting interval is $[K\boxtimes Q,K]$ and
$h^1(Q,W';0)=0$ by nonnegativity of height and $H(W')=0$.
This gives \eqref{eq:cutrelationsprod}.
\end{enumerate}

For two scalar presentations $P=(Y,f)$,
$P'=(Y',f')$ on disjoint sites write
\[
 \begin{split}
     K&=Y\cap\ker f,\qquad K'=Y'\cap\ker f',\\
     R&=\{(y,y')\in Y\times Y': f y+f' y'=0\}.
 \end{split}
\]
Put $U=fY$, $U'=f'Y'$ and $p=r(U)$,
$p'=r(U')$.

\begin{lem}\label{lem:cutrelations}
Suppose $h^1(Y,w_0)=h^1(Y',w_0)=0$,
where $w_0\ge0$. For $w\ge2w_0$,
\begin{align}
   h^1(R,w)&\le(1-p')h^1(K,w)+(1-p)h^1(K',w),
                                       \label{eq:cutrelations}\\
   H(P)+h^1(K,w)&\le w_0 p.              \label{eq:cutrelationsker}
\end{align}
\end{lem}

\begin{proof}
Use the image $T$ of $Y\boxtimes Y'$ by
the map
\[
                   u\longmapsto(f'u,-fu),
\]
acting along the two directions of the
array. Then $T\subseteq R$ by commutativity
of the two scalar operations. By
\eqref{eq:cutresponsesprod} and passage
to the ordinary image $h^1(T,w)=0$.
Set $L=K\times K'$. We have
\begin{equation}\label{eq:cutrelationssplit}
             R=T+L,\qquad
               (K\boxtimes U')\times(U\boxtimes K')\subseteq T\cap L.
\end{equation}
Indeed the map $R\to U\cap U'$ sending
$(y,y')$ to $fy$ is onto with kernel
$L$. Its restriction to $T$ is still
onto since $ff'$ on the domain array
has image $U\boxtimes U'=U\cap U'$ by
\eqref{eq:cutprodsat}. For the second
inclusion use the subarrays
$K\boxtimes Y'$ and $Y\boxtimes K'$.
The respective images are the indicated
factors with zero in the other coordinate
by the same calculation.

For any $T\subseteq Z\subseteq R$,
$Z+L=R$ by \eqref{eq:cutrelationssplit}.
Thus
\[
     H(R)-H(Z)\le H(L)-H(Z\cap L),\qquad
     r(R)-r(Z)=r(L)-r(Z\cap L).
\]
It follows that
\begin{align*}
 h^1(R,w)&\le h^1(T,R;w)\\
          &\le h^1\big((K\boxtimes U')\times(U\boxtimes K'),L;w\big)\\
          &\le (1-p')h^1(K,w)+(1-p)h^1(K',w)
\end{align*}
by direct products and
\eqref{eq:cutrelationsprod}.

Finally for every $Z\subseteq K$,
\[
      H(Y)-H(Z)-w(r(K)-r(Z))
       \le w_0 (r(Y)-r(Z))-w_0(r(K)-r(Z))=w_0p
\]
by vanishing for $Y$ at $w_0$. Take the
maximum to get \eqref{eq:cutrelationsker}.
\end{proof}
\subsection{The sum of sections}\label{sec:r30_sum}
\sectionopening{In this subsection, we apply Lemma~\ref{lem:cutrelations}
to independent copies of a presentation. In \eqref{eq:cutrelationslimit}
the widths are fixed while the number of summands may vary.}

Use $P=(Y,f)$ with $h^1(Y,w_0)=0$.
For each $k\ge w\ge2w_0$ let
\[
         M=f^{[k]}\Gamma_{k,w}(Y)
\]
and define $M'$ in the same way using
an independent copy $P'$. Then
\begin{equation}\label{eq:cutrelationssum}
  r(M+M')\ge w p(P+P')-H(P+P')-2(1-p)w_0 .
\end{equation}
Indeed, with $R$ as in Lemma~\ref{lem:cutrelations}, the kernel
of addition of the two images on the product of the section
spaces is $\Gamma_{k,w}(R)$ by the section
identities for scalar equations.
Hence, by \eqref{eq:cutrr} and
\eqref{eq:cutpresenth},
\[
               r(M+M')=w p(P+P')-H(P+P')-h^1(R,w).
\]
By \eqref{eq:cutrelations} and
\eqref{eq:cutrelationsker} for both copies
and nonnegativity of height, $h^1(R,w)\le2(1-p)w_0$.
This gives \eqref{eq:cutrelationssum}.

In particular suppose $P_m$ is a sum
\emph{of presentations} of scalar spaces
$Z_{mi}$, each with $h^1(Z_{mi},w_0)=0$.
The number of summands may be unbounded in $m$. For the domain
take the direct product of the $Z_{mi}$, on which $h^1$ vanishes
at $w_0$ by additivity, and for the map take addition.
Thus $H(P_m)\le w_0$ by \eqref{eq:cutrelationsker}. If $p(P_m)\to1$
and $P_m+P_m'\to D$ in the sense of
\eqref{eq:cutthresholdapprox}, then, for
fixed $2w_0\le w\le k$,
\begin{equation}\label{eq:cutrelationslimit}
    \sum_i\big(\Gamma_{k,w}(Z_{mi})+
                   \Gamma_{k,w}(Z'_{mi})\big)
                   \longrightarrow V_k(D)\cap T_k(w).
\end{equation}
In fact the left side lies in
$\Gamma_{k,w}(P_m+P'_m)$ by the image
inclusion for sections. By
Proposition~\ref{prop:cutresponseslimit}
this larger space converges to the right
side, of rank $(w-|D|)_+$. But the lower
bound in \eqref{eq:cutrelationssum} tends
to $w-|D|$. Together with nonnegativity
of rank, this gives convergence in rank
distance as asserted.

\section{Truncation on intervals of presentations}
\label{sec:cutpairprune}

\sectionopening{In this section, we prove Theorem~\ref{th:cutpairprune},
the length estimate used in \eqref{eq:cutgraphwordspr}. The estimate
holds for every finite pair with the same bound for the error.}

An ordinary direct sum need not have the same height as the
sum of its summands viewed as presentations. We therefore avoid
taking complements of presentations. We retain
the notation $X_S[c]$ of
\S\ref{sec:cutprune} and write
$\mathrm e=\exp(1)$.

\begin{thm}\label{th:cutpairprune}
Let $X_1,\ldots,X_m$ be regular scalar
spaces of finite height on disjoint sites,
with $\sum_i H(X_i)\le a$, $a\ge0$.
Let the $G_j$ form a finite family of scalar
presentations, each off the supports of
the $X_i$ for $i\in S_j$. Use data off
$S_0$. Put $d_m=\lceil m^{5/6}\rceil$ and
take the following sums as presentations.
\[
 U=\sum_j X_{S_j}G_j,\qquad
 V=\sum_j\ \sum_{\substack{T\subseteq S_j\\
                         |S_j\setminus T|\le d_m}}
                     X_T[\mathrm e a]G_j .
\]
For all sufficiently large $m$, with an
absolute lower cutoff, and every finite
pair $x$,
\begin{equation}\label{eq:cutpairprune}
                  L_x(U)\le L_x(V)+m^{-2}|x|.
\end{equation}
\end{thm}

\begin{proof}
For a space $Y$ and a scalar presentation
$R$ on separate sites we have
\begin{equation}\label{eq:cutpairprunemult}
                  L_x(YR)=r(Y)L_x(R).
\end{equation}
In fact place $x=[C,B]$ off both $Y$ and $R$
and use $w=[C,C+BR]$. Its size is
$L_x(R)$ and $L_w(Y)=L_x(YR)$ by the
sum rule and $CY\le C$. Use
\eqref{eq:cuttestspace}.

First fix regular $A_i\subseteq X_i$
on the same supports. Put
$A_E=\bigcap_{i\in E}A_i$,
$e_i=r(X_i)-r(A_i)$, $R=\sum_i e_i$.
For $E\subseteq\{1,\ldots,m\}$ the
presentation sum
\[
                 Z_E=\sum_{i\in E} A_i X_{E\setminus\{i\}}
\]
is the identity presentation of the
ordinary sum and
\begin{equation}\label{eq:cutpairprunecorner}
            r(X_E)-r(Z_E)=\prod_{i\in E}e_i .
\end{equation}
Indeed $Z_\varnothing=0$. If
$E=F\sqcup\{i\}$, then
\[
                   Z_E=Z_F X_i+X_F A_i .
\]
By induction and \eqref{eq:cutprodspace}
both summands and their intersection
$Z_F A_i$ are spaces with identity
presentation. Modularity for presentations
gives the height of the ordinary sum by
the independent corner identity
\eqref{eq:slocorner}. As the presentation
sum is included in that space and has
the same saturation, the two agree by
\eqref{eq:cutpresentorder}. The rank
difference is $e_i(r(X_F)-r(Z_F))$.

Consider a sum $\sum_S X_S H_S$ where $H_S$ is a scalar
presentation supported off the union of the supports of $X_i$
for $i\in S$. We then say that $H_S$ is off $S$.
Initially $H_S=\sum_{j:S_j=S}G_j$.
Set
\[
   H'_E=\sum_{S\supseteq E} A_{S\setminus E}H_S,
    \qquad b=\lfloor\mathrm e R+3\log m\rfloor.
\]
Here $H'_E$ is off $E$, and
$\sum_E X_EH'_E=\sum_S X_SH_S$.
The terms with $S=E$ recover the right side, and
every other term $X_EA_{S\setminus E}H_S$ of the expansion
is below $X_SH_S$ by order preservation.

Keep only the terms with $|E|\le b$.
To bound the resulting decrease in $L_x$, restore the omitted
terms in increasing order of $|E|$.
At the turn of $E$ the current partial
sum contains $Z_E H'_E$. Indeed
$A_i H'_E\le H'_{E\setminus\{i\}}$
for each $i\in E$, by distribution over
the summands, all on sites off $i$.
Thus by submodularity of $L_x$ the
increase for this term is at most
\[
 \begin{split}
      L_x(X_E H'_E)-L_x(Z_E H'_E)
           &=\Big(\prod_{i\in E} e_i\Big)L_x(H'_E)\\
           &\le\Big(\prod_{i\in E} e_i\Big)|x|
 \end{split}
\]
by \eqref{eq:cutpairprunemult},
\eqref{eq:cutpairprunecorner} and
\eqref{eq:cuttestspace}. The total decrease is at most
$m^{-3}|x|$ since
\[
       \sum_{|E|>b}\prod_{i\in E}e_i
        \le \exp(-b-1)\prod_i(1+\mathrm e e_i)
        \le \exp(\mathrm e R-b-1)\le m^{-3},
\]
using $\mathrm e^{|E|-b-1}\ge1$ for $|E|>b$ and
$b+1>\mathrm eR+3\log m$.

For $a=0$ we have $H(X_S)=0$ and $X_S[0]=X_S$ for every $S$,
so the theorem follows by retaining $T=S_j$. Otherwise let
$\Delta=a m^{-3/2}$. Repeat the preceding operation for
$h=1,\ldots,m$ with
\[
 A_i=X_{\{i\}}[h\Delta],\quad
 R_h=\sum_i\big(r(X_i)-r(X_{\{i\}}[h\Delta])\big),\quad
 b_h=\lfloor\mathrm e R_h+3\log m\rfloor.
\]
For the next step use the retained $H'_E$ as coefficients
and set all omitted coefficients to zero. Each retained coefficient
is still supported off $E$. We have
\begin{equation}\label{eq:cutpairprunemean}
       \Delta\sum_{h=1}^m R_h\le a,\qquad R_m\le\sqrt m.
\end{equation}

Indeed let $r_{ij}=r(X_{\{i\}}[j\Delta])$ for $j\ge1$
and put $r_{i0}=0$. The contribution of $i$ to the first sum is
\[
 \sum_{j=1}^m(j-1)\Delta(r_{ij}-r_{i,j-1})
            +m\Delta\big(r(X_i)-r_{im}\big)\le H(X_i)
\]
by \eqref{eq:cutcoststep} and nonnegativity at the first step.
The second bound follows from $m\Delta R_m\le\Delta\sum_h R_h\le a$
and $\Delta=am^{-3/2}$, since $R_h$ is nonincreasing in $h$
by monotonicity of the steps in the parameter.

Expanding the final coefficients, each
term has an original index $j$ and a chain
\[
        S_j=E_0\supseteq E_1\supseteq\cdots
                       \supseteq E_m,\qquad |E_h|\le b_h
                                    \quad(1\le h\le m).
\]
In the product multiplying $G_j$, indices
of $E_m$ retain the original factors $X_i$
and those of $E_{h-1}\setminus E_h$
carry the steps at $h\Delta$. The sum of the corresponding
parameters satisfies
\[
 \begin{split}
       \Delta\sum_{h=1}^m h(|E_{h-1}|-|E_h|)
         &\le\Delta\Big(m+\sum_{h=1}^{m-1} b_h\Big)\\
         &\le a\big(\mathrm e+(1+3\log m)/\sqrt m\big)
 \end{split}
\]
by \eqref{eq:cutpairprunemean}.
Remove $E_m$, of size at most
$\mathrm e\sqrt m+3\log m\le\lfloor d_m/2\rfloor$ for large $m$.
Also remove the $\lceil d_m/2\rceil$ factors with largest
parameters, or all remaining factors if fewer. As in
\S\ref{sec:cutprune}, the remaining parameters have sum at most
\[
        a(1-d_m/(2m))\big(\mathrm e+(1+3\log m)/\sqrt m\big)
                                       \le\mathrm e a
\]
for sufficiently large $m$, since $(1+3\log m)/\sqrt m=o(d_m/m)$.

Write $T$ for the retained set.
The product of the corresponding steps
is an ordinary intersection on separate
supports by \eqref{eq:cutprodspace}.
It is below $X_T[\mathrm e a]$ by the
argument of \eqref{eq:cutprunestep}.
Since removing factors enlarges each product and
$|S_j\setminus T|\le d_m$, the final sum is below $V$.
The decrease in $L_x$ is at most $m^{-3}|x|$ at each of the
$m$ steps, hence at most $m\cdot m^{-3}|x|=m^{-2}|x|$ in total.
This gives \eqref{eq:cutpairprune}.
\end{proof}

\section{Approximating graph sections by two families of products}
\label{sec:cutgraphwords}
\sectionopening{In this section, we approximate graph sections
at fixed width by sums formed from two independent families
(Theorem~\ref{th:cutgraphwords}). We first truncate the factors
in the presentation, using Theorem~\ref{th:cutpairprune}. After
evaluation and passage back to the original spaces, we apply
Theorem~\ref{th:cutprune} to the other factors. The resulting
approximation is used in Theorem~\ref{th:cutgraphheight}.}

Fix $t_1<t<\gamma_B$ and $z,z'\in\R$.
Throughout this section put
\begin{equation}\label{eq:cutgraphwordsparams}
 \begin{split}
        q&=1-t,\qquad \phi=e^z\tau_{z'-z}b_t,\\
        a&=C_0 e^z,\qquad a'=C_0 e^{z'},\qquad
        w_0=\mathrm e a,\qquad w'_0=\mathrm e a'.
 \end{split}
\end{equation}
Take two disjoint index sets $I_1,I_2$ of size $m$.
Place copies of the entire orbit of $B$
on pairwise disjoint sets off $S_0$ for
all $2m$ indices, by permutations $g_i$
fixing $S_0$ pointwise. Define
\[
         X_i=g_i B_{z-\log m},\qquad
         Y_i=g_i B_{z'-\log m}.
\]
Thus $X_i$ and $Y_i$ use the same permutation.
For $\nu=1,2$ take pairs $S,T\subseteq I_\nu$ satisfying
$S\cap T=\varnothing$ and $|S|+|T|\ge j$.
Call these pairs admissible at $j$. Use $X_S,Y_T$
and their steps as in \S\ref{sec:cutprune}.
For $0\le w\le k$ let
\begin{equation}\label{eq:cutgraphwords}
 \mathcal K_m(j)=
       \sum_{(S,T)}
          \Gamma_{k,w}(X_S[w_0])\cap (Y_T[w'_0])^k .
\end{equation}
This is the ordinary sum of the displayed intersections.
We include the admissible pairs in $I_1$ and in $I_2$ separately,
so no term uses indices from both sets.

\begin{thm}\label{th:cutgraphwords}
If $j=j_m$ satisfies $j/m\to q$ and
$2w_0\le w\le k$ are fixed, then
\[
                   \mathcal K_m(j)\longrightarrow K_{k,w}(\phi)
\]
in rank distance.
\end{thm}

\begin{proof}
First leave $Y_T$ untruncated, denoting
this variant of the sum by $\mathcal M_m(j)$.
At a generic $y$ take the scalar
presentations $P_m$ of \eqref{eq:cutpeaklow}.
By \eqref{eq:cutpeakcork} and
\eqref{eq:cutpeaklowarea} these satisfy
Theorem~\ref{th:cutlawwords} at
$p_0=1-t_1$, $D=D(\phi)(y)$ and $A=a$.
For $i\in I_1$ we have $g_i P_m=X_i+_{\rm pr} yY_i$.
Thus the presentation $W_j$ of
\eqref{eq:cutpolyword} is
\[
           W_j=\sum_{(S,T)} X_S(yY_T),
\]
where $S,T\subseteq I_1$ and the sum is of presentations.
Indeed expand
the products by distributivity on separate
supports, imposing that $y$ preserve the
finite intersections in question. Allowing
sizes greater than $j$ changes nothing
since deleting factors enlarges a product.

For the pairs in $I_1$ put
\[
          F_j=\sum_{(S,T)} X_S[w_0](yY_T)
\]
as presentations, with the same admissibility.
Then $F_j\le W_j$. In addition
\begin{equation}\label{eq:cutgraphwordspr}
           L_x(F_j)\ge L_x(W_{j+d_m})-m^{-2}|x|
\end{equation}
for all finite pairs when $m$ is sufficiently
large.

Here $j+d_m\le m$ eventually since $q<1$.
Apply Theorem~\ref{th:cutpairprune}
to $W_{j+d_m}$ with coefficients $yY_T$.
They are off the required supports by
disjointness of $S,T$. A subset $S'\subseteq S$ obtained by
removing at most $d_m$ indices satisfies $|S'|+|T|\ge j$,
so each resulting term occurs in $F_j$. Also
$\sum_{i\in I_1} H(X_i)\le a$ by \eqref{eq:cutpeakheight}.

Each term of $F_j$ is a space with identity
presentation by \eqref{eq:cutprodspace}.
It has $h^1$ zero at $w_0$, by the
defining step property and
\eqref{eq:cutresponsesprod}, since
$yY_T$ is constant and hence has $h^1$
zero at zero. The product of the domains
therefore has $h^1$ zero at $w_0$.
By \eqref{eq:cutrelationsker},
$H(F_j)\le w_0$. Apply
Corollary~\ref{cor:cutlawwordspair} with
\eqref{eq:cutgraphwordspr} and use the
family indexed by $I_2$ as the independent copy. Indeed a
permutation identifies the two systems of factors and their
filtration steps by uniqueness, and $y$ commutes with this
permutation. By \eqref{eq:cutrelationslimit} we obtain
\[
   \sum_{(S,T)}\Gamma_{k,w}\big(X_S[w_0]\cap yY_T\big)
                          \longrightarrow V_k(D)\cap T_k(w),
\]
now summed over both index sets.

By Proposition~\ref{prop:cutsecspace} and
Corollary~\ref{cor:cutsecrk} the individual
spaces in this sum are
\[
             \Gamma_{k,w}(X_S[w_0])\cap (yY_T)^k .
\]
The first space in the intersection
is constant. Require the domain of $y$
to contain these constants, the $Y_T$,
all the needed finite expressions and
$K_{k,w}(\phi)$. At the fixed $k,w$, and for both sequences
$j_m$ and $j_m+d_m$ used below, this imposes only countably
many requirements as $m$ varies. Thus one point suffices throughout.
We never need to evaluate the steps $X_S[w_0]$ themselves.

The last convergence is precisely
\[
       y\mathcal M_m(j)\longrightarrow yK_{k,w}(\phi)
\]
by the evaluation of graph conditions
in \S\ref{sec:cutprofile}. By isometry
we have proved
$\mathcal M_m(j)\to K_{k,w}(\phi)$.

We can now truncate the other factors
using only ordinary ranks. Apply
Theorem~\ref{th:cutprune} separately on
each $I_\nu$ to the $Y_i$, with $D=0$, $N$ the entire space
of arity $k$ and coefficient spaces $\Gamma_{k,w}(X_S[w_0])$.
These coefficients are supported on $S_0$ and the sites in $S$,
hence off the supports of the $Y_i$ for $i\in T$. We have
$\sum_{i\in I_\nu}H(Y_i)\le a'\le w'_0$.
Use the theorem with upper bound $w'_0$. Starting with
$|S|+|T|\ge j+d_m$ leaves $|S|+|T'|\ge j$ whenever
$T'\subseteq T$ and $|T\setminus T'|\le d_m$.
Consequently
\[
 \operatorname{exc}(\mathcal M_m(j+d_m),\mathcal K_m(j))
              \le 2k\epsilon_m,\qquad
 \mathcal K_m(j)\subseteq\mathcal M_m(j).
\]
Both sums $\mathcal M_m(j)$ and $\mathcal M_m(j+d_m)$
converge to $K_{k,w}(\phi)$ since $(j+d_m)/m\to q$. The inclusion
controls the excess of $\mathcal K_m(j)$ over the limit, and the
other inequality controls the reverse excess by the triangle
inequality. This proves the theorem.
\end{proof}

\section{A height bound for graph sections}
\label{sec:cutgraphheight}

\sectionopening{In this section, we bound the height of a graph
section by counting sections in the two directions of an array.
Lemma~\ref{lem:cutgraphswap} is the finite comparison.
Theorem~\ref{th:cutgraphheight} passes to the limiting graph spaces
of \S\ref{sec:cutgraphwords}.}

\begin{lem}\label{lem:cutgraphswap}
Let $P_i,Q_i$ be finitely many pairs of
regular scalar spaces of finite height
supported off $S_0$, with disjoint supports
within each pair. Suppose that
\[
             h^1(P_i,w_0)=h^1(Q_i,w'_0)=0,\qquad
         0\le w_0\le w\le k,\quad 0\le w'_0\le w'\le k'.
\]
For the ordinary sums
\[
        K=\sum_i\big(\Gamma_{k,w}(P_i)\cap Q_i^k\big),\qquad
        K'=\sum_i\big(\Gamma_{k',w'}(Q_i)\cap P_i^{k'}\big)
\]
we have
\begin{align}
              H(K)&\le w'_0 r(K),\label{eq:cutgraphsimple}\\
              H(K)&\le w'r(K)-(w-w_0)r(K').
                                        \label{eq:cutgraphswap}
\end{align}
\end{lem}

\begin{proof}
Transport a copy $\Gamma',T'$ of the
section system to new sites $S'_0$ off
$S_0$ and the supports of every $P_i,Q_i$, by a permutation
fixing those supports pointwise. Use this copy for $K'$ in
the proof. This permutes $K'$ and preserves its rank.
Denote by $K_i,K'_i$ the
individual summands in the two formulas
with this convention.

Each $K_i$ has $h^1$ zero at $w'_0$.
Indeed $\Gamma_{k,w}(P_i)$ is constant
and supported off $Q_i$, so this is the
product inequality \eqref{eq:cutresponsesprod}
at parameters $0,w'_0$. The calculation now
takes place off $S'_0$. So does the
passage to $K$ by direct product and the
ordinary addition map, which preserves
vanishing as proved in \S\ref{sec:cutrelations}.
This gives \eqref{eq:cutgraphsimple}
from $h^0(K,w'_0)\ge0$. In the same way
$h^1(K'_i,w_0)=0$, now off $S_0$.

Consider the space of arrays
\[
        D=\sum_i\Gamma_{k,w}(P_i)\boxtimes
                                  \Gamma'_{k',w'}(Q_i).
\]
It has two descriptions, after identifying
the two orders of the axes,
\[
        D=\sum_i\Gamma'_{k',w'}(K_i)
                         =\sum_i\Gamma_{k,w}(K'_i).
\]
For the first description apply the
primed sections to the intersection
defining $K_i$. The constant
$\Gamma_{k,w}(P_i)$ is repeated down
the new axis and the primed sections of
$Q_i$ are required on each line in that
axis. This uses preservation of
intersections, sections of constants and
the product identities of
Proposition~\ref{prop:cutsecspace} and
Corollary~\ref{cor:cutsecrk}. In particular
the two filtrations restrict different axes.
The second description
follows by interchanging the axes.

The first description gives
$D\subseteq\Gamma'_{k',w'}(K)$, whence
\[
                  r(D)\le w' r(K)-H(K)
\]
by vanishing at $w'\ge w'_0$ and
\eqref{eq:cutpresentrank}. For the second
use the space $\prod_i K'_i$ with identity
presentation and the scalar addition map.
Its sections at $w$ map onto $D$, and
$h^1$ of the domain vanishes at $w_0$.
Thus \eqref{eq:cutpresentgen} gives
\[
               r(D)\ge (w-w_0)r(K')
\]
since the excess over the lower filtration space is at most
the whole rank. Combining the bounds on $r(D)$ gives
\eqref{eq:cutgraphswap}. Only disjointness within each pair
was used. Different summands may share sites.
\end{proof}

\begin{thm}\label{th:cutgraphheight}
For $t_1<t<\gamma_B$, $h>0$, $u\in\R$
and $0\le w\le k$, the space
$K_{k,w}(h\tau_u b_t)$ has finite height
and
\begin{equation}\label{eq:cutgraphheight}
       H(K_{k,w}(h\tau_u b_t))
        \le h e^u\left(w\int_\R b_t+
                                2\mathrm e^2 C_0^2 h\right).
\end{equation}
\end{thm}

\begin{proof}
Take $z=\log h$ and $z'=z+u$ in
\eqref{eq:cutgraphwordsparams} and set
\[
      \phi'=e^{z'}\tau_{z-z'} b_t,\qquad
       \mu=\int\phi,\qquad \mu'=\int\phi'.
\]
Thus $\mu'=he^u\int b_t$.
Choose $j=\lfloor qm\rfloor$. Use
Lemma~\ref{lem:cutgraphswap} on the pairs
$X_S[w_0],Y_T[w'_0]$ of \eqref{eq:cutgraphwords}.
The disjointness required there holds
because $S\cap T=\varnothing$, and the
steps have $h^1$ zero at $w_0,w'_0$, respectively.

First let $w\ge2w_0$. Set $w'=2w'_0$
and take any integer $k'\ge w'$.
The two sums in the lemma converge in
rank distance to $K_{k,w}(\phi)$ and
$K_{k',w'}(\phi')$. Indeed
Theorem~\ref{th:cutgraphwords} applies
also to the reversed parameters since
admissibility is symmetric in $S,T$.
Lower semicontinuity of height and
\eqref{eq:cutprofilerank} therefore give
\begin{align*}
 H(K_{k,w}(\phi))
     &\le 2 w'_0 (w-\mu)_+-(w-w_0)(2w'_0-\mu')_+\\
     &\le w\mu'+2w_0w'_0 .
\end{align*}
Indeed $\mu\le C_0 h=w_0/\mathrm e$ and
$\mu'\le w'_0/\mathrm e$ by \eqref{eq:cutpeakbumpint}.
Thus both positive parts can be removed. Since
$w'_0\mu=w_0\mu'$, the first upper bound actually equals
\[
                 w\mu'+2w_0w'_0-3w_0\mu'.
\]
Dropping the last term gives the stated inequality.

For $w\le2w_0$ first take
$n\ge\max(k,2w_0)$ integral. By
\eqref{eq:cutgraphsimple}, convergence
at $2w_0$ and lower semicontinuity,
\[
          H(K_{n,2w_0}(\phi))
                  \le w'_0(2w_0-\mu)_+\le 2w_0w'_0.
\]
Intersect this limit with the constant
$T_n(w)$, which cannot increase height
by submodularity and nonnegativity.
By the padding identity of
Theorem~\ref{th:cutprofile} the result
is $K_{k,w}(\phi)$ padded by zeros.
Padding preserves height by the image
inequality applied to padding and the
reverse projection. This uses padding of
the limiting graph spaces, without
interchanging inverse image and a sum.
Finally $2w_0w'_0=2\mathrm e^2 C_0^2 h^2 e^u$,
which proves \eqref{eq:cutgraphheight}.
\end{proof}

\section{Excess measured on a condition}
\label{sec:cutboxex}

\sectionopening{In this section, we express the intersection
calculation of \emph{constantterm} in terms of lengths $L_J$.
We extend the excess by rank continuity in
\eqref{eq:cutboxexc} and prove the spanning criterion
\eqref{eq:cutboxexspan} used in \S\ref{sec:cutboxsplit}.}

For a deterministic condition $J$ and a
constant space $N$ in arity $d$ put
\begin{equation}\label{eq:cutboxex}
         E_J(X,N)=L_J(X+_{\rm pr}N)-r(N)|J|.
\end{equation}
First take $X$ regular of finite height.
The spaces here can involve $S_0$. For
numerical comparisons move all spaces of a given family
off $S_0$ by one common
permutation, using the invariance in
Lemma~\ref{lem:cuttest}. Equivalently use
a transported section system, with the
same numerical operations by
\eqref{eq:cutpresentorder} and
\eqref{eq:cuttest}. Pair representatives
are placed on disjoint sites as usual.
For deterministic $J$ the resulting length is independent of
its pair representative. Indeed \eqref{eq:cutorderspack}
reduces it to a scalar length, which
depends only on the class of $J$ by
\eqref{eq:cuttestscalar}.

We first identify the two definitions of $L_J$ for arbitrary
arity. Suppose $J\in\mathcal R$ and the presentation $F$ is
supported off the auxiliary sites of the section system. Then
\begin{equation}\label{eq:cutboxexvector}
         L_J(F)=\lim_{k\to\infty}
              \operatorname{exc}(\Gamma_k(F), V_k(J)^{[1]}).
\end{equation}
For scalar presentations this follows from
\eqref{eq:cutresponsesone} and \eqref{eq:cuttestscalar}.
For positive arity $d$ apply the isomorphism of
\eqref{eq:cutorderspack}, using a site off $F$ and the
auxiliary sites. Arity zero is immediate.

This divides the ranks of the section
spaces and their intersections with
$V_k(J)^{[1]}$ by $d$. Indeed the latter
repeated space maps to $V_k(J)$ by the same matrix unit
argument as in \eqref{eq:cutwordspack}, since it avoids the
site of the isomorphism. This
proves \eqref{eq:cutboxexvector}, including
the error bound \eqref{eq:cutresponseswidth}
for the numerical $L_J$.

\subsection{Passing to the rank completion}\label{sec:r30_completion}
\sectionopening{In this subsection, we prove the continuity and padding
properties of $E_J$. The two inequalities
\eqref{eq:cutboxexupper} and \eqref{eq:cutboxexlower} will give
additivity in the last argument of the length of \S\ref{sec:cutbox}.}

For arbitrary regular $X,X'$ of finite
height and constants $N,N'$,
\begin{align}
      0\le E_J(X,N)&\le |J|\operatorname{exc}(X,N),
                                       \label{eq:cutboxexb}\\
      E_J(X,N)&\le E_J(X',N')+
        |J|\big(\operatorname{exc}(X,X')+
                      \operatorname{exc}(N',N)\big).
                                       \label{eq:cutboxexc}
\end{align}
The first inequality follows from \eqref{eq:cuttestspace},
since the sum lies between $N$ and its ordinary saturation $X+N$.
Enlarging $X$ increases $L_J$ of the sum by at most the increment
of $L_J(X)$ by submodularity. Compare through $X\cap X'$.
When $N$ increases, the same argument bounds the increase
in $L_J$ between zero and the rank
increment times $|J|$, and we subtract
exactly that latter amount. This proves
\eqref{eq:cutboxexc}. By density at the
end of \S\ref{sec:cutrr}, $E_J$ extends
uniquely to all $X\in\mathcal A$ with
the same bounds.

For the coordinate padding $i$ into a
larger arity we have
\begin{equation}\label{eq:cutboxexpad}
               E_J(iX,N)=E_J(X,i^{-1}N).
\end{equation}
To see this set $P=iX$ and $D=\operatorname{im}i$
on the full space.

Use presentation sums in the following
calculation, first for finite height.
Submodularity gives
\[
 L_J(P+N)+L_J(D)
       \ge L_J(D+N)+L_J(P+(D\cap N)).
\]
Indeed the intersection contains the last
operand. Since $D,N$ are constant,
$L_J(D+N)-L_J(D)=L_J(N)-L_J(D\cap N)$.
The reverse bound for $L_J(P+N)$ follows
by applying submodularity to
$P+(D\cap N)$ and $N$. This proves
the equality with $N$ replaced by
$D\cap N$ after subtracting the respective
constant terms. Removing zero coordinates
does not change $L_J$, giving
\eqref{eq:cutboxexpad}. Pass by continuity.

For any constant spaces $N,M$ we have
\begin{align}
      E_J(X,N\cap M)&\le E_J(X,N)+E_J(X,M),
                                       \label{eq:cutboxexupper}\\
      E_J(X,N\cap M)&\ge E_J(X,N)+E_J(X\cap N,M).
                                       \label{eq:cutboxexlower}
\end{align}
For the first apply submodularity to
$X+N$ and $X+M$ and use the ordinary
constant sum $N+M$ below their sum.
For the second apply it to $X+(N\cap M)$
and $N$, whose intersection contains
$(X\cap N)+(N\cap M)$. This gives
the claimed lower bound with
$E_J(X\cap N,N\cap M)$ in place of the
last term, which suffices by monotonicity.
Both inequalities pass to the limit.

\subsection{A formula for the image of a presentation}\label{sec:r30_image}
\sectionopening{In this subsection, we compare the length with the excess
of the actual image of the sections. We need both the limit and
the finite inequality in Lemma~\ref{lem:r30_image}.}

For $F=(Z,f)$ allow also
$E_J(F,N)=L_J(F+N)-r(N)|J|$ on
presentations, without any extension by
continuity in their saturations.

\begin{lem}\label{lem:r30_image}
Suppose $J\in\mathcal R$ and $Z,N$ avoid the auxiliary sites.
Then
\begin{align}
 E_J(F,N)&=\lim_{l\to\infty}
      \operatorname{exc}\big(f^{[l]}\Gamma_l(Z),
                         V_l(J)^{[1]}+N^l\big),\label{eq:cutboxexmap}\\
 \operatorname{exc}\big(f^{[l]}\Gamma_l(Z),
                  V_l(J)^{[1]}+N^l\big)&\le E_J(F,N)
                         \qquad(l\ge |J|).\label{eq:cutboxexfinite}
\end{align}
\end{lem}
\begin{proof}
The space $f^{[l]}\Gamma_l(Z)+N^l$ is
contained in $\Gamma_l(F+N)$. The rank
difference tends to zero. The former
rank is
\[
            r(\Gamma_l(Z))+l r(N)-r(\Gamma_l(R)),
\]
where $R$ is the kernel of $(f,1)$ on
$Z\times N$, by the section identities.
Use \eqref{eq:cutpresentasym} on all
three spaces and $F+N$, with
$H(F+N)=H(Z)-H(R)$. Also for $l\ge |J|$
the excess of $N^l$ over $V_l(J)^{[1]}$
is $r(N)|J|$ by independent supports.
Indeed, writing $A=f^{[l]}\Gamma_l(Z)$, $B=N^l$ and
$V=V_l(J)^{[1]}$, modularity gives
\[
 \operatorname{exc}(A,V+B)
   =\operatorname{exc}(A+B,V)-\operatorname{exc}(B,V).
\]
The first term is bounded above by the excess for $\Gamma_l(F+N)$
and differs from it by $o(1)$ by the rank calculation.
Apply \eqref{eq:cutboxexvector} and \eqref{eq:cutresponseswidth}.
\end{proof}

\subsection{Spanning at depth zero}\label{sec:r30_spanning}
\sectionopening{In this subsection, we prove that a spanning estimate on the
coincidence set suffices for \eqref{eq:cutboxexspan}. We specify
the order of the choices because some constants depend on $y$.}

Let $\alpha\in L^1(\R)$ be nonnegative and fix $y$ generic
for the representation of $J=D(\alpha)(y)$ and the identities of
\S\ref{sec:cutposition}. After choosing $y$, collect the
approximations defining $D(\alpha)$, all required constants, the
expressions approximating the spaces and the maps used below into
one countable family before constructing the common representation.
Use the comparisons $\rho_v$ of Proposition~\ref{prop:cutbottom}
for that family. The support of the function
$J(v)$ lies in the coincidence set by
\eqref{eq:cutprofile}.

If $Z$ is a finite expression in the
domain of $y$ together with its image
$fZ$, then
\begin{equation}\label{eq:cutboxexsat}
                    E_J((Z,f),N)=E_J(fZ,N).
\end{equation}
Indeed at a coincidence of offset $s$,
\eqref{eq:cutonesheetagree} identifies
$\rho_v Z$ with the comparison of the
constant $y(Z_{-s})$, and similarly for
$fZ$. Linearity of evaluation on its
domain and exactness on constants show
that $f\rho_v Z=\rho_v(fZ)$. Thus
$s_{(Z,f)}(v)=r(fZ)$ there. As the order
distribution increases to at most this
value, \eqref{eq:cutordersint} gives
$L_J((Z,f))=r(fZ)|J|=L_J(fZ)$. Since $(Z,f)\le fZ$, adjoining
$N$ preserves equality. Indeed the increment from $(Z,f)+N$ to
$fZ+N$ is nonnegative and at most the original increment by
submodularity.

\begin{lem}\label{lem:r30_span}
Suppose $X_1,X_2\subseteq X$ in
$\mathcal A_0$, $X_1\subseteq N$, and
for almost every $v$ with $J(v)>0$
we have
\begin{equation}\label{eq:cutboxexfill}
          r(\rho_v X_1+\rho_v X_2)\ge r(X)-\epsilon .
\end{equation}
Then
\begin{equation}\label{eq:cutboxexspan}
             E_J(X,N)\le E_J(X_2,N)+\epsilon |J|.
\end{equation}
\end{lem}
\begin{proof}
For finite expressions the rank in
\eqref{eq:cutboxexfill} is the initial
order distribution of $F=X_1+_{\rm pr}X_2$.
Thus $L_J(F)\ge(r(X)-\epsilon)|J|$.
By $F\le X$ and submodularity,
\[
         L_J(X+_{\rm pr}N)-L_J(F+N)
                      \le L_J(X)-L_J(F)\le\epsilon |J|.
\]
But $F+N=X_2+_{\rm pr}N$. For the
general case approximate all three spaces
by finite expressions, intersecting the
approximants to $X_i$ with the approximant
to $X$ and, for $X_1$, also with $N$.
Include this countable family and the addition maps in the
comparison. The rank
error in \eqref{eq:cutboxexfill} is $o(1)$
uniformly in the comparisons by contraction
of rank distance. Use \eqref{eq:cutboxexc}.
\end{proof}

In \S\ref{sec:cutboxsplit}, \eqref{eq:cutboxexfill} is verified in the
representation containing these approximations, by rank
inequalities valid for every such comparison at a coincidence.

\section{A length associated to three functions}
\label{sec:cutbox}

\sectionopening{In this section, we define a length $\Lambda$ for
three nonnegative functions in $L^1(\R)$.
Proposition~\ref{prop:cutbox} gives its two translation laws.
Lemma~\ref{lem:r30_limits} specifies the order of the limits used in
\S\ref{sec:cutboxsplit}.}

For $\phi\ge0$ in $L^1(\R)$ write $m(\phi)=\int_\R\phi$.
With the notation of \S\ref{sec:cutprofile} put
\begin{equation}\label{eq:cutbox}
 \begin{split}
  \Lambda_k(\psi;\alpha,\beta)
      &=\int_\R\int_0^{\alpha(\theta)}
             \delta\big(K_k(\psi),K_k(\tau_{-\theta}\beta);h\big)
                                               \,dh\,d\theta,\\
  \Lambda(\psi;\alpha,\beta)&=\sup_{k\ge1}\Lambda_k(\psi;\alpha,\beta).
 \end{split}
\end{equation}
The integrand is measurable by right
continuity in depth and continuity in
the spaces. Here $u\mapsto\tau_u\phi$ is continuous
from $\R$ to $L^1(\R)$ for $\phi\in L^1(\R)$,
first for interval indicators and then by approximation.

\begin{prop}\label{prop:cutbox}
Generically in $y$, simultaneously for
any countable family of triples,
\begin{equation}\label{eq:cutboxid}
       \Lambda_k(\psi;\alpha,\beta)
           =E_{D(\alpha)(y)}\big(K_k(\psi),yK_k(\beta)\big).
\end{equation}
The supremum in \eqref{eq:cutbox} is an
increasing limit and
\begin{align}
  0\le\Lambda(\psi;\alpha,\beta)&\le
         \Lambda(0;\alpha,\beta)=m(\alpha)m(\beta),
                                           \label{eq:cutboxbd}\\
  |\Lambda(\psi;\alpha,\beta)-\Lambda(\chi;\alpha,\beta)|
          &\le m(\alpha)\|\psi-\chi\|_1. \label{eq:cutboxlip}
\end{align}

Both $\Lambda$ and $m(\alpha)m(\beta)-\Lambda$
are nondecreasing in each of $\alpha,\beta$,
and $\Lambda$ is nonincreasing in $\psi$.
It adds over disjoint parts of $\alpha$.
With $P_u\alpha=e^u\tau_{-u}\alpha$ we have
\begin{align}
 \Lambda(\psi;\tau_u\alpha,\tau_u\beta)&=\Lambda(\psi;\alpha,\beta),
                                               \label{eq:cutboxshift}\\
 \Lambda(\tau_u\psi;P_u\alpha,\beta)&=e^u\Lambda(\psi;\alpha,\beta).
                                               \label{eq:cutboxpull}
\end{align}
\end{prop}
\begin{proof}
In \eqref{eq:cutdriftmeasure} we may first
place both spaces on common sites off $S_0$. Choose finite
approximating expressions first and move the countable union of
their supports and the supports of their generators by the same
permutation. The left side, computed on $X,yY$, is unchanged
since $y$ commutes with permutations and the length is invariant
under simultaneous permutation.
The right side is unchanged by the
construction of $\delta$. Approximate
both spaces in rank and choose a generic point $y$ whose
domain contains the original and moved expressions as well as
their limits. The error tends to zero by
\eqref{eq:cutboxexc} on the left and
\eqref{eq:cutdriftcont} on the right,
uniformly in depth before integration
on that side. This proves
\eqref{eq:cutboxid} by the translation
formula for the graph kernels.

If $i$ pads from $j$ to $k$, then
$i^{-1}K_k(\beta)=K_j(\beta)$ by generic
evaluation and the padding property of
$V_k$. In fact one can intersect with
$T_k(j)$, the entire image of padding,
and use Theorem~\ref{th:cutprofile}.
Thus \eqref{eq:cutboxexpad} and monotonicity
in the first space give the increase in $k$.

The integrand in \eqref{eq:cutbox}
lies between zero and $m(\beta)$.
Indeed it is at most the codimension of
$K_k(\tau_{-\theta}\beta)$ by comparison
with the full first space in
\eqref{eq:cutdriftcont}. For full first
space the value at depth zero is already
this codimension, and it cannot grow,
since the distribution function in
\eqref{eq:cutdrift} is at most the target arity.
This upper bound passes to
the rank completion. The codimension
is $\min(k,m(\beta))$. This proves
\eqref{eq:cutboxbd}, the two monotonicities
in $\alpha$ and disjoint additivity in
that variable. For $\beta\le\beta'$ the
second kernel decreases and the increment
is bounded by its rank drop, at most
$m(\beta')-m(\beta)$, by
\eqref{eq:cutdriftcont} and
\eqref{eq:cutprofileexc}. This gives both
monotonicities in $\beta$. The argument
with the first space gives
\eqref{eq:cutboxlip} and monotonicity in
$\psi$. In particular, by comparison through
$\min(\alpha,\alpha')$,
\[
 |\Lambda(\psi;\alpha,\beta)-\Lambda(\psi;\alpha',\beta)|
   \le m(\beta)\|\alpha-\alpha'\|_1,
\]
and similarly in $\beta$.

For \eqref{eq:cutboxshift} change the
integration variable to $\theta-u$.
For \eqref{eq:cutboxpull} use
$\theta'=\theta+u$, $h'=e^{-u}h$.
Now both spaces in the integrand are
translates by $u$ of those at $\theta'$.
Apply \eqref{eq:cutdrifttr}. These
identities hold before the width limit.
\end{proof}

\subsection{Approximation in the order of the two limits}\label{sec:r30_limits}
\sectionopening{In this subsection, we approximate a graph kernel by images
of sections. Lemma~\ref{lem:r30_limits} gives a uniform upper
bound, but for the lower bound we first fix a smaller width $j$.}

Choose moving presentations
\[
                I_n(y)=(Y_n\cap yB_n,f_n)
                           \longrightarrow D(\psi)(y)
\]
in the sense of \eqref{eq:cutthresholdapprox}
generically. Here $Y_n$ is regular of finite
height, $B_n\in\mathcal A_0$, both off
$S_0$, in common arity $d_n$, and the
target has arity one. Set
\[
       G_{nk}=\Gamma_k(Y_n)\cap B_n^k,\qquad
       S_{nk}=f_n^{[k]}G_{nk}\ \in\mathcal A_0 .
\]
Thus $S_{nk}$ uses the image in width $k$ itself.

\begin{lem}\label{lem:r30_limits}
For fixed $j$ we have
\begin{align}
  \lim_n\sup_{k\ge1}\operatorname{exc}(S_{nk},K_k(\psi))&=0,
                                               \label{eq:cutboxup}\\
  \lim_n\limsup_{k\to\infty}
         \operatorname{exc}(i_{jk}K_j(\psi),S_{nk})&=0 .
                                               \label{eq:cutboxdown}
\end{align}
In the second line only $k\ge j$ are used.
\end{lem}
\begin{proof}
Take one
generic evaluation with all the required
identities and put $D=D(\psi)(y)$.
Then
\[
          yG_{nk}=\Gamma_k(Y_n\cap yB_n),
       \qquad yS_{nk}\subseteq\Gamma_k(I_n(y)).
\]
By \eqref{eq:cutresponseswidth} the excess
in \eqref{eq:cutboxup} is at most
$L_D(I_n(y))$, which tends to zero
by \eqref{eq:cutresponsesone} and
\eqref{eq:cutthresholdapprox}.
For fixed $n,j$ the spaces
$i_{jk}^{-1}(yS_{nk})$ increase to
$\Gamma_j(I_n(y))$ in rank, exactly by
\eqref{eq:cutpresentsection}.

Thus the inner upper limit in the second
line is
$\operatorname{exc}(V_j(D),\Gamma_j(I_n(y)))$,
which tends to zero by
Proposition~\ref{prop:cutresponseslimit}.
\end{proof}

For $J=D(\alpha)(y)$ and $N_k=yK_k(\beta)$
these assertions give generically
\begin{align}
 \limsup_n\ \sup_k E_J(S_{nk},N_k)&\le\Lambda(\psi;\alpha,\beta),
                                       \label{eq:cutboxlimup}\\
 \liminf_n\ \liminf_{k\to\infty} E_J(S_{nk},N_k)
                                   &\ge\Lambda(\psi;\alpha,\beta).
                                       \label{eq:cutboxlimlow}
\end{align}
Indeed use \eqref{eq:cutboxexc} and
\eqref{eq:cutboxid} for the first. For
the second, for $k\ge j$ we have
\[
 \begin{aligned}
 \Lambda_j(\psi;\alpha,\beta)
  &=E_J(i_{jk}K_j(\psi),N_k)\\
  &\le E_J(S_{nk},N_k)
      +|J|\operatorname{exc}(i_{jk}K_j(\psi),S_{nk}).
 \end{aligned}
\]
The equality uses \eqref{eq:cutboxexpad} and $i_{jk}^{-1}N_k=N_j$.
Take the lower limit in $k$, then in $n$, using
\eqref{eq:cutboxdown} for the error. Only then take the supremum
over $j$. No uniform approximation from below is required.

\section{Separating conditions with disjoint supports}
\label{sec:cutboxsplit}

\sectionopening{In this section, we prove the disjointness and
additivity formulas of Theorem~\ref{th:cutboxsplit} by applying
Lemma~\ref{lem:r30_span} before passage to the limit.
Corollary~\ref{cor:r30_local} gives a quantitative form of
locality that will be useful in \S\ref{sec:cutboxdensity}.}

Two nonnegative functions are called disjoint if their pointwise
minimum vanishes almost everywhere. All the assertions below are
independent of representatives.

\begin{thm}\label{th:cutboxsplit}
Suppose that for almost every $\theta$
with $\alpha(\theta)>0$ the functions
$\beta$ and $\tau_\theta\chi$ are disjoint.
Then
\begin{equation}\label{eq:cutboxsplit}
              \Lambda(\psi\vee\chi;\alpha,\beta)
                              =\Lambda(\psi;\alpha,\beta).
\end{equation}
Also, if $\beta$ and $\chi$ are disjoint,
\begin{equation}\label{eq:cutboxadd}
          \Lambda(\psi;\alpha,\beta+\chi)
           =\Lambda(\psi;\alpha,\beta)+\Lambda(\psi;\alpha,\chi).
\end{equation}
\end{thm}

\begin{proof}
Use $J,N_k,G_{nk},S_{nk}$ as in
\S\ref{sec:cutbox}. We prove in the
first case with $U_k=K_k(\chi)$ and
in the second with $U_k=yK_k(\chi)$
that generically
\begin{equation}\label{eq:cutboxsplitone}
  \Lambda(\psi;\alpha,\beta)\le
       \liminf_{k\to\infty} E_J(K_k(\psi)\cap U_k,N_k).
\end{equation}
We first estimate ranks in the domain of $f_n^{[k]}$, where we
can use the section estimate before applying the map.

Fix $n$ and omit it from $Y,B,G_k,S_k,d,f$.
Let $Z(y)=Y\cap yB$ and write $r_0=r(Z(y))$
for its generic rank. Generically for all
$u\in\R$,
\[
             y^u G_k=\Gamma_k(Z(y^u)),\qquad
                  y^u S_k=f^{[k]} y^u G_k .
\]

Moreover $r(Z(y^u))$, $H(Z(y^u))$ and
$h^1(Z(y^u),j)$ for integral $j\ge1$
are independent of $u$ and of the generic
point. This follows from
Theorem~\ref{th:cutgenerickernel} for
the identity map, and the ranks of the displayed sections.
For $M=m(\beta)+m(\chi)$ and $k$ large we may therefore take
\[
 \eta_k=h^1(Z(y),\lfloor k-M\rfloor)\longrightarrow0 .
\]
Since $h^1$ is nonincreasing, this bounds
$h^1(Z(y^u),k-M)$ simultaneously for every $u$. The sequence may
depend on the fixed index $n$.

Define
\[
        G_1=G_k\cap N_k^{[1]},\qquad
        G_2=G_k\cap U_k^{[1]} .
\]
The repetitions are in $d$ columns. We have
\begin{equation}\label{eq:cutboxsplitranks}
      r(G_k)-r(G_1)\le r_0 m(\beta),\qquad
      r(G_k)-r(G_2)\le r_0 m(\chi).
\end{equation}
Indeed, after fixing $y$ choose a second generic evaluation
whose domain contains $G_k$ and the spaces $N_k,U_k$ for all
integer $k$. This requires only countably many additional spaces.
The image of $G_k$ is the section space of $Z$ there.
The constant $N_k=V_k(D(\beta)(y))$
is fixed. The image of $U_k$ is likewise
a vanishing space for a condition of size
$m(\chi)$, by evaluation if $U_k$ was
the original kernel, and by constancy
otherwise. Now use \eqref{eq:cutresponseswidth},
\eqref{eq:cutboxexvector} and
\eqref{eq:cuttestspace}. The use of this
second evaluation avoids requiring $y$
to be linear on a domain containing both
a kernel and its own value there.

At a coincidence write $\rho=\rho_v$
and $\theta=-s_y(v)$. By
\eqref{eq:cutonesheetagree}, $\rho G_k$
is the comparison of the constant
$\Gamma_k(Z(y^\theta))$.
Similarly $\rho U_k$ is the comparison of
$V_k(D_2)$ where
\[
       D_2=D(\chi)(y^\theta)\quad\hbox{in the first case},
          \qquad D_2=D(\chi)(y)\quad\hbox{in the second}.
\]
Put $D_1=D(\beta)(y)$. In either case
\[
                      |D_1\vee D_2|=M
\]
for almost every $v$ with $J(v)>0$.
For the first case, the exception in
$\theta$ pulls back to a null set there
by \eqref{eq:cutprofilemeasure} and
positivity of $w_y$. For the
size formula at all the
required shifts $\theta$, take an integer $l>M$.
The intersection of $V_l(D_1)$ and
$V_l(D_2)$ is the evaluation under $y$
of the intersection of $K_l(\beta)$ and
$K_l(\tau_\theta\chi)$ in the first case,
and of $K_l(\beta)$ and $K_l(\chi)$ in the
second. This uses
Proposition~\ref{prop:cutmotiongeneric}
and the translation stability of the
domain. The intersection has rank $l-M$
by Theorem~\ref{th:cutprofile}. Compare
with \eqref{eq:cutmotionmeet} to get the
assertion.

By order preservation, $\rho G_1\cap\rho G_2$
lies in the intersection of $\rho G_k$
with both compared repeated conditions.
All three ambient spaces can now be
represented by constants, on which the
comparison is exact. Thus
\begin{align*}
 r(\rho G_1\cap\rho G_2)
    &\le r\big(\Gamma_k(Z(y^\theta))\cap
                                    V_k(D_1\vee D_2)^{[1]}\big)\\
    &\le r(G_k)-r_0 M+\eta_k
\end{align*}

by the other bound in \eqref{eq:cutresponseswidth}, since
$L_{D_1\vee D_2}(Z(y^\theta))=r_0 M$ by \eqref{eq:cuttestspace}.
Subtracting this intersection rank from the sum of the lower
bounds in \eqref{eq:cutboxsplitranks} gives
\[
                     r(\rho G_1+\rho G_2)\ge r(G_k)-\eta_k.
\]
Since $G_k,S_k$ are both in the domain,
$f^{[k]}\rho G_k=\rho S_k$, by comparison
with their constant values at $y^\theta$.
The images of $\rho G_1,\rho G_2$ are
contained in $\rho(S_k\cap N_k)$ and
$\rho(S_k\cap U_k)$, respectively, by
the scalar image inclusion and order.
Taking images cannot increase the rank
deficit. Apply Lemma~\ref{lem:r30_span} with $X=S_k$,
$X_1=S_k\cap N_k$ and $X_2=S_k\cap U_k$ to get
\[
         E_J(S_k,N_k)\le E_J(S_k\cap U_k,N_k)+\eta_k |J|.
\]
Here $n$ is fixed. The bounds hold with
the additional comparisons in the proof of
\eqref{eq:cutboxexspan}, since only order,
ranks, the constant identities and
\eqref{eq:cutonesheetagree} were used
at a coincidence.

Restore $n$. In the last inequality
replace $S_{nk}$ on the right by
$K_k(\psi)$, with an additional upper
error at most
$|J|\operatorname{exc}(S_{nk},K_k(\psi))$
by \eqref{eq:cutboxexc} and contraction
under intersection. Use
\eqref{eq:cutboxlimlow}, first sending
$k\to\infty$ and then $n\to\infty$,
and \eqref{eq:cutboxup}. This proves
\eqref{eq:cutboxsplitone}.

In the first case apply the intersection
formula of Theorem~\ref{th:cutprofile}
to obtain \eqref{eq:cutboxsplit}, since the
opposite inequality follows by monotonicity.
In the second case
$N_k\cap U_k=yK_k(\beta+\chi)$.
Use \eqref{eq:cutboxexlower} with $U_k$
first and $N_k$ second. The lower limit
in \eqref{eq:cutboxsplitone} supplies the
term $\Lambda(\psi;\alpha,\beta)$ after
the term $\Lambda(\psi;\alpha,\chi)$.
The upper bound follows immediately
from \eqref{eq:cutboxexupper}.
\end{proof}

In particular, if $\psi(\rho-\theta)\le
\psi'(\rho-\theta)$ for almost every
$(\theta,\rho)$ with
$\alpha(\theta)\beta(\rho)>0$, then
\begin{equation}\label{eq:cutboxlocal}
       \Lambda(\psi';\alpha,\beta)\le\Lambda(\psi;\alpha,\beta).
\end{equation}
Apply \eqref{eq:cutboxsplit} with initial
function $\psi'$ and additional function
$\chi=\psi\mathbf1_{\{\psi>\psi'\}}$.
Fubini gives the required disjointness.
Since $\psi'\vee\chi\ge\psi$, monotonicity
proves \eqref{eq:cutboxlocal}.

\begin{cor}\label{cor:r30_local}
For nonnegative integrable functions on the line put
$d=(\psi-\psi')_+$. Then
\[
 \Lambda(\psi';\alpha,\beta)-\Lambda(\psi;\alpha,\beta)
 \le \int_{\R^2}\alpha(\theta)
       \min\{\beta(\rho),d(\rho-\theta)\}\,d\rho\,d\theta .
\]
\end{cor}
\begin{proof}
First take bounded step functions with bounded support, constant
on finitely many intervals. Partition an interval containing the
support of $\alpha$ into intervals $I$ of length at most $h$.
Write $\alpha_I=\alpha\mathbf1_I$, choose $x\in I$ and put
\[
 A=\{\rho:\beta(\rho)>d(\rho-x)\}.
\]
The number of intervals comprising $A$ is bounded independently of
$x$ by the number of endpoints in the two step functions plus one,
using half-open intervals throughout.

By additivity we can treat $\alpha_I$ separately and split $\beta$
between $A$ and its complement. On $A^c$ the difference is bounded
above by $m(\alpha_I)\int_{A^c}\beta$ by \eqref{eq:cutboxbd}.
On $A$ replace $\psi'$ by $\psi'+d\mathbf1_{A-I}$, where
$A-I=\{\rho-\theta:\rho\in A,\ \theta\in I\}$.
Then $\psi'+d\mathbf1_{A-I}\ge\psi$ on $A-I$, since $d=(\psi-\psi')_+$.
By \eqref{eq:cutboxlocal} and \eqref{eq:cutboxlip} the contribution
from $A$ is therefore at most $m(\alpha_I)\int_{A-I}d$.
The set $A-I$ contains $A-x$ and adds length at most $2h$ per
interval. Thus the sum of these bounds is at most
\[
 m(\alpha_I)\left(\int_\R
        \min\{\beta(\rho),d(\rho-x)\}\,d\rho+O(h)\right),
\]
with a constant independent of $I$ and $x$. For $m(\alpha_I)>0$
average this bound in $x$ against $\alpha_I(x)\,dx/m(\alpha_I)$.
Intervals of zero mass contribute nothing. Summing gives the
claimed integral plus $O(h)m(\alpha)$. Let $h\downarrow0$.

Finally approximate all four functions in $L^1$ by such step
functions as in \S\ref{sec:cutprofile}. The left side is continuous
by Proposition~\ref{prop:cutbox}. On the right, the inner integral
is at most $m(\beta)$ and changes by at most the sum of the
$L^1$ changes in $\beta,\psi,\psi'$, uniformly in $\theta$.
This proves the assertion in general.
\end{proof}

\section{Exchanging the two factors}
\label{sec:cutboxswap}

\sectionopening{In this section, we prove Theorem~\ref{th:r31_exchange}
by imposing both systems of section conditions on a single array.
The identity determines the symmetry and scaling of the density
in Theorem~\ref{th:cutboxdensity}.}

\begin{thm}\label{th:r31_exchange}
Let $q_t$ be as in \eqref{eq:cutpeakbump}.
For $t_1<t<\gamma_B$, $z,z'\in\R$ and nonnegative
integrable functions $\alpha,\beta$ on $\R$, we have
\begin{equation}\label{eq:cutboxswap}
 \Lambda(e^z\tau_{z'-z}q_t;\alpha,\beta)
          =\Lambda(e^{z'}\tau_{z-z'}q_t;\beta,\alpha).
\end{equation}
\end{thm}

\subsection{One system of equations}\label{sec:r31_common}
\sectionopening{In this subsection, we prove the finite presentation identity
\eqref{eq:cutboxswapone} and pass to the limit in
\eqref{eq:cutboxswappair}.}

Let $Y,Z$ be finite expressions of common
arity $d$ off $S_0$ and $f$ a scalar linear form
in $d$ variables. The presentations
\[
                  (Y\cap yZ,f),\qquad (Z\cap yY,f)
\]
give two families of ordinary spaces,
\[
    S_k=f^{[k]}(\Gamma_k(Y)\cap Z^k),\qquad
    R_l=f^{[l]}(\Gamma_l(Z)\cap Y^l).
\]
The generators of $Y,Z$ are constants and permuted
translates of $A_0$, supported off $S_0$. For a generic $y$ put
\[
      J=D(\alpha)(y),\quad J'=D(\beta)(y),\qquad
      N_k=V_k(J'),\quad M_l=V_l(J).
\]
\begin{lem}\label{lem:r31_sup}
With positive integer widths we have
\begin{equation}\label{eq:cutboxswapone}
       \sup_{k\ge |J'|} E_J(S_k,N_k)
                   =\sup_{l\ge |J|} E_{J'}(R_l,M_l).
\end{equation}
\end{lem}
\begin{proof}

Transport the second section system to
sites $S'_0$ disjoint from $S_0$ by a
permutation fixing the supports of $Y,Z$ pointwise.
Denote transported spaces by primes.
In particular $M'_l=V'_l(J)$ since
permutation of the approximating
presentations does not change the
condition. The value of $E_{J'}(R'_l,M'_l)$
is therefore unchanged. Choose $y$ containing in
its domain all the finitely constructed
spaces at the two sets of widths,
including the transported expressions.

Consider the arrays $(x_{ij})_{1\le i\le k,\,1\le j\le l}$
with $d$ coordinates at each position, subject to
\[
  (x_{ij})_{i=1}^k\in\Gamma_k(Y)\quad(1\le j\le l),
  \qquad (x_{ij})_{j=1}^l\in\Gamma'_l(Z)\quad(1\le i\le k).
\]
Denote their image under $(x_{ij})\mapsto(f(x_{ij}))$ by $U_{kl}$.
Put
\[
       u_{kl}=\operatorname{exc}
              (U_{kl},\,N_k^{[1]}+(M'_l)^{[2]}),
\]
where the summands restrict the $i$ and $j$ coordinates,
respectively. For fixed $k$ the domain
$G_k=\Gamma_k(Y)\cap Z^k$ is a finite
expression. Consequently \eqref{eq:cutboxexsat}
identifies the value for $(G_k,f^{[k]})$
with $E_J(S_k,N_k)$. Taking primed sections of
$G_k$ before applying $f^{[k]}$ gives exactly the array
conditions just described. This follows
by intersecting with the repeated constant
$\Gamma_k(Y)$ in the primed system, as
in Lemma~\ref{lem:cutgraphswap}.
By Lemma~\ref{lem:r30_image}, the terms $u_{kl}$ converge
as $l\to\infty$ and none with $l\ge |J|$ exceeds the limit.
Thus
\[
     E_J(S_k,N_k)=\lim_{l\to\infty}u_{kl}
                          =\sup_{l\ge|J|}u_{kl}.
\]

The transposed calculation with unprimed
sections of $\Gamma'_l(Z)\cap Y^l$ gives
\[
      E_{J'}(R'_l,M'_l)=\lim_{k\to\infty}u_{kl}
                              =\sup_{k\ge|J'|}u_{kl}.
\]
Both suprema in \eqref{eq:cutboxswapone} are therefore
the supremum of $u_{kl}$ over the same set of pairs $(k,l)$.
\end{proof}

If a sequence of such pairs of
presentations tends generically to
$D(\psi)(y)$ and $D(\psi')(y)$ in the
sense of \eqref{eq:cutthresholdapprox},
then
\begin{equation}\label{eq:cutboxswappair}
                \Lambda(\psi;\alpha,\beta)=
                                \Lambda(\psi';\beta,\alpha).
\end{equation}
Indeed choose $y$ for this countable family of systems.
For each member of the sequence, Lemma~\ref{lem:r31_sup}
identifies the two suprema. Their lower cutoffs are the
fixed masses $m(\beta)$ and $m(\alpha)$. On each side
\eqref{eq:cutboxlimup} bounds the upper limit of the suprema,
whereas \eqref{eq:cutboxlimlow} bounds their lower limit
by first letting the width tend to infinity. These bounds coincide.

\subsection{Simultaneous sums and intersections}\label{sec:r31_paired}
\sectionopening{In this subsection, we deduce Theorem~\ref{th:r31_exchange}
by using the same sequence of sums and intersections for both
presentations in \eqref{eq:cutboxswappair}.}

\begin{proof}[Proof of Theorem~\ref{th:r31_exchange}]
Start with $P=P^B_y(z,z')$, whose reverse is
$P^B_y(z',z)$. The first presentation has
\[
          Y=B_z\times W',\qquad Z=W'\times B_{z'},
                        \qquad f(x,x')=x+x'.
\]
Interchanging $Y$ and $Z$ gives the reverse presentation
after interchanging the two coordinates. This description persists
under simultaneous sums and intersections.

Indeed, given $(Y_i,Z_i,f_i)$ for $i=1,2$, put
$Y=Y_1\times Y_2$, $Z=Z_1\times Z_2$. For a sum use
$f_1(x_1)+f_2(x_2)$ on the product. For an intersection put
\[
 H=\{(x_1,x_2):f_1(x_1)=f_2(x_2)\}
\]
and use $f_1(x_1)$ on the pair $Y\cap H,Z\cap H$.
The scalar equation defining $H$ is fixed by evaluation,
so $(Y\cap H)\cap y(Z\cap H)=(Y\cap yZ)\cap H$,
and likewise in reverse order. The permutations giving disjoint
copies fix $S_0$ and act on both members of the pair at once.

Apply Theorem~\ref{th:cutthreshold}
with the same binary choices to the two
systems. The threshold $a$ is the same
uniform variable for both. For almost
every path with $t=1-a\in(t_1,\gamma_B)$
both approximations hold generically.
Indeed fix a point where the ranks and
heights for all finite sequences of choices
on independent copies are generic on both
sides. At that point both almost sure
conclusions apply, since $a$ lies below
both saturation ranks by
\eqref{eq:cutpeakcork}. The moment
argument of Theorem~\ref{th:cutmotionlevel}
transfers the three convergence assertions for each
such path throughout the common generic set.

For each of these paths we can now
impose \eqref{eq:cutpeakidentify}
at its particular $t$ in both orders.
Equation~\eqref{eq:cutboxswappair} gives
\eqref{eq:cutboxswap} at that $t$ for
every $\alpha,\beta$, choosing the generic point for
\eqref{eq:cutboxswappair} separately for each pair of functions.
Since $a$ is uniform, the resulting levels $t$ are dense in $(t_1,\gamma_B)$
for fixed $z,z'$. For $s\downarrow t$,
$q_s\uparrow q_t$ pointwise by the
strict level sets $\{h:S(\sigma,h)>s\}$,
hence in $L^1$ by boundedness and compact
support of $q_t$. Use \eqref{eq:cutboxlip}
to conclude \eqref{eq:cutboxswap} for
every $t$.
\end{proof}

\section{An integral formula with a continuous density}
\label{sec:cutboxdensity}

\sectionopening{In this section, we construct the density of
Theorem~\ref{th:cutboxdensity} by subdivision. Corollary~\ref{cor:r30_local}
controls its first argument. Theorem~\ref{th:r31_exchange}
gives its symmetry, which we use in Corollary~\ref{cor:cutboxthinadj}.}

\begin{thm}\label{th:cutboxdensity}
There is a continuous function
$\ell:[0,\infty)^3\to[0,\infty)$ such that
\begin{equation}\label{eq:cutboxdensity}
 \Lambda(\psi;\alpha,\beta)=
   \int_{\R^2} e^\sigma
    \ell\big(\psi(\sigma),e^{-\sigma}\alpha(\theta),
                           \beta(\theta+\sigma)\big)\,d\sigma\,d\theta .
\end{equation}
It is symmetric in its last two arguments,
nonincreasing in its first, and
\begin{align}
   0\le\ell(c,a,b)&\le\ell(0,a,b)=ab,
                                      \label{eq:cutboxdensityb}\\
   \ell(rc,ra,rb)&=r^2\ell(c,a,b)\qquad(r>0),
                                      \label{eq:cutboxdensityhom}\\
   |\ell(c,a,b)-\ell(c',a,b)|&\le\min(a,b)|c-c'|.
                                      \label{eq:cutboxdensitylip}
\end{align}
Both $\ell(c,a,b)$ and $ab-\ell(c,a,b)$
are nondecreasing in $a,b$.
\end{thm}

\begin{proof}
For two bounded half-open intervals $A,B$
of positive lengths put
\[
 F(c,a,b;A,B)=
        \Lambda(c\mathbf1_D;a\mathbf1_A,b\mathbf1_B),
\]
where $D$ is any compact interval containing
$B-A=\{\rho-\theta:\theta\in A,\rho\in B\}$.
By \eqref{eq:cutboxlocal} the result is
independent of $D$. Using the same $D$
for subdivisions proves separate additivity
in the intervals by Theorem~\ref{th:cutboxsplit}
and Proposition~\ref{prop:cutbox}.

Let $I_h=[0,h)$ and
$d_h(c,a,b)=h^{-2}F(c,a,b;I_h,I_h)$.
By \eqref{eq:cutboxshift} and
\eqref{eq:cutboxpull}, for $u=y-x$,
\begin{equation}\label{eq:cutboxdensitymove}
      h^{-2}F(c,a,b;I_h+x,I_h+y)
                          = e^u d_h(c,e^{-u}a,b).
\end{equation}
Indeed shift both intervals by $-y$,
then use $P_u$ on $(e^{-u}a)\mathbf1_{I_h}$,
shifting also the difference interval
by $u$. As both $d_h$ and $ab-d_h$
increase with $a,b$, the right hand side
differs from $d_h(c,a,b)$ by at most
$ab|e^u-1|$. For instance, for $u\ge0$
the change is between
$(e^u-1)(d_h(c,a,b)-ab)$ and
$(e^u-1)d_h(c,a,b)$, and the bounds
are interchanged for $u<0$.

Subdivide $I_h$ in both variables into
$n$ equal intervals. Averaging
\eqref{eq:cutboxdensitymove} gives
\[
                  |d_h-d_{h/n}|\le ab(e^h-1).
\]
In particular $d_{2^{-j}}$ has a limit
$\ell$ as $j\to\infty$, uniformly for
bounded $a,b$ and all $c$. The order
properties and \eqref{eq:cutboxdensityb}
follow at once. For $c\ge c'$ take $D=[-h,h]$ and
apply Corollary~\ref{cor:r30_local} to
$\psi=c\mathbf1_D$, $\psi'=c'\mathbf1_D$ and the two
functions $a\mathbf1_{I_h},b\mathbf1_{I_h}$. The integrand
in that bound vanishes outside $I_h^2$ and is constant on it.
Dividing by $h^2$ gives
\[
 0\le d_h(c',a,b)-d_h(c,a,b)\le a\min\{b,c-c'\}.
\]
The changes in the other two arguments are bounded separately
by $b|\Delta a|$ and $a|\Delta b|$ by the two monotonicities.
All three estimates pass to the limit and give joint continuity.

\par\medskip\noindent\textit{Passage to the integral.}\quad

Take $\psi$ continuous of compact support
and $\alpha,\beta$ nonnegative dyadic step
functions of bounded support. Subdivide
the last two functions on a common mesh
$h=2^{-j}$. On a pair of intervals with left
endpoints $x,y$ and values $a,b$, the
contribution to $\Lambda$ lies between
the two flat quantities with $c$ equal to
the maximum and minimum of $\psi$ on
$[y-x-h,y-x+h]$, by \eqref{eq:cutboxlocal}.
After division by $h^2$ the two bounds
differ by $o(1)$ uniformly over the pairs.
By \eqref{eq:cutboxdensitymove}, uniform
convergence of $d_h$ and uniform
continuity on bounded sets, both are
within $o(1)$ of
\[
         e^{\rho-\theta}
         \ell\big(\psi(\rho-\theta),e^{\theta-\rho}a,b\big)
\]
at every $(\theta,\rho)$ in the corresponding
rectangle. Sum over the bounded region and
substitute $\sigma=\rho-\theta$.
This proves \eqref{eq:cutboxdensity}
for the indicated functions.

For general functions the integrand lies
between zero and
$\alpha(\theta)\beta(\theta+\sigma)$,
whose integral is $m(\alpha)m(\beta)$.
The change on varying $\psi$ is at most
$m(\alpha)\|\Delta\psi\|_1$ by the first estimate
on $\ell$ just proved. On varying $\alpha$ or $\beta$,
the bound is the mass of the other function times
the $L^1$ norm of the change. These estimates hold on the
left by Proposition~\ref{prop:cutbox}.
The stated classes are dense by the
interval approximation of
\S\ref{sec:cutprofile}, rounding endpoints
to dyadics and replacing interval indicators
by linear ramps near the endpoints for
the first class. Thus the integral holds
in full generality.

In particular at any point $u$ of
continuity of $\psi$ we have
\begin{equation}\label{eq:cutboxdensitypoint}
 \lim_{h\downarrow0}
 \frac{\Lambda(\psi;a\mathbf1_{I_h+x},b\mathbf1_{I_h+x+u})}{h^2}
                  =e^u\ell(\psi(u),e^{-u}a,b).
\end{equation}
This follows by uniform approximation of
the integrand in the $(\theta,\rho)$
rectangle after returning to
$\rho=\theta+\sigma$. The same holds
for intervals centered at $x,x+u$.

\par\medskip\noindent\textit{Exchange at a point.}\quad

Take $t_1<t<\gamma_B$ and write $q=q_t$.
At a pair $\sigma,-\sigma$ of continuity
points of $q$, \eqref{eq:cutboxswap}
implies, for all $r>0$,
\begin{equation}\label{eq:cutboxdensityswap}
       \ell(r e^{-\sigma}q(-\sigma),rb,ra)
                                 = r^2\ell(q(\sigma),a,b).
\end{equation}

Indeed set $z=0$, $z'=\log r-\sigma$,
take the two intervals in
\eqref{eq:cutboxdensitypoint} with
$u=\log r$ and heights $ra,b$ and
divide \eqref{eq:cutboxswap} by $h^2$.
The two limiting prefactors are $r$ and $r^{-1}$.
Indeed the arguments of the translated functions are
$\log r-z'=\sigma$ and $-\log r+z'=-\sigma$, respectively.
The second pair of heights after rescaling is $(rb,ra)$.

Choose $t$ so that $q$ is continuous
at zero, possible by
Lemma~\ref{lem:cutpeakbump}, and set
$\kappa=q(0)>0$. At $\sigma=0$ and $r=1$
we get symmetry at $c=\kappa$. For
$c>0$ use $r=c/\kappa$ in
\eqref{eq:cutboxdensityswap} at zero
and the symmetry at $c=\kappa$,
giving
\[
          \ell(c,a,b)=(c/\kappa)^2\ell(\kappa,\kappa a/c,\kappa b/c).
\]
This proves symmetry and
\eqref{eq:cutboxdensityhom} also at
every other $c>0$. At $c=0$ use
\eqref{eq:cutboxdensityb}. Symmetry
now gives \eqref{eq:cutboxdensitylip}.
\end{proof}

\begin{cor}\label{cor:r31_adj}
For compactly supported nonnegative integrable functions put
$\psi^\dagger(\sigma)=e^{-\sigma}\psi(-\sigma)$. Then
\begin{align}
     \Lambda(\psi^\dagger;\beta,\alpha)
                 &=\Lambda(\psi;\alpha,\beta),\label{eq:cutboxadj}\\
     \Lambda(r\psi;r\alpha,r\beta)
                 &=r^2\Lambda(\psi;\alpha,\beta)\qquad(r>0).
                                            \label{eq:cutboxhom}
\end{align}
\end{cor}
\begin{proof}
For the first identity change variables by
$(\sigma,\theta)\mapsto(-\sigma,\theta+\sigma)$
in the integral for the left side,
and use homogeneity with factor $e^\sigma$
and symmetry. The second follows pointwise.
\end{proof}

\section{A quadratic bound when one interval is shallow}
\label{sec:cutboxthin}

\sectionopening{In this section, we prove the quadratic estimate
of Theorem~\ref{th:cutboxthin}. We average over the same sequence
of sums and intersections in two arities. The estimate determines
the first argument of $\ell$ from the other two variables and
implies the reflection identity in Corollary~\ref{cor:cutboxthinadj}.}

\begin{thm}\label{th:cutboxthin}
There is a finite constant $C_*>0$ such
that for all $a,b,c\ge0$,
\begin{equation}\label{eq:cutboxthin}
         b(a-c)_+\ \le\ \ell(c,a,b)\
                         \le\ b(a-c)_++ C_* b^2 .
\end{equation}
\end{thm}

\begin{proof}
The lower bound follows from
\eqref{eq:cutboxdensitylip} and the value
at zero. We first prove the upper
bound for $a=c=1$.

\par\medskip\noindent\textit{Nested presentations.}\quad

For $J\in\mathcal R$ and $F\le G$ write
$D_J(G,F)=L_J(G)-L_J(F)$. If $J\le J'$
in $\mathcal R$, then
\begin{equation}\label{eq:cutboxthingain}
                  0\le D_J(G,F)\le D_{J'}(G,F).
\end{equation}
Indeed apply \eqref{eq:cutboxexvector}
at auxiliary sites off $G,F$. At any
width the difference of the two excesses
is the excess of $\Gamma_l(G)$ over the
sum of $\Gamma_l(F)$ and the repeated
vanishing space. The latter space
decreases on replacing $J$ by $J'$.

If $I=(Z,f)$ is scalar and $V$ is a constant
of arity $k$ supported off $I$, then
\begin{equation}\label{eq:cutboxthinbase}
         L_J(V+I^k)=r(V)|J|+(k-r(V))L_J(I).
\end{equation}

Here $I^k$ is a direct product of $k$
identical presentations. Take auxiliary
sites off $V,I$. In
\eqref{eq:cutboxexmap} write $A=f^{[l]}\Gamma_l(Z)$
and $W=V_l(J)$. Then
\[
     \operatorname{exc}(A^k,W^k+V^l)
                        =(k-r(V))\operatorname{exc}(A,W).
\]
In fact for $T=W,A+W$ the rank of $T^k+V^l$ is
\[
 k r(T)+l r(V)-r(T)r(V)
\]
by the product formula on disjoint sites. Subtracting the two
ranks gives the displayed equality. Let $l$ tend to infinity,
using \eqref{eq:cutboxexmap} for $I^k$ modulo $V$ and for
$I$ modulo zero, and add $L_J(V)=r(V)|J|$.

\par\medskip\noindent\textit{A decreasing expectation.}\quad
Fix nonnegative integrable $\alpha,\beta$ and put
$J=D(\alpha)(y)$, $V=V_k(D(\beta)(y))$
at a generic point, with $k\ge m(\beta)$.
Start with
\[
       I_0=B+_{\rm pr}yB,\qquad X=\Gamma_k(B),\qquad
            U_0=V+_{\rm pr}I_0^k+_{\rm pr}X .
\]
Apply the binary comparisons of
\S\ref{sec:cutpolar} to $I_0$ and
perform the same operations on $U_0$.
Thus at each step we take a second
copy by a permutation fixing $S_0$
pointwise and placing all remaining
supports off those already used. In particular $V$
is fixed. To evaluate $L_J$ move the two presentations
jointly off the auxiliary sites.
Although the two copies of $U_n$ can
share the sites in $S_0$, submodularity
still applies.

By induction $V+I_n^k\le U_n$.
For a sum distribute over the direct
product coordinates. For an intersection
use that both operands contain $V$ and
the intersection of their respective
powers of $I_n$. Set
\[
          R_{nk}(J)=D_J(U_n,V+I_n^k)\ge0 .
\]
The conditional expectation of
$L_J(U_{n+1})$ given the first $n$
choices is at most $L_J(U_n)$ by
submodularity and invariance under
permutations. The corresponding
expectation of $L_J(V+I_{n+1}^k)$
equals $L_J(V+I_n^k)$ by
\eqref{eq:cutboxthinbase}. Indeed the
sum of the two scalar distribution
functions for the next choices equals
twice that of $I_n$, by
\eqref{eq:cutdissum} on disjoint sites.
Integrate using \eqref{eq:cutordersint}.
Consequently
\begin{equation}\label{eq:cutboxthinaverage}
 \begin{split}
    \mathbb E R_{nk}(J)&\le R_{0k}(J)\\
       &\le m(\alpha)\int_\R\int_0^{\beta(\sigma)}
                                \delta(B,B_{-\sigma};h)\,dh\,d\sigma .
 \end{split}
\end{equation}
For the last inequality use submodularity and
$V+(yB)^k\le V+I_0^k$. Adjoining $X$ to the larger
presentation increases $L_J$ by at most the increase
on adjoining it to the smaller one. Since $V,yB,X$
are constants, the latter increase is
$|J|\operatorname{exc}(X,V+(yB)^k)$.
Use \eqref{eq:cutboxexfinite} with the
original section system, $B$, the constant $yB$
and condition $D(\beta)(y)$,
then \eqref{eq:cutdriftmeasure}.

\par\medskip\noindent\textit{A lower bound along a path.}\quad
For a sequence of $n$ choices write
$I_n=(Y_n\cap yZ_n,f_n)$
as in \S\ref{sec:cutboxswap}. Put
\[
       G_{nk}=\Gamma_k(Y_n)\cap Z_n^k,\qquad
       P_{nk}=(G_{nk},f_n^{[k]}),\qquad
       S_{nk}=f_n^{[k]}G_{nk}.
\]
Then $P_{nk}\le U_n$ as presentations.
Initially $G_{0k}=X\times B^k$ and the map is addition.
Here $B^k\le I_0^k$. At a sum take the direct product
of the two domains and add the two linear forms.
At an intersection the two projections
of $G_{nk}$ lie in the preceding
domains and the two forms agree, by the
scalar equations in the construction of
$Y_n$ and $Z_n$. This gives inclusion in
the intersection presentation. These
arguments give maps between the domains commuting
with the prescribed linear forms, as required for the
order on presentations.

For a nonnegative function $\chi\le\alpha$ put
$J_\chi=D(\chi)(y)$. Use
\eqref{eq:cutboxexsat} on $P_{nk}$.
Indeed $G_{nk}$ is a fixed finite
expression using a constant and $Z_n$,
so we can impose the domain conditions
for all finite sequences of choices and all widths.
Equations~\eqref{eq:cutboxthingain}
and~\eqref{eq:cutboxthinbase} give
\begin{align}
 R_{nk}(J)&\ge R_{nk}(J_\chi)\notag\\
   &\ge E_{J_\chi}(S_{nk},V)
                      -m(\beta)L_{J_\chi}(I_n).
                                    \label{eq:cutboxthinlow}
\end{align}
Here $V+P_{nk}\le U_n$ and
$k-r(V)=m(\beta)$.

Consider any prescribed countable family
of $\chi\le\alpha$. We claim that for
almost every path with uniform threshold
$a_*=1-t$ and $t_1<t<\gamma_B$,
\begin{equation}\label{eq:cutboxthinpath}
      \liminf_n\liminf_{k\to\infty}R_{nk}(J)
       \ \ge\ \Lambda(q_t;\chi,\beta)
             \qquad\text{whenever }\chi\le q_t
\end{equation}
for all these $\chi$ together.

Choose $y$ for the countably many requirements
above. In addition impose
\eqref{eq:cutpeakidentify} at $z=z'=0$,
evaluation of the kernels and
\eqref{eq:cutboxid} for $q_s$ at all
rational levels $s\in(t_1,\gamma_B)$
and the prescribed functions. For
$\chi\le q_t$ the inequality
\[
               J_\chi\le J(I_0,1-t)
\]
follows by first comparing $J_\chi$
to $J(I_0,1-s)$ for $s\downarrow t$
rational. More precisely the size of
the part outside the latter condition
is $\int(\chi-q_s)_+$ by the function space
isometry and meet rule, imposed for these
countably many pairs. This tends to zero.
The conditions $J(I_0,1-s)$ increase
to $J(I_0,1-t)$ by the strict level
sets and continuity of size from below.
They and their limit belong to
$\mathcal R$, the latter by closure.
In each fixed width $j$ we also obtain
\[
               yK_j(q_t)=V_j(J(I_0,1-t))
\]
by taking these rational limits. Indeed
the domain is closed, the left side
converges by \eqref{eq:cutprofileexc},
and on the right the ranks and inclusions
give convergence by \eqref{eq:cutmotionmeet}.

The formula \eqref{eq:cutboxid} with
first argument $q_t$ follows by the same
limit, using \eqref{eq:cutboxexc} and
the uniform bound for the change of
$\Lambda_j$ in \eqref{eq:cutboxlip}.
Thus no uncountable intersection of
generic sets is needed.

At this fixed $y$ use
Theorem~\ref{th:cutthreshold}. For almost
every path in the specified range,
$I_n\to J(I_0,1-t)$ since
$1-t<p(I_0)$ by \eqref{eq:cutpeakcork}.
By \eqref{eq:cutresponsesone},
$L_{J_\chi}(I_n)\to0$ whenever
$\chi\le q_t$. Indeed it is bounded
by $L_{J(I_0,1-t)}(I_n)$ by \eqref{eq:cutordersint}.
For this path the proof of
\eqref{eq:cutboxlimlow} applies with
first argument $q_t$ and sides $\chi,\beta$.
At each fixed $j$ the limiting section space
just identified is $yK_j(q_t)$, and every finite
sequence gives the prescribed image under evaluation.
Use \eqref{eq:cutboxthinlow} to obtain
\eqref{eq:cutboxthinpath}.

\par\medskip\noindent\textit{Shrinking the intervals.}\quad

Choose $t_1<t_2<t_3<\gamma_B$ and set
$c_0=q_{t_3}(0)>0$, $H_0=q_{t_2}(0)$.
Fix $b>0$ and take intervals $I=[-r,r)$,
$r\downarrow0$, with
\[
         \alpha=H_0\mathbf1_I,\qquad
         \beta=H_0 b\mathbf1_I,\qquad
         \chi=a\mathbf1_I\quad(a\in\Q,\ 0<a<H_0).
\]
Write $F_I(t)$ for the supremum of
$\Lambda(q_t;\chi,\beta)$ over this
family with $\chi\le q_t$, including zero in the supremum.

This is measurable since each quantity
is monotone in $t$ before restriction and
the admissibility condition is $\int_I(a-q_t)_+=0$.
The threshold is uniform. By \eqref{eq:cutboxthinpath}
and Fatou's inequality first for $n\to\infty$ on the inner lower limits
and then for $k\to\infty$ at fixed $n$,
the integral below is bounded by
$\liminf_n\liminf_k\mathbb E R_{nk}(J)$.
Thus \eqref{eq:cutboxthinaverage} gives
\[
      \int_{t_2}^{t_3}F_I(t)\,dt
       \le H_0|I|\int_I\int_0^{H_0 b}
                       \delta(B,B_{-\sigma};h)\,dh\,d\sigma .
\]
Divide by $|I|^2$. The upper limit
of the right side after division is at most
$C_B H_0^3 b^2/2$, by
\eqref{eq:cutpeakdiag} and continuity
in the second argument uniformly in depth.

By Lemma~\ref{lem:cutpeakbump} almost
every $t$ in the integration interval
has $q_t$ continuous at zero. For any
rational $0<a<q_t(0)\le H_0$ we eventually have
$a\mathbf1_I\le q_t$. Use
\eqref{eq:cutboxdensitypoint} and take
the supremum over these $a$. We obtain
\begin{align*}
      \liminf_{r\downarrow0} F_I(t)/|I|^2
       &\ge \ell(q_t(0),q_t(0),H_0 b)\\
       &\ge q_t(0)^2\ell(1,1,b)\ge c_0^2\ell(1,1,b)
\end{align*}
by homogeneity and monotonicity in
the last variable. A final application
of Fatou's inequality along a sequence
$r\downarrow0$ gives
\[
     \ell(1,1,b)\le C_* b^2,\qquad
     C_*=\frac{C_B H_0^3}{2c_0^2(t_3-t_2)} .
\]

Increase $C_*$ if necessary to be
positive. The case $b=0$ is immediate.
Homogeneity gives $\ell(c,c,b)\le C_*b^2$
for $c>0$, also true at zero. For $a\le c$
use monotonicity in $a$, and for $a>c$
use the bound $b(a-c)$ on the increase
from $a=c$. This proves \eqref{eq:cutboxthin}.
\end{proof}

\begin{cor}\label{cor:cutboxthinadj}
For every $t_1<t<\gamma_B$ the integrated
function satisfies
\begin{equation}\label{eq:cutboxthinadj}
           b_t(\sigma)=e^{-\sigma}b_t(-\sigma)
                               \quad(\sigma\in\R),\qquad
            \int_\R e^\sigma b_t(\sigma)\,d\sigma=\int_\R b_t .
\end{equation}
\end{cor}
\begin{proof}
By \eqref{eq:cutboxthin},
$\lim_{b\downarrow0}\ell(c,a,b)/b=(a-c)_+$.
Consequently $c=\max\{a\ge0:\lim_{b\downarrow0}\ell(c,a,b)/b=0\}$,
so $(a,b)\mapsto\ell(c,a,b)$ determines $c$.
Fix $\sigma$. For all but countably many
$u\in(t_1,\gamma_B)$, $q_u$ is continuous
at both $\sigma$ and $-\sigma$.
Use \eqref{eq:cutboxdensityswap} with
$r=1$ and symmetry to conclude
$q_u(\sigma)=e^{-\sigma}q_u(-\sigma)$.
Integrate in $u$ by \eqref{eq:cutpeakbumpint}.
The second assertion follows by reflection.
\end{proof}

\section{The weighted integral as a lower bound for height}
\label{sec:cutboxcast}

\sectionopening{In this section, we prove a lower bound for the height
of $K_{k,w}(\psi)$ in Theorem~\ref{th:cutboxcast}. We first prove
transversality in Lemma~\ref{lem:cutboxcast}, then integrate the
estimate \eqref{eq:cutboxthin}. In \S\ref{sec:cutboxall} we treat
arbitrary subspaces by a different argument.}

For $0\le\psi\in L^1(\R)$ put
\[
            m^*(\psi)=\int_\R e^\sigma\psi(\sigma)\,d\sigma
                            \quad\text{in }[0,\infty].
\]
We use the notation of \S\ref{sec:cutprofile}, in particular
$m(\psi)=\int_\R\psi$.

\begin{lem}\label{lem:cutboxcast}
Let $0\le w\le k$, $X=K_{k,w}(\psi)$,
$m=r(X)$, and let $0\le\beta\in L^1(\R)$ satisfy
$m(\beta)=m$. Generically in $y$,
\[
                     X\cap yK_k(\beta)=0 .
\]
\end{lem}
\begin{proof}
The case $m=0$ is immediate. Otherwise
$w=m+m(\psi)$. Put $N=yK_k(\beta)$.
Choose a generic $y$ whose domain contains the spaces in question
and $T_k(w)$. By \eqref{eq:cutprofilemeasure} we may choose a
coincidence of offset $s$ with comparison map $\rho$.
Since translation fixes $N$, for every $u\in\R$ we have
$r(X\cap N)=r(X_{u+s}\cap N)$. Applying
\eqref{eq:cutonesheetagree}, exactness on constants and the
identities on the domain of $y$, we obtain
\begin{align*}
        r(X\cap N)&\le r(\rho X_{u+s}\cap \rho N)\\
             &= r\big(y(X_u)\cap yK_k(\beta)\big)
              =r\big(X_u\cap K_k(\beta)\big).
\end{align*}
By Theorem~\ref{th:cutprofile} and $w=m(\psi)+m(\beta)$,
the last rank equals
\[
           \big(w-m(\tau_u\psi\vee\beta)\big)_+
                           =\int_\R\min(\tau_u\psi,\beta).
\]
For $u>2R$ the translates of the two truncations to $[-R,R]$,
by $u$ and $0$ respectively, have disjoint supports. Thus
\[
 r(X\cap N)\le \int_{|\sigma|>R}(\psi(\sigma)+\beta(\sigma))\,d\sigma.
\]
Letting $R\to\infty$ gives the assertion.
\end{proof}

\begin{thm}\label{th:cutboxcast}
Suppose $X=K_{k,w}(\psi)$, $0\le w\le k$,
has positive rank $m$ and finite height.
Then $m^*(\psi)<\infty$ and
\begin{equation}\label{eq:cutboxcast}
                     H(X)\ge m\,m^*(\psi).
\end{equation}
\end{thm}
\begin{proof}
For $0\le\alpha,\beta\in L^1(\R)$ with $m(\beta)=m$ we claim
\begin{equation}\label{eq:cutboxcasttest}
             m\,m(\alpha)-\Lambda(\psi;\alpha,\beta)
                                     \le H(X).
\end{equation}
Take $J=D(\alpha)(y)$ and $N=yK_k(\beta)$ at a common
generic point. By Theorem~\ref{th:cutprofile}, $X\in\mathcal A_0$,
so the finite-height presentation $F=X+_{\rm pr}N$ is defined.
Lemma~\ref{lem:cutboxcast} gives $p(F)=r(N)+m$,
and modularity gives $H(F)\le H(X)$. We have
\[
             p(F)|J|-L_J(F)\le H(F)
\]
from \eqref{eq:cutorderspack},
\eqref{eq:cutordersresponse} and
\eqref{eq:cutdisloss}. Since $|J|=m(\alpha)$ and
$L_J(F)=r(N)|J|+E_J(X,N)$, this gives
$m\,m(\alpha)-E_J(X,N)\le H(X)$. By $X\subseteq K_k(\psi)$,
\eqref{eq:cutboxexc} and \eqref{eq:cutboxid},
\[
 E_J(X,N)\le E_J(K_k(\psi),N)
 =\Lambda_k(\psi;\alpha,\beta)\le\Lambda(\psi;\alpha,\beta).
\]
This proves \eqref{eq:cutboxcasttest}.

Now take $\beta=n^{-1}\mathbf1_{[0,nm]}$
and $\alpha=n\mathbf1_{[-n^2,n^2]}$.
Put $a=e^{-\sigma}\alpha(\theta)$, $b=\beta(\theta+\sigma)$
and $c=\psi(\sigma)$. Since $\int_{\R^2}e^\sigma ab\,d\sigma\,d\theta
=m\,m(\alpha)$, \eqref{eq:cutboxdensity} gives
\[
 H(X)\ge\int_{\R^2}e^\sigma\big(ab-\ell(c,a,b)\big)\,d\sigma\,d\theta.
\]
The integrand is nonnegative by \eqref{eq:cutboxdensityb}.
Fix $R>0$ and restrict to $|\sigma|\le R$, $0\le\theta+\sigma\le nm$.
For $nm+R\le n^2$ we have $a=e^{-\sigma}n$ and $b=1/n$ there.
By \eqref{eq:cutboxthin},
\[
 ab-\ell(c,a,b)\ge b\min(a,c)-C_*b^2.
\]
For each $\sigma$ the interval of integration in $\theta$ has
length $nm$. Thus
\[
     H(X)\ge m\int_{-R}^R e^\sigma
            \big(\min(e^{-\sigma}n,\psi(\sigma))-C_*/n\big)
                                                        \,d\sigma .
\]
Let $n\to\infty$, then $R\to\infty$.
Monotone convergence in the positive
term proves both assertions.
\end{proof}

For example, let $\psi=h\tau_u b_t$ with $h>0$, $u\in\R$
and $t_1<t<\gamma_B$. Write $M=m(\psi)$. By
\eqref{eq:cutboxthinadj}, $m^*(\psi)=e^u M$.
Combining \eqref{eq:cutgraphheight} with \eqref{eq:cutboxcast}
for $w>M$, and using rank zero at $w=M$, gives for $M\le w\le k$
\[
      0\le H(K_{k,w}(\psi))-(w-M)e^u M
               \le e^u(M^2+2\mathrm e^2 C_0^2h^2).
\]
For fixed $t,u$ the error is $O(h^2)$ uniformly in $w$ and $k$.

\section{A height inequality for an arbitrary subspace}
\label{sec:cutboxall}

\sectionopening{In this section, we extend Theorem~\ref{th:cutboxcast}
to arbitrary subspaces of $K_k(\psi)^d$. Lemma~\ref{lem:cutboxall}
relates the decrease in height to the decrease in rank at each
intersection. Lemma~\ref{lem:cutboxtiny} bounds the sum of the errors
in the proof of Theorem~\ref{th:cutboxall}. We retain the standing
hypotheses on the ambient system, including
Hypothesis~\ref{hyp:bitprice} for its construction.}

\begin{thm}\label{th:cutboxall}
If $X\subseteq K_k(\psi)^d$ has finite
height in the ambient system, then
\begin{equation}\label{eq:cutboxall}
                H(X)\ \ge\ m^*(\psi)\,r(X).
\end{equation}
Here $0\le\psi\in L^1(\R)$ as in \S\ref{sec:cutprofile}, and
the right side is zero if $r(X)=0$. In particular, $r(X)>0$
implies $m^*(\psi)<\infty$. We do not require $X\in\mathcal A$
or $H(K_k(\psi)^d)<\infty$.
\end{thm}

\subsection{Height after intersection with a constant space}
\label{sec:r31_intersection}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cutboxall}
by comparing $X$ with regular spaces approaching $K$ in rank.
Only the approximating spaces require the identity
\eqref{eq:cutboxallid}.}

\begin{lem}\label{lem:cutboxall}
Suppose $X\subseteq K$ in arity $d$ with
$H(X)<\infty$, $K\in\mathcal A$, and let
$N$ be a constant of the same arity.
For every $J\in\mathcal R$,
\begin{equation}\label{eq:cutboxallcut}
 H(X)-H(X\cap N)\ \ge\
       |J|\operatorname{exc}(X,N)+H(X+N)-E_J(K,N).
\end{equation}
\end{lem}

\begin{proof}
Fix a scalar presentation $C=(W,g)$
with saturation $B=gW$, $p=r(B)>0$.
Set $W_0=W\cap\ker g$ and let
$x=[C,B]$, with the identity presentation
on $B$. Thus $p|x|=H(C)-H(B)$.
Choose the sites of $C$ disjoint from those of the spaces
with which we compare it.

For \emph{any} finite-height space $P$
of arity $d$, write $BP=B\boxtimes P$
and define the space
\[
 \mathcal D(P,N)=\{(u,v,w)\in BP\times BN\times W^d:
                                      u+v=g^{[d]}w\}.
\]
Here $g^{[d]}$ acts separately on the
$d$ copies. For this fixed representative
consider the number
\[
 \mathcal L(P,N)=\frac1p
   \big(H(\mathcal D(P,N))-dH(W_0)-H(BP)-H(BN)\big).
\]
All heights here are finite by the product and scalar laws
of Proposition~\ref{prop:cutscale}. We use $\mathcal L$ for this
particular representative, so we need no equivalence relation on
presentations with nonregular domains.

For regular $P$,
\begin{equation}\label{eq:cutboxallid}
               \mathcal L(P,N)=L_x(P+_{\rm pr}N).
\end{equation}
In fact $B(P+_{\rm pr}N)$ is the sum
presentation of $BP,BN$ by the product
laws. Its sum with $C^d$ has domain
$BP\times BN\times W^d$ and map $(u,v,w)\mapsto u+v-g^{[d]}w$,
after a sign change.
Its height is the domain height minus
$H(\mathcal D(P,N))$. Substitute in
\eqref{eq:cuttest} with
$H(C)=H(W)-H(W_0)$. This proves
\eqref{eq:cutboxallid}.

For any finite-height $R$ off $C$, put
\[
           Q(R)=\{w\in W^d:g^{[d]}w\in BR\}.
\]
Then
\begin{align}
 Q(R)&= W_0^d+W\boxtimes R,\notag\\
 H(Q(R))&=dH(W_0)+r(R)H(C)+p H(R).
                                      \label{eq:cutboxallq}
\end{align}

Indeed $g^{[d]}$ maps $W\boxtimes R$
onto $BR$ by inclusion and equality of
ranks, with kernel $W_0\boxtimes R$.
The independent corner equality \eqref{eq:slocorner} for
$W_0\subseteq W$ and $R$ inside the full space gives
\[
 H(Q(R))=dH(W_0)+H(W\boxtimes R)-H(W_0\boxtimes R).
\]
Apply the disjoint product formula and use $r(W)-r(W_0)=p$.
In particular
$\mathcal D(P,0)$ is a graph over $Q(P)$,
with scalar maps in both directions.
By \eqref{eq:cutboxallq},
\begin{equation}\label{eq:cutboxallzero}
                   \mathcal L(P,0)=r(P)|x|.
\end{equation}

Projection of $\mathcal D(P,N)$ onto
$w$ has image $Q(P+N)$ since
$BP+BN=B(P+N)$ in ordinary spaces
by disjoint supports. Its kernel is
identified with $B(P\cap N)$ by the
anti-diagonal, preserving height.
The height inequality for projection gives
\[
 H(\mathcal D(P,N))\ge
               H(B(P\cap N))+H(Q(P+N)).
\]
Substitute \eqref{eq:cutboxallq} and
$H(BR)=r(R)H(B)+p H(R)$.
By $H(N)=0$ and rank modularity,
\begin{equation}\label{eq:cutboxalllow}
 \mathcal L(P,N)\ge
       r(P+N)|x|+H(P+N)+H(P\cap N)-H(P).
\end{equation}

For finite-height $P_0\subseteq P$ we
next claim
\begin{equation}\label{eq:cutboxallinc}
 0\le\mathcal L(P,N)-\mathcal L(P_0,N)
                               \le |x|\big(r(P)-r(P_0)\big).
\end{equation}

For the lower bound project onto $u$.
This map is onto $BP$ since any such
$u$ has a lift with $v=0$.
Intersect $\mathcal D(P,N)$ with the
condition $u\in BP_0$, leaving the
other coordinates free. Their intersection
is $\mathcal D(P_0,N)$ and their sum
is the single condition $u\in BP$.
Submodularity now gives
\[
 H(\mathcal D(P,N))-H(\mathcal D(P_0,N))
                              \ge H(BP)-H(BP_0).
\]
For the upper bound use
\[
 \begin{split}
  \mathcal D(P_0,N)+\mathcal D(P,0)&=\mathcal D(P,N),\\
  \mathcal D(P_0,N)\cap\mathcal D(P,0)&=\mathcal D(P_0,0).
 \end{split}
\]
Indeed a lift of $v$ alone, with $u=0$,
belongs to the first summand. The
remaining part has $v=0$. Submodularity
bounds the increment of $\mathcal L$
by its increment with $N$ replaced by
zero. Use \eqref{eq:cutboxallzero}.
This proves \eqref{eq:cutboxallinc}.

In particular, for any finite-height $Y$,
comparison through $X\cap Y$ gives
\[
       \mathcal L(X,N)\le\mathcal L(Y,N)
                           +|x|\operatorname{exc}(X,Y).
\]
Here $X\cap Y$ has finite height by
submodularity and nonnegativity.

Choose regular finite-height $Y_j$ converging in rank to $K$,
as at the end of \S\ref{sec:cutrr}. If necessary apply a common
permutation to place $X,K,N$ and all $Y_j$ off $S_0$.
Take $C=I_n$ as in \eqref{eq:cutthresholdapprox} for $J$,
with $B_n=U_{I_n}$ and $x_n=[I_n,B_n]$, on sites disjoint from
these spaces. Discarding finitely many terms, we have $p(I_n)>0$.
Then
\[
    C(x_n,J)\le |x_n|\le H(I_n)/p(I_n)
\]
shows $|x_n|\to |J|$ and both directed
distances tend to zero by
\eqref{eq:cutpairsmax}. For fixed $j$,
\eqref{eq:cutorderspack} and
\eqref{eq:cuttestscalar} give
$L_{x_n}(Y_j+_{\rm pr}N)\to L_J(Y_j+_{\rm pr}N)$
by the directed triangle inequality.
Thus \eqref{eq:cutboxalllow} with $P=X$
and \eqref{eq:cutboxallid} with $P=Y_j$
give, in the limit,
\[
 \begin{split}
  r(X+N)|J|+H(X+N)+H(X\cap N)-H(X)
     \le{}& E_J(Y_j,N)+r(N)|J|\\
          &+|J|\operatorname{exc}(X,Y_j).
 \end{split}
\]
As $j\to\infty$, \eqref{eq:cutboxexc} gives
$E_J(Y_j,N)\to E_J(K,N)$, and
$\operatorname{exc}(X,Y_j)\le\operatorname{exc}(K,Y_j)\to0$.
Since $r(X+N)-r(N)=\operatorname{exc}(X,N)$, rearrangement
gives \eqref{eq:cutboxallcut}.
\end{proof}

\subsection{Functions supported on short intervals}
\label{sec:r31_short}
\sectionopening{In this subsection, we prove Lemma~\ref{lem:cutboxtiny}
and complete the proof of Theorem~\ref{th:cutboxall}. By translating
the same pair of functions we obtain a uniform error bound for all
the successive applications of Lemma~\ref{lem:cutboxall}.}

Write $\psi^\dagger(\theta)=e^{-\theta}\psi(-\theta)$.
We allow $\int_\R\psi^\dagger=m^*(\psi)=\infty$.

\begin{lem}\label{lem:cutboxtiny}
Let $0\le\alpha\in L^1(\R)$ satisfy
$\alpha\le\psi^\dagger$ almost everywhere. For $0<h<1$ let
$\beta$ range over the nonnegative integrable functions supported
in $[-h,h]$ with $m(\beta)>0$ and $\beta\le h$. Then
\begin{equation}\label{eq:cutboxtiny}
            \sup_\beta\frac{\Lambda(\psi;\alpha,\beta)}
                                  {m(\beta)}\longrightarrow 0
                                  \qquad(h\downarrow0).
\end{equation}
\end{lem}
\begin{proof}
By Proposition~\ref{prop:cutbox}, replacing $\alpha$ by
$\alpha_R=\alpha\mathbf1_{[-R,R]}$ changes the quotient by at
most $\int_{|\theta|>R}\alpha(\theta)\,d\theta$.
In \eqref{eq:cutboxdensity} use the variables $\sigma$ and
$\rho=\theta+\sigma$. Only $|\rho|\le h$, $|\sigma|\le R+1$
contribute. Since $a=e^{-\sigma}\alpha_R(\rho-\sigma)
\le e^{-\rho}\psi(\sigma-\rho)$, we have
\[
 (a-\psi(\sigma))_+\le
 \big|e^{-\rho}(\tau_\rho\psi)(\sigma)-\psi(\sigma)\big|.
\]
Apply \eqref{eq:cutboxthin} with $b=\beta(\rho)$ and integrate
first in $\sigma$. The quotient for $\alpha_R$ is at most
\[
 e^{R+1}\sup_{|\rho|\le h}
        \|e^{-\rho}\tau_\rho\psi-\psi\|_1
          + C_* h\int_{-R-1}^{R+1} e^\sigma\,d\sigma.
\]
Here the quadratic term uses
$\beta^2\le h\beta$. First let $h\downarrow0$
by continuity of translations, then
$R\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cutboxall}]
The assertion is immediate if $r(X)=0$. First take $d=1$,
so $k>0$ in the remaining case. Fix $R>0$, let $0<h<1$ and put
\[
 \alpha=\psi^\dagger\mathbf1_{[-R,R]},\quad
 \beta=h\mathbf1_{[0,h)},\quad
 n=\lceil k/h^2\rceil,\quad u_i=2i\quad(1\le i\le n).
\]
For these fixed $R,h$ choose a common generic point $y$ for
the finitely many pairs below and put
\[
      J_i=D(\tau_{u_i}\alpha)(y),\qquad
      N_i=yK_k(\tau_{u_i}\beta).
\]
The $J_i$ belong to $\mathcal R$ and
have size $m(\alpha)$. The constants
$N_i$ have zero common intersection by
Theorem~\ref{th:cutprofile} and generic
evaluation, since the translated $\beta$'s
have disjoint supports and combined mass
$n h^2\ge k$. Moreover, for $K=K_k(\psi)$,
\[
     E_{J_i}(K,N_i)
         \le\Lambda(\psi;\tau_{u_i}\alpha,\tau_{u_i}\beta)
         =\Lambda(\psi;\alpha,\beta)=o(h^2)
\]
by \eqref{eq:cutboxid}, \eqref{eq:cutboxshift}
and Lemma~\ref{lem:cutboxtiny}. The
bound is independent of $i$.

Put $X_0=X$ and $X_i=X_{i-1}\cap N_i$.
All have finite height by submodularity.
Apply \eqref{eq:cutboxallcut} to $X_{i-1}\subseteq K$
with $J_i,N_i$. Omit the nonnegative term $H(X_{i-1}+N_i)$.
Since $X_n=0$,
\[
 \sum_{i=1}^n\operatorname{exc}(X_{i-1},N_i)
 =\sum_{i=1}^n\big(r(X_{i-1})-r(X_i)\big)=r(X).
\]
Summing the height inequalities gives
\[
                  H(X)\ge m(\alpha)r(X)-n\,o(h^2).
\]
Since $nh^2\le k+h^2$, the error $n\,o(h^2)$ tends to zero as $h\downarrow0$
for each fixed $R$. We obtain
\[
 H(X)\ge r(X)\int_{-R}^R e^\sigma\psi(\sigma)\,d\sigma.
\]
Let $R\to\infty$ and apply monotone convergence.

For $d>1$ let $Y$ be the image under projection onto the first
copy and $Z$ the kernel, viewed in the remaining copies. Then
\[
 \begin{gathered}
 Y\subseteq K_k(\psi),\qquad Z\subseteq K_k(\psi)^{d-1},\\
 H(Y)+H(Z)\le H(X),\qquad r(Y)+r(Z)=r(X).
 \end{gathered}
\]
Both heights are finite and at least one of $Y,Z$ has positive
rank. By induction $m^*(\psi)<\infty$, and adding the two lower
bounds gives \eqref{eq:cutboxall}.
\end{proof}

\clearpage
\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\end{minipage}
\end{document}